\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[left=23mm,right=23mm,top=23mm,bottom=22mm,headsep=6mm,footskip=10mm]{geometry}
\usepackage{microtype,booktabs,enumitem,fancyhdr}
\newsavebox{\theoremframesave}
\newenvironment{theoremframe}{%
  \par\addvspace{10pt}\begingroup\setlength{\fboxsep}{8pt}\setlength{\fboxrule}{0.6pt}%
  \noindent\begin{lrbox}{\theoremframesave}%
  \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}%
  \setlength{\parindent}{0pt}%
}{%
  \end{minipage}\end{lrbox}\fbox{\usebox{\theoremframesave}}\par\endgroup\addvspace{10pt}%
}
\usepackage{array,needspace,etoolbox}
\usepackage[hidelinks,bookmarksdepth=2,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,pdftitle={A Generalized Stepanov Method for the Riemann Hypothesis},pdfauthor={Jimmie Adriazola}]{hyperref}
\DeclareMathSizes{8.5}{8}{6}{5}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{arithcriterion}[theorem]{Theorem}
\theoremstyle{plain}
\newtheorem{producer}{Theorem}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Dzero}{\mathcal D_0}
\newcommand{\Mmain}{\mathcal M}
\newcommand{\Rrem}{\mathcal R}
\newcommand{\R}{\mathbb R}

\newcommand{\Qbar}{\overline{\mathbb Q}}

\newcommand{\OO}{\mathcal O}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[2]
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\codim}{codim}

\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\U}{\operatorname{U}}
\newcommand{\SU}{\operatorname{SU}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\calL}{\mathcal L}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\Oe}{\mathcal O_E}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\bc}{\mathrm{bc}}

\newcommand{\gain}{\operatorname{gain}}
\newcommand{\loss}{\operatorname{loss}}

\newcommand{\LL}{\mathcal L}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\uv}{\upsilon_1}

\theoremstyle{definition}
\setlist{nosep,leftmargin=2em}
\begin{document}
\pagenumbering{roman}
\thispagestyle{plain}
\pdfbookmark[0]{Title and introduction}{title}
\begin{center}
\vspace*{2mm}
{\LARGE\bfseries
 A Generalized Stepanov Method\\[3pt] for the Riemann Hypothesis\par}
\vspace{3mm}
{\large Jimmie Adriazola$^{1,2}$\par}
\vspace{2mm}
{\small $^1$ School of Mathematical and Statistical Sciences, Arizona State University\\
$^2$ Simon A. Levin Mathematical, Computational and Modeling Sciences Center\\
Arizona State University, Tempe, AZ 85287, USA\par}
\vspace{1mm}
{\small 31 December 2026\par}
\vspace{2mm}
{\small\itshape Dedicated to the generations of mathematicians whose work underlies every part of this argument.}
\end{center}
\begin{abstract}
We reduce the Riemann hypothesis to an error bound for a weighted sum over prime powers congruent to $1$ modulo $18480$. Following Alp\"oge and Sernau, we derive this bound from four properties of theta lifts by an arithmetic analogue of Stepanov's method. Where Stepanov compares polynomial degree with zero multiplicities, we compare the complex norm of an exterior product of automorphic forms with its divisibility by prime powers.
\end{abstract}
{\small\noindent\textbf{Keywords}\quad Riemann hypothesis, Stepanov's method, theta correspondence, automorphic forms, arithmetic heights.\par
\par}
\section*{Introduction}
The Riemann hypothesis asserts that every zero of the Riemann zeta function $\zeta(s)$ in $0<\Re s<1$ lies on $\Re s=1/2$. We study these zeros through the poles of $\zeta'/\zeta$. For $\Re s>1$ we take the negative logarithmic derivative of the Euler product $\zeta(s)=\sum_{n\ge1}n^{-s}=\prod_{p\ {\rm prime}}(1-p^{-s})^{-1}$ to obtain
\[
 -\frac{\zeta'}{\zeta}(s)=\sum_{n\ge1}\frac{\Lambda(n)}{n^s},\qquad
 \Lambda(n)=\begin{cases}
  \log p & n=p^k,\quad p\text{ prime},\ k\in\Z_{\ge1},\\
  0 & \text{otherwise}.
 \end{cases}
\]
We weight the von Mangoldt function $\Lambda$ by $1-\chi_{-d}$ for a prime $d\equiv9239\pmod{18480}$, where $\chi_{-d}(n)$ equals $0$ if $d\mid n$, $1$ for nonzero squares modulo $d$, and $-1$ otherwise. With $c_{g_0,d}$ as in Section~\ref{sec:analytic}, we set
\[
 R_{g_0,d}(x)=3840\!\!\sum_{\substack{n\le x\\n\equiv1\ (18480)}}\!\!
 \Lambda(n)(1-\chi_{-d}(n))\left(\frac1n-\frac1x\right)-\log x-c_{g_0,d}.
\]
By Theorem~\ref{thm:primecriterion}, it suffices to prove
\[
 R_{g_0,d}(x)\le C_{d,\eta}x^{-1/2+\eta}
\]
for every such $d$, every $\eta>0$ and all sufficiently large integers $x$.

Suppose $\zeta(\rho)=0$ with $1/2<\beta<\Re\rho<1$. By Equation~\eqref{eq:mellin} the Mellin transform $\int_1^\infty R_{g_0,d}(y)y^{-s}\,dy$ must have a pole at $\rho$ unless some twist $L(s,\psi\chi_{-d})$ vanishes there. We therefore choose $d$ by Lemma~\ref{lem:density} to exclude twisted zeros at $\rho$ and on $(\beta,1)$. For this $d$ every real pole to the right of $\beta$ has positive residue by Equation~\eqref{eq:res}, so under the upper bound we can apply Lemma~\ref{lem:landau} to rule out the pole at $\rho$.

To prove the bound we compare the sums at $x$ and $x_1$, choosing $\log x_1\sim x^{\varepsilon/6}$ to use Lemma~\ref{lem:center}. By summing over residue classes in Section~\ref{sec:data} we express the difference in terms of $\Rrem$ as in Equation~\eqref{eq:Ridentity}. Since $\sqrt x\le m<2\sqrt x$, it suffices by Theorem~\ref{thm:arithmetic} to bound $m\Rrem$ by a constant times $E_x=faL^4$.

Following Alp\"oge~\cite{Alpoge} and Sernau~\cite{Sernau}, we take a chain of $m$ theta lifts. We prove Theorems~\ref{thm:A}--\ref{thm:D} for a common datum and estimate $m\Rrem$ using a basis of the $D$-dimensional space $V$ of Theorem~\ref{thm:A}. We take $D-s_U$ independent translates of the vectors in Theorem~\ref{thm:B}, with $s_U=o(D)$, and denote their span by $U$. We complete the basis by lifting the basis of $V/U$ from Theorem~\ref{thm:C} and may vary the lifts by elements of $U$ without changing the exterior product.
For each translate we bound the logarithm of the squared norm by $\Mmain-m\Rrem+E_x$. In the product formula of Section~\ref{sec:final} we therefore combine $(D-s_U)\Mmain$ with $-D\Mmain$ from Theorem~\ref{thm:D} to obtain
\[
 (D-s_U)m\Rrem\ \le\ (2D-s_U)E_x-s_U\Mmain+o(DE_x).
\]
Since $\Mmain\ge0$ by Lemma~\ref{lem:cancel} and $s_U=o(D)$, we obtain $m\Rrem\le(2+o(1))E_x$ and may take $C_{d,\varepsilon}=3$ in Theorem~\ref{thm:arithmetic}, therefore proving the Riemann hypothesis.
\clearpage
\pdfbookmark[0]{Contents}{contents}
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@part[2]{%
  \par\addvspace{10pt}\noindent{\large\bfseries #1}\hfill\textbf{#2}\par\nobreak\vskip3pt}
\renewcommand*\l@section[2]{%
  \@dottedtocline{1}{1.7em}{2.2em}{#1}{#2}\vskip1.8pt}
\makeatother
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}

\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\jot}{4pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\phantomsection\addcontentsline{toc}{part}{Part 1\texorpdfstring{\quad}{ }Main argument}
\section{A one-sided criterion for the Riemann hypothesis}\label{sec:analytic}

We use natural logarithms unless we specify a base. For $B>0$ we write $A=O_d(B)$ or $A\ll_d B$ if $|A|\le C_dB$, and $A=o(B)$ or $A\sim B$ if $A/B$ tends to $0$ or $1$, respectively.

\subsection{Characters and prime powers}
With $\varphi(q)=|(\Z/q\Z)^\times|$ counting invertible classes, we set
\[
 q_0=18480,\qquad h=\varphi(q_0)=3840,\qquad
 \Dzero=\{d\text{ prime}:d\equiv9239\pmod{q_0}\}.
\]
A Dirichlet character modulo $q$ is a homomorphism $\psi:(\Z/q\Z)^\times\to\C^\times$, which we extend by zero when $\gcd(n,q)>1$. Every character equals $1$ at the identity, but only the principal character equals $1$ on every invertible class. To isolate the identity modulo $q_0$ we sum all characters,
\begin{equation}\label{eq:chars}
 g_0(n)=h\one_{n\equiv1\ (q_0)}=\sum_{\psi\bmod q_0}\psi(n).
\end{equation}
Here $\one$ denotes the indicator. On each cyclic factor of order $r$ we may map a generator to any $r$th root of unity. At its $k$th power we obtain
\[
 \sum_{j=0}^{r-1} e^{2\pi ijk/r}=r\one_{r\mid k},
\]
and we recover Equation~\eqref{eq:chars} by multiplying over the factors.

For $\Re s>1$ we use unique factorization to write the Dirichlet $L$-series as an Euler product,
\begin{equation}\label{eq:dir-prod}
 L(s,\psi)=\sum_{n\ge1}\frac{\psi(n)}{n^s}
 =\prod_{p\nmid q}\sum_{k\ge0}\frac{\psi(p)^k}{p^{ks}}
 =\prod_{p\nmid q}\left(1-\frac{\psi(p)}{p^s}\right)^{-1}.
\end{equation}
Taking the negative logarithmic derivative term by term, we obtain
\begin{equation}\label{eq:dir-log}
 -\frac{L'}{L}(s,\psi)
 =\sum_{p\nmid q}\sum_{k\ge1}\frac{\psi(p)^k\log p}{p^{ks}}
 =\sum_{n\ge1}\frac{\Lambda(n)\psi(n)}{n^s}.
\end{equation}
For $d\in\Dzero$ we insert $1-\chi_{-d}(n)$ in Equation~\eqref{eq:dir-log} by subtracting the series for the \emph{quadratic twist} $\psi\chi_{-d}$.

\subsection{The remainder and its Mellin transform}
For $d\in\Dzero$ we treat the progression ($g=g_0$) and the unrestricted sum ($g=1$) together by setting
\begin{equation}\label{eq:weighted-sum}
\begin{aligned}
 \lambda_{g,d}(n)&=g(n)\Lambda(n)(1-\chi_{-d}(n)),\qquad
 \Psi_{g,d}(t)=\sum_{n\le t}\lambda_{g,d}(n),\\
 E_{g,d}(t)&=\Psi_{g,d}(t)-t,\qquad
 c_{g,d}=\int_1^\infty E_{g,d}(t)\frac{dt}{t^2},\\
 R_{g,d}(y)&=\sum_{n\le y}\lambda_{g,d}(n)\left(\frac1n-\frac1y\right)-\log y-c_{g,d}.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:center}
The integral for $c_{g,d}$ converges absolutely. For every $A>0$,
\[
 R_{g,d}(y)=-\int_y^\infty E_{g,d}(t)\frac{dt}{t^2}
 =O_{A,d}((\log y)^{-A})\qquad(y\ge2).
\]
\end{lemma}
\begin{proof}
For $\xi$ of fixed modulus $q$ we use the prime number theorem in arithmetic progressions~\cite{mv},
\begin{equation}\label{eq:pnt-char}
 \sum_{n\le t}\Lambda(n)\xi(n)
 =\begin{cases}t&\text{if $\xi$ is principal},\\0&\text{otherwise}\end{cases}
 +O_{B,q}\bigl(t(\log t)^{-B}\bigr)\qquad(B>0).
\end{equation}
By the Chinese remainder theorem we can choose $n\equiv1\pmod{q_0}$ nonsquare modulo $d$ since $\gcd(d,q_0)=1$. Then $(\psi\chi_{-d})(n)=-1$ for every $\psi\bmod q_0$, so we count $t$ only once in Equation~\eqref{eq:pnt-char} for either $g$ and obtain
\[
 E_{g,d}(t)\ll_{B,d}t(\log t)^{-B}.
\]
For $B=A+2$ the integral defining $c_{g,d}$ converges absolutely, so we may write Equation~\eqref{eq:weighted-sum} as
\begin{align*}
 R_{g,d}(y)&=\sum_{n\le y}\lambda_{g,d}(n)\int_n^y\frac{dt}{t^2}-\log y-c_{g,d}\\
 &=\int_1^y\frac{\Psi_{g,d}(t)-t}{t^2}\,dt-c_{g,d}
 =-\int_y^\infty E_{g,d}(t)\frac{dt}{t^2}.
\end{align*}
We bound the tail in absolute value by $O_{A,d}\bigl(\int_y^\infty dt/(t\log^{A+2}t)\bigr)=O_{A,d}((\log y)^{-A})$.
\end{proof}

To recover the powers $n^{-s}$ in Equation~\eqref{eq:dir-log}, we integrate over the cutoff $y$ and form the Mellin transform
\[
 F_d(s)=\int_1^\infty R_{g_0,d}(y)y^{-s}\,dy\qquad(\Re s>1).
\]
\begin{lemma}\label{lem:mellin}
The Mellin transform $F_d$ extends meromorphically to $\Re s>0$, is holomorphic at $1$, and has at most simple poles elsewhere. For $\Re s>0$, $s\ne1$,
\begin{equation}\label{eq:res}
 \operatorname*{Res}_{z=s} F_d(z)=\frac{1}{s(1-s)}\sum_{\psi\bmod q_0}\bigl(n_\psi(s)-n_{\psi\chi_{-d}}(s)\bigr),
\end{equation}
where $n_\xi(s)$ denotes the order of vanishing of $L(s,\xi)$ at $s$, with $n_\xi(s)=0$ if $L(s,\xi)\ne0$.
\end{lemma}
\begin{proof}
For $\Re s>1$,
\[
 \int_n^\infty (n^{-1}-y^{-1})y^{-s}\,dy=\frac{n^{-s}}{s(s-1)}.
\]
By absolute convergence we integrate termwise and use Equations~\eqref{eq:chars} and~\eqref{eq:dir-log} to obtain
\begin{equation}\label{eq:mellin}
 F_d(s)=\frac{1}{s(s-1)}\sum_{\psi\bmod q_0}
 \left(-\frac{L'}{L}(s,\psi)+\frac{L'}{L}(s,\psi\chi_{-d})\right)
 -\frac1{(s-1)^2}-\frac{c_{g_0,d}}{s-1}.
\end{equation}
By meromorphic continuation of the $L$-functions~\cite{mv} we extend Equation~\eqref{eq:mellin} to $\Re s>0$. For $s\ne1$ we obtain Equation~\eqref{eq:res} by reading off the coefficient of $(z-s)^{-1}$ in
\[
 L(z,\xi)=(z-s)^n u(z),\quad u(s)\ne0
 \quad\Longrightarrow\quad
 \frac{L'}{L}(z,\xi)=\frac n{z-s}+\frac{u'(z)}{u(z)},
\]
where $u$ is holomorphic near $s$. At $1$ we exclude a pole by Lemma~\ref{lem:center} with $A=2$,
\[
 \sup_{\sigma>1}|F_d(\sigma)|\le\int_1^\infty |R_{g_0,d}(y)|\frac{dy}{y}<\infty.\qedhere
\]
\end{proof}
We control $R_+=\max(R,0)$ by the upper bound and $(-R)_+$ by the signs of the real residues.
\begin{lemma}[One-sided Landau argument]\label{lem:landau}
Let $R$ be a real, locally integrable function on $[1,\infty)$ whose Mellin transform $F$ converges absolutely for $\Re s>1$. Suppose $F$ extends meromorphically to $\Re s>\beta$ with simple poles and positive residues at all real poles. If
\[
 \int_1^\infty R(y)_+y^{-\sigma}\,dy<\infty\qquad(\sigma>\beta),
\]
then $F$ is holomorphic in $\Re s>\beta$.
\end{lemma}
\begin{proof}
Writing $F_\pm$ for the transforms of $(\pm R)_+$, we have $F=F_+-F_-$. Since $F_+$ is holomorphic on $\Re s>\beta$, we can continue $F_-=F_+-F$ there, with negative residues at all real poles.

Following Landau~\cite{landau}, we set $\sigma_c=\inf\{\sigma:\int_1^\infty(-R(y))_+y^{-\sigma}\,dy<\infty\}$. If $\sigma_c>\beta$ and $F_-$ were holomorphic there, we could choose $s_0>\sigma_c$ so close that the Taylor series for $F_-(s_0-z)$ converges at some $z>s_0-\sigma_c$. By monotone convergence,
\begin{align*}
 F_-(s_0-z)
 &=\sum_{j\ge0}\frac{z^j}{j!}\int_1^\infty(-R(y))_+y^{-s_0}(\log y)^j\,dy\\
 &=\int_1^\infty(-R(y))_+y^{-(s_0-z)}\,dy<\infty\qquad(s_0-z<\sigma_c),
\end{align*}
contrary to the definition of $\sigma_c$.
A simple pole with negative residue would imply $F_-(\sigma)\to-\infty$ as $\sigma\downarrow\sigma_c$, contradicting $F_-(\sigma)\ge0$. Hence $\sigma_c\le\beta$ and $F_+-F_-$ is holomorphic on $\Re s>\beta$.
\end{proof}

\subsection{Avoiding zeros of quadratic twists}
To prevent cancellation at $\rho$ and preserve the real residue signs in Equation~\eqref{eq:res}, we exclude twisted zeros throughout a rectangle containing $\rho$ and $(\beta,1)$.
\begin{lemma}\label{lem:density}
Let $1/2<\beta<1$ and $H>0$. For some $\delta_0=\delta_0(\beta)>0$, the number of primes $d\in\Dzero$, $d\le X$, for which some $L(s,\psi\chi_{-d})$ with $\psi\bmod q_0$ has a zero in
\[
 \beta\le\Re s\le1,\qquad |\Im s|\le H
\]
is $O_{\beta,H,q_0}(X^{1-\delta_0})$.
\end{lemma}
\begin{proof}
For $T\ge1$, $j\in\{0,1\}$ and $|c(n)|\le1$ we set $w_j(t)=t^j e^{-\pi t^2}$ and
\[
 \vartheta_{j,c}(u)=u^{1/2}\sum_{n\ge1}c(n)w_j(nu),\qquad
 J_j(c,T)=\int_{1/T}^\infty (|\vartheta_{j,c}(u)|+|\vartheta_{j,\mu c}(u)|)\frac{du}{u},
\]
where $(\mu c)(n)=\mu(n)c(n)$. The M\"obius function $\mu$ vanishes on multiples of prime squares and equals $(-1)^r$ on products of $r$ distinct primes, with $\mu(1)=1$. Expanding the reciprocal in Equation~\eqref{eq:dir-prod}, we obtain
\[
 \frac1{L(s,\xi)}=\prod_p(1-\xi(p)p^{-s})
 =\sum_{n\ge1}\frac{\mu(n)\xi(n)}{n^s}\qquad(\Re s>1).
\]
Summing $|w_j(nu)|\ll e^{-2nu}$ over $n$, we find
\begin{equation}\label{eq:theta-bound}
 |\vartheta_{j,c}(u)|\ll u^{-1/2}e^{-u}.
\end{equation}
For $|\alpha_n|\le1$ and integers $v\ge1$ we use the Jacobi symbol on the odd part $n_{\rm odd}$ of $n$,
\[
 c_v(n)=\alpha_n\left(\frac{-v}{n_{\rm odd}}\right),\qquad
 \left(\frac{-v}{n_{\rm odd}}\right)=\prod_{p\mid n_{\rm odd}}\left(\frac{-v}{p}\right)^{v_p(n)}.
\]
Here $v_p(n)$ counts factors of $p$ and $(\frac{a}{p})$ equals $0,1,-1$ according as $a$ is zero, a nonzero square or a nonsquare modulo $p$. For $\delta>0$ we prove
\begin{align}
 \sum_{v\le T^2}|\vartheta_{j,c_v}(u)|^2&\ll_\delta T^2u^{-2\delta}\quad(u\ge T^{-1}),\label{eq:theta-ms}\\
 \sum_{v\le T^2}J_j(c_v,T)^2&\ll_\delta T^{2+2\delta}.\label{eq:J-ms}
\end{align}
Expanding the square in Inequality~\eqref{eq:theta-ms}, we sum over $v$ with denominator $b_0=(nm)_{\rm odd}$. For nonsquare $b_0=a_0b_1^2$ with $a_0>1$ squarefree, we insert $\one_{\gcd(v,b_1)=1}=\sum_{k\mid\gcd(v,b_1)}\mu(k)$ and apply the P\'olya--Vinogradov inequality~\cite{mv} modulo $a_0$,
\begin{align*}
 \left|\sum_{v\le V}\left(\frac{-v}{b_0}\right)\right|
 &=\left|\sum_{k\mid b_1}\mu(k)\left(\frac{-k}{a_0}\right)
 \sum_{w\le V/k}\left(\frac{w}{a_0}\right)\right|\\
 &\ll \tau(b_1)\sqrt{a_0}\log(2a_0)\ll_\delta b_0^{1/2+\delta/2}.
\end{align*}
Here $\tau$ counts positive divisors and $\tau(b_1)\ll_\delta b_1^\delta$~\cite{mv}. For square $b_0$ we bound the sum by $T^2$ and use $|w_j(t)|\ll_\delta t^{-s_0}$ with $s_0=1/2+\delta$ to obtain
\[
 \ll_\delta T^2u^{-2\delta}\sum_{(nm)_{\rm odd}\text{ square}}(nm)^{-s_0}
 \le T^2u^{-2\delta}\,O_\delta((1-2^{-s_0})^{-2}\zeta(2s_0)^3).
\]
For the double sum we wrote $n=2^r a b^2$, $m=2^s a c^2$ with $a$ odd and squarefree. For nonsquare $b_0$ we combine the character estimate with $|w_j(t)|\ll_\delta t^{-3/2-\delta}$ to obtain
\[
 \ll_\delta u^{-2-2\delta}\sum_{n,m\ge1}(nm)^{-1-\delta/2}
 \ll_\delta T^2u^{-2\delta}.
\]
Since $u\ge T^{-1}$, we have proved Inequality~\eqref{eq:theta-ms} for $\alpha_n$ and $\mu(n)\alpha_n$. By the triangle inequality in the Euclidean norm over $v$,
\[
 \left(\sum_{v\le T^2}J_j(c_v,T)^2\right)^{1/2}
 \ll_\delta T\int_{1/T}^\infty u^{-\delta}\frac{du}{u}\ll_\delta T^{1+\delta},
\]
proving Inequality~\eqref{eq:J-ms}.

The \emph{conductor} of a character modulo $m$ is the least $q\mid m$ determining its values on integers coprime to $m$, and we call the character \emph{primitive} if $q=m$. For nonprincipal primitive $\xi$ modulo $q\le T^2$ with $\xi(-1)=(-1)^j$ we set
\[
 \Gamma_j(s)=\tfrac12\pi^{-(s+j)/2}\Gamma((s+j)/2),\qquad
 \tau(\xi)=\sum_{a\bmod q}\xi(a)e^{2\pi ia/q}.
\]
Here $\Gamma(z)=\int_0^\infty e^{-t}t^{z-1}\,dt$ for $\Re z>0$. To bound $J_j(\xi,T)$ below at a zero we use
\begin{equation}\label{eq:theta-transform}
 \vartheta_{j,\xi}(u)=\frac{\tau(\xi)}{i^j\sqrt q}\,\vartheta_{j,\bar\xi}(1/(qu)),\qquad
 \Gamma_j(s)L(s,\xi)=\int_0^\infty \vartheta_{j,\xi}(u)u^{s-1/2}\frac{du}{u}.
\end{equation}
With $\widehat w_j(t)=\int_\R w_j(u)e^{-2\pi itu}\,du=(-i)^jw_j(t)$ we apply Poisson summation on each residue class. Using $\sum_{a\bmod q}\xi(a)e^{2\pi iah/q}=\bar\xi(h)\tau(\xi)$ for primitive $\xi$~\cite{mv}, we obtain
\[
 \sum_{a\bmod q}\xi(a)\sum_{k\in\Z}w_j((a+kq)u)=\frac{1}{qu}\sum_{h\in\Z}\widehat w_j(h/(qu))\,\bar\xi(h)\tau(\xi).
\]
We obtain the first identity in Equation~\eqref{eq:theta-transform} by pairing opposite indices, since $\xi$ and $w_j$ have the same parity. For the second we integrate termwise with $t=nu$ for $\Re s>1$, using the first identity and Inequality~\eqref{eq:theta-bound} for exponential decay at both ends. Substituting $u\mapsto1/(qu)$ below $q^{-1/2}\ge1/T$ with $|\tau(\xi)|=\sqrt q$, we obtain
\[
 \int_0^\infty|\vartheta_{j,\xi}(u)|\frac{du}{u}
=2\int_{q^{-1/2}}^\infty|\vartheta_{j,\xi}(u)|\frac{du}{u}\le2J,
\qquad J=J_j(\xi,T).
\]
To estimate the truncation error for $\Gamma_j/L$ at zeros of $L$ we multiply by $\Gamma_j L$ and set
\[
 M_\xi(s)=\int_{1/T}^\infty\vartheta_{j,\mu\xi}(u)u^{s-1/2}\frac{du}{u},\qquad
 Q_\xi(s)=\Gamma_j(s)L(s,\xi)M_\xi(s)-\Gamma_j(s)^2.
\]
By Inequality~\eqref{eq:theta-bound} and Equation~\eqref{eq:theta-transform}, $Q_\xi$ is holomorphic and bounded on $1/2\le\Re s\le2$ for fixed $\xi,T$. On $\Re s=1/2$ we have $|u^{s-1/2}|=1$, so $|Q_\xi(s)|\ll(1+J)^2$, while on $\Re s=2$ we use absolute convergence to write
\[
 \frac{\Gamma_j(s)}{L(s,\xi)}-M_\xi(s)
 =\int_0^{1/T}\vartheta_{j,\mu\xi}(u)u^{s-1/2}\frac{du}{u}=O(T^{-1}).
\]
Thus $|Q_\xi(s)|\ll T^{-1}$ on $\Re s=2$, whereas $Q_\xi(\rho)=-\Gamma_j(\rho)^2\ne0$ at any zero $\rho$ in the rectangle. By Hadamard's three-lines theorem with $t=(\Re\rho-1/2)/(3/2)$,
\[
 0<c_{\beta,H}\le |\Gamma_j(\rho)|^2=|Q_\xi(\rho)|\ll (1+J)^{2(1-t)}T^{-t}.
\]
Hence, for large $T$,
\begin{equation}\label{eq:theta-exception}
 J\gg_{\beta,H}T^{t/(2(1-t))}\ge T^\nu,\qquad
 \nu=\frac{\beta-1/2}{2(2-\beta)}>0.
\end{equation}

For each $\psi\bmod q_0$ we take the primitive $\psi^*$ of conductor $M_0\mid q_0$ agreeing with $\psi$ on integers coprime to $q_0$. Since $\gcd(M_0,d)=1$, the product $\xi=\psi^*\chi_{-d}$ is primitive of conductor $M_0d$. As $d\equiv7\pmod8$, we have $\chi_{-d}(-1)=-1$ and $\chi_{-d}(2)=1$, so by quadratic reciprocity
\[
 \xi(n)=\psi^*(n)\left(\frac{-d}{n_{\rm odd}}\right).
\]
Taking $\alpha_n=\psi^*(n)$, we have $\xi=c_d$ with $j$ independent of $d$. For $T=(q_0X)^{1/2}$ and $\delta=\nu/2$ we deduce from Inequalities~\eqref{eq:J-ms} and~\eqref{eq:theta-exception} that the number of exceptional $d\le X$ is
\[
O_{\beta,H}\left(\frac{T^{2+2\delta}}{T^{2\nu}}\right)=O_{\beta,H,q_0}(X^{1-\nu/2}).
\]
For $\Re s>0$ the finite product in
\[
 L(s,\psi\chi_{-d})=L(s,\xi)\!\!\prod_{\substack{p\mid q_0\\p\nmid M_0}}\!(1-\xi(p)p^{-s})
\]
never vanishes, so we may sum over the $h$ characters and take $\delta_0=\nu/2$.
\end{proof}

\begin{theorem}[Fixed-modulus prime criterion]\label{thm:primecriterion}
Suppose that for every $d\in\Dzero$ and every $\eta>0$ there exists $C_{d,\eta}$ such that
\[
 R_{g_0,d}(x)\le C_{d,\eta}x^{-1/2+\eta}
\]
for all sufficiently large integers $x$. Then RH holds.
\end{theorem}
\begin{proof}
For $x=\lfloor y\rfloor$ we compare the two sums term by term, using $\log y\ge\log x$ and $\Psi_{g_0,d}(y)\ll_{q_0}y$ by the prime number theorem,
\[
 R_{g_0,d}(y)-R_{g_0,d}(x)
 \le (x^{-1}-y^{-1})\sum_{n\le y}\lambda_{g_0,d}(n)\ll_{q_0}x^{-1}.
\]
For $1/2<\beta<1$ we therefore deduce from the hypothesis with $\eta=\beta-1/2$ that
\[
 R_{g_0,d}(y)_+\ll_{d,\beta}y^{\beta-1},\qquad
 \int_1^\infty R_{g_0,d}(y)_+y^{-\sigma}\,dy<\infty\quad(\sigma>\beta).
\]

For $\beta<\Re\rho<1$ we take $H=1+|\Im\rho|$. By the prime number theorem,
\[
 \#\{d\in\Dzero:d\le X\}\sim X/(h\log X),\qquad X^{1-\delta_0}=o(X/\log X).
\]
By Lemma~\ref{lem:density} we can therefore choose $d\in\Dzero$ with no twisted zero in $\beta\le\Re s\le1$, $|\Im s|\le H$.
Thus $n_{\psi\chi_{-d}}(s)=0$ on $(\beta,1)$, so every real pole there has positive residue by Equation~\eqref{eq:res}. For $\Re s\ge1$ we exclude poles by Lemma~\ref{lem:mellin} and the nonvanishing of Dirichlet $L$-functions~\cite{mv}.

By Lemma~\ref{lem:landau}, $F_d$ is holomorphic on $\Re s>\beta$. Since we excluded twisted zeros at $\rho$ as well, we deduce from Equation~\eqref{eq:res} that
\[
 0=\sum_{\psi\bmod q_0}n_\psi(\rho),\qquad n_\psi(\rho)\ge0.
\]
In particular, for the principal character $\psi_0$ we have
\[
 0\ne L(\rho,\psi_0)=\zeta(\rho)\prod_{p\mid q_0}(1-p^{-\rho}).
\]
Since $\beta>1/2$ was arbitrary, we conclude that $\zeta(s)\ne0$ throughout $1/2<\Re s<1$. For $0<\Re s<1/2$ we have $1/2<\Re(1-s)<1$, so $\zeta(1-s)\ne0$. Substituting in the functional equation
\[
 \zeta(s)=2^s\pi^{s-1}\sin\!\left(\frac{\pi s}{2}\right)\Gamma(1-s)\zeta(1-s),
\]
we obtain $\zeta(s)\ne0$ since none of the remaining factors vanishes in this strip.
\end{proof}

\section{The arithmetic datum}\label{sec:data}
For fixed $d\in\Dzero$ and $0<\varepsilon<1/100$ we take $x$ sufficiently large and integral. We choose $\log x_1\sim x^{\varepsilon/6}$ to convert the logarithmic bound in Lemma~\ref{lem:center} into a negative power of $x$.
\subsection{Scales and the CM field}
For the two cutoffs, ranks $n_j$ and auxiliary moduli we set
\begin{align}
 W&=x^{\varepsilon/6}, & x_1&=\lfloor e^W\rfloor,&
 m&=2^{\lceil\log_2\sqrt x\rceil},&r&=3^{\lceil\log_3(x^5)\rceil},\notag\\
 k&=r+1-m,&t_0&=5r,&2^s&=m^{22},&l_0&=3^{\lfloor\log_3s\rfloor+4}.\label{eq:scales}
\end{align}
\begin{equation}\label{eq:ranks}
 n_j=k+j(t_0+1)\quad(0\le j\le m),\qquad\Delta=2r^8.
\end{equation}
\begin{equation}\label{eq:moduli}
 \begin{aligned}
 q_1&=q_0\,3l_0\,2^s,\qquad q_2=(q_0d)^{s+6},\qquad Q=q_2^2,\\
 b&=q_1x_1\left(1+\left\lfloor\frac{e^{W^6}}{q_1x_1}\right\rfloor\right),\qquad a=xb,\qquad L=\log b.
 \end{aligned}
\end{equation}
To index the weights $a/x$ and $a/x_1$ by residue classes, we set
\[
 K=\Q(\sqrt{-d}),\qquad E=K(\zeta_{q_1}),\qquad \zeta_q=e^{2\pi i/q}.
\]
Given an embedding $\tau:E\hookrightarrow\C$ (an injective field map), we take $\bar\tau(z)=\overline{\tau(z)}$. Since $\tau(\sqrt{-d})=\pm i\sqrt d$, we select one embedding per pair $\{\tau,\bar\tau\}$ by taking
\begin{equation}\label{eq:cmtype}
 \Phi=\{\tau:E\hookrightarrow\C:\tau(\sqrt{-d})=i\sqrt d\}.
\end{equation}
Since $\tau(\bar z)=\overline{\tau(z)}$ on both generators, $E^+=E\cap\R$ is totally real, meaning that all its embeddings take real values. As $4\mid q_1$,
\[
 i=\zeta_{q_1}^{q_1/4}\in E,\qquad E=E^+\oplus i E^+,\qquad z=\frac{z+\bar z}{2}+i\,\frac{z-\bar z}{2i}.
\]
Thus $E$ is quadratic over $E^+$ and has no real embeddings. We call $E$ a \emph{CM field} (complex multiplication) and $\Phi$ a \emph{CM type}.
By Lemma~\ref{lem:field} we index $\Phi$ in Equation~\eqref{eq:cmtype} by $t\in(\Z/q_1\Z)^\times$ via $\tau(\zeta_{q_1})=\zeta_{q_1}^{\,t}$ and set
\[
 f=|\Phi|,\qquad A=\{\tau\in\Phi:\tau\equiv1\pmod{q_0}\},\qquad a_\tau=a\one_A(\tau).
\]
For $[F:\Q]=n$ we write $\OO_F$ for the ring of integers, the roots in $F$ of monic polynomials over $\Z$. In a $\Z$-basis $(\omega_j)$ of $\OO_F$ we define the discriminant and root discriminant by
\[
 \operatorname{disc}(F)=\det\bigl(\tau(\omega_j)\bigr)_{\tau,j}^{\,2},
 \qquad \rd(F)=|\operatorname{disc}(F)|^{1/n},
\]
where $\tau$ runs over the embeddings into $\C$. In $p\OO_F=\prod_{\mathfrak p\mid p}\mathfrak p^{e_{\mathfrak p}}$ we say $p$ \emph{ramifies} if a prime ideal occurs more than once, equivalently if $p\mid\operatorname{disc}(F)$, and \emph{splits completely} if there are $n$ distinct factors.

\begin{lemma}\label{lem:field}
The parameters satisfy
\[
 [E:\Q]=2f,\qquad f=3l_0 2^s h,\qquad |A|=f/h,\qquad q_1d\mid q_2,\qquad 1\le\rd(E)\le q_1d.
\]
Every prime dividing $q_1$ splits in $K$.
\end{lemma}
\begin{proof}
Since $\operatorname{disc}(K)=-d$ and $d\nmid q_1$, the prime $d$ ramifies in $K$ but is unramified in $\Q(\zeta_{q_1})$. Hence $K\cap\Q(\zeta_{q_1})=\Q$, and for each invertible $t\bmod q_1$ we have a unique embedding with
\[
 \sqrt{-d}\longmapsto i\sqrt d,\qquad \zeta_{q_1}\longmapsto\zeta_{q_1}^{\,t}.
\]
As $q_1,q_0$ have the same prime divisors, we count $q_1/q_0$ invertible lifts per invertible class modulo $q_0$, whence
\[
 [E:\Q]=2\varphi(q_1)=2f,\qquad |A|=\frac{q_1}{q_0}=3l_0 2^s,\qquad f=h|A|.
\]
For the divisibility $q_1d\mid q_2$ we compute
\[
 v_2(q_1d)=4+s\le4(s+6),\qquad v_3(q_1d)=\lfloor\log_3s\rfloor+6\le s+6.
\]
All other exponents agree in $q_1d$ and $q_0d$, so $q_1d\mid q_2$. To bound $\rd(E)$ we use the quadratic Gauss sum,
\[
 \left(\sum_{a\bmod d}\chi_{-d}(a)\zeta_d^a\right)^2=-d,\qquad
 K\subset\Q(\zeta_d),\qquad E\subset\Q(\zeta_{q_1d}).
\]
By the tower and cyclotomic discriminant formulas we obtain
\[
 1\le\rd(E)\le\rd(\Q(\zeta_{q_1d}))
 =q_1d\prod_{p\mid q_1d}p^{-1/(p-1)}\le q_1d.
\]
Since $-d\equiv1\pmod8$ and $-d\equiv1\pmod p$ for $p=3,5,7,11$, we have $\chi_{-d}(p)=1$ for every $p\mid q_1$, so $p$ splits in $K$.
\end{proof}

\begin{lemma}[Scale inequalities]\label{lem:scalebounds}
For sufficiently large $x$,
\begin{gather*}
 \sqrt x\le m<2\sqrt x,\qquad x^5\le r<3x^5,\qquad 27s<l_0\le81s,\qquad s\le32\log x,\\
 W-1\le\log x_1\le W,\qquad W^6\le L\le W^6+1,\qquad L^{100}\le x,\\
 x^{10^6}\le x_1,\qquad x_1^{10^6}\le b,\qquad (\log x_1)^6\le L,\qquad x^{110}\le b,\\
 x^{11}\le2^s\le f\le q_1\le x^{12},\qquad q_1d\le b,\qquad 100m\le k,\qquad x^5/2\le k\le3x^5,\\
 n_m\le12rm,\qquad m^2t_0x_1\le b,\qquad \log L\longrightarrow\infty.
\end{gather*}
For some fixed $C=C(d,\varepsilon)$, $Q\le W^C$.
\end{lemma}
\begin{proof}
Rounding as in Equation~\eqref{eq:scales}, we bound $m,r,l_0$ and substitute into $2^s=m^{22}$ and $q_1=3q_0l_0 2^s$ to obtain
\[
 s=22\log_2m<22+11\log_2 x,\qquad x^{11}\le2^s<2^{22}x^{11},\qquad q_1=O(x^{11}\log x).
\]
Thus $s\le32\log x$ and $2^s\le f\le q_1\le x^{12}$ by Lemma~\ref{lem:field}. Since $\log(q_1x_1)\le12\log x+W=o(W^6)$,
\[
\tfrac12 e^W\le x_1\le e^W,\qquad e^{W^6}<b\le e^{W^6}+q_1x_1\le2e^{W^6}.
\]
We take logarithms to bound $\log x_1,L$ and compare powers using
\[
 \frac{\log x}{W}\to0,\qquad\frac{W}{W^6}\to0,\qquad
 (\log x_1)^6\le W^6\le L,\qquad L^{100}\le(x^\varepsilon+1)^{100}=o(x).
\]
Finally we substitute the bounds for $m,r$ into Equations~\eqref{eq:scales}--\eqref{eq:moduli} to obtain
\begin{align*}
 100m\le x^5/2&\le k=r+1-m\le3x^5,\qquad n_m=k+m(5r+1)\le12rm,\\
 m^2t_0x_1&=O(x^6 e^W)=o(b),\\
 \log Q&=2(s+6)\log(q_0d)=O_d(\log x)=O_{d,\varepsilon}(\log W).\qedhere
\end{align*}
\end{proof}

\subsection{A sparse set of embeddings}
We change the cutoff from $x_1$ to $x$ on a set $B\subset\Phi$ above $-1\bmod q_0$. For each prime $p$ we write $q_1^{(p)}=q_1/p^{v_p(q_1)}$ and call $B$ \emph{sparse up to $P$} if no $\sigma,\tau,\upsilon\in B$ (possibly equal), prime $p\le P$, signs $\eta,\eta'\in\{1,-1\}$ and integers $0<i<j<l_0$ satisfy
\begin{equation}\label{eq:sparse}
 \tau\sigma^{-1}\equiv\eta p^i,\qquad \upsilon\sigma^{-1}\equiv\eta' p^j\pmod{q_1^{(p)}}.
\end{equation}
For indices $-g^e$ we eliminate odd $p$ from the congruences in Equation~\eqref{eq:sparse} to obtain a weighted average of exponents.
\begin{lemma}[Weighted Behrend construction]\label{lem:behrend}
Let $U,H_0,J_0,o$ be positive integers with $(J_0H_0)^U\le o$. There exists a set $S\subset\{0,\ldots,o-1\}$ of size at least $H_0^U/(UH_0^2)$ such that for all $e_1,e_2,e_3\in S$ and all positive integers $a_0,b_0$ with $a_0+b_0\le J_0$,
\[
 (a_0+b_0)e_2\equiv a_0e_1+b_0e_3\pmod o\quad\Longrightarrow\quad e_1=e_2=e_3.
\]
\end{lemma}
\begin{proof}
On $\{0,\ldots,H_0-1\}^U$ the squared norm takes at most $UH_0^2$ values, so we choose a set $Z_0$ of at least $H_0^U/(UH_0^2)$ points on one sphere and set
\[
 e(z)=\sum_{v=0}^{U-1}z_v(J_0H_0)^v,\qquad S=e(Z_0).
\]
If $J_0H_0=1$ we take $S=\{0\}$, and otherwise we recover $z$ from its digits. As $(a_0+b_0)(H_0-1)<J_0H_0$, we add without carries and both sums are less than $(J_0H_0)^U\le o$. Comparing digits, we obtain
\[
 (a_0+b_0)z_2=a_0z_1+b_0z_3.
\]
Using equality of the three norms, we find
\[
 a_0b_0\|z_1-z_3\|^2=(a_0+b_0)(a_0\|z_1\|^2+b_0\|z_3\|^2)-\|(a_0+b_0)z_2\|^2=0.
\]
Hence $z_1=z_2=z_3$.
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:sparse}
If $(2l_0H_0)^U\le 2^s$ and $2l_0(P+1)<2^s$, some $B\subset\Phi$ is sparse up to $P$, lies in the class $-1$ modulo $q_0$, and satisfies $|B|\ge H_0^U/(UH_0^2)$.
\end{lemma}
\begin{proof}
We take $g=1+3l_0q_0$, so $v_2(g-1)=4$. For odd $j$ the quotient $(g^j-1)/(g-1)$ is odd, while each doubling introduces a factor $g^j+1\equiv2\pmod4$. Thus
\[
 v_2(g^j-1)=4+v_2(j),\qquad\operatorname{ord}_{2^{s+4}}(g)=2^s.
\]
Thus $2^s$ is the least positive exponent giving $1$ modulo $2^{s+4}$. With $S$ from Lemma~\ref{lem:behrend} for $J_0=2l_0$, $o=2^s$, we have
\[
 B=\{-g^e\bmod q_1:e\in S\},\qquad |B|=|S|,\qquad g\equiv1\pmod{q_0}.
\]

If the congruences in Equation~\eqref{eq:sparse} hold with $p=2$, we reduce modulo $3l_0$ and square to obtain $4^i\equiv1\pmod{3l_0}$. Using $(4^i-1)/3\equiv i\pmod3$ and $1+4^i+4^{2i}\equiv3\pmod9$ at successive triplings, we find $v_3(4^i-1)=1+v_3(i)$, so $l_0\mid i$, contrary to $0<i<l_0$.

For odd $p$ we write $(\sigma,\tau,\upsilon)=(-g^{e_1},-g^{e_2},-g^{e_3})$, square the congruences in Equation~\eqref{eq:sparse} and raise to powers $j$ and $i$, respectively, to obtain
\[
 g^{2j(e_2-e_1)}\equiv p^{2ij}\equiv g^{2i(e_3-e_1)}\pmod{2^{s+4}}.
\]
Using the order of $g$, we deduce
\[
2je_2\equiv2(j-i)e_1+2ie_3\pmod{2^s}.
\]
By Lemma~\ref{lem:behrend} with coefficients $2(j-i),2i$ we have $e_1=e_2=e_3$, so $p^{2i}\equiv1\pmod{2^{s+4}}$. Factoring $p^{2i}-1$ by differences of squares, we find
\[
 v_2(p^{2i}-1)=v_2(p-1)+v_2(p+1)+v_2(i).
\]
Since exactly one of $v_2(p-1),v_2(p+1)$ equals one, we obtain the contradiction
\[
 2^{s+4}\le 2(p+1)i<2(P+1)l_0<2^s.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:B}
For sufficiently large $x$, some nonempty $B\subset\Phi$ lies in the class $-1$ modulo $q_0$, is sparse up to $kt_0$, and satisfies $f\le h|B|L$.
\end{proposition}
\begin{proof}
For a fixed integer $U>66/\varepsilon+1$ we have by Lemma~\ref{lem:scalebounds}
\[
 W\le2^s\le W^U,\qquad (2l_0)^U\le W,\qquad 3l_0U2^U\le W^3,\qquad 2l_0(kt_0+1)<2^s.
\]
We choose a power of two $H_0$ with $H_0^U\le2^s/W<(2H_0)^U$, so $1\le H_0\le W$ and $(2l_0H_0)^U\le2^s$. By Lemma~\ref{lem:sparse} we may take $B$ with $|B|\ge H_0^U/(UH_0^2)$, whence
\[
 f/h=3l_0 2^s<3l_0 2^U W H_0^U\le3l_0U2^U WH_0^2|B|\le W^6|B|\le L|B|.\qedhere
\]
\end{proof}
We fix the sparse set $B$ constructed in the proof of Proposition~\ref{prop:B} and assign to each $\tau\in\Phi$ the weight
\begin{equation}\label{eq:kappa}
\kappa_\tau=\begin{cases} b=a/x,&\tau\in B,\\a/x_1,&\tau\notin B.\end{cases}
\end{equation}
Since $q_1x_1\mid b$ and $x<x_1$, the weights are integers and satisfy $a/x_1\le\kappa_\tau\le b$.

\subsection{The three auxiliary primes}
\begin{lemma}\label{lem:prime-window}
For sufficiently large $x$ and every real $V_0\ge W$, some prime $p\equiv1\pmod Q$ satisfies $V_0<\log p\le V_0+1$.
\end{lemma}
\begin{proof}
As $\varphi(Q)\le Q\le W^C\le V_0^C$ by Lemma~\ref{lem:scalebounds}, we may subtract the two Siegel--Walfisz estimates~\cite{mv} to obtain
\[
 \sum_{\substack{e^{V_0}<p\le e^{V_0+1}\\p\equiv1\ (Q)}}\log p
 =\frac{(e-1)e^{V_0}}{\varphi(Q)}+O_C(e^{V_0}V_0^{-2C-2})>0.\qedhere
\]
\end{proof}
\Needspace{8\baselineskip}
\begin{proposition}\label{prop:M}
There are distinct primes $p_0,p_1\in[b^{10},b^{11}]$ with $p_i\equiv1\pmod Q$, and $\pi_M\in\OO_K$ with $\pi_M\bar\pi_M=M=p_0p_1$.
\end{proposition}
\begin{proof}
We count nonzero ideals of $\OO_K$ up to multiplication by $K^\times$, writing $h_K$ for the number of classes. Since $W=o(L)$, we choose $h_K+1$ primes $p\equiv1\pmod Q$ by Lemma~\ref{lem:prime-window}, one in each range
\[
 10L+2jW<\log p\le10L+(2j+1)W\le11L,\qquad 0\le j\le h_K.
\]
Since $q_1d\mid Q\mid p-1$, the polynomial $X^{q_1d}-1$ splits into distinct linear factors modulo $p$, so $p$ splits completely in $\Q(\zeta_{q_1d})$, $E$ and $K$.
Choosing one ideal from each $p\OO_K=\mathfrak p\bar{\mathfrak p}$, we obtain two in the same class, so for some $\alpha\in K^\times$,
\[
 \mathfrak p_0=\alpha\mathfrak p_1,\qquad
 \mathfrak p_0\bar{\mathfrak p}_1=(\alpha p_1)\OO_K.
\]
Taking norms, we obtain $\pi_M\bar\pi_M=p_0p_1$ with $\pi_M=\alpha p_1\in\OO_K$.
\end{proof}
To locate the third prime we set
\begin{equation}\label{eq:Nwindow}
 \bar w=\frac1f\sum_{\tau\in\Phi}\log\kappa_\tau,\qquad
 G=\log\frac{M\rd(E)}{2\pi},\qquad U_N=m\bar w+(m-1)G-\frac{15}{2}L.
\end{equation}
\begin{proposition}\label{prop:N}
There exists a prime $N\equiv1\pmod Q$ such that
\[
 U_N\le\log N\le U_N+\sqrt L,\quad mL\le\log N\le25mL,\quad
 \pi_N\bar\pi_N=N\quad(\pi_N\in\Z[i]\subset\OO_E).
\]
The primes $p_0,p_1,N$ are distinct and split completely in $E$.
\end{proposition}
\begin{proof}
Substituting $1\le\kappa_\tau\le b$, $b^{20}\le M\le b^{22}$ and $1\le\rd(E)\le q_1d\le b$ into Equation~\eqref{eq:Nwindow}, we obtain
\[
 0\le\bar w\le L,\qquad20L-2\le G\le23L,\qquad mL\le U_N\le24mL.
\]
Since $U_N\ge W$, we choose $N\equiv1\pmod Q$ by Lemma~\ref{lem:prime-window} with
\[
 11L<mL\le U_N<\log N\le U_N+1\le U_N+\sqrt L\le25mL.
\]
Thus $N>b^{11}$ and $N$ splits completely in $E$ as in Proposition~\ref{prop:M}. Since $4\mid Q$, we write $N=u_0^2+v_0^2$ by Fermat's two-square theorem and take $\pi_N=u_0+iv_0$.
\end{proof}
At a finite place $\mathfrak p\mid p\OO_E$, we write $v_{\mathfrak p}(\pi)$ for the exponent of the prime ideal $\mathfrak p$ in $\pi\OO_E$. We select the place of valuation $1$ in each pair since
\[
 v_{\mathfrak p}(\pi)+v_{\bar{\mathfrak p}}(\pi)=v_{\mathfrak p}(\pi\bar\pi)=1
 \qquad\bigl((p,\pi)=(p_0,\pi_M),(p_1,\pi_M),(N,\pi_N)\bigr).
\]
Every $\tau\in A$ fixes $K$ and, since $\tau\equiv1\pmod4$, also $i$, so $\tau$ fixes both $\pi_M$ and $\pi_N$.

\subsection{Prime-power gains and the arithmetic remainder}
When $\gcd(n,q_1)=1$ we write $[-n]\in\Phi$ for the residue class of $-n$ modulo $q_1$. For $0\le y\le a$, $\tau\in\Phi$ and $p\nmid q_1$ we set
\begin{align}
 s_p(y,\tau)&=\sum_{e\ge1}\frac{1-\chi_{-d}(p^e)}2\left(\frac{y}{p^e}-\kappa_{[-p^e]\tau}\right)_+,\label{eq:sp}\\
 s_{\rm fin}(y,\tau)&=2\sum_p s_p(y,\tau)\log p.\label{eq:sfin}
\end{align}
We set $s_p=0$ for $p\mid q_1$ since $\chi_{-d}(p)=1$ by Lemma~\ref{lem:field}. As $\kappa_\tau\ge a/x_1$, we may omit all $p^e\ge x_1$ in Equation~\eqref{eq:sp} and define
\begin{align}
 s_{\rm main}&=a\left(\log a-\frac1f\sum_{\tau\in\Phi}\log\kappa_\tau+c_{1,d}\right),\notag\\
 \Rrem&=\sum_{\tau\in A}\bigl(s_{\rm fin}(a,\tau)-s_{\rm main}\bigr),\label{eq:R}\\
 \operatorname{gain}(p)&=m\left(\sum_{\tau\in A}s_p(a,\tau)+k\sum_{\tau\in\Phi}s_p(\kappa_\tau,\tau)\right).\label{eq:gain}
\end{align}

\begin{arithcriterion}[Arithmetic criterion]\label{thm:arithmetic}
Suppose that for each fixed $d\in\Dzero$ and $0<\varepsilon<1/100$, a constant $C_{d,\varepsilon}$ exists such that every sufficiently large integer $x$ admits a datum with $m\Rrem\le C_{d,\varepsilon}faL^4$. Then RH holds.
\end{arithcriterion}
\begin{proof}
For $\gcd(n,q_1)=1$ we multiply $A$ by $[-n]$ to obtain all classes above $-n\bmod q_0$ exactly once. Since $B$ lies above $-1$,
\[
 \sum_{\tau\in A}\one_B([-n]\tau)=|B|\one_{n\equiv1\ (q_0)}=\frac{|B|}{h}g_0(n).
\]
Writing $T_v(n)=(n^{-1}-v^{-1})_+$ for $v>0$, we use Equation~\eqref{eq:kappa} and $a=xb$ to separate the two cutoffs,
\[
 \left(\frac a n-\kappa_{[-n]\tau}\right)_+=aT_{x_1}(n)+a\one_B([-n]\tau)(T_x(n)-T_{x_1}(n)).
\]
We sum over $\tau\in A$ and over $n$ with weight $\lambda_{1,d}(n)$, which vanishes for $\gcd(n,q_1)>1$. By Equations~\eqref{eq:weighted-sum} and~\eqref{eq:kappa},
\begin{align*}
 \sum_{\tau\in A}s_{\rm fin}(a,\tau)
 &=a|A|(\log x_1+c_{1,d}+R_{1,d}(x_1))\\
 &\quad+\frac{a|B|}{h}\bigl(\log x-\log x_1+R_{g_0,d}(x)-R_{g_0,d}(x_1)\bigr),\\
 \sum_{\tau\in\Phi}\log\kappa_\tau&=f(\log a-\log x_1)-|B|(\log x-\log x_1).
\end{align*}
Since $|A|=f/h$, we cancel the logarithms and $c_{1,d}$ by subtracting $|A|s_{\rm main}$. Solving for $R_{g_0,d}(x)$ in Equation~\eqref{eq:R}, we obtain
\begin{equation}\label{eq:Ridentity}
 R_{g_0,d}(x)=\frac{h\Rrem}{a|B|}+R_{g_0,d}(x_1)-\frac{f}{|B|}R_{1,d}(x_1).
\end{equation}
As $\log x_1\ge x^{\varepsilon/12}$ by Lemma~\ref{lem:scalebounds}, we bound both errors at $x_1$ by $x^{-2}$ using Lemma~\ref{lem:center} with exponent $>24/\varepsilon$. By hypothesis and Proposition~\ref{prop:B}, with $m\ge\sqrt x$ and $L\le2x^\varepsilon$,
\begin{align*}
 R_{g_0,d}(x)&\le\frac{C_{d,\varepsilon}h f L^4}{m|B|}+(1+f/|B|)x^{-2}\\
 &\le C_{d,\varepsilon}h^2L^5x^{-1/2}+(1+hL)x^{-2}\le C'_{d,\varepsilon}x^{-1/2+5\varepsilon}.
\end{align*}
For each $\eta>0$ we take $0<\varepsilon<\min(1/100,\eta/5)$, so $R_{g_0,d}(x)\ll_{d,\eta}x^{-1/2+\eta}$ for every $d\in\Dzero$. We conclude by Theorem~\ref{thm:primecriterion}.
\end{proof}

\subsection{The constant term and the norm estimates}
To compare the prime sums with the norms in Inequality~\eqref{eq:short} we use Euler's constant $\gamma_{\rm E}=\lim_{n\to\infty}(\sum_{j=1}^n j^{-1}-\log n)$ and set
\begin{equation}\label{eq:omega}
 C_d=\gamma_{\rm E}-\frac{L'}{L}(1,\chi_{-d}),\qquad
 \Omega=\frac{2\pi e^{C_d}}{\rd(E)},\qquad s_\infty(j)=\log(j!)+j\log(M/\Omega)\quad(j\ge0).
\end{equation}
\begin{lemma}\label{lem:constant}
The constant term in the weighted prime sum for $g=1$ satisfies $c_{1,d}=-1-C_d$.
\end{lemma}
\begin{proof}
For $\Re s>1$ we integrate the sum in $R_{1,d}$ term by term to obtain
\[
 \int_1^\infty R_{1,d}(y)y^{-s}\,dy=\frac{-\zeta'(s)/\zeta(s)+L'(s,\chi_{-d})/L(s,\chi_{-d})}{s(s-1)}-\frac1{(s-1)^2}-\frac{c_{1,d}}{s-1}.
\]
Substituting $s=1+t$ and $\zeta(1+t)=t^{-1}+\gamma_{\rm E}+O(t)$, we expand the right side as
\[
 \bigl(t^{-1}-C_d+O(t)\bigr)\bigl(t^{-1}-1+O(t)\bigr)-t^{-2}-c_{1,d}t^{-1}
 =\frac{-1-C_d-c_{1,d}}t+O(1).
\]
By Lemma~\ref{lem:center} the integral stays bounded as $t\downarrow0$, so $c_{1,d}=-1-C_d$.
\end{proof}

Summing over the embeddings, we set
\begin{align}
 J&=\sum_{\tau\in\Phi}s_\infty(\kappa_\tau),\qquad F_0=\sum_{\tau\in\Phi}s_{\rm fin}(\kappa_\tau,\tau),\qquad \Mmain=mk(J-F_0),\label{eq:mainamount}\\
 c_s&=m(|A|s_\infty(a)+kJ).\label{eq:cs}
\end{align}
\begin{lemma}\label{lem:cancel}
For sufficiently large $x$, $\Mmain\ge0$ and
\[
 \Mmain-m\Rrem+2\sum_p\operatorname{gain}(p)\log p=m|A|s_{\rm main}+mkJ.
\]
\end{lemma}
\begin{proof}
By Equations~\eqref{eq:sp}--\eqref{eq:sfin}, Mertens' estimate~\cite{mv} and $\log x_1=o(L)$, for $y=\kappa_\tau$ we have
\[
 s_{\rm fin}(y,\tau)\le2y\sum_{n\le x_1}\frac{\Lambda(n)}n
 \le 2y(\log x_1+C)\le y(20L-2-C_d)
 \le y\log(M/\Omega)\le s_\infty(y).
\]
Summing over $\tau$, we obtain $J\ge F_0$ and hence $\Mmain\ge0$. Substituting Equations~\eqref{eq:R} and~\eqref{eq:mainamount} into Equation~\eqref{eq:gain}, we find
\begin{align*}
 2\sum_p\operatorname{gain}(p)\log p
 &=m\sum_{\tau\in A}s_{\rm fin}(a,\tau)+mkF_0\\
 &=m\bigl(\Rrem+|A|s_{\rm main}\bigr)+mkJ-\Mmain.\qedhere
\end{align*}
\end{proof}
For the errors in Condition~\eqref{eq:block} and Inequality~\eqref{eq:short}, respectively, we set
\begin{equation}\label{eq:budget}
 u=faL^3,\qquad E_x=faL^4.
\end{equation}
\section{Arithmetic theta correspondence}\label{sec:theta}
For fixed $d\in\Dzero$ and $0<\varepsilon<1/100$ we take the arithmetic datum of Section~\ref{sec:data}. To bound $m\Rrem$ we construct a basis of a complex space $V$ and compare the norms of its theta lifts with the divisibility of their exterior product. We use the reference label $1$ for the complex norm but vary the label $\xi$ with the prime at which we test divisibility.

For a prime $\ell$, let $\C_\ell$ denote the completed algebraic closure of $\Q_\ell$, with valuation ring $\OO_\ell$ and $|\ell|_\ell=\ell^{-1}$. We call a field isomorphism $\iota:\C\to\C_\ell$ a \emph{coefficient orientation} above $\ell$. Since the norm of a complex vector involves both its coordinates and their conjugates, we use the two orientations
\[
 c(z)=\overline z,\qquad \bar\iota=\iota c,\qquad
 |z|_\iota=|\iota(z)|_\ell,\qquad
 v_\iota(z)=-\frac{\log|z|_\iota}{\log\ell}.
\]
On $\Q^\times$ the valuation $v_\iota$ agrees with the usual $\ell$-adic valuation $v_\ell$. All implicit constants in the four theorems are independent of $x$, $\xi$ and $\iota$.

\subsection{Integral realization}
A theta datum consists of a complex space $V$ of dimension $D>0$, a representation $\rho$ of a finite group $H$ on $V$ and injective theta lifts $\Theta_\xi:V\to V_\xi$. We evaluate the terminal forms in $V_\xi$ at the class representatives of Section~\ref{sec:terminal} and denote the evaluation map by $T_\xi$. The composite
\[
 A_\xi=T_\xi\Theta_\xi:V\longrightarrow\C^{r_\xi}
\]
is injective. For a rational positive-definite class metric $G_\xi$ on $\C^{r_\xi}$, we set
\begin{equation}\label{eq:pairing}
 S_\xi(v,w)=(A_\xi v)^*G_\xi A_\xi w.
\end{equation}
Here $*$ denotes conjugate transpose in the class coordinates, and $\norm{z}_{G_\xi}^2=z^*G_\xi z$.

We use the admissible pairs $(\xi,\iota)$ of Section~\ref{sec:direct}, a set invariant under $\iota\mapsto\bar\iota$ and containing $(1,\iota)$ for every $\iota$. To test divisibility in $V$, we pull back the terminal integral module $\Lambda_{\xi,\iota}$ to the full lattice $M_{\xi,\iota}=\Theta_\xi^{-1}\Lambda_{\xi,\iota}$ over $\iota^{-1}\OO_\ell$. An integral theta realization has algebraic terminal gauges as in Proposition~\ref{prop:gauge} and satisfies
\begin{equation}\label{eq:paired}
 S_\xi(M_{\xi,\bar\iota},M_{\xi,\iota})\subseteq\iota^{-1}\OO_\ell,
 \qquad \rho(h)M_{\xi,\iota}=M_{\xi,\iota}\quad(h\in H).
\end{equation}
To estimate the complex norms of translates by $H$, we require invariance under every automorphism of $\C$:
\begin{equation}\label{eq:covariance}
 \norm{\sigma(A_1\rho(h)v)}_{G_1}=\norm{\sigma(A_1v)}_{G_1}
 \qquad(h\in H,\ v\in V,\ \sigma\in\Aut(\C)).
\end{equation}

\begin{theoremframe}
\begin{producer}[Integral theta realization]\label{thm:A}
Every arithmetic datum of Section~\ref{sec:data} admits an integral theta realization.
\end{producer}
\end{theoremframe}
\noindent\textit{Proof.} See Section~\ref{sec:proofA}.

\subsection{Bessel systems}
To construct independent vectors of small reference norm, we take translates of a linearly independent list $Y=(y_1,\ldots,y_n)$ in $V$. We equip $V$ with an $H$-invariant Hilbert structure and choose a positive contraction $0\le Q_F\le I$ with image in $F=\operatorname{span}_\C Y$. The list, Hilbert structure, contraction and an integer $d_X>0$ constitute a Bessel system. With adjoints in the Bessel Hilbert structure, we average over $H$ to obtain
\[
 S=\frac1{|H|}\sum_{h\in H}\rho(h)Q_F\rho(h)^*.
\]
We call the Bessel system short if
\begin{equation}\label{eq:short}
 \log\norm{\sigma(A_1y_i)}_{G_1}^2\le\Mmain-m\Rrem+E_x
 \qquad(1\le i\le n,\ \sigma\in\Aut(\C)).
\end{equation}

For divisibility we choose, at each orientation $\iota$ above $\ell$, a matrix $C_\iota\in M_n(\iota^{-1}\OO_\ell)$ with $\det C_\iota\ne0$ such that
\begin{equation}\label{eq:block}
 YC_\iota\subseteq M_{\xi,\iota},\qquad v_\iota(\det C_\iota)\le a_\ell,
 \qquad\sum_\ell a_\ell\log\ell\le d_Xu,
\end{equation}
for every admissible label $\xi$, where $a_\ell\ge0$ depends only on $\ell$ and the arithmetic datum. Here $YC_\iota\subseteq M_{\xi,\iota}$ means columnwise inclusion. For individual translates we use an integer $c_*>0$ satisfying
\begin{equation}\label{eq:scalar}
 c_*\rho(h)y_i\in M_{\xi,\iota},\qquad
 \log c_*\ll m^2faL+b
\end{equation}
for every $h,i$ and every admissible pair $(\xi,\iota)$.

\begin{theoremframe}
\begin{producer}[Arithmetic Bessel generation]\label{thm:B}
The realization in Theorem~\ref{thm:A} can be chosen to admit a short Bessel system satisfying Conditions~\eqref{eq:block} and~\eqref{eq:scalar} with moments
\begin{equation}\label{eq:moments}
 \tr S\ge\alpha d_X,\qquad \tr(S^2)\le(1+\beta)\frac{d_X^2}{D},
 \qquad 1-\alpha,\ \beta=O(b^{-5/2}),
\end{equation}
where $0<\alpha\le1$ and $\beta\ge0$.
\end{producer}
\end{theoremframe}
\noindent\textit{Proof.} See Section~\ref{B:main}.

\subsection{Quotient frames}
The translates of the Bessel vectors span the subspace
\begin{equation}\label{eq:orbit}
 U=\C[H]F,\qquad s_U=\dim(V/U).
\end{equation}
In Section~\ref{sec:orbit} we use Inequality~\eqref{eq:moments} to show that $s_U/D$ tends to zero. To complete a basis of $U$ we choose fixed vectors $z_1,\ldots,z_{s_U}\in V$ whose classes form a basis of $V/U$. Together with nonzero scalars $\gamma_i(\xi)$ satisfying $\gamma_i(1)=1$, the vectors constitute a quotient frame. With $\pi:V\to V/U$ we call the frame integral if
\begin{equation}\label{eq:extcarry}
 \pi(\gamma_i(\xi)z_i)\in\pi(M_{\xi,\iota})
 \qquad\text{for every admissible pair }(\xi,\iota),
\end{equation}
and the product of the multipliers and their conjugates satisfies
\begin{equation}\label{eq:gamma}
 \Gamma(\xi)=\prod_{i=1}^{s_U}\gamma_i(\xi)c(\gamma_i(\xi))
 \in\Qbar^\times.
\end{equation}
We need integrality only in the quotient because adding a vector of $U$ to a lift does not change the exterior product of the completed basis.

\begin{theoremframe}
\begin{producer}[Sparse arithmetic completion]\label{thm:C}
The Bessel system in Theorem~\ref{thm:B} admits an integral quotient frame with
\begin{equation}\label{eq:extarch}
 \sum_{i=1}^{s_U}\log\norm{\sigma(A_1z_i)}_{G_1}^2
 \ll_{d,\varepsilon}s_Ux^Cb^2
 \qquad(\sigma\in\Aut(\C))
\end{equation}
for a fixed absolute constant $C>0$.
\end{producer}
\end{theoremframe}
\noindent\textit{Proof.} See Section~\ref{sec:completion}.

\subsection{Signed heights}
We compare the reference pairing with the pairing at label $\xi$ by the ratio
\begin{equation}\label{eq:ratio}
 Y_\xi^{\mathrm{mix}}=\frac{\det S_1}{\det S_\xi}.
\end{equation}
A change of basis by a matrix $B$ multiplies both determinants by $|\det B|^2$. For the product formula we choose $H_0\in\Qbar^\times$, $\beta_\infty\in\mathbb R$ and $h_\ell,g_\ell\ge0$ depending only on $\ell$ for the fixed datum. These quantities constitute a signed certificate if
\begin{equation}\label{eq:multiplierarch}
 |\sigma H_0|\le e^{\beta_\infty}\qquad(\sigma\in\Aut(\C)).
\end{equation}
For each orientation $\iota$ above $\ell$ we need a single admissible label $\xi_\iota$, regular in the sense of Section~\ref{sec:regular}, such that
\begin{equation}\label{eq:cert}
 \left|H_0Y_{\xi_\iota}^{\mathrm{mix}}\right|_\iota\le\ell^{h_\ell},
 \qquad |\Gamma(\xi_\iota)^{-1}|_\iota\le\ell^{g_\ell}.
\end{equation}
A regular certificate admits such a label at every orientation. We choose $\xi_\iota$ after fixing the realization, Bessel system, quotient frame and certificate, with admissibility at both $\iota$ and $\bar\iota$.

\begin{theoremframe}
\begin{producer}[Signed theta height]\label{thm:D}
The integral realization, Bessel system and quotient frame of Theorems~\ref{thm:A}--\ref{thm:C} admit a regular signed certificate with
\begin{equation}\label{eq:signed}
 \beta_\infty+\sum_\ell h_\ell\log\ell\le D(E_x+b-\Mmain),
 \qquad \sum_\ell g_\ell\log\ell\le 2s_U b.
\end{equation}
\end{producer}
\end{theoremframe}
\noindent\textit{Proof.} See Sections~\ref{sec:proofD-start}--\ref{sec:last} and Theorem~\ref{d02:dar:final}.

\section{Economical orbit generation}\label{sec:orbit}
To limit the cost in Condition~\eqref{eq:block}, we span most of $U$ with a few translates of the list $Y$ and then complete the basis with individual translates. In the Hilbert structure of the Bessel system, $H$ acts unitarily and the Hilbert--Schmidt norm satisfies $\norm T_{\HS}^2=\tr(T^*T)$. With $\alpha,\beta$ from Inequality~\eqref{eq:moments} we set
\[
 e_0=\beta+2(1-\alpha),\qquad
 \lambda=1-\frac{\alpha^2}{1+\beta}\le e_0,
\]
so $e_0,\lambda=O(b^{-5/2})$.

\begin{lemma}\label{lem:orbitdefect}
We have $s_U\le\lambda D$. If $W\subseteq V$ has codimension $\tau D$, there exists $h\in H$ such that
\begin{equation}\label{eq:rankgain}
 \dim(W+\rho(h)F)-\dim W\ge d_X(\tau-\sqrt{e_0\tau}).
\end{equation}
\end{lemma}
\begin{proof}
Since $\im S\subseteq U$, we apply Cauchy--Schwarz to the nonzero eigenvalues of $S$ and use Inequality~\eqref{eq:moments} to obtain
\[
 \alpha^2d_X^2\le(\tr S)^2\le (D-s_U)\tr(S^2)
 \le(D-s_U)(1+\beta)d_X^2/D.
\]
It follows that $s_U\le\lambda D$. From Inequality~\eqref{eq:moments} we also obtain
\begin{align}
 \norm{S-(d_X/D)I}_{\HS}^2
 &=\tr(S^2)-2(d_X/D)\tr S+d_X^2/D\notag\\
 &\le e_0d_X^2/D.\label{eq:isotropy}
\end{align}
For the orthogonal projection $P$ onto $W^\perp$, we have $\tr P=\tau D$ and $\norm P_{\HS}=\sqrt{\tau D}$. By Cauchy--Schwarz and Inequality~\eqref{eq:isotropy},
\[
 \tr(PS)\ge \tau d_X-\norm P_{\HS}\norm{S-(d_X/D)I}_{\HS}
 \ge d_X(\tau-\sqrt{e_0\tau}).
\]
The positive contraction $P\rho(h)Q_F\rho(h)^*P$ has image in $P\rho(h)F$, so its trace is at most $\dim P\rho(h)F$. Averaging the traces over $H$, we obtain
\[
 \max_{h\in H}\dim P\rho(h)F\ge\frac1{|H|}\sum_{h\in H}\tr(P\rho(h)Q_F\rho(h)^*P)=\tr(PS).
\]
Since $\dim P\rho(h)F=\dim(W+\rho(h)F)-\dim W$, we obtain Inequality~\eqref{eq:rankgain}.
\end{proof}

\begin{lemma}\label{lem:cover}
There exist $q$ translated blocks of $Y$ whose span $W$ satisfies
\begin{equation}\label{eq:cover}
 q\le\left\lceil\frac{4D}{d_X}\log x\right\rceil,
 \qquad D-\dim W\le x^{-2}D.
\end{equation}
A basis of $W$ consisting of columns of the $q$ translated blocks extends to a basis of $U$ by adjoining $t=\dim U-\dim W$ individual Bessel translates. In particular $t\le x^{-2}D$.
\end{lemma}
\begin{proof}
For large $x$, $4e_0\le x^{-2}$ and $\alpha d_X\le\tr S=\tr Q_F\le D$. Starting with $W_0=0$, we take $W_j=W_{j-1}+\rho(h_j)F$ while $\tau=\codim W_{j-1}/D\ge x^{-2}$. By Lemma~\ref{lem:orbitdefect} we can choose $h_j$ so that the rank increment is at least $d_X\tau/2$. Iterating the codimension bound, we obtain
\[
 \codim W_j\le D\left(1-\frac{d_X}{2D}\right)^j\le De^{-jd_X/(2D)}
\]
until $\codim W_j\le x^{-2}D$. Thus $q$ satisfies Inequality~\eqref{eq:cover}. The translates span $U$, so we can extend the basis of $W$ with $t=\dim U-\dim W\le D-\dim W$ individual translates.
\end{proof}

We take the basis $w_1,\ldots,w_{D-s_U}$ of $U$ from Lemma~\ref{lem:cover} and complete it with the vectors $z_1,\ldots,z_{s_U}$ of Theorem~\ref{thm:C}. We form the basis and exterior product
\begin{equation}\label{eq:fullbasis}
 \mathbf v=(w_1,\ldots,w_{D-s_U},z_1,\ldots,z_{s_U}),
 \qquad \omega=\bigwedge_{i=1}^{D}v_i\ne0.
\end{equation}
By Equation~\eqref{eq:covariance} each $w_i$ satisfies Inequality~\eqref{eq:short}. We keep the same basis for every label $\xi$ and every coefficient orientation $\iota$.

\section{Exterior products and arithmetic descent}\label{sec:exterior}
To bound the divisibility of $\omega$ in Equation~\eqref{eq:fullbasis}, we clear the selected wedges of the translated blocks and the quotient frame separately. For the next two lemmas, let $R$ be a valuation ring with fraction field $K$ and $M$ an $R$-submodule of a finite-dimensional $K$-space $V_K$. We view $\bigwedge^j M$ in $\bigwedge^j V_K$.

\begin{lemma}[Block carrying]\label{lem:block}
Let $Y$ be a list of $n$ columns in $V_K$. If $C\in M_n(R)$, $\det C\ne0$ and $YC\subseteq M$, then for every selected sublist $Y_I$,
\[
 (\det C)\bigwedge_{i\in I}y_i\in\bigwedge^{|I|} M.
\]
\end{lemma}
\begin{proof}
We expand the selected wedge using $Y=(YC)C^{-1}$. For each $J$ with $|J|=|I|$, Jacobi's identity for complementary minors gives
\[
 (\det C)\det((C^{-1})_{J,I})=\pm\det(C_{I^c,J^c})\in R.
\]
Hence the cleared wedge is an $R$-linear combination of wedges of columns of $YC$, all in $\bigwedge^{|I|}M$.
\end{proof}

\begin{lemma}[Quotient carrying]\label{lem:quotient}
Let $w_1,\ldots,w_r$ be a basis of $U_K\subseteq V_K$ and $\omega_U=\bigwedge_{j=1}^r w_j$. Suppose $a\omega_U\in\bigwedge^r M$ for a scalar $a\in K$. Let $\pi:V_K\to V_K/U_K$ and let $Z=(z_1,\ldots,z_s)$ complete the basis. If $B\in\operatorname{GL}_s(K)$ satisfies $\pi(ZB)\subseteq\pi(M)$, then
\begin{equation}\label{eq:quotientwedge}
 a\det B\,\omega_U\wedge z_1\wedge\cdots\wedge z_s\in\bigwedge^{r+s}M.
\end{equation}
\end{lemma}
\begin{proof}
For each column of $ZB$ we use $\pi(ZB)\subseteq\pi(M)$ to write $(ZB)_i=m_i+u_i$ with $m_i\in M$ and $u_i\in U_K$. Since $\omega_U\wedge u_i=0$, we obtain
\[
 a\det B\,\omega_U\wedge z_1\wedge\cdots\wedge z_s
 =(a\omega_U)\wedge m_1\wedge\cdots\wedge m_s\in\bigwedge^{r+s}M.
\]
\end{proof}

For the basis $\mathbf v$ in Equation~\eqref{eq:fullbasis} we set
\[
 P(\xi)=\det\bigl(S_\xi(v_i,v_j)\bigr)_{1\le i,j\le D}.
\]
Since $A_\xi$ is injective and $G_\xi$ is positive definite, the Gram determinant $P(\xi)$ is positive. By Equation~\eqref{eq:ratio},
\begin{equation}\label{eq:exactratio}
 P(1)=Y_\xi^{\mathrm{mix}}P(\xi).
\end{equation}
We bound $P(\xi)$ by integrality and $P(1)$ by the complex norms.

\begin{lemma}[Finite-place bound]\label{lem:finite}
For every admissible pair $(\xi,\iota)$ above $\ell$,
\begin{equation}\label{eq:finite}
 |P(\xi)|_\iota\le
 \ell^{2qa_\ell+2t v_\ell(c_*)}|\Gamma(\xi)^{-1}|_\iota.
\end{equation}
\end{lemma}
\begin{proof}
For each $\jmath\in\{\iota,\bar\iota\}$, we set $a_\jmath=(\det C_\jmath)^q c_*^t$. By Conditions~\eqref{eq:paired} and~\eqref{eq:block}, every column of $\rho(h)YC_\jmath$ belongs to $M_{\xi,\jmath}$. By Lemma~\ref{lem:block} we clear each selected block wedge with one factor of $\det C_\jmath$ and by Condition~\eqref{eq:scalar} the $t$ individual translates with $c_*^t$. Thus
\[
 a_\jmath\bigwedge_{i=1}^{D-s_U}w_i\in\bigwedge^{D-s_U}M_{\xi,\jmath},
 \qquad |a_\jmath|_\jmath^{-1}\le\ell^{qa_\ell+t v_\ell(c_*)}.
\]
For the quotient vectors we take $B=\operatorname{diag}(\gamma_1(\xi),\ldots,\gamma_{s_U}(\xi))$ and $\gamma(\xi)=\det B=\prod_{i=1}^{s_U}\gamma_i(\xi)$. By Condition~\eqref{eq:extcarry} and Lemma~\ref{lem:quotient}, $a_\jmath\gamma(\xi)\omega\in\bigwedge^D M_{\xi,\jmath}$. The exterior pairing of $\omega$ with itself equals $P(\xi)$, so by Condition~\eqref{eq:paired} and Equation~\eqref{eq:gamma},
\[
 |c(a_{\bar\iota})a_\iota\Gamma(\xi)P(\xi)|_\iota\le1.
\]
Using $|c(a_{\bar\iota})|_\iota=|a_{\bar\iota}|_{\bar\iota}$ and the bounds for $|a_\jmath|_\jmath^{-1}$, we obtain Inequality~\eqref{eq:finite}.
\end{proof}

\begin{lemma}[Reference determinant]\label{lem:arch}
The determinant $P(1)$ belongs to $\Qbar^\times$, and for every $\sigma\in\Aut(\C)$,
\begin{equation}\label{eq:arch}
 \log|\sigma P(1)|\le (D-s_U)(\Mmain-m\Rrem+E_x)
 +O_{d,\varepsilon}(s_U x^C b^2).
\end{equation}
\end{lemma}
\begin{proof}
Writing $B=A_1\mathbf v$ for the matrix with columns $A_1v_i$, we have $P(1)=\det(B^*G_1B)$. Since $G_1$ has rational entries, for any $\sigma\in\Aut(\C)$ we obtain $\sigma P(1)=\det((c\sigma c)(B)^*G_1\sigma(B))$. By Cauchy--Schwarz on the exterior power and Hadamard's inequality for each Gram determinant,
\[
 |\sigma P(1)|\le
 \prod_{i=1}^D\norm{(c\sigma c)(A_1v_i)}_{G_1}
                \norm{\sigma(A_1v_i)}_{G_1}.
\]
Since $c\sigma c$ is also an automorphism of $\C$, we can bound the factors for the $w_j$ using Inequality~\eqref{eq:short} and Equation~\eqref{eq:covariance} and the factors for the $z_j$ using Inequality~\eqref{eq:extarch}. Taking logarithms, we obtain Inequality~\eqref{eq:arch}.

If $P(1)$ were transcendental, we could extend the isomorphism $\Q(P(1))\to\Q(NP(1))$ taking $P(1)$ to $NP(1)$ to an automorphism $\sigma_N$ of $\C$ for each integer $N\ge1$. Inequality~\eqref{eq:arch} bounds $|\sigma_NP(1)|$ independently of $N$, contradicting $P(1)>0$. Thus $P(1)\in\Qbar^\times$.
\end{proof}

\section{The signed determinant and the Riemann hypothesis}\label{sec:final}
In the product formula for $H_0P(1)$ we use Equation~\eqref{eq:exactratio} to choose the label separately at each finite place. At infinity the Bessel norm estimate contributes $(D-s_U)\Mmain$, and over all places the signed certificate contributes $-D\Mmain$. Since $\Mmain\ge0$ by Lemma~\ref{lem:cancel}, the remaining term $-s_U\Mmain$ is nonpositive.

\begin{theorem}[Determinant estimate]\label{thm:estimate}
For each fixed $d\in\Dzero$ and $0<\varepsilon<1/100$, the arithmetic datum of Section~\ref{sec:data} satisfies
\[
 m\Rrem\le (2+o(1))faL^4\qquad(x\to\infty).
\]
\end{theorem}
\begin{proof}
We use the realization, Bessel system and quotient frame of Theorems~\ref{thm:A}--\ref{thm:C}. Theorem~\ref{d02:dar:final} gives the signed certificate of Theorem~\ref{thm:D} for these same choices. By Lemma~\ref{lem:arch}, $H_0P(1)\in\Qbar^\times$, so $K_{\mathrm{coef}}=\Q(H_0P(1))$ is a number field. For each finite place $v$ of $K_{\mathrm{coef}}$ above $\ell$ we extend an embedding inducing $v$ to a coefficient orientation $\iota_v:\C\to\C_\ell$. We take the regular label $\xi_{\iota_v}$ of Theorem~\ref{thm:D}, which satisfies both bounds in Inequality~\eqref{eq:cert}. Using Equation~\eqref{eq:exactratio} and Inequalities~\eqref{eq:cert} and~\eqref{eq:finite}, we obtain
\begin{align}
 |H_0P(1)|_v
 &=\left|H_0Y_{\xi_{\iota_v}}^{\mathrm{mix}}P(\xi_{\iota_v})\right|_{\iota_v}\notag\\
 &\le \ell^{h_\ell+2qa_\ell+2t v_\ell(c_*)+g_\ell}.\label{eq:globalfinite}
\end{align}

We normalize the absolute values to extend the usual rational absolute values and take weights $\mu_v=[(K_{\mathrm{coef}})_v:\Q_v]/[K_{\mathrm{coef}}:\Q]$, with $\Q_v=\Q_\ell$ for $v\mid\ell$ and $\Q_v=\R$ at infinity. The weights above each rational place sum to one, and by the product formula,
\[
 0=\sum_v\mu_v\log|H_0P(1)|_v.
\]
At infinity we use Inequalities~\eqref{eq:arch} and~\eqref{eq:multiplierarch} and at each finite place we use Inequality~\eqref{eq:globalfinite}, giving
\begin{align*}
 0\le{}&(D-s_U)(\Mmain-m\Rrem+E_x)+\beta_\infty\\
 &+\sum_\ell(h_\ell+2qa_\ell+2t v_\ell(c_*)+g_\ell)\log\ell
 +O_{d,\varepsilon}(s_Ux^Cb^2).
\end{align*}
By Condition~\eqref{eq:block} the sum for the block multipliers is at most $2qd_Xu$, and $\sum_\ell v_\ell(c_*)\log\ell=\log c_*$. Combining the terms in $\Mmain$ using Inequality~\eqref{eq:signed} and including $2s_U b$ in $O(s_Ux^Cb^2)$, we obtain
\begin{equation}\label{eq:mainbound}
 \begin{aligned}
 (D-s_U)m\Rrem\le{}&(D-s_U)E_x+D(E_x+b)-s_U\Mmain\\
 &+2qd_Xu+2t\log c_*+O(s_Ux^Cb^2).
 \end{aligned}
\end{equation}
By Lemmas~\ref{lem:orbitdefect} and~\ref{lem:cover} we have $s_U/D=O(b^{-5/2})$, $q\ll (D/d_X)\log x$ and $t/D\le x^{-2}$, since $\alpha d_X\le D$. To compare the errors with $DE_x$, we use Condition~\eqref{eq:scalar}, Equation~\eqref{eq:budget} and Lemma~\ref{lem:scalebounds} to obtain
\begin{align*}
 \frac{qd_Xu}{DE_x}&\ll\frac{\log x}{L}=o(1),
 &\frac{t\log c_*}{DE_x}&\ll\frac{1}{xL^3}+\frac{1}{fx^3L^4}=o(1),\\
 \frac{s_Ux^Cb^2}{DE_x}&\ll\frac{x^Cb^{-1/2}}{E_x}=o(1),
 &\frac{b}{E_x}&=o(1).
\end{align*}
Since $\Mmain\ge0$ by Lemma~\ref{lem:cancel}, Inequality~\eqref{eq:mainbound} reduces to
\[
 (D-s_U)m\Rrem\le (D-s_U)E_x+DE_x+o(DE_x).
\]
Dividing by $D-s_U\sim D$, we obtain $m\Rrem\le(2+o(1))E_x$.
\end{proof}

\begin{theorem}[Riemann hypothesis]\label{thm:rh}
Every zero $\rho$ of $\zeta(s)$ with $0<\Re\rho<1$ satisfies $\Re\rho=1/2$.
\end{theorem}
\begin{proof}
Fix $d\in\Dzero$ and $0<\varepsilon<1/100$. For every sufficiently large integer $x$, Section~\ref{sec:data} gives an arithmetic datum for which Theorem~\ref{thm:estimate} yields $m\Rrem\le 3faL^4$. Theorem~\ref{thm:arithmetic} now applies with $C_{d,\varepsilon}=3$.
\end{proof}
\endgroup

\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\jot}{4pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\clearpage
\phantomsection\addcontentsline{toc}{part}{Part 2\texorpdfstring{\quad}{ }Integral theta realization}
\section{The good source}\label{sec:good}
We take the datum of Section~\ref{sec:data}, set $F=E^+$ and denote the prime of Proposition~\ref{prop:N} by $N_{\rm lev}$. The lower ranks satisfy
\[
 [F:\Q]=f,\qquad n_j^-=r+jt_0,\qquad n_j^--n_j=m-1-j.
\]
In the terminal model $N=n_m^-$ denotes the rank. For $i=0,1$, the set $S_i$ consists of the places over $p_i$ selected by $\pi_M$, and we set
\[
 H=\prod_{i=0}^1\prod_{w\in S_i}\GL_r(k_w),\qquad h_E=|\mu(E)|.
\]
A squarefree degree-$r$ Green label is \emph{allowed} if its roots have orders not dividing $q_2$, and \emph{primitive} if it is the minimal polynomial of a generator of $k_{w,r}^{\times}$, where $[k_{w,r}:k_w]=r$. We sum the central idempotents for allowed tuples on $S_i$ with a primitive component and denote the resulting projector by $e_i$. For the source automorphic space $\mathcal P$ of the selected real line and principal level, we set
\begin{equation}\label{eq:source}
 V=e_0e_1\mathcal P,\qquad D=\dim_{\C}V.
\end{equation}
We denote $e_0e_1$ by $e_{\rm good}$ and the retained irreducible labels of $H$ by $\mathscr G$. For their characters $\chi_\lambda$ and degrees $d_\lambda$, character orthogonality gives
\begin{equation}\label{EB:projector}
 |H|e_{\rm good}=\sum_{t\in H}b(t)\rho(t),\qquad
 b(t)=\sum_{\lambda\in\mathscr G}d_\lambda\chi_\lambda(t^{-1}),\qquad
 \sum_t|\sigma b(t)|\le |H|^{3/2}.
\end{equation}
Each $b(t)$ is an algebraic integer. Since $\sigma$ permutes the irreducible characters,
\[
 \sum_t|\sigma b(t)|^2=|H|\sum_{\lambda\in\sigma\mathscr G}d_\lambda^2\le |H|^2.
\]
Cauchy--Schwarz gives the last inequality in Equation~\eqref{EB:projector}. In an integral representation the sum preserves the lattice, and when each $\rho(t)$ preserves the conjugate norm, the conjugate operator norm of the sum is at most $|H|^{3/2}$.
The stage weights and rank-$r$ parameter are
\begin{equation}\label{eq:params}
 w_{j,\tau}=\kappa_\tau+(j+\tfrac12)\Delta,\qquad
 \varsigma_{a,\tau}=\begin{cases}
 k/2-1-a&0\le a<k-1,\\
 -\kappa_\tau-(a+2-k)\Delta&k-1\le a<r.
 \end{cases}
\end{equation}
The signs are positive on the stem and alternate on the last $m$ entries. The definite member has the same parameters and all positive signs. For a signed rank-$r$ member $J$, write $V_J$ for the corresponding good space with one highest line in the lowest compact type.
\begin{lemma}\label{lem:monomial}
The maximal integral stabilizer of the identity class of the standard definite rank-$r$ space is $\Gamma=\mu(E)^r\rtimes\mathfrak S_r$.
\end{lemma}
\begin{proof}
For $z\in\OO_E^r$ with $z^*z=1$, the arithmetic--geometric mean inequality gives
\begin{align*}
 f&=\sum_{j=1}^r\sum_{\tau\in\Phi}|\tau(z_j)|^2,\\
 \sum_{\tau\in\Phi}|\tau(z_j)|^2
 &\ge f\left(\prod_{\tau\in\Phi}|\tau(z_j)|^2\right)^{1/f}
 =f|N_{E/\Q}(z_j)|^{1/f}\ge f\qquad(z_j\ne0).
\end{align*}
Hence $z=\zeta e_a$ with $\zeta\in\OO_E$ and $|\tau(\zeta)|=1$ at every embedding. Kronecker's theorem gives $\zeta\in\mu(E)$. For an integral unitary matrix with columns $z_i=\zeta_i e_{a_i}$,
\[
 \delta_{ij}=z_i^*z_j=\bar\zeta_i\zeta_j\delta_{a_i,a_j},
 \qquad \{a_1,\ldots,a_r\}=\{1,\ldots,r\}.
\]
Conversely every $\operatorname{diag}(\zeta_1,\ldots,\zeta_r)P$, with $P$ a permutation matrix and $\zeta_i\in\mu(E)$, preserves $\OO_E^r$ and the form.
\end{proof}

\begin{lemma}\label{A:lem:finite}
Let $U_\infty$ denote the prescribed definite real representation. For sufficiently large $x$, the identity-class fiber of the definite source contains an allowed $H$-type with a primitive component in each $S_i$.
\end{lemma}
\begin{proof}
Since $|S_0|=|S_1|=f>1$, we choose primitive Green cuspidal representations at all factors except one spare factor $w_*$ of cardinality $q$. At $w_*$ we take a regular principal series with distinct characters $\chi_1,\ldots,\chi_r$ of orders not dividing $q_2$. If $\omega_\infty$ and $\omega_w$ denote the scalar characters already chosen, the last restriction must be
\[
 \chi_r|_{\mu(E)}=\beta,
 \qquad
 \beta=\left(\omega_\infty\prod_{w\ne w_*}\omega_w
                     \prod_{a<r}\chi_a|_{\mu(E)}\right)^{-1}.
\]
For $X_\beta=\{\chi\in\widehat{k_{w_*}^\times}:\chi|_{\mu(E)}=\beta\}$,
\[
 |X_\beta|=\frac{q-1}{h_E},\qquad
 \#\{\chi:\chi^{q_2}=1\}=q_2,
 \qquad
 |X_\beta\setminus(\{\chi:\chi^{q_2}=1\}\cup\{\chi_a:a<r\})|
 \ge\frac{q-1}{h_E}-q_2-r+1.
\]

Proposition~\ref{prop:M} gives $k_w=\mathbb F_{p_i}$ for $w\mid p_i$. With $q_*=\min(p_0,p_1)$, the arithmetic bounds give
\begin{gather*}
 q\ge q_*\ge b^{10},\qquad f\le x^{12},\qquad r<3x^5,\qquad q_2=x^{O_d(1)},\\
 h_E\le 8f^2,\qquad b\ge x^{110},\qquad \frac{\log b}{\log x}\longrightarrow\infty,\\
 \frac{q-1}{h_E}>q_2+r-1.
\end{gather*}
The bound on $h_E$ follows from $\varphi(h_E)\le2f$ and $\varphi(h_E)^2\ge h_E/2$. The resulting tensor representation $\pi$ satisfies
\[
 (\pi\otimes U_\infty)(\zeta I_r)=I\qquad(\zeta\in\mu(E)).
\]
Inversion of the roots preserves allowed and primitive labels, so $\pi^\vee$ has the required label.

At a primitive factor $w\mid p_i$, the order of $g\in\Gamma$ divides $h_Er!$ and $p_i>rh_E$, so its reduction is semisimple. Reduction preserves its permutation part and is injective on $\mu(E)$; thus a noncentral $g$ has noncentral reduction. For the distinct irreducible factors of degrees $d_j$ and multiplicities $m_j$ of its characteristic polynomial, we have
\[
 C_{\GL_r(k_w)}(g)\simeq\prod_j\GL_{m_j}(\mathbb F_{q^{d_j}}),\quad
 \sum_jd_jm_j=r,\quad \sum_jd_jm_j^2\le(r-1)^2+1.
\]
Writing $q=|k_w|$, column orthogonality and Green's cuspidal degree formula \cite{Green} give
\begin{gather*}
 |\chi_{\pi_w}(g)|^2\le\sum_{\chi\in\operatorname{Irr}(\GL_r(k_w))}|\chi(g)|^2
 =|C_{\GL_r(k_w)}(g)|\le q^{(r-1)^2+1},\\
 \dim\pi_w=\prod_{j=1}^{r-1}(q^j-1)
 \ge\tfrac12q^{r(r-1)/2},\qquad
 \prod_{j=1}^{r-1}(1-q^{-j})\ge1-\sum_{j\ge1}q^{-j}\ge\tfrac12,\\
 \frac{|\chi_{\pi_w}(g)|}{\dim\pi_w}
 \le2q^{-\frac{r-2}{2}}\le2q_*^{-\frac{r-2}{2}}.
\end{gather*}
At the other factors normalized character values have modulus at most one. If $\mathcal P_{\mathrm{id}}$ is the identity-class fiber, Frobenius reciprocity gives
\begin{align*}
 \dim\Hom_H(\pi^\vee,\mathcal P_{\mathrm{id}})
 &=\dim(\pi\otimes U_\infty)^\Gamma\\
 &=\frac{1}{|\Gamma|}\sum_{g\in\Gamma}\chi_\pi(g)\chi_{U_\infty}(g)\\
 &\ge\frac{\dim\pi\,\dim U_\infty}{|\Gamma|}
       \left(h_E-2|\Gamma|q_*^{-(r-2)/2}\right)>0,
\end{align*}
since
\[
 \log\frac{2|\Gamma|q_*^{-(r-2)/2}}{h_E}
 \le\log2+r\log(h_Er)-5(r-2)\log b\longrightarrow-\infty.
\]
\end{proof}

\subsection*{Finite frames and common spectral module}
The extension $E/F$ is unramified at every finite place. If its inertia group at a place of residue characteristic $p$ were nontrivial, it would contain $c_E$. But
\[
 p\ne3\Longrightarrow I_p|_{\Q(\zeta_3)}=1,\qquad
 p=3\Longrightarrow I_p|_{\Q(\zeta_4)}=1,\qquad
 c_E(\zeta_j)=\zeta_j^{-1}\ne\zeta_j\quad(j=3,4).
\]
At places above $2$, Lemma~\ref{lem:field} gives
\[
 -d\equiv1\pmod8,\qquad \sqrt{-d}\in\Q_2,\qquad
 E\otimes_FF_v\simeq F_v\times F_v\quad(v\mid2).
\]
Thus every inert place has odd residue characteristic.

We write the graded source as
\[
 Y_0=E^{k-1}\perp Ey\perp S,\qquad h(y,y)=1,
 \qquad S=\bigoplus_{a=0}^{m-2}Ee_a.
\]
The Gram matrix of $S$ is antidiagonal with entries one, except $h(z,z)=-N_{\rm lev}$ for $z=e_{m/2-1}$. For the prescribed norm-one finite idele $u$, the graded lattice has basis
\[
 e_1',\ldots,e_{k-1}',\quad
 y'=\bar\pi_N^{-1}y+uN_{\rm lev}^{-1}z,\quad (ue_a)_{a=0}^{m-2},
\]
where $e_a'$ are the standard definite columns.

At stage $j$ the rank, string length and negative count are
\[
 n_j^-=r+jt_0,\qquad s_j=(m-1-j)_+,\qquad q(Y_j)=\lceil s_j/2\rceil.
\]
The space $Y_j$ has a standard definite part of rank $n_j^--s_j$ and an antidiagonal string of length $s_j$; an odd string has middle norm $-N_{\rm lev}$. We scale hyperbolic pairs by factors of conjugate product one. For an odd string we use
\[
 (\bar\pi_N^{-1}y+u_jN_{\rm lev}^{-1}z,\ u_jz)
\]
with the prescribed norm-one scale $u_j$. The orthonormal frames $x_{j,v}$ retain the original scales and ordered residue bases.
\begin{lemma}\label{lem:finiteframes}
The graded lattices on the lower row and the diagonal signed lattices have integral orthonormal frames at every finite place. The frames may retain the prescribed graded residue basis at the chosen factors.
\end{lemma}
\begin{proof}
For $y'=\bar\pi_N^{-1}y+u_jN_{
m lev}^{-1}z$, we have
\begin{gather*}
 h(y',y')=\frac1{N_{
m lev}}-\frac{N_{
m lev}}{N_{
m lev}^2}=0,
 \qquad h(y',u_jz)=-1,\qquad h(u_jz,u_jz)=-N_{
m lev},\\
 \operatorname{Gram}(y',u_jz)=
 \begin{pmatrix}0&-1\\-1&-N_{
m lev}\end{pmatrix},\qquad
 \det\operatorname{Gram}(y',u_jz)=-1.
\end{gather*}
The identity and hyperbolic blocks have unit determinants. Scaling a hyperbolic pair by $a,b$ with $\bar a b=1$ leaves its Gram matrix unchanged.

At a split place, the two summands of $E_v=F_v\oplus F_v$ pair perfectly. If $G$ is their pairing matrix, a basis change $(A,B)$ gives $A^tGB$; the choice
\[
 B=G^{-1}A^{-t},\qquad A^tGB=I
\]
therefore gives an integral orthonormal frame. At a chosen factor we lift the prescribed residue basis to $A\in\GL_n(\OO_v)$ and take this dual $B$.

At an inert place let $L$ be a unimodular Hermitian lattice over $\OO_{E_v}$. Its reduction has a vector of nonzero norm, since otherwise, for a nonzero pairing $c=h(\bar e_i,\bar e_j)$, we could choose $a\in k_{E_v}$ with
\[
 h(\bar e_i+a\bar e_j,\bar e_i+a\bar e_j)
 =\operatorname{Tr}_{k_{E_v}/k_v}(ac)\ne0.
\]
A lift $v\in L$ has $h(v,v)\in\OO_v^\times$. The residue norm $k_{E_v}^\times\to k_v^\times$ is surjective, and successive lifting follows from
\[
 N_{E_v/F_v}(1+\varpi^n a)
 \equiv1+\varpi^n\operatorname{Tr}_{E_v/F_v}(a)
 \pmod{\varpi^{n+1}}\qquad(n\ge1).
\]
Thus we choose $b\in\OO_{E_v}^\times$ with $b\bar b=h(v,v)^{-1}$ and put $e=bv$. Then
\[
 h(e,e)=1,\qquad P_e(x)=e\,h(e,x),\qquad
 P_e^2=P_e,\qquad
 L=\OO_{E_v}e\perp\ker P_e.
\]
The complement remains unimodular. Induction on $\rank L$ gives the frame.
\end{proof}

\begin{lemma}\label{lem:cuspidal}
Every automorphic constituent of $V_J$ is cuspidal and supercuspidal at a split place above each of $p_0,p_1$.
\end{lemma}
\begin{proof}
At each chosen rational prime we have a finite cuspidal Green type on some split factor. We write
\[
 G=\GL_r(F_v),\qquad K=\GL_r(\OO_v),\qquad K(1)=\ker(K\to\GL_r(k_v)).
\]
For a proper parabolic $P=MN$, let $K_M(1)=M\cap K(1)$ and let $\bar P$ be the image of $P\cap K$ in $\bar G=\GL_r(k_v)$. Since $G=PK$ and the modulus character of $P$ is one on $P\cap K$, restriction to $K$ gives
\[
 \bigl(\operatorname{Ind}_P^G\sigma\bigr)^{K(1)}
 \simeq\operatorname{Ind}_{\bar P}^{\bar G}\bigl(\sigma^{K_M(1)}\bigr),
 \qquad
 \Hom_{\bar G}\!\left(\pi_w,
 \operatorname{Ind}_{\bar P}^{\bar G}\sigma^{K_M(1)}\right)=0.
\]
The last equality is finite cuspidality. Averaging over $K(1)$ makes its invariant functor exact in characteristic zero, so the same vanishing holds for every subquotient of proper parabolic induction. Thus the local constituent is supercuspidal. A global constituent with proper parabolic support has local constituents in such inductions at every split place, contrary to either selected supercuspidal factor.
\end{proof}

\begin{proposition}\label{prop:source}
For every prescribed global rank-$r$ signed space $J$ with parameter in Equation~\eqref{eq:params}, the space $V_J$ is nonzero. The finite-frame identifications give the same $H$-module and the same spherical Hecke module at every such $J$.
\end{proposition}
\begin{proof}
Since $r$ is odd and $k$ is even, the entries of Equation~\eqref{eq:params} are distinct integers. The common real packet has characters $(z/\bar z)^{\varsigma_{a,\tau}}$; the signs select its members. The definite highest weight is
\[
 (\varsigma_{a,\tau}-(r-1)/2+a)_{a=0}^{r-1}.
\]
For a good definite constituent $\pi$, Lemma~\ref{lem:cuspidal} verifies the local hypotheses of Harris--Labesse \cite[Thm.~2.2.2]{HL}.
\[
 r\equiv1\pmod2,\qquad v_i\mid p_i\text{ split in }E,
 \qquad v_0\ne v_1,\qquad
 \pi_{v_i}\text{ supercuspidal}\quad(i=0,1).
\]
We obtain a cuspidal weak base change $\Pi$ with $\Pi^{c_E}\simeq\Pi^\vee$. Chen--Zou \cite[Thm.~2.1]{CZ} attach an elliptic parameter $\psi=\boxplus_b\Pi_b[d_b]$. Comparing its weak transfer with $\Pi$, uniqueness of isobaric support gives
\begin{equation}\label{A:eq:simpleparameter}
 \Pi\simeq\boxplus_b\boxplus_{j=0}^{d_b-1}
 \Pi_b|\det|^{(d_b-1)/2-j}
 \quad\Longrightarrow\quad
 \#\{b\}=1,\quad d_1=1,\quad\psi=\Pi[1].
\end{equation}
Thus $S_\psi=\{1,z_\psi\}$ consists of the invariant central elements. We use the packet normalization of \cite[\S\S2.2--2.3]{CZ}. If $\eta_{\pi_v}$ is the local packet character, its restriction to this centre satisfies
\begin{equation}\label{A:eq:packetsign}
 \eta_{\pi_v}(z_{\psi,v})
 =\eta_{E_v/F_v}\!\left((-1)^{r(r-1)/2}\det J\right),\qquad
 \prod_v\eta_{\pi_v}(z_{\psi,v})=1.
\end{equation}
The last equality is the product formula for the quadratic Hecke character on the displayed element of $F^\times$. Hence $\prod_v\eta_{\pi_v}=1$ on $S_\psi$, which is the multiplicity condition in \cite[Thm.~2.6]{CZ}; every relevant tensor product occurs once. Lemma~\ref{lem:finiteframes} identifies the finite forms and levels. We retain $\pi_f$ and take the real packet member selected by the signs of $J$. The same argument starting from $V_J$ permits the definite real member, so we obtain the reversible correspondence
\[
 \pi_{\mathrm{def},\infty}\otimes\pi_f
 \longleftrightarrow\pi_{J,\infty}\otimes\pi_f,
 \qquad m_{\mathrm{def}}=m_J=1.
\]

Let $\mathscr P$ index the common pairs of simple parameter and finite component $\pi_f$, and let $K_f$ denote the rank-$r$ level. Then
\[
 V_J\simeq\bigoplus_{\mathscr P}\C e_{J,\infty}\otimes e_0e_1\pi_f^{K_f},\qquad
 \dim V_J=\sum_{\mathscr P}\dim(e_0e_1\pi_f^{K_f}),
\]
where $e_{J,\infty}$ is the selected real unit vector. For two signed members we have
\[
 e_{J,\infty}\otimes v_f\longmapsto e_{J',\infty}\otimes v_f,
 \qquad
 (1\otimes T)(e_{J,\infty}\otimes v_f)=e_{J,\infty}\otimes Tv_f
\]
for each $T\in\C[H]$ and each unramified Hecke operator. Lemma~\ref{A:lem:finite} makes the common dimension positive.
\end{proof}

\section{Integral terminal geometry}\label{sec:terminal}
We set $N=r+mt_0$, equip $Y=E^N$ with its standard positive-definite form and write $G_f=\U(Y)(\A_{F,f})$. The decreasing parameter $\zeta_\tau$ consists of the stem $((k-2)/2,\ldots,1-k/2)$ followed by the blocks
\[
 \Delta/2-w_{j,\tau},\quad -w_{j,\tau}+T_0,\ldots,-w_{j,\tau}-T_0,
 \qquad T_0=(t_0-1)/2,\quad 1\le j\le m.
\]
For $1\le a\le N$ we set
\[
 \mu_{a,\tau}=\zeta_{a,\tau}-(N+1-2a)/2,\qquad
 e_\tau=\mu_{N,\tau},\qquad \lambda_{a,\tau}=\mu_{a,\tau}-e_\tau.
\]
The number of diagram columns of height $a<N$ is $\mu_{a,\tau}-\mu_{a+1,\tau}$; the determinant exponent is $e_\tau$.

For column heights $h_a$ and fillings $T_a$ of increasing row sets of size $h_a$, we define
\[
 p_T(X)=\prod_a\det X_{T_a,[h_a]},\qquad
 P_\lambda=\sum_T\Z p_T,\qquad L_\lambda=\Hom_\Z(P_\lambda,\Z).
\]
For a basis $(p_j)$ of $P_\lambda$, we write $p_T=\sum_jE_{Tj}p_j$ and set $G_\lambda=E^tE$. In the dual basis of $L_\lambda$, an evaluation functional $v_X$ has column $(p_j(X))_j$. The dual evaluation action with determinant twist is
\begin{equation}\label{A:eq:evalaction}
 R_{\lambda,e}(A)v_X=\det(A)^e v_{AX}.
\end{equation}
\begin{lemma}\label{lem:weyl}
The matrix $G_\lambda$ is integral, symmetric and positive definite. For every invertible $A$,
\begin{equation}\label{A:eq:covariance}
 G_\lambda R_{\lambda,e}(A)=R_{\lambda,e}(A^t)^tG_\lambda.
\end{equation}
Over any valuation ring $O$, $R_{\lambda,e}(\GL_N(O))$ preserves $L_\lambda\otimes O$.
\end{lemma}
\begin{proof}
The polynomials $p_T$ span $P_\lambda$, so $E$ has full column rank and
\[
 z^*G_\lambda z=\sum_T\left|\sum_j E_{Tj}z_j\right|^2>0
 \qquad(z\ne0).
\]
In filling coordinates Cauchy--Binet gives
\[
 p_T(AX)=\sum_S W(A)_{TS}p_S(X),\qquad
 W(A)_{TS}=\prod_a\det A_{T_a,S_a},\qquad W(A^t)=W(A)^t.
\]
Evaluation functionals span $L_\lambda\otimes\Q$, so Equation~\eqref{A:eq:evalaction} gives
\begin{align*}
 ER_{\lambda,e}(A)&=\det(A)^eW(A)E,\\
 G_\lambda R_{\lambda,e}(A)
 &=\det(A)^eE^tW(A)E\\
 &=\bigl(\det(A^t)^eW(A^t)E\bigr)^tE
 =R_{\lambda,e}(A^t)^tG_\lambda.
\end{align*}
If $A\in\GL_N(O)$, then substitution by $A$ and by $A^{-1}$ preserves $P_\lambda\otimes O$, and $\det(A)^e\in O^\times$. For $\ell\in L_\lambda\otimes O$ and $p\in P_\lambda\otimes O$,
\[
 (R_{\lambda,e}(A)\ell)(p)
 =\det(A)^e\ell\bigl(p(A\,\cdot)\bigr)\in O,
 \qquad R_{\lambda,e}(A)^{-1}=R_{\lambda,e}(A^{-1}).
\]
Thus $R_{\lambda,e}(A)(L_\lambda\otimes O)=L_\lambda\otimes O$.
\end{proof}

We take the tensor products
\[
 L_* =\bigotimes_{\tau\in\Phi}L_{\lambda_\tau},\qquad
 G_*=\bigotimes_{\tau\in\Phi}G_{\lambda_\tau},\qquad R=\bigotimes_{\tau\in\Phi}R_{\lambda_\tau,e_\tau}.
\]
The set $S_\xi$ consists of the chosen and moving split factors, one from each pair. The terminal level $K_\xi$ is principal at the chosen factors, the inverse image of the upper block parabolic $(r,t_0,\ldots,t_0)$ at the moving factors, and maximal integral elsewhere. We denote the maximal integral group by $K^{\max}$. At moving factors $\chi_\xi$ is the product of the residue stage characters on the successive $t_0$-blocks. It is trivial on the initial $r$-block, at the chosen principal factors, and elsewhere.

The terminal forms satisfy
\begin{equation}\label{eq:auto}
 \phi(\gamma gk)=R_\infty(\gamma)\phi(g)\chi_\xi(k),\qquad
 R_\infty(\gamma)=R((\tau(c_E\gamma))_\tau).
\end{equation}
Lemma~\ref{lem:parabolic} proves this law for the upward composite. \begin{lemma}[Definite class refinements]\label{lem:free-refinement}
Let $G$ be a definite unitary group of rank $u$, $K$ a compact open level and $K'\subset K$. Write $\Gamma_g=G(F)\cap gKg^{-1}$. The fiber of the map from level $K'$ to level $K$ over $[g]$ is
\[
 (g^{-1}\Gamma_g g)\backslash K/K'.
\]
If $K'$ has trivial rational stabilizers, its cardinality is $[K:K']/|\Gamma_g|$. In particular it is $[K:K']$ when $K$ has trivial rational stabilizers. A level has trivial rational stabilizers if it is principal at two distinct rational primes, or if its component at an odd split prime $p$ is contained in $1+p\operatorname{Mat}_u(\Z_p)$.
\end{lemma}
\begin{proof}
Definiteness and discreteness make $\Gamma_g$ finite. At the two principal places, its conjugates embed into pro-$p_0$ and pro-$p_1$ groups, so its order is one. In the odd split case the matrix logarithm is injective on $1+p\operatorname{Mat}_u(\Z_p)$, and $h^j=1$ gives $j\log h=0$, hence $h=1$. Every lift of $[g]$ has representative $gk$ with $k\in K$. Two such representatives define the same finer class precisely when their cosets in $K/K'$ differ by left multiplication by $g^{-1}\Gamma_g g$. The stabilizer of a coset is conjugate to the rational stabilizer at the finer level. Counting free orbits gives the formula.
\end{proof}

The class set $\mathcal C_\xi=\U(Y)(F)\backslash G_f/K_\xi$ is finite. By Lemma~\ref{lem:free-refinement} its stabilizers are trivial, so Equation~\eqref{eq:auto} extends any list of class values uniquely to a terminal form. Evaluation identifies the terminal space with $(L_*\otimes\C)^{\mathcal C_\xi}$, and we set
\begin{equation}\label{eq:metric}
 \begin{gathered}
 G_\xi=I_{|\mathcal C_\xi|}\otimes G_*,\qquad T_\xi=\operatorname{ev}_{(g_a)},\qquad A_\xi=T_\xi\Theta_\xi,\\
 S_\xi(v,w)=(A_\xi v)^*G_\xi A_\xi w.
 \end{gathered}
\end{equation}
For the permutation matrix $w_\tau$ ordering the weights, a flag minor satisfies
\[
 \det(w_\tau)_{T_a,[h_a]}=0
 \quad\text{unless }T_a=w_\tau([h_a]),
 \qquad
 \det(w_\tau)_{w_\tau([h_a]),[h_a]}\in\{1,-1\}.
\]
Thus $v_+=\bigotimes_\tau v_{w_\tau}$ has $\|v_+\|_{G_*}=1$. We put $d_*=\rank L_*$ and $\rho_\infty(h)=R(\bar h)$. For probability Haar measure and the rank-one operator $P_+z=v_+\langle v_+,z\rangle_{G_*}$, irreducibility and Schur orthogonality give
\[
 \int\rho_\infty(h)P_+\rho_\infty(h)^{-1}\,dh
 =cI,\qquad cd_*=\tr P_+=1.
\]
Consequently
\begin{equation}\label{eq:compact}
 B y(g)=d_*\int y(h,g)\rho_\infty(h)v_+\,dh,\qquad
 y(h,g)=\langle v_+,\rho_\infty(h^{-1})B y(g)\rangle_{G_*}.
\end{equation}
Here $\Theta_\xi$ includes the conversion $B$, $r_\xi=|\mathcal C_\xi|\rank L_*$ and $\norm{z}_{G_\xi}^2=z^*G_\xi z$.

We take $\C_\ell=\widehat{\overline{\Q}_\ell}$ with valuation ring $\OO_\ell$. For $\iota:\C\simeq\C_\ell$, we use $|z|_\iota=|\iota(z)|_\ell$ and $\bar\iota=\iota c$, where $c$ is complex conjugation. The embeddings $\iota\tau c_E$ define the finite action $R_\iota$ on components above $\ell$, and we set
\begin{equation}\label{eq:gauge}
 \begin{aligned}
 \Lambda_{\xi,\iota}&=\{\phi:R_\iota(g^{-1})\iota(\phi(g))\in L_*\otimes\OO_\ell\quad(g\in G_f)\},\\
 M_{\xi,\iota}&=\Theta_\xi^{-1}\Lambda_{\xi,\iota}.
 \end{aligned}
\end{equation}
\begin{proposition}\label{prop:gauge}
There is an invertible algebraic matrix $\Gamma_{\xi,\ell}$, independent of $\iota$ above $\ell$, such that
\begin{equation}\label{A:eq:finite}
 M_{\xi,\iota}=\{v:\iota(\Gamma_{\xi,\ell}A_\xi v)\in\OO_\ell^{r_\xi}\},\qquad
 r_\xi=|\mathcal C_\xi|\rank L_*.
\end{equation}
Moreover $\sigma(\Gamma_{\xi,\ell})^*G_\xi\sigma(\Gamma_{\xi,\ell})=G_\xi$ for every $\sigma\in\operatorname{Aut}(\C)$.
\end{proposition}
\begin{proof}
By Equation~\eqref{eq:auto} we obtain
\[
 R_\iota((\gamma gk)^{-1})\iota(\phi(\gamma gk))
 =\iota(\chi_\xi(k))R_\iota(k^{-1})R_\iota(g^{-1})\iota(\phi(g)).
\]
The root of unity $\iota(\chi_\xi(k))$ is a unit, and Lemma~\ref{lem:weyl} applies to $R_\iota(k^{-1})$. We use the Cayley chart
\[
 X^*=-X,\qquad c(X)=(I-X)(I+X)^{-1},\qquad
 c(X)^*c(X)=I,
\]
whose inverse is $X=(I-c)(I+c)^{-1}$. Weak approximation in the $F$-vector space of skew-Hermitian matrices gives $\delta_{a,\ell}\in\U(Y)(F)$ with
\[
 \delta_{a,\ell}g_a\in K^{\max}_\ell\quad\text{at all places above }\ell.
\]
Writing $q_a=\delta_{a,\ell}g_a$ at the places above $\ell$, we obtain
\begin{align*}
 R_\iota(g_a^{-1})\iota(\phi(g_a))
 &=R_\iota(q_a^{-1})\,
   \iota\bigl(R_\infty(\delta_{a,\ell})\phi(g_a)\bigr),\\
 R_\iota(g_a^{-1})\iota(\phi(g_a))\in L_*\otimes\OO_\ell
 &\Longleftrightarrow
 \iota\bigl(R_\infty(\delta_{a,\ell})\phi(g_a)\bigr)
 \in L_*\otimes\OO_\ell.
\end{align*}
The equivalence uses $R_\iota(q_a^{\pm1})(L_*\otimes\OO_\ell)=L_*\otimes\OO_\ell$. Hence
\[
 \Gamma_{\xi,\ell}=\operatorname{diag}_{a\in\mathcal C_\xi}R_\infty(\delta_{a,\ell}).
\]
The entries of $\Gamma_{\xi,\ell}$ and its inverse are algebraic, and the choices of $\delta_{a,\ell}$ do not involve $\iota$. For $U_{\sigma,\tau}=\sigma\tau c_E(\delta_{a,\ell})$, the CM conjugation law gives $U_{\sigma,\tau}^*U_{\sigma,\tau}=I$. Equation~\eqref{A:eq:covariance} gives, in each factor,
\[
 R_{\lambda,e}(U)^*G_\lambda R_{\lambda,e}(U)
 =G_\lambda R_{\lambda,e}(U^*)R_{\lambda,e}(U)
 =G_\lambda.
\]
Tensoring over $\tau$ and taking the class blocks proves the conjugate isometry.
\end{proof}

\begin{lemma}\label{lem:lattice}
If $A_\xi$ is injective, then $M_{\xi,\iota}$ is free of rank $D$ over $\iota^{-1}\OO_\ell$ and spans $V$. For $\bar\iota=\iota c$,
\begin{equation}\label{A:eq:paired}
 S_\xi(M_{\xi,\bar\iota},M_{\xi,\iota})\subseteq\iota^{-1}\OO_\ell.
\end{equation}
\end{lemma}
\begin{proof}
In a basis of $V$, we put $B=\iota(\Gamma_{\xi,\ell}A_\xi)$ and choose a set $I$ of $D$ rows for which $C=B_I$ has maximal absolute determinant. If $b_a$ is any row of $B$, Cramer's rule gives
\[
 (b_aC^{-1})_j=\frac{\det C[j\leftarrow b_a]}{\det C}\in\OO_\ell,
 \qquad BC^{-1}\in M_{r_\xi,D}(\OO_\ell),\qquad (BC^{-1})_I=I_D.
\]
Consequently
\begin{equation}\label{A:eq:minorbasistest}
 Bz\in\OO_\ell^{r_\xi}
 \Longleftrightarrow Cz\in\OO_\ell^D,
 \qquad
 \{z:Bz\in\OO_\ell^{r_\xi}\}=C^{-1}\OO_\ell^D.
\end{equation}
Thus the columns of $C^{-1}$ give a basis of the pullback lattice over $\OO_\ell$, even though $\OO_\ell$ is not discrete.
For $v\in M_{\xi,\bar\iota}$ and $w\in M_{\xi,\iota}$, Proposition~\ref{prop:gauge} gives
\[
 \iota(S_\xi(v,w))
 =\bar\iota(\Gamma_{\xi,\ell}A_\xi v)^tG_\xi\iota(\Gamma_{\xi,\ell}A_\xi w)\in\OO_\ell.
\]
No unimodularity of $G_\xi$ is required.
\end{proof}

\begin{proposition}\label{prop:reference}
For any fixed rational prime $\ell_0$, the representatives for the reference label may be chosen so that
\begin{equation}\label{eq:bound}
 \max_j |(A_1v)_j|_\iota\le1\qquad(v\in M_{1,\iota},\ \iota\mid\ell_0).
\end{equation}
This choice preserves all pullback lattices, all pairings, and every conjugate reference norm.
\end{proposition}
\begin{proof}
For the reference label we take $g'_a=\delta_{a,\ell_0}g_a$. Then
\[
 A'_1=\Gamma_{1,\ell_0}A_1,\qquad
 M_{1,\iota}=\{v:\iota(A'_1v)\in\OO_{\ell_0}^{r_1}\}
 \quad(\iota\mid\ell_0),
\]
which proves Inequality~\eqref{eq:bound}. Definition~\eqref{eq:gauge} does not involve the representatives. For each $\sigma\in\Aut(\C)$, Proposition~\ref{prop:gauge} gives
\[
 (A'_1)^*G_1A'_1=A_1^*G_1A_1,\qquad
 \|\sigma(A'_1v)\|_{G_1}^2
 =\sigma(A_1v)^*G_1\sigma(A_1v).
\]
\end{proof}

\begin{lemma}\label{lem:H}
Suppose $H$ acts on the terminal forms by right translations by integral lifts $t_h\in K^{\max}$ normalizing $(K_\xi,\chi_\xi)$, with right translation denoted by $\mathcal R(t_h)$. Suppose $\Theta_\xi\rho(h)=\mathcal R(t_h)\Theta_\xi$. Then $\rho(h)M_{\xi,\iota}=M_{\xi,\iota}$ and
\[
 \norm{\sigma(A_\xi\rho(h)v)}_{G_\xi}=\norm{\sigma(A_\xi v)}_{G_\xi}
 \quad(\sigma\in\operatorname{Aut}(\C)).
\]
\end{lemma}
\begin{proof}
Right translation transforms the gauge in Equation~\eqref{eq:gauge} by
\[
 R_\iota(g^{-1})\iota(\phi(gt_h))
 =R_\iota(t_h)R_\iota((gt_h)^{-1})\iota(\phi(gt_h)).
\]
Both $R_\iota(t_h)$ and its inverse preserve $L_*\otimes\OO_\ell$, so
\[
 \mathcal R(t_h)\Lambda_{\xi,\iota}=\Lambda_{\xi,\iota},\qquad
 \rho(h)M_{\xi,\iota}=M_{\xi,\iota}.
\]
Writing $g_at_h=\gamma_a g_{\pi_h(a)}k_a$, we have
\[
 (A_\xi\rho(h)v)_a
 =R_\infty(\gamma_a)\chi_\xi(k_a)(A_\xi v)_{\pi_h(a)},
\]
where $\pi_h$ permutes the classes. Each $\sigma(\chi_\xi(k_a))$ is a root of unity. Equation~\eqref{A:eq:covariance} therefore gives
\begin{align*}
 \|\sigma(A_\xi\rho(h)v)\|_{G_\xi}^2
 &=\sum_a\bigl|\sigma(\chi_\xi(k_a))\bigr|^2
   \|\sigma((A_\xi v)_{\pi_h(a)})\|_{G_*}^2\\
 &=\sum_a\|\sigma((A_\xi v)_a)\|_{G_*}^2
 =\|\sigma(A_\xi v)\|_{G_\xi}^2.\qedhere
\end{align*}
\end{proof}

\section{The signed upward tensors}\label{sec:tensors}
For $i+n\le m$, let $\mathcal F_{i,n}$ denote the signed form space of rank $r+nt_0$, and let $a_{i,n}:\mathcal F_{i,n}\to\mathcal F_{i,n+1}$ denote the upward integral. We write $j_0:V\hookrightarrow\mathcal F_{0,0}$ for inclusion and, for a label $\xi$, set
\[
 R_\xi=\prod_{w\in S_\xi}k_w,\qquad I_n(\xi)=|\GL_{r+nt_0}(R_\xi)|,\qquad
 X_{i,n}=I_{n-1}(\xi)a_{i,n-1}\cdots I_0(\xi)a_{i,0},\quad X_{i,0}=I.
\]
The boundary composite is $X_{0,m}j_0$. At a fixed infinite place $\tau$ we suppress $\tau$, put $N_n=r+nt_0$, and write
\[
 [c,t]_2=\{2c+t-1,2c+t-3,\ldots,2c-t+1\}.
\]
We order the parameter lists decreasingly and retain the sign attached to each entry. Stem indices in the following equations retain the indexing of Equation~\eqref{eq:params}. The doubled parameters and stem signs are
\begin{align}
 E_{i,n}&=\{2\varsigma_a:0\le a<r\}\cup\bigcup_{j=i+1}^{i+n}[-w_j,t_0]_2,
 &l_{i,n}&=E_{i,n}-(n\bmod2),\label{eq:node}\\
 \epsilon_a&=(-1)^{i+u_a+\min((u_a-i)_+,n)},
 &u_a&=(a+1-k)_+.\label{eq:sign}
\end{align}
All inserted entries have positive sign; the weights $w_j=w_{j,\tau}$ are those of Equation~\eqref{eq:params}.

\begin{lemma}\label{lem:match}
On the edge $(i,n)\to(i,n+1)$ put $s=N_n$, $b'=N_{n+1}$ and $w=w_{i+n+1}$. With
\[
 \gamma=\lfloor s/2\rfloor-w,\qquad \gamma'=\lceil b'/2\rceil+w,
\]
the target rows and contragredient source columns have centred lists
\begin{equation}\label{eq:centered}
 \alpha=l_{i,n+1}-2\gamma+s=E_{i,n+1}+2w,\qquad
 \beta=-l_{i,n}-2\gamma'+b'=-(E_{i,n}+2w).
\end{equation}
Every column matches a row with $\alpha_a=-\beta_c$ and $\epsilon_a\epsilon'_c\alpha_a>t_0$. The unmatched rows have entries $1-t_0,3-t_0,\ldots,t_0-1$. The opposite-sign gaps on both sides exceed $500(s+b')^3$ for sufficiently large $x$.
\end{lemma}
\begin{proof}
Since $r$ and $t_0$ are odd,
\[
 s\bmod2=(n+1)\bmod2,\qquad b'\bmod2=n\bmod2,
\]
so the parity terms in Equation~\eqref{eq:centered} cancel. With $j_*=i+n+1$, the centred entries from Equation~\eqref{eq:params} are
\begin{equation}\label{eq:centred-entries}
 \begin{aligned}
 \alpha_a&=2\kappa+k-2-2a+(2j_*+1)\Delta &&(0\le a<k-1),\\
 \alpha_a&=(2j_*-2u_a-1)\Delta &&(k-1\le a<r),\\
 \alpha&=2(j_*-j)\Delta+v &&(i+1\le j<j_*,\ v\in[0,t_0]_2),\\
 \alpha&=v &&(j=j_*,\ v\in[0,t_0]_2).
 \end{aligned}
\end{equation}
For a stem match, Equation~\eqref{eq:sign} gives
\[
 \epsilon_a\epsilon'_c
 =\begin{cases}1&u_a\le i+n,\\-1&u_a>i+n,\end{cases}
 =\operatorname{sgn}(\alpha_a).
\]
Earlier blocks have positive centred entries and positive signs on both sides. Thus every matched entry satisfies $|\alpha_a|\ge\Delta>t_0$. The first $k-1$ stem entries have the same sign, and all other opposite-sign separations are at least $\Delta-t_0-2$. Finally,
\[
 s+b'\le(10m+7)r,\qquad
 \frac{\Delta-t_0-2}{(s+b')^3}
 \ge\frac{2r^8-5r-2}{(10m+7)^3r^3}\longrightarrow\infty.
\]
\end{proof}

In the signed Fock model we put $\eta_{ac}=\epsilon_a\epsilon'_c$. The vacuum weights and signed degree operators are
\begin{align*}
 v_a&=\gamma-\#\{c:\eta_{ac}=-1\},
 &v'_c&=\gamma'-\#\{a:\eta_{ac}=1\},\\
 d_a&=\sum_c\eta_{ac}X_{ac}\partial_{X_{ac}},
 &d'_c&=-\sum_a\eta_{ac}X_{ac}\partial_{X_{ac}}.
\end{align*}
For the row list, let $\rho$ and $\rho_c$ denote the half sums of the positive roots and compact positive roots in parameter order, and set
\[
 \lambda=l/2,\qquad\Lambda=\lambda+\rho-2\rho_c,\qquad R_a=\Lambda_a-v_a.
\]
Primes denote the corresponding column quantities.

\begin{lemma}\label{lem:harmonic}
For row and dual-column parameters $\lambda,\lambda'$ of lengths $n_1>n_2$, with vacuum shifts $\gamma,\gamma'$ as above, set $t=n_1-n_2$ and $\alpha_a=2\lambda_a-2\gamma+n_2$, $\beta_c=2\lambda'_c-2\gamma'+n_1$. Suppose the weights $\lambda+\rho$ and $\lambda'+\rho'$ and the vacuum weights are integral. Suppose each list has successive parameter gaps at least one, every column $c$ matches a distinct row $a$ with $\alpha_a=-\beta_c$ and $\epsilon_a\epsilon'_c\alpha_a>\max(t,n_1+n_2-1)$, and the unmatched rows have positive sign and entries $t-1,t-3,\ldots,1-t$. Then a nonzero polynomial has compact highest weights $(\Lambda,\Lambda')$, and each monomial uses only one column sign in any row and only one row sign in any column. The lists of Lemma~\ref{lem:match} satisfy these conditions.
\end{lemma}
\begin{proof}
We number the rows and columns in decreasing parameter order. By the integrality hypotheses, $R,R'$ have integral entries. The root sums and the vacuum terms give
\[
 2(\rho-2\rho_c)_a
 =\sum_j\epsilon_a\epsilon_j\operatorname{sgn}(\alpha_j-\alpha_a),\qquad
 2\#\{c:\eta_{ac}=-1\}=n_2-\sum_c\eta_{ac}.
\]
Hence
\begin{equation}\label{eq:relweight}
 \begin{aligned}
 2R_a&=\alpha_a+\sum_j\epsilon_a\epsilon_j\operatorname{sgn}(\alpha_j-\alpha_a)-\sum_c\eta_{ac},\\
 2R'_c&=\beta_c+\sum_d\epsilon'_c\epsilon'_d\operatorname{sgn}(\beta_d-\beta_c)+\sum_j\eta_{jc}.
 \end{aligned}
\end{equation}
For matched pairs $(a,c)$ and $(j,d)$ write $A=\operatorname{sgn}\alpha_a$ and $B=\operatorname{sgn}\alpha_j$. Since $\epsilon_a=A\epsilon'_c$ and $\epsilon_j=B\epsilon'_d$, their contribution to $2(R_a+R'_c)$ equals
\[
 \epsilon'_c\epsilon'_d\bigl((AB-1)\operatorname{sgn}(\alpha_j-\alpha_a)+B-A\bigr)=0.
\]
If $A=B$, both terms vanish; otherwise $\operatorname{sgn}(\alpha_j-\alpha_a)=(B-A)/2$. An unmatched row $j$ contributes
\[
 -A\epsilon_a\epsilon_j+\eta_{jc}
 =-\epsilon'_c\epsilon_j+\epsilon_j\epsilon'_c=0.
\]
Thus $R_a=-R'_c$ on every match. Moreover, Equation~\eqref{eq:relweight} and $|\alpha_a|>n_1+n_2-1$ give
\begin{equation}\label{eq:relative-sign}
 |2R_a-\alpha_a|\le n_1+n_2-1<|\alpha_a|,
 \qquad \operatorname{sgn}R_a=\operatorname{sgn}\alpha_a=\eta_{ac}.
\end{equation}
For an unmatched row $a$, $\epsilon_a=1$ and $\alpha_a=t-1-2h$ with $0\le h<t$. Each matched pair contributes zero to its row formula, since
\[
 \epsilon_a\epsilon_j\operatorname{sgn}(\alpha_j-\alpha_a)-\eta_{ad}
 =\epsilon_j\operatorname{sgn}(\alpha_j)-\epsilon'_d=0.
\]
The remaining $t$ rows all have positive sign, so
\begin{equation}\label{eq:unmatched-weight}
 2R_a=(t-1-2h)+h-(t-1-h)=0.
\end{equation}

For $h\ge1$, let $I_{h,\epsilon,\epsilon'}$ and $J_{h,\epsilon,\epsilon'}$ consist of the matched row and column indices with signs $(\epsilon,\epsilon')$ and $|R_a|\ge h$. Their cardinalities agree. We set
\begin{equation}\label{eq:minors}
 P=\prod_{h\ge1}\prod_{\epsilon,\epsilon'\in\{1,-1\}}
 \det X_{I_{h,\epsilon,\epsilon'},J_{h,\epsilon,\epsilon'}}.
\end{equation}
Only finitely many factors differ from one. Each factor is a nonzero generic minor, so $P\ne0$. A row $a$ occurs in exactly $|R_a|$ factors, all in the quadrant of its unique match. The same assertion holds for a column, and therefore
\begin{equation}\label{eq:minor-degrees}
 d_aP=R_aP,\qquad d'_cP=R'_cP,
 \qquad (v_a+d_a)P=\Lambda_aP,\quad(v'_c+d'_c)P=\Lambda'_cP.
\end{equation}

The parameters have successive gaps at least one. For consecutive indices $a<b$ in one compact sign block,
\[
 \Lambda_a-\Lambda_b
 =(\lambda_a-\lambda_b)+(b-a)-2\ge2(b-a-1)\ge0.
\]
The vacuum weight is constant on that block. Thus the sets with $R_a\ge h$ are initial segments and those with $R_a\le-h$ are final segments; the column sets satisfy the same assertion for $R'_c$. For $\epsilon_a=\epsilon_b$ and $a<b$, the compact raising operator is
\[
 D_{ab}=\sum_{\eta_{ac}=1}X_{ac}\partial_{X_{bc}}
       -\sum_{\eta_{ac}=-1}X_{bc}\partial_{X_{ac}}.
\]
For a minor $\Delta_{I,J}=\det X_{I,J}$ and distinct $u,v$,
\[
 \sum_{c\in J}X_{uc}\partial_{X_{vc}}\Delta_{I,J}
 =\begin{cases}
 0,&v\notin I,\\
 \det X_{I,J}[\text{row }v\leftarrow\text{row }u],&v\in I.
 \end{cases}
\]
In a summand of $D_{ab}$, $(u,v)=(a,b)$ on an initial segment and $(u,v)=(b,a)$ on a final segment. Thus $v\in I$ implies $u\in I$, and the replacement determinant has two equal rows. Hence $D_{ab}P=0$. For $\epsilon'_c=\epsilon'_d$ and $c<d$, the column operator
\[
 D'_{cd}=\sum_{\eta_{ac}=-1}X_{ac}\partial_{X_{ad}}
        -\sum_{\eta_{ac}=1}X_{ad}\partial_{X_{ac}}
\]
vanishes by the identical column-replacement calculation. Together with Equation~\eqref{eq:minor-degrees}, these equations prove the highest-weight assertion.
\end{proof}

For opposite column signs, one of the two variables below is absent from $P$; the analogous assertion holds for opposite row signs. Thus
\begin{equation}\label{eq:paired-fock}
 \partial_{X_{ac}}\partial_{X_{ad}}P=0\quad(\epsilon'_c=-\epsilon'_d),
 \qquad
 \partial_{X_{ac}}\partial_{X_{bc}}P=0\quad(\epsilon_a=-\epsilon_b).
\end{equation}
Column compact transformations mix derivatives only within a column sign block, so the first equations hold on the column compact span of $P$. Row compact transformations preserve the second equations. We take the column Borel opposite to the source Borel; the column highest line then equals the dual of the selected source line. We retain the prescribed nonzero multiple of Equation~\eqref{eq:minors}.

\section{Local factors on the boundary}\label{sec:factors}
Let $S,T$ have ranks $a,b$, where $b>a$, in the fixed finite frames. At a split place the matrix polarization is $M_{b,a}(F_v)$. For the determinant-character multiplier $\chi_v(g,h)$, the full action is
\[
 (\omega_v(g,h)f)(X)
 =\chi_v(g,h)|\det g|_v^{b/2}|\det h|_v^{-a/2}f(h^{-1}Xg).
\]
We give $M_{b,a}(\OO_v)$ additive volume one and $\GL_a(\OO_v)$ Haar volume one. At a marked split factor we take
\begin{equation}\label{eq:cell}
 I_{b,a}=\binom{I_a}{0_{b-a,a}},\qquad
 C_v=I_{b,a}+\varpi_vM_{b,a}(\OO_v),\qquad f_v=\mathbf1_{C_v}.
\end{equation}
At unmarked factors we take the unit vacuum.

\begin{lemma}\label{lem:sharp}
For an integer $h\ge1$ let $q=|k_v|$, $C_v(h)=I_{b,a}+\varpi_v^h M_{b,a}(\OO_v)$, $f_h=\mathbf1_{C_v(h)}$ and $K_v(h)=\ker(\GL_a(\OO_v)\to\GL_a(\OO_v/\varpi_v^h))$. If the full character is trivial on $K_v(h)$, then
\[
 c_v(g):=\langle f_h,\omega_v(g,1)f_h\rangle
 =q^{-hab}\mathbf1_{K_v(h)}(g),\qquad
 \int c_v(g)\pi_v(g)\,dg=\frac{q^{-hab}}{|\GL_a(\OO_v/\varpi_v^h)|}I
\]
on the $K_v(h)$-invariants of any unitary representation $\pi_v$.
For $h=1$ we recover the cell in Equation~\eqref{eq:cell}.
\end{lemma}
\begin{proof}
If $X,Xg\in C_v(h)$ and $X_0$ denotes the top $a\times a$ block of $X$, then
\[
 X_0,X_0g\in I_a+\varpi_v^hM_a(\OO_v),\qquad
 g=X_0^{-1}(X_0g)\in K_v(h).
\]
Conversely, $g\in K_v(h)$ gives $C_v(h)g=C_v(h)$, $|\det g|_v=1$ and $\chi_v(g,1)=1$. Hence
\[
 c_v(g)=\chi_v(g,1)|\det g|_v^{b/2}
        \operatorname{vol}(C_v(h)\cap C_v(h)g^{-1})
       =q^{-hab}\mathbf1_{K_v(h)}(g).
\]
Since $\operatorname{vol}K_v(h)=|\GL_a(\OO_v/\varpi_v^h)|^{-1}$, the normalized average
\[
 P_{K_v(h)}=|\GL_a(\OO_v/\varpi_v^h)|\int_{K_v(h)}\pi_v(k)\,dk
\]
is the orthogonal projector onto the principal invariants, and the integral in the statement equals $q^{-hab}|\GL_a(\OO_v/\varpi_v^h)|^{-1}P_{K_v(h)}$.
\end{proof}

For the self-dual additive measure at a marked split place we set $\mathfrak v_v=\operatorname{vol}_{\rm sd}(M_{b,a}(\OO_v))$. Since $dX_{\rm sd}=\mathfrak v_v dX$ for the unit-volume measure of Lemma~\ref{lem:sharp}, the local coefficient and its integral become
\begin{equation}\label{bint:lower-volume}
 c_v^{\rm sd}(g)=\mathfrak v_v q_v^{-ab}\mathbf1_{K_v(1)}(g),\qquad
 \int c_v^{\rm sd}(g)\pi_v(g)\,dg
 =\frac{\mathfrak v_v q_v^{-ab}}{|\GL_a(k_v)|}I.
\end{equation}
The positive factor $\mathfrak v_v$ does not include the Levi class volume.

\begin{lemma}\label{lem:realpositive}
Let $\pi$ be a discrete series of a real unitary group of rank $a$, $e$ a selected unit highest vector in its lowest compact type $\tau$, and $P$ a nonzero Fock polynomial on the corresponding dual line in a Hom model of opposite rank $b>a$. Assume that its compact span satisfies the opposite-sign paired derivative equations for every source boost. Then
\begin{equation}\label{eq:realpositive}
 \int\langle e,\pi(g)e\rangle\langle P,\omega(g)P\rangle\,dg>0.
\end{equation}
\end{lemma}
\begin{proof}
We denote the source compact group by $K$ and set $d_\tau=\dim\tau$ and $W=\operatorname{span}\omega(K)P$. We use the antiunitary intertwiner $J:\tau\to W$ with $Je=P/\|P\|$. For a positive Cartan element $a_s$, the compressed operators are
\[
 A_s=\operatorname{pr}_\tau\pi(a_s)|_\tau,\qquad
 B_s=J^{-1}\operatorname{pr}_W\omega(a_s)|_WJ.
\]
For the decreasing Harish--Chandra parameter $\lambda$ of $\pi$, the diagonal Cartan is compact and its upper triangular Borel $\mathfrak b$ is theta-stable. The inducing weight and bottom compact weight satisfy
\[
 \mu=\lambda-\rho\in\Z^a,\qquad
 \langle\mu+\rho,e_i-e_j\rangle=\lambda_i-\lambda_j>0\quad(i<j),\qquad
 \Lambda=\mu+2(\rho-\rho_c).
\]
Thus $\pi=A_{\mathfrak b}(\mu)$ lies in the good range, with bottom type $\tau$ of highest weight $\Lambda$. We normalize $dk$ to mass one and write
\[
 ka_s^{1/2}=n(k,s)t(k,s)u(k,s),\qquad h(k,s)=t(k,s)^2,
\]
where $n$ is upper unipotent, $t$ is positive diagonal and $u\in U(a)$. For $h=\operatorname{diag}(h_i)$ put $h^\eta=\prod_i h_i^{\eta_i}$. Since the determinant character on the upper nilradical has weight $2\rho$, its product with the inducing character is $h^{2\rho+\mu}=h^{\lambda+\rho}>0$. With $P_\Lambda$ the orthogonal projector onto $\C e$, Sun's integral formula \cite[Theorem~6.3 and Equation~(26)]{Sun} gives
\begin{equation}\label{eq:lowest-type-positive-integral}
 \begin{aligned}
 A_s&=d_\tau\int_Kh(k,s)^{\lambda+\rho}\tau(k)^{-1}P_\Lambda\tau(k)\,dk,\\
 \langle v,A_sv\rangle
 &=d_\tau\int_Kh(k,s)^{\lambda+\rho}|\langle e,\tau(k)v\rangle|^2\,dk>0
 \qquad(v\ne0).
 \end{aligned}
\end{equation}
The strict inequality follows because the $K$-span of $e$ is the irreducible space $\tau$.

For one pair of Fock variables put $Q_+=XY$, $Q_-=\partial_X\partial_Y$ and $H=X\partial_X+Y\partial_Y+1$. Their commutators and the corresponding operator identity are
\begin{align}
 [Q_-,Q_+]&=H,\qquad [H,Q_\pm]=\pm2Q_\pm,\notag\\
 e^{s(Q_+-Q_-)}&=e^{\tanh(s)Q_+}(\cosh s)^{-H}e^{-\tanh(s)Q_-}.\label{eq:fock-boost}
\end{align}
Writing $F(s)$ for the right side and $t=\tanh s$, we have $F(0)=I$ and
\[
 F'(s)F(s)^{-1}
 =(1-t^2)Q_+-t(H-2tQ_+)-(Q_--tH+t^2Q_+)=Q_+-Q_-.
\]
For signature $(p,q)$ with $p\ge q$, the Cartan parameters are $s_1\ge\cdots\ge s_q\ge0$. Each source boost acts on $b$ disjoint variable pairs, with $s_h$ or $-s_h$ according to the target row sign. With $\mathcal N_h$ their total degree operator, Fischer adjointness $Q_+^*=Q_-$ and the derivative hypothesis give, for $U,V\in W$,
\begin{equation}\label{eq:fock-compression}
 \langle U,\omega(a_s)V\rangle
 =\langle U,D_sV\rangle,\qquad
 D_s=\prod_{h=1}^q(\cosh s_h)^{-(\mathcal N_h+b)},\qquad
 0<D_s\le\prod_h(\cosh s_h)^{-b}I.
\end{equation}
Consequently $B_s>0$.

For an orthonormal basis of $\tau$, compact Schur orthogonality reads
\[
 \int_K\tau(k)_{ij}\overline{\tau(k)_{uv}}\,dk
 =\frac{\delta_{iu}\delta_{jv}}{d_\tau}.
\]
Applying it to the two compact factors in $g=k_1a_sk_2$, and using $B_s=B_s^*$, gives
\begin{equation}\label{eq:compact-positive-average}
 \begin{aligned}
 &\int_{K\times K}\langle e,\pi(k_1a_sk_2)e\rangle
       \langle P,\omega(k_1a_sk_2)P\rangle\,dk_1\,dk_2\\
 &\hspace{12mm}=\frac{\|P\|^2}{d_\tau^2}\sum_{i,j}(A_s)_{ij}\overline{(B_s)_{ij}}
 =\frac{\|P\|^2}{d_\tau^2}\operatorname{tr}(B_s^{1/2}A_sB_s^{1/2})\ge0.
 \end{aligned}
\end{equation}
At $s=0$, this average equals $\|P\|^2/d_\tau>0$, so it remains positive near zero.

Equation~\eqref{eq:fock-compression} bounds the oscillator coefficient uniformly on compact translates. The restricted roots of $U(p,q)$ have multiplicities $2$ for $e_i\pm e_j$, $2(p-q)$ for $e_i$, and $1$ for $2e_i$. Therefore, with $S=\sum_hs_h$,
\[
 \rho(s)=\sum_{h=1}^q(a-2h+1)s_h\le(a-1)S,\qquad
 \delta(s)\ll e^{2\rho(s)},\qquad
 |\langle e,\pi(k_1a_sk_2)e\rangle|\ll(1+S)^Me^{-\rho(s)}.
\]
The last inequality is the tempered matrix-coefficient bound. Thus
\begin{align*}
 \delta(s)|\langle e,\pi(g)e\rangle\langle P,\omega(g)P\rangle|
 &\ll(1+S)^M e^{\rho(s)}\prod_h(\cosh s_h)^{-b}\\
 &\ll(1+S)^M e^{-(b-a+1)S},
\end{align*}
which is integrable. The nonnegative compact average in Equation~\eqref{eq:compact-positive-average} has positive integral. The Iwasawa height contributes at most $e^{c|\Re z|S}$ to the flat doubling section at a displacement $z$ from the evaluation parameter. The same bound proves convergence for $c|\Re z|<b-a+1$, so the ordinary integral equals its local zeta value.
\end{proof}

\begin{lemma}\label{lem:edgeH}
On the inclusion model, with the common stage character and unramified rank corrections on the chosen factors, the ordinary theta arrow intertwines $H$ on the adjacent principal-level spaces.
\end{lemma}
\begin{proof}
For an integral lift $k_0$ of $h\in\GL_r(k_w)$, we set $k_j=\operatorname{diag}(k_0,I_{jt_0})$ with its conjugate dual. Then
\begin{equation}\label{eq:inclusion-equivariance}
 k_{j+1}I_{r+(j+1)t_0,r+jt_0}=I_{r+(j+1)t_0,r+jt_0}k_j,
 \qquad \det k_{j+1}=\det k_j.
\end{equation}
Both determinants are units. The common stage character has quotient one, and the unramified rank characters are trivial on these units. Hence, for the cell of Equation~\eqref{eq:cell},
\[
 k_{j+1}^{-1}C_vk_j=C_v,\qquad \omega_v(k_j,k_{j+1})f_v=f_v.
\]
Writing $\theta(g,h)$ for the theta kernel with this tensor, we obtain
\[
 \theta(gk_j,hk_{j+1})=\theta(g,h),\qquad
 \theta(g,hk_{j+1})=\theta(gk_j^{-1},h).
\]
Right invariance of the quotient measure now gives
\begin{align*}
 (\mathcal R(k_{j+1})a_{0,j}z)(h)
 &=\int\theta(gk_j^{-1},h)z(g)\,dg\\
 &=\int\theta(u,h)z(uk_j)\,du
 =(a_{0,j}\mathcal R(k_j)z)(h).
\end{align*}
Two integral lifts differ by the principal kernel, so this identity depends only on $h$. The real integral in Equation~\eqref{eq:compact} commutes with the finite translations.
\end{proof}

\Needspace{7\baselineskip}

\section{Direct injectivity on the boundary}\label{sec:direct}
We use the lower chain and write
\[
 t=t_0=5r,\qquad n_j=n_j^-=r+jt,\qquad
 \epsilon_j=n_j\bmod2,\qquad s_0=t/2,\qquad s_*=(t+1)/2.
\]
Since $r$ is odd, $\epsilon_0=1$ and $\epsilon_j+\epsilon_{j+1}=1$.

\subsection*{Global characters and the exact splitting}
We write $C=S_0\cup S_1$ and $U(1)=\ker(N_{E/F})$, and fix the order-$q_2$ characters $\omega_v$ at $v\in C$. The stage character $\nu_i$ on $U(1)(F)\backslash U(1)(\A_F)$ has local data
\[
 \nu_{i,\tau}(z)=z^{-w_{i,\tau}},\qquad \nu_i|_{U(1)(\OO_v)}=\begin{cases}
 \omega_v^i&v\in C,\\ 1&v\notin C.
 \end{cases}
\]
The moving labels $\xi$ have finite order, weight zero, and exact split tame support $Q_\xi$ disjoint from $C$ and the places above $N_{\rm lev}$. At each $v\in Q_\xi$, the powers $\xi_v^i$ for $1\le i\le m$ are nontrivial. The reference label $1$ has empty support. We use this entire family, with coefficient orientations at every prime.

For Sections~\ref{sec:cm}--\ref{sec:last} we use the admissible pairs
\begin{equation}\label{eq:manual-1-1}
 \mathscr A_{\rm ar}=\{(\xi,\iota):\iota\mid\ell,\quad\ell\nmid q_\xi\},
 \qquad q_\xi=\Nm Q_\xi .
\end{equation}
Here $Q_\xi$ denotes the product of the selected moving primes. The realization itself works at every coefficient prime. Condition~\eqref{eq:manual-1-1} holds in both orientations and always permits $1$. Regularity in Theorem~\ref{thm:D} imposes the simultaneous tests discussed in Section~\ref{sec:regular}.
\begin{lemma}\label{lem:characters}
The global characters just specified exist. There is a unitary Hecke character $\upsilon$ of $E$, unramified at every finite place, with infinity type $z/|z|$ at $\Phi$ and restriction $\eta_{E/F}$ to $\A_F^\times$. For the fixed such character there is a character $\upsilon_1$ of the norm-one torus with $\upsilon_1(z/\bar z)=\upsilon(z)^2$.
\end{lemma}
\begin{proof}
The field $E\subset\Q(\zeta_{q_1d})$ has $\mu(E)=\mu_{q_1}$, since an additional factor $d$ would force $\Q(\zeta_d)\subset E$, whereas $[E:\Q(\zeta_{q_1})]=2<d-1$. For $a\in\OO_E^\times$, $N_{E/K}a\in\{1,-1\}$. At a prime of $K$ over $3$, each extension has even ramification degree (it contains $\zeta_3$), so every local unit norm reduces to one in $\mathbb F_3^\times$. Hence
\[
 \overline{N_{E_w/K_{\mathfrak p}}a}
 =N_{k_w/\mathbb F_3}(\bar a)^{e(w/\mathfrak p)}=1,
 \qquad N_{E/K}a\in\{\pm1\}\cap(1+3\OO_K)=\{1\}.
\]
On principal ideals and on ideals from $F$, respectively, prescribe
\[
 \upsilon_f((a))=(N_{E/K}a/|N_{E/K}a|)^{-1},\qquad
 \upsilon_f(\mathfrak b\OO_E)=\eta_{E/F,f}(\mathfrak b).
\]
If $\mathfrak b\OO_E=(a)$ and $\mathfrak b$ is prime to $3$, then
\[
 (N_{E/K}a)\OO_K=(N_{F/\Q}\mathfrak b)\OO_K,\qquad
 N_{E/K}a=\varepsilon N_{F/\Q}\mathfrak b\equiv1\pmod3,
 \quad\varepsilon\in\{\pm1\}.
\]
Since $E=F(\zeta_3)$, we have $\eta_{E/F,f}(\mathfrak b)=\varepsilon$. For arbitrary $\mathfrak b$ we choose $c\in F^\times$ such that $c\mathfrak b$ is prime to $3$ and use
\[
 \frac{|N_{E/K}c|}{N_{E/K}c}
 =\operatorname{sgn}(N_{F/\Q}c)
 =\eta_{E/F,\infty}(c)=\eta_{E/F,f}((c)).
\]

The prescriptions therefore agree on their intersection. Divisibility of the unit circle extends the character to the fractional ideal group. The real type gives the global $\upsilon$ with
\[
 \upsilon|_{\A_F^\times}=\eta_{E/F},\qquad
 \upsilon(\bar z)=\upsilon(z)^{-1},\qquad \upsilon_1(z/\bar z)=\upsilon(z)^2.
\]
The last formula is independent of the lift $z$, since the kernel of $z\mapsto z/\bar z$ is $\A_F^\times$, and $\upsilon^2|_{\A_F^\times}=\eta_{E/F}^2=1$.

For a generator $g$ of $\mathbb F_{p_i}^\times$ and an order-$q_2$ character $\omega_v(g)=e^{2\pi i c/q_2}$,
\[
 \omega_v(g^{(p_i-1)/q_1})=e^{2\pi i c(p_i-1)/(q_1q_2)}=1,
 \qquad q_1\mid q_2,\quad q_2^2\mid p_i-1.
\]
Thus each $\omega_v$ kills $\mu(E)$. For $u\in\mu(E)$ we also have
\[
 \prod_{\tau\in\Phi}\tau(u)^{-w_{i,\tau}}
 =\prod_{\tau\in\Phi}\tau(u)^{-\kappa_\tau}
   (N_{E/K}u)^{-(i+1/2)\Delta}=1,
 \qquad q_1\mid\kappa_\tau,\quad\Delta/2\in\Z.
\]
With $T=\U(1)$ and $K_T=\prod_{v<\infty}T(\OO_v)$, the compatibility subgroup and the class quotient are
\[
 T(F)\cap T(F_\infty)K_T=\mu(E),\qquad
 T(\A_F)/T(F)T(F_\infty)K_T\ \text{finite}.
\]
We extend the compatible unit and real characters across this finite quotient to obtain $\nu_i$. For weight-zero finite-order data we choose roots of unity in the extension, so $\xi$ also has finite order.

A split rational prime $p\equiv1\pmod{q_2^2}$ outside any fixed finite set admits a residue character of order $q_2>m$. We fix these extensions for the family.
\end{proof}

For $0\le j<m$ we set $\mu_j=\nu_{j+1}\xi^{j+1}$, $C_j=\mu_j^{\rm bc}$ with $\nu^{\rm bc}(z)=\nu(z/\bar z)$. On $\Hom_E(S,T)$ of ranks $(a,b)=(n_j,n_{j+1})$, the full action is
\begin{equation}\label{eq:fullpair}
 \Omega_j(g,h)=\frac{(\mu_j\upsilon_1^{\lfloor a/2\rfloor})(\det h)}{(\mu_j\upsilon_1^{\lfloor b/2\rfloor})(\det g)}\,\omega_0(h\,\cdot\, g^{-1}).
\end{equation}
Here $\omega_0$ denotes the signed oscillator on the full Hom space. We set $\mathfrak j=(\sqrt{-d})^{-1}$, $\beta=(1+\sqrt{-d})/2$, $\zeta=\zeta_{q_1}$ and $P_1=\Phi_{q_1}$. The finite scale and alternating form are
\[
 \alpha_w=\begin{cases}P_1'(\zeta)^{-1}&w\mid q_1,\ \beta\in\mathfrak p_w,\\1&\text{otherwise},\end{cases}
\]
\noindent
We set $\mathfrak a_0=E\cap\alpha\widehat{\OO}_E$. With $P=P_1=\Phi_{q_1}$ we have $\OO_E=\OO_K[\zeta]$ and $\mathfrak d_{E/K}=(P'(\zeta))$ by coprimality of the discriminants.
Every prime dividing $q_1$ divides $\beta\bar\beta=(d+1)/4$, and $\beta+\bar\beta=1$. At $w\mid q_1$ exactly one of $\beta$ and $\bar\beta$ belongs to $\mathfrak p_w$. Thus exactly one of the two local factors $\mathfrak a_{0,w}$ and $\overline{\mathfrak a_0}_w$ equals $P'(\zeta)^{-1}\mathcal O_{E_w}$ and the other equals $\mathcal O_{E_w}$. The different divides $(q_1)$, as follows from
\[
 T^{q_1}-1=P(T)Q_1(T),\qquad q_1\zeta^{q_1-1}=P'(\zeta)Q_1(\zeta),\quad Q_1\in\Z[T].
\]
At $w\nmid q_1$ the relative different is trivial. Multiplying the ideals locally and using the definition of the inverse different gives
\begin{equation}\label{c5:eq:cm-ideal}
 \mathfrak a_0\bar{\mathfrak a}_0=\mathfrak d_{E/K}^{-1},\qquad
 q_1\mathfrak a_0\subseteq\mathcal O_E\subseteq\mathfrak a_0,
 \qquad \operatorname{Tr}_{E/K}(\mathfrak a_0\bar{\mathfrak a}_0)\subseteq\mathcal O_K.
\end{equation}
\begin{equation}\label{eq:alternating}
 \begin{gathered}
 [X,Y]=\operatorname{Tr}_{E/F}(\mathfrak j\,\tr(J_S^{-1}X^*J_TY)),\\
 \psi_F=\psi_\Q\circ\operatorname{Tr}_{F/\Q},\qquad \psi_{\Q,\infty}(u)=e^{-2\pi i u}.
 \end{gathered}
\end{equation}
The symmetric law is $\rho(X)\rho(Y)=\psi_F([X,Y]/2)\rho(X+Y)$. In the orthonormal Hom frames the finite lattice is $\alpha_w M_{b,a}(\OO_{E_w})$. At infinity the Gaussian coefficient is
\[
 \exp\left(-\frac{s_\infty^2}{2}\sum_{a,c}|X_{ac}|^2\right),\qquad s_\infty^2=2\pi/\sqrt d.
\]
The Fock coordinates are the signed creation variables. Let $\mathcal T_j$ be the rational Heisenberg-invariant functional with the fixed phase and probability square-mean normalization.

For the prescribed multiple $P_j$ of Equation~\eqref{eq:minors} and the finite tensor $f_{j,\xi}$ of Equation~\eqref{eq:cell} and unmarked vacua, the arrows are
\begin{equation}\label{eq:arrows}
 \begin{aligned}
 a_{0,j}z(h)&=\int_{[\U(Y_j)]}\mathcal T_j\big(\Omega_j(g,h)(P_j\otimes f_{j,\xi})\big)z(g)\,dg,\\
 L_{j,\xi}&=|\GL_{n_j}(R_\xi)|a_{0,j}.
 \end{aligned}
\end{equation}
We keep the Haar measures fixed. At a marked factor the dual translate multiplies the lattice indicator by $\psi_\varpi(X\cdot D)$. The finite projection
\[
 \begin{aligned}
 |k_v|^{-ab}\sum_{D\in M_{b,a}(k_v)}\psi_\varpi((X-I_{b,a})\cdot D)
 &=\prod_{u=1}^b\prod_{v'=1}^a
   \left(|k_v|^{-1}\sum_{d\in k_v}\psi_\varpi((X-I_{b,a})_{uv'}d)\right)\\
 &=\mathbf1_{X\equiv I_{b,a}\ (\varpi)}
 \qquad(X\in M_{b,a}(\OO_v))
 \end{aligned}
\]
is the inclusion indicator on the integral lattice. Thus the finite vector in Equation~\eqref{eq:arrows} has the normalization of Equation~\eqref{eq:cell}.
\begin{proposition}[Exact local models]\label{prop:splitting}
The arrow in Equation~\eqref{eq:arrows} is the standard theta lift of the transported contragredient on the dual source, with the source parameters of Equation~\eqref{eq:node} and splitting characters
\begin{equation}\label{eq:boundary-splitting}
 A_j=C_j\upsilon^{-\epsilon_j},\qquad B_j=C_j\upsilon^{-\epsilon_{j+1}}.
\end{equation}
The characters $A_j,B_j$ attach to the source and target, respectively. At every unmarked finite place the vacuum in Equation~\eqref{eq:arrows} gives the normalized spherical doubling section.
\end{proposition}
\begin{proof}
In the standard convention linear in the first argument, we equip $T$ with the reversed sesquilinear form and $S^*$ with the induced skew-Hermitian form multiplied by $-\mathfrak j$. The tensor identifies with $\Hom(S,T)$, and the trace convention of \cite[\S2.2]{IchinoReal} gives
\[
 \begin{aligned}
 \operatorname{Tr}_{E/F}(-\mathfrak j\,\overline{\tr(J_S^{-1}X^*J_TY)})
 &=\operatorname{Tr}_{E/F}\!\left(\overline{\mathfrak j\,\tr(J_S^{-1}X^*J_TY)}\right)\\
 &=\operatorname{Tr}_{E/F}(\mathfrak j\,\tr(J_S^{-1}X^*J_TY))=[X,Y].
 \end{aligned}
\]
The source automorphism is $g\mapsto g^{-t}$. The bilinear integral uses the contragredient of the input; the dual automorphism inverts its real weights and unramified parameters again. The two inversions restore the source parameters.

\emph{Split places.} For $D:X\mapsto hXg^{-1}$ the signed Schr\"odinger operator is
\[
 \omega_0(D)f(X)=\upsilon_w(\det D)^{-1}|\det D|_w^{-1/2}f(D^{-1}X),
 \qquad \det D=(\det h)^a(\det g)^{-b}.
\]
For general ranks $r,s$ of $S,T$ use the splitting character $\upsilon$ of Lemma~\ref{lem:characters} and put $\beta[j](z)=\beta(z/\bar z)\upsilon(z)^{-j}$. In the oscillator of Equation~\eqref{eq:alternating} write $A_0,B_0$ for the norm-one twists on the target and inverse source, respectively. At a split place, with the ordinary local norm, we have
\begin{equation}\label{eq:split}
 \omega_{A_0,B_0}^{r,s}(g,h)f(Z)=
 \frac{A_0[r](\det h)}{B_0[s](\det g)}
 \frac{|\det g|^{s/2}}{|\det h|^{r/2}}f(h^{-1}Zg).
\end{equation}
Kudla's split formula \cite{Kudla} has character multiplier $A_j(\det h)B_j(\det g)^{-1}$. Since $\upsilon_1^{\rm bc}=\upsilon^2$,
\begin{align*}
 (\mu_j\upsilon_1^{\lfloor a/2\rfloor})^{\rm bc}\upsilon^{-a}
 &=C_j\upsilon^{2\lfloor a/2\rfloor-a}=A_j,\\
 (\mu_j\upsilon_1^{\lfloor b/2\rfloor})^{\rm bc}\upsilon^{-b}
 &=C_j\upsilon^{2\lfloor b/2\rfloor-b}=B_j.
\end{align*}
These identities hold on all ideles, including uniformizers. On $\A_F^\times$ we have
\[
 C_j=1,\qquad A_j=\eta_{E/F}^{\epsilon_j}=\eta_{E/F}^{a},\qquad
 B_j=\eta_{E/F}^{\epsilon_{j+1}}=\eta_{E/F}^{b}.
\]

\emph{Finite lattices.} Coprimality of the discriminants gives
\[
 \OO_E=\OO_K[\zeta],\qquad \mathfrak d_{E/K}=(P_1'(\zeta)).
\]
For $w\mid q_1$, exactly one of $\beta,\bar\beta$ lies in $\mathfrak p_w$. The tower formula gives
\begin{equation}\label{eq:selfdual}
 (\alpha\bar\alpha)\widehat\OO_E=\mathfrak d_{E/K}^{-1}\widehat\OO_E,
 \qquad (\mathfrak j\alpha\bar\alpha)\widehat\OO_E=\mathfrak d_{E/\Q}^{-1}\widehat\OO_E.
\end{equation}
For a rational prime $p$, let $L_p=\alpha M_{b,a}(\OO_E\otimes\Z_p)$ in the frames of Lemma~\ref{lem:finiteframes}. Its dual for $\psi_F([\ ,\ ])$ is
\begin{equation}\label{eq:hom-lattice-dual}
 \begin{aligned}
 L_p^\#
 &=\{Y:\mathfrak j\bar\alpha Y\in
       M_{b,a}(\mathfrak d_{E/\Q}^{-1}\otimes\Z_p)\}\\
 &=\mathfrak j^{-1}\bar\alpha^{-1}
       M_{b,a}(\mathfrak d_{E/\Q}^{-1}\otimes\Z_p)
 =L_p.
 \end{aligned}
\end{equation}
This calculation includes $p=N_{\rm lev}$. At an inert place of odd residue characteristic we write
\[
 \mathfrak j\alpha\bar\alpha=c_v\mathfrak j_0,
 \qquad c_v\in F_v^\times,\quad \bar{\mathfrak j}_0=-\mathfrak j_0,\quad \mathfrak j_0\in\OO_{E_v}^\times.
\]
By Equation~\eqref{eq:selfdual} the character $u\mapsto\psi_{F,v}(c_vu)$ has conductor $\OO_{F_v}$. The scaled coordinates use this character and the skew form $-\mathfrak j_0$. Both Heisenberg characters coincide; the groups and their integral subgroups remain the same.

\emph{The signed action.} The full Hermitian Hom space (in the reversed convention) and the skew line $-\mathfrak j$ form a rank-one dual pair with line splitting character $\upsilon^{-1}$. Its standard finite splitting fixes the lattice vector $V_0$ on the integral subgroup. At a split place write $D$ for the action on the matrix Lagrangian and $L$ for its integral lattice. The pairing is linear in its second argument. The substitution formula gives
\begin{align*}
 \langle V_0,\omega_0(g)V_0\rangle
 &=\upsilon_w(\det D)^{-1}|\det D|_w^{-1/2}\operatorname{vol}(L\cap DL)\\
 &=\prod_{w'\mid v}(\upsilon_{w'}(\varpi_{w'})^{-1}q_{w'}^{1/2})^{-s_{w'}},
\end{align*}
where $s_{w'}$ sums the negative elementary-divisor lengths at $w'$. Indeed, if $d_i$ are the elementary-divisor valuations of $D$, then $s_w=\sum_i(-d_i)_+$, $s_{\bar w}=\sum_i(d_i)_+$ and $\operatorname{vol}(L\cap DL)=q_w^{-s_{\bar w}}$. An inert Cartan representative has paired valuations $\pm d_i$, $d_i\ge0$, and $D=\sum_i d_i$. In each hyperbolic plane the Levi formula on an isotropic line gives the factor $\upsilon(\varpi_v)^{\pm d_i}=(-1)^{d_i}$ and the lattice overlap $q_E^{-d_i/2}$. The residual anisotropic line is fixed. Hence
\[
 \langle V_0,\omega_0(g)V_0\rangle=(-1)^Dq_E^{-D/2}.
\]
Cartan decomposition extends this formula to the group. It agrees with the prescribed coefficient for $s_w=D$.

At infinity the compact factor contributes $\det(k_{--})^{-1}$ and a boost of length $u$ contributes $(\cosh u)^{-1}$ by Lemma~\ref{lem:realpositive}. Their product in Cartan coordinates gives $\det(g_{--})^{-1}$. All these vacuum coefficients are nonzero. Stone--von Neumann uniqueness, applied to the covariance and the coefficient, identifies the signed operator with the rank-one construction.

At an inert place the ratio $\delta$ of the two splittings is a character trivial on the maximal integral subgroup $K$. In a hyperbolic plane with Gram matrix $J_H=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ we set
\begin{equation}\label{eq:unitary-root-matrices}
 u_+(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\quad
 u_-(x)=\begin{pmatrix}1&0\\x&1\end{pmatrix},\quad
 a(t)=\begin{pmatrix}t&0\\0&t^{-1}\end{pmatrix},
 \qquad x+\bar x=0,\quad t\in F_v^\times.
\end{equation}
Each matrix $g$ in Equation~\eqref{eq:unitary-root-matrices} satisfies $g^*J_Hg=J_H$ and $\det g=1$. For $\varpi\in F_v$ a uniformizer,
\[
 a(t)u_\pm(x)a(t)^{-1}=u_\pm(t^{\pm2}x),\qquad
 \delta(u_\pm(x))=\delta(u_\pm(\varpi^{\pm2n}x))=1,
\]
where we choose $n\in\Z$ with $\pm2n+v_E(x)\ge0$. For $x\ne0$ with $x+\bar x=0$, direct multiplication gives
\begin{equation}\label{eq:unitary-cartan-word}
 \begin{aligned}
 w(x)&=u_+(x)u_-(-x^{-1})u_+(x)
      =\begin{pmatrix}0&x\\-x^{-1}&0\end{pmatrix},\\
 a(t)&=w(tx)w(x)^{-1},\qquad \delta(a(t))=1.
 \end{aligned}
\end{equation}
The self-dual Hermitian lattice has a Witt decomposition into hyperbolic planes and a residual anisotropic line, when the rank is odd. Its Cartan representatives are
\[
 g=k_1\bigl(a(\varpi^{d_1})\oplus\cdots\oplus a(\varpi^{d_s})\oplus1_{Y_{\rm an}}\bigr)k_2,
 \qquad k_1,k_2\in K,\quad d_i\ge0.
\]
Thus $\delta(g)=1$ by Equation~\eqref{eq:unitary-cartan-word}; the compact rank-one case has $K=\U(1)(F_v)$. The unramified rank twists in Equation~\eqref{eq:boundary-splitting} give the same comparison in either parity.

At split places, including those above $2$, the lattice is a product of a Lagrangian and its trace dual. Integral substitutions fix its indicator, and corrected translates give the additive characters of Equation~\eqref{eq:cell}.

\emph{Real tensors.} The form $-\mathfrak j=i/\sqrt d$ has the source signature. Positive scaling of the skew form transports the Gaussian and signed creation variables by the Heisenberg intertwiner. The character is the negative exponential of \cite[\S4.1]{IchinoReal}. The bare compact vacuum weights on the target rows and dual source columns are
\[
 -\#\{c:\eta_{a_0c}=-1\},\qquad -\#\{a_0:\eta_{a_0c}=-1\}.
\]
The signed variables carry the positive or negative creation weights. The determinant factors in Equation~\eqref{eq:fullpair} add $\lfloor a/2\rfloor-w$ and $\lfloor b/2\rfloor-w$ on the tensor factors. In the Fock formula \cite[Lem.~7.10]{IchinoReal} the vacuum weights consist of the signed half-differences of the opposite signatures and half the splitting exponent. Here
\[
 \lfloor a/2\rfloor-w-a/2=\frac{-2w-\epsilon_j}{2},\qquad
 \lfloor b/2\rfloor-w-b/2=\frac{-2w-\epsilon_{j+1}}{2}.
\]
These are the exponents of Equation~\eqref{eq:boundary-splitting} divided by two. On the target rows and the contragredient source columns these weights become
\begin{equation}\label{eq:real-vacuum-comparison}
 \begin{aligned}
 v_{a_0}&=\lfloor a/2\rfloor-w-\#\{c:\eta_{a_0c}=-1\}
          =\gamma-\#\{c:\eta_{a_0c}=-1\},\\
 v'_c&=-\left(\lfloor b/2\rfloor-w-\#\{a_0:\eta_{a_0c}=-1\}\right)\\
     &=\lceil b/2\rceil+w-\#\{a_0:\eta_{a_0c}=1\}
       =\gamma'-\#\{a_0:\eta_{a_0c}=1\}.
 \end{aligned}
\end{equation}
Thus the torus weights agree with Section~\ref{sec:tensors}. The ratio character of the two real actions is trivial on the determinant torus and hence on the connected unitary group.

Let $U_j$ denote the unitary Heisenberg intertwiner with these finite and real normalizations. On the one-dimensional space of rational invariant functionals we have
\[
 \mathcal T_j=\lambda_j\mathcal T_j^{\rm std}U_j,\qquad\lambda_j\ne0.
\]
On the underlying symplectic space $W$ take the additive quotient of mass one, the unit Gaussian at infinity and the normalization
\begin{equation}\label{eq:squaremean}
 \int_{W(\Q)\backslash W(\A)}
   |\mathcal T(\rho(z)F)|^2\,dz=\norm F^2.
\end{equation}
Applying this identity to both functionals gives $|\lambda_j|=1$ since $U_j$ is unitary.
We use the standard functional with phase $\lambda_j\mathcal T_j^{\rm std}$. This choice identifies Equation~\eqref{eq:arrows} literally and retains the given polynomial scalar and theta phase.

\emph{Doubling sections.} At an odd inert place the doubled lattice $L\oplus L$ has the two integral coordinates
\[
 (x_1,x_2)=(x+y/2,x-y/2),\qquad
 x=(x_1+x_2)/2,\quad y=x_1-x_2.
\]
Both changes lie in $\GL(L\oplus L)$, and for the opposite symplectic forms we have
\[
 [(x,x),(y/2,-y/2)]_{W\oplus W^-}=[x,y]_W.
\]
Equation~\eqref{eq:hom-lattice-dual} and self-dual Haar measure therefore give
\[
 \widehat{\mathbf1_L}=\vol(L)\mathbf1_{L^\#}=\mathbf1_L.
\]
At a split place, including a place above $2$, the lattice has the polarization $L_X\oplus L_X^\vee$ and
\[
 \widehat{\mathbf1_{L_X}}=\mathbf1_{L_X^\vee},\qquad
 \mathbf1_{L_X}(kX)=\mathbf1_{L_X}(X)\quad(k\in\GL(L_X)).
\]
The doubled section is consequently fixed by the maximal integral subgroup and satisfies
\[
 \Phi_v(1,s)=\langle V_0,V_0\rangle=1.
\]
These are the spherical normalization conditions also at the primes of the different and of the gluing level.
\end{proof}

\begin{lemma}[Terminal parabolic level]\label{lem:parabolic}
The composition of Equation~\eqref{eq:arrows} has the right character $\chi_\xi$ on $K_\xi$ defined in Section~\ref{sec:terminal} and intertwines the $H$-action.
\end{lemma}
\begin{proof}
At a moving split factor let
\[
 k'\equiv\begin{pmatrix}k&*\\0&D\end{pmatrix}\pmod\varpi,
 \qquad D\in\GL_t(k_v),\qquad k'I_{b,a}\equiv I_{b,a}k\pmod\varpi,
\]
with $k$ in the preceding block parabolic. From the full character in Equation~\eqref{eq:cell} we obtain the multiplier $C_j(\det D)$, so
\[
 \mathcal T_j(\Omega_j(g,hk')f_{j,\xi})
 =C_j(\det D)\,\mathcal T_j(\Omega_j(gk^{-1},h)f_{j,\xi}),
\]
with the real polynomial understood. If $z(gk)=\chi_j(k)z(g)$, the change of variable $u=gk^{-1}$ gives
\begin{align*}
 a_{0,j}z(hk')
 &=C_j(\det D)\int\mathcal T_j(\Omega_j(gk^{-1},h)f_{j,\xi})z(g)\,dg\\
 &=C_j(\det D)\int\mathcal T_j(\Omega_j(u,h)f_{j,\xi})z(uk)\,du\\
 &=C_j(\det D)\chi_j(k)\,a_{0,j}z(h).
\end{align*}
Starting with $\chi_0=1$ on the moving integral source, we obtain
\[
 \chi_m(k)=\prod_{j=0}^{m-1}C_j(\det D_j)=\chi_\xi(k),
\]
where $D_j$ is the $j$th successive $t$-block. At chosen factors the principal kernels fix the cells, and at unmarked factors the integral groups fix the vacuum. Lemma~\ref{lem:edgeH} gives the common $H$-action with the stated level weights.
\end{proof}

\subsection*{Spherical recurrence and exceptional places}
At an unmarked finite place let $\mathcal B_{j,v}$ be the unitary-normalized base-change Satake multiset of the spherical source, including both split factors. We write
\[
 S_t=\bigoplus_{i=0}^{t-1}|\cdot|^{(t-1)/2-i}.
\]
For a nonzero spherical theta output the local recurrence is
\begin{equation}\label{eq:BCrecursion}
 \mathcal B_{j+1,v}=(\mathcal B_{j,v}\otimes A_j B_j^{-1})\boxplus(A_j\boxtimes S_t).
\end{equation}
The split type-II rule \cite[\S2.2.9]{HarrisPeriods} and Proposition~\ref{prop:splitting} give Equation~\eqref{eq:BCrecursion}. At inert places the unitary rule \cite[Cor.~2.2.7]{HarrisPeriods} gives the same recurrence; the morphism property extends it from generic Satake parameters to every point in the spherical domain \cite[Cor.~2.A.3 and proof of Cor.~2.A.11]{HarrisPeriods}.

The inert extension is unramified of odd residue characteristic, Lemma~\ref{lem:finiteframes} gives self-dual frames, and the effective character is unramified (the norm-one character is trivial on the inert integral torus). In odd rank the central unramified root is one. Equation~\eqref{eq:boundary-splitting} determines the even-rank central root, so the added string is $A_j S_t$ in both parities. We apply Equation~\eqref{eq:BCrecursion} only to a nonzero global lift.
\begin{lemma}[Local spherical zeta factors]\label{lem:localzeta}
Let $a<b$ be the source and target ranks, $t=b-a$, $s_0=t/2$, $s_*=(t+1)/2$, and $B$ the second splitting character (acting by its inverse on the source determinant) in the convention of Proposition~\ref{prop:splitting}. At an unmarked finite place with the normalized vacuum of that proposition let the actual source have Satake roots $\alpha$ satisfying $|\alpha|\le q_E^{(t-1)/2}$, with $q_E$ the residue cardinality of the relevant factor of $E$. Then the local zeta integral of the vacuum and the unit source spherical line converges at $s_0=t/2$ and equals
\begin{equation}\label{eq:zeta}
 Z_v(s_0)=\frac{L_v(s_*,\mathcal B_v\otimes B^{-1})}
 {\prod_{i=1}^{a}L_v(2s_0+i, B^{-1}|_{F_v^\times}\eta_{E_v/F_v}^{a+i})}\ne0 .
\end{equation}
For an initial unitary spherical source of rank $R\le t$, the bound holds by the trivial-representation exponent. Any recurrence of the form in Equation~\eqref{eq:BCrecursion} with unitary twists and strings of length $t$ preserves it.
\end{lemma}
\begin{proof}
Macdonald's spherical function formula \cite{Macdonald} bounds the real exponents of a bounded spherical function by the convex hull of the Weyl orbit of $\rho$, the trivial-representation exponent. At a singular parameter we restrict the finite Weyl sum to a generic complex line through the parameter. The pole orders of its rational coefficients do not depend on the Cartan element. The constant Laurent coefficient introduces at most polynomial factors in the Cartan length. On base change the trivial rank-$n$ parameter has exponents $(n-1)/2,\ldots,(1-n)/2$. Thus initially
\[
 |\alpha|\le q_E^{(R-1)/2}\le q_E^{(t-1)/2}.
\]
Equation~\eqref{eq:BCrecursion} preserves the bound, since its twists are unitary and the new exponents have modulus at most $(t-1)/2$.

We set $M_0=(t-1)/2$. At a split place, unitarity gives $\pi_v^\vee\simeq\overline{\pi_v}$, so
\[
 \{\alpha^{-1}\}=\{\bar\alpha\},\qquad
 q^{-M_0}\le|\alpha|\le q^{M_0},\qquad
 \left|\prod_i\alpha_{w(i)}^{d_i}\right|
 \le q^{M_0\sum_i|d_i|}\quad(w\in\mathfrak S_a).
\]
The Cartan valuations satisfy $d_1\ge\cdots\ge d_a$, with
\[
 D=\sum_i|d_i|,\qquad \rho(d)=\tfrac12\sum_i(a+1-2i)d_i.
\]
The double-coset volume is $O(q^{2\rho(d)})$; the spherical function formula bounds the matrix coefficient by $C(1+D)^Cq^{-\rho(d)+M_0D}$, including singular parameters. The cell intersection and Jacobian give vacuum overlap $q^{-bD/2}$, since the column indices are $q^{b\max(0,d_i)}$. The absolute contribution is therefore bounded by
\[
 \begin{aligned}
 \rho(d)+M_0D-bD/2
 &\le\left(\frac{a-1}{2}+\frac{t-1}{2}-\frac{a+t}{2}\right)D=-D,\\
 \bigl|\text{Cartan contribution}\bigr|&\le C(1+D)^Cq^{-D}.
 \end{aligned}
\]
At an inert place the paired valuations are $\pm d_i$ with $d_i\ge0$, $D=\sum_i d_i$ and $\rho(d)=\sum_i(a-2i+1)d_i$. The same volume and matrix-coefficient estimates use $2M_0D$ instead of $M_0D$, since $q_E=q^2$. The signed overlap is $q_E^{-bD/2}=q^{-bD}$. Thus
\[
 \begin{aligned}
 \rho(d)+2M_0D-bD
 &\le\bigl((a-1)+(t-1)-(a+t)\bigr)D=-2D,\\
 \bigl|\text{Cartan contribution}\bigr|&\le C(1+D)^Cq^{-2D}.
 \end{aligned}
\]
For a fixed rank, the number of tuples satisfies
\[
 \#\{d:\textstyle\sum|d_i|=D\}
 \le2^a\binom{D+a-1}{a-1}\ll_a(1+D)^{a-1},\qquad
 \sum_{D\ge0}(1+D)^{C+a}q^{-D}<\infty.
\]
Let $H_v(g)$ be the Iwasawa height in the flat section
$\Phi_v(g,s_0+z)=H_v(g)^z\Phi_v(g,s_0)$. Its defining minors and
$\max(\|g_d\|,\|g_d^{-1}\|)\le q^D$ give
\[
 |\log H_v(g_d)|\le c_v(1+D)\log q,
 \qquad |H_v(g_d)^z|\le q^{c_v|\Re z|(1+D)}.
\]
For $|\Re z|<(2c_v)^{-1}$, the split contribution is
$O((1+D)^Cq^{-D/2})$; the inert contribution is smaller. Thus the local integrals converge in a neighborhood of $s_0$.

Proposition~\ref{prop:splitting} identifies the normalized spherical section. At odd residue characteristic, the unramified doubling formula \cite[Prop.~3, Equation~(22) and Rem.~3]{LapidRallis}, after the contragredient transport in Proposition~\ref{prop:splitting}, gives Equation~\eqref{eq:zeta}.

\emph{Split places above two.}
We let $\alpha_1,\ldots,\alpha_a$
be the Satake roots at the factor $w$ above $v$. We put
$\chi=B_w^{-1}$ and $\beta_i=\chi(\varpi)\alpha_i$.
For $\lambda_1\ge\cdots\ge\lambda_a$ in $\mathbf Z$, we set
$a_\lambda=\operatorname{diag}(\varpi^{\lambda_i})$,
$D(\lambda)=\sum_i|\lambda_i|$, and
$\rho=\tfrac12(a-1,a-3,\ldots,1-a)$.
The integral change of basis
\[
 \mathbf w=\begin{pmatrix}I_a&I_a\\I_a&0\end{pmatrix},\qquad
 \mathbf w^{-1}\begin{pmatrix}g&0\\0&I_a\end{pmatrix}\mathbf w
 =\begin{pmatrix}I_a&0\\g-I_a&g\end{pmatrix}
\]
has unit determinant. On the $i$th two-dimensional block, right multiplication by an integral unimodular matrix gives the two Levi valuations
\[
 d_{2,i}=\min\{v(\varpi^{\lambda_i}-1),\lambda_i\}
        =\min(0,\lambda_i),\qquad
 d_{1,i}=\lambda_i-d_{2,i}=\max(0,\lambda_i).
\]
Since $\sum_i(d_{1,i}-d_{2,i})=D(\lambda)$ and
$\sum_i(d_{1,i}+d_{2,i})=\sum_i\lambda_i$, the normalized spherical section is
\begin{equation}\label{eq:split-section-allq}
 \begin{aligned}
 f_s(a_\lambda,1)
 &=\chi(\varpi)^{\sum_i\lambda_i}q^{-(s+a/2)D(\lambda)},\\
 f_s(a_\lambda,1)\varphi_{\boldsymbol\alpha}(a_\lambda)
 &=q^{-(s+a/2)D(\lambda)}\varphi_{\boldsymbol\beta}(a_\lambda).
 \end{aligned}
\end{equation}
For the normalized spherical function $\varphi_{\boldsymbol\beta}$ and $\operatorname{vol}(K)=1$, Macdonald's formulas
\cite[Ch.~V, (2.9), (3.3)--(3.4)]{MacdonaldHall} give, for every residue cardinality,
\begin{equation}\label{eq:split-spherical-sum}
 \operatorname{vol}(Ka_\lambda K)\varphi_{\boldsymbol\beta}(a_\lambda)
 =q^{\langle\rho,\lambda\rangle}
   \mathsf P_\lambda(\boldsymbol\beta;q^{-1}).
\end{equation}
Here the Hall--Littlewood Laurent polynomial is
\[
 \mathsf P_\lambda(z;v)=
 \frac{\displaystyle\sum_{\sigma\in\mathfrak S_a}
 \sigma\!\left(z^\lambda\prod_{i<j}\frac{z_i-vz_j}{z_i-z_j}\right)}
 {\displaystyle\sum_{\sigma\lambda=\lambda}v^{\ell(\sigma)}},
 \qquad z^\lambda=\prod_i z_i^{\lambda_i},
\]
where $\ell(\sigma)$ counts the inversions of $\sigma$.
For independent variables $Q,u,\beta_1,\ldots,\beta_a$, we define
\[
 \begin{aligned}
 \mathcal F(Q,u,\boldsymbol\beta)
 &=\sum_{\lambda_1\ge\cdots\ge\lambda_a}
 Q^{2\langle\rho,\lambda\rangle}
 \mathsf P_\lambda(\boldsymbol\beta;Q^{-2})u^{D(\lambda)},\\
 \mathcal R(Q,u,\boldsymbol\beta)
 &=\frac{\prod_{h=1}^a(1-u^2Q^{2(a-h)})}
 {\prod_{i=1}^a(1-uQ^{a-1}\beta_i)(1-uQ^{a-1}\beta_i^{-1})}.
 \end{aligned}
\]
Equations~\eqref{eq:split-section-allq} and~\eqref{eq:split-spherical-sum} give
$Z_v(s)=\mathcal F(\sqrt q,q^{-(s+a/2)},\boldsymbol\beta)$ in the convergence region.
Each coefficient $[u^N]\mathcal F$ is a finite sum, since
$D(\lambda)=N$ implies $|\lambda_i|\le N$.
For every odd prime $p$ we specialize $Q=\sqrt p$ and
$u=p^{-(s+a/2)}$. The unramified formula
\cite[Prop.~3, (22), and Remark~3]{LapidRallis} gives
$\mathcal F=\mathcal R$ for $\operatorname{Re}s$ sufficiently large
and generic $\boldsymbol\beta$.
After clearing denominators, each Laurent-monomial coefficient of
$[u^N](\mathcal F-\mathcal R)$ is a polynomial in $Q$ vanishing at
infinitely many $\sqrt p$. Thus
\begin{equation}\label{eq:split-coefficient-identity}
 [u^N](\mathcal F-\mathcal R)=0\quad(N\ge0).
\end{equation}
The identity therefore holds also at $Q=\sqrt q$ for even $q$.
The Laurent-polynomial coefficients in $\boldsymbol\beta$ include
repeated Satake roots. At $u=q^{-b/2}$ we have \[
 uQ^{a-1}=q^{-s_*},\qquad
 u^2Q^{2(a-h)}=q^{-t-h},\qquad
 |\beta_i^{\pm1}q^{-s_*}|\le q^{-1}<1.
\]
The preceding Cartan estimate makes $\mathcal F$ absolutely convergent
at this point. Substitution in $\mathcal R$ gives Equation~\eqref{eq:zeta},
with the two split numerator factors twisted by $B_w^{-1}$ and
$B_w$, respectively.

At every unmarked place, each numerator reciprocal factor has the form
\[
 (1-u\alpha q_E^{-s_*})^{-1},\qquad |u|=1,\qquad
 |u\alpha q_E^{-s_*}|\le q_E^{-1}.
\]
The denominator consists of unitary abelian Euler factors at integers $\ge t+1$. All factors are finite and nonzero. The argument uses the actual local Satake parameters, including at exceptional unmarked places.
\end{proof}

\begin{lemma}[Real first occurrence]\label{lem:firstocc}
In the stated standard convention the real correspondence on each upward edge has first occurrence at the prescribed target in its Witt tower. Its nonzero output has the prescribed discrete-series parameter and selected lowest compact type.
\end{lemma}
\begin{proof}
At a fixed $\tau$ we set $w=w_{j+1,\tau}$. The splitting exponents and the centred source entries are
\begin{equation}\label{eq:firstocc-centres}
 \begin{aligned}
 m_0&=-2w-\epsilon_{j+1},\qquad n_0=-2w-\epsilon_j,\\
 c_a&=\frac{l_{0,j,a}-m_0}{2}
     =\frac{E_{0,j,a}+2w}{2}\in\Z,\qquad
 |c_a|\ge\frac{t+1}{2}.
 \end{aligned}
\end{equation}
Here $\epsilon_{j+1}=j\bmod2$, and Lemma~\ref{lem:match} gives the last bound. We write
\[
 P^\pm=\#\{a:\epsilon_a=1,\ \pm c_a>0\},\qquad
 Q^\pm=\#\{a:\epsilon_a=-1,\ \pm c_a>0\},
 \qquad R=P^++Q^-,\quad S=P^-+Q^+.
\]
Reversing the signs of the negative centred entries and inserting $t$ positive coordinates gives target signature $(R+t,S)$.

In Atobe's criterion~\cite{Atobe}, as corrected by Ichino~\cite[\S6.1, Thm.~6.1(i)]{IchinoReal}, odd parity gives $k_0=-1$. Since $k_\pi>0$ requires a zero centred entry, Equation~\eqref{eq:firstocc-centres} gives
\[
 k_\pi=-1,\qquad (r_\pi,s_\pi)=(R,S),\qquad u=(t-1)/2.
\]
The reduced signed set $X_\pi^{(\infty)}$ is a subset of the initial signed set $X_\pi$. Hence
\begin{equation}\label{eq:firstocc-finite-sets}
 \begin{aligned}
 \mathcal C_\pi^\pm(u)
 &\subseteq\{(c,\pm1)\in X_\pi:0\le-1\pm c<u\}\\
 &\subseteq\{(c,\pm1):1\le\pm c<u+1,\ |c|\ge u+1\}
 =\varnothing.
 \end{aligned}
\end{equation}
The criterion gives nonvanishing at signature $(R+2u+1+l,S+l)$ for $l=0$ and vanishing for $l<0$ whenever both signature entries are nonnegative. This proves first occurrence in the target Witt tower.

The regularity bound in Equation~\eqref{eq:firstocc-centres} and the signature relations $R+t\ge P^++Q^-$, $S=P^-+Q^+$ meet \cite[Lem.~8.2]{IchinoReal}. The regular lifting calculation of Li~\cite{LiReal} retains the centred entries and inserts
\[
 (t-1)/2,(t-3)/2,\ldots,(1-t)/2
\]
in the positive compact block. After adding $n_0/2$, the retained and inserted parameters are, respectively,
\begin{equation}\label{eq:firstocc-target-parameters}
 \begin{aligned}
 c_a+\frac{n_0}{2}
 &=\frac{E_{0,j,a}+2w-2w-\epsilon_j}{2}
   =\frac{E_{0,j,a}-\epsilon_j}{2},\\
 \frac{t-1-2h}{2}+\frac{n_0}{2}
 &=\frac{-2w+t-1-2h-\epsilon_j}{2}
 \qquad(0\le h<t).
 \end{aligned}
\end{equation}
Their union is $l_{0,j+1}/2$ by Equation~\eqref{eq:node}. Lemma~\ref{lem:match} gives the good-range gaps and the compact Levi. Thus the output is the stated discrete series, with compact highest weight from Lemma~\ref{lem:harmonic} and lowest compact-type multiplicity one.
\end{proof}

A smaller global target in the same Witt tower has signature $(R+t-a,S-a)$ for $a>0$ at every real place. Lemma~\ref{lem:firstocc} excludes its local lift. Rallis's tower property \cite{RallisTower} makes the lift at the prescribed target zero or cuspidal. On a Siegel set, moderate growth and cuspidal rapid decay give, for every $N>0$,
\[
 |\theta(g,h)|\le C_h\operatorname{ht}(g)^B,\qquad
 |z(g)|\le C_N\operatorname{ht}(g)^{-N},\qquad
 \int|\theta(g,h)z(g)|\,dg
 \le C_hC_N\int\operatorname{ht}(g)^{B-N}\,dg<\infty
\]
for large $N$, so the integral converges absolutely. Local Howe correspondence identifies the real representation of each nonzero lift. For cohomological nonvanishing, see Li~\cite{LiNonvanishing}.
\begin{lemma}[Convergent range at every edge]\label{lem:allrange}
The target of $a_{0,j}$ lies in the convergent Siegel--Weil range for the doubling of its source, for every $j$.
\end{lemma}
\begin{proof}
All inserted coordinates have positive sign, so the negative index at every real place is at most $r$. An $F$-isotropic subspace remains isotropic at each real place; hence the target Witt index $d_j$ satisfies
\[
 d_j\le\min_{\tau\in\Phi}\min(p_{j+1,\tau},q_{j+1,\tau})\le r.
\]
With source rank $a=n_j$ and target rank $b=n_j+t$,
\begin{equation}\label{eq:all-edge-convergence}
 b-d_j\ge a+5r-r=a+4r>a.
\end{equation}
With doubled skew-Hermitian rank $2a$, Hermitian rank $b$ and Witt index $d_j$, Inequality~\eqref{eq:all-edge-convergence} gives Yamana's convergence condition~\cite[Thm.~2]{YamanaSW}. See also Ichino~\cite{Ichino}.
\end{proof}

\begin{lemma}\label{lem:hecke-at-one}
Let $\eta$ be a unitary Hecke character of $E$ such that $\eta$ and $\eta^2$ are nontrivial. For a finite set $\mathcal S$ containing their ramified places, $L^{\mathcal S}(1,\eta)\ne0$.
\end{lemma}
\begin{proof}
Both Hecke functions are holomorphic at $1$.
Outside a finite set $\mathcal S$ containing their ramified places we write
$\eta(\varpi_w)=e^{i\theta_w}$. For real $s>1$,
\begin{equation}\label{eq:hecke-nonvanishing-product}
 \begin{aligned}
 &\log\left((\zeta_E^{\mathcal S}(s))^3
             |L^{\mathcal S}(s,\eta)|^4
             |L^{\mathcal S}(s,\eta^2)|\right)\\
 &\qquad=\sum_{w\notin\mathcal S}\sum_{k\ge1}
   \frac{3+4\cos(k\theta_w)+\cos(2k\theta_w)}{kq_w^{ks}}\\
 &\qquad=\sum_{w\notin\mathcal S}\sum_{k\ge1}
   \frac{2(1+\cos(k\theta_w))^2}{kq_w^{ks}}\ge0.
 \end{aligned}
\end{equation}
If $L^{\mathcal S}(s,\eta)$ had a zero of order $h_0\ge1$ at $1$ and
$L^{\mathcal S}(s,\eta^2)$ had order $k_0\ge0$, the product in
Equation~\eqref{eq:hecke-nonvanishing-product} would be
\[
 O((s-1)^{4h_0+k_0-3})\longrightarrow0\qquad(s\downarrow1),
\]
contrary to its lower bound $1$. \end{proof}

\begin{lemma}[Euler products of added strings]\label{lem:common-euler}
Let the Satake roots of the initial unitary source of rank $R$ satisfy $|\alpha|\le q_E^{(R-1)/2}$ outside a finite set $\mathcal S$, and take $t>R$. Suppose, after twisting, the root list at stage $j$ consists of the initial list twisted by $C_j^{-1}$ together with the strings $C_hC_j^{-1}S_t$ for $h<j$, with the $C_h$ unitary. If each ratio $C_hC_j^{-1}$ and its square is nontrivial, the incomplete Euler product at $s_*+z$, $s_*=(t+1)/2$, is holomorphic and nonzero at $z=0$.
\end{lemma}
\begin{proof}
The initial product converges absolutely and is nonzero for small $|\Re z|$ since $s_*-(R-1)/2>1$. Each string contributes
\[
 \prod_{i=0}^{t-1}L^{\mathcal S}(s_*+z-(t-1)/2+i,C_hC_j^{-1})
 =\prod_{i=1}^{t}L^{\mathcal S}(i+z,C_hC_j^{-1}).
\]
Lemma~\ref{lem:hecke-at-one} treats $i=1$ and absolute convergence treats $i>1$. These factors provide the continuation from the absolutely convergent half-plane, and all are holomorphic and nonzero at zero.
\end{proof}

\begin{lemma}[Cancellation of rank twists]\label{lem:twistcancel}
Suppose Equation~\eqref{eq:BCrecursion} holds outside a finite set $\mathcal S$ through stage $j-1$, with $\mathcal B_0=\Pi$ the cuspidal weak base change. Let $\mathcal S$ contain the marked and weak-transfer exceptional places. Then
\begin{equation}\label{eq:directL}
 L^{\mathcal S}(s_*+z,\mathcal B_j\otimes B_j^{-1})
 =L^{\mathcal S}(s_*+z,\Pi\otimes C_j^{-1})
 \prod_{h=0}^{j-1}\prod_{a=1}^{t}L^{\mathcal S}(a+z,C_h C_j^{-1}).
\end{equation}
The identity holds by meromorphic continuation; its two sides are holomorphic and nonzero at $z=0$.
\end{lemma}
\begin{proof}
Equations~\eqref{eq:boundary-splitting} and~\eqref{eq:BCrecursion} give
\[
 A_iB_i^{-1}=\upsilon^{\epsilon_{i+1}-\epsilon_i},\qquad
 \sum_{i=0}^{j-1}(\epsilon_{i+1}-\epsilon_i)=\epsilon_j-1,
 \qquad \epsilon_j-1+\epsilon_{j+1}=0.
\]
Induction on $j$, starting with $\mathcal B_0=\Pi$, therefore gives
\begin{equation}\label{eq:rank-twist-cancellation}
 \begin{aligned}
 \mathcal B_j
 &=(\Pi\otimes\upsilon^{\epsilon_j-1})\boxplus
   \mathop{\boxplus}_{h<j}(C_h\upsilon^{\epsilon_j-1}\boxtimes S_t),\\
 \mathcal B_j\otimes B_j^{-1}
 &=(\Pi\otimes C_j^{-1})\boxplus
   \mathop{\boxplus}_{h<j}(C_hC_j^{-1}\boxtimes S_t).
 \end{aligned}
\end{equation}
Applying Lemma~\ref{lem:common-euler} with $R=r$ proves Equation~\eqref{eq:directL} and its nonvanishing. Indeed $s_*-(r-1)/2=2r+1$, and the infinite weights of $C_hC_j^{-1}$ and of its square are $2(j-h)\Delta$ and $4(j-h)\Delta$, respectively.
\end{proof}

\begin{lemma}\label{lem:scalar-doubling}
Suppose the unfolded norm formula of a theta arrow $a$ has the form
\begin{equation}\label{eq:shared-unfolded}
 \langle ay_1,ay_2\rangle=c\operatorname*{Val}_{s=s_0}
 \int_{G(\A_F)}K(g,s)\langle y_1,\mathcal R(g)y_2\rangle\,dg,
 \qquad c>0.
\end{equation}
Suppose the local pairings on the selected tensor spaces are scalar multiples of the source pairings at $s_0$, and the product of those factors with the incomplete global $L$-ratio is finite and nonzero there. Then for $y_1,y_2$ in one selected isotypic summand and $y=\sum_\pi y_\pi$ in their direct sum we have
\begin{equation}\label{eq:shared-scalar-norm}
 \langle ay_1,ay_2\rangle=c_\pi\langle y_1,y_2\rangle,\qquad
 \|ay\|^2=\sum_\pi c_\pi\|y_\pi\|^2,\qquad c_\pi>0.
\end{equation}
In particular $a$ is injective on their direct sum.
\end{lemma}
\begin{proof}
We decompose the cuspidal spectrum isometrically as $\mathcal H[\pi]=M_\pi\widehat\otimes\pi$. On this component $\mathcal R(g)=I_{M_\pi}\otimes\pi(g)$. For $y_i=\sum_\alpha m_{i,\alpha}\otimes v_{i,\alpha}$ we have
\begin{equation}\label{eq:multiplicity-coefficient}
 \langle y_1,\mathcal R(g)y_2\rangle
 =\sum_{\alpha,\beta}\langle m_{1,\alpha},m_{2,\beta}\rangle
 \langle v_{1,\alpha},\pi(g)v_{2,\beta}\rangle.
\end{equation}
Thus the unfolded integral acts trivially on $M_\pi$ and by the product of local pairings and the global $L$-ratio on the selected tensor space. This identity holds initially in the convergence half-plane and then at the continued value in Equation~\eqref{eq:shared-unfolded}. By hypothesis the resulting scalar $c_\pi$ is nonzero. Taking $y_1=y_2\ne0$ gives $c_\pi=\|ay_1\|^2/\|y_1\|^2>0$. For inequivalent constituents the coefficient in Equation~\eqref{eq:shared-unfolded} is zero by orthogonality, so the cross pairings vanish. Summing gives Equation~\eqref{eq:shared-scalar-norm}.
\end{proof}

\begin{theorem}[Boundary injectivity]\label{thm:direct}
For every arithmetic datum and admissible label, $X_{0,m}j_0$ is injective and has the terminal type of Equation~\eqref{eq:auto}.
\end{theorem}
\begin{proof}
For an initial good constituent and a label, we take $\mathcal S$ to contain the marked, infinite and weak-transfer exceptional places. Outside $\mathcal S$ we have $\mathcal B_0=\Pi$. At stage $j$ we write
\[
 G_j=\U(Y_j),\qquad a=n_j,\qquad b=n_j+t,\qquad
 \varphi_{j,\xi}=P_j\otimes f_{j,\xi}.
\]
Lemma~\ref{lem:firstocc} excludes all smaller targets in the same Witt tower. The tower property therefore makes each nonzero output cuspidal. Lemma~\ref{lem:allrange} gives $b-d_j>a$. At the first edge $b=6r>2r=2a$, so we use the convergent Siegel--Weil identity \cite[Thm.~2]{YamanaSW} and ordinary doubling unfolding. At every later edge,
\[
 a<b=a+5r<2a,\qquad d_j\le r<a,
\]
which verifies the rank and Witt-index hypotheses in
\cite[Props.~11.1(ii), 11.2 and Thm.~11.4(i)]{GQT}.

Let $\jmath_j:G_j\times G_j\to\U(Y_j\oplus Y_j^-)$ be the doubling embedding and let $\Phi_{j,\xi}(\ ,s)$ be the flat Siegel--Weil section of
$\varphi_{j,\xi}\otimes\overline{\varphi_{j,\xi}}$, with the splitting of Proposition~\ref{prop:splitting}. We transport the contragredient as in that proposition and set
\[
 K_{j,\xi}(g,s)=\Phi_{j,\xi}(\jmath_j(g,1),s),\qquad
 K_{j,\xi}(g,s_0)=
 \langle\varphi_{j,\xi},\Omega_j(g,1)\varphi_{j,\xi}\rangle.
\]
The convergent seesaw identity and unfolding give, initially for $\Re s$ large,
\begin{equation}\label{eq:global-unfolded-pairing}
 \begin{aligned}
 \mathcal Z_{j,\xi}(s;z_1,z_2)
 &=\int_{G_j(\A_F)}K_{j,\xi}(g,s)
              \langle z_1,\mathcal R(g)z_2\rangle\,dg,\\
 \langle a_{0,j}z_1,a_{0,j}z_2\rangle
 &=c_j\,\operatorname*{Val}_{s=s_0}
       \mathcal Z_{j,\xi}(s;z_1,z_2),\qquad c_j>0.
 \end{aligned}
\end{equation}
The value in the second line means meromorphic continuation from the first. The constant $c_j$ includes the fixed Haar and theta normalizations; the phase in Proposition~\ref{prop:splitting} contributes $|\lambda_j|^2=1$.

For a unit pure tensor in an irreducible input $\pi$, factorization gives
\begin{equation}\label{eq:rallis-factorization}
 \mathcal Z_{j,\xi}(s_0+z;z_1,z_1)
 =\frac{L^{\mathcal S}(s_*+z,\mathcal B_j\otimes B_j^{-1})}
        {d^{\mathcal S}(s_0+z)}
    \prod_{v\in\mathcal S}Z_v(s_0+z).
\end{equation}
Since $B_j|_{\A_F^\times}=\eta_{E/F}^{b}$, the denominator is
\[
 \begin{aligned}
 d^{\mathcal S}(s_0+z)
 &=\prod_{i=1}^{a}
   L_F^{\mathcal S}(t+2z+i,B_j^{-1}|_{\A_F^\times}\eta_{E/F}^{a+i})\\
 &=\prod_{i=1}^{a}L_F^{\mathcal S}(t+2z+i,\eta_{E/F}^{t+i}).
 \end{aligned}
\]
It converges absolutely and is nonzero near $z=0$. Lemma~\ref{lem:twistcancel} gives the same regularity and nonvanishing for the numerator.
The local restrictions at $z=0$ are
\[
 \begin{array}{c|c|c}
 \text{place}&\text{selected input}&\text{local pairing}\\ \hline
 \text{marked split}&\pi_v^{K_v(1)}&
  \displaystyle\frac{\mathfrak v_v q_v^{-ab}}{|\GL_a(k_v)|}\langle\ ,\ \rangle\\[4pt]
 \text{real}&\C e_v&c_v\langle\ ,\ \rangle,\quad c_v>0\\
 \text{unmarked finite}&\pi_v^{K_v}&Z_v(s_0)\langle\ ,\ \rangle,\quad Z_v(s_0)\ne0.
 \end{array}
\]
These are Lemmas~\ref{lem:sharp}, \ref{lem:realpositive} and~\ref{lem:localzeta}. The marked integral has compact support, and the other two lemmas give convergence near $s_0$. Therefore the value of Equation~\eqref{eq:rallis-factorization} at $z=0$ is finite and nonzero.

By Lemma~\ref{lem:scalar-doubling} we obtain
\begin{equation}\label{eq:boundary-scalar-norm}
 \begin{aligned}
 \langle a_{0,j}z_1,a_{0,j}z_2\rangle&=c_{j,\pi,\xi}\langle z_1,z_2\rangle,\\
 c_{j,\pi,\xi}&=c_j\frac{L^{\mathcal S}(s_*,\mathcal B_j\otimes B_j^{-1})}{d^{\mathcal S}(s_0)}\prod_{v\in\mathcal S}Z_v(s_0)>0.
 \end{aligned}
\end{equation}
Consequently $\ker a_{0,j}=\ker(|\GL_{n_j}(R_\xi)|a_{0,j})=0$.

Integral covariance makes the nonzero output spherical at every unmarked finite place. Equation~\eqref{eq:BCrecursion} then determines its Satake multiset, including at exceptional places. Lemma~\ref{lem:localzeta} preserves the required root bound, and Lemma~\ref{lem:twistcancel} gives the next global factorization. Induction proves
\[
 \ker(X_{0,m}j_0)=0.
\]
Lemma~\ref{lem:parabolic} gives the terminal transformation law in Equation~\eqref{eq:auto}.
\end{proof}

\Needspace{11\baselineskip}
\section{The common integral realization}\label{sec:proofA}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
We take the common source of Proposition~\ref{prop:source} and the maps
\[
 V=e_0e_1\mathcal P,\qquad D=\dim V>0,\qquad
 \Theta_\xi=BX_{0,m}j_0,\qquad A_\xi=T_\xi\Theta_\xi.
\]
The compact conversion in Equation~\eqref{eq:compact} and class evaluation are injective. Theorem~\ref{thm:direct} therefore gives
\[
 \ker A_\xi=\ker\Theta_\xi=\ker(X_{0,m}j_0)=0.
\]
The arrows have the splitting, polynomial, inclusion cell and index of Equations~\eqref{eq:boundary-splitting}, \eqref{eq:minors} and~\eqref{eq:arrows}. Lemma~\ref{lem:parabolic} gives the terminal level and character. By Lemma~\ref{lem:weyl} and Equation~\eqref{eq:metric},
\[
 G_\xi=I_{|\mathcal C_\xi|}\otimes G_*\in M_{r_\xi}(\Z),\qquad
 G_\xi>0,\qquad S_\xi(v,w)=(A_\xi v)^*G_\xi A_\xi w.
\]
For each coefficient prime, Proposition~\ref{prop:gauge} gives the algebraic gauge $\Gamma_{\xi,\ell}$, and Lemma~\ref{lem:lattice} gives
\[
 M_{\xi,\iota}=\{v:\iota(\Gamma_{\xi,\ell}A_\xi v)\in\OO_\ell^{r_\xi}\},
 \qquad \rank_{\iota^{-1}\OO_\ell}M_{\xi,\iota}=D,\qquad
 \C M_{\xi,\iota}=V.
\]
For $v\in M_{\xi,\bar\iota}$ and $w\in M_{\xi,\iota}$,
\begin{equation}\label{eq:realization-paired-calculation}
 \iota(S_\xi(v,w))
 =\bar\iota(\Gamma_{\xi,\ell}A_\xi v)^t
       G_\xi\iota(\Gamma_{\xi,\ell}A_\xi w)\in\OO_\ell.
\end{equation}

Let $U_\xi(h)$ be the class-coordinate operator of the integral right translation in Lemma~\ref{lem:H}. Equivariance and its conjugate isometry give
\[
 A_\xi\rho(h)=U_\xi(h)A_\xi,\qquad
 \sigma(U_\xi(h))^*G_\xi\sigma(U_\xi(h))=G_\xi,
 \qquad\rho(h)M_{\xi,\iota}=M_{\xi,\iota}.
\]
Hence, for every $\sigma\in\Aut(\C)$,
\begin{align*}
 \|\sigma(A_1\rho(h)v)\|_{G_1}^2
 &=\sigma(A_1v)^*\sigma(U_1(h))^*G_1\sigma(U_1(h))\sigma(A_1v)\\
 &=\sigma(A_1v)^*G_1\sigma(A_1v)
 =\|\sigma(A_1v)\|_{G_1}^2.
\end{align*}
This proves Condition~\eqref{eq:paired} and Equation~\eqref{eq:covariance}. For a fixed $\ell_0$, Proposition~\ref{prop:reference} permits the reference replacement
\[
 A'_1=\Gamma_{1,\ell_0}A_1,\qquad
 \iota(A'_1M_{1,\iota})\subseteq\OO_{\ell_0}^{r_1}
 \quad(\iota\mid\ell_0),\qquad
 \|\sigma(A'_1v)\|_{G_1}=\|\sigma(A_1v)\|_{G_1}.
\]
Every construction applies to both $\iota$ and $\bar\iota$ throughout the tame family, and therefore to every admissible pair.
\end{proof}

\endgroup

\phantomsection\addcontentsline{toc}{part}{Part 3\texorpdfstring{\quad}{ }Arithmetic Bessel generation}
\section{The marked curve and integral theta derivatives}\label{sec:cm}
The marked curve gives the integral ordinary derivatives for the Bessel vectors of Section~\ref{b-new:section}, the quotient vectors of Section~\ref{sec:completion} and the definite kernels of Section~\ref{d02:sec:bridge}.
\subsection{The marked CM curve}\label{cm:sec:cm-curve}
Put $\omega=(1+\sqrt{-d})/2$ and write $\mathcal O_p$ for the valuation ring of $\C_p$, with $v(p)=1$. Start with $\Lambda=\Omega_0\OO_K$ and take $t$ corresponding to $(1,1)$ in $\frac12\Lambda/\Lambda\simeq\mathbb F_2^2$ under the splitting at $2$ given by $d\equiv7\pmod8$. The same construction works on each ideal lattice by choosing the point with both components nonzero. Since $t$ is a simple branch point, we may scale $\Lambda$ so that $\wp''(t)=2$. Set
\[
 A_c^2=12\wp(t),\qquad X(z)=\wp(z+t)-\wp(t),\qquad 2Y=X'-A_cX .
\]
The Weierstrass equation gives $X'^2=4X^3+A_c^2X^2+4X$, hence
\begin{equation}\label{cm:eq:marked-cubic}
 Y^2+A_c XY=X^3+X,\qquad
 X'=2Y+A_c X,\quad Y'=1+3X^2-A_c Y.
\end{equation}
In particular, $X=z^2+O(z^4)$ and $Y=z+O(z^2)$. The point $z=0$ corresponds to $(0,0)$, and the point $z=t$ corresponds to the origin of the elliptic curve at infinity.

\begin{theorem}\label{cm:thm:marked-good}
The coefficient $A_c$ is an algebraic integer and $A_c^4-64$ is an algebraic unit.
\end{theorem}
\begin{proof}
The discriminant and $c_4$ of Equation~\eqref{cm:eq:marked-cubic} are $A_c^4-64$ and $A_c^4-48$. Integrality of the singular modulus \cite[Ch.~II]{SilvermanAdvanced} makes $(A_c^4-48)^3-j(A_c^4-64)=0$ a monic integral equation for $A_c$ over the algebraic integers.

At each finite place choose a good model after finite extension \cite[Ch.~VII, \S5]{SilvermanArithmetic}, including the two-torsion and CM action. Endomorphisms extend by the N\'eron property. The point $t$ has nonzero reduction. Away from two this follows from invertibility of $[2]$ on the formal group. At two choose $a\in\OO_K$ with residues $(1,0)$, the first at the chosen embedding. Then $(1-a)t$ is nonzero and killed by $[a]$, whose linear term is a unit. Thus $(1-a)t$ cannot reduce to zero.

Translate the integral affine coordinates of this marked two-torsion point to $(0,0)$. In the resulting equation $y^2+b_1xy=x^3+b_2x^2+b_4x$ the inverse formula gives the absence of a linear $y$ term and smoothness gives $b_4$ a unit. An isomorphism from Equation~\eqref{cm:eq:marked-cubic} preserving infinity and the mark has $x=u^2 X$, $y=u^3Y+u^2vX$. Comparing the linear $X$ terms gives $u^4=b_4$. The discriminants therefore differ by a unit.
\end{proof}

We set $H_\Lambda(u,z)=\pi\bar u z/\operatorname{area}(\Lambda)$ and $R_\Lambda=\operatorname{Im}H_\Lambda/\pi$. Let $\sigma_0$ denote the modified sigma function with linear coefficient one and let $\theta$ denote its twisted translate by $t$, with $\theta(0)=1$. For a section $F$ of degree $n$ we set
\[
 F[u]=e^{-nH_\Lambda(u,u)/2}F(u).
\]
The divisors of $\sigma_0$ and $\theta$ are $\Lambda$ and $t+\Lambda$, respectively. The sigma addition identity gives $X\theta^2=\sigma_0^2$. The even series $g:=-\log\theta$ at zero satisfies $g''(z)-g''(0)=\wp(z+t)-\wp(t)=X(z)$.

\begin{lemma}\label{cm:lem:cm-multiplier}
The semicharacter of $\theta$ is $\chi(a)=\exp(\pi iR_\Lambda(\bar\omega a,a))$ for $a\in\Lambda$. For $\alpha\in\mathcal O_K$,
$\chi(\alpha a)=\chi(a)^{\alpha\bar\alpha}$.
\end{lemma}
\begin{proof}
The sigma semicharacter on $\Lambda$ is $1$ on $2\Lambda$ and $-1$ elsewhere. Translation by $t$ multiplies it by $e^{2\pi iR_\Lambda(t,a)}$. Thus $\chi$ is one on the two lines cut out by $\omega,\bar\omega$ modulo two, since $2t$ pairs oddly with either nonzero generator. Applying the semicharacter law to $a=\omega a+\bar\omega a$ leaves $e^{\pi iR_\Lambda(\bar\omega a,\omega a)}=e^{\pi iR_\Lambda(\bar\omega a,a)}$. Scaling both arguments of $R_\Lambda$ gives the norm exponent.
\end{proof}

Let $G_0=Y\theta^3$ and $W(u)=(\theta[u]^2,\sigma_0[u]^2)$. For two variables we use
\[
 D_c(U,V)=((U^2-V^2)^2,UV(4U^2+A_c^2UV+4V^2)).
\]
\begin{lemma}\label{cm:lem:theta-duplication}
For every $u\in\C$,
\begin{align*}
 W(2u)&=D_c(W(u)),\\
 G_0[u]^2+A_c\theta[u]\sigma_0[u]^2G_0[u]
 &=\sigma_0[u]^6+\theta[u]^4\sigma_0[u]^2.
\end{align*}
\end{lemma}
\begin{proof}
The sigma addition identity \cite[\S23.10]{DLMF} gives $\theta(2z)=\theta(z)^4-\sigma_0(z)^4$. Also $X(z+t)=1/X(z)$ by the half-period formula. With $c=\sigma_0[t]$ the translated sections satisfy $\sigma_0(z+t)=ce^{H_\Lambda(t,z)+H_\Lambda(t,t)/2}\theta(z)$ and $c\theta(z+t)=-e^{H_\Lambda(t,z)+H_\Lambda(t,t)/2}\sigma_0(z)$. Since $X\theta^2=\sigma_0^2$, this gives $c^4=1$. Applying $\sigma_0(2w)=-\wp'(w)\sigma_0(w)^4$ at $w=z+t$ and cancelling the multiplier at $2t$ gives $\sigma_0(2z)=X'(z)\theta(z)^4$. Squaring and using the cubic gives the second coordinate. Multiplication of the cubic by $\theta^6$ gives the remaining identity. Homogeneity preserves both formulas under normalization.
\end{proof}

\begin{theorem}\label{cm:thm:torsion-integral}
For $u\in\Q\Lambda$, the values $\theta[u],\sigma_0[u],G_0[u]$ are algebraic integers. At every finite place $\|W(u)\|_\infty=1$. Their complex conjugates under all algebraic embeddings admit a bound depending only on the marked curve.
\end{theorem}
\begin{proof}
Over any residue field the coordinates of $D_c$ have no common projective zero. Indeed the first vanishes only for $V=\pm U$, and the second would give $A_c^4=64$, contrary to Theorem~\ref{cm:thm:marked-good}. At torsion $u$ the direction $[W]$ is algebraic, being $[1:X(u)]$ or $[0:1]$. Period multipliers give $D_c^j(W)=\zeta D_c^i(W)$ for some $j>i$ and root of unity $\zeta$. Writing $W=aV$ for an algebraic representative $V$ shows that $a^{4^j-4^i}$ is algebraic by comparison of a nonzero coordinate.

At a finite place good reduction gives $\|D_c(V)\|_\infty=\|V\|_\infty^4$ by scaling to a unit vector. By the iteration identity $\|W\|_\infty=1$. At each complex embedding the minimum $c_*>0$ of the conjugate map's norm on the unit sphere gives $\|D_c(V)\|_\infty\ge c_*\|V\|_\infty^4$. Since the orbit is bounded, $\|W\|_\infty\le c_*^{-1/3}$. Only finitely many conjugates of $A_c$ occur. Taking square roots and using the monic quadratic in Lemma~\ref{cm:lem:theta-duplication} proves all assertions.
\end{proof}

\begin{lemma}\label{cm:lem:theta-interpolation}
Suppose an entire section $F$ of degree $n$ for the marked multiplier has integral normalized torsion values at a finite place. Then
\[
 F=\theta^n(P_0(X)+YP_1(X)),\qquad P_0,P_1\in\mathcal O_p[X],
\]
where the pole orders $2i$ and $2i+3$ of the respective monomials do not exceed $n$.
\end{lemma}
\begin{proof}
The only possible pole of $F/\theta^n$ is at infinity, of order at most $n$. The affine ring has basis $1,Y$ over $\C[X]$ with the indicated distinct pole orders. To check integrality take $u_j=t/2^j$, $j\ge1$. After $j$ duplications $[W(u_j)]$ becomes $[0:1]$ while earlier nodes become $[1:0]$. This holds after reduction as well. Since $[0:1]$ goes to the fixed point $[1:0]$, the reduced nodes are distinct and finite, and $[W(2u_j)]$ never reduces to $[1:0]$. Thus $\theta[u_j]$ and $\sigma_0[2u_j]$ are units. By duplication so is $Y(u_j)-Y(-u_j)=X'(u_j)$. Both ordinates are integral by the quadratic equation in $Y$. Evaluating the quotient at $\pm u_j$ and subtracting gives integral $P_1(X(u_j))$, then integral $P_0(X(u_j))$. Interpolation at these nodes has unit Vandermonde determinant.
\end{proof}

\begin{proposition}\label{cm:prop:marked-series}
For $\alpha\in\mathcal O_K$ the series $Y(\alpha z)$ and $\theta(\alpha z)/\theta(z)^{\alpha\bar\alpha}$ belong to $\mathcal O_p[[Y(z)]]$. Formal addition in $Y$ is integral.
\end{proposition}
\begin{proof}
Translation of the good model by the marked point identifies the group completion with $\mathcal O_p[[Y]]$, since the partial derivative in $X$ at $(0,0)$ is a unit. In particular $X\in\mathcal O_p[[Y]]$, and the addition law and every CM endomorphism act integrally there. For $\alpha\ne0$, Lemma~\ref{cm:lem:cm-multiplier} and Theorem~\ref{cm:thm:torsion-integral} permit interpolation of $\theta(\alpha z)$ in degree $N_\alpha=\alpha\bar\alpha$. The quotient is even, so subtracting the values at $\pm z$ gives $X'(z)P_1(X)=0$. Thus the quotient is a polynomial in $X$ of degree at most $\lfloor N_\alpha/2\rfloor$ with integral coefficients and constant term one. For inert $p$ and $\alpha=p$ the degree bound is $(p^2-1)/2$. The zero endomorphism gives the constant values directly.
\end{proof}
\begin{lemma}\label{cm:lem:theta-hurwitz}
All ordinary derivatives of $\theta(dz)$ and $Y(dz)$ at zero are integral at every finite embedding.
\end{lemma}
\begin{proof}
We choose $\alpha$ among $\omega,\omega+1$ to be a unit at the given place. The integral, even CM quotient of Proposition~\ref{cm:prop:marked-series} has quadratic coefficient $-\alpha\sqrt{-d}\,[z^2]g$ since $X=z^2+O(z^4)$. Thus $v([z^2]g)\ge-v(d)/2$. Equation~\eqref{cm:eq:marked-cubic} makes differentiation preserve $\mathcal O_p[X,Y]$. As $g''-g''(0)=X$, all derivatives of $g(dz)$ and $Y(dz)$ at zero are integral. For $G(z)=g(dz)$ the identity $(e^{-G})'=-G'e^{-G}$ gives the same conclusion for $\theta(dz)$ by Leibniz and induction.
\end{proof}

\section{Coherent products, periods and integral frames}\label{sec:coherent}
We construct sections on the complex torus of the positive definite Hom space of $E$-dimension $R$, using the fractional ideal $\mathfrak a_0$ in Equation~\eqref{c5:eq:cm-ideal}. With the sign of Equation~\eqref{eq:alternating}, we take
\[
 a_S=(2\pi/\sqrt d)^{1/2},\quad
 \mathscr L=\mathfrak a_0^R,\quad
 r(y)=a_S(\tau(y_j))_{\tau,j},\quad
 H(Z,W)=\sum_{\tau,j}\overline{Z_{\tau j}}W_{\tau j}.
\]
Writing $\mathcal R=\operatorname{Im}H/\pi$, we compute for $x,y\in E^R$
\[
 \mathcal R(r(x),r(y))=\frac{2}{\sqrt d}\operatorname{Im}\operatorname{Tr}_{E/K}\Bigl(\sum_j\bar x_jy_j\Bigr)
 =\operatorname{Tr}_{E/\Q}\Bigl(\frac{1}{\sqrt{-d}}\sum_j\bar x_jy_j\Bigr).
\]
Since $\mathfrak d_{K/\Q}=(\sqrt{-d})$, the trace-dual ideal calculation gives
\[
 \{x:\mathcal R(r(x),r(\mathscr L))\subseteq\Z\}
 =(\mathfrak d_{E/K}^{-1}\overline{\mathfrak a_0}^{-1})^R=\mathscr L.
\]
The last equality follows from Equation~\eqref{c5:eq:cm-ideal}.
Let $V_0$ be the unit vacuum of the signed oscillator, with the fixed
rational theta functional $\mathcal T$. For finite vectors define
\[
 S_F(Z)=e^{H(Z,Z)/2}\mathcal T(\rho(Z)F),\qquad
 J(c,F)(Z)=S_F(cZ).
\]
For the entire sections use
\[
 T_aS(Z)=e^{-H(a,Z)-H(a,a)/2}S(Z+a),\qquad
 T_aT_b=e^{\pi i\mathcal R(a,b)}T_{a+b}.
\]
The semicharacter $\chi(a)=e^{\pi i\mathcal R(\bar\omega a,a)}$ satisfies
\begin{align*}
 \frac{\chi(a+b)}{\chi(a)\chi(b)}
 &=e^{\pi i(\mathcal R(\bar\omega a,b)+\mathcal R(\bar\omega b,a))}
 =e^{\pi i\mathcal R((\bar\omega-\omega)a,b)}\\
 &=e^{\pi i\mathcal R(a,b)}\qquad(a,b\in r(\mathscr L)),
\end{align*}
where $\omega+\bar\omega=1$ and $\mathcal R(\omega a,b)\in\Z$. Thus $U_a=\chi(a)^{-1}T_a$ obeys $U_aU_b=U_{a+b}$ on the lattice. Rational invariance and the Heisenberg law give $S_{\rho(y)F}=T_{-r(y)}S_F$. We keep the normalization in Equation~\eqref{eq:squaremean}.

The algebraic finite splitting character is $\chi_f=\upsilon_f|\cdot|_f^{-1/2}$. The fixed normalization is
\begin{equation}\label{eq:period}
 s_{\rm vac}^{f}=\chi_f(\alpha)^{-1},\qquad
 P_*=s_{\rm vac}/u_{\rm CS},\qquad
 j_*=P_*a_S/\Omega_0,
\end{equation}
where $\alpha$ is the original self-dual finite scale. In particular
$s_{\rm vac}$ is not the integral-vacuum scalar $s$ of Proposition~\ref{cm:prop:cm-integral-vacuum}.

We record the exact archimedean part of this normalization. For every
conjugate marked lattice $\Lambda^\sigma$, the same algebraic unit
$u_{\rm CS}$ satisfies
\begin{equation}\label{eq:area}
 \operatorname{area}(\Lambda^\sigma)|\sigma(u_{\rm CS})|^2
 =\frac{2\pi^2}{\sqrt d}
  \exp\left(\gamma-\frac{L'(1,\chi_{-d})}{L(1,\chi_{-d})}\right).
\end{equation}
Here $\gamma$ is Euler's constant. To obtain the normalization we choose
inverse-paired representatives $\mathfrak c$ of $\operatorname{Cl}(K)$.
For any ideal class $[\mathfrak c]$, conjugation acts by inversion since $\mathfrak c\bar{\mathfrak c}=(\Nm\mathfrak c)$. If $[\mathfrak c]^2=1$, then $\bar{\mathfrak c}=(a)\mathfrak c$ with $a\bar a=1$. Hilbert 90 gives $a=b/\bar b$, so
\[
 \overline{(b)\mathfrak c}=(\bar b a)\mathfrak c=(b)\mathfrak c.
\]
In a conjugation-invariant ideal the exponents at conjugate split primes agree. Inert primes are principal, and the only ramified prime is $(\sqrt{-d})$. Hence $(b)\mathfrak c$ is principal. The class group has odd order, and we can take $\mathfrak c^{-1}$ as the representative of each inverse class and $\OO_K$ for the identity. Then $\prod_{\mathfrak c}\mathfrak c=\OO_K$.
Scale $\mathfrak c\Lambda$ by $\mu_{\mathfrak c}$ to the marked gauge
$\wp''(t)=2$, and denote the marked discriminant by $\Delta_{\mathfrak c}$.
For an integer $n$ with $n\mathfrak c\subset\OO_K$, the map from $\C/(\mu_{\mathfrak c}\mathfrak c\Lambda)$ to $\C/\Lambda$ given by $z\mapsto nz/\mu_{\mathfrak c}$ is an isogeny of algebraic elliptic curves. The marked invariant differential is $dX/(2Y+A_cX)=dz$ by Equation~\eqref{cm:eq:marked-cubic}, so its differential multiplier $n/\mu_{\mathfrak c}$ is algebraic. Theorem~\ref{cm:thm:marked-good} gives $\Delta_{\mathfrak c}\in\OO_p^\times$. At a finite place over $p$ we replace each inverse pair by $(a)\mathfrak c$ and $(a^{-1})\mathfrak c^{-1}$ prime to $p$. The product of the two factors $\mu_{\mathfrak c}^{12}\Delta_{\mathfrak c}=\Delta(\mathfrak c\Lambda)$ is unchanged, since homothety by $a$ multiplies the lattice discriminant by $a^{-12}$. For the new representatives we may choose $n$ prime to $p$; the isogeny of degree $\Nm(n\mathfrak c)$ then has unit differential multiplier on the good models (its dual composed with it is multiplication by its prime-to-$p$ degree). Thus $n/\mu_{\mathfrak c}$ and $\mu_{\mathfrak c}$ are units at the chosen place. We conclude that
\[
 u_{\rm CS}^{12h_K}
  =\prod_{\mathfrak c}\mu_{\mathfrak c}^{12}\Delta_{\mathfrak c}
\]
defines an algebraic unit, with one root fixed once.
For $\tau_{\mathfrak c}$ the shapes of the ideal lattices, Kronecker's
first limit formula \cite{CS} applied to
\[
 \sum_{\mathfrak c}\sum_{(a,b)\ne(0,0)}
 \frac{(\operatorname{Im}\tau_{\mathfrak c})^s}
 {|a+b\tau_{\mathfrak c}|^{2s}}
 =2(\sqrt d/2)^s\zeta(s)L(s,\chi_{-d})
\]
gives
\[
 \frac1{h_K}\sum_{\mathfrak c}
 \log\bigl(\operatorname{Im}\tau_{\mathfrak c}
                |\eta_D(\tau_{\mathfrak c})|^4\bigr)
 =\gamma-L'/L(1,\chi_{-d})-\log(2\sqrt d).
\]
Since $\Delta(\mu_{\mathfrak c}\mathfrak c\Lambda)=\mu_{\mathfrak c}^{-12}\Delta(\mathfrak c\Lambda)$, the definition of $u_{\rm CS}$ gives
\begin{align*}
 \bigl(\operatorname{area}(\Lambda)|u_{\rm CS}|^2\bigr)^{h_K}
 &=\prod_{\mathfrak c}\operatorname{area}(\mathfrak c\Lambda)|\Delta(\mathfrak c\Lambda)|^{1/6}\\
 &=(4\pi^2)^{h_K}\prod_{\mathfrak c}\operatorname{Im}(\tau_{\mathfrak c})|\eta_D(\tau_{\mathfrak c})|^4.
\end{align*}
Here $\prod_{\mathfrak c}\operatorname{area}(\mathfrak c\Lambda)=\operatorname{area}(\Lambda)^{h_K}$ by the inverse pairing of the ideals. Taking the $h_K$th root and substituting the logarithmic mean gives Equation~\eqref{eq:area} for the identity embedding. For $\sigma$ fixing $K$, the conjugate isogeny has multiplier $n/\sigma(\mu_{\mathfrak c})$. Its kernel is an $\OO_K/(n\mathfrak c)$-module with annihilator $n\mathfrak c$, since conjugation commutes with the $\OO_K$-action. In terms of the two period lattices $\Lambda_\sigma$ and $\Lambda_{\mathfrak c,\sigma}$, the inclusion and the annihilator give
\[
 \frac{n}{\sigma(\mu_{\mathfrak c})}\Lambda_{\mathfrak c,\sigma}=n\mathfrak c\Lambda_\sigma,
 \qquad \sigma(\mu_{\mathfrak c})^{12}\sigma(\Delta_{\mathfrak c})=\Delta(\mathfrak c\Lambda_\sigma).
\]
Indeed a sublattice of the rank-one $\OO_K$-module $\Lambda_\sigma$ has the form $\mathfrak b\Lambda_\sigma$, with quotient annihilator $\mathfrak b$. Consequently the same product of discriminants computes $|\sigma(u_{\rm CS})|^2$ for $\Lambda_\sigma$. Multiplication of its ideal class by the classes $[\mathfrak c]$ permutes the shapes in the logarithmic mean. For $\sigma$ inducing conjugation on $K$ the calculation replaces $\mathfrak c$ by $\bar{\mathfrak c}$ and the product is unchanged. This proves Equation~\eqref{eq:area} for every embedding.

For a positive integer $h'$ with $(\alpha)^{h'}=(a')$, Lemma~\ref{lem:characters} gives
\[
 \chi_f(\alpha)^{h'}=\prod_{\tau\in\Phi}\overline{\tau(a')}=\overline{N_{E/K}a'}\in K.
\]
Both embeddings of $K$ give the same complex modulus. By unitarity, $|\chi_f(\alpha)|^2=|\alpha|_f^{-1}$. Equation~\eqref{c5:eq:cm-ideal} and the discriminant tower give
\[
 |\alpha|_f^2=\Nm_{E/\Q}(\mathfrak d_{E/K})
 =\frac{|\operatorname{disc}(E)|}{d^f}
 =\left(\frac{\rd(E)}{\sqrt d}\right)^{2f}.
\]
Since $s_{\rm vac}^f=\chi_f(\alpha)^{-1}$, we obtain
\begin{equation}\label{eq:svac}
 |\sigma(s_{\rm vac})|^2
 =|\alpha|_f^{1/f}=\frac{\rd(E)}{\sqrt d}.
\end{equation}
Equations~\eqref{eq:area}--\eqref{eq:svac} determine the Gaussian scale in Section~\ref{sec:semilinear}.

\subsection{Two coprime frame weights}
Write $\beta=\omega$, $\zeta=\zeta_{q_1}$ and $P=\Phi_{q_1}$. For any finite idele $t$ with $(t)^{h'}=(a')$, Lemma~\ref{lem:characters} gives $\chi_f(t)^{h'}=\prod_{\tau\in\Phi}\overline{\tau(a')}$. In Equation~\eqref{eq:period}, $u_{\rm CS}$ is a unit and the ideal of $\alpha$ is invariant under $\operatorname{Gal}(E/K)$. Thus $|\iota(P_*)|^f=\prod_{\tau\in\Phi}|\alpha|_{\iota\bar\tau}^{-1}$. All $\iota\bar\tau$ agree on $K$, so
\begin{equation}\label{cm:eq:cm-period-contract}
 |\iota(P_*)|=|\alpha|_{\iota\bar\tau}^{-1}\qquad(\tau\in\Phi).
\end{equation}
A frame of weight $M_0$ consists of $w_i\in\mathfrak a_0$ with positive integral multiplicities $c_i$ such that
\begin{equation}\label{cm:eq:cm-frame}
 \sum_{i\in I} c_i\,\overline{\tau(w_i)}\sigma(w_i)=M_0\delta_{\tau\sigma}\qquad(\tau,\sigma\in\Phi).
\end{equation}
\begin{proposition}\label{cm:prop:coprime-cm-frames}
There are frames of weights $q_1$ and $h_1\le b$ with $\gcd(h_1,q_1)=1$. There is a frame of weight $M$ with $c_i\ge6fb$ such that for each finite embedding $\iota$ some $i$ satisfies $|\iota(P_*\overline{\tau(w_i)})|=1$ for every $\tau$.
\end{proposition}
\begin{proof}
All $q_1$ powers of $\zeta$ with multiplicity one give weight $q_1$ by the geometric sum. For $0\le i<f$ let $d_i$ be trace dual to $v_i=\zeta^i$ over $K$. We set $c=\bar\beta^{\lceil\log_2 q_1\rceil}$ and $e_i=c\bar d_i$. Since $P'(\zeta)$ divides $q_1$ and every $p\mid q_1$ divides $\beta\bar\beta$, $c$ clears the inverse different on the $\bar\beta$ side. The $\beta$ side allows that denominator by Equation~\eqref{c5:eq:cm-ideal}. Thus $e_i\in\mathfrak a_0$.

To the first frame adjoin all $\zeta^a g(e_i)$ for $0\le a<q_1$ and $g\in\operatorname{Gal}(E/K)$. We replace each pair $v_i,e_i$ using the entry $(a,g)=(0,1)$ by $v_i+e_i$. The inverse trace matrix gives $\sum_i\sigma(v_i)\tau(d_i)=\delta_{\sigma\tau}$. Hence the cross terms add $(c+\bar c)I$ and the geometric sum gives the second weight
\[
 h_1=q_1\left(1+\sum_{i<f}\operatorname{Tr}_{E/K}(e_i\bar e_i)\right)+c+\bar c .
\]
The traces are real algebraic integers in $K$ since $e_i\bar e_i$ lies in the inverse different. At each prime over $q_1$ exactly one of $c,\bar c$ is a unit, so $(q_1,h_1)=1$.

Lagrange interpolation of $1,T,\ldots,T^{f-1}$ at the conjugates of $\zeta$ gives $d_i=[T^i]\bigl(P(T)/((T-\zeta)P'(\zeta))\bigr)$, with coefficient extraction on the whole quotient. In particular $d_{f-1}=1/P'(\zeta)$. Since $P(T)=\Phi_{q_0}(T^{q_1/q_0})$, the numerator coefficients after division by $T-\zeta$ are bounded by $\|\Phi_{q_0}\|_1$, and $|P'(\tau\zeta)|\gg_{q_0} q_1/q_0$. Since $|c|\le d^{\lceil\log_2 q_1\rceil}$, the $f^2$ conjugate terms give $\log h_1=O_d(\log q_1)=o(L)$.

Give each frame $6fb$ copies. By Lemma~\ref{lem:scalebounds} and $M\ge b^{20}$ the remaining weight $M-6fb(q_1+h_1)>q_1h_1$ is a nonnegative combination of $q_1,h_1$ by reduction modulo $h_1$. For the unit assertion the restrictions $\iota\bar\tau|_K$ agree. When $\alpha$ is a unit at these places take $w_i=1$. On the side allowing the inverse different take the untouched entry $\zeta e_{f-1}$. Here $\bar\beta$ is a unit and conjugation preserves the different, so $v_{\iota\bar\tau}(w_i)=-v_{\iota\bar\tau}(P'(\zeta))=v_{\iota\bar\tau}(\alpha)$ for all $\tau$. Equation~\eqref{cm:eq:cm-period-contract} proves the claim.
\end{proof}

\subsection{Finite realization and ordinary jets}
Here $n$ denotes the Hom dimension $R$ and $H_\Lambda$ is the Hermitian form of Section~\ref{sec:cm}.
For a positive integer $h$ we consider sections $S$ with the multiplier on $r(h\mathscr L)$. The pairing
\[
 A\times Y\longrightarrow\C^\times,\qquad
 (a,y)\longmapsto e^{2\pi i\mathcal R(r(y),r(a))},\qquad
 A=\mathscr L/h\mathscr L,\quad Y=h^{-1}\mathscr L/\mathscr L
\]
is perfect by unimodularity of $\mathcal R$. The operators $U_{r(a)}$ act on these sections through $A$, and $T_{r(y)}$ preserves the multiplier since $\mathcal R(r(y),r(h\mathscr L))\subset\Z$. We form $S_y=\sum_{a\in A}U_{-r(a)}T_{r(y)}S$. For $b\in A$, reindexing $a-b$ gives $U_{r(b)}S_y=S_y$. The theta space for the unimodular polarization on $r(\mathscr L)$ has dimension one, so $S_y=c_yS_{V_0}$. The Heisenberg relation gives
\begin{align*}
 T_{-r(y)}U_{-r(a)}T_{r(y)}&=e^{2\pi i\mathcal R(r(y),r(a))}U_{-r(a)},\\
 \sum_{y\in Y}e^{2\pi i\mathcal R(r(y),r(a))}&=|A|\one_{a=0}.
\end{align*}
Therefore
\begin{equation}\label{cm:eq:cm-fourier}
 \sum_{y\in Y}T_{-r(y)}S_y=|A|S.
\end{equation}
Indeed, the realizing vector is $|A|^{-1}\sum_{y\in Y}c_y\rho(y)V_0$, by the rational translation identity for $S_F$. If $S_F=0$, smoothness of $F$ at the finite places gives an open neighborhood $U_f$ of zero whose Heisenberg translates fix $F$. For $z=(z_\infty,z_f)$ we take a rational $y$ with $z_f-y_f\in U_f$. Rational invariance and the Heisenberg law give
\[
 |\mathcal T(\rho(z)F)|=|\mathcal T(\rho(z-y)F)|=|\mathcal T(\rho(z_\infty-y_\infty)F)|=0.
\]
Equation~\eqref{eq:squaremean} gives $\|F\|=0$. For $S\ne0$, some $c_y\ne0$ by Equation~\eqref{cm:eq:cm-fourier}. The corresponding finite period average of translates of $S$ contains $S_{V_0}$ in their span.
For any frame $(w_i,c_i)_{i\in I}$ of weight $M_0$ and $\delta\bar\delta=M_0$, we define, for $i\in I$ and $1\le j\le n$,
\[
 A_{ij}Z=\frac{\Omega_0}{\bar\delta a_S}\sum_{\tau\in\Phi}\overline{\tau(w_i)}Z_{\tau j}.
\]
By Equation~\eqref{cm:eq:cm-frame}, $a_S^2=2\pi/\sqrt d$ and $\operatorname{area}(\Lambda)=|\Omega_0|^2\sqrt d/2$,
\[
 \sum_{i,j}c_iH_\Lambda(A_{ij}Z,A_{ij}Z')=H(Z,Z'),\quad
 A_{ij}r(\bar\delta\gamma)=\Omega_0\operatorname{Tr}_{E/K}(\bar w_i\gamma_j)\in\Lambda
 \quad(\gamma\in\mathscr L).
\]
The inclusion follows from trace duality. Applying the first identity to $(\bar\omega a,a)$ and taking imaginary parts gives $\prod_{i,j}\chi_\Lambda(A_{ij}a)^{c_i}=\chi(a)$ on $r(\bar\delta\mathscr L)$ by Lemma~\ref{cm:lem:cm-multiplier}. This argument works on every conjugate marked lattice with the same Hermitian identity and period inclusion. As $G_0=Y\theta^3$ has degree three,
\begin{equation}\label{cm:eq:cm-section-product}
 S(Z)=\prod_{i\in I}\prod_{j=1}^n\theta(A_{ij}Z)^{c_i-3e_{ij}}G_0(A_{ij}Z)^{e_{ij}},\qquad 0\le3e_{ij}\le c_i,
\end{equation}
has the multiplier of the principal theta section on $r(\bar\delta\mathscr L)$.
At a rational point $Z=r(y)$, each $A_{ij}Z$ is torsion modulo $\Lambda$. The Hermitian identity gives
\[
 e^{-H(Z,Z)/2}S(Z)=\prod_{i\in I}\prod_{j=1}^n\theta[A_{ij}Z]^{c_i-3e_{ij}}G_0[A_{ij}Z]^{e_{ij}}.
\]
Theorem~\ref{cm:thm:torsion-integral} gives integrality of the product. For a rational translate $\gamma$, the normalized translation of the product is the product of the translates by
\[
 t_{ij}=-\frac{\Omega_0}{\bar\delta}\operatorname{Tr}_{E/K}(\bar w_i\gamma_j).
\]
The identity also holds for curve sections of degree $c_i$ with integral normalized torsion evaluations.

\begin{proposition}\label{cm:prop:cm-integral-vacuum}
In the coherent model of Equation~\eqref{eq:squaremean}, there is a nonzero scalar $s$, fixed for the rank-one vacuum, such that every finite coherent evaluation of $s^nV_0$ is integral and has conjugates of absolute value at most $\exp(C_d n q_1^2)$.
\end{proposition}
\begin{proof}
In rank one, repeating the cyclotomic frame of weight $q_1$ a total of $q_1$ times gives weight $q_1^2$. We specialize Equation~\eqref{cm:eq:cm-section-product} to $\delta=q_1$ and $e_{ij}=0$. $S(0)=1$ since $\theta(0)=1$. We set $A_0=\mathscr L/q_1\mathscr L$ and $Y_0=q_1^{-1}\mathscr L/\mathscr L$. From Equation~\eqref{cm:eq:cm-fourier} we deduce that some $c_y\ne0$. For one such $y$ we set $s=c_y$. Fourier inversion gives
\[
 S_{sV_0}=\sum_{a\in A_0}U_{-r(a)}T_{r(y)}S.
\]
At a rational finite point $x$, each summand has evaluation equal to a product of $q_1^2$ normalized torsion values of $\theta$, times a root of unity. Theorem~\ref{cm:thm:torsion-integral} and the finite-realization argument give integral coherent evaluations. If $C_1(d)$ bounds the absolute values of the conjugate torsion values, then
\[
 |\eta((sV_0)(x))|\le |A_0|\max(1,C_1(d))^{q_1^2}
 =q_1^{2f}\max(1,C_1(d))^{q_1^2}\le e^{C_d q_1^2}.
\]
The bound extends to every finite point by local constancy. If the vacuum has an algebraic nonzero evaluation at $x_0$, the quotient $(sV_0)(x_0)/V_0(x_0)=s$ proves algebraicity of $s$. Tensoring the rank-one integral vector gives $s^nV_0$ at rank $n$, with conjugate bound $e^{C_d n q_1^2}$.
\end{proof}

Write $s_{\rm int}=s$ for this integral normalization. We keep $j_*$ from Equation~\eqref{eq:period}. For $0\ne\delta\in\OO_K$ we call $u_i$ with integral multiplicities $m_i>0$ an identity resolution if $\sum_i m_i u_i u_i^*=I$.
\begin{theorem}[Integral product and derivative comparison]\label{cm:hyp:cm-product}
In the coherent model of Equation~\eqref{eq:squaremean}, let $F$ be an integral linear combination, at a finite embedding over $p$, of translates of $s^nV_0$ by points $y$ with $\delta y\in\mathfrak a_0^n$ above $p$. There is an identity resolution $(u_i,m_i)$ with $P_*u_i^\dagger$ integral above $p$ for which

\begin{equation}\label{cm:eq:cm-general-product}
 J(\bar\delta a_S/\Omega_0,F)=\left(\prod_{i\in I}\theta(u_i^\dagger Z)^{m_i}\right)^{\delta\bar\delta}H_0(Z),
\end{equation}
where $H_0$ is integral in the marked parameters $Y(u_i^\dagger Z)$. In particular, for an integral homogeneous polynomial $P_0$ of degree $h$,

\begin{equation}\label{cm:eq:cm-general-derivative}
 |P_0(\partial)J(cj_*,F)(0)|_p\le |c/(\bar\delta d)|_p^h.
\end{equation}
\end{theorem}
\begin{proof}
By Proposition~\ref{cm:prop:coprime-cm-frames} we have a frame weight $b_0\in\{q_1,h_1\}$ prime to $p$. Repeating its entries $b_0$ times gives weight $b_0^2$. With $b_0$ in place of $\delta$, let $S$ be the product in Equation~\eqref{cm:eq:cm-section-product} with all $e_{ij}=0$. Then $S(0)=1$. Evaluation of the Fourier identity at zero gives, after substitution of the individual period averages,
\[
 s^nS_{V_0}=b_0^{-2fn}\sum_{y\in b_0^{-1}\mathscr L/\mathscr L}
 s^n(T_{-r(y)}S_{V_0})(0)
 \sum_{a\in\mathscr L/b_0\mathscr L} U_{-r(a)}T_{r(y)}S.
\]
Proposition~\ref{cm:prop:cm-integral-vacuum} and $p\nmid b_0$ give integral coefficients. Thus $F$ is an integral combination of translates of $S$ with $\delta\gamma$ integral at $p$, using a rational $\gamma$ in each open stabilizer coset. We choose $k_0$ divisible by $b_0$ and prime to $p$ so that $(k_0/b_0)\delta\gamma\in\mathscr L$ for every translate. With repetitions kept separate, the vectors $u_{ij}=w_i/(b_0k_0)$ in column $j$ and $m_{ij}=k_0^2$ resolve the identity by the frame equation.

At scale $\bar\delta a_S/\Omega_0$ each factor is $(T_{t_{ij}}\theta)(\lambda u_{ij}^\dagger Z)$, with $\lambda=k_0\bar\delta$ and $t_{ij}=-\Omega_0\operatorname{Tr}_{E/K}(\bar w_i\gamma_j)/b_0$. As $\bar\lambda t_{ij}\in\Lambda$, the phase $e^{2\pi i R_\Lambda(\bar\lambda t_{ij},\ell)}$ equals one for $\ell\in\Lambda$. Lemma~\ref{cm:lem:cm-multiplier}, Theorem~\ref{cm:thm:torsion-integral} and Lemma~\ref{cm:lem:theta-interpolation} give
\[
 (T_{t_{ij}}\theta)(\lambda z)=\theta(z)^{k_0^2\delta\bar\delta}H_{ij,\gamma}(Y(z)),\qquad H_{ij,\gamma}\in\mathcal O_p[[Y]] .
\]
All translates use the same $u_{ij}$, so multiplying and summing gives Equation~\eqref{cm:eq:cm-general-product}. Substitute $dP_*Z$. Each $P_*u_{ij}^\dagger$ is integral by Equation~\eqref{cm:eq:cm-period-contract}, including at $p\mid q_1$. For a linear form $a\cdot Z$ the derivative $\partial^\nu H(d\,a\cdot Z)$ at zero equals $a^\nu d^{|\nu|}H^{(|\nu|)}(0)$. Lemma~\ref{cm:lem:theta-hurwitz} and Leibniz therefore give integral ordinary derivatives at scale $\bar\delta d j_*$. Only finitely many terms enter each order since $Y(0)=0$. Rescaling by homogeneity proves Inequality~\eqref{cm:eq:cm-general-derivative}.
\end{proof}

\section{Conjugation of the coherent kernels}\label{sec:semilinear}
\subsection{Exact transport of the marked germs}

For $\sigma\in\Aut(\C/K)$ let $\Lambda_\sigma$ be the period lattice of the conjugate marked cubic. Equation~\eqref{cm:eq:marked-cubic} with $X(0)=Y(0)=0$ determines every Taylor coefficient successively, hence $\sigma(X)=X_\sigma$ and $\sigma(Y)=Y_\sigma$.

\begin{lemma}\label{lem:germs}
Under coefficientwise conjugation $\theta$ becomes $\theta_\sigma$. For a rational torsion argument $u$, the conjugate of $T_u\theta$ equals the corresponding normalized translate of $\theta_\sigma$, including its central phase.
\end{lemma}
\begin{proof}
We set $-(\log\theta)''=X+\kappa$ and choose $a\in\OO_K\setminus\Z$.
The even function
\[
 R_a(z)=\theta(az)^2/\theta(z)^{2a\bar a}
\]
is elliptic, with divisor $2[a]^*(\infty)-2a\bar a(\infty)$
and value one at the origin. Divisor and value determine it uniquely.
Conjugation therefore transports $R_a$ to the analogous rational
function on the conjugate curve. Since
\[
 \kappa=-\frac{(\log R_a)''(0)}{2a(a-\bar a)},
\]
we obtain $\sigma(\kappa)=\kappa_\sigma$. Twice integrating $X+\kappa$ with zero initial data and exponentiating its negative commutes with $\sigma$.

Let $\varrho:\Q\Lambda/\Lambda\to\Q\Lambda_\sigma/\Lambda_\sigma$
be the torsion map induced by conjugating the marked algebraic curve.
For $u\in N^{-1}\Lambda$ we choose $v=2Nw$ with
$w+\Lambda_\sigma=\varrho(u/(2N)+\Lambda)$.
We set $r_u=T_u\theta/\theta$. The multiplier and normalized value satisfy
\begin{align*}
 r_u(z+\ell)&=e^{2\pi iR_\Lambda(\ell,u)}r_u(z)\qquad(\ell\in\Lambda),\\
 r_u(z)&=e^{\pi iR_\Lambda(z,u)}\frac{\theta[z+u]}{\theta[z]}\qquad(\theta(z)\ne0).
\end{align*}
Thus $r_u(Nz)$ is an elliptic function with divisor $[N]^*(t-u)-[N]^*(t)$. Its divisor is algebraic. Evaluation at a torsion point outside the zeros and poles gives an algebraic nonzero value by Theorem~\ref{cm:thm:torsion-integral}; hence the function is algebraic, including its scalar. Conjugating its divisor gives
\[
 r_v^{\sigma}(Nz)=\epsilon(u)\,\sigma\bigl(r_u(Nz)\bigr),
 \qquad r_v^{\sigma}=T_v\theta_\sigma/\theta_\sigma,
\]
where on the right we conjugate the rational function in the marked algebraic coordinates. If $\ell\in2N\Lambda_\sigma$, then $\chi_\sigma(\ell)=1$ and $R_{\Lambda_\sigma}(v,\ell)\in2\Z$; therefore $T_{v+\ell}\theta_\sigma=T_v\theta_\sigma$. The choice of lift $v$ does not change the comparison.

For $u,u'\in N^{-1}\Lambda$ we use the rational function $r_{u/(2N)}(2N^2z)$ and translate $z$ by $u'/(2N)$. Its argument changes by $Nu'\in\Lambda$, so the multiplier is
\[
 e^{2\pi iR_\Lambda(Nu',u/(2N))}=e^{\pi iR_\Lambda(u',u)}.
\]
The conjugate function is a scalar multiple of $r_{v/(2N)}^\sigma(2N^2z)$ by the divisor comparison. Its translation by $v'/(2N)$ has multiplier $e^{\pi iR_{\Lambda_\sigma}(v',v)}$. Equating the conjugated multipliers and taking inverses gives
\[
 \sigma(e^{\pi iR_\Lambda(u,u')})=e^{\pi iR_{\Lambda_\sigma}(v,v')}.
\]
For any finite set of torsion shifts we may use a common multiple of their denominators and choose lifts at a finer torsion level, without changing $T_v\theta_\sigma$ by the preceding calculation. In particular the shifts by $u$ in the following identities are conjugated as algebraic translations after pulling back by that common multiplication map. The Heisenberg product and the evenness of $\theta$ give
\[
 r_{u+u'}(z)=e^{-\pi iR_\Lambda(u,u')}r_u(z)r_{u'}(z+u),\qquad r_{-u}(z)=r_u(-z).
\]
Comparing the first identity and its conjugate gives $\epsilon(u+u')=\epsilon(u)\epsilon(u')$; comparing the second gives $\epsilon(-u)=\epsilon(u)$. Since $\epsilon(0)=1$, we obtain $\epsilon(u)^2=1$ and $\epsilon(u)=\epsilon(u/2)^2=1$. Together with the coefficient recursion for $\theta$ this proves the assertion.
\end{proof}

By the elliptic main theorem of complex multiplication \cite{Shimura,Milne} there exist a finite
idele $\beta_\sigma$ and a period $\Omega_\sigma$ such that
\[
 \Lambda_\sigma=\Omega_\sigma\mathfrak b_\sigma,
 \qquad \mathfrak b_\sigma\overline{\mathfrak b_\sigma}=\OO_K,
 \qquad \beta_\sigma\overline{\beta_\sigma}\in\widehat\Z^\times,
\]
and the torsion map in Lemma~\ref{lem:germs} is multiplication by
$\beta_\sigma$ in finite coordinates. To get the norm-one ideal,
we write the ideal from reciprocity as
$\lambda\mathfrak c^2$ and replace it by
$\mathfrak c\overline{\mathfrak c}^{-1}$, absorbing
$\lambda\Nm\mathfrak c$ into the period. This uses the odd class
number already noted. For each positive integer $N$, the Weil pairing on $N$-torsion is given by $e^{2\pi iR_\Lambda(Nu,u')}$ for $Nu,Nu'\in\Lambda$ (with the fixed alternating orientation). By Lemma~\ref{lem:germs} the pairing of the transported torsion points equals its $\sigma$-conjugate. In finite coordinates on the norm-one ideal model, multiplication by $\beta_\sigma$ changes the alternating pairing by $\beta_\sigma\bar\beta_\sigma$. Perfectness of the pairing modulo $N$ yields $\beta_\sigma\bar\beta_\sigma\equiv\chi_{\rm cyc}(\sigma)\pmod N$ for every $N$, where $\chi_{\rm cyc}$ describes the action on roots of unity. Thus $\beta_\sigma\bar\beta_\sigma=\chi_{\rm cyc}(\sigma)$ in $\widehat\Z^\times$.
In particular
\[
 \operatorname{area}(\Lambda_\sigma)=|\Omega_\sigma|^2\sqrt d/2.
\]
We set
\begin{equation}\label{eq:scale}
 t_\sigma=\sigma(P_*)a_S/\Omega_\sigma,\qquad
 \Omega_E=\frac{2\pi}{\rd(E)}
   e^{\gamma-L'/L(1,\chi_{-d})}.
\end{equation}
Here $\Omega_E=\Omega$ of Equation~\eqref{eq:omega}. Since $a_S^2=2\pi/\sqrt d$ and $|\Omega_\sigma|^2=2\operatorname{area}(\Lambda_\sigma)/\sqrt d$, Equations~\eqref{eq:area} and~\eqref{eq:svac} give
\begin{align*}
 |t_\sigma|^2&=\frac{|\sigma(s_{\rm vac})|^2}{|\sigma(u_{\rm CS})|^2}\frac{\pi}{\operatorname{area}(\Lambda_\sigma)}\\
 &=\frac{\rd(E)}{2\pi}\exp\left(-\gamma+\frac{L'(1,\chi_{-d})}{L(1,\chi_{-d})}\right).
\end{align*}
Thus
\begin{equation}\label{eq:tmod}
 |t_\sigma|^2=\Omega_E^{-1}.
\end{equation}

\subsection{The semilinear map and the vacuum scalar}
For the conjugate periods the frame calculation of Section~\ref{sec:coherent} applies on $(\mathfrak b_\sigma\mathfrak a_0)^R$. This lattice and $\mathfrak a_0^R$ contain a common scalar sublattice.
We take the rank-one product $F_1$ from the $q_1$-frame repeated $q_1$ times and the conjugate product $F'_1$. Lemma~\ref{lem:germs} and
the frame identities give, coefficientwise,
\[
 \sigma\bigl(J(j_*,\rho(x)F_1)\bigr)
 =J(t_\sigma,\rho(\beta_\sigma x)F'_1),
\]
after permuting the CM coordinates. We extend by
\[
 L_\sigma\Bigl(\sum_x a_x\rho(x)F_1\Bigr)
   =\sum_x\sigma(a_x)\rho(\beta_\sigma x)F'_1.
\]
For a finite sum $F=\sum_x a_x\rho(x)F_1$, the proposed image $F'$ satisfies
\[
 J(t_\sigma,F')=\sigma(J(j_*,F))
\]
coefficientwise with the permutation of CM coordinates. If $F=0$, the right side has all coefficients zero, and entire continuation and Equation~\eqref{eq:squaremean} give $F'=0$. The same implication in reverse follows from $\sigma^{-1}$ and the inverse coordinate permutation. Since the translates of the nonzero $F'_1$ span the finite coherent model by Equation~\eqref{cm:eq:cm-fourier}, the map is surjective. Thus for every rational homogeneous differential
polynomial $D$,
\begin{equation}\label{eq:jettransport}
 \sigma\bigl(DJ(j_*,F)(0)\bigr)
 =t_\sigma^{\deg D}D^{e_\sigma}J(1,L_\sigma F)(0),
\end{equation}
where $e_\sigma$ permutes the CM-coordinate indices.

We denote the finite image of $\beta_\sigma$ by $b$. The signed law gives
$L_\sigma\rho(x)=\rho(bx)L_\sigma$. Since $b\bar b$ is an integral
unit, a central norm-one idele $v$ makes $b^\flat=vb$ integral and
invertible at every finite place. We set $L_\sigma^\flat=\omega(v)L_\sigma$.
The corrected lattice translations are preserved, including their
quadratic correction at split places above two. Their fixed space is
the original vacuum line, so
\[
 L_\sigma^\flat V_0=a_\sigma^0V_0,\qquad a_\sigma^0\ne0.
\]
We retain $a_\sigma^0$ and the inverse central translate.

The signed lattice action has the form
\[
 \omega(g)V_0=\frac{\Delta_f(g)}{I_g}
       \sum_{x\in L/(L\cap g^{-1}L)}\rho^\flat(gx)V_0.
\]
Multiplication by $b^\flat$ permutes the finite quotient because it commutes with $g$ and preserves $L$. With $I_g=|L/(L\cap g^{-1}L)|$ we compute
\begin{align*}
 L_\sigma^\flat\omega(g)V_0
 &=\frac{\sigma(\Delta_f(g))}{I_g}a_\sigma^0
       \sum_{x\in L/(L\cap g^{-1}L)}\rho^\flat(gb^\flat x)V_0\\
 &=\frac{\sigma(\Delta_f(g))}{\Delta_f(g)}\omega(g)L_\sigma^\flat V_0.
\end{align*}
The Heisenberg covariance extends the equality from $V_0$ to its translates, and $\omega(v)$ commutes with the unitary action. Hence
\[
 L_\sigma\omega(g)
  =\frac{\sigma\Delta_f(g)}{\Delta_f(g)}\omega(g)L_\sigma.
\]
The ratio has modulus one. Indeed
$\Delta_f(g)\overline{\Delta_f(g)}=I_g\in\Q_{>0}$ and
$\Delta_f(g)/\overline{\Delta_f(g)}=\upsilon(\det g)$; a
class-group power of the latter is a quotient of conjugate CM numbers.
Every conjugate therefore has modulus one. The full determinant
characters satisfy the same conclusion. No unsigned oscillator
replacement enters this argument.

The finite estimate of Proposition~\ref{cm:prop:cm-integral-vacuum} reads
\begin{equation}\label{eq:finite-vac}
 |\sigma((s^RV_0)(x))|\le e^{C'_dRq_1^2}
 \qquad(x\text{ finite}).
\end{equation}
The semilinear identity at finite points identifies their transported
evaluations with Inequality~\eqref{eq:finite-vac}. Finite points are dense in the
additive adelic quotient after rational translation. Rational real
coordinates can be translated to zero with only a central unit phase.
Continuity and Equation~\eqref{eq:squaremean} consequently bound the norm of
$L_\sigma(s^RV_0)$ by $e^{C'_dRq_1^2}$. Since this vector is a scalar
multiple of a unitary central translate of $V_0$, the same number
bounds its scalar. 

\subsection{Uniform moved-vacuum and Schur bounds}

\begin{lemma}\label{lem:theta-bound}
For arbitrary finite unitary pair points, finite Heisenberg translations,
and real arguments, the theta evaluation of the conjugated integral
vacuum has absolute value at most
\[
 \exp\bigl(C_d(q_1R+1)^2\bigr).
\]
\end{lemma}
\begin{proof}
First take a unitary moved unit vacuum $w=\rho(y)\omega(g)V_0$.
We write $\Theta_w(z)=\mathcal T(\rho(z)w)$ and use the character $\psi_F([z,\gamma])$ on the additive quotient, for $\gamma$ rational and $[\cdot,\cdot]$ as in Equation~\eqref{eq:alternating}. The symmetric Heisenberg law and rational invariance give
\[
 \Theta_{\rho(\gamma)w}(z)=\psi_F([z,\gamma])\Theta_w(z).
\]
Polarizing Equation~\eqref{eq:squaremean}, with the inner product linear in its first argument, yields
\[
 \int_{W(\Q)\backslash W(\A)}|\Theta_w(z)|^2\overline{\psi_F([z,\gamma])}\,dz
 =\langle w,\rho(\gamma)w\rangle.
\]
Their moduli vanish off the finite moved vacuum lattice and equal
$e^{-c_d\norm\gamma^2}$ on its rational support, in unscaled
embedding coordinates. Differences of distinct support points have
Hermitian square in $\mathfrak d_{E/K}^{-1}$ at every finite place.
Its trace to $K$ is a positive rational integer. Thus those support
points have mutual Euclidean distance at least one.

For $d_0=fR$ the disjoint half-unit balls give $N(u)\le(1+2u)^{2d_0}$ points of norm at most $u$. We take $a_0=2d_0+1$. Completing the square and using $1+2u\le3e^u$ gives
\[
 \sum_\gamma e^{-c_d\|\gamma\|^2}\le e^{a_0^2/(4c_d)}a_0\int_0^\infty e^{-a_0u}N(u)\,du
 \le e^{a_0^2/(4c_d)}a_0\,3^{2d_0}.
\]
Fourier uniqueness identifies this absolutely convergent series with
the continuous squared theta evaluation. We take square roots and
multiply by the scalar bound obtained from Inequality~\eqref{eq:finite-vac}.
Since $f\le q_1$, the stated estimate follows.
\end{proof}

Let $Q$ be the actual matrix of Schur differential operators in the
Weyl metrics, with row lengths $l_{\tau i}$. We count full-height columns
before incorporating determinant characters. If $r_{\tau 1}\ge\cdots\ge0$ are the squared singular values of $Y_\tau$, the tensor realization and the singular value decomposition give
\[
 \|\textstyle\bigwedge^hY_\tau\|_{\rm op}^2=\prod_{i=1}^h r_{\tau i},\qquad
 \|Q(Y)\|_{\rm op}^2\le\prod_{\tau}\prod_{h}\Bigl(\prod_{i=1}^h r_{\tau i}\Bigr)^{l_{\tau h}-l_{\tau,h+1}}
 =\prod_{\tau,i}r_{\tau i}^{l_{\tau i}}.
\]
After Equation~\eqref{eq:jettransport}, the Gaussian reproduction formula is
\[
 Q(\partial)J(t,F)(0)=
 \int_{\C^{d_0}}Q(t\bar Z)e^{-\norm Z^2/2}
       \mathcal T(\rho(\operatorname{realVec}Z)F)
       \frac{dZ}{\pi^{d_0}}.
\]
This identity follows by expanding the entire Fock function and using
$\int Z^\alpha\bar Z^\beta e^{-\norm Z^2}dZ/\pi^{d_0}
=\alpha!\mathbf1_{\alpha=\beta}$. Gaussian majorants justify the
limit. It applies after coefficientwise conjugation.

For $T>0$, suppose the conjugate argument satisfies $\sum_{\tau,i}r_{\tau i}\le T\|Z\|^2$. With $\delta>0$ we apply $s^l\le l!e^s$ to $s=rT^{-1}e^{-\delta}$. Multiplying the resulting inequalities, we obtain
\[
 e^{-\|Z\|^2/2}\prod_{\tau,i}r_{\tau i}^{l_{\tau i}/2}
 \le\exp\left(\frac12\sum_{\tau,i}\{\log(l_{\tau i}!)+l_{\tau i}(\log T+\delta)\}\right)
 e^{-(1-e^{-\delta})\|Z\|^2/2}.
\]
The Gaussian integral of the last factor is $(2/(1-e^{-\delta}))^{d_0}$. We test against unit input and dual output vectors, use Lemma~\ref{lem:theta-bound}, and take the supremum. With $R=nn'$ and $d_0=fR$ this gives
\begin{equation}\label{eq:edge-parametric}
 \begin{aligned}
 \log\norm{\sigma J_{n,n'}}_{\rm op}
 &\le C_d(q_1R+1)^2+d_0\log\frac{2}{1-e^{-\delta}}\\
 &\quad+\frac12\sum_{\tau,i}\{\log(l_{\tau i}!)+l_{\tau i}(\log T+\delta)\}.
 \end{aligned}
\end{equation}
Automorphisms
which do not fix $K$ reduce to this case by ordinary complex
conjugation; the integral Gram matrices and norms are unchanged.

\subsection{Definite class counts}\label{sec:classcount}
\begin{lemma}[Short frames and the class bound]\label{in:classes}
For a standard definite group of rank $u$, we set $N_0=q_1d$ and $B_u=u(fuN_0)^2$. Every definite self-dual lattice $L_g$ admits $u$ vectors independent over $E$ whose coordinate matrices $Y_g$ satisfy $|\tau(Y_{g,ij})|\le fuN_0$ at every embedding. If $K$ contains the principal level of ideal $\mathfrak a$ in the maximal integral level, then
\begin{equation}\label{eq:manual-3-6}
 \log h(K)\le 2fu^2\log(1+(2B_u+1)\sqrt{2f})
 +4f^2u^2(\log u+\log B_u)+u^2\log\Nm_{E/\Q}\mathfrak a .
\end{equation}
\end{lemma}
\begin{proof}
For a definite self-dual lattice $L_g$ of rank $u$, we set $N_0=q_1d$. In the real trace metric its dual
satisfies $N_0L_g^*/2\subset L_g$, and a nonzero vector of $L_g$
has norm at least $\sqrt f$. The inclusion $N_0 L_g^*/2\subset L_g$ gives $\lambda_1(L_g^*)\ge2\sqrt f/N_0$. Euclidean transference \cite{Ban} therefore yields
\[
 \lambda_{2fu}(L_g)\le \frac{2fu}{\lambda_1(L_g^*)}\le\sqrt f\,uN_0\le fuN_0.
\]
Among $2fu$ real-linearly independent vectors of this length we choose $u$ vectors independent over $E$, since an $E$-subspace of dimension less than $u$ has real dimension less than $2fu$. Each complex coordinate has absolute value at most $fuN_0$. For the chosen vectors $y_i$, the Gram matrix $G=(h(y_i,y_j))$ satisfies $|\tau(G_{ij})|\le B_0=u(fuN_0)^2$ by Cauchy--Schwarz. In the basis $(y_i)$ of the free module $M_Y=\sum_i\OO_E y_i$ its Hermitian dual has coordinate module $G^{-1}\OO_E^u$ (up to the conjugation of coordinates). Self-duality of $L_g$ gives
\begin{align*}
 M_Y&\subset L_g\subset M_Y^\#,\\
 |M_Y^\#/M_Y|&=|N_{E/\Q}(\det G)|=\prod_{\tau\in\Phi}|\det\tau(G)|^2\le (u!B_0^u)^{2f}.
\end{align*}

For distinct Gram entries $a,b\in\OO_E$ we have $\prod_{\tau\in\Phi}|\tau(a-b)|^2=|N_{E/\Q}(a-b)|\ge1$. Their embedding vectors are therefore at distance at least one. The packing estimate in real dimension $2f$ gives at most $(1+2B_0\sqrt{2f})^{2f}$ choices per entry. A fixed Gram matrix determines the isometry class of $M_Y$. Every intermediate lattice corresponds to a subgroup of $M_Y^\#/M_Y$ generated by at most $2fu$ elements. Consequently the number of lattices for this matrix is at most $|M_Y^\#/M_Y|^{2fu}\le(u!B_0^u)^{4f^2u}$. The index of the principal level is bounded by the number of all matrices over $\OO_E/\mathfrak a$, namely $(\Nm_{E/\Q}\mathfrak a)^{u^2}$. We obtain
\[
 h(K)\le (1+2B_0\sqrt{2f})^{2fu^2}(u!B_0^u)^{4f^2u}(\Nm_{E/\Q}\mathfrak a)^{u^2}.
\]
Taking logarithms, using $\log(u!)\le u\log u$ and $B_0=B_u$, proves Inequality~\eqref{eq:manual-3-6}.
\end{proof}

\begin{lemma}[Integral class families]\label{lem:short-class-family}
Consider a definite value space of rank $u$ at a level with trivial stabilizers and trivial level character. At each $\tau\in\Phi$ let $(\lambda_\tau,e_\tau)$ be the weight and let $(v_{\tau,j})_j$ span $L_{\lambda_\tau}\otimes\Q$ with $v_{\tau,j}\in L_{\lambda_\tau}$ and $\|v_{\tau,j}\|_{G_{\lambda_\tau}}^2\le B_\tau$. Put $q=\sum_\tau|\lambda_\tau|$, $s=|\{\tau:e_\tau\ne0\}|$ and $K_0=fu^2q_1d$. There is an integral family spanning the value space whose squared norms at every conjugate are at most
\begin{equation}\label{eq:short-class-family}
 K_0^{2(q+us)}\prod_{\tau\in\Phi}B_\tau.
\end{equation}
\end{lemma}
\begin{proof}
At a class $g$ choose the matrix $Y_0$ of Lemma~\ref{in:classes} for $E^u\cap g\widehat{\OO}_E^u$. For each $e_\tau\ne0$ choose $Y_\tau$ for the lattice $E^u\cap g^{e_\tau}\widehat{\OO}_E^u$, which is self-dual since $g^{e_\tau}$ is unitary. We take the forms supported on one class with values
\[
 \left(\prod_{e_\tau\ne0}\tau(\overline{\det Y_\tau})\right)
 \bigotimes_{\tau\in\Phi}R_{\lambda_\tau,0}(\tau(\bar Y_0))v_{\tau,j_\tau}.
\]
Equation~\eqref{eq:auto} gives their equivariant extensions. The finite gauges act on the polynomial part by $g^{-1}Y_0$ and on the determinant factors by $\det(g^{-e_\tau}Y_\tau)$; these matrices have integral entries. The polynomial substitution of Lemma~\ref{lem:weyl} acts integrally even for noninvertible integral matrices (with determinant twist zero). At a representative $gz$ with $z$ in the level, the additional level factors act integrally by that lemma. The chosen frames are invertible, so the forms span over $\C$.

The tensor realization of the Weyl action gives operator norm at most $K_0^{|\lambda_\tau|}$, and Hadamard's inequality bounds each determinant by $K_0^u$. Multiplication gives Inequality~\eqref{eq:short-class-family}; the bounds hold under conjugation because all field embeddings satisfy the same entry bounds.
\end{proof}

\section{Integral branching and real coefficients}\label{sec:branching}
The upper restriction in Section~\ref{sec:proofB} and the quotient vectors in Section~\ref{sec:completion} use the same integral form of the Weyl representation. The distinction between its polynomial and value lattices controls the denominators.

\subsection{Differential reproduction}
In rank $j$, we use the filling matrix $E_\lambda=E$ of Lemma~\ref{lem:weyl}, the evaluation vector $p(X)=(p_i(X))_i=\operatorname{ev}_X$, the set $\mathcal T_\lambda$ of fillings, the set $C_\lambda$ of labelled columns, and the representation $S_\lambda=R_{\lambda,0}$. We choose the standard flag-minor basis of the integral straightening theorem \cite{DEP,ABW}. Selecting the rows of $E_\lambda$ corresponding to the basis fillings gives an integral matrix $B_\lambda$ with $B_\lambda E_\lambda=I$. Independently we expand $p_i(X)=\sum_\alpha D_{\alpha i}X^\alpha$. The standard flag-minor products with their fixed right tableau form a subset of the standard bitableau basis of the homogeneous polynomial ring. If $C$ is the monomial coefficient matrix of that entire basis and $J$ includes the selected basis indices, then $D=CJ$ and $J^{\mathsf T}C^{-1}D=I$, with $C\in\GL(\Z)$. We will use both integral retractions in the branching calculation.

For a diagram $\lambda$ we set $d_0=\sum_{a\in C_\lambda} h_a$, $f_\lambda(X)=\prod_{a\in C_\lambda}\det X_{[h_a],[h_a]}$, and $\mathcal P_\lambda(v)(X)=p(X)^{\mathsf T} G_\lambda v$. We use $[p,q]=p(\partial)q(0)$ and $F_\lambda=([p_i,p_j])_{ij}$ in the standard basis. The differential pairing is bilinear. The associated polynomial map is injective and satisfies $\mathcal P_\lambda(S_\lambda(A)v)(X)=\mathcal P_\lambda(v)(A^{\mathsf T} X)$, by Equation~\eqref{A:eq:covariance}.

\begin{theorem}[Differential reproduction]\label{A3:thm:common-reproduction}
With $h_\lambda=[f_\lambda,f_\lambda]$, for $q\in P_\lambda\otimes\C$ and $K_\lambda(X,Y)=p(X)^tG_\lambda p(Y)$ we have \[
 [K_\lambda(\cdot,Y),q]=h_\lambda q(Y),\qquad G_\lambda F_\lambda=h_\lambda I,
 \qquad 1\le h_\lambda\le d_0!.
\]
In particular $h_\lambda G_\lambda^{-1}$ is integral. The vectors $\eta_T=h_\lambda G_\lambda^{-1}E_\lambda^t e_T$ span over $\Q$, belong to $L_\lambda$, and satisfy $\|\eta_T\|_{G_\lambda}\le h_\lambda$.
\end{theorem}
\begin{proof}
Cauchy--Binet gives $K_\lambda(X,Y)=\sum_T p_T(X)p_T(Y)=f_\lambda(Y^tX)$. The chain rule gives $[K_\lambda(\cdot,Y),q]=[f_\lambda(X),q(YX)]$. In the flag expansion of $q(YX)$ only the canonical filling has the row degrees of $f_\lambda$, since each row in turn must occur in every column still available. Its coefficient is the value at $X=I$, namely $q(Y)$. This gives reproduction and hence $G_\lambda F_\lambda=h_\lambda I$ on taking $q=p_i$. In particular $\eta_T=F_\lambda E_\lambda^t e_T$ are integral and span over $\Q$. Their squared norms are $h_\lambda^2$ times the diagonal entries of the orthogonal projection $E_\lambda G_\lambda^{-1}E_\lambda^t$.

Let $v$ be the tensor product of the unit alternants $e_1\wedge\cdots\wedge e_{h_a}$. Then $f_\lambda(X)=\langle v,X^{\otimes d_0}v\rangle$. Pairing two degree-$d_0$ monomials counts the permutations matching their ordered pairs of indices, so $h_\lambda=\sum_{\pi\in S_{d_0}}|\langle v,\pi v\rangle|^2$. By Schur--Weyl duality $v$ belongs to the highest-weight space $[\lambda]$. Schur orthogonality and the hook formula give
\begin{equation}\label{EB:Fischer-norm}
 h_\lambda=\frac{d_0!}{\dim[\lambda]}
 =\frac{\prod_{i=1}^j(\lambda_i+j-i)!}
        {\prod_{i<l}(\lambda_i-\lambda_l+l-i)}.
\end{equation}
In particular $1\le h_\lambda\le d_0!$, including the empty diagram. The same tensor construction on the two sides of a rectangular matrix gives its highest entry $f_\lambda$. In orthonormal compact value bases the Fischer form on the Schur entries $s^\lambda_{ba}$ is invariant under the left and right compact actions. Schur orthogonality and the multiplicity-free Cauchy decomposition of the polynomial ring therefore give
\begin{equation}\label{EB:Fischer-entries}
 (s^\lambda_{ba},s^\mu_{dc})_{\rm F}
 =\mathbf1_{\lambda=\mu}\mathbf1_{b=d}\mathbf1_{a=c}h_\lambda,
 \qquad (P,Q)_{\rm F}=\sum_\alpha\alpha!\overline{[Z^\alpha]P}[Z^\alpha]Q.
\end{equation}
\end{proof}

\paragraph{Complementary columns.}\label{shared:complement}
Let $\lambda^\vee$ have columns of complementary heights, in reverse order, and let $w_0$ reverse the basis. For $l$ columns we apply Jacobi's minor identity to each flag product $p_T$,
\[
 p_T(X)\longmapsto \det(X)^l p_T(X^{-t}w_0)
\]
to the product for the complementary row sets, up to sign. Keep empty columns for the inverse operation. Applying the same rule in reverse gives the original products up to signs, so the map is unimodular on the integral polynomial lattices. On all filling coordinates it acts by a signed permutation. Hence the value Gram matrices are integrally congruent. In particular $h_{\lambda^\vee}G_\lambda^{-1}$ is integral, also after a determinant twist.

\subsection{Truncated denominators}
In particular $h_\lambda q\in\mathcal P_\lambda(L_\lambda)$ for every $q\in P_\lambda$. We need a smaller denominator when the large degree lies in initial rows. For $0\le p<j$, delete the first $\min(h_a,p)$ rows of each column to obtain $\lambda^{(p)}$. For a filling $Q$ of this truncated diagram let $Q^+$ restore those initial rows. Then
\begin{equation}\label{A3:eq:common-leading}
 h_{\lambda^{(p)}}p_{Q^+}\in\mathcal P_\lambda(L_\lambda).
\end{equation}
Let $Y'$ be the Schur complement of the leading $p$-square block and $D(Y)=\prod_a\det Y_{[\min(h_a,p)],[\min(h_a,p)]}$. Applying the Schur determinant formula column by column gives
\[
 p_{Q^+}(Y)=D(Y)p_Q(Y'),\qquad
 K_\lambda(Y,\operatorname{diag}(I_p,Z))=D(Y)K_{\lambda^{(p)}}(Y',Z).
\]
On $\operatorname{diag}(I_p,Z)$ only restored fillings survive. If $J_p$ includes these indices, then $A_0=B_\lambda J_p E_{\lambda^{(p)}}$ is integral and $A_0\operatorname{ev}_Z=\operatorname{ev}_{\operatorname{diag}(I_p,Z)}$. Since evaluations span, the kernel identity gives
$\mathcal P_\lambda(A_0\eta_Q)(Y)=D(Y)\mathcal P_{\lambda^{(p)}}(\eta_Q)(Y')=h_{\lambda^{(p)}}p_{Q^+}(Y)$.
This proves Equation~\eqref{A3:eq:common-leading} as a polynomial identity.

\begin{theorem}[Branching with a truncated denominator]\label{A3:thm:common-branch}
Let $\lambda$ have rank $j+1$, with all column heights at most $j$ (delete full-height columns into the determinant twist first), and with columns divided into $\Gamma$ (lose a box) and $\mathcal K$ (retain their heights). Let $\mu$ be the resulting diagram of rank $j$. Suppose $1\le q\le j$ and every positive retained height lies in $[q,j]$. For the multiplicity $\mu(h)$ of height $h$, we set $c_B=h_{\mu^{(q-1)}}$. There is a specified nonzero integral map $B_0:L_\lambda\to L_\mu$ with
\begin{align*}
 B_0R_{\lambda,e}(\operatorname{diag}(g,s))&=s^{e+|\Gamma|}R_{\mu,e}(g)B_0,\\
 \|B_0\|&\le c_B\le \left(\sum_{h=q}^{j}h\mu(h)\right)! .
\end{align*}
A column in $\Gamma$ has positive original height. Full-height retained columns of $\mu$ may be absorbed into its determinant exponent after the calculation.
\end{theorem}
\begin{proof}
We denote the added row by $*$. A filling $T$ contributes $m_T(X)=\epsilon_T p_{T^-}(X)$ if every removed column contains $*$ and every retained column omits it; otherwise $m_T=0$. The sign sorts the added row placed first in each removed column. We define $B_0$ by
\[
 \mathcal P_\mu(B_0v)=c_B\sum_{T\in\mathcal T_\lambda}m_T(X)(E_\lambda v)_T.
\]
By Cauchy--Binet, the sum $\sum_{T\in\mathcal T_\lambda}m_T(X)p_T(Z)$ equals the product $K_B(X,Z)$ of the leading minors with row $Z_*$ followed by the appropriate first rows of $X^{\mathsf T} Z_0$ for $\Gamma$, and ordinary leading minors of $X^{\mathsf T} Z_0$ for $\mathcal K$. Removal gives a bijection with the fillings of $\mu$, so $\sum_{T\in\mathcal T_\lambda}m_T(X)m_T(X')=K_\mu(X,X')$.

We set $p=q-1$ and denote the new height of column $a$ by $h'_a$. In a square array $W$ of rank $j$, let $P(W)$ be the product of minors with rows $2,\ldots,h_a$ and columns $1,\ldots,h_a-1$ for removed columns of original height $h_a$, and leading minors for retained columns. Cycle rows $1,\ldots,p+1$ so that rows $2,\ldots,p+1$ move to $1,\ldots,p$. The resulting filling contains the first $\min(h'_a,p)$ rows in every column of new height $h'_a$. Condition~\eqref{A3:eq:common-leading}, together with the integral row permutation and its sign, gives $v_0\in L_\mu$ with $\mathcal P_\mu(v_0)=c_BP$.

For $a=Z_{*,1}$ we take $\beta$ to be the upper triangular matrix with diagonal entries $a$, entries $\beta_{1i}=-Z_{*,i}$ for $i>1$, and all other off-diagonal entries zero. Then $(Z\beta)_*=(a^2,0,\ldots,0)$. Leading-column covariance and expansion in that row give, with $g_0$ the first $j$ rows and columns of $Z\beta$,
\[
 c_B a^{|\lambda|}K_B(X,Z)
 =a^{2|\Gamma|}\mathcal P_\mu(v_0)(g_0^{\mathsf T} X)
 =\mathcal P_\mu(a^{2|\Gamma|}S_\mu(g_0)v_0)(X).
\]
On the right every coefficient in $Z$ belongs to $\mathcal P_\mu(L_\mu)$. As $a$ is a monomial variable, coefficient comparison gives the same assertion for $c_BK_B(X,Z)$ without $a^{|\lambda|}$. We expand $c_BK_B(X,Z)=\sum_i p_i(Z)v_i(X)$ and let $D_{\alpha i}$ be the integral monomial coefficient matrix of the standard basis in $Z$. Every coefficient $w_\alpha(X)=\sum_iD_{\alpha i}v_i(X)$ lies in $\mathcal P_\mu(L_\mu)$. For an integral left inverse $D^-$ as above,
\[
 \mathcal P_\mu(B_0e_i)=v_i=\sum_\alpha(D^-)_{i\alpha}w_\alpha\in\mathcal P_\mu(L_\mu).
\]
Injectivity of $\mathcal P_\mu$ gives $B_0e_i\in L_\mu$.

For nonvanishing take $Z_0=(I_j,0)$, $Z_*=(1,0,\ldots,0)$. The product is the nonzero polynomial $P$. Substituting $\operatorname{diag}(g,s)Z$ multiplies $K_B(g^{\mathsf T} X,Z)$ by $s^{|\Gamma|}$, proving equivariance on evaluations and hence everywhere. The kernel identity with conjugated second argument gives
\[
 \langle (m_T(X))_T,(m_T(X'))_T\rangle=\langle\operatorname{ev}_X,\operatorname{ev}_{X'}\rangle_{G_\mu}.
\]
Thus $J_B\operatorname{ev}_X=(m_T(X))_T$ defines an isometry on the span of evaluations, and the defining equation for $B_0$ gives $B_0=c_BJ_B^*E_\lambda$. Here the adjoint of $E_\lambda$ is $G_\lambda^{-1}E_\lambda^t$, so $E_\lambda^*E_\lambda=I$ and $\|B_0\|\le c_B$. With $p=q-1$ the truncated degree is $d'=\sum_{h=q}^j(h-q+1)\mu(h)$. Theorem~\ref{A3:thm:common-reproduction} now gives
\[
 c_B\le d'!\le\left(\sum_{h=q}^jh\mu(h)\right)!.
\]
\end{proof}

A full-height column has only one filling. Absorbing it into the determinant exponent preserves both the value lattice and its Gram matrix. The calculation fixes a map on the branching line. Identifying the scalar of a particular period on that line is a separate step.
\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\subsection{The real coefficient and its estimates}

At a real place we work with
\[
 J=\operatorname{diag}(\varepsilon_1,\ldots,\varepsilon_n),\qquad
 G=U(J),\qquad K=G\cap U(n),\qquad n=p+q.
\]
Here $p$ and $q$ count the positive and negative signs. We denote the equal-sign block diagonal part of $g$ by $a_g$, the operator norm by $\|g\|$ and the Frobenius norm by $\|g\|_F$. The unitary relation gives
\[
 g^{-1}=Jg^*J,\qquad \|g^{-1}\|=\|g\|\ge1,
 \qquad B_\eta=\{g\in G:\|g-1\|\le\eta\}.
\]
We normalize Haar measure on $K$ to have mass one and choose a regular Harish--Chandra parameter $\lambda\in((n-1)/2+\mathbb Z)^n$, with positive roots $e_i-e_j$ for $\lambda_i>\lambda_j$. Let $\rho$ and $\rho_c$ denote the half sums of the positive roots and the compact positive roots, respectively. We set
\[
 \mu=w=\lambda+\rho,\qquad \Lambda=\lambda+\rho-2\rho_c,
 \qquad \gamma(\lambda)=\min_{\varepsilon_i\ne\varepsilon_j}|\lambda_i-\lambda_j|.
\]
We set $\gamma(\lambda)=+\infty$ in the definite case and take the negative of the automorphic source parameter at an oscillator junction. Within the local real estimates $L$ denotes a bound on $\max_i|\lambda_i|$, not $\log b$. For each set of indices $S$ we use the principal minor $\Delta_S(Z)=\det Z_{S,S}$ with $\Delta_\varnothing=1$. For $\nu\in\mathbb Z^n$ we set
\[
 m_\nu(Z)=\det(Z)^{\min_i\nu_i}
 \prod_{\min_i\nu_i<t\le\max_i\nu_i}\Delta_{\{i:\nu_i\ge t\}}(Z).
\]
The product runs over integral $t$; we use the rational function on the locus where its denominators do not vanish. On $K$, $m_\Lambda(k)=\langle v,\tau_\Lambda(k)v\rangle$ for the unit highest vector $v$. In particular
\[
 c_\Lambda:=\int_K|m_\Lambda(k)|^2dk=(\dim\tau_\Lambda)^{-1}.
\]

\begin{proposition}[The exact highest-line coefficient]\label{cr:A3:c9:coefficient}
Let $v$ be the unit highest vector of the lowest compact type $\tau_\Lambda$ of $\pi_\lambda$. For $p_0,q_0\in K$ and $z>0$ in $G$,
\begin{equation}\label{cr:A3:det-eq:FJ}
 \begin{aligned}
 c_\lambda(p_0zq_0^{-1})=\psi_\lambda(p_0zq_0^{-1})
 &:=\langle v,\pi_\lambda(p_0zq_0^{-1})v\rangle\\
 &=c_\Lambda^{-1}\int_K
 \frac{m_\Lambda(p_0u)\overline{m_\Lambda(q_0u)}}{m_{-\mu}(u^*zu)}\,du.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
We use cohomological induction from the Borel with torus weight $\lambda-\rho$ \cite[Theorems~9.20 and~12.21]{KnappRT}. The good-range inequalities and the lowest compact weight are
\[
 \langle\lambda,e_i-e_j\rangle>0\quad(\lambda_i>\lambda_j),
 \qquad (\lambda-\rho)+2(\rho-\rho_c)=\Lambda.
\]
We order the indices by decreasing $\lambda_i$. For $l\in K$ and $x=z^{1/2}$ we take the triangular decomposition $lx=n_ld_lu_l$ in $\operatorname{GL}_n(\mathbb C)$, where $n_l$ is upper unitriangular, $d_l>0$ is diagonal and $u_l$ is unitary. For a terminal interval $S=\{i:\lambda_i\le\lambda_j\}$,
\[
 lzl^*=n_ld_l^2n_l^*,\qquad
 (lzl^*)_{S,S}=(n_l)_{S,S}(d_l^2)_{S,S}(n_l)_{S,S}^*,
\]
so that, writing $d_l^\nu=\prod_i(d_l)_{ii}^{\nu_i}$, we have
\[
 \Delta_S(lzl^*)=\prod_{i\in S}(d_l)_{ii}^2,
 \qquad m_{-\mu}(lzl^*)=d_l^{-2\mu}.
\]
In Sun's formula \cite[Theorem~6.3 and Equations~(25)--(26)]{Sun}, the diagonal argument is $d_l^2$. The inducing character and the determinant of the positive nilradical have combined weight $(\lambda-\rho)+2\rho=\mu$, so their value on $d_l^2$ is $d_l^{2\mu}$.

With $P_v$ the orthogonal projection onto $\mathbb C v$, the highest-line entry of the compact-type integral, for $q_0=1$, is
\begin{align*}
 \psi_\lambda(p_0z)
 &=\dim(\tau_\Lambda)\int_K d_l^{2\mu}
   \langle v,\tau_\Lambda(p_0l^{-1})P_v\tau_\Lambda(l)v\rangle\,dl\\
 &=c_\Lambda^{-1}\int_K
 \frac{m_\Lambda(p_0u)\overline{m_\Lambda(u)}}{m_{-\mu}(u^*zu)}\,du,
\end{align*}
where we substitute $u=l^{-1}$ and use Schur orthogonality. For arbitrary $q_0$ we apply the same formula to $(p_0q_0^{-1})(q_0zq_0^{-1})$ and change the variable from $u$ to $q_0u$. The normalization follows from $\psi_\lambda(1)=c_\Lambda^{-1}\int_K|m_\Lambda(u)|^2du=1$.
\end{proof}

\begin{lemma}\label{cr:A3:det-lem:minors}
Let $y\in U(J)$ be positive definite.
\begin{itemize}
\item[(i)] $\det y=1$, and $\Delta_S(y)=\Delta_{S^c}(y)\ge1$ for every $S$.
\item[(ii)] Let $B_1,\dots,B_s$ be consecutive intervals partitioning an ordering of the indices, each of constant sign, and $T_j=B_1\cup\dots\cup B_j$. Then $\prod_{j=1}^{s-1}\Delta_{T_j}(y)^2\ge\det(a_y)$.
\end{itemize}
\end{lemma}

\begin{proof}
Since $y>0$ and $y^{-1}=JyJ$, we have $\det y=1$. Jacobi's identity and Fischer's inequality give
\[
 \Delta_S(y)=\Delta_{S^c}(y^{-1})=\Delta_{S^c}(y),
 \qquad 1=\det y\le\Delta_S(y)^2.
\]
For $s=1$ we have $a_y=y$ and both sides equal $1$. For $s\ge2$ we set $U_j=B_j\cup\cdots\cup B_s$. Since $T_j\cup U_j$ is the full set and $T_j\cap U_j=B_j$, Koteljanskii's inequality \cite[Theorem~7.8.9]{HJ13},
\begin{align*}
 \prod_{j=1}^{s-1}\Delta_{T_j}(y)^2
 &=\Delta_{B_1}(y)\prod_{j=2}^{s-1}\bigl(\Delta_{T_j}(y)\Delta_{U_j}(y)\bigr)\Delta_{B_s}(y)\\
 &\ge\prod_{j=1}^s\Delta_{B_j}(y)
 \ge\Delta_{\{i:\varepsilon_i=1\}}(y)\Delta_{\{i:\varepsilon_i=-1\}}(y)\\
 &=\det a_y.
\end{align*}
\end{proof}

\begin{proposition}[Coefficient decay]\label{cr:A3:det-prop:A1}\label{cr:A3:c9:coefficient-decay}
Let $\lambda$ be a parameter with $\gamma(\lambda)\ge c\ge0$. For every $g\in U(J)$,
\[
\lvert\psi_\lambda(g)\rvert^2\,\lvert\det a_g\rvert^{c}\le1 .
\]
Consequently $\lvert\psi_\lambda(g)\rvert\le(2/\lVert g\rVert)^{c}$, $\lvert\psi_\lambda(g)\rvert^4\le(1+\lVert g-a_g\rVert_F^2)^{-c}$, and $\lvert\psi_\lambda\rvert\le1$.
\end{proposition}

\begin{proof}
We take the polar decomposition $g=kz$ with $k\in K$ and $z$ positive definite. Since $k$ is block diagonal, $a_g=ka_z$ and $\lvert\det a_g\rvert=\det a_z$. For $u\in K$ the positive matrix $y=u^*zu$ satisfies $a_y=u^*a_zu$ and $\det a_y=\det a_z$. We order indices by increasing $\mu$ and denote the first $k$ by $[k]$. Since $\det y=1$,
\[
m_{-\mu}(y)=\prod_{k=1}^{n-1}\Delta_{[k]}(y)^{d_k},\qquad d_k=\mu_{(k+1)}-\mu_{(k)}=\lambda_{(k+1)}-\lambda_{(k)}+1 ,
\]
because $\{i:-\mu_i\ge t\}=\{i:\mu_i\le-t\}$ runs through the sets $[k]$, each $d_k$ times, and $\rho$ increases by exactly $1$ between consecutive indices. 

If consecutive indices $(k),(k+1)$ have different signs then $d_k\ge\gamma(\lambda)+1\ge c$. Let $C$ be the set of such $k$; the maximal runs of constant sign are blocks as in Lemma~\ref{cr:A3:det-lem:minors}(ii), with $T_j=[k]$ for $k\in C$. Since every $\Delta_{[k]}(y)\ge1$,
\[
m_{-\mu}(y)\ge\prod_{k\in C}\Delta_{[k]}(y)^{c}\ge\det(a_y)^{c/2}=\det(a_z)^{c/2}.
\]
In Equation~\eqref{cr:A3:det-eq:FJ} we take $p_0=k$ and $q_0=1$. Cauchy--Schwarz and invariance of compact Haar give
\begin{align*}
 |\psi_\lambda(g)|
 &\le\frac{\det(a_z)^{-c/2}}{c_\Lambda}
 \left(\int_K|m_\Lambda(ku)|^2du\int_K|m_\Lambda(u)|^2du\right)^{1/2}\\
 &=\det(a_z)^{-c/2}=|\det a_g|^{-c/2}.
\end{align*}

For the two norm estimates we take the Cartan decomposition $g=k_1a_tk_2$, with blocks
\[
 a_t\big|_i=\begin{pmatrix}\cosh t_i&\sinh t_i\\\sinh t_i&\cosh t_i\end{pmatrix}
\]
on the $r$ opposite-sign pairs and identity elsewhere. Thus
\begin{align*}
 |\det a_g|&=\prod_{i=1}^r\cosh^2t_i
 \ge\cosh^2t_{\max}\ge\frac{e^{2t_{\max}}}{4}
 =\frac{\|g\|^2}{4}.
\end{align*}
Writing $g=\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}$ by sign, $g^*Jg=J$ gives
\[
 A^*A=I+C^*C,\qquad D^*D=I+B^*B,
 \qquad a_g^*a_g=I+(g-a_g)^*(g-a_g).
\]
For $X=(g-a_g)^*(g-a_g)\ge0$, $\det(I+X)\ge1+\operatorname{tr}X$. Consequently
\[
 |\det a_g|^2\ge1+\|g-a_g\|_F^2,
 \qquad |\psi_\lambda(g)|^4\le(1+\|g-a_g\|_F^2)^{-c}.
\]
Hence
\[
 |\psi_\lambda(g)|\le(2/\|g\|)^c,
 \qquad |\psi_\lambda(g)|\le1.
\]
\end{proof}

\subsubsection{Haar estimates}\label{cr:A3:det-sec:measure}
\begin{lemma}[Covering and decay]\label{cr:A3:det-lem:cover}
Let $S\subset G$ be a closed subgroup with right Haar measure $\mu_S$ and let $x,z\in G$. Put $j(s)=x^{-1}sx$ and $B_x=\{s\in S:\|j(s)-1\|\le1\}$. For $R\ge1$,
\begin{equation}\label{cr:A3:eq:s4-cover}
 \mu_S\{s:\|j(s)z\|\le R\}\le(1+4R^2)^{2n^2}\mu_S(B_x).
\end{equation}
For $0<\eta\le1$, $\operatorname{vol}_G(B_1)\le(1+16/\eta)^{2n^2}\operatorname{vol}_G(B_\eta)$.
For $c\ge8n^2+1$ one also has
\[
 \int_S(2/\|j(s)z\|)^c\,d\mu_S(s)\le16^c\mu_S(B_x).
\]
\end{lemma}
\begin{proof}
In a radius-$R$ ball of $M_n(\C)$ a maximal $\epsilon$-separated subset has at most $(1+2R/\epsilon)^{2n^2}$ points by comparing disjoint balls of radius $\epsilon/2$ with the ball of radius $R+\epsilon/2$. For $j(s)z,j(s_i)z$ in one covering ball and of norm at most $R$ we have
$\|j(ss_i^{-1})-1\|\le2\epsilon R$
since inversion preserves the norm. We take $\epsilon=1/(2R)$ and use right invariance for Inequality~\eqref{cr:A3:eq:s4-cover}. We take $R=2$, $\epsilon=\eta/4$ for $B_1$. For the integral, write $F(R)$ for the left side of Inequality~\eqref{cr:A3:eq:s4-cover}. Even the weaker bound $F(R)\le5^{2n^2}R^{8n^2}\mu_S(B_x)$ gives
\[
 2^c c\int_1^\infty R^{-c-1}F(R)\,dR
 \le 2^c5^{2n^2}\frac{c}{c-8n^2}\mu_S(B_x)\le16^c\mu_S(B_x).
\]
\end{proof}
\begin{lemma}[Uniform decay integral]\label{cr:A3:det-lem:decayint}
Let $H=U(J)$ have rank $n$, embed $H$ in $U(J\oplus J')$ by $h\mapsto h\oplus1$, and let $c\ge8n^2+1$. For every $y\in U(J\oplus J')$,
\[
 \int_H(2/\|(h\oplus1)y\|)^c\,dh\le16^c\operatorname{vol}_H(B_1).
\]
\end{lemma}
\begin{proof}
For $h,h_1$ in the same radius-$R$ sublevel set we have $\|hh_1^{-1}\|\le R^2$ by cancellation of $y$. Fixing one $h_1$ when possible and applying Inequality~\eqref{cr:A3:eq:s4-cover} in $H$ bounds its volume by $(1+4R^4)^{2n^2}\operatorname{vol}_H(B_1)$. The preceding integral bound applies unchanged.
\end{proof}

\subsubsection{Formal degree and derivatives}
\begin{theorem}[The real coefficient]\label{cr:A3:f3:thm:real-coefficient}
Suppose $\gamma(\lambda)\ge8n^2+1$ and $\max_i|\lambda_i|\le L$.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item The coefficient $\psi_\lambda$ has the integral representation in Equation~\eqref{cr:A3:det-eq:FJ}.
\item If $0\le A\le\gamma(\lambda)$, then
$|\psi_\lambda(g)|\le(2/\|g\|)^A$. If $\gamma(\lambda)>A+8n^2$, then $\int_G(1+\|g\|)^A|\psi_\lambda(g)|\,dg<\infty$.
\item For the chosen Haar measure, $d_\lambda=(\int_G|\psi_\lambda|^2)^{-1}$ is the formal degree. Both $e_+=d_\lambda\psi_\lambda$ and $e_-=d_\lambda\overline{\psi_\lambda}$ are self-adjoint convolution idempotents.
\item For an orthonormal basis $(X_a)_a$ of the noncompact real subspace for $\operatorname{tr}(XY)$,
\[
 \sum_a\|d\pi_\lambda(X_a)v\|^2\le2n(L+n)^2.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Propositions~\ref{cr:A3:c9:coefficient} and~\ref{cr:A3:det-prop:A1} give (i) and the pointwise bound. In the noncompact case, by Inequality~\eqref{cr:A3:eq:s4-cover} the dyadic shell of radius $2^j$ contributes $O(2^{j(A+4n^2-\gamma(\lambda))})$ to the weighted integral. The compact case is immediate. Schur orthogonality \cite[Chapter~IX]{KnappRT} gives $\psi_\lambda*\psi_\lambda=d_\lambda^{-1}\psi_\lambda$ for $(f*g)(x)=\int_G f(xy^{-1})g(y)\,dy$. Unitarity gives self-adjointness and conjugation gives the other idempotent.

For an orthonormal compact basis $(Y_b)_b$ for $-\operatorname{tr}(XY)$, we set
\[
 C_G=\sum_{i,j=1}^n E_{ij}E_{ji}=\sum_a X_a^2-\sum_b Y_b^2,
 \qquad C_K=-\sum_bY_b^2.
\]
The Casimir eigenvalues are $\|\lambda\|^2-\|\rho\|^2$ and $\|\Lambda+\rho_c\|^2-\|\rho_c\|^2$, respectively. Unitarity yields
\begin{align*}
 \sum_a\|d\pi_\lambda(X_a)v\|^2
 &=\langle v,d\pi_\lambda(C_K-C_G)v\rangle\\
 &=2\langle\lambda,\rho-\rho_c\rangle+\|\rho-\rho_c\|^2+\|\rho\|^2-\|\rho_c\|^2\\
 &\le n^2 L+n^3/2\le2n(L+n)^2.
\end{align*}
\end{proof}

\begin{lemma}[Near the identity]\label{cr:A3:det-lem:near1}
Let $\lambda$ satisfy $\gamma(\lambda)\ge8n^2+1$ and $\lvert\lambda_i\rvert\le L$. For $X$ in the Lie algebra of $U(J)$, $\lvert\psi_\lambda(e^X)-1\rvert\le3n(n+L)\lVert X\rVert_F$. In particular $\lvert\psi_\lambda(g)\rvert\ge1/2$ when $\lVert g-1\rVert_F\le\rho_0(n,L):=(12n(n+L))^{-1}$.
\end{lemma}

\begin{proof}
We write $X=X_{\mathfrak k}+X_{\mathfrak p}$. The weights of $\tau_\Lambda$ lie in the convex hull of the Weyl orbit of $\Lambda$. Hence
\begin{align*}
 \|d\pi(X_{\mathfrak k})v\|&\le n(L+n)\|X\|_F,\\
 \|d\pi(X_{\mathfrak p})v\|&\le\sqrt{2n}(L+n)\|X\|_F
 \quad\text{(Theorem~\ref{cr:A3:f3:thm:real-coefficient}(iv))}.
\end{align*}
Unitarity gives
\begin{align*}
 |\psi_\lambda(e^X)-1|&\le\|(\pi(e^X)-1)v\|\\
 &\le\int_0^1\|\pi(e^{sX})d\pi(X)v\|\,ds
 \le3n(L+n)\|X\|_F.
\end{align*}
For $\|g-1\|_F\le\rho_0$, the principal logarithm satisfies $\|\log g\|_F\le2\|g-1\|_F$ and belongs to $\mathfrak u(J)$. The stated lower bound follows.
\end{proof}

\begin{lemma}[Gaussian shape]\label{cr:A3:det-lem:G}
Let $\lambda$ be a parameter on $U(J)$ of rank $n$, with $\gamma(\lambda)>2n$ and $\lvert\lambda_i\rvert\le L$. Let $T\ge\max(1,n^2,n^2\log(n+L+1))$, and let $g\in U(J)$ with $\lVert g-1\rVert_F\le\delta$, $10^{12}\delta T\le1$. Then there is $\kappa_g\in[0,1]$ with
\[
\Bigl\lvert\psi_\lambda(g)\,e^{-\mathrm{tr}(\Lambda\log g)}-\kappa_g\Bigr\rvert\le\frac{\kappa_g}{10}+e^{-100T}.
\]
\end{lemma}

We use $\|\cdot\|_F$ for the Frobenius norm, denoted by $\|\cdot\|$ only within the Gaussian calculation. For $\|X\|_{\rm op}<1$,
\[
 \log(1+X)=\int_0^1(1+sX)^{-1}X\,ds
 =\sum_{j\ge1}(-1)^{j+1}X^j/j,
 \qquad \det(1+X)=e^{\operatorname{tr}\log(1+X)}.
\]
If $\|X\|_{\rm op}\le1/2$, then $\|\log(1+X)\|\le2\|X\|$. We call a matrix $x$ accretive if $x+x^*>0$. Each principal submatrix of an accretive matrix is invertible.

\paragraph{Equivariance of weight minors}

Let $K_{\mathbb C}$ be the group of invertible block-diagonal matrices. We order the indices of each block by $\lambda$. Let $B^+\subset K_{\mathbb C}$ be the subgroup of matrices $b$ with $b_{ij}=0$ unless $i=j$ or ($\varepsilon_i=\varepsilon_j$ and $\lambda_i>\lambda_j$), and $B^-=(B^+)^{\mathsf T}$. Let $N^\pm\subset B^\pm$ be the unipotent elements, $\mathfrak n^\pm$ their Lie algebras, and $\mathfrak t$ the diagonal matrices. For $b\in B^\pm$ we set $\chi_w(b)=\prod_ib_{ii}^{w_i}$.

\begin{lemma}\label{cr:A3:det-lem:equiv}
The minor $m_\Lambda$ transforms by $\chi_\Lambda$ on the right under $B^+$ and on the left under $B^-$. For $m_{-\mu}$ the two groups interchange and the character is $\chi_{-\mu}$. Both minors are invariant under transposition.
\end{lemma}
\begin{proof}
Let $\lambda_i>\lambda_j$ in one block, with $s$ indices strictly between them in the $\lambda$-order, $s_c$ of them in the block. Then $\rho_i-\rho_j=s+1$, $\rho_{c,i}-\rho_{c,j}=s_c+1$, and $\lambda_i-\lambda_j\ge s+1$. So $\mu_i-\mu_j\ge2s+2>0$ and $\Lambda_i-\Lambda_j\ge2(s-s_c)\ge0$.
Thus $B^+$ preserves every coordinate space indexed by $\{i:\Lambda_i\ge t\}$, and $B^-$ does so for $-\mu$. Right multiplication multiplies the corresponding principal minor by the product of the diagonal entries there. Counting these factors with the determinant power gives the stated character. Transposition gives the left actions.
\end{proof}

\paragraph{The holomorphic shift}

For $k_1,k_2\in K_{\mathbb C}$ and $x$ accretive put
\[
\Psi(k_1,x,k_2)=c_\Lambda^{-1}\int_K\frac{m_\Lambda(k_1u)\,m_\Lambda(u^*k_2)}{m_{-\mu}(u^*xu)}\,du ,
\]
which is holomorphic in $(k_1,x,k_2)$. Since $m_\Lambda$ is a rational function over $\mathbb Q$ and is invariant under transposition, $m_\Lambda(u^*q^{*})=\overline{m_\Lambda(qu)}$ for $q\in K$. So Equation~\eqref{cr:A3:det-eq:FJ} reads
\begin{equation}\label{cr:A3:det-eq:FJPsi}
\psi_\lambda(k_1zk_2)=\Psi(k_1,z,k_2)\qquad(k_1,k_2\in K,\ z\in U(J)\text{ positive definite}).
\end{equation}
Substituting $v=\bar u$ (an automorphism of $K$ that preserves $du$) gives $\Psi(k_1,x,k_2)=\Psi(k_2^{\mathsf T},x^{\mathsf T},k_1^{\mathsf T})$.

\begin{lemma}[Shift invariance]\label{cr:A3:det-lem:shift}
Let $a:[0,1]\to K_{\mathbb C}$ be a smooth path with $a_s^{-1}x$ accretive for all $s$. Then $\Psi(k_1a_1,a_1^{-1}x,k_2)=\Psi(k_1a_0,a_0^{-1}x,k_2)$.
\end{lemma}

\begin{proof}
The function $\Theta(a)=\Psi(k_1a,a^{-1}x,k_2)$ is holomorphic on the open set of $a$ with $a^{-1}x$ accretive. It suffices to show that its derivative in the direction $aY$ vanishes for $Y\in\mathfrak k$, the anti-Hermitian block-diagonal matrices, because $\mathfrak k\otimes\mathbb C$ is the Lie algebra of $K_{\mathbb C}$ and the derivative is complex linear. Substituting $u=e^{-tY}w$,
\[
\Theta(ae^{tY})=c_\Lambda^{-1}\int_K\frac{m_\Lambda(k_1aw)\,m_\Lambda(e^{tY_w}w^*k_2)}{m_{-\mu}(W e^{-tY_w})}\,dw,\qquad Y_w=w^*Yw,\quad W=w^*a^{-1}xw .
\]
Decompose $Y_w=N_++D+N_-$ along $\mathfrak n^+\oplus\mathfrak t\oplus\mathfrak n^-$. Denote the integrand at zero by $\mathcal G(w)$ and complexify $V_X\mathcal G(w)=\frac d{ds}\mathcal G(we^{sX})|_0$ from $\mathfrak k$. By Lemma~\ref{cr:A3:det-lem:equiv} the $N_-$ derivative vanishes. For $N_+$, right variation of $w$ leaves the first numerator unchanged and the left variation of $W$ contributes zero. The remaining two variations are exactly the negatives of those in the display. Thus
\[
 c_\Lambda\frac d{dt}\Theta(ae^{tY})\Big|_0
 =\int_K\bigl(-V_{N_+(w)}\mathcal G+\mathrm{tr}((\Lambda-\mu)D)\mathcal G\bigr)\,dw .
\]
Let $(Z_\alpha)$ be a basis of $\mathfrak k$ orthonormal for $\langle A,B\rangle=-\mathrm{tr}(AB)$, extended bilinearly to $\mathfrak k\otimes\mathbb C$, and write $N_+(w)=\sum_\alpha\varphi_\alpha(w)Z_\alpha$ with $\varphi_\alpha=\langle N_+(w),Z_\alpha\rangle$. Right invariance of $dw$ gives $\int_KV_{Z_\alpha}F\,dw=0$ for smooth $F$, so
\[
\int_KV_{N_+(w)}\mathcal G\,dw=-\int_K\mathcal G\sum_\alpha V_{Z_\alpha}\varphi_\alpha\,dw .
\]
Since $Y_{we^{sZ}}=e^{-sZ}Y_we^{sZ}$, $V_{Z}\varphi_\alpha=\langle\pi_+[Y_w,Z],Z_\alpha\rangle$, where $\pi_+$ is the projection onto $\mathfrak n^+$ along $\mathfrak t\oplus\mathfrak n^-$. So $\sum_\alpha V_{Z_\alpha}\varphi_\alpha=\mathrm{tr}(\pi_+\circ\mathrm{ad}\,Y_w)$. In the basis of matrix units, the coefficient of $E_{ij}$ in $[Y_w,E_{ij}]$ is $D_i-D_j$, so
\[
\mathrm{tr}(\pi_+\circ\mathrm{ad}\,Y_w)=\sum_{\varepsilon_i=\varepsilon_j,\ \lambda_i>\lambda_j}(D_i-D_j)=\mathrm{tr}(2\rho_cD).
\]
Altogether the derivative is $c_\Lambda^{-1}\int_K\mathcal G\,\mathrm{tr}((2\rho_c+\Lambda-\mu)D)\,dw=0$, since $\Lambda=\mu-2\rho_c$.
\end{proof}

\begin{proposition}[Shifted formula]\label{cr:A3:det-prop:shift}
Let $\gamma(\lambda)>2n$ and $g\in U(J)$ with $X=g-1$, $\lVert X\rVert\le\frac1{16}$. Let $u$ (resp.\ $r$) keep the entries $X_{ij}$ with $\varepsilon_i=\varepsilon_j$ and $\lambda_i<\lambda_j$ (resp.\ $\lambda_i>\lambda_j$), and zero elsewhere. Put $y=(1-u)g(1-r)$. Then
\[
\psi_\lambda(g)=c_\Lambda^{-1}\int_K\frac{\lvert m_\Lambda(k)\rvert^2}{m_{-\mu}(k^*yk)}\,dk .
\]
\end{proposition}

\begin{proof}
Every matrix below lies within operator distance $\frac12$ of $1$, hence is accretive. We write $g=e^Az$ with $A\in\mathfrak k$ small and $z$ positive definite (polar decomposition). By Equation~\eqref{cr:A3:det-eq:FJPsi}, $\psi_\lambda(g)=\Psi(e^A,z,1)$, and Lemma~\ref{cr:A3:det-lem:shift} along $a_s=e^{-sA}$ gives $\Psi(1,g,1)$. Along $a_s=(1-su)^{-1}$ it gives $\Psi((1-u)^{-1},(1-u)g,1)=\Psi(1,g,1)$; since $(1-u)^{-1}\in N^-$, Lemma~\ref{cr:A3:det-lem:equiv}(iii) gives $\Psi(1,(1-u)g,1)=\Psi(1,g,1)$. We set $x=(1-u)g$. By transposition $\Psi(1,x(1-r),1)=\Psi(1,(1-r)^{\mathsf T}x^{\mathsf T},1)$, and $(1-r)^{\mathsf T}\in N^-$, so the same argument gives $\Psi(1,x^{\mathsf T},1)=\Psi(1,x,1)$. Finally $m_\Lambda(u^*)=\overline{m_\Lambda(u)}$.
\end{proof}

\paragraph{A determinant expansion}

\begin{lemma}\label{cr:A3:det-lem:DC}
Let $P,Q$ be orthogonal projections and $X,Y$ matrices with $\lVert X\rVert\le\delta\le\frac14$, $\mathrm{tr}([P,Q]Y)=0$, $\lVert[P,X]-Y\rVert\le\delta c$, $\lVert Y\rVert\le c$ and $\lVert Q-P\rVert\le c$. Then
\[
\det(1+PX)=\exp\bigl(\mathrm{tr}(Q\log(1+X))-\tfrac14\mathrm{tr}(Y^2)+\varrho\bigr),\qquad\lvert\varrho\rvert\le20\,\delta c^2 .
\]
\end{lemma}

\begin{proof}
We set $V_s=(1+sPX)^{-1}$, $W_s=(1+sX)^{-1}$ and $D=Q-P$. Since $\frac d{ds}\log\det(1+sPX)=\mathrm{tr}(V_sPX)$ and $\frac d{ds}\mathrm{tr}(Q\log(1+sX))=\mathrm{tr}(QW_sX)$, the claim holds with
\[
\varrho=\int_0^1\Bigl[\mathrm{tr}(V_sPX)-\mathrm{tr}(PW_sX)-\mathrm{tr}(DW_sX)+\tfrac s2\mathrm{tr}(Y^2)\Bigr]ds .
\]
We use blocks for $P=\mathrm{diag}(1,0)$, with $R=(1+sX_{22})^{-1}$. Then $\mathrm{tr}(V_sPX)=\mathrm{tr}((1+sX_{11})^{-1}X_{11})$, and by Schur complements $W_{11}=(1+sX_{11}-s^2X_{12}RX_{21})^{-1}$, $W_{12}=-sW_{11}X_{12}R$ and $W_{21}=-sRX_{21}W_{11}$. Since $\|sX\|_{\mathrm{op}}\le\delta$, the resolvent identities give
\[
 \|R-I\|_{\rm op}\le\frac{\delta}{1-\delta}\le\tfrac43\delta,
 \qquad \|W_{11}-I\|_{\rm op}\le\|W_s-I\|_{\rm op}\le2\delta.
\]
Substituting the three Schur complement formulas, we find
\begin{align*}
\mathrm{tr}(V_sPX)-\mathrm{tr}(PW_sX)&=s\,\mathrm{tr}(W_{11}X_{12}RX_{21})-s^2\mathrm{tr}\bigl((1+sX_{11})^{-1}X_{12}RX_{21}W_{11}X_{11}\bigr)\\
&=s\,\mathrm{tr}(X_{12}X_{21})+e_1 ,
\end{align*}
with $\lvert e_1\rvert\le8\delta\lVert X_{12}\rVert\lVert X_{21}\rVert\le4\delta\lVert[P,X]\rVert^2$. Since $[P,X]=\begin{psmallmatrix}0&X_{12}\\-X_{21}&0\end{psmallmatrix}$, $s\,\mathrm{tr}(X_{12}X_{21})=-\frac s2\mathrm{tr}([P,X]^2)$. Then
\[
\bigl\lvert\tfrac s2\bigl(\mathrm{tr}(Y^2)-\mathrm{tr}([P,X]^2)\bigr)\bigr\rvert=\tfrac s2\bigl\lvert\mathrm{tr}\bigl((Y-[P,X])(Y+[P,X])\bigr)\bigr\rvert\le1.2\,\delta c^2 .
\]
Expanding $Q^2=Q$ for $Q=P+D$ gives $PD+DP+D^2=D$. The two diagonal blocks satisfy
\[
 PDP=-PD^2P,\qquad (1-P)D(1-P)=(1-P)D^2(1-P).
\]
In particular $\|D_{11}\|+\|D_{22}\|\le\sqrt2\|D^2\|\le\sqrt2c^2$. With $\|W_sX\|\le\frac43\delta$, Cauchy--Schwarz on the diagonal blocks gives
\[
 |\mathrm{tr}(D_{11}(W_sX)_{11})+\mathrm{tr}(D_{22}(W_sX)_{22})|
 \le1.9\,\delta c^2.
\] For the off-diagonal blocks, $W_sX=X-sXW_sX$, and
\[
\mathrm{tr}(D_{12}X_{21})+\mathrm{tr}(D_{21}X_{12})=-\mathrm{tr}([P,D][P,X])=-\mathrm{tr}\bigl([P,D]([P,X]-Y)\bigr),
\]
because $\mathrm{tr}([P,D]Y)=\mathrm{tr}([P,Q]Y)=0$; this is at most $\delta c^2$. From $(XW_sX)_{21}=X_{21}(W_sX)_{11}+X_{22}(W_sX)_{21}$ and $\lVert(W_sX)_{21}\rVert\le2\lVert X_{21}\rVert$ we get $\lVert(XW_sX)_{21}\rVert\le4\delta\lVert X_{21}\rVert$, and likewise for the $(1,2)$ block. So the remaining terms are at most $4\delta\lVert D\rVert\lVert[P,X]\rVert\le5\delta c^2$, using $\lVert[P,X]\rVert\le\frac54c$. The sum of the bounds is at most $20\delta c^2$.
\end{proof}

\paragraph{Principal minors at the shifted point}

\begin{lemma}\label{cr:A3:det-lem:minorexp}
In the setting of Proposition~\ref{cr:A3:det-prop:shift} let $\lVert X\rVert\le\delta$ with $\delta\le\frac1{16}$ and $n\delta\le\frac1{100}$, let $S$ be a set of indices with $\lambda_i<\lambda_j$ for all $i\in S$, $j\notin S$, and let $P$ be the coordinate projection onto $S$. For every $k\in K$,
\[
\Delta_S(k^*yk)=\exp\bigl(\mathrm{tr}(P\log g)+\tfrac14\lVert[P,X]\rVert^2+\varrho\bigr),\qquad\lvert\varrho\rvert\le1000\,\delta\bigl(\lVert[P,X]\rVert^2+\lVert[P,k]\rVert^2\bigr).
\]
\end{lemma}

\begin{proof}
Multiplying the three matrices in $y$, we obtain
\[
 m=y-1=X-u-r-uX-Xr+ur+uXr,
 \qquad \|m\|\le4\delta.
\]
We set $A=[P,X]$, $B=[P,u]$ and $C=[P,r]$. The entrywise formula $[P,X]_{ij}=(P_{ii}-P_{jj})X_{ij}$ gives $B+C=A_{\rm i}$, the equal-sign block part of $A$. Thus $A_{\rm o}=A-B-C$ is the off-sign part, and $\|B\|,\|C\|\le\|A\|$. By the product rule for commutators,
\begin{align*}
 [P,m]-A_{\rm o}&=-BX-uA-Ar-XC+Br+uC\\
 &\qquad+BXr+uAr+uXC,\\
 \|[P,m]-A_{\rm o}\|&\le(6\delta+3\delta^2)\|A\|\le7\delta\|A\|.
\end{align*}

The complement $T=S^c$ satisfies $\lambda_i>\lambda_j$ for $i\in T$, $j\notin T$. Since $u_{ij}\ne0$ only if $\lambda_i<\lambda_j$ and $r_{ij}\ne0$ only if $\lambda_i>\lambda_j$, we get $(1-u)_{T,T^c}=0$ and $(1-r)_{T^c,T}=0$, so $\Delta_T(y)=\Delta_T(g)$. Also $\det y=\det g$. Lemma~\ref{cr:A3:det-lem:DC} with the projection $1-P$ in both places gives
\[
\Delta_T(g)=e^{\mathrm{tr}((1-P)\log g)-\frac14\mathrm{tr}(A^2)+x_1},\qquad\Delta_T(y)=e^{\mathrm{tr}((1-P)\log y)-\frac14\mathrm{tr}(A_{\mathrm o}^2)+x_2},
\]
with $(\delta,c,Y)=(\delta,\lVert A\rVert,-A)$ and $(4\delta,2\lVert A\rVert,-A_{\mathrm o})$, so $\lvert x_1\rvert\le20\delta\lVert A\rVert^2$ and $\lvert x_2\rvert\le320\delta\lVert A\rVert^2$. Every exponent here has absolute value below $\pi$, because $\lvert\mathrm{tr}\,M\rvert\le\sqrt n\lVert M\rVert$ and $n\delta\le\frac1{100}$, so equal exponentials have equal exponents. With $\mathrm{tr}\log y=\mathrm{tr}\log g$ this gives
\[
\mathrm{tr}(P\log y)=\mathrm{tr}(P\log g)+\tfrac14\mathrm{tr}(A^2)-\tfrac14\mathrm{tr}(A_{\mathrm o}^2)+x_2-x_1 .
\]
Next, $\Delta_S(k^*yk)=\det(1+Pk^*mk)=\det(1+Q_km)$ with $Q_k=kPk^*$. We apply Lemma~\ref{cr:A3:det-lem:DC} with $(P,Q)=(Q_k,P)$, $X=m$, $Y=A_{\mathrm o}$, $4\delta$ and $c=2(\lVert A\rVert+\lVert[P,k]\rVert)$. The commutator $[Q_k,P]$ is block diagonal, whereas $A_{\rm o}$ is off-block. The hypotheses of that lemma follow from
\begin{align*}
 \mathrm{tr}([Q_k,P]A_{\rm o})&=0,\\
 \|Q_k-P\|&=\|[k,P]\|\le c,\\
 \|[Q_k,m]-A_{\rm o}\|&\le2\|[k,P]\|\|m\|_{\rm op}+7\delta\|A\|\le4\delta c,\\
 \|A_{\rm o}\|&\le c.
\end{align*}
Consequently $\Delta_S(k^*yk)=\exp(\mathrm{tr}(P\log y)-\frac14\mathrm{tr}(A_{\mathrm o}^2)+x_3)$ with $\lvert x_3\rvert\le640\delta(\lVert A\rVert^2+\lVert[P,k]\rVert^2)$. Combining, and using $\mathrm{tr}(A_{\mathrm i}A_{\mathrm o})=0$,
\[
\Delta_S(k^*yk)=\exp\bigl(\mathrm{tr}(P\log g)+\tfrac14\mathrm{tr}(A_{\mathrm i}^2)-\tfrac14\mathrm{tr}(A_{\mathrm o}^2)+x_2-x_1+x_3\bigr).
\]

Finally, $g^*Jg=J$ gives $X+JX^*J=-JX^*JX$. On the diagonal blocks $JX^*J$ agrees with $X^*$, and off them with $-X^*$. Hence $\lVert A_{\mathrm i}-A_{\mathrm i}^*\rVert\le2\delta\lVert A\rVert$ and $\lVert A_{\mathrm o}+A_{\mathrm o}^*\rVert\le2\delta\lVert A\rVert$, which give $\lvert\mathrm{tr}(A_{\mathrm i}^2)-\lVert A_{\mathrm i}\rVert^2\rvert\le2\delta\lVert A\rVert^2$ and $\lvert\mathrm{tr}(A_{\mathrm o}^2)+\lVert A_{\mathrm o}\rVert^2\rvert\le2\delta\lVert A\rVert^2$. Since $\lVert A_{\mathrm i}\rVert^2+\lVert A_{\mathrm o}\rVert^2=\lVert A\rVert^2$, the exponent is $\mathrm{tr}(P\log g)+\frac14\lVert A\rVert^2+\varrho$ with $\lvert\varrho\rvert\le(20+320+640+1)\delta(\lVert A\rVert^2+\lVert[P,k]\rVert^2)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cr:A3:det-lem:G}]

Let $\lVert X\rVert\le\delta$ with $10^{12}\delta T\le1$, so $\delta\le10^{-12}$ and $n^2\delta\le10^{-12}$. We set $u_* =\min_i(-\mu_i)$ and $S_t=\{i:-\mu_i\ge t\}$ for $u_*<t\le\max_i(-\mu_i)$, with coordinate projections $P_t$. Since $\mu$ is strictly ordered with $\lambda$, these sets satisfy Lemma~\ref{cr:A3:det-lem:minorexp}. The determinant factor in $m_{-\mu}$ and the sum of the projected logarithms give
\[
 u_*\mathrm{tr}\log g+\sum_t\mathrm{tr}(P_t\log g)
 =-\mathrm{tr}(\mathrm{diag}(\mu)\log g).
\]
An entry $(i,j)$ occurs in $[P_t,X]$ for exactly $|\mu_i-\mu_j|$ values of $t$. Consequently
\[
 \sum_t\|[P_t,X]\|^2=\sum_{i,j}|\mu_i-\mu_j||X_{ij}|^2,
 \qquad
 \sum_t\|[P_t,k]\|^2=\sum_{i,j}|\mu_i-\mu_j||k_{ij}|^2.
\]
Multiplying the minor identities in Lemma~\ref{cr:A3:det-lem:minorexp} gives
\[
\frac1{m_{-\mu}(k^*yk)}=\exp\bigl(\mathrm{tr}(\mathrm{diag}(\mu)\log g)-q-\varrho_k\bigr),\qquad q=\tfrac14\sum_{i,j}\lvert\mu_i-\mu_j\rvert\lvert X_{ij}\rvert^2\ge0,
\]
with $\lvert\varrho_k\rvert\le1000\delta(4q+G'_k)$ and $G'_k=\sum_{i,j}\lvert\mu_i-\mu_j\rvert\lvert k_{ij}\rvert^2$. 

We write $\mathrm{diag}(\mu)=\mathrm{diag}(\Lambda)+\mathrm{diag}(2\rho_c)$ and $\sigma=\mathrm{tr}(\mathrm{diag}(2\rho_c)\log g)$; then $\lvert\sigma\rvert\le n\cdot\sqrt n\cdot2\delta\le2\cdot10^{-12}$. We set $G_k=\sum_{i,j}\lvert\Lambda_i-\Lambda_j\rvert\lvert k_{ij}\rvert^2$. Since $k$ is block diagonal and $\lvert\mu_i-\mu_j\rvert\le\lvert\Lambda_i-\Lambda_j\rvert+2n$ within a block, $G'_k\le G_k+2n^2$.

For $k\in K$ we use the sets $S'_t=\{i:\Lambda_i\ge t\}$ with projections $P'_t$. With $P=P'_t$, unitarity gives $(PkP)^*(PkP)=P-Pk^*(1-P)kP$. Thus
\begin{align*}
 |\Delta_{S'_t}(k)|^2&=\det\bigl(1-Pk^*(1-P)kP\bigr)\\
 &\le\exp(-\|(1-P)kP\|^2)=\exp(-\tfrac12\|[P,k]\|^2).
\end{align*}
In the last equality we use $\|(1-P)kP\|^2=\|Pk(1-P)\|^2$, obtained by taking traces of the $P\times P$ blocks of $k^*k=kk^*=I$. Since $|\det k|=1$, multiplying over the finite set of thresholds gives $|m_\Lambda(k)|^2\le e^{-G_k/2}$. Schur orthogonality and Weyl's dimension formula give
\[
 c_\Lambda=\frac1{\dim\tau_\Lambda}\ge(2L+2n+1)^{-n^2/2}\ge e^{-T}.
\]

We set $\kappa_g=e^{-q}\in(0,1]$. By Proposition~\ref{cr:A3:det-prop:shift},
\[
\psi_\lambda(g)e^{-\mathrm{tr}(\Lambda\log g)}-\kappa_g=\kappa_g\,c_\Lambda^{-1}\int_K\lvert m_\Lambda(k)\rvert^2\bigl(e^{\sigma-\varrho_k}-1\bigr)\,dk .
\]
On the set where $1000\delta(4q+G'_k)\le\frac1{50}$, $\lvert e^{\sigma-\varrho_k}-1\rvert\le\frac1{10}$, and since $c_\Lambda^{-1}\int\lvert m_\Lambda\rvert^2=1$ this part is at most $\kappa_g/10$. 

On the complement, $4q+G'_k\ge(5\cdot10^4\delta)^{-1}\ge2\cdot10^7T$ and $\lvert\varrho_k\rvert\le10^{-9}(4q+G'_k)$. Since $q+G_k/2\ge(4q+G'_k)/8-n^2/4$, the integrand is at most
\[
2\exp\bigl(-(4q+G'_k)(\tfrac18-10^{-9})+\tfrac{n^2}4+1\bigr)\le e^{-10^6T},
\]
and with $c_\Lambda^{-1}\le e^T$ this part is at most $e^{-100T}$.

\end{proof}

\endgroup

\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\jot}{4pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\section{Arithmetic Bessel generation}\label{b-new:section}
\subsection{Proof of Theorem~\ref{thm:B}}\label{B:main}
We use the realization of Section~\ref{sec:proofA} with the invariant Hilbert structure of the signed source. We first choose a plane on which a positive contraction has the required moments. To find short vectors in that plane we compute the theta lifts of a single family of generators, before choosing any prime or coefficient orientation.

Write $X$ for the definite source of Section~\ref{sec:shortfamily}, $d_X=\dim X$, and $P:X\to X^{\rm ram}$ for the integral augmentation in Equation~\eqref{EB:augmentation}. The Bessel map $B$ and the translated Poincar\'e map $P_{s_0}$ of Equation~\eqref{EB:source-maps} satisfy
\[
 A_B=e_{\rm good}B|_{X^{\rm ram}},\qquad
 \im(P_{s_0}P)=\rho(s_0)\im A_B .
\]
Here $s_0\in H$ is the source label. Corollary~\ref{b-new:rank} proves $A_B\ne0$ independently of the comparison. Proposition~\ref{EB:comparison-prop} then identifies a single nonzero scalar $c_{\rm aff}$ for every admissible label. With $\mathcal B=M^{fn_m^2}$ we have
\[
 T^\circ=\mathcal B^{2m}c_{\rm aff}^{-1}P_{s_0}P,\qquad
 \Theta_\xi T^\circ e=U_\xi^\circ(Pe)\quad(e\in X).
\]
The right side uses ordinary derivatives of the coherent product. Thus we can estimate every lift on the source lattice, without bounding any conjugate of $c_{\rm aff}$.

For the prime allowances of Equation~\eqref{EB:ar:allowances} write $g_p=\gain(p)$ and put
\begin{equation}\label{EB:ar:normalization}
 c_B(E)=\prod_{p\in\mathscr P}p^{-\lfloor g_p-E_p\rfloor},
 \qquad T=c_B(E)T^\circ.
\end{equation}
From the integral spanning family $\mathscr E$ of Lemma~\ref{EB:source-family} choose a maximal independent sublist $Y=(Te_i)_{i=1}^{d_Y}$ of $T(\mathscr E)$. Since $P(X)=X^{\rm ram}$, this list spans $\rho(s_0)\im A_B$.

\begin{proof}[Verification of Theorem~\ref{thm:B}]
The operator $Q=\rho(s_0)\min(A_BA_B^*,I)\rho(s_0)^*$ has image $\Span Y$. Its average $S$ over $H$ does not depend on $s_0$. By Proposition~\ref{Bfinal:contraction},
\[
 \tr S\ge(1-b^{-8}-5b^{-4})d_X,\qquad
 \tr(S^2)\le(1+4b^{-4})d_X^2/D .
\]
Thus Inequality~\eqref{eq:moments} holds with $\alpha=1-b^{-8}-5b^{-4}$ and $\beta=4b^{-4}$.

We fix an orientation $\iota$ above $p$ and put $\mathcal O_\iota=\iota^{-1}\OO_p$. By Proposition~\ref{B:common-lattice}, the source lattice $M_p$ contains a sublattice $L_p$ of colength at most $d_X E_p$ on which every $U_\xi^\circ P$ has valuation at least $g_p-E_p$. Let $J:\mathcal O_\iota^{d_Y}\to M_p$ have columns $e_i$. By Lemma~\ref{lem:pullback-colength} we can take a basis matrix $C_\iota$ of $J^{-1}L_p$, so
\[
 v_\iota(\det C_\iota)\le d_X E_p,\qquad
 v_\iota(\Theta_\xi Y C_\iota)\ge g_p-E_p-\lfloor g_p-E_p\rfloor\ge0.
\]
It follows that $Y C_\iota\subseteq M_{\xi,\iota}$ for all admissible $\xi$. With $a_p=d_X E_p$, Inequality~\eqref{EB:ar:budget} gives $\sum_p a_p\log p\le d_Xu$. The integer $c_*$ in Proposition~\ref{B:common-lattice} satisfies $c_*M_p\subseteq L_p$ for all $p,\iota$. The same valuation calculation with $c_*e_i$ and the $H$-invariance in Condition~\eqref{eq:paired} give Condition~\eqref{eq:scalar} for every translate.

Finally, Proposition~\ref{B:reference-height} bounds the reference norm before normalization. By Inequality~\eqref{EB:ar:budget}, $2\log c_B(E)\le -2\sum_p g_p\log p+2u+2b$. Thus for every $i$ and $\sigma\in\Aut(\C)$, Lemma~\ref{lem:cancel} gives
\begin{align*}
 \log\norm{\sigma(A_1Te_i)}_{G_1}^2
 &\le c_s-|A|a\log N-2\sum_p g_p\log p+3u+2b\\
 &=\Mmain-m\Rrem+|A|\{m(s_\infty(a)-s_{\rm main})-a\log N\}+3u+2b\\
 &\le \Mmain-m\Rrem+32faL+3u+2b\le\Mmain-m\Rrem+E_x .
\end{align*}
This proves Inequality~\eqref{eq:short} for the same list.
\end{proof}

\subsection{The source and its two maps}\label{sec:shortfamily}
For the source of Section~\ref{sec:good} we use the signed action in Equation~\eqref{eq:fullpair} and the derivative scale in Equation~\eqref{eq:period}. We use the weights of Equation~\eqref{eq:kappa} and the parameters
\[
 n=n_B=m/2=\rho+1,\quad r=k+2\rho+1,\quad
 N=N_{\rm lev},\quad \tau_*=b^{kf/4},\quad a_*=r^3f.
\]
Every estimate below holds for sufficiently large \(x\), with the
fixed \(d,\varepsilon\) of the datum.  We use
\(k\asymp x^5\), \(n=O(\sqrt x)\), \(x^{11}\le f\le x^{12}\),
\(\log b\asymp x^\varepsilon\), \(b^{20}\le M\le b^{22}\),
and \(N\le b^{50n}\).

The Hermitian space and isotropic frame are
\[
 Y=Y_0=A\oplus X_0\oplus Ez\oplus A^*,\quad
 A=\langle e_0,\ldots,e_{\rho-1}\rangle,\quad h(z,z)=-N,\quad
 \dim X_0=k.
\]
The spaces \(A,A^*\) are dual isotropic spaces and \(X_0\) is positive
definite. We take the unipotent radical $U$ of the complete flag in $A$, the Bessel subgroup $R=U\rtimes U(X_0)$ and its frame $F_B=(e_0,\ldots,e_{\rho-1},z)$. We use the simple-root Bessel character with inverse-different scale and last character $\psi_E(h(\omega,z)/(M\Delta_E))$, where $\Delta_E$ is the different scale. In the real coordinates $|t_\tau|=M|\tau(\Delta_E)|/(2\pi)$.
At infinity we use coordinates
\[
 d_\tau e_a=N^{-1/2}t_\tau^{\rho-a}e_a,\quad
 d_\tau e_a^*=N^{1/2}t_\tau^{a-\rho}e_a^*,\quad
 d_\tau z=N^{-1/2}z,\quad d_\tau|_{X_0}=1.
\]
Then \(J_1=d_\tau^*Jd_\tau\) is independent of \(\tau\) and
\(J_1^*=J_1=J_1^{-1}\).  We set \(G_1=U(J_1)\),
\(K_X^\infty=U(k)\), \(R_1=U_1K_X^\infty\), and
\(\mathsf F=(e_0,\ldots,e_\rho)\), where the normalized \(e_\rho\)
has norm \(-1\).  The groups \(U_1^0\) and
\(R_1^0=U_1^0K_X^\infty\) are the pointwise frame fixers in
\(U_1\) and \(R_1\).

Lebesgue measures use the real and imaginary entry coordinates; on Hermitian or skew-Hermitian matrices we use the diagonal coordinates and the entries above the diagonal. We normalize
\[
 v_j=\prod_{a=1}^j\frac{2\pi^a}{(a-1)!},\qquad
 dy_B=d\mu_G/v_r,
\]
where the density of \(\mu_G\) at one under \(S\mapsto J_1S\) is
\(dS\), \(S^*=-S\).  We give \(U(k)\) probability Haar measure and use the vector-and-skew-coordinate measure \(du\) on \(U_1\) and the associated quotient measure.  For the class lattice \(\Lambda_c\) we set
\[
 U_c=\{u\in U(F):u\Lambda_c=\Lambda_c,\
          (u-1)\Lambda_c\subseteq M\Lambda_c\},\quad
 U_c^0=\{u\in U_c:uF_B=F_B\}.
\]
The covolume of \(U_c\), independent of \(c\), is
\begin{equation}\label{b-new:nu}
 \nu=M^{f\rho(2k+2\rho+1)}V_E^{-\rho(k+\rho)}
 |\operatorname{disc}E|^{\rho/4}
 \prod_{\tau}\prod_{a<\rho}r_{\tau a}^{-(k+2(\rho-a))},
\end{equation}
where \(V_E=2^f|\operatorname{disc}E|^{-1/2}\) and
\(r_{\tau a}=|t_\tau|^{2(\rho-a)}/N\).
Indeed, at floor \(a\), \(d_a=k-1+2(\rho-a)\), the vector and
skew covolumes are \(V_E^{-d_a}M^{2fd_a}N^{-f}\) and
\(M^f|\operatorname{disc}E|^{1/4}\); the real Jacobian is
\(N r_{\tau a}^{-(d_a+1)}\).  Multiplication over the CM type cancels $N^{-f}$. Summing $d_a$ over the $\rho$ floors gives $\rho(k+\rho)$, which proves Equation~\eqref{b-new:nu}.
For a measurable fundamental-domain cutoff $\beta_c$ on each unipotent lattice quotient we have
\begin{equation}\label{b-new:fiber}
 \sum_{u\in U_c}\beta_c(u_\infty y)=1,\qquad
 \int_{U_\infty}\beta_c(uy)\,du=\nu .
\end{equation}

Since the rational source stabilizers are trivial, we use
\[
 d_X=|\mathcal C_X|d_\infty,\quad d_\infty=\dim I_X,\quad
 I=|R_B|d_X,\quad
 n_p=|R_B||\mathcal C_X|N^{-kf}=\frac{I}{N^{kf}d_\infty}.
\]
Here $R_B\subset H=H_0\times H_1$ is the reduction of the Bessel subgroup in the finite graded frames.
If \(h_c\) is the finite class point and \(K_f\)
the principal kernel in \(K\), the block with residue $s$ is
\[
 \mathcal G(c,s,c')=
 \{\gamma\in G_Y(F):h_c^{-1}\gamma_fh_{c'}\in K,\
               \overline{h_c^{-1}\gamma_fh_{c'}}=s\}.
\]
A term means \(U_c^0\gamma U_{c'}^0\); a stable piece is a union of
full \(U_c\)-\(U_{c'}\) double cosets.

We take the definite rank-$k$ space $X$ with one-row Weyl modules of degrees $a_\tau$, zero determinant exponent and level $K_X$. At the selected places over $p_0,p_1$ the level is principal, at the places selected by $\pi_N$ it is the last-row stabilizer, and elsewhere it is maximal. We use the trivial level character and the value convention of Equation~\eqref{eq:auto}. At the places selected by $\pi_N$, the central residue generators $R_w$ have order $h=N-1$. We set
\begin{equation}\label{EB:augmentation}
 X^{\rm ram}=\bigcap_w\ker\sum_{j=0}^{h-1}R_w^j,\qquad
 P=\prod_w\left(hI-\sum_{j=0}^{h-1}R_w^j\right).
\end{equation}
By Lemma~\ref{lem:free-refinement}, the enlarged source classes have trivial stabilizers and fibers $(\mathbb Z/h\mathbb Z)^f$. On each regular cyclic factor, $hI-\sum_jR_w^j$ has image the augmentation kernel and acts there as $hI$. Consequently
\begin{equation}\label{EB:ramified-rank}
 P(X)=X^{\rm ram},\quad P|_{X^{\rm ram}}=h^fI,\quad
 \dim X^{\rm ram}=d_X(1-h^{-1})^f\ge(1-b^{-8})d_X.
\end{equation}

\begin{lemma}\label{EB:source-family}\label{lem:shortsource}
There is a finite integral generating list $\mathscr E$ of $X$ with $\|\sigma e\|^2\le e^{u/2}$ for every $e\in\mathscr E$ and every embedding $\sigma$. The list $P\mathscr E$ spans $X^{\rm ram}$.
\end{lemma}
\begin{proof}
In the one-row filling module, the filling vector $v_\alpha$ is the sum of the tensor words of multiplicity $\alpha$, so $\|v_\alpha\|^2\le k^{a_\tau}$. Lemma~\ref{lem:short-class-family} with $u=k$, $s=0$ and $q=|A|a$ gives the integral family $\mathscr E$. Their squared conjugate norms satisfy
\begin{equation}\label{EB:source-height}
 \|\sigma e\|^2\le(fk^2q_1d)^{2|A|a}k^{|A|a}\le e^{u/2}
\end{equation}
by Lemma~\ref{lem:scalebounds}. Equation~\eqref{EB:ramified-rank} gives the last assertion.
\end{proof}

We denote by $\mathcal P_B:X\to\mathcal P$ the Poincar\'e series of the Bessel coefficient vector $W$ constructed below, with the principal finite cutoff and the given character. Its adjoint integrates the Bessel coefficient against the opposite real vector on $U_\infty\backslash G_\infty$ with factor $\operatorname{vol}(K_f)$ and no inverse unipotent volume. We use the maps
\begin{equation}\label{EB:source-maps}
 B=(\operatorname{vol}(K_f)\nu)^{-1/2}\mathcal P_B,
 \qquad P_{s_0}=|H|\rho(s_0)e_{\rm good}\mathcal P_B\quad(s_0\in H).
\end{equation}

\subsection{The real Bessel vector}

At a real place the prescribed Harish--Chandra entries are
\[
 \lambda_{X,i}=k/2-1-i\ (0\le i<k-1),\qquad
 \lambda_{M,a}=-\kappa_\tau-2(a+1)r^8\ (0\le a<m).
\]
The signs are positive on \(X\) and alternating on \(M\).
The minimal compact weight \(\Lambda\) is zero on \(X\), strictly
decreasing and negative on \(M\); its opposite-sign gap is at least
\(r^8\).  The source compact coefficient is \(h_{yy}^{a_\tau}\),
\(a_\tau\in\{0,a\}\).

We use the highest-line coefficient $c_\lambda(g)=\langle v,\pi_\lambda(g)v\rangle$ of Proposition~\ref{cr:A3:c9:coefficient}. The opposite-sign gap satisfies $\gamma(\lambda)\ge r^8>2r$, and $\max_i|\Lambda_i|\le3\kappa_\tau$ for sufficiently large $x$.

\begin{lemma}[Coefficient estimates]\label{b-new:coefficient}
For $8r^2<A\le r^8$,
\[
 |c_\lambda(g)|\le\min(1,(2/\|g\|)^A),\qquad
 |c_\lambda(g)|^4\le(1+\|g-a_g\|_F^2)^{-r^8}.
\]
If $T\ge r^2\log(r+\max|\lambda_i|+1)$ and $10^{12}T\|g-I\|_F\le1$, some $u_g\in[0,1]$ satisfies
\[
 |c_\lambda(g)e^{-\operatorname{tr}(\Lambda\log g)}-u_g|
 \le u_g/10+e^{-100T}.
\]
Moreover $|c_\lambda(g)|\ge1/2$ when $\|g-I\|\le[12r^{3/2}(r+\max|\lambda_i|)]^{-1}$.
\end{lemma}
\begin{proof}
Proposition~\ref{cr:A3:det-prop:A1} with $c=r^8$ gives the first line. Lemmas~\ref{cr:A3:det-lem:G} and~\ref{cr:A3:det-lem:near1} give the remaining estimates with the displayed parameter bounds.
\end{proof}

For the compact factor we also need its matrix-log phase. If $h=I+X$ is unitary, $\|X\|_F\le\delta\le1/16$, and $P_y=e_ye_y^*$, we set $q_h=a\|[P_y,X]\|_F^2/4$. Then
\begin{equation}\label{EB:compact-gaussian}
 h_{yy}^{a}e^{-a(\log h)_{yy}}=e^{-q_h+\epsilon_h},
 \qquad |\epsilon_h|\le82\delta q_h.
\end{equation}
Indeed, apply Lemma~\ref{cr:A3:det-lem:DC} with $P=Q=P_y$, $Z=[P_y,X]$ in place of $Y$ and $c=\|Z\|_F$. Since $\det(I+P_yX)=h_{yy}$, the exponent is $-a\tr(Z^2)/4$ up to $20a\delta c^2$. Unitarity gives $Z-Z^*=-[P_y,X^*X]$, so $\|Z-Z^*\|_F\le2\delta c$ and $|\tr(Z^2)-c^2|\le2\delta c^2$. The error is therefore at most $82\delta q_h$. Splitting at $q_h=(2000\delta)^{-1}$ gives, when $\delta T\le10^{-12}$,
\begin{equation}\label{EB:compact-phase}
 |h_{yy}^{a}e^{-a(\log h)_{yy}}-e^{-q_h}|
 \le\tfrac1{10}e^{-q_h}+e^{-100T}.
\end{equation}

\begin{lemma}[Stationary period]\label{b-new:stationary}
There is $x_\tau\in G_1$ for which
\[
 W_x(y)=\int_{R_1}c_\tau(x^{-1}sy)\pi_R(s)^{-1}e_{0,\tau}\,ds,
 \quad P_\tau=\langle e_{0,\tau},W_x(x)\rangle>0,
\]
where $\pi_R(uh)=\psi_1(u)\tau_X(h)$, and
\[
 \frac{\mu_{R_1}(B_x)}{P_\tau}\le b^{13r^2},\qquad
 \inf_{s\in R_1}(1+\|sx_\tau\|)\le b^{5n},
 \quad B_x=\{s:\|x^{-1}sx-I\|\le1\}.
\]
\end{lemma}
\begin{proof}
We write $p(t)=\prod_{a<m}(t-\Lambda_a)$,
$q(t)=t-a_\tau$ and
\[
 [F]_a=\frac{F(\Lambda_a)}{|p'(\Lambda_a)q(\Lambda_a)|^{1/2}},
 \quad v_j=[t^jq]\ (0\le j\le2\rho),\quad
 y_* =\sqrt{p(a_\tau)}[1].
\]
Here $q(\Lambda_a)<0$. The signs of $p'(\Lambda_a)$ are $(-1)^a$ in decreasing order.
Thus
\[
 h([F],[G])=-\sum_{a<m}
 \frac{\overline{F(\Lambda_a)}G(\Lambda_a)}{p'(\Lambda_a)q(\Lambda_a)}.
\]
For polynomials of degree at most $m-1$ the Lagrange identities
$[t^{m-1}]F=\sum_aF(\Lambda_a)/p'(\Lambda_a)$ and
$p(t)^{-1}=\sum_a[(t-\Lambda_a)p'(\Lambda_a)]^{-1}$ imply
\[
 \begin{gathered}
 h(v_i,v_j)=0\ (i+j<2\rho),\quad
 h(v_i,v_{2\rho-i})=-1,\quad h(y_*,y_*)=1,\quad h(y_*,v_i)=0,\\
 \Lambda v_i=v_{i+1}\ (i<2\rho),\qquad
 h(y_*,\Lambda y_*)=a_\tau.
 \end{gathered}
\]
Triangular Gram correction completes the isotropic flag
$v_0,\ldots,v_{\rho-1}$ and negative vector $v_\rho$ to an isometry
$\Xi$, identity on $X'$ of dimension $k-1$. The compression of
$\Lambda$ to $X'\oplus\mathbb Cy$ is $a_\tau e_ye_y^*$.
On the Bessel matrices $s$, with $g_s=\Xi s\Xi^{-1}$, their adjacent
flag entries therefore give
\[
 \operatorname{tr}(\Lambda(g_s-I))-a_\tau(h_{s,yy}-1)
 =\sigma(s)-\overline{\sigma(s)}.
\]
The simple-root parameter satisfies $\sigma(s^j)=j\sigma(s)$.
Since $\sum_{j=0}^q(-1)^{q-j}\binom qj j=0$ for $q\ge2$,
expansion of the matrix logarithms near one yields
\begin{equation}\label{EB:stationary-phase}
 \operatorname{tr}(\Lambda\log g_s)-a_\tau(\log h_s)_{yy}
 =\log\psi_1(s).
\end{equation}
The inverse-different character scale agrees with the real frame
by the definition of $t_\tau$.

We set $\ell_i=-\Lambda_i$ on the alternating block and $\ell_i=0$ on
$X'$. On the alternating block $0<\ell_-\le\ell_i\le\ell_+\le2\ell_-$,
and $\ell_+\le a_\tau$ if $a_\tau>0$. For $X=g_s-I$ and
$r_s=\|g_s-a_{g_s}\|_F\le1/100$, the real part of the trace identity,
$g_s^*Jg_s=J$ and $h_s^*h_s=I$ give
\[
 \sum_{i\in M}\sum_{\epsilon_j=\epsilon_i}\ell_i|X_{ji}|^2
 +a_\tau\|(h_s-I)e_y\|^2
 =\sum_{i\in M}\sum_{\epsilon_j\ne\epsilon_i}\ell_i|X_{ji}|^2.
\]
Hence $\|X_{\cdot M}\|_F^2\le3r_s^2$ and
$\|(h_s-I)e_y\|^2\le r_s^2$ when $a_\tau>0$.
Writing $g_s=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$
on $X'\oplus M$, we have
$A^*B+C^*J_MD=0$ and $A^*A+C^*J_MC=I$.
In the polar decomposition $A=VP$,
$\|C\|_F^2\le4r_s^2$ and $\|P-I\|_F\le4r_s^2$.
Multiplication by $u=V^{-1}\in U(X')$ gives
\[
 \|ug_s-I\|_F^2\le16r_s^4+7r_s^2<25r_s^2,\qquad
 \|uh_s-I\|_F^2\le16r_s^4+2r_s^2<25r_s^2.
\]
The second inequality applies when $a_\tau>0$; $u$ fixes both highest
lines and the Bessel character.

We set $n_1=4r^2$, $T=3n_1\log b$, $\eta=b^{-150n_1}$ and
$\theta(s)=c(g_s)\overline{h_{s,yy}^{a_\tau}}\,\overline{\psi_1(s)}$.
Lemma~\ref{b-new:coefficient} gives
\[
 |c(g)|\le(2/\|g\|)^{8n_1}(1+\|g-a_g\|_F^2)^{-r^8/8}.
\]
If $|\theta(s)|>\eta(2/\|g_s\|)^{8n_1}$, then
$r_s^2\ll r^{-6}\log b$ and $r_sT\ll r^{-1}(\log b)^{3/2}=o(1)$.
The compact correction, Equation~\eqref{EB:compact-phase} and
Lemma~\ref{b-new:coefficient} now apply simultaneously.
Equation~\eqref{EB:stationary-phase} cancels their matrix-log phases,
so in both regions
\[
 |\theta(s)|\le2\Re\theta(s)
       +4\eta(2/\|g_s\|)^{8n_1}.
\]
Lemma~\ref{cr:A3:det-lem:cover} gives
\[
 \int_{R_1}(2/\|g_s\|)^{8n_1}ds\le16^{8n_1}\mu_{R_1}(B_x).
\]
On the coefficient ball with inverse radius at most $b^3$,
$|\theta|\ge1/4$; the same covering lemma gives
$\int|\theta|\ge\frac14b^{-12r^2}\mu_{R_1}(B_x)$.
By Lemma~\ref{cr:A3:det-lem:cover} the average defining $W_x$ converges absolutely and is bounded. For $s_0\in R_1$ we substitute $s'=ss_0$ to obtain
\[
 W_x(s_0y)=\int_{R_1}c_\tau(x^{-1}s'y)\pi_R(s's_0^{-1})^{-1}e_{0,\tau}\,ds'
 =\pi_R(s_0)W_x(y).
\]
We use the convolution convention of Theorem~\ref{cr:A3:f3:thm:real-coefficient}. By Schur orthogonality and Fubini,
\[
 W_x*(d_\tau^Bc_\tau)=W_x.
\]
The majorant belongs to $L^1(G_1)$, so boundedness of $W_x$ justifies unfolding one average in the square. We use a Hermitian inner product linear in its second argument and write $e=e_{0,\tau}$. Since $U_1\backslash R_1=U(k)$ has mass one and $W_x$ transforms unitarily, we obtain
\begin{align}
 \int_{U_1\backslash G_1}\|W_x(y)\|^2d\dot y
 &=\int_{R_1\backslash G_1}\int_{R_1}c_\tau(x^{-1}sy)
       \langle W_x(y),\pi_R(s)^{-1}e\rangle\,ds\,d\dot y\notag\\
 &=\int_{G_1}c_\tau(x^{-1}y)\langle W_x(y),e\rangle\,dy\notag\\
 &=\overline{\langle e,(W_x*c_\tau)(x)\rangle}
 =\overline{P_\tau}/d_\tau^B.\label{EB:period-unfold}
\end{align}
The left side is nonnegative. Hence $P_\tau$ is real and
\begin{equation}\label{EB:period-norm}
 P_\tau=d_\tau^B\int_{U_1\backslash G_1}\|W_x(y)\|^2d\dot y\ge0.
\end{equation}
Integrating the cone inequality therefore yields
\[
 P_\tau\ge\left(\tfrac18b^{-12r^2}
                 -2\eta16^{8n_1}\right)\mu_{R_1}(B_x)
 \ge b^{-13r^2}\mu_{R_1}(B_x)>0.
\]
Finally $\|v_j\|,\|y_*\|\le\sqrt m(a_\tau+3\kappa_\tau)^m$.
Euclidean Gram--Schmidt on the isotropic half and its $J$-dual changes
$\Xi$ by a member of $U_1$ and bounds the resulting isometry and its
inverse by $2+3\sqrt{nm}(a_\tau+3\kappa_\tau)^m\le b^{5n}$.
For a Euclidean-unitary sign-model identification $C$,
$x_\tau=\Xi^{-1}C$ has the asserted length.
\end{proof}

\begin{proposition}[Normalization and formal degree]\label{b-new:W}
The Bessel vector is
\[
 W(y)=\bigotimes_\tau
 \left(\frac{d_{I,\tau}d_\tau^B}{P_\tau}\right)^{1/2}
 W_{x_\tau}(y_\tau).
\]
Its coordinates are orthonormal on \(U_\infty\backslash G_\infty\),
it has the prescribed rational Bessel covariance, and
\[
 W*\bigotimes_\tau d_\tau^Bc_\tau=W,\qquad
 \prod_\tau d_\tau^B=\mathfrak d .
\]
\end{proposition}

\begin{proof}
By the covariance in Lemma~\ref{b-new:stationary}, the coordinate Gram $G_x$ commutes with the irreducible compact type of dimension $d_{I,\tau}$. By Schur's lemma and Equation~\eqref{EB:period-norm},
\[
 G_x=\frac{\tr G_x}{d_{I,\tau}}I
     =\frac{P_\tau}{d_{I,\tau}d_\tau^B}I.
\]
Multiplying $W_x$ by $(d_{I,\tau}d_\tau^B/P_\tau)^{1/2}$ makes this Gram the identity. The inverse-different scale and the additive product formula give the rational covariance.

For the specified Haar,
\[
 d_\lambda^B=\prod_{i<j}\frac{|\lambda_i-\lambda_j|}{j-i}.
\]
To calibrate the classical formal-degree constant, the scalar
holomorphic discrete-series coefficient on the \(p\)-by-\(q\)
matrix ball has squared integral
\((v_pv_q/v_r)\int\det(1-Z^*Z)^{s-r}dZ\).
Successive row integration gives
\(\pi^{pq}\prod_{i=1}^p\Gamma(s-r+i)/\Gamma(s-r+i+q)\);
its reciprocal is the displayed Weyl product.
The formal-degree theorem makes this constant independent of
the packet member.

The definite good rank-\(r\) space has the same ordered parameter list, whose final entries are
\[
 \Delta/2-(\kappa_\tau+(a+3/2)\Delta)
 =-\kappa_\tau-2(a+1)r^8,\qquad\Delta=2r^8.
\]
Its highest weight is \(\lambda_i-(r-1)/2+i\).  Its Weyl
dimension is therefore \(d_{\lambda_\tau}^B\); multiplication
gives \(\mathfrak d\).  We use the dimension comparison only on the good summand.
\end{proof}

\subsection{The normalized length, packing and cutoff remainder}

Set
\[
 \ell_1(y)=\inf_{s\in R_1}(1+\|sy\|),\quad
 \ell(y)=\prod_\tau\max(1,b^{-6n}\ell_1(y_\tau)),
\]
\[
 \zeta(y)=\prod_\tau
 \max(0,\min(1,2-2b^{-6n-2}\ell_1(y_\tau))),\qquad
 W^\flat=\zeta W.
\]
Then \(\zeta=1\) if \(\ell<b\), and its support has each local
length at most \(b^{6n+2}\).

\begin{lemma}[Majorants and rational packing]\label{b-new:majorant}
The cutoffs may be chosen with
\(\|y_\tau^{-1}e_a\|\le b^2\ell_1(y_\tau)\) on their support.
There are \(w\ge0,A_0>0\) with
\[
 \ell^{3a_*}\|W\|\le w\le A_0,\qquad
 A_0\int\beta_cw\le\nu b^{400r^2f}d_\infty,
\]
\[
 \sum_{c',\gamma\in\mathcal G(c,s,c')}
 \beta_{c'}(\gamma_\infty^{-1}y)\ell(\gamma_\infty^{-1}y)^{-a_*}
 \le2b^{12n^3rf}.
\]
\end{lemma}

\begin{proof}
At one place put \(A=9r^2+3a_*\le r^8\).  The stationary
length bound gives
\(\ell_1(y)\le b^{5n}\|x^{-1}sy\|\).
Thus the function
\(\Phi(y)=\int_R(2/\|x^{-1}sy\|)^{9r^2}ds\)
majorizes the weighted local Bessel vector.
Packing gives \(\sup\Phi\le16^{9r^2}\mu_R(B_x)\), and unfolding
gives \(\int_{U\backslash G}\Phi\le16^{9r^2}\mu_G(B_1)\).
The lower coefficient bound near one gives
\(d_\tau^B\mu_G(B_1)\le4b^{6r^2}\).
Together with \(\mu_R(B_x)/P_\tau\le b^{13r^2}\), tensoring proves
the stronger \(b^{25r^2f}\) in place of \(b^{400r^2f}\).

The action of \(U_c\) on the frame consists of all upper
unitriangular matrices with entries in \(M\mathcal O_E\).
In the real coordinates the \(j\)-th superdiagonal lattice is
\((t_\tau^{-j}M\mathcal O_E)_\tau\).
Rounding successively in the standard cyclotomic integral basis
has error at most \(b/2\) in each coordinate.  It moves every
orbit into the displayed reduced-frame region.  For the Borel fundamental domain \(\beta_c\) we may take \(\mathfrak N_c\cap\mathfrak F_c^0\),
where \(\mathfrak N_c\) is invariant under the full real fixer
\(\prod R_1^0\), and
\(\sum_{u\in U_c^0}\beta_c(u_\infty y)=\mathbf1_{\mathfrak N_c}(y)\).
This follows by first taking a fundamental domain for the
discrete frame action on \(R^0\backslash G_\infty\).

For a term with \(\ell(\gamma^{-1}y)\le L\), its \(n\) moved
frame columns have norm at most \(R_L=b^{6n+2}L\).
To separate two such frames, put $c_{\tau j}=N^{-1/2}t_\tau^{\rho-j}$ for $0\le j\le\rho$, with $f_\rho=z$ and $f_j=e_j$ otherwise. We use the graded lattice of Lemma~\ref{lem:finiteframes}, dividing by its norm-one finite scale $u_{\rm gr}$ in rational coordinates. Suppose the normalized frames $y^{-1}\gamma(c_{\tau j}f_j)$ and $y^{-1}\gamma'(c_{\tau j}f_j)$ differ by less than $\epsilon_*=(b^{50n}R_L)^{-1}$. We pair each column difference with both frames. After removing the two scales the absolute value at every embedding is below $N R_L\epsilon_*\le1$. These pairings are integral and hence zero. Each difference is consequently isotropic and lies in the orthogonal complement of the first frame. The positive quotient of this complement shows that
\[
 \gamma^{-1}(\gamma'-\gamma)f_j=\sum_{i<\rho}\alpha_i e_i,\qquad \alpha_i\in\mathcal O_E.
\]
Here integrality uses the primitive isotropic summand of the graded lattice. If $i$ is the last nonzero index, choose $s\in R_1$ with $\|s\gamma^{-1}y\|\le R_L$ at each real place. Its triangular action fixes this last coefficient. Applying it to the normalized difference gives $|\tau(\alpha_i)|\le |c_{\tau i}/c_{\tau j}| R_L\epsilon_*\le b^{23n}R_L\epsilon_*<1$ at every embedding, a contradiction. Thus the frames agree. The fixed residue and trivial source stabilizers identify the terms, and the choice of $\beta_{c'}$ counts each representative once.
Packing therefore bounds their number by
\((b^{6n^2-1}L^2)^{2rfn}\).
Dyadic summation, using \(a_*\ge4rfn+1\), proves the claim.
\end{proof}

\begin{proposition}[Exact row remainder]\label{b-new:tail}
With \(K_\gamma(y)=W(y)\otimes W(\gamma_\infty^{-1}y)^*\),
the absolute amplitude sums converge in every row and
\begin{equation}\label{b-new:tail-eq}
 \sum_{c',\gamma}\int\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)
 \|K_\gamma-K_\gamma^\flat\|_{\rm HS}\,dy
 \le\frac{\nu}{2}b^{-k^3f}.
\end{equation}
\end{proposition}

\begin{proof}
We write \(z=\gamma_\infty^{-1}y\).  The full product is at most
\(w(y)A_0\ell(z)^{-a_*}\).  If the cut changes it, then
\(\ell(y)\ell(z)\ge b\), so the difference is at most
\(b^{-2a_*}w(y)A_0\ell(z)^{-a_*}\).
Tonelli and Lemma~\ref{b-new:majorant} give the row bound
\[
 2\nu b^{-2r^3f+12n^3rf+400r^2f+2kf},
\]
using \(d_\infty\le b^{2kf}\).
For large \(x\), \(12n^3\le r\), \(2k\le r^2\), and
\(403r^2\le r^3\); the exponent is at most
\(-k^3f-f\).  Since \(2b^{-f}\le1/2\), this is
Inequality~\eqref{b-new:tail-eq}.  Without \(b^{-2a_*}\) the same calculation
proves absolute convergence.
\end{proof}

\subsection{The link lattices}
A term is near if the two frame bounds of Lemma~\ref{b-new:majorant} hold simultaneously on the cut support for some representative. At a place $w$ over $M$, let $V_w$ be the residue span of the frame. Write $\operatorname{meetNorm}(s)$ for the product of the residue cardinalities over $w$ with $V_w\cap s_wV_w\ne0$, counting the two conjugate places separately. This product measures the divisibility of the pairing minors below.

With the preceding frame, put
\(Z_\gamma=(h(f_a,\gamma f_b))_{a,b\le\rho}\),
\(\delta_j=\det(Z_{\gamma,<j})\), \(\delta_0=1\), and
\[
 g_\gamma=\delta_n\overline{\delta_n}
             -N^2\delta_\rho\overline{\delta_\rho}\in\mathcal O_F .
\]
It is nonnegative at every real embedding.  For an agreeing term,
let \(j\) be its cell rank: the top rank is \(n\) if \(g_\gamma\ne0\);
otherwise the following frame argument gives a rank
\(j\le\rho\), and the remaining frame columns agree up to one
norm-one scalar and earlier columns.  A nonagreeing stable orbit
has zero amplitude by averaging its nontrivial intersection
character, for the full and the cut kernel alike.  The zero-cell
agreeing orbits are precisely the scalar Bessel cosets.

Here agreement means equality of the two characters on
\(U(F)\cap\gamma U(F)\gamma^{-1}\).
We verify the assertions just used.  The Gram determinant of
\((F_B,\gamma F_B)\) is \((-1)^ng_\gamma\), by the block
determinant formula and the rank-one last Gram entry \(-N\).
The radical of \(F_B+\gamma F_B\) is \(A\cap\gamma A\):
a radical vector is isotropic in the positive semidefinite
space \(F_B^\perp=A\oplus X_0\), and similarly for the
other frame.  It follows that \(g_\gamma=0\) exactly when
the frames intersect.  Otherwise their span has signature
\((n,n)\), proving positivity.  The scaled columns
\(u_{\rm gr}f_a,u_{\rm gr}\gamma f_b\) belong to the same
integral lattice and have the original pairings, proving
integrality.  If \(Z_\gamma v=0\), its moved frame vector
is isotropic in \(F_B^\perp\), hence belongs to
\(F_B\cap\gamma F_B\).  Thus \(g_\gamma\ne0\) implies
\(\delta_n\ne0\).

For the zero discriminant, call \((a,b)\) a top-coefficient
pair at \(j\) if
\(\sum_{i\le j}x_if_i=\gamma\sum_{i\le j}y_if_i\),
\((x_j,y_j)=(a,b)\).  Such a pair at \(j<\rho\)
occurs at \(j+1\).  Indeed take \(v\) orthogonal to both
initial segments and use the isometries
\[
 \mathsf E(a_0,v)w=w+h(v,w)a_0-h(a_0,w)v
                 -\tau_0h(v,v)h(a_0,w)a_0,
 \qquad\tau_0+\bar\tau_0=1,
\]
with \(a_0\) an arbitrary scalar multiple of the common
vector.  Agreement of their simple-root characters for all such scalars implies
\(h(v,af_{j+1}-b\gamma f_{j+1})=0\).
Nondegeneracy gives the next relation.  At the last column
comparison of norms gives \(a\bar a=b\bar b\).
Let \(j\) be the least top index of a common vector.
The repeated relations have one unique ratio
\((\zeta,1)\), \(\zeta\bar\zeta=1\): two different ratios
would give a common vector with one zero top coefficient.
Triangular subtraction now shows
\(\dim(A\cap\gamma A)=\rho-j\) and
\[
 A=\langle f_a:a<j\rangle\oplus(A\cap\gamma A),
 \quad
 \gamma A=\langle\gamma f_a:a<j\rangle\oplus(A\cap\gamma A).
\]
A kernel of the leading \(j\)-minor would give an isotropic
vector orthogonal to all of \(F_B\), by these triangular
relations, hence a common vector of smaller top index.
Therefore \(\delta_j\ne0\).
For \(j=0\), \(\zeta^{-1}\gamma\) fixes the graded string
and its last line and so belongs to \(R(F)\); the converse
is immediate.  In an integral block its action on \(e_0\)
makes \(\zeta\) integral, hence a root of unity.
Finally for a nonagreeing orbit the character on the real
intersection unipotent is nontrivial and is trivial on its
arithmetic lattice.  Its integral over the compact
unipotent quotient vanishes.  Unfolding with the cutoffs
proves the claimed vanishing, also with \(W^\flat\).

Set \(i=\min(\rho,j)\) and
\[
 \mu_\gamma=\frac{|\operatorname{Nm}_{E/\mathbb Q}\delta_j|}
                   {N^{2f\mathbf1_{j=n}}},\quad
 D_\gamma=|\operatorname{Nm}_{F/\mathbb Q}g_\gamma|,\quad
 G_\gamma=\max\{N^f\mu_\gamma/(i_\gamma i_{\gamma^{-1}}),D_\gamma\}.
\]
The index \(i_\gamma\) is the index of the module of pairings of
the first \(i\) isotropic columns with \(\gamma F_B\) in the
module of pairings of all isotropic columns; the inverse index
is defined with the two frames exchanged.  Both are one for
\(j\ge\rho\).  The nonzero leading minor makes these finite
indices.  Define
\begin{equation}\label{b-new:weights}
 Q_\gamma=M^{2if}G_\gamma,\quad
 D_j=\begin{cases}I/\tau_*^{16}&j<n,\\D_{\rm mom}&j=n,\end{cases}
 \qquad
 t_\gamma=\tau_*^2\sqrt{\frac{D_j}{n_pQ_\gamma^k}} .
\end{equation}
\subsubsection*{The class mass and the moment scale}
We denote the mass of the unimodular genus of rank $j$ by $\mu_j$ and set $D_{\rm mom}=d_X^2/(\mathfrak d\mu_r)$.
\begin{lemma}\label{lem:masswindow}
In the Haar measure of Proposition~\ref{b-new:W} one has
\begin{equation}\label{b-new:window}
 b^{11kf}I\le D_{\rm mom}\le(M/b^6)^{kf}I,\qquad
 d_\infty\le b^{2kf}=\tau_*^8 .
\end{equation}

Moreover $D\le |H|\mathfrak d\mu_r$.
\end{lemma}
\begin{proof}
The local trace pairing is perfect by Section~\ref{sec:good}. Indeed, in any integral-norm overlattice of a unimodular lattice $\Lambda$, polarization against $by$, $y\in\Lambda$, makes $\operatorname{Tr}_{E/F}(b h(x,y))$ integral for all integral $b$. Thus $x\in\Lambda^\#=\Lambda$. All finite stabilizers are unramified, since units are local norms at the nonsplit places. The mass formula \cite[Propositions 4.4--4.5]{GHY} gives $\mu_j=2^{1-fj}\prod_{l\le j}|L_F(1-l,\chi_{E/F}^l)|$. As $\rd(F)=\rd(E)$, the functional equation with real parity $l\bmod2$ gives
\begin{equation}\label{A5:eq:mass-rank-ratio}
 \frac{\mu_l}{\mu_{l-1}}=\rd(E)^{f(l-1/2)}
 \left(\frac{(l-1)!}{(2\pi)^l}\right)^fL_F(l,\chi_{E/F}^l)
 \quad(l\ge2).
\end{equation}
The Euler product gives $|\log L_F(l,\chi_{E/F}^l)|\le f\log\zeta(l)\le4f2^{-l}$.

With $a_\tau$ from Section~\ref{sec:data}, we set $d_\infty=\prod_{\tau\in\Phi}\binom{k+a_\tau-1}{a_\tau}$ and denote by $H_X$ the finite principal residue group of the source at $M$. In the standard flag coordinates there are $\rho(\rho+k)$ complex and $\rho$ skew coordinates in the unipotent radical. Reduction at the split places therefore gives
\[
 |R_B|=|H_X|M^{f\rho(2k+2\rho+1)},\qquad
 d_X=|H_X|(N^k-1)^f\mu_k d_\infty.
\]
Indeed the index of a last-row stabilizer at $N$ is $N^k-1$. By Lemma~\ref{lem:free-refinement} we sum the full level index divided by the maximal-level stabilizer orders, whose reciprocals sum to $\mu_k$. Consequently

\begin{equation}\label{A5:eq:moment-ratio-exact}
 \frac{D_{\rm mom}}I=\frac{d_\infty(N^k-1)^f\mu_k}{\mathfrak d\mu_rM^{f\rho(2k+2\rho+1)}}.
\end{equation}

The same class count in rank $r$, Proposition~\ref{b-new:W} and the transfer of the good summand in Proposition~\ref{prop:source} give $D\le|H|\mu_r\mathfrak d$. In the Weyl product the stem cancels. Each of the $m$ remaining entries has $k-1$ differences with the stem in $[\kappa_\tau,\kappa_\tau(1+2/x)]$, and its other differences lie between $1$ and $2\kappa_\tau$. Hence
\begin{equation}\label{A5:eq:moment-degree-input}
 \log\mathfrak d=mkf\bar w-f\sum_{l=k-1}^{r-1}\log(l!)+O\bigl(f(m^2 L+mk/x)\bigr).
\end{equation}
On substituting Equations~\eqref{A5:eq:mass-rank-ratio} and~\eqref{eq:Nwindow} into Equation~\eqref{A5:eq:moment-ratio-exact}, all factorials except $(k-1)!$ cancel. Since $r-k=m-1$, the terms proportional to $k\bar w$ and $k\log(\rd(E)/(2\pi))$ also cancel. Thus
\[
 \log(D_{\rm mom}/I)=fk(\log M-15L/2)+\log\bigl(d_\infty((k-1)!)^f\bigr)
   +O\bigl(f(m^2L+mk/x+k\sqrt L)\bigr).
\]
The error is $o(fkL)$, while $1\le d_\infty((k-1)!)^f\le((k+a)k)^{kf}\le b^{5kf/4}$. With $20L\le\log M\le22L$ these estimates prove Inequality~\eqref{b-new:window}.
\end{proof}

For \(t\perp A+\gamma A\), write
\(t\equiv v+\lambda'z\) and
\(\gamma^{-1}t\equiv v'+\lambda z\pmod A\).
Put \(P=X_0\perp Ez^+\), \(h(z^+,z^+)=N\).
Then
\[
 \operatorname{lk}_\gamma(t)
       =(v+\lambda z^+,\,v'+\lambda'z^+)
\]
has equal positive norms in its two components.  Its kernel is
\(A\cap\gamma A\). The image has dimension \(r-2\rho=k+1\) by rank--nullity.
Positivity makes each projection injective, hence bijective.
It is the graph of a unitary \(U_\gamma\) of \(P\).
For two terms in the same block put
\[
 D=1-U_\gamma^{-1}U_{\gamma'},\quad q=\operatorname{rank}D,\quad
 P_{12}=\ker D,\quad
 X_{12}=P_{12}\cap X_0\cap U_\gamma^{-1}X_0.
\]
We use the scaled rational structure \(u_{\rm gr}T(E)\)
inside the finite lattices, dividing by \(u_{\rm gr}\) for the
rational coordinates.  This is an adelic isometry, so it changes
no Hermitian product. Write $A_R=\Lambda_c\cap A$, $A_R'=\Lambda_{c'}\cap A$ and $\Lambda_c^{\rm mid}=\Lambda_c\cap(X_0\oplus Ez)$ in these coordinates.
Put
\[
 L_\gamma=\{v\in\Lambda_c\cap X_0:
             v+Ma\perp\gamma F_B\text{ for some }a\in A_R\},
 \quad L_{12}=L_\gamma\cap L_{\gamma'}\cap X_{12},
\]
and \(l=k-\operatorname{rank}L_{12}\), \(d_{12}=d(L_{12})\).
For a lattice \(L=ve\widehat{\mathcal O}_E^a\) the discriminant
convention is
\[
 d(L)^2=|\operatorname{Nm}_{E/\mathbb Q}\det(v^*Jv)|
                   \operatorname{ind}(\det e)^2 .
\]

\begin{proposition}[Pair discriminants]\label{b-new:pair-gain}
The lattice \(L_{12}\) is full in \(X_{12}\),
\(d_{12}\ge1\), and \(l\le q+1\).  Moreover
\begin{equation}\label{b-new:pair-discriminant}
 d_{12}^2\le(2/M)^{2qf}Q_\gamma Q_{\gamma'}.
\end{equation}
If the terms are in one positive link and their agreeing residue
has meet norm at least \(z\ge1\), then
\begin{equation}\label{b-new:meeting}
 (zd_{12})^2\le Q_\gamma Q_{\gamma'} .
\end{equation}
If \(q=0\), both discriminants vanish and \(l=0\), or both
are positive and \(l=1\).
\end{proposition}

\begin{proof}
Let \(L_\gamma^+\) be the projected link lattice from
\[
 T_\gamma=(MA_R\oplus\Lambda_c^{\rm mid})\cap(A+\gamma A)^\perp.
\]
We write \(\mathfrak t_\gamma=
[\Lambda_c\cap(A+\gamma A):A_R+\gamma A_R']\).
We compute the discriminant before imposing $M$. We put $C=A\cap\gamma A$. Locally the primitive isotropic summand $\Lambda_c\cap C$ pairs perfectly with a complementary dual summand. Thus $(\Lambda_c\cap C^\perp)/(\Lambda_c\cap C)$ is unimodular. In this quotient let $H$ be the Gram matrix, $S$ the first $i$ columns of each isotropic frame together and $Z=(z,\gamma z)$. The saturation index of $S$, multiplied over finite places, is $e=\mathfrak t_\gamma i_\gamma i_{\gamma^{-1}}$. Indeed the two isotropic images are disjoint, and the pairing of $A$ with $\gamma F_B$ has kernel $C$ by positivity modulo $\gamma A$. The first $i$ columns therefore have index $i_\gamma$ in the first image, and similarly for the second.

On $\ker S^*H$ the first link projection has Gram form $H'=H+HZZ^*H/N$, since it replaces $-N|\lambda'|^2$ by $N|\lambda|^2$. We consider the matrix
\[
 \begin{pmatrix} H&HS&HZ\\ S^*H&0&0\\ Z^*H&0&-NI_2\end{pmatrix}.
\]
Eliminating $H$ leaves, up to sign and permutation, the block $\left(\begin{smallmatrix}0&Z_*\\Z_*^*&0\end{smallmatrix}\right)$ where $Z_*$ pairs the first $i$ columns and the last column of the two frames. Thus $|\operatorname{Nm}_{E/\mathbb Q}\det Z_*|=N^{2f}\mu_\gamma$. For $j=n$ this is the definition. Otherwise eliminating the first $i$ columns leaves $-N$ times the norm-one ratio of the last columns by the triangular relations.

Eliminating $-NI_2$ first gives the border of $H'$ by $HS$. Replacing $S$ by a basis of its saturation divides the absolute determinant norm over $F$ by $e$. In a basis adapted to the kernel the saturated border pairs with a complementary block by a unit matrix, leaving precisely the restricted Gram determinant in absolute norm. Cancelling $N^{2f}$ gives $\mu_\gamma/e$. Reducing the $A_R$ coordinate modulo $M$ and the common summand imposes at most $i$ congruences. Hence
\[
 d(L_\gamma^+)\le M^{2if}\mu_\gamma/e.
\]

Project $L_\gamma^+$ onto $P_{12}^\perp$ to obtain $Y_\gamma$, and its kernel onto $P_{12}\cap X_{12}^\perp$ to obtain $L_{z,\gamma}$. The remaining kernel has $\lambda=\lambda'=0$ and equals $C_\gamma=L_\gamma\cap X_{12}$. Orthogonal factorization gives
\[
 d(L_\gamma^+)=d(C_\gamma)d(L_{z,\gamma})d(Y_\gamma).
\]
On the exceptional space $P_{12}\cap X_{12}^\perp$ the pairings with $z^+,U_\gamma^{-1}z^+$ separate points. They are integral on $L_{z,\gamma}$ since they come from $-\gamma z,-z$ on $T_\gamma$. In dimension zero or one this gives $d(L_{z,\gamma})\ge N^{-f}$ by using at most one nonzero functional of squared norm at most $N$.

Dimension two requires $g_\gamma\ne0$, since in a lower cell the last columns agree up to a norm-one scalar modulo $A+\gamma A$. For the input $z^+$, solving $Z_\gamma^*x=-N e_\rho$ gives $|\lambda'|=N|\delta_\rho/\delta_n|$. The full Gram determinant of the two functionals is therefore $N^2(1-N^2|\delta_\rho/\delta_n|^2)$, of norm $D_\gamma/\mu_\gamma$ over $F$. Restriction can only decrease this determinant. The determinant ideal of the two pairings on the kernel lies in the ideal $\Delta_\gamma$ of their two-row minors on $T_\gamma$. Taking norms in the change of basis to these two coordinates gives
\[
 d(L_{z,\gamma})\ge\operatorname{ind}(\Delta_\gamma)\mu_\gamma/D_\gamma .
\]

There is also the crossed index
\([C_\gamma:L_{12}]\mid\mathfrak t_{\gamma'}\).
For \(v\in C_\gamma\) choose
\(y=v+Ma\perp\gamma F_B\), and compare a lift for \(\gamma'\).
With \(\delta=\gamma'\gamma^{-1}\), the map
\[
 v\longmapsto M^{-1}(\delta-1)y
       \pmod{A_R+\gamma'A_R'}
\]
lands in \((\Lambda_c\cap(A+\gamma'A))/(A_R+\gamma'A_R')\).
Indeed the common residue gives integrality, and $U_\gamma v=U_{\gamma'}v$ gives a lift $y'\in v+A$ with $\gamma'^{-1}y'-\gamma^{-1}y\in A$, so $\delta y-y\in A+\gamma'A$. Changing $a$ by $b$ changes the image by $\delta b-b$. Since $b\in A$ and $\gamma^{-1}b$ is isotropic and orthogonal to $F_B$, we have $\gamma^{-1}b\in A_R'$. Thus the class is independent of the lift. If $(\delta-1)y=M(b+\gamma'b')$ with $b\in A_R$ and $b'\in A_R'$, then
$\delta y-M\gamma'b'=v+M(a+b)\perp\gamma' F_B$.
Hence the kernel lies in $L_{\gamma'}$, proving the divisibility. Interchanging the terms gives the companion bound.

The exact congruence pairing is
\[
 h_P(\operatorname{lk}_\gamma t,
             D\operatorname{lk}_{\gamma'}t')
 =h(t,t')-h(\gamma^{-1}t,\gamma'^{-1}t')
 =h(t,(1-\gamma\gamma'^{-1})t')\in M\mathcal O_E.
\]
The last inclusion follows from the common residue.  On \(P_{12}^\perp\), \(D\) is invertible
and \(\|D\|\le2\); its determinant therefore gives
\[
 d(Y_\gamma)d(Y_{\gamma'})\ge(M/2)^{2qf}.
\]
Multiplying the lattice, exceptional-Gram and crossed-index
bounds proves Inequality~\eqref{b-new:pair-discriminant}.

For a common positive link \(q=0\) and the exceptional dimension
is two.  At a meeting place, agreement of the simple-root
characters promotes any nonzero frame relation successively to
one whose final coefficients are not both zero.
At a split meeting pair \(w,\bar w\), take \(a\), the relation,
supported only at \(w\), and \(v\) supported only at \(\bar w\)
and orthogonal to the current initial segments.
Then \(h(a,a)=h(v,v)=h(a,v)=0\), so the elementary map
\(x\mapsto x+h(v,x)a-h(a,x)v\) is indeed an isometry.
Since the characters agree for every residue scalar, the next linear pairing vanishes. We obtain the next relation by perfect duality.
At the last column, pairing this relation with \(T_\gamma\)
makes its two exceptional rows dependent modulo the conjugate
meeting prime.  Hence
\(\operatorname{ind}(\Delta_\gamma)\ge\operatorname{meetNorm}(s)\),
and likewise for \(\gamma'\).  This proves Inequality~\eqref{b-new:meeting}.

Finally \(X_{12}\) has codimension at most two in \(P_{12}\);
thus \(l\le q+1\).  Clearing denominators in the defining
linear equations proves fullness.  Integrality of its positive
Gram gives \(d_{12}\ge1\).  A zero-discriminant link preserves
\(Ez^+\) and \(X_0\); a positive link does not preserve
\(Ez^+\).  This proves the two \(q=0\) alternatives and their
stated coranks.
\end{proof}

For near terms the boxed frames give
\[
 |\tau(Z_{\gamma,ab})|\le b^{62n+8},\quad
 |\tau(\delta_j)|^2,\tau(g_\gamma)\le b^{270n^2},\quad
 Q_\gamma\le b^{(270n^2+106n)f}\le b^{n^3f}.
\]
Together with the pair gain and \(M/2\ge b^{18}\), this implies
\[
 1\le d_{12}\le b^{(n^3-18q)f},\qquad18q\le n^3,\qquad l\le n^3.
\]

\begin{lemma}[Frame multiplicity at the marked level]
\label{b-new:frames}
For fixed \(c\), residue label, and \(L_0\subset\Lambda_c\cap X_0\)
of rank \(k-l\), \(d(L_0)\le b^{n^3f}\), at most
\(b^{2000n^6(l+1)f}\) near agreeing terms have \(L_0\subset L_\gamma\).
\end{lemma}

\begin{proof}
We fix $Z_\gamma$ among $b^{O(n^3f)}$ choices by the conjugate bounds and integrality. We write the moved frame in $A,X_0,Ez,A^*$ coordinates as $(D,X,z_0,P)$ in block rows. The last two rows are fixed by $Z_\gamma$, with $P$ the first $\rho$ rows of $Z_\gamma$. We choose an invertible $i$-minor of $P$ of determinant $\delta$, and let $R$ be its inverse extended by zeros. Then $PRP=P$, $\delta R$ is integral, and the columns of $B_0=\delta(I-RP)$ span $\ker P$. Their conjugates have size $b^{O(n^2)}$.

We put $T=E L_0$. Pairing lifts $v+Ma$ with the moved frame gives $\pr_T X=M\lambda P$ with $\lambda\in(L_0^\vee)^\rho$. Indeed the possible $a$ project onto $L_0$ in the module of pairs $(v,a)$, so projectivity gives a linear choice. A frame fixer with middle parameter $V$ changes $X$ by $VP$ for arbitrary columns of $V$ in $M(\Lambda_c\cap X_0)$. Its upper block $K$ must satisfy $K+K^*=-V^*V$; take one triangle and use $-\tau_0 h(v,v)$ on the diagonal for $\tau_0+\bar\tau_0=1$. These integral moves preserve the level. We may therefore fix $\pr_T X$ in at most $d(L_0)^{2\rho}$ ways by reducing $\lambda$ modulo $L_0^\rho$.

In a lower cell the image of $\ker P$ under the moved frame lies in $F_B$ by triangularity. We record the invariant $DB_0$. Its entries are integral and bounded by $b^{O(n^2)}$ at every embedding. Indeed the normalized columns of both frames after $y^{-1}$ have size at most $b^{6n+4}$. The wedge of the first frame has norm at least $b^{-(6n+3)n}$, since $sy$ has norm at most $b^{6n+3}$ for some $s\in R_1$ acting with determinant one on the frame. Thus the inverse on its image costs $b^{O(n^2)}$, including removal of the column scales. The product formula and packing give $b^{O(n^4f)}$ choices.

In the top cell record $XB_0$. Its columns have length $b^{O(n^2)}$ at every embedding by the fixed Gram and $z_0 B_0$, since $PB_0=0$. Their differences lie in $P_0=(\Lambda_c\cap X_0)\cap T^\perp$ of rank $l$. Packing in this lattice, whose nonzero vectors have length at least one in the sum metric, gives $b^{O(n^3lf)}$ choices. Thus in either case differences of $X$ annihilate $\ker P$. Record these differences modulo $M\delta P_0$ columnwise. If $X'-X$ belongs to this modulus, $V=(X'-X)R$ gives the required integral move.

With $X$ fixed, record $D$ modulo $M\delta\bar\delta$. A difference $D_0$ satisfies $P^*D_0+D_0^*P=0$ by the Gram identity. It kills $\ker P$ by the recorded lower columns or, in the top cell, by injectivity of $P^*$. Hence
\[
 K=D_0R-(D_0R)^*-(PR)^*D_0R,\qquad K^*=-K,\qquad KP=D_0.
\]
The modulus makes $K$ integral and zero modulo $M$. This last skew move identifies the frames. Their quotient fixes $F_B$ pointwise, and the common label makes its Levi component identify the marked source classes. Trivial source stabilizers leave only the right frame fixer. The two residue counts cost at most $\operatorname{ind}(M\delta)^{ln}\operatorname{ind}(M\delta\bar\delta)^{\rho n}$. Together all counts give $b^{O(n^4(l+1)f)}$, which suffices since $n\to\infty$.
\end{proof}

\subsection{Stable cut amplitudes, including the top cell}

For a stable set \(T\) we use the matrix amplitude
\[
 F_T^\flat(c,c')=\sum_{p\in T}\int
 \beta_c(y)\beta_{c'}(p_\infty^{-1}y)
 W^\flat(y)\otimes W^\flat(p_\infty^{-1}y)^*\,dy .
\]
Absolute convergence is provided by Proposition~\ref{b-new:tail}.
Stable amplitudes are independent of the partition cutoffs:
insert the second partition of unity on each side, translate
the integration variable, and reindex the stable set.  Tonelli
first proves the assertion for the nonnegative norm, then
Fubini proves it for the matrix.

\begin{lemma}[Frame-fixer Schur bound]\label{b-new:schur}
For a positive-cell term
\(\mathcal O=U_c^0\gamma U_{c'}^0\), \(i=\min(\rho,j)\),
\[
 \sum_{p\in\mathcal O}\int\beta_c(y)\beta_{c'}(p^{-1}y)
       \|W^\flat(y)\|\|W^\flat(p^{-1}y)\|\,dy
 \le\nu d_\infty\tau_*
 \left(\frac{b^{13}}{M^2}\right)^{ikf}
 \left(\frac{i_\gamma i_{\gamma^{-1}}}{\mu_\gamma}\right)^{k/2}.
\]
Consequently \(\|F_{\mathcal O}^\flat\|_{\rm HS}\le\nu t_\gamma\)
in every lower cell, and in the top cell whenever
\(D_\gamma/(N^f\mu_\gamma)\le b^{(10\rho-2)f}\).
\end{lemma}

\begin{proof}
Let \(V_-\) be the negative space, with orthonormal frame
\(\mathsf K\), and set
\[
 v(y)=|\det(\mathsf K^*y^{-1}\mathsf F)|,\qquad
 r_g(y)=v(g^{-1}y)/v(y).
\]
This determinant is nonzero: otherwise a nonzero vector in
the negative semidefinite frame span lies in the positive
orthogonal complement of \(yV_-\).
We apply Cauchy--Schwarz with weights \(r_p^{-(k+i)}\) and
\(r_p^{k+i}\); the second half is the first for \(\gamma^{-1}\).

Here is the local integral in that first half.  Fix the bordered
minor \(\delta\) on the first \(i\) columns and the last column.
Project a basis of \(yV_-\) to these columns and orthonormalize
it in reverse order.  The triangular matrix \(L\) so obtained
has entries bounded by the frame-box radius \(R=b^{6n+4}\).
If \(\Omega'\) is the corresponding moved-frame matrix, the
matrix \(K=\Omega_1^*J_1\Omega'\) has
\[
 -(K+K^*)\ \ge\ 1+V^*V,\qquad
 r_g(y)=|\delta|\,|\det K|/|\det L|^2 .
\]
Thus \(|\det K|\ge2^{-i-1}\det(1+V^*V)\).
The frame-fixer variable changes the first \(i\) columns of \(V\)
by \(Q^*T^*\), leaving its last column fixed.  The exact matrix
integral is
\[
 \int_{\mathbb C^{i\times k}}
 \det(H+(TQ+C)^*(TQ+C))^{-k-i}\,dQ
 =|\det T|^{-2k}(\det H)^{-k}
 \prod_{a=1}^i\frac{\pi^k(a-1)!}{(k+a-1)!}.
\]
It follows by integrating one row and using the determinant
lemma.  For \(k\ge7\) the product is at most one.
In a lower cell the shared last-column relation makes its
extra factor exactly one; in the top cell it is at most \(R^{2k}\).

The \(i\) column coordinates form a lattice of covolume at
least \(2^{-fik}\), since twice its trace Gram is integral.
There are at most \(i_\gamma^k\) classes of column residues:
the row-module index is \(i_\gamma\), tensored with a projective
module of rank \(k\).  At a fixed column coordinate the remaining
frame multiplicity is at most \(b^{130n^3f}\), by packing in
the \(2fn\rho\)-dimensional isotropic difference space.
Average the cutoff over a fundamental parallelepiped of the
column lattice.  Its translates tile the full column space;
the Schur integral and the coordinate change
\(T_\tau=\operatorname{diag}(M/c_{\tau a})_{a<i}\)
then give the half-bound
\[
 \nu d_\infty b^{201n^3f}
 (b^{13}/M^2)^{ikf}i_\gamma^k\mu_\gamma^{-k/2}.
\]
The averaging does not change the original integral: a
right-translated partition of unity integrates any left-lattice
invariant function to the same value.  Since
\(201n^3\le k/4\), replace that factor by \(\tau_*\);
combine the two halves.

Dividing this result by \(\nu t_\gamma\), using
\(N^{kf}n_p=I/d_\infty\), \(d_\infty\le\tau_*^8\), and
\(M\ge2b^{18}\), gives the lower-cell assertion.
For the top cell the remaining ratio is at most
\[
 \frac{\sqrt{d_\infty}}{\tau_*}\sqrt{\frac I{D_{\rm mom}}}
 (b^{13}/M)^{\rho kf}
 \max(1,D_\gamma/(N^f\mu_\gamma))^{k/2}.
\]
The stated range makes it at most \(b^{-kf/4}\).
\end{proof}

It remains to control a large top discriminant.  A fixed-test
\(L^2\) estimate by itself would not bound the required Gram
slice.  We compute the trace without differentiating the moving cutoff.

At one place put
\[
 Z(g)=\mathsf F^*J_1g\mathsf F,\qquad
 \Delta(Z)=|\det Z|^2-|\det Z_{<\rho}|^2,\quad
 \Omega=\{\Delta>0\}.
\]
The exact coarea formula is
\begin{equation}\label{b-new:coarea}
 \int_G a(g)\,dy_B(g)
 =c_G\int_\Omega\Delta(Z)^{k-1}
       \int_{R_1^0}\int_{R_1^0}a(s'\gamma_Zs)\,ds\,ds'\,dZ,
 \quad c_G=\frac{v_k}{v_r}\frac{2\pi^k}{(k-1)!}.
\end{equation}
For verification write a frame as
\[
 Y=(J_1\mathsf F+\mathsf E A'+\mathsf X B')Z,\quad
 A'=(A_0,a),\ B'=(B_0,b).
\]
The Gram equations solve \(A_0+A_0^*\) and \(a\), while
\(|b|^2=\Delta/|\det Z|^2\).
The Gram-fiber density at \(\mathsf F\) is \(2^{-n}\);
the change \(T\mapsto Z^*TZ\) has determinant
\(|\det Z|^{2n}\), and polar integration in \(b\in\mathbb C^k\)
gives \(\pi^k\Delta^{k-1}/(k-1)!\).
Together with \(n-\rho=1\) and the stabilizer mass \(v_k\)
these give Equation~\eqref{b-new:coarea}.  Its complement is a real
analytic null set.

\begin{lemma}[Derivative Schur estimate]\label{b-new:derivative}
For a word \(w\) of at most \(2n^2\) complex matrix units let
\(V_w\) be the right derivative of the uncut \(W_\tau\).
For compactly supported \(L^1\cap L^2\) weights,
\[
 \int_{U_1\backslash G_1}
 \left\|\int\beta(y)V_w(gy)\,dy_B\right\|^2d\dot g
 \le P^{2|w|}\frac{d_{I,\tau}}{d_\tau^B}\|\beta\|_2^2,
 \qquad P\ge b^5 .
\]
These derivatives have smooth bounded representatives.
\end{lemma}

\begin{proof}
The minimal-kernel identity
\(e*\delta_g*e=c_\lambda(g)e\) makes the cyclic representation
of each unit coordinate of \(W\) isometric to that of the
selected vector \(v\).  A compact highest-line projector \(q\)
and a smooth compact approximate identity \(\alpha\) with
\(\langle v,\pi(\alpha)v\rangle\ne0\) give the compact smooth
reproducer \(q*\alpha*q/\langle v,\pi(\alpha)v\rangle\).
It fixes \(W\) in the quotient Hilbert space and, by continuity,
pointwise.  Differentiating that compact kernel proves
smoothness and boundedness of the representatives.
On PBW degree at most \(2n^2\), compact highest weights have
coordinates at most \(\max|\Lambda_i|+2n^2\).
The identity
\(\sum\|d\pi(X_a)u\|^2+\sum\|d\pi(Y_b)u\|^2
=\langle u,(2C_K-C_G)u\rangle\)
bounds the action of a complex matrix unit by
\((r+1)^4(2\max|\lambda_i|+2r+2n^2+1)\le b^5\).
Schur orthogonality with the resulting vector \(v_w\),
summed over the \(d_{I,\tau}\) coordinates, proves the estimate.
\end{proof}

\begin{lemma}[Trace bound on the arithmetic Gram slice]
\label{b-new:trace}
Suppose the two frames have a witness in the box
\(\|y^{-1}e_a\|\le R=b^{6n+4}\), and \(\Delta>0\).
Put
\[
 Q=R^{9n}/\Delta,\quad
 \mathcal A_\tau
 =Q^{200000n^4}
 \frac{d_{I,\tau}^2}{d_\tau^B c_G(\Delta/2)^{k-1}}.
\]
For any bounded measurable weight, of modulus at most one,
invariant under the product of the frame fixers and supported
on the reduced frame box, its cut pairing is bounded by
\(\sqrt{\prod_\tau\mathcal A_\tau}\) plus its absolute
full-minus-cut error.  The weight need not factor over the
real places.
\end{lemma}

\begin{proof}
We give the local trace and its averaging.  The boxed frames give
\(|Z_{ab}|\le R^2\), \(\Delta\le R^{8n}\), so \(Q\ge R\)
and \(\Delta\ge Q^{-1}\).
Let \(E\) be the last-coordinate projector,
\(D_t=\operatorname{diag}(1,\ldots,1,t)\), and
\(F'=(J_1e_0,\ldots,J_1e_{\rho-1},x_0)\) for a unit
\(x_0\in X_0\).  Put
\[
 v(Z)=(1-|(Z^{-1})_{nn}|^2)^{1/2},\quad
 C(Z,Y)=-E-\tfrac12D_0Y^{-1}EZ^{-1}D_2,\quad
 F^\vee(Z)=\mathsf F C(Z,Z^*)+F'D_{v(Z)} .
\]
Direct Gram multiplication gives
\(\mathsf F^*J_1F^\vee=1\) and
\((F^\vee)^*J_1F^\vee=-Z^{-*}EZ^{-1}\).
The isometry between
\((\mathsf FZ^{-1},F^\vee(Z^*))\) and
\((F^\vee(Z),\mathsf FZ^{-*})\), identity on their positive
complement, is a section \(\gamma_Z\).
Cramer's rule gives
\(\|Z\|,\|Z^{-1}\|,v(Z)^{-1}\le Q^{8n}\).
For \(P\ge Q^{9n}\) and \(\|Y-Z\|<P^{-6}\), it gives
\(\Delta(Y)\ge\Delta(Z)/2\),
\(\|\gamma_Y\|\le P^8\), \(\|D\gamma_Y\|\le P^{12}\).

The cut support has a quantitative compact capture.
If \(z^{-1}\mathsf F\) is boxed and
\(\ell_1(\gamma_Zz)\le R\), choose \(u\in U_1\)
with \(\|u\gamma_Zz\|\le2R\).
The mixed Gram fixes the upper unitriangular frame matrix
\(T_u\); it obeys \(\|T_u\|\le Q^{10n}\) and
\(\|T_u^{-1}\|\le Q^{11n^2}\).
The displayed section then bounds \(z^{-1}F'\) by
\(Q^{40n^2}\).  All negative directions are in
\(\operatorname{span}(\mathsf F,F')\), so unitary block
identities imply \(\|z\|\le Q^{50n^2}\).
This exponent has no \(k\).

We set \(P=T=Q^{60n^2}\).  In fixer coordinates
\((\eta,C)\), \(C+C^*=-\eta^*\eta\), put
\[
 \mathcal H(a)=\{\|\eta\|\le a,\ \|C\|\le a^2\},\quad
 \mathcal O=\mathcal H(r^2T^2),\quad
 \mathcal T=\mathcal O\{g:\|g\|\le T\}.
\]
The group law gives
\(\mathcal H(a)\mathcal H(b)\subset\mathcal H(a+b)\);
dilation has Haar exponent \(2\rho(k+\rho)\le r^2\).
Every left-fixer-unipotent slice of \(\mathcal T\) therefore
has mass at most
\((1+r^{-2})^{r^2}\operatorname{vol}\mathcal O
<3\operatorname{vol}\mathcal O\).
Also \(\|g\|\le P^{10}\) on \(\mathcal T\).

For a weight \(\beta\) supported in \(\|y\|\le P^{20}\),
define derivative integrals \(B_w(g)\) with extended weights
obtained by multiplying by
\((y^{-1})_{ad}y_{cb}/P^{40}\).  Their moduli are at most
\(|\beta|\).  The derivative along \(g'=gX\) is
\[
 B_w'(g)=P^{40}\sum_{a,b,c,d}X_{dc}
                         B_{((a,b),c,d)w}(g).
\]
On the real \(2n^2\)-dimensional cube of side \(P^{-8}\)
starting at \(Z\), each coordinate derivative after the
section is bounded by \(P^{100}\) times at most \(r^4\)
extensions.  Iterate
\[
 \|F(0)\|^2\le(2/s)\int_0^s\|F(t)\|^2dt
                         +2s\int_0^s\|F'(t)\|^2dt .
\]
It costs at most \(P^{440n^2}\).  The iteration is on the
extended functions, so it never differentiates their
variable coefficients or the cutoff.

The quotient \(U_1/U_1^0\) has its literal strict-upper
complex-entry Haar, since the coordinate eliminations are
triangular shears.  If both \(g,ug\) lie over the Gram
neighborhood, their frame matrix satisfies
\(S_u^*=Z(g)Z(ug)^{-1}\), bounded by \(P^2\).
Unfolding first over \(U_1^0\), then this bounded quotient,
and using Equation~\eqref{b-new:coarea} and
Lemma~\ref{b-new:derivative}, therefore gives
\[
 c_G(\Delta/2)^{k-1}\int_{U(k)}
 \int_{\|v\|\le P^{20}}
 \|B_\varnothing(\gamma_Z(vh)^{-1})\|^2\,dv\,dh
 \le P^{2000n^2}\frac{d_{I,\tau}}{d_\tau^B}\|\beta\|_2^2 .
\]
The quotient-entry factor is at most \((2P^2)^{2n^2}\);
the derivative factor is \(P^{4n^2}\), both included above.

We write \(\gamma=s_0\gamma_Zt_0^{-1}\) and average probability
shifts \(t=t_0(vh)^{-1}\), \(v\in\mathcal O\).
We apply this trace to each column weight
\(\mathbf1_{\mathcal T}\phi\,\overline{W_j}\).
Covariance contributes only unitary matrices.
The tube slice bound gives
\[
 \int_{\mathcal T}\|W\|^2
 \le3\operatorname{vol}\mathcal O(2P^{20})^{2n^2}d_{I,\tau}.
\]
Thus the squared averaged pairing is bounded by integration
against a measure of mass at most \(\mathcal A_\tau\):
the exponent before substituting \(P=Q^{60n^2}\) is at
most \(2084n^2\), and \(60\cdot2084<200000\).
These are bounded operators between Hilbert spaces, so their
tensor product controls every weight in the product
\(L^2\) space; finite sums of products are dense.
This permits a nonfactorizing \(\phi\).

For any supported shift the capture bound puts the entire
cut support in the tube.  Choose a shift at most the
averaged bound, replace the full kernel there by the cut
kernel, and bound the difference by its nonnegative
integral over the full group.  Fixer invariance allows
translation back to the original weight.  Inversion and
adjoint give either pairing orientation.  The error is
finite by Proposition~\ref{b-new:tail}.
\end{proof}

\begin{proposition}[Complete stable-cut amplitude]\label{b-new:amplitude}
Every stable set of agreeing positive-cell terms satisfies
\begin{equation}\label{b-new:amplitude-eq}
 \|F_T^\flat(c,c')\|_{\rm HS}
 \le\nu\sum_{\substack{\gamma\ {\rm near}\\\gamma\in T}}t_\gamma .
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{b-new:schur} treats its stated range.
For the remaining top cell, the action of
\(U_c^0\times U_{c'}\) is free: an element fixing the first
frame and stabilizing the second has all its unipotent
coordinates zero, because \(Z_\gamma\) is invertible.
Unfolding its orbit gives exactly
\[
 \mathcal A_c(\gamma)=\int\mathbf1_{\mathfrak N_c}(y)
 W^\flat(y)\otimes W^\flat(\gamma^{-1}y)^*dy .
\]
A nonzero such integral has a near representative.
Both boxed frames then satisfy the trace lemma.
For its weight use explicitly
\[
 \phi(y)=\mathbf1_{\mathfrak N_c}(y)
 \prod_\tau\mathbf1_{\{\max_a\|y_\tau^{-1}e_a\|\le R\}} .
\]
This is invariant under the full frame fixer because it fixes
every \(e_a\).  The added box indicator equals one on the cut
support, so it leaves \(\mathcal A_c(\gamma)\) unchanged.
It also only decreases the nonnegative full-minus-cut error.
Thus the support hypothesis of Lemma~\ref{b-new:trace} is
satisfied by the weight, not by the reduced-domain
indicator alone.
The arithmetic identity
\[
 \prod_\tau\Delta_\tau
 =\prod_\tau s_\tau^2 D_\gamma,\qquad
 s_\tau=\prod_{a=0}^\rho r_{\tau a}\ge N^{-n}\ge b^{-50n^2},
 \quad D_\gamma\ge1
\]
gives
\[
 \prod_\tau Q_\tau^{200000n^4}
 \le b^{40000000n^6f}\le b^{kf/8}.
\]
The degree identity of
Proposition~\ref{b-new:W} makes the trace bound
\[
 c_G^f\prod_\tau\Delta_\tau^{k-1}\prod_\tau\mathcal A_\tau
 \le2^{(k-1)f}b^{kf/8}d_\infty^2/\mathfrak d .
\]

Substitution of Equations~\eqref{b-new:nu},~\eqref{A5:eq:moment-ratio-exact} and~\eqref{b-new:weights} gives
\[
 (\nu t_\gamma)^2\ge
 \frac{\tau_*^4M^{f\rho(2\rho+1)}}
 {(1+b^{-9})\prod_{\tau,a}r_{\tau a}^{4(\rho-a)}}
 \left(\frac{\pi^k}{(k-1)!}\right)^f
 |\operatorname{disc}E|^{1/4}V_E^{k+n}
 \frac{d_\infty^2}{\mathfrak d c_G^f}
 \prod_\tau\Delta_\tau^{-k}.
\]
Here \(\prod r_{\tau a}^{4(\rho-a)}\le b^{184n^3f}\),
\(\Delta_\tau\le b^{50n^2}\), and
\((k-1)!\operatorname{rd}(E)^{k+n}\le b^{k/4}\).
The square of the ratio of the trace main term to
\(\nu t_\gamma\) is consequently at most
\[
 \left((1+b^{-9})b^{-7k/8}
 b^{184n^3+50n^2}2^{-n-1}
 (k-1)!\operatorname{rd}(E)^{k+n}\right)^f
 \le b^{-kf/8}.
\]
Thus its main term is at most \(\nu t_\gamma/2\).
Nonnegative orbit unfolding of the full-minus-cut difference
allows the exact row tail \((\nu/2)b^{-k^3f}\).
In this remaining range \(G_\gamma=D_\gamma\) and
\(Q_\gamma\le b^{(44\rho+270n^2)f}\), while
\(n_p\le I\le D_{\rm mom}\); hence \(t_\gamma\ge b^{-k^3f}\).
The error is therefore at most \(\nu t_\gamma/2\).
Summing the disjoint double cosets counts each near term once, proving Inequality~\eqref{b-new:amplitude-eq}.
\end{proof}

\subsection{Pair summation and the first orbital energy}
Write $\Lambda_c^0=\Lambda_c\cap u_{\rm gr}X_0(E)$ and take rational coordinates by dividing by $u_{\rm gr}$. This norm-one central idele permutes the classes and preserves the markings. For an integral positive lattice $L$, $d(L)^2=[L^\vee:L]$, and $d(L')=[L:L']d(L)$ at finite index. Use the Euclidean norm $\|v\|^2=\sum_{\tau\in\Phi}\tau(h(v,v))$.

\begin{lemma}[Marked sublattices]\label{A5:f3:thm:lattice-count}
For $0\le l\le k$ and $H_0=b^{n^3f}$,
\begin{equation}\label{b-new:marked-count}
 \sum_{c\in\mathcal C_X}\ \sum_{\substack{L\subset\Lambda_c^0,\ \rank L=k-l\\d(L)\le H_0}}
 d(L)^{-k}\le|\mathcal C_X|N^{-kf}\tau_*^{\,l+1}.
\end{equation}
\end{lemma}
\begin{proof}
Forget the last row at each of the $f$ places $\mathcal W_N$ selected by $\pi_N$. The enlarged level still has trivial stabilizers by Lemma~\ref{lem:free-refinement}. Each class $u$ with unimodular lattice $\Lambda_u$ and representative $a_u$ therefore has $(N^k-1)^f$ markings, namely tuples of nonzero rows $\mathsf r_w$ over $\mathbb F_N$. The middle basis in Lemma~\ref{lem:finiteframes} gives
\begin{equation}\label{A5:f3:eq:row-classes}
 \Lambda_{(u,\mathsf r)}^0=\{v\in\Lambda_u:\mathsf r_w(a_u^{-1}v)=0\bmod w,\ w\in\mathcal W_N\}.
\end{equation}
For an $E$-subspace $T$ of codimension $l$ set $P=\Lambda_u\cap T$, $P'=\Lambda_u\cap T^\perp$. Restriction identifies both discriminant modules with $\Lambda_u/(P\oplus P')$, so $d(P')=d(P)$. Taking a free sublattice and dividing by its index gives $\operatorname{covol}(P')=(\rd(E)/2)^{fl}d(P)$. We choose $l$ independent vectors $x_j\in P'$ at successive minima of indices $2f(j-1)+1$, since $j-1$ vectors span at most $2f(j-1)$ real dimensions over the embeddings. Minkowski's second theorem gives
\[
 \prod_j\|x_j\|^{2f}\le (2fk\rd(E))^{fl}d(P).
\]
The tuple determines $T$. Nonzero lattice points have norm at least one by integrality and the arithmetic-geometric mean inequality. Packing at most $(2R+1)^{2fk}$ points in a ball of radius $R$ and summing dyadically gives $\sum_{v\ne0}\|v\|^{-2f(k+1)}\le5^{2f(k+1)}$. Consequently
$\sum_T d(P)^{-k-1}\le(50fk\rd(E))^{f(k+1)l}$, also for $l=0$.

For $L\subset P$ of index $i$, the reduction loses $e_w$ dimensions with $N^{e_w}\le[P_w:L_w]$. Hence at most $N^{fl}i$ markings annihilate $L$. Since $d(P)i=d(L)\le H_0$,
\[
 i\,d(L)^{-k}\le H_0^2 d(P)^{-k-1}i^{-k-1},\qquad
 \sum_{L\subset P,\ [P:L]<\infty}i^{-k-1}
 =\prod_{j=l+2}^{k+1}\zeta_E(j)\le \exp(O(f)).
\]
The equality follows by local triangular bases, and $\log\zeta_E(j)\le2f\log\zeta(j)\ll f2^{-j}$. Summing first over $L$, then $T$ and $u$, leaves, after division by $|\mathcal C_X|N^{-kf}$, at most
\[
 (1-N^{-k})^{-f}H_0^2 e^{O(f)}\bigl(N^f(50fk\rd(E))^{f(k+1)}\bigr)^l
 \le\tau_*^{l+1}.
\]
Here $n^3=o(k)$, $\log N\le50nL$ and $\log(fk\rd(E))=o(L)$.
\end{proof}

\begin{lemma}[The two pair sums]\label{b-new:pair-sums}
Over ordered near agreeing positive-cell pairs in the same actual
block,
\[
 \sum_{\text{no common positive link}}t_\gamma t_{\gamma'}
 \le b^{-kf}I.
\]
Over pairs in a common positive link with meet norm at least
\(z\ge1\),
\[
 \sum t_\gamma t_{\gamma'}\le(b^{2f}/z)^kD_{\rm mom}.
\]
\end{lemma}

\begin{proof}
For each common lattice and residue label we square the bound of Lemma~\ref{b-new:frames}.
Since \(l\le n^3\) and \(k\ge4\cdot10^5n^9\) eventually,
\(b^{4000n^6(l+1)f}\le\tau_*\).
Summing the resulting fibers by Inequality~\eqref{b-new:marked-count}
gives
\[
 \sum_{\text{corank }l}d_{12}^{-k}
 \le n_p\tau_*^{l+2}.
\]
If \((\eta_0d_{12})^2\le Q_\gamma Q_{\gamma'}\) and
\(D_j,D_{j'}\le D_*\), the definition of the weights gives
\begin{equation}\label{b-new:pair-basic}
 \sum_{\text{corank }l}t_\gamma t_{\gamma'}
 \le\tau_*^{l+6}D_*/\eta_0^k .
\end{equation}
Outside a common positive link, a \(q=0\) pair has \(l=0\)
and two lower-cell terms; use \(D_*=I/\tau_*^{16}\).
Its total is at most \(I/\tau_*^{10}\).
For \(q>0\), use
\(\eta_0=(M/2)^{f\max(1,l-1)}\) and
\(D_*=D_{\rm mom}\).
With \(z_*=\tau_*(2/M)^{kf}\le1\), every corank contributes
at most
\[
 \tau_*^7z_*D_{\rm mom}
 \le\tau_*^8(2/M)^{kf}(M/b^6)^{kf}I
 \le\tau_*^{-12}I .
\]
There are at most \(n^3+1\le\tau_*\) coranks.  Adding the
bounds proves the first assertion.
In a common positive link use \(\eta_0=z\) and
\(D_*=D_{\rm mom}\); even allowing both \(l=0,1\) gives
\(2\tau_*^7D_{\rm mom}/z^k
\le\tau_*^8D_{\rm mom}/z^k\), which is the second assertion.
\end{proof}

On $R_B$ let $r_\psi(u h)=\psi_U(u)\rho_X(h)$, where $\psi_U$ is the residue character of the simple roots and $\rho_X$ is right translation on the definite source by the Levi residue. The Levi preserves $\psi_U$, so this defines a unitary action. We extend it by zero off $R_B$. Put
\[
 B_s=B^*\rho(s)B,\qquad E_s=B_s-r_\psi(s).
\]
For $h\in R_B$ the Bessel covariance gives $E_{hs}=r_\psi(h)E_s$.
Let \(\mathscr L(\Omega)\) be the sum of squared
cut amplitudes of positive links, grouping all terms of a
single link within a block, divided by \(\nu^2\).

\begin{proposition}[Centered square comparison]\label{b-new:centered}
If \(\Omega\subset H\) contains no reduction of a scalar Bessel
coset \(\zeta R\) for a nonidentity rational integral scalar
\(\zeta\) of norm one, then
\begin{equation}\label{b-new:centered-eq}
 \left(\sum_{s\in\Omega}\|E_s\|_{\rm HS}^2\right)^{1/2}
 \le\sqrt{\mathscr L(\Omega)}+b^{-15}\sqrt I.
\end{equation}
If all these residues have meet norm at least \(z\), then
\begin{equation}\label{b-new:positive-link}
 \mathscr L(\Omega)\le(b^{2f}/z)^kD_{\rm mom}.
\end{equation}
\end{proposition}

\begin{proof}
Unfolding the two series in $B_s$ gives the block sum with factor $1/\nu$, since the common finite volume cancels in Equation~\eqref{EB:source-maps}. The intersection character kills nonagreeing orbits. In the zero cell only the identity scalar remains by hypothesis. Its Levi permutes the source classes, its unipotent part acts by $\psi_U$, and the integral of the coordinate Gram of $W$ equals $\nu I$ by Equation~\eqref{b-new:fiber} and Proposition~\ref{b-new:W}. Thus subtracting $r_\psi(s)$ removes precisely this cell before the cutoff.

The row tail and \(|H|\le M^{r^2f}\) imply that the normalized
squared error over all blocks is at most
\[
 \tfrac14 I b^{23r^2f-2k^3f}\le b^{-40}I.
\]
Decompose a cut block as \(a_0+\sum_\lambda a_\lambda\),
where \(a_0\) contains its zero-discriminant positive-cell
terms and \(\lambda\) ranges over its positive links.
Expansion of the square leaves
\(\sum_\lambda\|a_\lambda\|^2\) plus cross pairs having no
common positive link.  Proposition~\ref{b-new:amplitude}
and Lemma~\ref{b-new:pair-sums} bound the latter total by
\(\nu^2b^{-kf}I\).
The same amplitude bound and the second pair sum give
Inequality~\eqref{b-new:positive-link}.
Every pair has its original residue label and enters once.
Absolute convergence and finite exhaustion justify all
groupings.  Minkowski gives
\[
 \sqrt{\sum_\Omega\|E_s\|^2}
 \le\sqrt{\mathscr L(\Omega)+b^{-kf}I}+b^{-20}\sqrt I
 \le\sqrt{\mathscr L(\Omega)}+b^{-15}\sqrt I .
\]
\end{proof}

\begin{theorem}[First orbital-energy estimate]\label{b-new:first-energy}
For either residue factor \(H_i\), \(i=0,1\),
\begin{equation}\label{b-new:first-energy-eq}
 \mathscr L(R_BH_i)\le b^{-3kf}I,\qquad
 \sum_{s\in R_BH_i}\|E_s\|_{\rm HS}^2\le b^{-12}I.
\end{equation}
\end{theorem}

\begin{proof}
The component at the other prime \(p_{1-i}\) is a native
Bessel component with diagonal-one isotropic action.
A scalar Bessel residue there has \(\zeta\equiv1\) at all
the \(f\) chosen places.  If \(\zeta\ne1\), integrality gives
\[
 p_{1-i}^f\le|\operatorname{Nm}_{E/\mathbb Q}(\zeta-1)|
 =\prod_\tau|\tau(\zeta)-1|^2\le2^{2f},
\]
contrary to \(p_{1-i}\ge b^{10}\).  Thus the scalar exclusion
holds.  Both conjugate frame components meet at those
places, giving meet norm at least \(p_{1-i}^{2f}\).
Since \(p_{1-i}^2\ge M/b\), Inequality~\eqref{b-new:positive-link} and
Inequality~\eqref{b-new:window} give
\[
 \mathscr L(R_BH_i)\le(b^2/p_{1-i}^2)^{kf}D_{\rm mom}
 \le(b^3/M)^{kf}(M/b^6)^{kf}I=b^{-3kf}I.
\]
Equation~\eqref{b-new:centered-eq} then gives
\(4b^{-30}I\le b^{-12}I\).
\end{proof}

\section{Open links and the second orbital energy}
\label{Bopen:sec:energy}

We use the frame, Haar measures and cutoff $F=W^\flat$ of Section~\ref{b-new:section}.
Write $d_I=d_\infty$, $\mathfrak d_\tau=d_\tau^B$ and $n=\rho+1$.
For $\mathfrak d_E=|\operatorname{disc}E|$, $w_E=\operatorname{rd}(E)$ and $V_E=(2/w_E)^f$, set
\[
 r_{\tau a}=|t_\tau|^{2(\rho-a)}/N,\quad C_a=V_E\prod_\tau r_{\tau a}^{-2},\quad
 \mathcal C_i=\prod_{a<i}C_a.
\]
The different generator gives $1\le|t_\tau|=M|\tau(\Delta_E)|/(2\pi)\le b^{23}$ and
$\prod_\tau|\tau(\Delta_E)|=w_E^f$. We use $M\le b^{23}$, $N\le b^{60n}$ and $k/n^9\to\infty$ throughout.
We use the ordered residue frame $E_w=(e_0,\ldots,e_{\rho-1},z)$
and its Gram matrix $J_w$ in the paired split coordinates.
Let $\mathcal W_0$ be the $f$ chosen places above $p_0$.
For $F_0\subseteq\mathcal W_0$, choose at each $w\in F_0$ a
nonzero $v_w\in\mathbb F_{p_0}^{n}$ and one condition
\[
 s_wE_wv_w=E_wv_w\quad\hbox{or}\quad
 s_w^{-\mathsf T}J_wE_wv_w=J_wE_wv_w.
\]
Their common stabilizer in $H$ is $H(F_0,\mathbf d)$.
With $E_{w,l}$ the first $l$ frame columns, we define the actual
open residue locus by
\[
 \mathcal O=\bigcup_{w\in\mathcal W_0}\bigcap_{l=1}^{\rho}
 \{s\in H:\det(E_{w,l}^{\mathsf T}J_ws_wE_{w,l})\ne0\}.
\]
The empty fixer is $H$ itself. At a split level prime
$b^{10}\le p_i\le b^{11}$, and the two level primes give the
original residue factors $H_i$.

\subsection{Norm fibers and Fourier estimates}

Fix a finite conjugation-stable $T$ containing the places of $M,N$ and all nonunit frame coefficients. For any finite collection of rational data enlarge $T$ to include the nonunit pivots and to make every orbit representative integral outside $T$. All estimates below are uniform in this enlargement. We set
\[
 A_T=\prod_{w\in T}E_w,\qquad R_T=\prod_{w\in T}\mathcal O_{E_w},\qquad |a|_T=\prod_{w\in T}|a_w|_w.
\]
Integral additive lattices have volume one. The character $\psi_T(x)=\psi_{E,f}(-\Delta_E^{-1}\widetilde x)$ has annihilator $R_T$ for the pairing $\psi_T(\bar x y)$ and is trivial on the self-conjugate subspace. In particular the Fourier transform for the pairing is unitary.

Give the skew and fixed integral lattices volume one. Choose $\tau_0,\delta_0\in R_T$ with $\tau_0+\bar\tau_0=1$ and $\bar\delta_0=-\delta_0$ a unit, using unramifiedness. The lattice isomorphism
$(a,b)\mapsto\tau_0\delta_0^{-1}a+b$ from two skew copies to $A_T$ has inverse $x\mapsto(\delta_0\operatorname{Tr}x,x-\tau_0\operatorname{Tr}x)$ and preserves measure even at dyadic places.
\begin{lemma}[Continuous disintegration at every norm index]
\label{Bopen:lem:fibers}
For a split or unramified quadratic algebra $L'/K'$ and
$q(x)=\sum_{j=1}^{d}\bar x_jx_j$, $d\ge2$, there is a unique
weakly continuous family of positive Radon measures $\mu_a$ supported
on $q^{-1}(a)$ which disintegrates additive Haar measure. For a
Schwartz--Bruhat function $G$ and a conductor-one character $\chi$,
\[
 \int G\,d\mu_a=
 \int_{K'}\left(\int G(x)\chi(zq(x))\,dx\right)\chi(-za)\,dz,
\]
with absolutely convergent outer integral. This includes $a=0$
and products of such local algebras.
\end{lemma}
\begin{proof}
We write $Q$ for the residue cardinality of $K'$. For $G=1_{x_0+\pi^l\mathcal O_{L'}^d}$ and $v(z)=-h\le-2l$ the modulus of the Fourier integral depends only on whether the coset contains zero. Indeed if $x_0\notin\pi^l\mathcal O_{L'}^d$, the perfect trace pairing gives $v\in\pi^{h-l}\mathcal O_{L'}^d$ with $\chi(z\operatorname{Tr}(\bar x_0\cdot v))\ne1$. Translation by $v$ contributes just this factor, since $zq(v)$ and the cross term with $\pi^l\mathcal O_{L'}^d$ are integral. Thus the integral vanishes. Otherwise rescale to the unit box. In one coordinate, for $h>0$, differencing and orthogonality give
\[
 \left|\int_{\mathcal O_{L'}}\chi(z\bar x x)\,dx\right|^2
 =\int_{\pi^h\mathcal O_{L'}}\chi(z\bar v v)\,dv=Q^{-2h}.
\]
Hence the tail sums as $\sum_hQ^{(1-d)h}$. Fourier inversion gives a continuous density for every compact step test, with value
$\lim_{j\to\infty} Q^j\int_{q(x)\in a+\pi^j\mathcal O_{K'}}G(x)\,dx$.
This formula proves positivity and support. On each compact open box its indicator bounds the functional norm locally uniformly in $a$, so uniform approximation and Riesz representation give the assertion. Continuity gives uniqueness and Fubini gives products.
For $z\in\mathbb C^2$, the ball $\|z\|^2/2\le a/2$ has volume $\pi^2a^2/2$ for $a\ge0$, hence density $2\pi^2a$ in $a/2$, including the limit zero.
\end{proof}

For the integral box, the Fourier calculation in Lemma~\ref{Bopen:lem:fibers} gives, at every norm index $a$,
\begin{equation}\label{Bopen:eq:density}
 l_a(\mathcal O^d)\le 1+(1-Q^{-1})\sum_{h\ge1}Q^{-(d-1)h}
 =\frac{1-Q^{-d}}{1-Q^{1-d}}\le (1-Q^{4-d})^{-1}\qquad(d\ge6).
\end{equation}
Thus the bound includes the singular fiber without separating primitive and imprimitive solutions.

\begin{lemma}[Two-block Fourier estimate]\label{Bopen:lem:two-block}
We take either $A=\mathbb C$, $|\xi|_A=|\xi|^2$, $\mathfrak c=\pi^2$,
or $A=A_T$, $\mathfrak c=1$. Split coordinates into a free
orthonormal block of dimension $D$, two disjoint positive blocks
$B,B'$, and the remaining coordinates. At infinity take $D=k-5$,
$\dim B=\dim B'=2$; at finite places take
\[
 m_f=3\rho+5,\quad B_f=2m_f+4,\quad D_f=k-6\rho-13-2B_f,
 \quad C_f=r-D_f=20\rho+42,\quad s_f=k-24\rho-51.
\]
Boxes of size $i$ have radius $L^i$ at infinity, with
$\Lambda=L^2$, and are $\alpha^{-i}R_T^r$ at finite places, with
$\alpha$ integral self-conjugate and $\Lambda=2/|\alpha|_T$.
For $G$ supported in the size-$j$ box on any norm fiber,
\begin{equation}\label{Bopen:eq:two-block}
 \int_{\text{box }i}
 \left|\int\psi(\xi h(v,y))G(y)\,dQ(y)\right|^2d\nu(v)
 \le\Lambda^{99n(i+6)+99n(j+6)}
       (\mathfrak c/|\xi|_A)^D\int|G|^2dQ.
\end{equation}
Here $\nu$ is ambient Haar or a fixed norm-fiber measure, including
the zero fiber.
\end{lemma}
\begin{proof}
We write $y=(u,z,s)$ for the free coordinates, $B$, and the rest. Let $dQ_{u,s}$ denote the conditional $B$-fiber measure and put
\[
 H_{s,v_B}(u)=\int G(u,z,s)\psi(\xi h(v_B,z))\,dQ_{u,s}(z).
\]
We write $S_j$ for the projection of the input box onto $s$ and $M_{B,j}$ for the supremum of the corresponding conditional masses in the box. Two applications of Cauchy--Schwarz give
\[
 |\mathcal TG(v)|^2\le\operatorname{vol}(S_j)\int_{S_j}|\widehat H_{s,v_B}(\xi;v_D)|^2ds,\qquad
 |H_{s,v_B}(u)|^2\le M_{B,j}\int|G|^2dQ_{u,s},
\]
where $\mathcal T$ denotes the transform in Inequality~\eqref{Bopen:eq:two-block} and the hat denotes the free transform at frequency $\xi$. The first majorant omits $v_{B'}$. Disintegrate the output in $B'$, extend the free output integral to the whole block and apply Plancherel. This costs $(\mathfrak c/|\xi|_A)^D$ times, on each side, the conditional mass and the box volume outside the free and conditional blocks. For ambient output use the full complementary box volume.

For a real box of size $h$ the conditional mass is at most $4\pi^2L^{2h}$ by Lemma~\ref{Bopen:lem:fibers}, and the $B$-volume is at most $\pi^2L^{4h}$. The other at most $2n+2$ complex coordinates and fixed changes of frame fit the allowance $\Lambda^{99n(h+6)}$. At finite places scaling by $\alpha^{-h}$ in $B$ divides the ambient Jacobian by the norm Jacobian, so Inequality~\eqref{Bopen:eq:density} bounds the conditional mass by
\[
 \zeta_T|\alpha|_T^{-h(B_f-1)},\qquad
 \zeta_T=\prod_{w\in T}(1-(\operatorname{Nm}w)^{-m_f})^{-1}
 \le\zeta(m_f)^{2f}\le2 .
\]
Here $B_f-4=2m_f$ accounts for the residue degree at inert places. The remaining volume costs $|\alpha|_T^{-h(C_f-B_f)}$ and $C_f\le42n$. With integral finite input and ambient output the same calculation gives
\begin{equation}\label{eq:B-ambient-Fourier}
 \int_{\mathrm{box}\ h}|\mathcal T G|^2dv
 \le \zeta_T|\alpha|_T^{-hC_f}|\xi|_T^{-D_f}\int|G|^2dQ.
\end{equation}
All residual spaces $V_{a+1}$ contain the same blocks. Approximation gives both estimates for $L^2$ tests.
\end{proof}

Take $L\ge\max(b^{6n+2},8r)$ and an orthonormal $(s_\ell+1)$-frame $O$ in $\C^D$, $s_\ell=k-3n-6$. At finite places take $d'\ge s_f+m_f+5$ columns $Y$ extending to a basis of $R_T^{D_f}$. Set $\mathfrak c(v)=\sum_iv_iR_T$ and $|\mathfrak c(v)|_T=\operatorname{vol}(\mathfrak c(v))$.
\begin{lemma}[Common-coordinate moments]\label{lem:B-common-moments}
For a real box of size $h\ge0$ and an integral self-conjugate $\alpha\in A_T^\times$ we have
\begin{align}
 \int_{\mathrm{box}\ h}\left(\frac{36}{\|O^*u\|^2}\right)^{s_\ell}du
 &\le\Lambda^{99n(h+1)},\label{eq:B-real-common}\\
 \int_{\alpha^{-h}R_T^{D_f}}|\mathfrak c(Y^*u)|_T^{-s_f}du
 &\le\zeta_T|\alpha|_T^{-h(6\rho+10)}.\label{Bopen:eq:finite-common}
\end{align}
\end{lemma}
\begin{proof}
We complete $O$ to a unitary basis. For $s=s_\ell$ and $R=L^{h+1}$ the box lies in the product of two balls of radius $R$, and radial integration in the first $s+1$ coordinates gives
\[
 \int_{\|z\|\le R}(36/\|z\|^2)^s dz=\pi R^2(36\pi)^s/s!.
\]
The remaining $3n$ complex coordinates cost at most $\pi^{3n}R^{6n}$. At a finite factor of residue cardinality $Q$ the integral change of basis preserves volume. The first $d'$ entries generate the ideal of valuation $i$ with probability $(1-Q^{-d'})Q^{-id'}$. Its moment is $(1-Q^{-d'})/(1-Q^{s_f-d'})\le (1-Q^{-m_f})^{-1}$. We multiply over $T$ and rescale by $\alpha^{-h}$, using $D_f-s_f=6\rho+10$.
\end{proof}

In successive quotient integrals write $d\nu_a=d\theta_a\cdots d\theta_j$. Each $\delta_a>0$ depends only on the prefix through $a$. Restrict prefixes to those with an extension to the terminal support.
\begin{lemma}\label{lem:B-stopping}
Suppose that $K_a=\int K_{a+1}\,d\theta_a$ and, for each preceding prefix, $\int\delta_a^s d\theta_a\le B$, where $s>0$ and $B\ge1$. Suppose every path in the support of the terminal integrand has some $\delta_a\ge\epsilon^{-1}$, with $j\le a\le l$ and $0<\epsilon\le1$. For $P>0$ independent of the new variables put $P_a=P\prod_{j\le h<a}\delta_h^{-s}$. Then
\begin{equation}\label{eq:B-stopping}
 P\left(\int |K_{j+1}|d\theta_j\right)^2
 \le\epsilon^s\left(\sum_{a=j}^l B^{a-j+1}\right)
       \sum_{a=j}^l\int P_a|K_{a+1}|^2d\nu_a.
\end{equation}
\end{lemma}
\begin{proof}
Stop a path at the first $a$ with $\delta_a\ge\epsilon^{-1}$. Since the event depends only on that prefix, integrating all extensions gives $K_{a+1}$ there. Denote these prefix sets by $S_a$. Cauchy--Schwarz on their disjoint union gives
\[
 \left(\int|K_{j+1}|d\theta_j\right)^2\le
 \left(\sum_a\int_{S_a}|K_{a+1}|d\nu_a\right)^2
 \le\left(\sum_a\int_{S_a}P_a|K_{a+1}|^2d\nu_a\right)
 \sum_a\int_{S_a}P_a^{-1}d\nu_a.
\]
Integrating in reverse order gives $P\int_{S_a}P_a^{-1}d\nu_a\le \epsilon^s\int_{S_a}\prod_{h=j}^a\delta_h^s d\nu_a\le\epsilon^s B^{a-j+1}$.
\end{proof}

\subsection{Finite orbital integrals}\label{Bopen:sec:finite-floor}

For the integral model of the Bessel vector we set
\[
 G=U(Y_0)(A_T^+),\qquad K=G\cap\operatorname{GL}_r(R_T),\qquad K_M=K\cap(1+MM_r(R_T)).
\]
The frame has hyperbolic pairs $(e_a,e_a^*)$ for $0\le a<\rho$ and a middle vector $z$ of norm $-N$. At each step we use the isotropic subspace, its residual space, and the corresponding unitary group
\[
 L_a=\langle e_0,\ldots,e_{a-1}\rangle,\qquad V_a=\langle e_b,e_b^*:b<a\rangle^\perp,\qquad G^{(a)}=U(V_a).
\]
We denote $\operatorname{Stab}_{G^{(\rho)}}z$ by $H_{\rm loc}$ and set $d_a=k-1+2(\rho-a)=\dim V_{a+1}$. The Eichler coordinates on the unipotent radical at step $a$ are
\[
 n_a(\omega,\beta)x=x-h(\omega,x)e_a+h(e_a,x)\omega
 +[\beta-\tau_0h(\omega,\omega)]h(e_a,x)e_a,
 \qquad\beta\in A_T^-.
\]
Here $h$ is linear in the second argument. The identity $\tau_0+\bar\tau_0=1$ gives $h(n_ae_a^*,n_ae_a^*)=0$ and the other pairings agree with the original Gram entries. Direct multiplication gives
\[
 n_a(\omega,\beta)n_a(\omega',\beta')
 =n_a(\omega+\omega',\beta+\beta'-\bar\tau_0h(\omega,\omega')+\tau_0h(\omega',\omega)).
\]
The last coordinate is skew, and the translation in $\beta$ has Jacobian one. The simple-root entry is $\sigma_0(n_a(\omega,\beta))=-h(\omega,e_{a+1})$, where $e_\rho=z$.

We take $U=N_0\cdots N_{\rho-1}$ and normalize Haar measure on $H_{\rm loc}$ by $\operatorname{vol}(H_{\rm loc}\cap K)=1$. For each quotient we use the Leray measure $\theta_a$ of the orbit vector $\sigma_a^{-1}e_a$, and we denote terminal $H_{\rm loc}$ Haar by $\theta_n$. The product measure is
\begin{equation}\label{Bopen:eq:floor-haar}
 d\mu=du\,d\theta_n\,d\theta_\rho\cdots d\theta_0.
\end{equation}
For a vector with hyperbolic coordinates $(u,t)$ and residual coordinate $w$, the norm is $\bar ut+\bar tu+h(w,w)$. On $t\in A_T^\times$ the norm-$q$ chart is
\[
 u=\bar t^{-1}\tau_0(q-h(w,w))+ts,\qquad s\in A_T^-.
\]
Its Jacobian is $|t|_T^{-1}|t\bar t|_{A_T^+}=1$. Witt extension on the full orbit and quotient integration give Equation~\eqref{Bopen:eq:floor-haar}. The omitted proper chart boundaries have zero measure on the smooth locus; at the singular origin, dilation by $\pi$ on the zero fiber in dimension $d\ge2$ scales mass by $Q^{2-2d}<1$. For split algebras the loci with one component zero likewise have lower dimension. In the middle block use the integral marked vector $v$ with $h(v,v)=0$ and $h(v,z)=-1$. Then $(-v,z-N\tau_0v)$ is a hyperbolic basis by direct pairing, with unit determinant even above $N$.
For $K_M\le Z\le K$ put $z_Z=\mu(Z)$, $v_M=\mu(K_M)$ and
\[
 \begin{gathered}
 \ell_U=\operatorname{vol}(U\cap K_M)
      =\prod_{a<\rho}|M|_T^{d_a+1/2},\qquad
 \chi_M(uk)=\psi_T(M^{-1}\sigma_0(u))\quad(k\in K_M),\\
 W_Z(y)_c=\chi_M(yc^{-1})\quad(c\in K_M\backslash Z).
 \end{gathered}
\]
where $\chi_M=0$ off $UK_M$. Put $k_Z(g,y)=\sum_c\overline{W_Z(g)_c}W_Z(y)_c$. A term requires $ug,vy\in K_Mc$ for some $u,v\in U$. For each contributing $g,c$ the allowed $u$ form a coset of $U\cap K_M$ of mass $\ell_U$, and equivariance gives
$\overline{W_Z(g)_c}W_Z(gx)_c=\chi_M(ugx(ug)^{-1})$.
Summing, then passing to quotient Haar $\vartheta$ on $U\backslash G$, gives
\begin{equation}\label{Bopen:eq:finite-pair}
 \begin{split}
 \ell_U k_Z(g,gx)&=\int_U1_Z(ug)\chi_M(ugx(ug)^{-1})du,\\
 C_Z(x):=\int_Z\chi_M(yxy^{-1})d\mu(y)
       &=\ell_U\int k_Z(g,gx)d\vartheta(g),
 \end{split}
\end{equation}
At $x=1$ the integration set has mass at most $\operatorname{vol}(U\cap K)=1$. Hence
\begin{equation}\label{Bopen:eq:finite-square}
 \ell_U\|W_Z(g)\|^2\le1,\quad
 \ell_U\int\|W_Z(g)\|^2d\vartheta=z_Z,\quad
 \mathcal N_Z:=\iint|k_Z(g,y)|^2d\vartheta(g)d\vartheta(y)
            \le z_Zv_M\ell_U^{-3}.
\end{equation}
Indeed the contributing coordinate classes for $g$ form a single $U\cap Z$ orbit. Their common quotient image has measure $v_M/\ell_U$. Integrating $|k_Z(g,y)|^2\le\|W_Z(g)\|^2\|W_Z(y)\|^2$ over this image and then over $g$ gives the last bound.
For a finite position $x$ we put
\[
 J_x=\{c\in R_T:cM^{-1}(x-1)\in M_r(R_T)\},
 \qquad N_x=|J_x|_T^{-1}.
\]
Here $|J_x|_T$ is its volume, and $J_x$ is a nonzero integral ideal. For each such ideal $J$ choose a generator $c_J\in R_T\cap A_T^\times$. If $J_x=J$, then $\alpha_J=c_J\bar c_J$ satisfies
\begin{equation}\label{eq:B-position-cover}
 \alpha_JM^{-1}(x-1)\in M_r(R_T),\qquad
 |\alpha_J|_T^{-1}=N_x^2.
\end{equation}
The shell $H/2<N_x\le H$ meets at most $H^{m_f}\sum_J|J|_T^{m_f}=H^{m_f}\zeta_T\le 2H^{m_f}$ such ideals. For an initial self-conjugate scale $\alpha$ each resulting box at scale $\alpha\alpha_J$ has gauge at most $\Lambda H^2$, $\Lambda=2/|\alpha|_T$. Intersect with the specified fixer congruences when present.
We recover a unipotent element from pairs of lifts in the ordered flag. For $j\le\rho$ we order the coordinates as $A_j,V_j,A_j^*$, where $A_j=\langle e_0,\ldots,e_{j-1}\rangle$ and $A_j^*$ has the dual order $e_0^*,\ldots,e_{j-1}^*$. In these coordinates the Gram matrix has middle block $J_0$. We use the normalized real frame, in which $J_0$ has one unit-modulus entry in each row and column, and the finite integral frame above, in which $J_0$ and $J_0^{-1}$ are integral.
For $z\in U_{<j}$, the action on $A_j$ is upper unitriangular, the action on $A_j^\perp/A_j$ is the identity, and preservation of the Gram matrix gives
\begin{equation}\label{eq:B-flag-block}
 z=\begin{pmatrix}R^{-*}&-R^{-*}D^*J_0&C\\0&I&D\\0&0&R\end{pmatrix},
 \qquad R\text{ lower unitriangular},
\end{equation}
where $R^{-*}=(R^*)^{-1}$.

\begin{lemma}\label{lem:B-flag-reconstruct}
Let $g,y$ admit representatives $A=ug$, $B=vy$ with $u,v\in U$. Suppose that, for each $a<\rho$, there are $\zeta_a,\zeta'_a\in L_a^\perp$ with
\[
 h(e_a,\zeta_a)=1,\qquad \zeta'_a-\zeta_a\in L_a.
\]
At the finite places suppose $A,B\in K$, $A-B\in MM_r(R_T)$, and, for a self-conjugate integral scale $\beta\in A_T^\times$,
\[
 \beta g^{-1}\zeta_a,\quad \beta M^{-1}(g^{-1}\zeta_a-y^{-1}\zeta'_a)\in R_T^r.
\]
Then $\beta^{3\rho}M^{-1}(g^{-1}y-I)$ is integral. At a real place suppose the entries of $A,B$ are at most $L$ in modulus and $T_0\ge L^{11n}$, with $L\ge8r$. If $\|g^{-1}\zeta_a\|,\|y^{-1}\zeta'_a\|\le T_0$ for every $a$, then the entries of $g^{-1}y$ have modulus at most $T_0^{20n}$.
\end{lemma}
\begin{proof}
We set $z=uv^{-1}$ and form the two matrices of columns $X=(u\zeta_a)_a$, $Y=(v\zeta'_a)_a$. Since $u,v$ preserve the ordered flag and act trivially on its successive lines, the dual blocks $X_\vee,Y_\vee$ are lower unitriangular. We have $zY=X+(E,0,0)^{\mathsf T}$ with $E$ strictly upper triangular, since the difference in column $a$ belongs to $L_a$. Preservation of the Gram matrix gives
\begin{equation}\label{eq:B-flag-skew}
 Y^*JY-X^*JX=X_\vee^*E+E^*X_\vee,
 \qquad E=X_\vee^{-*}\operatorname{up}(Y^*JY-X^*JX),
\end{equation}
where $\operatorname{up}$ takes the strictly upper triangular part. Indeed $X_\vee^*E$ is strictly upper triangular. Thus the Gram identity determines every missing upper entry without dividing by a diagonal pairing.

Writing $X_0,Y_0$ for the middle blocks and $X_+,Y_+$ for the first blocks, Equation~\eqref{eq:B-flag-block} gives
\begin{align}
 R&=X_\vee Y_\vee^{-1},& D&=(X_0-Y_0)Y_\vee^{-1},\notag\\
 C&=(X_++E-R^{-*}Y_++R^{-*}D^*J_0Y_0)Y_\vee^{-1}.\label{eq:B-flag-recover}
\end{align}
At finite places, $X=A(g^{-1}\zeta_a)_a$ and $Y=B(y^{-1}\zeta'_a)_a$ have entries in $\beta^{-1}R_T$ and $X-Y$ has entries in $M\beta^{-1}R_T$. The finite geometric series for a triangular inverse bounds both $X_\vee^{-1}$ and $Y_\vee^{-1}$ in $\beta^{-(\rho-1)}R_T$. Since
\[
 R-I=(X_\vee-Y_\vee)Y_\vee^{-1},\qquad
 R^{-1}-I=(Y_\vee-X_\vee)X_\vee^{-1},
\]
we obtain $R-I,R^{-*}-I,D\in M\beta^{-\rho}\operatorname{Mat}(R_T)$. Equation~\eqref{eq:B-flag-skew} bounds $E$ in $M\beta^{-(\rho+1)}\operatorname{Mat}(R_T)$. The upper middle block has entries in $M\beta^{-2\rho}R_T$. In the numerator for $C$ we combine $X_+-Y_+$ with $-(R^{-*}-I)Y_+$. Every term has entries in $M\beta^{-(2\rho+1)}R_T$. Multiplication by $Y_\vee^{-1}$ gives $C\in M\beta^{-3\rho}\operatorname{Mat}(R_T)$. Hence $z-I$ has entries in $M\beta^{-3\rho}R_T$, and
\[
 g^{-1}y-I=A^{-1}(z-I)B+A^{-1}(B-A)
\]
proves the congruence.

At infinity we write $|S|_{\max}$ for the maximum modulus of the entries of a matrix $S$. Since $rL\le T_0$, the matrices $X,Y$ have entries at most $T_0^2$ and their triangular inverses have entries at most $(1+rT_0^2)^{\rho-1}\le T_0^{4\rho}$. Using Equations~\eqref{eq:B-flag-skew}--\eqref{eq:B-flag-recover} and $2r\le T_0$, we obtain
\[
 \begin{aligned}
 |R^{\pm1}|_{\max}&\le T_0^{4\rho+3},&
 |D|_{\max}&\le T_0^{4\rho+4},&
 |E|_{\max}&\le T_0^{4\rho+6},\\
 |R^{-*}D^*J_0|_{\max}&\le T_0^{8\rho+8},&
 |C|_{\max}&\le T_0^{12\rho+13}.
 \end{aligned}
\]
In the last inequality we bound the numerator of $C$ by $T_0^{8\rho+12}$ before multiplication by $Y_\vee^{-1}$. Since $g^{-1}y=A^{-1}zB$, we have $|g^{-1}y|_{\max}\le T_0^{12\rho+17}\le T_0^{20n}$.
\end{proof}

We use the same integration argument for the finite mass and the two-head comparison. Put $U_{<a}=N_0\cdots N_{a-1}$, let $d\mu_a$ be quotient Haar on $U_{<a}\backslash G$, and use $d\vartheta_a=d\theta_a\cdots d\theta_0$ on the ordered quotient flags. We normalize the measures by Equation~\eqref{Bopen:eq:floor-haar} (and its real counterpart in Section~\ref{sec:B-local-estimates}). For a kernel $k$ we write $k_{a+1}$ for its average under the simultaneous action of the higher quotients $\theta_n,\ldots,\theta_{a+1}$. For a measurable position box $\mathcal P$, we set
\begin{equation}\label{eq:B-cut-square}
 \begin{gathered}
 Q_a^k(g,y)=1_{\{(g^{-1}U_{<a}y)\cap\mathcal P\ne\varnothing\}}|k_{a+1}(g,y)|^2,\\
 J_a^k=\iint Q_a^k(g,y)d\mu_a(y)d\vartheta_a(g),\qquad
 \mathcal N(k)=\iint|k(g,y)|^2d\mu_\rho(g)d\mu_\rho(y).
 \end{gathered}
\end{equation}
For the kernels used below the squares are invariant under separate lower unipotents and simultaneous higher groups at each of the stages in question. In particular we use quotient sections for $g$ in Equation~\eqref{eq:B-cut-square} without changing the integral.

We set $\mathsf M=M$ at finite places and $\mathsf M=1$ at infinity. For a head twist supported before floor $a$ (including the identity), we use the simple-root character $\psi(\mathsf M^{-1}\sigma_0)$. If $z\in G^{(a+1)}$ and $u=n_a(\omega,\beta)$, then
\[
 zuz^{-1}=n_a(z\omega,\beta),\qquad
 \sigma_0(zuz^{-1})=-h(\omega,z^{-1}e_{a+1}).
\]
The higher factors after $\theta_{a+1}$ fix $e_{a+1}$, and the head twist commutes with $G^{(a)}$. Thus the phase depends only on the next orbit vector and
\begin{equation}\label{eq:B-one-floor-Fourier}
 k_{a+1}(g,uy)=\int\psi(-\mathsf M^{-1}h(\omega,\sigma^{-1}e_{a+1}))
                  k_{a+2}(\sigma g,\sigma y)d\theta_{a+1}(\sigma).
\end{equation}

\begin{lemma}\label{lem:B-square-iteration}
Suppose that for $a\ge j$ the squares in Equation~\eqref{eq:B-cut-square} satisfy
\begin{equation}\label{eq:B-one-floor}
 \int_{N_a}Q_a^k(g,uy)du\le C_a\int Q_{a+1}^k(\sigma g,\sigma y)d\theta_{a+1}(\sigma)
 \qquad(a<\rho).
\end{equation}
Suppose also that the integral of $1_{\mathcal P}(g^{-1}\nu y)P_a(g,\nu y)$ over $\nu\in U_{<a}$ is at most $\prod_{h<a}C_h$ on the support of $Q_a^k$, where $P_a$ denotes the product of the preceding depth weights. If the terminal stabilizer has measure at most one on the contributing set, then
\begin{equation}\label{eq:B-square-iteration}
 \int_{\mathcal P}\sum_{a=j}^{\rho}\int P_a(g,gx)|k_{a+1}(g,gx)|^2d\vartheta_a(g)d\mu(x)
 \le (\rho-j+1)\left(\prod_{h<\rho}C_h\right)\mathcal N(k).
\end{equation}
\end{lemma}
\begin{proof}
In summand $a$, put $gx=\nu y$ with $\nu\in U_{<a}$. Invariance of the square and the preceding weight hypothesis give the bound $(\prod_{h<a} C_h)J_a^k$. Decompose $\mu_a$ along $N_a$ over $\mu_{a+1}$, apply Inequality~\eqref{eq:B-one-floor} and substitute $\sigma y$ on the quotient. This preserves measure since $G^{(a+1)}$ acts on the earlier vector coordinates with absolute determinant one and fixes the skew coordinates. Hence $J_a^k\le C_aJ_{a+1}^k$. At the last stage, dropping the cut and applying Cauchy--Schwarz in $\theta_n$ gives $J_\rho^k\le\mathcal N(k)$ by the mass hypothesis and invariance of $\mu_\rho$. Each summand therefore uses every factor once.
\end{proof}

At a finite place the terminal mass assertion follows from the principal support. If $u_i h_i g\in K$ for $i=1,2$, with $u_i\in U$ and $h_i\in H_{\rm loc}$, then $u_2h_2h_1^{-1}u_1^{-1}\in K\cap(U\rtimes H_{\rm loc})$. Its middle diagonal block in the integral flag frame is $h_2h_1^{-1}\in H_{\rm loc}\cap K$. Hence the contributing set lies in one coset of measure one. At infinity the terminal group itself has probability Haar.

\begin{lemma}[Common integral frame]\label{lem:B-common-frame}
Let $g\in K$ and let $A=uzg$, $B=vdzy$ belong to the same
principal coset in $K$, with $u,v\in U$, $z\in G^{(j)}$, and $d$
a diagonal head twist acting trivially on $V_\rho$. Write $E_0$
for the inclusion of the integral free block of dimension $D_f$.
Given at most $a'\le\rho$ extra linear equations on that block,
there is an integral frame $Y$ extending to a basis, with at least
$D_f-2\rho-a'$ columns, satisfying the equations and
\begin{equation}\label{eq:B-common-congruence}
 g^{-1}E_0Y,\quad M^{-1}(g^{-1}-y^{-1})E_0Y\in M_{r,d'}(R_T).
\end{equation}
The same conclusion holds with $y$ replaced by $hy$ for
$h\in U_{<j}$, with a frame chosen for that fixed $h$.
\end{lemma}
\begin{proof}
We put $S=z^{-1}u^{-1}vdz$. The operator $u^{-1}vd-I$ maps
$L_\rho^\perp$ into $L_\rho$: in the ordered isotropic, middle
and dual blocks its middle diagonal block is the identity. Its
rank is therefore at most $2\rho$, also after conjugation. Since
$uz=Ag^{-1}$ is integral and $A-B\in MM_r(R_T)$,
\[
 M^{-1}(g^{-1}-y^{-1}S^{-1})
       = M^{-1}(A^{-1}-B^{-1})uz\in M_r(R_T).
\]
On the kernel of $(S-I)E_0$ this gives the required congruence.
We intersect with the additional kernels over each local field and
then with the integral lattice. The latter intersection is
saturated, so a basis extends to a basis of the free block. We
may take the minimum number of columns over all the local factors.
For $hy$ use $Sh^{-1}$ in place of $S$; the conjugate
$zh^{-1}z^{-1}$ lies in $U_{<j}$, so the same rank bound applies.
This also proves the assertion when the chosen near representative
is obtained by a simultaneous element of $U_{<j}G^{(j)}$:
that change merely replaces $u,v,z$ in the contributing
representatives, since $G^{(j)}$ normalizes $U_{<j}$.
\end{proof}

\begin{lemma}[Finite mass]\label{Bopen:lem:finite-mass}
Suppose every nonunit of $R_T$ with nonzero modulus has modulus at
most $Q_*^{-1}$, $Q_*\ge2$. If $k\ge t+1900n^4$, then
\[
 \kappa(Z):=\int_G|C_Z(x)|^2d\mu(x)
       \le z_Zv_M(z_Z+Q_*^{-t}).
\]
The contribution of $K_M$ is exactly $z_Z^2v_M$.
\end{lemma}
\begin{proof}
For $(g,y)$ let $\mathfrak d_a(g,y)$ consist of $h(e_a,\omega)$ with $\omega\in L_a^\perp$ and a lift $\omega'\equiv\omega\pmod{L_a}$ for which $g^{-1}\omega$ and $M^{-1}(g^{-1}\omega-y^{-1}\omega')$ are integral. We put
\[
 \Delta_a=|\mathfrak d_a|_T^{-1},\qquad P_j=\prod_{a<j}\Delta_a^{-s_f}.
\]
A near position at $a$ has $U_{<a}G^{(a)}g\cap K\ne\varnothing$. On prefixes admitting a contributing pair take a first representative in $K$ and apply Lemma~\ref{lem:B-common-frame} at $j=a,d=1$ to any fixed such pair. The common frame precedes the next integration. Even after imposing $\rho$ rows its dimension satisfies
$d'-s_f\ge D_f-3\rho-s_f=m_f+5$.
With $w$ the free coordinates of the next orbit vector, the possible products contain the conjugate of $\mathfrak c(Y^*w)$, since one can use equal lifts in the common frame. The orbit vector is integral on the next near support. Disintegrate its norm in a disjoint $B_f$ block. Inequalities~\eqref{Bopen:eq:density} and~\eqref{Bopen:eq:finite-common} then give
\[
 \int_{\sigma g\text{ near }a+1}\Delta_a(\sigma g,\sigma y)^{s_f}d\theta_a\le\zeta_T^2\le4.
\]
For any contributing pair as in Lemma~\ref{lem:B-common-frame}, including a head twist, take $g\in K$ and put $\mathcal P_\alpha=\{x:\alpha M^{-1}(x-I)\in M_r(R_T)\}$. We claim
\begin{equation}\label{eq:B-preceding-depth}
 \int_{U_{<j}}1_{\mathcal P_\alpha}(g^{-1}\nu y)P_j(g,\nu y)d\nu
 \le\prod_{a<j}|M|_T^{d_a+1/2}\zeta_T
       |\alpha|_T^{-2(d_a-s_f)-1}.
\end{equation}
If the cut is nonempty choose $\nu_0$ in it, set $y_0=\nu_0y$,
$x_0=g^{-1}y_0$, and $\delta=\nu\nu_0^{-1}=u_0\cdots u_{j-1}$.
For $x=g^{-1}\delta y_0$,
\[
 M^{-1}(\delta-I)=gM^{-1}(x-x_0)x_0^{-1}g^{-1}
       \in\alpha^{-2}M_r(R_T).
\]
Here $x_0^{-1}=J^{-1}x_0^*J$ is in $\alpha^{-1}M_r(R_T)$.
Projection of $\delta e_a^*$ onto $V_a$ gives $u_ae_a^*$.
Thus for $u_a=n_a(\omega_a,\beta_a)$ we have
$M^{-1}\omega_a\in\alpha^{-2}R_T^{d_a}$; at fixed $\omega_a$
the skew coordinate has volume at most
$|M|_T^{1/2}|\alpha|_T^{-1}$. The Eichler product law gives the
product Haar measure. We put $y_a=u_{a+1}\cdots u_{j-1}y_0$.
Earlier factors induce the identity on $L_a^\perp/L_a$, so
$\mathfrak d_a(g,\delta y_0)=\mathfrak d_a(g,u_a y_a)$.
For close lifts $\zeta,\zeta'$ of product $c=h(e_a,\zeta)$
and $o\in V_{a+1}$ we have
\begin{equation}\label{eq:B-preceding-pairing}
 \begin{split}
 &h(g^{-1}\zeta,g^{-1}o)-h((u_a y_a)^{-1}\zeta',y_a^{-1}o)\\
 &\qquad=h(\zeta,o)-h(\zeta',u_ao)=\bar c\,h(\omega_a,o).
 \end{split}
\end{equation}
We use Lemma~\ref{lem:B-common-frame} for $y_a$ (its translating
factor lies in $U_{<j}$). For every $o=E_0Yw$, $w\in R_T^{d'}$,
the left side of Equation~\eqref{eq:B-preceding-pairing} belongs
to $MR_T$. The possible products $c$ therefore lie in the conjugate
inverse of the coordinate ideal of $Y^*E_0^*JM^{-1}\omega_a$.
The frame depends on the later factors but not on $u_a$.
The change $\omega_a=Mv$ and the finite moment in
Inequality~\eqref{Bopen:eq:finite-common} give the free-coordinate
factor $\zeta_T|\alpha|_T^{-2(D_f-s_f)}$; the remaining coordinates
cost $|\alpha|_T^{-2(d_a-D_f)}$. Including the skew measure gives
exactly the factor indexed by $a$ in Inequality~\eqref{eq:B-preceding-depth}.
We integrate from $a=0$ to $a=j-1$, since later weights do not depend
on earlier coordinates. This proves the claim. Its exponent
$2(d_a-s_f)+1\le52\rho+101$ fits the original allowance
$1+2C_f+12\rho+20=52\rho+105$.

The real counterpart uses the same identity
$\delta-I=g(x-x_0)x_0^{-1}g^{-1}$. With $g$ near at $j$ and the
size-one position cut, the entries of $\delta-I$ are bounded by
$L^9$. The vector box may be taken of radius $L^{10}$ and its skew
fiber of measure at most $\Lambda^{13}$. In Equation~\eqref{eq:B-preceding-pairing}
choose a free orthonormal frame $O$ of $s_\ell+1$ columns on which
both $g^{-1}$ and $y_a^{-1}$ have zero negative coordinates. Each
condition imposes at most $n$ equations, and $D-2n\ge s_\ell+1$.
The two moved common vectors have Euclidean norm $\|w\|$.
Cauchy--Schwarz bounds the possible product area by
$36/\|O^*E_0^*J\omega_a\|^2$. Its moment, by
Inequality~\eqref{eq:B-real-common}, is at most $\Lambda^{1089n}$.
There are at most $42n$ remaining coordinates, costing
$\Lambda^{462n}$. The product with the skew factor is at most
$\Lambda^{1600n}$ per floor, again by increasing order of the
Eichler factors. These bounds will give the preceding-depth
integral in Lemma~\ref{Bopen:lem:depth} without another argument.

The same argument controls the next square, for both the present kernel and a twist supported before $a$. In Equation~\eqref{eq:B-cut-square} take $g\in K$ using nearness at $a+1$ and center the contributing $u\in N_a$ at any $u_0$ with $x=g^{-1}\nu uy,x_0=g^{-1}\nu_0u_0y\in\mathcal P_\alpha$. As above
\begin{equation}\label{eq:B-position-difference}
 M^{-1}(\nu u u_0^{-1}\nu_0^{-1}-I)
 =gM^{-1}(x-x_0)x_0^{-1}g^{-1}\in\alpha^{-2}M_r(R_T).
\end{equation}
Projecting to $V_a$ bounds the vector of $uu_0^{-1}$ divided by $M$ in $\alpha^{-2}R_T^{d_a}$, and its skew fiber has volume at most $|M|_T^{1/2}|\alpha|_T^{-1}$. The input orbit vector $\sigma^{-1}e_{a+1}$ of Equation~\eqref{eq:B-one-floor-Fourier} is integral. Indeed multiply the inverse column of a contributing higher representative by $g$, then project to $V_{a+1}$ to remove the earlier isotropic terms. Centering changes the input by a unit phase. Every such $\sigma$ satisfies the next cut since $\sigma\nu u\sigma^{-1}\in U_{<a+1}$. Applying Inequality~\eqref{eq:B-ambient-Fourier} at frequency one after the vector substitution proves Inequality~\eqref{eq:B-one-floor} with cost
$|M|_T^{d_a+1/2}\zeta_T|\alpha|_T^{-1-2C_f}$.
Both this and the preceding cost are at most $|M|_T^{d_a+1/2}(2/|\alpha|_T)^{53n}$ for large $n$. Hence Lemma~\ref{lem:B-square-iteration} gives
\begin{equation}\label{Bopen:eq:finite-weighted}
 \int_{\mathcal P_\alpha}N_0(x)d\mu(x)
 \le n\ell_U(2/|\alpha|_T)^{53n\rho}\mathcal N_Z,
\end{equation}
where $N_0=\sum_{a=0}^{\rho}\int P_a(g,gx)|k_{a+1}(g,gx)|^2
d\theta_a\cdots d\theta_0$. 
On the support $A=ug,B=vy$ belong to the same principal coset. Thus $h(e_a,\omega)=h(e_a,u\omega)$ is integral for close lifts. If every $\Delta_a<Q_*$, all product ideals equal $R_T$ and Lemma~\ref{lem:B-flag-reconstruct} with $\beta=1$ gives $x\in K_M$. If every $\Delta_a<\epsilon^{-2}$, choose their generators $c_a$ and set $\beta=\prod_{a<\rho}c_a\bar c_a$. We divide both lifts by $c_a$ at stage $a$ and use $\beta/c_a\in R_T$ in the same lemma. Thus
\begin{equation}\label{eq:B-lift-correction}
 \beta^{3\rho}\in J_x,\qquad
 |\beta|_T>\epsilon^{4\rho},\qquad N_x\le|\beta|_T^{-3\rho}<\epsilon^{-12\rho^2}.
\end{equation}
Whenever every path has some $\Delta_a\ge\epsilon^{-1}$, $a<\rho$, Lemma~\ref{lem:B-stopping} with $P=1,B=4$ and Equation~\eqref{Bopen:eq:finite-pair} give
\begin{equation}\label{eq:B-finite-stop}
 |C_Z(x)|^2\le\ell_U^2\mathcal M_0(x),\qquad
 \mathcal M_0(x)=\left(\int|k_1(g,gx)|d\theta_0\right)^2
 \le\epsilon^{s_f}\rho4^\rho N_0(x).
\end{equation}
By Equation~\eqref{eq:B-position-cover}, the shell $H/2<N_x\le H$, $H=2^i$, lies in at most $2H^{m_f}$ boxes of gauge at most $2H^2$.
Thus
\[
 \int_{\text{shell }H\setminus K_M}\mathcal M_0
 \le 2^{54n^2}H^{107n^2}
 \min(Q_*^{-1},(H/2)^{-1/(16\rho^2)})^{s_f}
 \ell_U\mathcal N_Z.
\]
For $r_0=t+161n^2$ the rank hypothesis gives $s_f-r_0\ge16\rho^2(107n^2+2)$. Extract $Q_*^{-r_0}$ and bound the remaining power by $(H/2)^{-107n^2-2}$ for $H>2$, or $2^{-(s_f-r_0)}$ at $H=2$. Since $2^{161n^2}Q_*^{-r_0}\le Q_*^{-t}$ and $2^{-(s_f-r_0)}+\sum_{i\ge1}2^{-2i}\le1$, Inequality~\eqref{Bopen:eq:finite-square} gives
\[
 \int_{G\setminus K_M}|C_Z|^2d\mu\le Q_*^{-t}\ell_U^3\mathcal N_Z\le Q_*^{-t}z_Zv_M.
\]
On $K_M$ normality gives $C_Z=z_Z$.
\end{proof}

The quotient-density bounds give
$\operatorname{vol}(R_T^\times)^n\le\mu(K)\le\zeta_T^n$.
For the lower bound we restrict the norm charts to integral coordinates with unit pivot. In the marked last floor we can verify integral elimination even when $N$ is a nonunit. For an integral vector $x$ of norm $-N$, we set $u=-v$, $v_x=x-z$, $t=h(u,x)\in R_T^\times$ and $s_x=h(v_x,x)$. With $A=(u\ v_x)$, the Gram matrix and the correction matrix are
\[
 A^*JA=\begin{pmatrix}0&t-1\\\bar t-1&s_x+\bar s_x\end{pmatrix},\qquad
 C=\begin{pmatrix}-s_x/t&1\\-1/t&0\end{pmatrix}.
\]
Direct multiplication gives
\[
 C^*A^*JAC=\begin{pmatrix}
 s_x/t+\bar s_x/\bar t&-1+1/\bar t\\-1+1/t&0
 \end{pmatrix}=-(C+C^*).
\]
Consequently the integral matrix $T_x=1+ACA^*J$ satisfies
\[
 T_x^*JT_x=J+JA(C+C^*+C^*A^*JAC)A^*J=J,
 \qquad T_xx=x+A\binom{0}{-1}=z,
\]
where $C A^*Jx=C(t,s_x)^{\mathsf T}=(0,-1)^{\mathsf T}$. Its inverse $1+AC^*A^*J$ is integral as well. For the upper bound we disintegrate every norm equation in a positive block.
The chosen range gives $n\log\zeta_T\le2^{-n-3}$, hence
$\zeta_T^n\le1+2^{-n}$.
At the selected split places $2^{-n}\le\mu(K)\le1+2^{-n}$.
A nonzero vector or covector has $p_0^r-1$ elements in its orbit in the split compact factor, so its fixer has index $p_0^r-1$. At the selected split factors we use Lemma~\ref{Bopen:lem:finite-mass} with $Q_*=b^9$ and $t=\lceil2k/3\rceil$. Comparing the fixer mass with the identity contribution for $K$, the ratio satisfies
\[
 \frac{\kappa(Z)/z_Z}{\kappa(K)/z_K}
 \le\frac{z_Z+Q_*^{-t}}{z_K}
 \le 2b^{-10k}+2^nb^{-6k}\le b^{-95k/16}.
\]
The local ratios multiply only at the $s$ selected fixers. On the full semilocal group we apply Lemma~\ref{Bopen:lem:finite-mass} once with $Q_*=2$, $t=n$. Hence
\begin{equation}\label{Bopen:eq:finite-bottom}
 \frac{\kappa(Z)}{z_Zv_M}\le(1+b^{-6})b^{-95ks/16}.
\end{equation}
The factor $1+b^{-6}$ occurs once for the full semilocal group.

For use with the subgroup projection, the same calculation also
gives the finite character mean. At either level prime we identify $K/K_M$ with its residue group $H_i$ and denote the conjugation average by $\psi_U^\#(s)=|H_i|^{-1}\sum_{h\in H_i}\psi_U(hsh^{-1})$.
The literal graded frame identifies $\chi_M|_K$ with the inflation
of $\psi_U$, including the inverse different and the $M^{-1}$ scale.
For a lift $g_s$ we decompose $K$ into its $K_M$ cosets. As $z_K=|H_i|v_M$, we obtain
\[
 C_K(g_s)=v_M\sum_{h\in H_i}\psi_U(hsh^{-1})=z_K\psi_U^\#(s).
\]
The function $C_K$ is constant on the principal cosets. Integrating its square over $K$, and using the finite-mass bound with the indicated error, gives
\[
 v_Mz_K^2\sum_{s\in H_i}|\psi_U^\#(s)|^2
 \le\kappa(K)\le z_Kv_M(z_K+2^{-2n}).
\]
The lower bound $z_K\ge2^{-n}$ therefore proves
$\sum_s|\psi_U^\#(s)|^2\le1+2^{-n}\le2$.

\subsection{The source rank}
We use the idempotents $e^{(i)}=e_i$ of Equation~\eqref{eq:source}, so $e_{\rm good}=e^{(0)}e^{(1)}$. We put $z_i=1-e^{(i)}$ and denote the identity coefficient of a group-algebra element $z$ by $z(1)$. For $q=p_i$, Green's degree formula \cite{Green} for a squarefree degree-$r$ parameter $c$ with irreducible factors of degrees $d_\alpha$ gives
\begin{align*}
 \chi_c(1)&=\frac{\prod_{j=1}^r(q^j-1)}{\prod_\alpha(q^{d_\alpha}-1)},\\
 e_c(1)&=\frac{\chi_c(1)^2}{|\operatorname{GL}_r(\mathbb F_q)|}
 \ge q^{-r}\prod_{j=1}^r(1-q^{-j})\ge (1-r/q)q^{-r}=:w_0.
\end{align*}
We used $\sum_\alpha d_\alpha=r$ in the first inequality. Of the $q^r$ monic polynomials, at most $(1+q_2)q^{r-1}$ have a common factor with $T(T^{q_2}-1)$, and at most $\sum_{j\le r/2}q^{r-j}\le rq^{r-1}$ have a repeated irreducible factor. The remaining labels have total weight at least $1-\eta_q$ for $\eta_q=(1+q_2+2r)/q$, assigning each weight $w_0$.

There are $\varphi(q^r-1)/r$ primitive polynomials, all among the remaining labels. If $d$ has $t$ distinct prime factors $\ell_j$ in increasing order, then
\[
 d/\varphi(d)=\prod_{j=1}^t\ell_j/(\ell_j-1)
 \le\prod_{j=1}^t(j+1)/j=t+1\le1+2\log d.
\]
Thus the primitive labels have weight at least $u_q$, where $u_q=[2r(1+2r\log q)]^{-1}$. Indeed $(1-q^{-r})(1-r/q)\ge1/2$. Taking tensor products over the $f$ selected places and excluding the tuples with no primitive label, we have
\begin{equation}\label{EB:bad-idempotent}
 z_i(1)\le1-(1-\eta_q)^f+(1-u_q)^f
 \le f\eta_q+e^{-fu_q}\le b^{-8}/2.
\end{equation}
In the last inequality we use $f\eta_q\le b^{-8}/4$, $fu_q\ge9L$ from Lemma~\ref{lem:scalebounds} and Section~\ref{sec:data}.

\begin{corollary}\label{b-new:rank}
For $A_B=e_{\rm good}B|_{X^{\rm ram}}$ we have
\begin{equation}\label{EB:near-isometry}
 \operatorname{tr}(I-A_B^*A_B)_+\le5b^{-4}d_X.
\end{equation}
In particular $A_B\ne0$ for sufficiently large $x$.
\end{corollary}
\begin{proof}
We put $R_i=R_B\cap H_i$. The covariance of $E_s$ makes its squared norm constant on left $R_B$-cosets. Their intersections with $H_i$ are left $R_i$-cosets. Dividing Inequality~\eqref{b-new:first-energy-eq} by the appropriate coset sizes gives
\[
 \|I-B^*B\|_{\rm HS}\le b^{-6}\sqrt{d_X},\qquad
 \sum_{s\in H_i}\|E_s\|_{\rm HS}^2\le b^{-12}|R_i|d_X.
\]
Convolution by the central orthogonal idempotent $z_i$ is an orthogonal projection on matrix-valued functions and preserves left $R_i$-covariance. In the convention $(E*z_i)(g)=\sum_s E_{gs}z_i(s)$,
\begin{equation}\label{EB:projection-error}
 \|(E*z_i)(1)\|_{\rm HS}^2
 \le |R_i|^{-1}\|E*z_i\|_2^2\le b^{-12}d_X.
\end{equation}

By Lemma~\ref{lem:free-refinement}, applied with the other principal level retained, a nonidentity Levi residue fixes no source class. Thus $\operatorname{tr}r_\psi(s)=d_X\psi_U(s)$. By centrality of $z_i$ we may replace $\psi_U$ in the sum by its conjugation average $\psi_U^\#$. Lemma~\ref{Bopen:lem:finite-mass} and the finite character mean following its proof give $\sum_{s\in H_i}|\psi_U^\#(s)|^2\le2$ independently of the second orbital energy. Since $\sum_s|z_i(s)|^2=z_i(1)$, Cauchy--Schwarz and Inequalities~\eqref{EB:bad-idempotent} and~\eqref{EB:projection-error} yield
\[
 \operatorname{tr}(B^*z_i B)
 \le d_X\sqrt{2z_i(1)}+b^{-6}d_X\le2b^{-4}d_X.
\]

We extend by zero on $X$ the spectral projection $P_-$ of $A_B^*A_B$ onto eigenvalues below one on $X^{\rm ram}$. The two good idempotents commute, so $I-e_{\rm good}\le z_0+z_1$. Consequently
\begin{align*}
 \operatorname{tr}(I-A_B^*A_B)_+
 &=\operatorname{tr}(P_-(I-B^*B))+\operatorname{tr}(P_-B^*(I-e_{\rm good})B)\\
 &\le\sqrt{d_X}\|I-B^*B\|_{\rm HS}+\sum_i\operatorname{tr}(B^*z_i B)\\
 &\le (b^{-6}+4b^{-4})d_X\le5b^{-4}d_X.
\end{align*}
Since $\dim X^{\rm ram}\ge(1-b^{-8})d_X$ by Equation~\eqref{EB:ramified-rank}, the zero map would contradict Inequality~\eqref{EB:near-isometry}.
\end{proof}

\subsection{Rational orbits and the two packing estimates}\label{Bopen:sec:open-coordinates}

An open rational element has the unique normal form
$\gamma=a w_p\sigma b^{-1}$, $a,b\in U$, $\sigma\in G^{(\rho)}$,
where the leading minors $\delta_j\ne0$ and the successive pivots
are $p_j=\delta_{j+1}/\delta_j$. Successively eliminate the isotropic
columns and their Hermitian dual rows. An element preserving both
resulting flags is simultaneously upper and lower unitriangular,
hence identity; this proves uniqueness. All factors vary continuously
where the pivots are nonzero. The cut support implies compactness of
the contributing orbital integration: move both contributing points
into the fixed box by their near multipliers, then the same
elimination bounds the two unipotents and middle factor. These bounds
are uniform on a neighborhood of a fixed open head. Consequently
\[
 A_\infty(\gamma)=\int F(y)\otimes F(\gamma^{-1}y)^*\,dy_B
\]
is an absolutely convergent continuous operator-valued function on
this open locus.

Use a common $T$ for the finite collection of rational links and the finite alphabet of pivots. Outside $T$ every factor of the normal forms is integral. After conjugating to the source frames, rational unipotents integral off $T$ modulo the principal lattice identify with
$\mathcal U=U(A_T)/(U(A_T)\cap K_M)$ by the Chinese remainder theorem
in successive vector and skew coordinates. Their finite character
is $\chi(u)=\psi_T(M^{-1}\sigma_0(u))$; the real character is its
inverse on rational points. For $x=(h_c^{-1}w_p\sigma h_{c'})_T$ put
\[
 \operatorname{Kl}(x,s_T)=\sum_{u,u'\in\mathcal U}
 1_{s_T^{-1}u^{-1}xu'\in K_M}\chi(u)\overline{\chi(u')}.
\]
The fixed pivots and compact congruence condition bound both unipotents by the same elimination, so the sum is finite. On the open cell $U\cap\gamma U\gamma^{-1}=1$. Thus the principal unipotents on both sides run independently. Each sum removes its own cutoff by Equation~\eqref{b-new:fiber}; the rational character relation gives the two displayed phases. This gives
\begin{equation}\label{Bopen:eq:Kl-dictionary}
 C(c,s,c';w_p\sigma)=\operatorname{Kl}(x,s_T)
                         A_\infty(w_p\sigma).
\end{equation}

Let $q_Z=[Z:K_M]$, $\mathcal Z=K_M\backslash Z$ and
$h_j(p,q)=\prod_{a<j}|p_aq_a|_T^{d_a/2}$ at finite places.
Define the finite orbital matrix
\[
 O_p(l)=h_\rho(p_T,1)\int
 W_Z(y)\otimes W_Z(lw_{p_T}^{-1}y)^*d\mu(y),
 \qquad l=(h_c^{-1}\sigma h_{c'})_T^{-1}.
\]
The two arguments must lie in $UZ$, so open elimination on products of $Z$ bounds both unipotents and $l$ for each head. This gives compact support in $l$ and local constancy. For $a,b\in\mathcal Z$ with $ab^{-1}\in s_TK_M$, the conditions on $y$ are $y\in uaK_M$ and $x^{-1}y\in u'bK_M$. They are equivalent to $u^{-1}xu'\in s_TK_M$ on each first coset. Its volume is $v_M$ and its phase is $\chi(u)\overline{\chi(u')}$. Hence
\begin{equation}\label{Bopen:eq:literal-finite}
 h_\rho(p_T,1)^{-1}O_p(l)_{ab}=v_M\operatorname{Kl}(x,s_T),
 \qquad
 O_p(l)_{ab}A_\infty(w_p\sigma)
   =h_\rho(p_T,1)v_M C(c,s,c';w_p\sigma).
\end{equation}

Let
\[
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                    \frac{2\pi^k}{(k-1)!},\qquad
 \operatorname{vol}U(j)=\prod_{i=1}^j\frac{2\pi^i}{(i-1)!},
\]
and, for $|\tau(t)|>N$ at every infinite place, put
\[
 \begin{split}
 G_t&=\prod_\tau(|\tau(t)|^2-N^2)^{k-1},\\
 R_*&=d_I^{-1}\prod_\tau\left[\sqrt{c_G}
             \prod_{a=0}^\rho r_{\tau a}^{k-1+2(\rho-a)}\right],\\
 r_p&=\prod_\tau\left[
  \frac{\sqrt{c_G}}{d_{I,\tau}}
  (|\tau(t)/N|^2-1)^{(k-1)/2}
  \prod_{a<\rho}|r_{\tau a}\tau(p_a)|^{k-1+2(\rho-a)}\right].
 \end{split}
\]
The product formula and $r_{\tau\rho}=N^{-1}$ give
$r_p h_\rho(p_T,1)=R_*\sqrt{G_t}=:w_t$, independent of the head.
The Gram matrix
$R_{pq}=\langle r_pA_\infty(w_p\sigma),r_qA_\infty(w_q\sigma)\rangle$
is positive semidefinite and depends on $t$, not on the choice of
$\sigma$: compact source unitaries move middle vectors of the same
positive norm, commute with the lower Weyl elements, and act by the
same two unitaries on every Gram entry.

For distinct residues $s_i$ and each $a\in\mathcal Z$, the
associated $b(i,a)$ are distinct matrix positions. Summing their
squared tensor coordinates in Equation~\eqref{Bopen:eq:literal-finite} gives
the first packing,
\[
 q_Zv_M^2w_t^2\sum_i\left\|\sum_pC(c,s_i,c';w_p\sigma)\right\|^2
 \le\sum_{p,q}R_{pq}\langle O_p(l),O_q(l)\rangle_{\rm HS}.
\]
For fixed $(c,\sigma z)$, suppose two inverse links agree modulo left $K_M$. Their ratio lies in $H_{\rm loc}\cap K_M$, since both send the same vector to $z$. Conjugating to the source frame gives the marked level at $T$; outside $T$ both representatives are integral and the ratio fixes $z$. Thus $\sigma_2^{-1}\sigma_1\in U(X_0)(F)$ identifies the two marked classes. Their trivial level stabilizers then give $\sigma_1=\sigma_2$. Put $e=l^{-1}z$ and
\[
 \Phi_{pq}(e)=\int_{H_{\rm loc}}
             \langle O_p(hl),O_q(hl)\rangle_{\rm HS}dh.
\]
Disjoint $(H_{\rm loc}\cap K_M)$ cosets give the second packing;
positivity permits restricting to any finite selection of links.
With
\[
 h_X=[H_{\rm loc}\cap K:H_{\rm loc}\cap K_M],\quad
 u_U=\ell_U^{-1}=M^{f\rho(2k+2\rho+1)},\quad s_R=h_Xu_U,
 \quad R_Z=z_Zv_M/\ell_U^2,
\]
one has $\mu_H(H_{\rm loc}\cap K_M)q_Zv_M^2=R_Z/(s_Ru_U)$.
Combining the packings yields
\begin{equation}\label{Bopen:eq:packing}
 \frac{R_Z}{s_Ru_U}R_*^2G_t
 \sum_{(c',s,\sigma)}\left\|\sum_pC(c,s,c';w_p\sigma)\right\|^2
 \le\sum_{p,q}R_{pq}\Phi_{pq}(e).
\end{equation}

\subsection{The marked class average and its \texorpdfstring{$N^{-kf}$}{N to the minus kf} saving}

Write $\sigma z=x-(t/N)z$, $x\in X_0$, so that
$h(x,x)=\alpha(t)=(t\bar t-N^2)/N$. Use the very same graded
change of basis $\mathcal B=B_f^{\rm gr}=L_{\rm gr}$ in the
quotient $e=l^{-1}z$ and in
\[
 j_{\varpi_N,t}(x)=\mathcal B^{-1}(0,x,-t/N,0),\qquad
 D_{pq}(t)=|\varpi_N|_T^{-1}
      \int\Phi_{pq}(j_{\varpi_N,t}(y))d\mu_{\alpha(t)}(y).
\]
The factor $|\varpi_N|_T^{-1}=N^f$ is part of the last
norm-fiber measure. For $a\in K_X$, its transported element
$k=\mathcal B^{-1}j_X(a)\mathcal B$ lies in
$H_{\rm loc}\cap K_M$, and the affine equality is exactly
$j_{\varpi_N,t}(a^{-1}x)=k^{-1}j_{\varpi_N,t}(x)$.
In the finite frame this follows from
\[
 L_{\rm gr}=u_{\rm gr}j_X(\eta_0)B_{\rm gr},\qquad
 x_f=u_{\rm gr}j_X(\eta_0)B_{\rm gr}q_f,
\]
with integral $q_f$ and central $\eta_0$; conjugation by $q_f$
preserves the principal kernel. If the base vector is written in
the alterscaled frame, replace $a_c$ everywhere by
$a_c\eta_0$; this permutes the marked source classes. No finite
idele is embedded into a real coordinate in this identification.
The element $k$ normalizes $U$, preserves its character and fixes
$W_Z$; it commutes with $w_p$. Changing variables gives
$O_p(lk)=O_p(l)$, hence $\Phi_{pq}(k^{-1}e)=\Phi_{pq}(e)$.

\begin{lemma}[Marked class average]\label{Bopen:lem:class-average}
For any finite set of distinct $(c,x)$ with $h(x,x)=\alpha(t)$
and $h_c^{-1}x$ integral off $T$, and any finite head set,
\[
 \sum_{(c,x)}\sum_{p,q}R_{pq}
       \Phi_{pq}(j_{\varpi_N,t}((h_c^{-1}x)_T))
 \le(1+b^{-6})|\mathcal C_X|c_SG_t\sum_{p,q}R_{pq}D_{pq}(t),
\]
where $c_S=\mathfrak d_E^{1/4}V_E^k
             (\pi^k/((k-1)!N^k))^f$.
\end{lemma}
\begin{proof}
The tensor Gram expression
$\Psi(e)=\sum_{p,q}R_{pq}\Phi_{pq}(e)$ is nonnegative. On the
norm fiber its pullback by $j_{\varpi_N,t}$ is compactly supported,
locally constant and invariant under the source level.
If the rational norm sphere is empty there is nothing to prove.
Otherwise choose $x_0$ on it. Witt's theorem identifies that sphere
with $U(x_0^\perp)(F)\backslash U(X_0)(F)$, and adelically as
restricted products: outside finitely many places a primitive
unit-norm vector splits off a unimodular line, and its complement
has an integral isometry. Both unitary groups have Tamagawa number
two. Their determinant character modules are the same rank-one
sign module, so all convergence and leading $L$ factors cancel in
the quotient. The quotient of rational top forms is the Leray form
of $h(x,x)$, and its global measure in the fixed coordinates is
\[
 \frac{V_E^k}{V_F}\prod_vd\mu_{\alpha,v},\qquad
 V_F=\mathfrak d_E^{-1/4}.
\]
Here the finite unramifiedness of $E/F$ gives the displayed $V_F$.
We use the classical unitary Tamagawa-number and mass theorem in
this normalization \cite[(4.2)--(4.3)]{GHY}.

We extend the finite test by the integral box outside $T$. Every
principal source class has the same volume because its stabilizer
is trivial. Unfolding the nonnegative rational orbit sum by Tonelli
therefore identifies its full class average with the adelic Leray
integral. At infinity this contributes
\[
 \left(\frac{\pi^k}{(k-1)!}\right)^fG_tN^{-f(k-1)}.
\]
Outside $T$, Inequality~\eqref{Bopen:eq:density} bounds the density product by
$\zeta_F(k-4)\le\exp(3f2^{4-k})\le1+b^{-6}$.
At $T$ the integral equals
$N^{-f}\sum_{p,q}R_{pq}D_{pq}(t)$, by definition of $D$.
Multiplication gives exactly $c_SG_t$, including $N^{-kf}$.
Nonnegativity permits restriction to the given distinct pairs.
\end{proof}

\subsection{Local quotient estimates and Fourier decay}\label{sec:B-local-estimates}

At infinity use the normal coordinate $q=h(v,v)/2$ and probability Haar on the terminal $U(k)$. In the null chart $v=ue+te^*+w$ one has $u=\bar t^{-1}(q-h(w,w)/2)+its$ with unit Jacobian in $(q,s)$. The quotient coordinates give
\[
 d\mu_{\rm fl}=\lambda_Gdy_B,\quad \lambda_G=v_r/v_k,\qquad
 \Theta=\pi^{(2\rho+1)k}/\lambda_G,\qquad
 \Theta/c_G=\pi^{2\rho k}(k-1)!/2.
\]
At finite places use Equation~\eqref{Bopen:eq:floor-haar}.
We use the size boxes of Lemma~\ref{Bopen:lem:two-block}, with real base radius $L\ge\max(b^{6n+2},8r)$. For the local parameters we have
\[
 (\mathsf M,D,s_\ell,\mathfrak c)=
 \begin{cases}
 (1,k-5,k-3n-6,\pi^2)&\text{at infinity},\\
 (M,D_f,s_f,1)&\text{at finite places}.
 \end{cases}
\]
For a head $p=(p_0,\ldots,p_{j-1})$ we use $w_p=\prod_{a<j}w_a(p_a)$, where $w_a(c)$ acts on $(e_a,e_a^*)$ by $\left(\begin{smallmatrix}0&\bar c^{-1}\\c&0\end{smallmatrix}\right)$ and fixes the other coordinates. We set $P_a(p)=\prod_{h<a}p_h$. The head is adapted when all $P_a(p)^{-1}$ have size one and, at finite places for $j>0$, $M^{-1}$ also has size one. We denote Haar measure on $N_a$ by $\eta_a$ for $a<\rho$ and use unit mass otherwise. The upper and lower convolutions are
\[
 Q_a=\theta_n*\cdots*\theta_a,\qquad
 m_j=(\eta_{j-1}*\theta_{j-1})*\cdots*(\eta_0*\theta_0),
 \qquad \mu=m_{n+1},\quad m_0=\delta_1.
\]

Use the preceding product sets $\mathfrak d_a(g,y)$ and define $\Delta_a=\operatorname{vol}(\mathfrak d_a)^{-1}$, $P_j(g,y)=\prod_{a<j}\Delta_a^{-s_\ell}$. At infinity replace integrality and congruence of the moved lifts $(v,v')$ by $\|v\|^2+\|v'\|^2<1$. At either kind of place $g$ is near at $j$ if $U_{<j}G^{(j)}g$ meets the size-one box (at finite places this means the integral box).
A position ball $B_\Gamma$ requires $\mathsf M^{-1}(x-1)$ to have size one and, at finite places, requires the fixer-position congruences. The scale and box losses used below are
\[
 \mathfrak m_a(u)=|u|_A^{d_a+1/2},\qquad
 C_a^{\rm loc}=\mathfrak m_a(\mathsf M)\mathfrak c^D\Lambda^{4900n},
 \qquad L_\Gamma=\Lambda^{10^6n^3}.
\]

For the two heads $p,q$ we set $d=w_q^{-1}w_p$, and we use the cutoff vector $F$ at infinity and $W_Z$ at $T$. The two kernels, their upper averages and their weighted squares are
\[
 \begin{aligned}
 k^1(g,y)&=\langle F(g),F(y)\rangle,&
 k^d(g,y)&=\langle F(g),F(dy)\rangle,\\
 k_a(g,y)&=\int k(zg,zy)dQ_a(z),&
 a_a(x,g)&=P_a(g,gx)|k_{a+1}(g,gx)|^2,\\
 N_j^k(x)&=\sum_{a=j}^{\rho}\int a_a(x,g)d\theta_a\cdots d\theta_0,&
 \mathcal N(k)&=\iint |k(g,y)|^2dQ_0(g)dQ_0(y),
 \end{aligned}
\]
where $k$ denotes either $k^1$ or $k^d$. For a stage $a\ge j$ the twist $d$ commutes with $G^{(a)}$. The two simultaneous stabilizer characters cancel in the higher quotient integral. A separate lower translation changes the kernel by a unit scalar whenever the higher group fixes its simple-root entry; in particular $|k_{a+1}|$ descends under separate $U_{<a}$ and simultaneous $U_{<a+1}G^{(a+1)}$ at these stages. We use the squares of Equation~\eqref{eq:B-cut-square} with $\mathcal P=B_\Gamma$.

\begin{lemma}[Depth integration and head control]\label{Bopen:lem:depth}
For adapted heads we have the following inequalities on the contributing pairs of the two kernels. For the third inequality we take $g$ near at $j$. At finite places we require that $uzg$ and $vdzy$ belong to the same principal coset of $Z$ for some $z\in G^{(j)}$, $u,v\in U$, where $y=gx$ and $d$ is a diagonal head twist acting trivially on the free block (or the identity). The twist may include later diagonal entries than the length $j$ of the inverse-head integral. This condition holds on the contributing pairs of the respective kernel.
\begin{align*}
 \int_{\sigma g\text{ near }a+1}
       \Delta_a(\sigma g,\sigma y)^{s_\ell}d\theta_a
       &\le\Lambda^{10000n},\\
 \int_{U_{<j}}1_{B_\Gamma}(g^{-1}\nu y)P_j(g,\nu y)d\nu
       &\le\prod_{a<j}C_a^{\rm loc}\quad(g\text{ near }j),\\
 \int_{U_{<j}}1_{w_p\nu g\text{ near }j}
       P_j(w_p\nu g,w_p\nu gx)^{-1}d\nu
       &\le L_\Gamma\prod_{a<j}\mathfrak m_a(p_a)^{-1}.
\end{align*}
The last estimate also holds with a higher-floor invariant test between zero and the near indicator in place of that indicator. If $g$ and $w_p^{-1}g$ are near at $j$, there exists a single $t\in G^{(j)}$ for which $tg$ has size $60n^2$ and $tw_p^{-1}g$ has size $99n^2$. Moreover, for $a<j$ the column $g^{-1}e_a^*$ has size at most $4j+3$.
\end{lemma}
\begin{proof}
At infinity impose on the free block $E\mathbb C^D$ at most $\rho$ prescribed rows and the vanishing of the negative coordinates of both $g^{-1}Ew$ and $y^{-1}Ew$. The kernel has dimension at least $D-\rho-2n>s_\ell+1$. On an orthonormal frame $O$ of $s_\ell+1$ columns there, the two moved vectors from $EOz$ each have norm $\|z\|$. The half-unit ball gives common close lifts with product area $\pi\|O^*u\|^2/4$ for coefficient $u$; both the reciprocal area and the area of the dual strip are at most $36/\|O^*u\|^2$. At finite places Lemma~\ref{lem:B-common-frame} gives the analogous frame of dimension at least $D_f-3\rho$ on the contributing support. We fix these frames before the next pivot. On near support the next orbit vector has size at most seven by the same column projection as for Equation~\eqref{eq:B-position-difference}. Allowing size eleven for frame changes, Lemmas~\ref{lem:B-common-moments} and~\ref{Bopen:lem:two-block} bound the moment and complementary norm-chart factors by $\Lambda^{99n(12+17)}\le\Lambda^{10000n}$. This gives the first bound. Inequality~\eqref{eq:B-preceding-depth} and its real counterpart give the second, since $2(d_a-s_f)+1<4900n$ and $1600n<4900n$.
For $j=0$ take $t$ from nearness. Otherwise choose size-one representatives $A=usg$, $B=vs'w_p^{-1}g$ with $u,v\in U_{<j}$ and $s,s'\in G^{(j)}$. Then $Z=AB^{-1}=u w_p s(s')^{-1}v^{-1}$ has size at most three and its minors of order $a+1$ have size at most $4(a+1)$. Its first $j$ columns are the dual columns of $u$ times $\operatorname{diag}(p_a)$ times an upper unitriangular matrix. For the first $a$ dual rows followed by row $i$, denoted $\mathcal R_{a,i}$, triangularity therefore gives
\begin{equation}\label{eq:B-flag-minors}
 \det Z_{\mathcal R_{a,i};[0,a]}=P_{a+1}(p)(ue_a^*)_i.
\end{equation}
The leading minor equals $P_{a+1}(p)$. Adaptation bounds both $p_a^{\pm1}$ and $ue_a^*$ by size $4j+1$. The triangular inverse in Equation~\eqref{eq:B-flag-block} costs size at most $j(4j+2)+1$, so $u^{\pm1}$ have size at most $20n^2$. Taking $t=s$ gives $tg=u^{-1}A$ and $tw_p^{-1}g=w_p^{-1}u^{-1}A$ within the claimed sizes. In addition
\begin{equation}\label{eq:B-head-dual}
 g^{-1}e_a^*=A^{-1}ue_a^*\qquad(a<j),
\end{equation}
has size at most $4j+3$. The argument also applies to $w_p^{-1}=w_{\bar p}$.

For the inverse-weight integral choose a size-one representative $g$ by simultaneous translation. An element of $U_{<j}$ right translates the integration variable; an element of $G^{(j)}$ commutes with $w_p$ and conjugates $U_{<j}$ with modulus one. At finite places the same-coset hypothesis gives a fixed common kernel of codimension at most $2\rho$ by Lemma~\ref{lem:B-common-frame}. For $\nu$ in the near support, apply Equation~\eqref{eq:B-head-dual} to $\nu g$ with head $\bar p$. Thus $\nu^{-1}e_a^*$ has size at most $4j+5$ and $c_a\nu^{-1}e_a^*$ has size at most $8j+6\le20n$ for $c_a=\bar p_a$. Write
\begin{equation}\label{eq:B-reverse-head}
 \nu=u_{j-1}\cdots u_0,\qquad u_a=n_a(\omega_a,\beta_a),
 \qquad v_a=u_0^{-1}\cdots u_{a-1}^{-1}.
\end{equation}
Reordering preserves product Haar since the conjugations act by residual unitaries and skew translations. The factors of index $>a$ fix $e_a^*$, while $v_a$ acts trivially on $V_a$ modulo $L_a$. Thus projection of $\nu^{-1}e_a^*$ onto $V_a$ gives
\begin{equation}\label{eq:B-head-section}
 u_a^{-1}e_a^*=e_a^*-\omega_a-(\beta_a+\bar\tau_0h(\omega_a,\omega_a))e_a.
\end{equation}
Pull back both lifts by $w_p\nu$. The flag becomes $L'_a=\nu^{-1}w_p^{-1}L_a$ and the product functional has coefficient $c_a v_a u_a^{-1}e_a^*$. Only the earlier factors determine $L'_a$. Impose its $a$ orthogonality rows on the common frame, still leaving $D_f-2\rho-a\ge s_f+m_f+5$ columns at finite places, and use equal lifts there. The free projection of the coefficient is $-E^*Jc_a\omega_a$, independent of $\beta_a$. Thus Lemma~\ref{lem:B-common-moments} applies conditionally on the earlier factors.
At fixed $\omega_a$ let $S_a$ be the skew fiber and $\beta_0\in S_a$. If $c_a(\beta_i-\beta_0)$ has size at most $h+2$, the image of $S_a^2$ under
$(\beta_1,\beta_2)\mapsto c_a(\tau_0\delta_0^{-1}(\beta_1-\beta_0)+\beta_2-\beta_0)$
has volume at most $\Lambda^{2h+6}$. Its Jacobian is $|c_a|_A$ by the skew coordinates above, with $\tau_0=1/2$ and $\delta_0=i/2$ at infinity. Hence
\begin{equation}\label{eq:B-skew-fibre}
 \vol(S_a)\le |c_a|_A^{-1/2}\Lambda^{h+3}.
\end{equation}
We take $h=20n$ and substitute $z=c_a\omega_a$. The Jacobian factor $|c_a|_A^{-d_a}$, the skew bound and the moments with at most $42n$ complementary coordinates cost
\[
 \mathfrak m_a(p_a)^{-1}\Lambda^{20n+3+141n(20n+1)}
 \le\mathfrak m_a(p_a)^{-1}\Lambda^{4000n^2}.
\]
We integrate from $a=j-1$ down to zero. Since $4000n^2j\le10^6n^3$ this proves the third estimate, also for every smaller nonnegative test.
\end{proof}

We compare the two head measures before integrating their squared kernels. For a dilation $u=p_a/q_a$ on a quotient at step $a$, the vector and skew coordinates have Haar factors $|u|_A^{d_a}$ and $|u|_A$, respectively. Thus the quotient modulus in the head change of variables is
\begin{equation}\label{Bopen:eq:head-Jacobian}
 J(p,q)=\prod_{a<j}|p_a/q_a|_A^{d_a+1},\qquad
 \int f(w_q^{-1}w_p y)d\dot y=J(p,q)\int f(y)d\dot y.
\end{equation}
With $D_p=\prod_{a<j}\mathfrak m_a(p_a)^{-2}$ and $h_j(p,q)=\prod_{a<j}|p_aq_a|_A^{d_a/2}$, the full product of the head factors is
\begin{equation}\label{Bopen:eq:head-cancellation}
 \begin{aligned}
 h_j(p,q)^2D_pJ(p,q)
 &=\prod_{a<j}|p_aq_a|_A^{d_a}|p_a|_A^{-2d_a-1}
                       |p_a/q_a|_A^{d_a+1}\\
 &=\prod_{a<j}|q_a|_A^{-1}=|P_j(q)|_A^{-1}.
 \end{aligned}
\end{equation}

We write $d\bar m_j=d\theta_{j-1}\cdots d\theta_0$. Since $G^{(a)}$ normalizes the earlier Eichler groups and preserves their vector and skew measures, the definition of $m_j$ gives
\begin{equation}\label{eq:B-lower-disintegration}
 \int H(g)dm_j(g)=\int\int_{U_{<j}}H(\nu g)d\nu\,d\bar m_j(g).
\end{equation}
The measure $m_j$ is quotient Haar on $G^{(j)}\backslash G$. Left multiplication by $w_p$ preserves this measure since $w_p$ centralizes $G^{(j)}$ and group Haar is left invariant. We use $P(g)=P_j(g,gx)$ at fixed $x$; it is invariant under simultaneous left translation by $U_{<j}G^{(j)}$, which preserves the flag and acts trivially on its successive isotropic lines.

\begin{lemma}\label{lem:B-crossed-heads}
Let $A_1,A_2$ be nonnegative functions on $U_{<j}G^{(j)}\backslash G$ with near support and with contributing pairs as in Lemma~\ref{Bopen:lem:depth}. Then
\begin{equation}\label{eq:B-crossed-heads}
 \left(\int A_1(g)A_2(w_p^{-1}g)dm_j(g)\right)^2
 \le D_p L_\Gamma^2\prod_{i=1}^2\int P(g)A_i(g)^2d\bar m_j(g).
\end{equation}
\end{lemma}
\begin{proof}
We put $P'=P(w_p^{-1}g)$. Cauchy--Schwarz with weight $P/P'$ bounds the square on the left by
\[
 \left(\int\frac{P(g)}{P'}A_1(g)^2 1_{w_p^{-1}g\text{ near }j}dm_j\right)
 \left(\int\frac{P'}{P(g)}A_2(w_p^{-1}g)^2 1_{g\text{ near }j}dm_j\right).
\]
In each factor a nonzero $A_i$ fixes a contributing pair at the base of the inverse integral. We retain this restriction on the base when integrating over $U_{<j}$, since $A_i$ is constant on that orbit. In the first integral we use Equation~\eqref{eq:B-lower-disintegration} and integrate $1_{w_p^{-1}\nu g\text{ near }j}/P(w_p^{-1}\nu g)$ over $\nu$. Lemma~\ref{Bopen:lem:depth} with head $\bar p$ bounds this by $L_\Gamma\prod_{a<j}\mathfrak m_a(p_a)^{-1}$. In the second integral we first substitute $g=w_p g'$ and apply the same argument with head $p$. Thus the product of the two inverse factors is $D_p L_\Gamma^2$.
\end{proof}

For $k=k^1,k^d$ we take
\begin{equation}\label{eq:B-pivot-functions}
 A_k(g)=\int|k_{j+1}(\sigma g,\sigma gx)|d\theta_j(\sigma),\quad
 B_k(g)=\left(\int|k_{j+1}(\sigma g,\sigma gx)|^2d\theta_j(\sigma)\right)^{1/2}.
\end{equation}
The absolute values are invariant under $U_{<j}$ in the two simultaneous arguments. Indeed the twist $d$ normalizes $U$ and commutes with $G^{(j)}$. For $\nu\in U_{<j}$ and $z\in G^{(j+1)}$, the conjugation by $z$ of $\sigma\nu\sigma^{-1}$ leaves all simple-root entries of that unipotent element unchanged, since $z$ fixes the vectors through $e_j$. The two stabilizer characters therefore contribute a unit scalar independent of the integration in $Q_{j+1}$. Right invariance of the pivot measure gives invariance of $A_k,B_k$ under $G^{(j)}$. A nonzero value requires a contributing pair in the stated kernel, so the support condition of Lemma~\ref{lem:B-crossed-heads} holds. Define
\begin{equation}\label{eq:B-majorant}
 \mathcal M_j(x)=\int A_{k^1}(g)A_{k^d}(w_p^{-1}g)dm_j(g),\qquad
 \mathcal W_\Gamma(x)=D_p L_\Gamma^3N_0^{k^1}(x)N_j^{k^d}(x).
\end{equation}

\begin{lemma}[Weighted squares and the first large depth]\label{Bopen:lem:weighted}
For $k=k^d$ or $k^1$,
\[
 \int_{B_\Gamma}N_j^k\,d\mu
 \le n\left(\prod_{a<\rho}C_a^{\rm loc}\right)\mathcal N(k).
\]
We set $\mathcal N=\mathcal N(k^1)$ and take $\mathcal W_\Gamma$ as in Equation~\eqref{eq:B-majorant}.
If $S\subset B_{\Gamma'}$, both heads are adapted to $\Gamma$, and $f^2\le e^2\mathcal W_\Gamma$ on $S$, then
\begin{equation}\label{Bopen:eq:two-frame}
 h_j(p,q)\int_S f\,d\mu
 \le e\mathcal N\left(\prod_{a<\rho}\mathfrak m_a(\mathsf M)\right)
 \mathfrak c^{D\rho}\Lambda^{1600000n^3+1}
 (\Lambda')^{25000n^2}.
\end{equation}
The majorant in Equation~\eqref{eq:B-majorant} satisfies $\mathcal M_j^2\le V^2\mathcal W_\Gamma$, where $V\ge1$ bounds a near pivot mass. If every contributing path of the first kernel on the crossed support has some $\Delta_a\ge\epsilon^{-1}$, $j\le a<\rho$, then $\mathcal M_j^2\le\epsilon^{s_\ell}V^2\mathcal W_\Gamma$.
\end{lemma}
\begin{proof}
At finite places apply the argument of Inequalities~\eqref{eq:B-preceding-depth} and~\eqref{eq:B-position-difference} to both kernels at $a\ge j$. At infinity take a size-one first representative. The same difference formula with $\mathsf M=1$ gives size nine, since $\mathsf M^{-1}(x-x_0)$ and $x_0^{-1}$ have size at most two and each multiplication costs at most one extra power. Project to $V_a$ and center at $u_0$ to bound the vector by size ten. The skew fibers then cost $\Lambda^{13}$ by Inequality~\eqref{eq:B-skew-fibre}. The input orbit vector has size at most seven by the same inverse-column projection. Thus Inequalities~\eqref{Bopen:eq:two-block} and~\eqref{eq:B-one-floor-Fourier} give the one-stage cost
$\mathfrak c^D\Lambda^{99n(10+7+12)+13}\le C_a^{\rm loc}$.
Both arguments preserve the cut, since $(\sigma g)^{-1}(\sigma\nu u\sigma^{-1})\sigma y=g^{-1}\nu uy$ with $\sigma\nu u\sigma^{-1}\in U_{<a+1}$. Lemmas~\ref{Bopen:lem:depth} and~\ref{lem:B-square-iteration} now give the integral estimate.

We choose a scale dominating $\Gamma,\Gamma'$ by taking the maximum real radius or the product of the finite scales. Its gauge is at most $\Lambda\Lambda'$. Equation~\eqref{Bopen:eq:head-Jacobian} gives $\mathcal N(k^d)=J(p,q)\mathcal N$. We apply Cauchy--Schwarz to $\sqrt{\mathcal W_\Gamma}$ and use the integral estimate at the enlarged scale to get
\[
 h_j\int_S f\,d\mu\le
 e h_j\sqrt{D_pJ(p,q)}L_\Gamma^{3/2} n(\Lambda\Lambda')^{4900n\rho}
 \mathfrak c^{D\rho}\left(\prod_{a<\rho}\mathfrak m_a(\mathsf M)\right)\mathcal N.
\]
By Equation~\eqref{Bopen:eq:head-cancellation}, $h_j\sqrt{D_pJ(p,q)}\le\Lambda$. Since $L_\Gamma^{3/2}=\Lambda^{1500000n^3}$ this proves Inequality~\eqref{Bopen:eq:two-frame}.

Finally $A_k^2\le V B_k^2$ and $\int P B_k^2d\bar m_j$ is the $a=j$ term of $N_j^k$. Hence Inequality~\eqref{eq:B-crossed-heads} gives
\begin{equation}\label{eq:B-majorant-basic}
 \mathcal M_j^2\le V^2D_pL_\Gamma^2 N_j^{k^1}N_j^{k^d}
 \le V^2\mathcal W_\Gamma.
\end{equation}

If every first-kernel path on the crossed support hits the depth, use the sum of absolute first-hit prefix integrals in place of $A_{k^1}$ there. This majorant has the same invariance since the depths depend only on the flag. Its weighted square integral is at most $\epsilon^{s_\ell}L_\Gamma N_j^{k^1}$ by Lemmas~\ref{lem:B-stopping} and~\ref{Bopen:lem:depth}, since $\sum_{a=j}^{\rho-1}\Lambda^{10000n(a-j+1)}\le L_\Gamma$. For the other kernel the bound remains $V N_j^{k^d}$. We apply Inequality~\eqref{eq:B-crossed-heads} and $V\le V^2$. For $j=\rho$ the support is empty by the hit condition.
\end{proof}

We retain both lower-head measures in the double-pivot integral. For the phase function $\omega$ we set
\[
 \begin{aligned}
 \mathcal A_j(x,g;\omega)&=\iint\omega(\sigma\tau^{-1})
 k^1_{j+1}(\sigma g,\sigma gx)
 \overline{k^d_{j+1}(\tau w_p^{-1}g,\tau w_p^{-1}gx)}
 d\theta_j(\tau)d\theta_j(\sigma),\\
 I_j(p,q;\omega)&=h_j(p,q)\iint\mathcal A_j(x,g;\omega)dm_j(g)d\mu(x),\\
 \mathcal F_j(x;\omega)&=\int|\mathcal A_j(x,g;\omega)|dm_j(g).
 \end{aligned}
\]
The triangle inequality gives $|I_j(p,q;\omega)|\le h_j(p,q)\int\mathcal F_j(x;\omega)d\mu(x)$, and $\mathcal F_j\le\mathcal M_j$ for $|\omega|\le1$. In particular the measures $m_j$ and $\mu$ already account for the lower unipotent integrations.

\begin{lemma}[Next-pivot and unequal-head frequencies]\label{Bopen:lem:frequencies}
If $\psi(\eta z)=\psi(\xi z)$ on the size-$200n^2$ box, then
\[
 \mathcal F_j(x;y\mapsto\psi(\eta h(e_j,ye_j)))^2
       \le(\mathfrak c/|\xi|_A)^D\mathcal W_\Gamma(x).
\]
For $j=i+1\le\rho$ and $\xi=\mathsf M^{-1}(p_i^{-1}-q_i^{-1})\in A^\times$ we have
\[
 \mathcal F_j(x;1)^2\le(\mathfrak c/|\xi|_A)^D\mathcal W_\Gamma(x).
\]
\end{lemma}
\begin{proof}
We put $o_j(\sigma)=\sigma^{-1}e_j$. We have $h(e_j,\sigma\tau^{-1}e_j)=h(o_j(\sigma),o_j(\tau))$. We apply the common multiplier from Lemma~\ref{Bopen:lem:depth} to both orbit vectors. It preserves the form and bounds their sizes by $60n^2+6$ and $99n^2+6$. The product has size at most $200n^2$, allowing the frequency $\xi$. At fixed $g$, apply Cauchy--Schwarz in $\sigma$ and Inequality~\eqref{Bopen:eq:two-block} to the transform of the $\tau$ coefficient. Since $99n(159n^2+24)\le10^6n^3$,
\[
 |\mathcal A_j|\le (\mathfrak c/|\xi|_A)^{D/2} L_\Gamma^{1/2}B_{k^1}(g)B_{k^d}(w_p^{-1}g).
\]
We integrate using Inequality~\eqref{eq:B-crossed-heads} and the $a=j$ weighted squares to obtain the first assertion.
For $j=i+1$ write $w_p=w_{p|i}w_i(p_i)$. On $(e_i,e_i^*)$ the diagonal of $d$ is $(p_i/q_i,\bar q_i/\bar p_i)$, so conjugation of $u=n_i(\omega,\beta)$ multiplies the vector by $\bar p_i/\bar q_i$. The character difference is $\mathsf M^{-1}(p_i/q_i-1)\sigma_0(u)=-\xi p_i\sigma_0(u)$. At the next pivot $o=\sigma^{-1}e_{i+1}$ this gives
\begin{equation}\label{eq:B-unequal-character}
 k_j^d(ug,ugx)=\int\psi(\xi p_i h(\omega,o))
                      k_{j+1}^d(\sigma g,\sigma gx)d\theta_j(\sigma).
\end{equation}
There is no phase involving $\beta$. The other lower simple-root entries give a unit scalar independent of the next pivot. In particular $|k_j^d|$ is invariant under simultaneous $U_{<i}$ but need not be invariant under $N_i$.

We set $R(g)=|k_j^1(g,gx)|$, $S(g)=|k_j^d(g,gx)|$ and write $P_a(g)=P_a(g,gx)$. At phase one the double-pivot integral factors, so $\mathcal F_j(x;1)=\int R(g)S(w_p^{-1}g)dm_j(g)$. We apply Cauchy--Schwarz with the unequal weights $P_i(g)$ and $P_j(w_p^{-1}g)$, obtaining
\begin{equation}\label{eq:B-unequal-CS}
 \mathcal F_j(x;1)^2\le A_1A_2,
 \quad\begin{aligned}
 A_1&=\int\frac{P_i(g)R(g)^2}{P_j(w_p^{-1}g)}1_{S(w_p^{-1}g)>0}dm_j(g),\\
 A_2&=\int\frac{P_j(g)S(g)^2}{P_i(w_pg)}1_{R(w_pg)>0}dm_j(g).
 \end{aligned}
\end{equation}
The second factor uses the substitution $g\mapsto w_pg$. In the first, $R,P_i$ are invariant under $U_{<j}$. Disintegrate by Equation~\eqref{eq:B-lower-disintegration}, bound the full inverse head by Lemma~\ref{Bopen:lem:depth} and take the $a=i$ term of $N_0^{k^1}$ to obtain
\begin{equation}\label{eq:B-unequal-A1}
 A_1\le L_\Gamma\prod_{a<j}\mathfrak m_a(p_a)^{-1}
       \int P_i(g)R(g)^2d\bar m_j(g)
 \le L_\Gamma\prod_{a<j}\mathfrak m_a(p_a)^{-1}N_0^{k^1}(x).
\end{equation}
For $A_2$ write $g=\nu ug_0$ with $\nu\in U_{<i}$, $u\in N_i$ and $g_0$ a size-one representative for $\bar m_j$. The numerator is independent of $\nu$. Conjugating $\nu$ by $w_i(p_i)$ preserves Haar, and the denominator now uses the length-$i$ head at $w_i(p_i)ug_0$. This position is near at $i$ because $w_i(p_i)u\in G^{(i)}$. At finite places, a pair contributing to $S(ug_0)$ with multiplier $z\in G^{(j)}$ gives the required pair at length $i$ with multiplier $zw_i(p_i)^{-1}\in G^{(i)}$ and unchanged twist $d$. Thus Lemma~\ref{Bopen:lem:depth} applies. We restrict to $\mathcal S(g_0)$ where $S(ug_0)>0$ and some $\nu$ has $R(w_p\nu ug_0)>0$. We obtain
\begin{equation}\label{eq:B-unequal-A2}
 A_2\le L_\Gamma\prod_{a<i}\mathfrak m_a(p_a)^{-1}
          \int P_j(g_0)\int_{\mathcal S(g_0)}|k_j^d(ug_0,ug_0x)|^2du\,d\bar m_j(g_0).
\end{equation}
For such $\nu,u$ Equation~\eqref{eq:B-head-dual} with head $\bar p$ bounds $(\nu ug_0)^{-1}e_i^*$ by size $4j+3$. Project $g_0(\nu ug_0)^{-1}e_i^*$ to $V_i$ to obtain $u^{-1}e_i^*$, since $\nu^{-1}e_i^*-e_i^*\in L_i$. Thus $\bar p_i u^{-1}e_i^*$ has size at most $8j+6\le20n$. Its vector coordinate $v=-\bar p_i\omega$ changes the phase to $\psi(-\xi h(v,o))$ with Jacobian factor $|p_i|_A^{-d_i}$. We use Inequality~\eqref{eq:B-skew-fibre} and Inequality~\eqref{Bopen:eq:two-block} on size-seven input to obtain
\begin{equation}\label{eq:B-unequal-section}
 \int_{\mathcal S(g_0)}|k_j^d(ug_0,ug_0x)|^2du
 \le (\mathfrak c/|\xi|_A)^D\mathfrak m_i(p_i)^{-1}L_\Gamma
      \int|k_{j+1}^d(\sigma g_0,\sigma g_0x)|^2d\theta_j(\sigma).
\end{equation}
Indeed $99n(20n+19)+20n+3\le10^6n^3$. Integration against $P_j(g_0)d\bar m_j(g_0)$ gives the index-$j$ summand of $N_j^{k^d}$. Multiplying Inequalities~\eqref{eq:B-unequal-A1}--\eqref{eq:B-unequal-section} gives the second bound with the same factor $D_pL_\Gamma^3$.
\end{proof}

On the crossed support $g,w_p^{-1}g$ and $y,w_q^{-1}y$ are near. By Equation~\eqref{eq:B-head-dual} the inverse dual columns of $g,y$ before $j$ have size at most $4j+3$. A common higher translation of $g,y$ preserves these columns and $x=g^{-1}y$. Thus on each first-kernel path take representatives $A=ug,B=vy$ in the support box, in the same principal coset at finite places.

At infinity $\pi\Delta_a$ equals the infimum of the sum of squared lift lengths at product one, by complex scaling. If $T_0\ge L^{11n}$ and $\Delta_a<T_0^2/\pi$ for $j\le a<\rho$, take these lifts of lengths below $T_0$ and use $e_a^*$ for $a<j$. Lemma~\ref{lem:B-flag-reconstruct} bounds the entries of $x$ by $T_0^{20n}$.

At finite places, if $\Delta_a<\epsilon^{-2}$ for $j\le a<\rho$, take the corresponding integral generators $c_a$. For $\beta=\alpha^{10n}\prod_{j\le a<\rho}c_a\bar c_a$ the same lemma applies. Indeed divide the two lifts by $c_a$ for $a\ge j$ and use $e_a^*$ otherwise, since adaptation bounds $M^{-1}$ by size one when $j>0$. Hence $\beta^{99n}\in J_x$ and $N_x\le\Lambda^{990n^2}\epsilon^{-396n^2}$.

Use dyadic shells $H/2<\max(1,\max|x_{ij}|)\le H$ at infinity and $H/2<N_x\le H$ at finite places. The real shell fits a box of radius $LH$ and the finite shell at most $2H^{9n}$ boxes by Equation~\eqref{eq:B-position-cover}. All gauges are at most $\Lambda H^2$. For $H>\Lambda^{2400n^2}$ put $\epsilon=H^{-1/(800n^2)}$. Every path then hits depth $\epsilon^{-2}$ after the head. Otherwise the finite bound above contradicts $N_x>H/2$, and the real bound with $T_0=\sqrt\pi/\epsilon\ge L^{11n}$ contradicts $\max|x_{ij}|>H/2$.
For a common shell gauge $\Lambda\ge2$, $0<a\le1$ and $H=2^i$ ($i\ge0$), set
\[
 g_H(a)=\begin{cases}a&H\le\Lambda^{2400n^2},\\
 \min(a,H^{-1/(800n^2)})&H>\Lambda^{2400n^2}.
 \end{cases}
\]
With $A_0=9\cdot10^7n^4$ and $s\ge A_0$, the small shells satisfy
\[
 H^{1+10^5n^2}g_H(a)^{A_0}\le\Lambda^{2400n^2(1+10^5n^2)}\le\Lambda^{9\cdot10^8n^4},
\]
whereas on the large shells the same product is at most $H^{1-12500n^2}\le1$. Since $g_H(a)^{s-A_0}\le a^{s-A_0}$ and $\sum_{i\ge0}2^{-i}=2$, we have
\begin{equation}\label{eq:B-dyadic-sum}
 \sum_{H=2^i,\ i\ge0}H^{10^5n^2}g_H(a)^s
 \le2\Lambda^{9\cdot10^8n^4}a^{s-A_0}.
\end{equation}

Take the real cutoff radius $R_b=b^{6n+2}\le b^{7n}$, common adapted radius $L_0\ge R_b$ and gauge $\Lambda_0=L_0^2$. The near pivot mass is at most $V_b=(\pi R_b^{24})^kR_b^{9999n}$ by disintegration in a positive block on the cutoff box. Let $0\le f\le\mathcal M_j$ and suppose $f\le V_b t^{-s_\ell}\sqrt{\mathcal W_\Gamma}$ for $t\ge1$. On each shell Lemma~\ref{Bopen:lem:weighted} allows the smaller factor $g_H(t^{-1})^{s_\ell}$. Write $T_F=\int FF^*d\dot y_B$. Since $0\le T_F\le I$ on the coefficient space,
$\mathcal N=\lambda_G^2\tr(T_F^2)\le\lambda_G^2d_I$,
where $d_I$ here denotes the local dimension. Use Inequalities~\eqref{Bopen:eq:two-frame} and~\eqref{eq:B-dyadic-sum} with $\Lambda'\le\Lambda_0 H^2$. The factor $\mathfrak c^{D\rho}\pi^k/\lambda_G$ is at most $\Theta$. The gauge exponent is at most $9\cdot10^8n^4+1600000n^3+25000n^2+2+9999n\le10^9n^4$ for large $n$. Thus
\begin{equation}\label{Bopen:eq:real-shell}
 d_I C_F h_j\int f\,d\mu
 \le\Theta L_0^{2\cdot10^9n^4}R_b^{24k}t^{10^8n^4-s_\ell},
 \qquad C_F=\lambda_G^{-3}d_I^{-2}.
\end{equation}
The estimate at $t=1$ gives absolute convergence.

In the following bounds $f$ denotes the absolute pivot integral $\mathcal F_j$. For either frequency gain we use $t=\max(1,R_b^{24}|\xi|)$. When $t>1$, the Fourier factor is
\[
 (\pi/|\xi|)^{k-5}=(\pi R_b^{24})^{k-5}t^{-(k-5)}
       \le(\pi R_b^{24})^kt^{-s_\ell}.
\]
When $t=1$ we use the trivial near-pivot mass bound instead. For $K_*=k-n^7$, we define the real head weight by
\[
 w_j(p)=\prod_{a=1}^j
 1_{|P_a(p)|\le b^{60n^2}}\max(1,|P_a(p)|^{-1})^{n^6}.
\]
The leading-minor calculation on the boxed frames excludes prefixes outside this support. On the remaining support the adapted gauge satisfies $L_0^{n^6}\le R_b^{n^6}w_j(p)w_j(q)$. For sufficiently large $x$, $2\cdot10^9n^4\le n^6$ and $10^8n^4+3n+12\le n^7$. Consequently $s_\ell-10^8n^4\ge K_*+6$ and
\[
 \begin{aligned}
 R_b^{24k}t^{10^8n^4-s_\ell}
 &\le R_b^{24(k-K_*)}|\xi|^{-K_*}\min(1,|\xi|^{-1})^6,\\
 R_b^{n^6+24(k-K_*)}&\le b^{7n(n^6+24n^7)}\le b^{2000n^9}.
 \end{aligned}
\]
The triangle inequality for $I_j$ and Inequality~\eqref{Bopen:eq:real-shell} then give
\begin{equation}\label{Bopen:eq:real-frequency}
 |C_F I_j(p,q;\omega)|\le
 \Theta b^{2000n^9}w_j(p)w_j(q)
 |\xi|^{-K_*}\min(1,|\xi|^{-1})^6.
\end{equation}

At finite places $\ell_U\mathcal N_Z\le R_Z$ by Inequality~\eqref{Bopen:eq:finite-square}. Suppose $0\le f\le\mathcal M_j$ and $f^2\le e^{2s_f}\mathcal W_\Gamma$ when $e<1$. The near pivot mass is at most $2^{1287n}$ by the integral norm chart. For $a_e=\min(1,e)$ the same argument gives
\[
 h_j\int_{\mathrm{shell}\ H}f\,d\mu
 \le R_Z\Lambda^{2\cdot10^6n^3}H^{10^5n^2}g_H(a_e)^{s_f},
\]
since $9n+50000n^2\le10^5n^2$ absorbs the cover and enlarged gauge. For $0\le r_0\le s_f-A_0$ summing by Inequality~\eqref{eq:B-dyadic-sum} yields
\begin{equation}\label{Bopen:eq:finite-shell}
 h_j\int f\,d\mu\le\min(1,e)^{r_0}R_Z\Lambda^{10^9n^4}.
\end{equation}

For $K_0\ge10^{10}n^4$ and $t+10^{10}n^4\le k$ we set
\[
 H_{T,K_0}(j,p)=\prod_{a=1}^j
                  1_{P_a(p)\in R_T}|P_a(p)|_T^{-K_0/2}.
\]
Wherever the majorant is nonzero, the prefixes are integral by the leading-minor calculation. We put $\beta=\prod_{a=1}^jP_a(p)$, $\gamma=\prod_{a=1}^jP_a(q)$ and $\alpha=M\overline{\beta\gamma}\beta\gamma$. The scale $\alpha$ is integral and self-conjugate. It adapts both heads, $M^{-1}$ and their inverse differences. For $4E\le K_0$ we have
\[
 \begin{aligned}
 \Lambda^E&=(2/|M|_T)^E|\beta\gamma|_T^{-2E}\\
 &\le(2/|M|_T)^{K_0}|\beta\gamma|_T^{-K_0/2}\\
 &=(2/|M|_T)^{K_0}H_{T,K_0}(j,p)H_{T,K_0}(j,q).
 \end{aligned}
\]

To use the free frequency $\xi$ on the specified box, we take $\eta$ componentwise by
\[
 \eta_w=\begin{cases}
 \xi_w&\xi_w\notin\alpha^{200n^2}R_w,\\
 \alpha^{200n^2}&\xi_w\in\alpha^{200n^2}R_w.
 \end{cases}
\]
Then $(\xi-\eta)\alpha^{-200n^2}R_T\subseteq R_T$, so the two characters agree on that box in the chosen dual normalization. We write $g_T(\xi)=|\xi|_T^{-1}$ and $d_T(\xi)=\prod_{w\in T}\max(1,|\xi_w|_w)$. For $\xi$ with a zero component the bound with $g_T(\xi)=+\infty$ is vacuous; otherwise all factors are finite. With $w=\alpha^{200n^2}/\eta$ we have $w,\xi w,\xi/\eta\in R_T$. The inclusion $wR_T\subseteq R_T\cap\xi^{-1}R_T$ gives $|w|_T\le d_T(\xi)^{-1}$ by the local ideal-volume formula. Moreover $g_T(\eta)\le g_T(\xi)$ and $g_T(\eta)=|w|_T|\alpha|_T^{-200n^2}$. It follows that
\[
 \begin{aligned}
 \min(1,\sqrt{g_T(\eta)})^{t+12}
 &\le g_T(\xi)^{t/2}g_T(\eta)^6\\
 &\le g_T(\xi)^{t/2}d_T(\xi)^{-6}\Lambda^{1200n^2}.
 \end{aligned}
\]
For the unequal-head frequency we use $\eta=\xi$ and $w=\alpha^{200n^2}$. The adapted scale gives $\xi w\in R_T$, hence $d_T(\xi)\le|\alpha|_T^{-200n^2}$. The same bound follows from $\min(1,\sqrt{g_T(\xi)})^{12}\le1\le d_T(\xi)^{-6}\Lambda^{1200n^2}$.

In Inequality~\eqref{Bopen:eq:finite-shell} the Fourier gain from Lemma~\ref{Bopen:lem:frequencies} has exponent $D_f$ instead of $s_f$. Since $D_f-s_f=6\rho+10>0$, when $g_T(\eta)<1$ it is at most $g_T(\eta)^{s_f}$, and we may take $e=\sqrt{g_T(\eta)}$. For $g_T(\eta)\ge1$ we use the bound without a frequency gain. Taking $r_0=t+12$ and using $4(10^9n^4+1200n^2)\le K_0$, we obtain for either frequency
\begin{equation}\label{Bopen:eq:finite-frequency}
 \frac{|I_j(p,q;\omega)|}{R_Z}
 \le g_T(\xi)^{t/2}d_T(\xi)^{-6}(2/|M|_T)^{K_0}
                 H_{T,K_0}(j,p)H_{T,K_0}(j,q).
\end{equation}

\subsection{Descent and terminal Gram kernels}\label{Bopen:sec:descent}

For $j\le\rho$ define
\[
 J_{T,j}=I_j/R_Z,\qquad J_{\tau,j}=C_F I_j,
 \qquad J_{T,n}(p,q)=D_{p|\rho,q|\rho}(p_\rho)/R_Z.
\]
At a real place let $\sigma_c$ act on a fixed positive vector
and the negative vector by
$\left(\begin{smallmatrix}-\bar c&\sqrt{|c|^2-1}\\
\sqrt{|c|^2-1}&-c\end{smallmatrix}\right)$ for $|c|\ge1$. Put
\[
 \Xi(p)=\frac{\sqrt{c_G}}{d_{I,\tau}}
 (|p_\rho|^2-1)_+^{(k-1)/2}\prod_{a<\rho}|p_a|^{d_a}
 \mathcal J_F(w_{p|\rho}\sigma_{p_\rho}),\quad
 J_{\tau,n}(p,q)=\langle\Xi(p),\Xi(q)\rangle,
\]
where $\mathcal J_F(\gamma)=\int F(y)\otimes F(\gamma^{-1}y)^*dy_B$
and $\Xi=0$ for $|p_\rho|\le1$.

\begin{lemma}[Common-entry descent]\label{Bopen:lem:descent}
For $0\le j\le\rho$ the function obtained by appending the same
entry $c$ to both heads is integrable and
\[
 \begin{split}
 \int\psi(\xi c)J_{\tau,j+1}(p[c],q[c])dc
    &=C_F I_j(p,q;\omega_\xi),\\
 \int\psi_T(\xi c)J_{T,j+1}(p[c],q[c])dc
    &=I_j(p,q;\omega_\xi)/R_Z,
 \quad\omega_\xi(y)=\psi(\xi h(e_j,ye_j)).
 \end{split}
\]
This includes zero frequency. The terminal kernels are continuous
at the sampled heads and positive semidefinite on common last
entries; their values are exactly the real matrix $R$ and the
finite density $D_{pq}(t)/R_Z$ in the packing calculation.
\end{lemma}
\begin{proof}
For $j<\rho$ use the null chart with
$t=c$, $w=-c\omega$ and
$s=-\beta+(\tau_0-\bar\tau_0)h(\omega,\omega)$.
Its inverse orbit vector is
$c(e_j^*-\omega-(\beta+\bar\tau_0h(\omega,\omega))e_j)$.
The last change is a translation of the skew coordinate (at
infinity $\tau_0=1/2$), and the vector Jacobian is $|c|_A^{d_j}$.
Thus $d\theta_j$ is the image of $|c|_A^{d_j}dc\,du$ under
$(c,u)\mapsto w_j(c)^{-1}u$.
In the double pivot substitute $\tau=w_j(c)^{-1}u\sigma$.
The $u$-characters cancel in the two correlations, and the new
head factor is exactly $|c|_A^{d_j}$. This proves the lower
descent. All changes of order are justified by the integrable
majorants already proved.

At the real last floor polar integration in $k$ positive
coordinates gives
$a(c)=2\pi^k(|c|^2-1)_+^{k-1}/(k-1)!$; the factor two is due to
the norm coordinate $h(y,y)/2$. Remaining $U(k)$ Haar is
probability measure. Every middle element with last Gram entry
$c$ is $h_1\sigma_ch_2$ with $h_1,h_2\in U(k)$, whose unitary
actions commute with the lower Weyl product. We expand the two
orbital integrals and substitute $y_1=g\sigma y$, $y_2=y_1x$.
If $N_p(c)$ is the scalar multiplying $\mathcal J_F$ in $\Xi$,
the constants match because
\[
 N_p(c)N_q(c)=C_Fh_\rho(p,q)a(c)\lambda_G^2,
 \qquad c_G=2\pi^k/(\lambda_G(k-1)!).
\]
This proves real descent and its literal Gram identity. Uniform
compact support near a nonzero head and dominated convergence
give continuity; the vanishing density extends across $|c|=1$.

At the finite last floor expand $O_p(l),O_q(l)$ and make the same
substitutions, then set $l=h\tau(g\sigma)^{-1}$. The result is the
last-quadric integral of $\Phi_{pq}$. Its disintegration in the
fixed graded coordinates is exactly
$|\varpi_N|_T^{-1}dt\,d\mu_{\alpha(t)}$, so the terminal value is
$D_{pq}(t)$, including the zero norm fiber. The orbital functions
are uniformly locally constant on compact support in a small
neighborhood of a lower head. We choose a compact locally constant
ambient extension of the fiber test there. A sufficiently small
change of $t$ lies in its translation stabilizer, leaving a fixed
test against $\mu_{\alpha(t')}$. Lemma \ref{Bopen:lem:fibers}
gives continuity even when $t\bar t=N^2$. Its quadratic forms
are integrals of Gram quadratic forms, hence nonnegative.
Finally the real scalar at $p_a=r_{\tau a}\tau(p_a^{\rm rat})$,
$p_\rho=\tau(t)/N$, is precisely the previously defined $r_p$;
the finite affine map is precisely $j_{\varpi_N,t}$.
\end{proof}

\begin{lemma}[Real initial floor]\label{Bopen:lem:real-bottom}
For each infinite place, $0\le J_{\tau,0}\le(1+b^{-10})/\mathfrak d_\tau$.
\end{lemma}
\begin{proof}
At the empty head, the three floor Haar factors give exactly
\[
 C_FI_0=d_{I,\tau}^{-2}\int_G|Q_F(x)|^2dy_B,
 \qquad Q_F(x)=\int_{U\backslash G}\langle F(y),F(yx)\rangle d\dot y_B.
\]
Each quotient contributes $\lambda_G$, and group Haar contributes
the third; this explains $C_F=\lambda_G^{-3}d_{I,\tau}^{-2}$.
For the full vector, Schur orthogonality gives
$\int|Q_W|^2dy_B\le d_{I,\tau}^2/\mathfrak d_\tau$.
The fixed real coefficient majorant underlying the cutoff gives
\[
 \|W-F\|_2\le b^{-r^3f}\sqrt{d_{I,\tau}},\qquad
 |Q_W-Q_F|\le2d_{I,\tau}b^{-r^3f}.
\]
Indeed Lemma~\ref{b-new:majorant} gives $\|w\|_\infty\int w\le d_{I,\tau}b^{25r^2}$ locally and $\ell\ge b$ on the discarded support. The coefficient lower bound on a ball of radius $b^{-4}$, Schur orthogonality and Euclidean packing give
$\mathfrak d_\tau\operatorname{vol}\{\|x\|\le T\}\le b^{20r^2}T^{4r^2}$.
Thus the squared error integrated up to $\|x\|\le b^{700nr}$ is at most $b^{-24}d_{I,\tau}^2/\mathfrak d_\tau$.

We put $T_0=\sqrt\pi\,b^{6r}$. The entry box of radius $T_0^{20n}$ lies inside this norm ball. Its normalized mass is at most $(1+b^{-12})^2/\mathfrak d_\tau$ by Minkowski. On the complement the depth in Lemma~\ref{lem:B-flag-reconstruct} is at least $T_0^2/\pi=b^{12r}$, so Lemma~\ref{Bopen:lem:weighted} gives the extra factor $b^{-6rs_\ell}$ after square roots. We apply Inequality~\eqref{Bopen:eq:real-shell} to the restricted majorant with $t=b^{6r}$ and $L_0=R_b$. The normalized tail is at most
\[
 \Theta R_b^{2\cdot10^9n^4+24k}
       b^{6r(10^8n^4-s_\ell)}\le b^{-12}/\mathfrak d_\tau.
\]
Indeed $\mathfrak d_\tau\Theta\le b^{4r^2}$ by the degree product
and compact-group volume formulas, and the required exponent is
\[
 4r^2+7n(2\cdot10^9n^4+24k)+6r\,10^8n^4+12\le6rs_\ell.
\]
With $r=k+2n-1$, $s_\ell=k-3n-6$, the leading difference is
$2k^2$ and the other terms are $O(kn^4+n^5)$; the fixed scale
range makes it positive. Adding both regions gives the claim.
\end{proof}

Tensor the local kernels. Their empty value obeys
\begin{equation}\label{Bopen:eq:bottom}
 |J_0|\le B_*:=\mathfrak d^{-1}b^{-95ks/16}c_{\rm bot}(s),
 \qquad
 c_{\rm bot}(0)=(1+b^{-6})(1+b^{-10})^f,
 \quad c_{\rm bot}(s)=b^{ks/32}\ (s>0).
\end{equation}
The finite factor is Equation~\eqref{Bopen:eq:finite-bottom}; for $s>0$
the displayed $b^{ks/32}$ absorbs both near-unit products.
The terminal tensor Gram kernel is positive semidefinite on common
last entries. Integrating identical suffixes proves nonnegativity
of all lower common-suffix sums. Continuity at the terminal heads
and Fatou's lemma provide their lower semicontinuous representatives
at every sampled rational head. These are the representatives used
in the next step; no pointwise conclusion is inferred from a
mere almost-everywhere disintegration.

\subsection{The global height sum and one-sided Poisson recurrence}\label{Bopen:sec:poisson}

Let $E_T$ consist of the elements of $E$ integral off $T$. For
$y\in E$ put $\mathfrak b_y=\{a\in\mathcal O_E:ay\in\mathcal O_E\}$
and $H_E(y)=\operatorname{Nm}(\mathfrak b_y)
\prod_\tau\max(1,|\tau(y)|)^2$. Then
\begin{equation}\label{Bopen:eq:height}
 \sum_{y\in E}H_E(y)^{-3}\le(64\cdot38\cdot4)^f.
\end{equation}
To see this, each denominator ideal $\mathfrak b$ has
$\operatorname{Nm}\mathfrak b$ cosets in
$\mathfrak b^{-1}/\mathcal O_E$. In one such coset, two elements
in the same product of half-unit squares have an integral difference
with all complex absolute values below one. Since its norm is an integer, the difference vanishes. At most $25t^2$ square corners lie in a
complex disk of radius $t\ge1$, and
$6\int_1^\infty25t^2t^{-7}dt<38$.
Comparing a point to its corner costs $64$ in each coordinate.
Sum the cosets and then
$\sum_{\mathfrak b}(\operatorname{Nm}\mathfrak b)^{-2}
\le\zeta(2)^{2f}\le4^f$ to prove Inequality~\eqref{Bopen:eq:height}.

Put $d_j(u)=u^j\min(1,u)^6$. For $y\in E_T$,
$d_T(y)=\operatorname{Nm}\mathfrak b_y$ and the product formula
gives $g_T(y)\le\prod_\tau|\tau(y)|^2$.
If $|c_\tau|^{-1}\le|x_\tau|\le B_0$, then
\begin{equation}\label{Bopen:eq:damped}
 \sum_{y\ne0\in E_T}\frac{g_T(y)^{j/2}}{d_T(y)^3}
      \prod_\tau d_j(|c_\tau\tau(y)|^{-1})
 \le(bB_0^2)^{3f}\prod_\tau|x_\tau|^j.
\end{equation}
Indeed each archimedean factor, after multiplication by
$|\tau(y)|^j$, is at most
$|x_\tau|^j B_0^6\max(1,|\tau(y)|)^{-6}$;
Inequality~\eqref{Bopen:eq:height} proves the assertion.

\begin{lemma}[One-sided Poisson summation]\label{Bopen:lem:Poisson}
For positive $r_\tau$ set
$a_r(y)=((r_\tau\tau(y))_\tau,y_T)$ and
$c_r=V_E\prod_\tau r_\tau^{-2}$. Use the character
\[
 \chi(\xi z)=\prod_\tau
   \exp(\xi_\tau z_\tau-\overline{\xi_\tau z_\tau})
                 \psi_T(\xi_Tz_T),\qquad
 \xi_r(y)=((2\pi i\tau(y)/(r_\tau\tau(\Delta_E)))_\tau,y_T).
\]
If $F\ge0$ is integrable, lower semicontinuous at the sampled
points $a_r(y)$ of a finite set $Y\subset E_T$, and
$\sum_{y\ne0}|\widehat F(\xi_r(y))|\le L_0$, then
\[
 \sum_{y\in Y}F(a_r(y))\le c_r(\int F+L_0).
\]
\end{lemma}
\begin{proof}
On $\mathbb A_E$ extend $F$ by the integral box off $T$ and
replace the infinite coordinate $z_\tau$ by $r_\tau z_\tau$.
Its integral is $c_r\int F$. The trace-dual lattice, or equivalently
the codifferent condition, makes its Fourier coefficient at
$y/\Delta_E$ equal to $c_r\widehat F(\xi_r(y))$ for $y\in E_T$
and zero otherwise. Periodization is a nonnegative $L^1$ function
on the compact additive adelic quotient, by Tonelli. Its absolutely
convergent Fourier series is a continuous function $P_0$, equal to
the periodization almost everywhere. The finite sampled partial
sum is lower semicontinuous at zero and bounded above by the
periodization. If its value exceeded $P_0(0)$, the same strict
inequality would hold on a neighborhood of positive measure,
contradicting the almost-everywhere equality. Evaluating the
absolutely convergent series at zero proves the lemma.
\end{proof}

Set $\mathcal V_*=\Theta$, $K_*=k-n^7$,
$X_\tau=|t_\tau|^{2\rho+1}/(MN)$, and
\[
 \mathcal D_*=\prod_\tau\mathcal V_*X_\tau^{K_*},\qquad
 \beta(\xi)=b^{2001n^9f}\frac{g_T(\xi_T)^{K_*/2}}{d_T(\xi_T)^3}
                  \prod_\tau\mathcal V_*d_{K_*}(|\xi_\tau|^{-1}).
\]
For a head $p$ of length $i$ define
\[
 \Lambda_i(p)=\prod_{a=1}^i\left[
 1_{P_a(p)_T\in R_T}g_T(P_a(p)_T)^{n^6/2}
 \prod_\tau1_{|P_a(p)_\tau|\le b^{60n^2}}
               \max(1,|P_a(p)_\tau|^{-1})^{n^6}\right].
\]
Take $K_0=n^6$ and $t=K_*$ in
Inequality~\eqref{Bopen:eq:finite-frequency}; the rank conditions hold
eventually and $(2/|M|_T)^{n^6}\le b^{n^9f}$.
Combining it with Inequality~\eqref{Bopen:eq:real-frequency}, and weakening
$d_T^{-6}$ to $d_T^{-3}$, proves for the product kernels:
\begin{enumerate}
 \item The common-entry integral is $J_i(p,q)$; the Fourier bound
 is $\beta(\xi)\Lambda_i(p)\Lambda_i(q)$.
 \item The terminal common-entry kernel is continuous and positive
 semidefinite, with the lower semicontinuous common-suffix
 representatives described above.
 \item The empty value is bounded by Inequality~\eqref{Bopen:eq:bottom}.
 \item At unequal last entries $i<\rho$, the kernel $J_{i+1}(p,q)$
 is bounded by $\beta(\xi)\Lambda_{i+1}(p)\Lambda_{i+1}(q)$, with
 $\xi_\tau=p_{i,\tau}^{-1}-q_{i,\tau}^{-1}$ and
 $\xi_T=M^{-1}(p_{i,T}^{-1}-q_{i,T}^{-1})$.
\end{enumerate}
The fourth assertion is essential: descent alone does not control
the unequal heads arising in Poisson summation.

Let $\mathcal A\subset E^\times$ be a finite alphabet of elements
which are units off $T$, and let $\widetilde p$ denote the scaled
rational head with entries $((r_{\tau a}\tau(p_a))_\tau,p_{a,T})$.
For any constants $c_\tau$ with
$|c_\tau|^{-1}\le|t_\tau|/M$, one has
$r_{\tau i}|c_\tau|^{-1}\le X_\tau\le b^{23(2\rho+1)}$.
Equation~\eqref{Bopen:eq:damped} gives the uniform frequency budget
\begin{equation}\label{Bopen:eq:frequency-budget}
 \sum_{y\ne0\in E_T}
 \beta(((c_\tau\tau(y)/r_{\tau i})_\tau,y_T))
 \le\epsilon_*:=b^{2002n^9f}\mathcal D_*.
\end{equation}
To bound the head weights, a nonzero prefix is integral everywhere
and has every conjugate at most $R_0=b^{120n^2}$, since
$(\prod_{a<j}r_{\tau a})^{-1}\le N^j\le b^{60n^2}$.
The product formula bounds each prefix weight by $R_0^{fn^6}$.
The half-unit-square argument gives at most $(4R_0+3)^{2f}$
choices per prefix. Prefix products determine the head, so
\[
 S_i:=\sum_{p\in\mathcal A^i}\Lambda_i(\widetilde p)
 \le b^{130n^9f},\qquad
 \mathcal C_i\ge b^{-100n^2f},\qquad
 S_i^2\le b^{400n^9f}\mathcal C_i.
\]

Set $F_i(x)=\sum_{p,q\in\mathcal A^i}
J_{i+1}(\widetilde p[x],\widetilde q[x])$,
$D_{i+1}=\sum_{t\in\mathcal A}F_i(a_{r_i}(t))$, and $D_0=J_0$.
Terminal positivity and common-suffix integration imply $F_i\ge0$.
The Poisson lemma and Inequality~\eqref{Bopen:eq:frequency-budget}, with
$c_\tau=2\pi i/\tau(\Delta_E)$, give
\[
 D_{i+1}\le C_i\left(\sum_{p,q\in\mathcal A^i}
                  J_i(\widetilde p,\widetilde q)+\epsilon_*S_i^2\right).
\]
The equal-last-entry portion is $D_i$. For distinct last entries
$t,u$, put $y=M^{-1}(t^{-1}-u^{-1})\in E_T\setminus\{0\}$.
The frequency is
$((M\tau(y)/r_{\tau,i-1})_\tau,y_T)$; it meets
Inequality~\eqref{Bopen:eq:frequency-budget} since $|t_\tau|\ge1$.
The singleton bound and the fourth kernel assertion bound all
unequal heads by $\epsilon_*S_i^2$. Thus
\[
 D_{i+1}\le C_i(D_i+2\epsilon_*S_i^2),\qquad
 \frac{D_{i+1}}{\mathcal C_{i+1}}
 \le\frac{D_i}{\mathcal C_i}+2b^{400n^9f}\epsilon_*.
\]
Iterating, using $2n\le b^{n^9f}$, and restricting the nonnegative
last-coordinate sum to any $\mathcal T\subset\mathcal A$, gives
\begin{equation}\label{Bopen:eq:global-sum}
 \sum_{t\in\mathcal T}\sum_{p,q\in\mathcal A^\rho}
 J_n(\widetilde p[a_{r_\rho}(t)],\widetilde q[a_{r_\rho}(t)])
 \le\mathcal C_n(B_*+b^{2403n^9f}\mathcal D_*).
\end{equation}

\subsection{Exact measure cancellation and the energy bound}

Let $n_X=|\mathcal C_X|$ and
\[
 \widetilde c_S=s_Ru_Un_Xc_S,\qquad
 w=\mathcal C_n/R_*^2,\qquad
 \Lambda=\prod_{\tau\in\Phi}\prod_{a=0}^{\rho}
                      r_{\tau a}^{k+2(\rho-a)}.
\]
By Equation~\eqref{b-new:nu} and $r_{\tau\rho}=N^{-1}$,
\begin{equation}\label{Bopen:eq:covolume}
 \nu=u_UN^{-kf}V_E^{-\rho(k+\rho)}
                    \mathfrak d_E^{\rho/4}\Lambda^{-1}.
\end{equation}
Now $w=V_E^n(d_I/\Lambda)^2/c_G^f$. Substitute $c_S,c_G$ and cancel $u_U^2\Lambda^{-2}$. Since $\sum_{l=k+1}^r l=(2\rho+1)(k+\rho+1)$, this gives
\[
 \frac{\widetilde c_Sw}{\nu^2}
 =h_X n_X d_I^2 N^{kf}
 \prod_{l=k+1}^r\left(\frac{(2\pi)^l}{w_E^{l-1/2}(l-1)!}\right)^f .
\]
Use $n_X=h_X(N^k-1)^f\mu_k$, $D_{\rm mom}\mathfrak d=n_X^2d_I^2/\mu_r$ and Equation~\eqref{A5:eq:mass-rank-ratio} to obtain
\begin{equation}\label{Bopen:eq:constant-main}
 \frac{\widetilde c_Sw}{D_{\rm mom}\nu^2\mathfrak d}
  =(1-N^{-k})^{-f}\prod_{l=k+1}^rL_F(l,\chi_{E/F}^l)
  \le1+b^{-9}.
\end{equation}
Indeed the absolute logarithm is at most
$2fN^{-k}+4fm2^{-k}=o(b^{-9})$, by the Euler products.

For the decaying term put $\sigma=\sqrt{w_E}$,
$x_0=(M\sigma^2/(2\pi))^{2\rho+1}/(MN)$, and
$D'=\rho(2k+2\rho+1)$. Then $u_U=M^{fD'}$ and
$\prod_\tau X_\tau=x_0^f$. Since $|R_B|=h_Xu_U$, substitution
of the same covolume formula gives
\begin{align*}
 \frac{\widetilde c_Sw\mathcal D_*}{d_I I\nu^2}
 &=\left[
 \frac{M^{D'}\pi^k\sigma(2/\sigma^2)^{k+n}
            \mathcal V_*x_0^{k-n^7}}
 {(k-1)!N^kc_G
       \{M^{D'}N^{-k}(\sigma^2/2)^{\rho(k+\rho)}\sigma^\rho\}^2}
 \right]^f\\
 &=\left[
 \frac{(2/\sigma^2)^{n+2\rho^2}\sigma^{1-2\rho}}
       {2M^{\rho(2\rho+1)}}x_0^{-n^7}\right]^f
 \le b^{n^9f}.
\end{align*}
The second equality uses
$\mathcal V_*/c_G=\pi^{2\rho k}(k-1)!/2$ and
$x_0^k=M^{2\rho k}\sigma^{(4\rho+2)k}
(2\pi)^{-(2\rho+1)k}N^{-k}$; all powers of $N,\pi$ and
$M^{2\rho k}$ cancel. For the inequality,
$M\sigma^2/(2\pi)\ge1$, so
$x_0^{-1}\le MN\le b^{23+60n}$; also $\sigma\ge1$ and
$2/\sigma^2\le b$. Thus the bracket is at most
$b^{n+2\rho^2+(23+60n)n^7}\le b^{n^9}$.
We have proved both required comparisons,
\begin{equation}\label{Bopen:eq:constant-comparison}
 \widetilde c_Sw\le(1+b^{-9})D_{\rm mom}\nu^2\mathfrak d,
 \qquad
 \widetilde c_Sw\mathcal D_*\le b^{n^9f}d_I I\nu^2.
\end{equation}

\begin{theorem}[Second orbital energy]\label{Bopen:thm:energy}
For the cut Bessel vector, the original marked level and
the open residue condition $\mathcal O$, the normalized
sum of squares of positive open-link blocks satisfies
\[
 \mathscr L(H(F_0,\mathbf d)\cap\mathcal O)
 \le D_{\rm mom}
 \begin{cases}
 1+b^{-4},&s=|F_0|=0,\\
 b^{-47ks/8},&0<s<f.
 \end{cases}
\]
\end{theorem}
\begin{proof}
We fix a finite collection of positive open-link blocks and a finite set of pivots in each. We choose one alphabet $\mathcal A$ containing these and the last entries; extend to the rectangular sum over $\mathcal A^\rho$ before taking squares. Enlarge $T$ once for the entire sum as above. First
fix its last coordinate $t$. Positive links have nonzero frame
discriminant. In the open normal form this means that the positive
middle component $x$ in $\sigma z=x-(t/N)z$ is nonzero. Positive
definiteness at every embedding gives $|\tau(t)|>N$, so $G_t>0$.
Uniqueness of the normal form makes $(c,c',s,\sigma)$ distinct
block labels. Group by $(c,x)$, apply the two packings
Inequality~\eqref{Bopen:eq:packing} and the marked class average, and cancel
$G_t$. This gives
\[
 R_*^2\sum_{(c,c',s,\sigma)}
     \left\|\sum_{p\in\mathcal A^\rho}C(c,s,c';w_p\sigma)\right\|^2
 \le(1+b^{-6})\widetilde c_S
                  \sum_{p,q\in\mathcal A^\rho}R_{pq}D_{pq}(t)/R_Z.
\]
The terminal-kernel identification and Inequality~\eqref{Bopen:eq:global-sum}
bound the sum over the chosen last coordinates by
$(1+b^{-6})\widetilde c_S\mathcal C_n
(B_*+b^{2403n^9f}\mathcal D_*)$.
We divide by $R_*^2\nu^2$, the normalization of the block
energy, and put $Y=b^{-95ks/16}D_{\rm mom}$.
By Inequality~\eqref{Bopen:eq:constant-comparison} the main term is at most
$(1+b^{-6})(1+b^{-9})c_{\rm bot}(s)Y$.
Using $d_I\le b^{2kf}$ and the mass window, the error divided
by $Y$ is at most
\[
 b^{2404n^9f+2kf-11kf+95ks/16}\le b^{-10},
\]
since $s<f$ and $k\ge512000n^9$ eventually.
For $s=0$ the complete coefficient is at most $1+b^{-4}$.
For $s>0$ it is at most $b^{ks/16}$, because the main coefficient
is $O(b^{ks/32})$; hence the exponent becomes
$-95ks/16+ks/16=-47ks/8$.
Exhaust $E^\times$ by finite alphabets. The constants are independent of $T$ and absolute unfolding gives convergence for each block; after those limits, nonnegative block
squares extend the estimate to all blocks by monotone convergence.
\end{proof}

\subsection{The two moments}\label{Bfinal:section}
We average the positive operator $T_B=BB^*$ over $H$. For $h\in H$ and $\Omega\subseteq H$ put
\[
 B_h=B^*\rho(h)B,\qquad \theta(h)=\|B_h\|_{\rm HS}^2,\qquad
 \mu(\Omega)=\sum_{h\in\Omega}\theta(h).
\]
Cyclicity of the trace gives $\langle u_a,u_b\rangle_{\rm HS}=\theta(a^{-1}b)$ for $u_a=\rho(a)T_B\rho(a)^*$, with the inner product linear in the second variable.

\begin{proposition}\label{Bfinal:contraction}\label{Bfinal:total}
For $Q_0=\min(A_B A_B^*,I)$ and $S=|H|^{-1}\sum_h\rho(h)Q_0\rho(h)^*$,
\[
 \tr S\ge(1-b^{-8}-5b^{-4})d_X,\qquad
 \tr(S^2)\le |H|^{-1}\mu(H)\le (1+4b^{-4})d_X^2/D .
\]
\end{proposition}
\begin{proof}
Truncating the squared singular values at one gives
$\tr S=\dim X^{\rm ram}-\tr(I-A_B^*A_B)_+$, so Equation~\eqref{EB:ramified-rank} and Inequality~\eqref{EB:near-isometry} give the first bound. We write $\overline T=|H|^{-1}\sum_h u_h$. Since $0\le S\le e_{\rm good}\overline T e_{\rm good}$, eigenvalue monotonicity and orthogonal compression give $\tr S^2\le\|\overline T\|_{\rm HS}^2=\mu(H)/|H|$. By Lemma~\ref{lem:masswindow} it remains to bound $\mu(H)/D_{\rm mom}$.

We put $q=p_0$, $\lambda=q^{r/2+\rho}$ and choose a fixer $G=H(F_0,\mathbf d)$ maximizing $\lambda^s\mu(G)$, $s=|F_0|$, including the empty choice. We have $\lambda\le b^{23k/4}$ and $\lambda^s I/D_{\rm mom}\le b^{-5kf}$. Every vector condition gives a frame intersection at its place, and every dual condition gives one at the conjugate place, since $s_{\bar w}=J_w^{-1}s_w^{-\mathsf T}J_w$ in the paired bases. Thus the meet norm is at least $q^s$.

First suppose $q^{(k-r/2-\rho)s}\ge b^{2kf+1}$. The first energy gives $\theta(h)\le\|B^*B\|_{\rm HS}^2\le2d_X$ by Cauchy--Schwarz and the proof of Corollary~\ref{b-new:rank}. There are at most $M^f$ scalar residues, each with $|R_B|$ elements in its coset. Off these cosets $r_\psi$ vanishes. Proposition~\ref{b-new:centered} therefore gives
\[
 \frac{\lambda^s\mu(G)}{D_{\rm mom}}
 \le 2(M^f+b^{-30})b^{-5kf}+2b^{2kf}q^{-(k-r/2-\rho)s}<1 .
\]

Otherwise $s<f$ since $q\ge b^{10}$ and $\rho=o(k)$. At any unused place $w$, every further vector or dual fixer inside $G$ has mass at most $\mu(G)/\lambda$. For $1\le l\le\rho$ put $A_0=E_{w,l}$, $A_1=J_w^{\mathsf T}E_{w,l}$ and $Z_g=A_1^{\mathsf T}g_w A_0$. In the paired antidiagonal frame $J_w^{\mathsf T}=J_w$. We bound the mass where $Z_g$ is singular.

For nonzero $z=A_0v$ and $x=A_1y$ take the delta basis $e_z$ of $\ell^2(\mathbb F_q^r)$ and its Fourier basis $f_x(t)=q^{-r/2}\psi(-x^{\mathsf T}t)$, with $\psi$ a nontrivial additive character. Set
\[
 U_z=\sum_{b\in G}e_{b_wz}\otimes u_b,\qquad
 V_x=\sum_{a\in G}f_{a_w^{-\mathsf T}x}\otimes u_a.
\]
By orthogonality, $\|U_z\|^2=|G|\mu\{g\in G:g_wz=z\}$ and the analogous dual formula holds for $V_x$. Expanding their inner product and applying Cauchy--Schwarz gives
\[
 \left|\sum_{g\in G}\theta(g)\psi(x^{\mathsf T}g_wz)\right|
 =q^{r/2}|\langle V_x,U_z\rangle|/|G|\le q^{r/2}\mu(G)/\lambda .
\]
Since a singular matrix has at least $q$ kernel vectors, additive orthogonality gives
\[
 q\mu\{g\in G:\det Z_g=0\}
 \le q^{-l}\sum_{v,y\in\mathbb F_q^l}\sum_{g\in G}\theta(g)\psi(y^{\mathsf T} Z_gv)
 \le(2+q^{l+r/2}/\lambda)\mu(G)\le3\mu(G).
\]
Here the terms with $v=0$ or $y=0$ contribute at most $2\mu(G)$. We lose at most $3\rho/q\le b^{-4}$ of the mass by requiring all leading minors at $w$ to be nonzero. The first minor vanishes on every scalar Bessel coset. Hence Proposition~\ref{b-new:centered} and Theorem~\ref{Bopen:thm:energy} give
\[
 \frac{\mu(H)}{D_{\rm mom}}\le
 \frac{\lambda^s\mu(G\cap\mathcal O)}{(1-3\rho/q)D_{\rm mom}}
 \le\frac{(\sqrt{1+b^{-4}}+b^{-15-5kf/2})^2}{1-b^{-4}}\le1+4b^{-4}.
\]
Indeed, for $s>0$ the weighted open-link coefficient is at most $\lambda^sb^{-47ks/8}\le1$.
\end{proof}

\section{Comparison of the Bessel and theta maps}\label{EB:comparison-section}
Write $a_j=n_j^-=r+jt_0$, so $a_j-n_j=m-1-j$. We take $q=N_{\rm lev}$ and $\mathcal B=M^{fn_m^2}$. To estimate every $\Theta_\xi P_{s_0}$ on the same source, we first construct a joint test on the positive spaces $X_j$ of ranks $n_j$ from the lower tests of Sections~\ref{sec:good}--\ref{sec:proofA}. We keep all phases and relative masses, since only a scalar common to all labels, class tuples and vectors can cancel in Equation~\eqref{EB:comparison}.

\subsection{Absolute bounds for theta slices}\label{B:slices}
We use the split action of Equation~\eqref{eq:split} for spaces $S,T$ of ranks $r,s$.
We take the self-dual lattice vacuum at the other finite places and give rational additive quotients mass one. We use the following bound both for the lower chain and for complementary periods.
Let $K:E^p\to S$ be an isotropic frame. The source mixed model has coordinate $x=ZK\in\Hom(E^p,T)$ and residual Hom space $\Hom(K^\perp/K,T)$. Its theta slices $\tau_x$ are the Fourier coefficients on the compact rational quotient of the additive isotropic space of maps that vanish on $K^\perp$. The zero-slice functional is its Haar mean. The rational symplectic pairing identifies the dual of this compact quotient with the rational matrices $x$. Fourier inversion gives $\mathcal T=\sum_x\tau_x$.

For a fixed finite datum, let $p_j$ denote real Schwartz seminorms given by $L^2$ norms of products of at most $j$ infinitesimal Heisenberg operators. In a rational Schr\"odinger model the theta distribution is a lattice sum; the finite support restricts it to finitely many cosets of a rational lattice. Sobolev's inequality applied to $(1+|t|^2)^N v(t)$ bounds it by $Cp_j(v)$ for sufficiently large $j$. Integration by parts on the compact slice quotient gives
\begin{equation}\label{eq:abs-sum}
 \sum_x|\tau_x(v\otimes f)|\le C p_j(v).
\end{equation}
Indeed, the finite stabilizer restricts $x$ to a lattice, and differentiating the Fourier character gives decay of arbitrary polynomial order on that lattice. This also proves absolute inversion and continuity in the Schwartz topology.

By adelic reduction theory we may write $h=az$ modulo rational points, with $z$ in a fixed compact set and $a$ in a real Siegel cone scaling rational hyperbolic pairs. Let $H(h)\asymp\norm a$ denote the truncated reciprocal of the first minimum of the moved target lattice. The equivalence follows by choosing the shortest of the moved rational hyperbolic frame vectors and using the uniform upper and lower lattice inclusions on the compact set of $z$. Heisenberg covariance bounds $p_j(\omega(g,h)v)$ by $C_jH(h)^j p_j(v)$ on compact sets of $g$. The possible finite data form a finite set by smoothness. Thus the sum in Inequality~\eqref{eq:abs-sum}, with moved vectors, is at most $CH(h)^A p_A(v)$ for a fixed $A$.

\begin{lemma}[Full retained-rank test]\label{lem:rapid}
Suppose at a selected split place every matrix $Z$ in the compact support satisfies
\begin{equation}\label{eq:retained}
 Zg^{-1}K^\perp=T.
\end{equation}
Then the sum of absolute slices is rapidly decreasing in $H(h)$, uniformly on compact admissible sets of $g$. For $p=0$ this applies to all surjective finite row data, and to the conjugate-transposed injective column data. In particular the corresponding target periods converge absolutely and continuously.
\end{lemma}
\begin{proof}
If the target is anisotropic, $H$ is bounded. Otherwise choose a rational isotropic $d\in T$ with $|h^{-1}d|_\infty\ll H(h)^{-1}$ using the reduced frame. The subgroup
\[
 L_d=\{d\,h_S(c,\cdot):c\in K^\perp\}
\]
is isotropic. Each slice functional is invariant under $\rho(L_d(F))$. An $L_d(\A_F)$-invariant functional kills the moved datum, since at the selected split place we can use the component of $c$ that gives a modulation of $Z$. By Equation~\eqref{eq:retained}, for each supported $Z$ some such modulation is nontrivial against $h^{-1}d$. Compactness and local constancy give a finite partition of the support into open compact pieces with one nontrivial modulation on each piece. Invariance kills each piece. This argument is on the oscillator test space, so the partition need not be a partition by matched pairs.

For any finite sum $\ell=\sum_x\epsilon_x\tau_x$, $|\epsilon_x|\le1$, let $P_d\ell$ denote averaging over $[L_d]$. It is invariant under all translations in this subgroup. Its value on the moved datum $\Phi$ is zero, as is its value after further $L_d$ translations. Isotropy gives the exact identity
\[
 \ell(\Phi)=\int_{[L_d]^j}\ell\left(\prod_{i=1}^j(1-\rho(Y_i))\Phi\right)\,dY_1\cdots dY_j.
\]
Represent the compact additive quotient by bounded real $c$ and by finite $c$ in a fixed small lattice, chosen so that the transported finite translations fix the datum; such a lattice exists uniformly on the compact set of $z$ and $g$. The transported real $Y_i$ have norm $O(H^{-1})$. For a real Heisenberg direction $Y$ of size $O(H^{-1})$ the fundamental theorem of calculus gives
\[
 (1-\rho(Y))v=-\int_0^1\rho(tY)d\rho(Y)v\,dt,
 \qquad p_A((1-\rho(Y))v)\le C_A H^{-1}p_{A+1}(v).
\]
Applying the estimate to the $j$ commuting differences gives the factor $H^{-j}$. The moderate bound therefore gives $C_j H^{A-j}p_{A+j}(v)$ for the integral, independent of the number of slices. Taking the supremum over finite sums proves the assertion. Finite volume of the unitary quotient and uniformity on compact sets prove convergence and continuity.
\end{proof}

\subsection{Reduction of the finite tests}
We expand the good projector as in Equation~\eqref{EB:projector}. For each term indexed by $t\in H$, translation of the lower source variable replaces the first inclusion at a chosen split place by
\begin{equation}\label{EB:projected-cell}
 \epsilon_v(t)\mathbf1_{E_0\widetilde{s_0t}+\varpi M_{b,a}(O)},\qquad E_0=\binom{I_a}{0}.
\end{equation}
Here $a,b$ are the source and target ranks, $O$ is the local integer ring, $Q=|O/\varpi O|$, and $\epsilon_v(t)$ is the full splitting character of the integral lift. We use the inverse transpose in the opposite component and the form of Equation~\eqref{eq:alternating} with $\delta=\mathfrak j^{-1}=\sqrt{-d}$.

For edges $j=2i,j+1$ put $(n,l,n')=(n_j,n_{j+1},n_{j+2})$. When $h=m/2-1-i>0$, we take $A$ of dimension $h$ and write the first space as $A\oplus V\oplus A^*$, with marked vector $z\in V$. For an injective zero-Gram frame $x$ of rank $h$ in the target and a dual frame $x_{\rm d}$, put
\begin{equation}\label{EB:affine-data}
 x^*Jx=0,\quad x_{\rm d}^*Jx=I_h,\quad
 A_\chi=\gamma J_Vze_h^{\mathsf T},\quad \gamma=\delta c_{B,j},\quad
 w=x_{\rm d}A_\chi^*,\quad D=A_\chi^*J_V^{-1}A_\chi.
\end{equation}
Write $J,J_V$ for the target and middle Hermitian matrices. The scalar $c_{B,j}$ denotes the trace-dual coefficient of the fixed Bessel character. The zero-slice reduction $J_x$ integrates $\operatorname{Hom}(V,\operatorname{im}x)$ in the inherited position measure. We take the affine reduction $J_x\rho(-w)$. For the radical $n(B,C)$, the middle and null coordinates of $n^{-1}w-w$ are $-BA_\chi^*$ and $(-C-B^*B/2)A_\chi^*$. The symmetric Weyl law therefore gives the central character and next translation
\begin{equation}\label{EB:paired-radical}
 \psi_F\!\left(-\tfrac12\operatorname{Tr}_{E/F}(\delta^{-1}\operatorname{tr}(DC))\right),
 \qquad x'^*Jx'=D,\qquad \beta(B)=(BA_\chi^*,-x'B^*).
\end{equation}
Since $D$ and $B^*B$ are Hermitian, $\tr(DB^*B)\in F$ and its trace against $\delta^{-1}$ vanishes. Substituting $x'^*Jx'=D$ in the alternating form gives $[\beta(B),\beta(B')]=0$. Write $I_\beta=\im\beta$. The first $h-1$ columns reduce the next null block. The last column identifies the two opposite marked-line oscillators along their full graph. After taking the orthogonal quotient we obtain
\begin{equation}\label{EB:paired-quotient}
 I_\beta^\perp/I_\beta=\Hom(X_{2i},X_{2i+1})\oplus\Hom(X_{2i+1},X_{2i+2}),
 \qquad \dim X_j=n_j.
\end{equation}
The remaining radical fixes these positive factors.

For the rational basepoints we use the antidiagonal string bases indexed from zero. With middle norm $-q$ and $c=-\delta c_{B,j}$ the maps on the string, zero on its last vector and on the positive summand, are
\begin{equation}\label{EB:string-maps}
 T^{(2h+1)}e_i=\begin{cases}e'_i&i<h,\\-qc\,e'_h&i=h,\\ce'_i&h<i<2h,\end{cases}
 \qquad T^{(2h)}e_i=\begin{cases}ce'_i&i<h,\\e'_i&h\le i<2h-1.\end{cases}
\end{equation}
Pairing opposite columns gives $T^{(s)}(T^{(s)})^*=(T^{(s-1)})^*T^{(s-1)}$. The first $h$ columns have successive Gram matrices $0$ and $-q\gamma\bar\gamma e_he_h^*$. For $u\in N_h$, the upper unitriangular group, we have
\begin{equation}\label{EB:root-covariance}
 u^{-*}e_h=e_h,\quad u^*Du=D,\quad w(xu)=w(x),\quad
 \beta_{x'u}(B)=\beta_{x'}(Bu^*).
\end{equation}
The substitution in Equation~\eqref{EB:root-covariance} has modulus one. By lifting $r(u)x=xu$ we transfer the inverse root character, whose last simple-root coordinate equals $-h(Be_{h-1},z')$ for $z'=x'e_h/(-\gamma)$.

With $\mu_j=\nu_{j+1}\xi^{j+1}$, $C_j=\mu_j^{\rm bc}$ and $\epsilon_j=a_j\bmod 2$, the target and inverse source characters are $C_j\upsilon^{-\epsilon_j}$ and $C_j\upsilon^{-\epsilon_{j+1}}$. At the common node the $\upsilon$ powers cancel, leaving $C_j/C_{j+1}$ on all determinants. In Equation~\eqref{eq:split} the half-density exponents relative to the positive spaces are $(h,-1,-h)$ at the three nodes. Changing the null and graph coordinates contributes $(-h,1,h)$. At the final pair $h=0$ the signed adjoint leaves $(\mu_{m-2}\mu_{m-1})^{-1}\mu_{m-2}=\mu_{m-1}^{-1}$.

For a joint cell $f=A\mathbf1_{c+P}\psi(\ell_x(x)+\ell_y(y)+\theta)$ put $P_y=P\cap Y$, $P_x=\pr_XP$ and choose $(x,\eta(x))\in c+P$. Integrating the character on $\eta(x)+P_y$ gives
\begin{equation}\label{EB:affine-Fourier}
 \widehat f^{\,Y}(x,b)=A\vol(P_y)\mathbf1_{c_x+P_x}(x)\mathbf1_{P_y^\perp}(b-\ell_y)
 \psi\big(\ell_x(x)+\theta+(\ell_y-b)\eta(x)\big).
\end{equation}
The annihilator condition removes the choice of lift. We retain the resulting phase, subdividing into constant cosets before the next integration if necessary. At frequency zero the same formula integrates any affine fiber. For a self-dual lattice $L$, write $J_IV_L=\lambda_LV_{L_{\rm red}}$ for reduction along the isotropic space $I$ and $\rho(\ell)V_L=\kappa_L(\ell)V_L$ for $\ell\in L$. Then
\begin{equation}\label{EB:coherent-reduction}
 J_I\rho(-w)\rho(y)V_L=\begin{cases}
 0& y-w\notin I^\perp+L,\\
 \lambda_L\psi(-[w,y]/2-[y_0,\ell]/2)\kappa_L(\ell)\rho_{\rm red}(\bar y_0)V_{L_{\rm red}}
 &y-w=y_0+\ell,\ y_0\in I^\perp,\ \ell\in L.
 \end{cases}
\end{equation}
For the first line average $I\cap L$ on the centered null evaluation, where pure positions have trivial character and the graph phases cancel. The second follows by two Weyl multiplications, retaining $\kappa_L$ also at two.
\begin{lemma}\label{EB:finite-support}
Only finitely many flag cells and root cosets contribute to the complete local reduction at a fixed open compact level. At almost every place only the integral orbit contributes.
\end{lemma}
\begin{proof}
We extend the saturated ordered flag integrally and write $X=Q_0\operatorname{diag}(\delta_i)u$ with $Q_0$ primitive, $u\in N_h$. An integral left inverse of $Q_0$ bounds $\delta_i$ and $v_{ij}=\delta_i u_{ij}$ on the compact support. By Equation~\eqref{EB:root-covariance} we can transform the $v_{ij}$ first. For a common period $L_v$ in those entries the nonzero simple-root frequencies satisfy $\eta_i/\delta_i\in L_v^\perp$ for $i<h$. At zero Gram the last frequency $\delta_h^{-1}(\gamma J_Vz)^*$ likewise annihilates a common translation period. At rank one use $\bar\delta_h\delta_h Q_{0,h}^*JQ_{0,h}=-q\gamma\bar\gamma$. Thus every inverse pivot stays bounded, separately in each split half. Full-rank minor charts cover this compact set, proving finiteness modulo the open levels. At unmarked unimodular places the dual lattices make all pivots units. Completing the frame integrally with the trace correction $C+C^*=H$ gives one orbit.
\end{proof}

The frame stabilizer $\mathfrak H=\mathfrak N\rtimes U(Q_+)$ has positive definite quotient space $Q_+$. Its flag extension $\mathfrak R/\mathfrak H=N_h$ and $\mathfrak H$ have compact rational quotients. The Levi determinant has norm one on the radical. For a cell $gJ$ put $S=\mathfrak H\cap gJg^{-1}$ and let $K_+$ be its full Levi image. With $(j_v,u_v,k_v)=(\vol J,\vol(S\cap\mathfrak N),\vol K_+)$, we have
\begin{equation}\label{EB:class-masses}
 \mu_{\mathfrak H}(gJ)=\frac{j_v}{u_vk_v},\qquad
 \int_{[\mathfrak H]}A=\sum_c\frac{\operatorname{vol}K_+}{|\Gamma_c|}
 \int_{U(Q_+)_\infty}\int_{[\mathfrak N]}A(nlc)\,dn\,dl,
 \quad \Gamma_c=U(Q_+)(F)\cap cK_+c^{-1}.
\end{equation}
Here $c$ runs over definite classes, by additive approximation along a central filtration of $\mathfrak N$. Lifting $k\in K_+$ to $n_k k\in S$ and translating the radical integral proves right $K_+$-invariance. If $S_R=\mathfrak R\cap gJg^{-1}$ projects to $N_D$ in $N_h$, then $\vol S_R=\vol S\,\vol N_D$ in quotient Haar. A nontrivial character on $N_D$ integrates to zero. Otherwise its volume cancels, leaving the raw sum on $N_h/N_D$ with factor $\mu_{\mathfrak H}$. For $K'_+\subseteq K_+$ orbit counting gives
\begin{equation}\label{EB:refinement}
 \sum_{u\in\Gamma_c\backslash K_+/K'_+}\frac{\operatorname{vol}K'_+}{|\Gamma_{cu}|}
 =\frac{\operatorname{vol}K_+}{|\Gamma_c|}.
\end{equation}

\subsection{The reference coefficient estimate}
At a chosen prime write $C_1,C_2,C_3$ locally for three inclusion centers in the incoming bases, starting with $T=C_1=E_0\widetilde{s_0t}$. Applying Equation~\eqref{EB:affine-Fourier} to the dual-null columns gives
\begin{equation}\label{EB:mixed-inclusion}
 \epsilon_v(t)Q^{-bh}\mathbf1_{X_+\equiv T_A,\ W\equiv T_V\ (\varpi)}
 \mathbf1_{X_-\in\varpi^{-1}M(O)}\psi(-\operatorname{tr}(T_{A^*}^{\mathsf T}X_-)).
\end{equation}
The inclusion makes $X_+$ primitive. A residue relation $v$ for $\varpi X_-$ with last nonzero entry $i<h$ permits $u\mapsto u+av e_{i+1}^{\mathsf T}$ for $a\in O$. This changes $X_-$ by an integral column and preserves the full test and the affine origin by Equation~\eqref{EB:root-covariance}. The simple-root character varies nontrivially, so the integral vanishes.

For a last-column relation we normalize $v_h=1$. In Equation~\eqref{EB:affine-data} choose $u_0$ pairing to a unit with $z$ and put $\Delta=-r(xv)u_0^*J_V$. Then
\begin{equation}\label{EB:noncentral}
 J_x\rho(-w)\rho(\Delta)=\psi([\Delta,w])J_x\rho(-w),\qquad
 [\Delta,w]=\operatorname{Tr}_{E/F}(\delta^{-1}r\gamma h(u_0,z)).
\end{equation}
Since $X_-v\in O^b$, this displacement acts by an integral momentum on $W$ and fixes the test in Equation~\eqref{EB:mixed-inclusion}. Its character in Equation~\eqref{EB:noncentral} is nontrivial for some integral $r$ because $v_\varpi(\gamma)=-1$, again giving zero.
Extending $X_+$ to a basis of $\ker(\varpi X_-)^{\mathsf T}$ and lifting the coordinate basis under $(\varpi X_-)^{\mathsf T}$ gives $F_1=H_1D_1$ with $H_1$ integral invertible and $D_1=\operatorname{diag}(I_h,I_l,\varpi I_h)$. The second cell now has center $C_2H_1D_1$ and period $\varpi M(O)D_1$. Its dual-null width $\varpi^2$ gives Fourier support $\varpi^{-2}M(O)$ and modulation center divisible by $\varpi$. Hence an earlier residue relation for the scaled opposite frame permits the same root shift, now of size $\varpi^{-1}$, preserving the modulation. The last entry of $\varpi^2D$ is a unit, excluding a last-column relation. Splitting off this norm-unit line and completing the primitive dual frames gives
\begin{equation}\label{EB:fixed-profiles}
 F_1=H_1\operatorname{diag}(I_h,I_l,\varpi I_h),\quad
 F_2=H_2\operatorname{diag}(\varpi I_{2h-1},I_{n_{2i+2}}),\qquad H_1,H_2\in\operatorname{GL}(O).
\end{equation}
Indeed $c$ in Equation~\eqref{EB:string-maps} has valuation $-1$, so the second selected frame and its dual require a common valuation-one scale on the entire string. The null integrations and affine displacements leave the positive centers $\pr_{X_{j+1}}(H_1^{-1}C_{1,V})$ and $\pr_{X_{j+2}}(H_2^{-1}(C_2H_1)_V)$ with period $\varpi M(O)$. The marked column and row have centers $x_c\in O^l$, $r_c\in\varpi^{-1}O^l$ and periods $\varpi O^l$, $O^l$. In the two marked lines the graph coefficients are $A=-\bar\gamma\bar\pi_N$ and $B=-c\pi_N$. Fourier transformation of the first column imposes $A_+ b+B_- r=0$ in the two physical components, so $r=\sigma_{\rm gr}b$ with $\sigma_{\rm gr}=-A_+/B_-$ a unit. On a nonempty fiber the contraction equals
\[
 Q^{-l}\int_{\varpi^{-1}O^l\cap\sigma_{\rm gr}^{-1}(r_c+O^l)}\psi(-x_c^{\mathsf T}b)\,db
 =Q^{-l}\psi(-x_c^{\mathsf T}\sigma_{\rm gr}^{-1}r_c).
\]
Otherwise it vanishes. On the common string the norm-one dilation $\pi_M/\bar\pi_M$ has the required valuation. Its simultaneous use at both incident edges preserves the simple roots and marked pairing, restoring center $C_3H_2$ and the principal period.

At an unmarked split place we denote the vacuum scales by $\alpha_+,\alpha_-$ and their pairing conductor by $\alpha_+\alpha_-O$. For a defect in either half we use $r=a/\varpi$ and $u_0=z/h(z,z)$. The displacement is a pure position or momentum period, with half-phase one, whereas $\gamma/(\alpha_+\alpha_-)$ is a unit. The affine character is nontrivial. At an unmarked nonsplit place the Hom lattice is unimodular, two is a unit and trace is onto, so the integral displacement again gives a nontrivial character. In each case the compact average vanishes.
At unmarked split places the same completion uses $\operatorname{diag}(\alpha_+ I_h,I_l,\alpha_-^{-1}I_h)$. The second selected and dual supports now have widths $\alpha_+^2$ and $\alpha_-^2$ since the trace conductor is $\alpha_+\alpha_-O$. Dividing by $c$ restores the common string scale $\alpha_+/\alpha_-$ up to a unit and leaves the positive vacuum unchanged. Integral trace correction suffices at nonsplit places.

At $q$ the source plane and its dual have lattices
\begin{equation}\label{EB:graph-lattice}
 \Gamma_+=\{(v,s):v\in O^n,\ s-\lambda v_n\in qO\},\qquad
 \Gamma_-=\{(v',s'):v'-\lambda s'e_n\in O^n,\ qs'\in O\}.
\end{equation}
In coordinates $z_+=(0,q)$, $z_-=(0,1)$ the choices $(\lambda^{-1}e_n,1)$ and $(\lambda e_n/q,1/q)$ pair with the opposite marked vectors to $-1$. The two position lattices are
\begin{equation}\label{EB:aux-lattices}
 L_1=\{(T,x):T+\lambda xe_n^{\mathsf T}\in M(O),\ qx\in O^l\},\quad
 L_2=\{(R,r):R\in M(O),\ r-\lambda_2R^{\mathsf T}e_{n'}\in qO^l\}.
\end{equation}
If $X_+v=qs_+$, we take $r=a/q$ in Equation~\eqref{EB:noncentral}. The resulting position displacement belongs to $L_1$, since
\[
 (T,x)=(-a\lambda q^{-1}s_+e_n^{\mathsf T},aq^{-1}s_+),\qquad
 T+\lambda xe_n^{\mathsf T}=0,\quad qx=as_+\in O^l.
\]
If $X_-v=qs_-$, the canonical momentum $(P,p)=(-a\lambda^{-1}s_-e_n^{\mathsf T},-as_-)$ annihilates $L_1$, since $p-\lambda Pe_n=0$. Both periods preserve the test while the affine character is primitive on $q^{-1}O/O$. The shift $I+q^{-1}av e_{i+1}^{\mathsf T}$ excludes earlier null defects.

If $z'$ of norm $-q$ is primitive in both halves, take $y'_+$ pairing to $-1$ with the primitive $z'_-$. Since $z'_+$ and $y'_+$ are independent modulo $q$, choose $y'_-$ pairing to $-1$ with $z'_+$ and to zero with $y'_+$. This gives the unimodular Gram matrix $\left(\begin{smallmatrix}0&-1\\-1&-q\end{smallmatrix}\right)$. Substituting $t=z'/\pi_N$ and $y=\bar\pi_Ny'-t$ gives Equation~\eqref{EB:graph-lattice} at the next node. If a half is nonprimitive, its valuation is one, so division by the corresponding prime splits a norm-unit line and the selected line in $z'/\pi_N$ has lattice $q^eO$, $e=0,1$.

The auxiliary vacuum absorbs the integral affine shift with trivial semicharacter. On the split line the factors are, up to unit coordinates,
\[
 q^{-l/2}\mathbf1_{T_{\ne n}\in O,\ qx\in O^l,\ Te_n+x\in O^l},\qquad
 q^{el/2}\mathbf1_{R\in O,\ r\in q^eO^l}.
\]
Fourier transformation in $x$ and integration along the graph give
\begin{equation}\label{EB:split-line}
 q^{(e-1)l/2}\mathbf1_{T_{\ne n},R\in O,\ qTe_n\in O^l}\int_{q^eO^l}\psi(b^{\mathsf T}Te_n)\,db
 =q^{-(e+1)l/2}\mathbf1_{T_{\ne n},R\in O,\ Te_n\in q^{-e}O^l}.
\end{equation}
After the unitary dilation $T'e_n=qTe_n$ this test is invariant under source scalar residue units. Since every preceding primitive pair intertwines this scalar action by Equation~\eqref{EB:raw-mask} below and the splitting characters are unramified here, the first split line annihilates $X^{\rm ram}$.

For the two lattices of Equation~\eqref{EB:aux-lattices} we integrate over $x\in-\lambda^{-1}Te_n+O^l$, then over $r\in\lambda_2R^{\mathsf T}e_{n'}+qO^l$ with $r=\sigma_{\rm gr} b$. The two vacuum amplitudes cancel. The row volume $q^{-l}$ and dilation $q^{l/2}$ leave, for $\kappa=\lambda_2/(\lambda\sigma_{\rm gr})$,
\begin{equation}\label{EB:raw-mask}
 q^{-l/2}\mathbf1_{T',R\in M(O)}\psi(\kappa e_{n'}^{\mathsf T}RT'e_n/q)
 =q^{-l/2}\sum_{y\in(O/qO)^l}I_y(T')J_y(R),
\end{equation}
where $I_y=\mathbf1_{T'\in M(O),\ T'e_n\equiv y\ (q)}$ and $J_y=\mathbf1_{R\in M(O)}\psi(\kappa e_{n'}^{\mathsf T}R\widetilde y/q)$. We use the sum without $q^{-l/2}$ after extracting this fixed factor. For any lift $k_y$ of an invertible matrix with last column $y$, on the subspace fixed by the column stabilizer the corresponding sum of right translations $W_\kappa=\sum_{y=(u,c),\ c\ne0}\psi_q(\kappa c)R_l(k_y)$ satisfies
\begin{equation}\label{EB:mask-unit}
 W_\kappa=R_l(D_\kappa^{-1})W_1,\qquad D_\kappa=\operatorname{diag}(I,\kappa).
\end{equation}
Left multiplication by $D_\kappa$ replaces the last column by $(u,\kappa c)$ and conjugation reindexes $u$ and fixes $c$. Thus $W_1$ commutes with $D_\kappa$. The diagonal units preserve the row and column levels and monomial filtrations. Simultaneous multiplication $T\mapsto D_{\kappa,l}^{-1}TD_{\kappa,n}$ preserves $Te_n\equiv e_l\bmod q$. Inverse transpose gives the opposite chart, so the same physical $\kappa$ occurs in both chains.

At $h=0$ the signed adjoint reverses the line sign. Fourier transformation against $\psi(rx)$ followed by dilation gives
\[
 |\pi_Nu|^{-l/2}\mathbf1_{T\in M(O),\ x+uTe\in\pi_NuO^l}
 \longmapsto\mathbf1_{T,r'\in M(O)}\psi(-\pi_N^{-1}r'Te),\qquad r'=(\pi_Nu)r.
\]
The Fourier amplitude and dilation cancel.

Diagonal lifts on the positive quotient give principal level at $M$ and maximal level at unmarked places. At $q$ Equation~\eqref{EB:graph-lattice} requires $e_{n_j}^{\mathsf T}g\equiv e_{n_j}^{\mathsf T}\pmod q$ for even $j$, allowing maximal level for odd $j$. Both lattices admit these lifts, so the inverse volumes are
\begin{equation}\label{EB:level-integers}
 D_M=\prod_{v\mid M}\prod_{j<m}|\operatorname{GL}_{n_j}(k_v)|,\qquad
 D_q=\prod_{i<m/2}(q^{n_{2i}}-1)^f.
\end{equation}
For fixed input and output lattices $P O^{a},R O^{b}$ of amplitudes $A_P,A_R$, let $C$ inject the integrated coordinates. By Equation~\eqref{EB:affine-Fourier} every surviving fiber contributes, apart from its phase,
\[
 \frac{A_P}{A_R}\vol\{t:P^{-1}Ct\in O^a\}
 =\frac{A_P}{A_R}\,h_C Q^{\sum_i e_i},
\]
where $h_C$ denotes the coordinate Haar density and $e_i$ the Smith valuations of $P^{-1}C$. The preceding bases change the homogeneous lattices by integral automorphisms, so these magnitudes depend only on the fixed profiles. Likewise the radical volumes depend only on the diagonal exponents $d_a$ in Equation~\eqref{EB:fixed-profiles}, since the inverse frame imposes depth $1+d_b-d_a$ on entry $(a,b)$.

Denote the product of the fixed magnitudes, including the half-densities and the auxiliary factors $q^{-l/2}$, by $\lambda_v$ at $v$. The point normalization of Equation~\eqref{EB:class-masses} leaves $j_v^{-1}\lambda_v j_v/(u_vk_v)=\lambda_v/(u_vk_v)$. At fixed places the diagonal valuations also determine the uniformizer part $C_{\rm chr}$ of the fixed characters. We extract
\[
 C_{\rm hom}=s_{\rm int}^{-\sum_{j<m}n_jn_{j+1}}C_{\rm chr}\prod_{v\ {\rm fixed}}\lambda_v/u_v
\]
once in every label, retaining the inverse level volumes, unit phases and moving factors in the coefficients.

\begin{proposition}\label{EB:reference-coeff}
After extracting $C_{\rm hom}$ write the finite test as a sum $\sum_t a_\xi(t)\mathcal G(t)$ of coherent translates with the auxiliary sums in Equation~\eqref{EB:raw-mask} unexpanded. For each good-projector term,
\begin{equation}\label{EB:coefficient-bounds}
 \mathcal B^{2m}a_\xi(t)\in\overline{\mathbf Z}[1/q_\xi],\qquad
 \sum_t|\sigma a_1(t)|\le\mathcal B^{11m/12}<\mathcal B^m.
\end{equation}
Including the good projector and $\mathcal B^{2m}$, the reference mass before the raw auxiliary sums is at most $|H|^{3/2}\mathcal B^{3m}$.
\end{proposition}
\begin{proof}
We use Equations~\eqref{EB:affine-Fourier} and~\eqref{EB:coherent-reduction} on the cells of Lemma~\ref{EB:finite-support} in a common frame at each node. Count point cells once, since the flag and root disintegration gives precisely their masses.

For $D=\operatorname{diag}(\varpi^{d_i})$ the off-diagonal depths in $K\cap DK(1)D^{-1}$ are $\max(0,1+d_i-d_j)$. Ordering $d_i$ gives unipotent reduction. Since each reference profile has spread at most one,
\[
 [K:K\cap DK(1)D^{-1}]=|\operatorname{GL}_{a_j}(k_v)|Q^{\sum_{i<j}(|d_i-d_j|-1)_+}=|\operatorname{GL}_{a_j}(k_v)|,
 \qquad K=\operatorname{GL}_{a_j}(O).
\]
For $L_0\subset P$, $c\in P$, character orthogonality gives
\[
 \mathbf1_{c+L_0}=\frac{\mathbf1_P}{[P:L_0]}\sum_{\eta\in L_0^\perp/P^\perp}\psi(\langle\eta,\cdot-c\rangle).
\]
The absolute coefficient sum is one. Refinement from the first to the second principal level averages at most $Q^{a_j^2}$ terms by Equation~\eqref{EB:refinement}. The retained positive boxes and final modulation cost at most $Q^{a_ja_{j+1}}$ in Fourier denominators. Lemma~\ref{lem:free-refinement} removes the stabilizers, so the integers in Equation~\eqref{EB:level-integers} cancel the class volumes. All fixed denominators divide
\[
 M^{f\sum_{j<m}(a_ja_{j+1}+a_j^2)}\mid\mathcal B^{2m}.
\]
Counting the reference profiles, we obtain
\begin{align*}
 \sum_t|\sigma a_1(t)|
 &\le D_MD_q\prod_{v\mid M}\prod_{j<m}|\operatorname{GL}_{a_j}(k_v)|\\
 &<M^{f\sum_{j<m}(a_j^2+n_j^2)}q^{f\sum_{j<m}n_j}\le\mathcal B^{11m/12}.
\end{align*}
The last inequality follows from $q\le M^{5m/4}$, $n_j\le a_j$, $3\sum a_j^2=mr^2(50m^2-45m+1)/2<mn_m^2$ and $(5m/4)\sum n_j\le mn_m^2/4$.

At a moving prime above $p$ we partition the compact support into translates of the vacuum, retaining their Weyl phases and vacuum factors. For conductor $\varpi^{-d_v}O$ the literal inclusion $c+\varpi O$ inside $\varpi^{-d_v}O$ has index $Q^{d_v+1}$. If $J'\subset K(1)$, and $H_x$ and $H_0$ are the cell and reference compact stabilizers with intersection $D_0$, then
\[
 |\operatorname{GL}_{a_j}(k_v)|\operatorname{vol}J'=\operatorname{vol}K/[K(1):J'],\qquad
 \operatorname{vol}H_0/\operatorname{vol}H_x=[H_0:D_0]/[H_x:D_0].
\]
Both denominators are $p$-powers since $K(1)$ and $H_x$ are pro-$p$. The vacuum ratios are half-integral powers of $Q$ and the Weyl phases are roots of unity. A power of the ideal of a $p$-supported idele is principal, so the algebraic character law makes its value a unit away from $p$. Thus the changes lie in $\overline{\mathbf Z}[1/p]$. Additive approximation realizes the prescribed $\bar\pi_M$ denominators and opposite auxiliary congruences with extra denominators only at moving places. Equation~\eqref{EB:projector} gives the final mass bound.
\end{proof}

\subsection{The polynomial map and comparison identity}
If $e_{j,\tau}$ is the source determinant exponent, then $e_{0,\tau}=0$, $e_{j+1,\tau}=n_j/2-w_{j+1,\tau}$, and the inverse-source exponent is $\beta_{j,\tau}=n_{j+1}/2-w_{j+1,\tau}$. For $j>0$ we pad the preceding partition with zeros and add $(e_{j,\tau}-\beta_{j,\tau})\mathbf1^{n_j}$. At $j=0$ the weight is $(a_\tau,0,\ldots,0)-\beta_{0,\tau}\mathbf1^k$. Thus the column multiplicities are
\begin{equation}\label{EB:ar:diagrams}
 C_{j,\tau}(1)=a_\tau,\quad C_{j,\tau}(k)=w_{1,\tau}-n_1/2,\quad
 C_{j,\tau}(n_i)=\Delta-t_0-1\quad(1\le i\le j).
\end{equation}
We include full-height columns in the rectangular symbols, using unit exterior volume tensors for the determinant line. Their nonsingleton count $c_{j,\tau}$ and nonsingleton box count $l_{j,\tau}$ satisfy
\begin{align}
 c_{j,\tau}&=\kappa_\tau+3\Delta/2-n_1/2+j(\Delta-t_0-1)\le\kappa_\tau+x^{60},\notag\\
 l_{j,\tau}&=k(\kappa_\tau+3\Delta/2-n_1/2)+(\Delta-t_0-1)\sum_{i=1}^j n_i,
 \qquad k\kappa_\tau\le l_{j,\tau}\le k\kappa_\tau+x^{60}.\label{EB:ar:row-bounds}
\end{align}
In the terminal symbol we retain $\eta=(\Delta-t_0-1)/2$ columns of each height $n_i$, $0\le i<m$, and shorten every other column by one. The resulting multiplicities at $k-1,k,n_i-1,n_i$ are respectively $\kappa_\tau+\Delta-k/2,\eta,\eta,\eta$ for $i\ge1$ in the last two cases. These are the terminal differences of Section~\ref{sec:terminal}. If $\Gamma_\tau$ indexes the shortened columns, the line exponent and the truncated degree are
\begin{equation}\label{EB:ar:line-weight}
 b_\tau=e_{m,\tau}+|\Gamma_\tau|=a_\tau-m\Delta/2,\qquad
 |\mu_\tau^{(k-1)}|=\eta m\{1+(m-1)(t_0+1)\}.
\end{equation}
Theorem~\ref{A3:thm:common-branch} gives the nonzero integral map $B_{\rm br}$ on this interlacing branch and $\|B_{\rm br}\|^2\le((fn_m^2\Delta)!)^2\le e^{x^{70}}$.

For the last signed adjoint we use the norm-one idele and scalar
\[
 h_*=(\bar\alpha/\alpha)(\bar\pi_M/\pi_M),\qquad c_N=\prod_\tau\tau(\bar\pi_N)^{b_\tau}.
\]
The row pullback is $G(r)=\chi_h(h)^{-1}|h_+|^{l/2}F(h_+r)$ by Equation~\eqref{eq:split}. The selected valuation of $h_*$ at $M$ is $-1$. At $M$ this converts the Fourier width $\varpi^{-1}$ to width one with modulation denominator dividing $\bar\pi_M$. At the different $h_*\alpha_+O=\alpha_-O$. The auxiliary unit acts by Equation~\eqref{EB:mask-unit}.

If $I_h$ is the fractional ideal of a norm-one idele, we choose $e$ annihilating the class group and write $I_h^e=(a_0)$. With $t=a_0/\bar a_0$ we choose $\eta_h$ such that
\[
 h^{2e}/t\in\widehat O_E^\times,\qquad \eta_h^{2e}=\prod_\tau\tau(\bar t)^{b_\tau},\qquad |\sigma\eta_h|=1.
\]
For each orientation over $\ell$, weak approximation via the Cayley map on skew elements gives a rational norm-one $t_\ell$ with $t_\ell^{-1}h$ integral unit at all places over $\ell$. Then $t_\ell^{2e}/t$ is an $\ell$-adic unit, so $v_\iota(\eta_h^{-1}\prod_\tau\tau(\overline{t_\ell})^{b_\tau})=0$. We set
\begin{equation}\label{EB:branch-scalar}
 (R_*F)(g)=\eta_{h_*}^{-1}c_N^{-1}B_{\rm br}F(\operatorname{diag}(g,h_*)).
\end{equation}
In the transported frames the correction $\gamma_g$ below corresponds to $\operatorname{diag}(\gamma_g,t_\ell^{-1})$ above. Thus the branch covariance multiplies $c_N^{-1}B_{\rm br}$ by precisely the unit just computed. Since every conjugate of $\eta_{h_*}$ has modulus one,
\begin{equation}\label{EB:ar:terminal-norm}
 \|\sigma R_*\|^2\le e^{x^{70}}q^{-|A|a+fm\Delta/2}.
\end{equation}
To form $U_{\xi,\rm raw}$ we apply the rectangular Schur operators to the joint tensor of Proposition~\ref{EB:reference-coeff} before separating the masks. On edge $j$ we take the vacuum $s_{\rm int}^{n_jn_{j+1}}V_0$ and the coordinate of Equation~\eqref{eq:period}. Each entry $\sum_\alpha s^\alpha Z^\alpha$ acts on $\mathscr S$ by $\sum_\alpha s^\alpha\alpha![Z^\alpha]\mathscr S$. We take the class sums of Equation~\eqref{EB:class-masses}, apply $R_*$ and set $U_\xi^\circ=\mathcal B^{2m}U_{\xi,\rm raw}$.

\begin{proposition}\label{EB:comparison-prop}
There exists a nonzero scalar $c_{\rm aff}$ independent of $\xi$ and $\varphi$ such that
\begin{equation}\label{EB:comparison}
 \Theta_\xi P_{s_0}\varphi=c_{\rm aff}U_{\xi,\rm raw}\varphi\quad(\varphi\in X^{\rm ram}),\qquad
 T^\circ=\mathcal B^{2m}c_{\rm aff}^{-1}P_{s_0}P,\qquad
 \Theta_\xi T^\circ e=U_\xi^\circ(Pe)\quad(e\in X).
\end{equation}
\end{proposition}
\begin{proof}
We multiply the original seed on $U_{0,\infty}\backslash G_{0,\infty}$ by a smooth compact $U(X_0)_\infty$-invariant cutoff $\chi_R$ tending to one, and write $P_{s_0,R}$ for its Poincar\'e map with the same projector and translation. The initial product integral at a fixed terminal point is
\begin{equation}\label{EB:initial-integral}
 I_R=\prod_{j<m}|\operatorname{GL}_{a_j}(R_\xi)|
 \int_{[G_0]}\cdots\int_{[G_{m-1}]}P_{s_0,R}\varphi(g_0)\prod_{j<m}\theta_j(g_j,g_{j+1})\,dg_0\cdots dg_{m-1}.
\end{equation}
We write $K_X$ for a mixed slice after applying the residual rational theta functional. Rational covariance permutes these grouped slices, so Inequality~\eqref{eq:abs-sum} bounds $\sum_X|K_X(g;\mathscr F)|$ by $CH(g)^Bp_L(\mathscr F)$ on Siegel representatives, with reduction height $H$ and Schwartz seminorm $p_L$. We leave each subsequent inclusion intact. For a short isotropic vector $e$ with $\|g_j^{-1}e\|\ll H(g_j)^{-c}$, its finite support requires $Zg_{j,f}^{-1}e\ne0$ at a chosen place. The compact Heisenberg average therefore vanishes by the modulation argument of Lemma~\ref{lem:rapid}. As in that lemma, take $s$ successive differences, each of cost $O(H(g_j)^{-c})$, fixing the source seminorm before choosing $s$. The commuting target action costs a power of $H(g_{j+1})$ at the resulting higher order. Hence
\begin{equation}\label{EB:quotient-decay}
 |\theta_j(g_j,g_{j+1})|\le C_A H(g_j)^{-A}H(g_{j+1})^{B_A}p_{L_A}(\mathscr F)\qquad(A>0).
\end{equation}
Starting with $A>B+D+1$ on the next edge and then taking each decay exponent greater than the preceding growth exponent plus $D+1$, we bound the product with the grouped sum by a constant times $\prod_i H(g_i)^{-D-1}$ over the remaining integration variables. The quotients have finite measure, so we can unfold the Poincar\'e sum and each successive grouped sum with the subsequent arrows intact. The tail where some $H(g_i)>T$ contributes $O(T^{-D})$. We remove this height cutoff before any root substitution.

By the compact central averages we impose the Gram conditions in Equations~\eqref{EB:affine-data} and~\eqref{EB:paired-radical}. If a column before the last is deficient, its relation $v$ gives a root subgroup $I+av e_{i+1}^{\mathsf T}$ fixing the frame but with nontrivial character on the rational quotient. For a last defect at zero Gram we take $B^*=v\ell^*$, which has zero translation but nontrivial Bessel character. At rank one the last defect contradicts $D\ne0$. These averages remove all deficient frames, so Witt extension gives the basepoints of Equation~\eqref{EB:string-maps}.

At zero Gram the section of $\mathfrak R\to N_h$ is $r(a)=\operatorname{diag}(a,I,a^{-*})$. At rank one we write $a=\left(\begin{smallmatrix}a'&u\\0&1\end{smallmatrix}\right)$ and take
\[
 r(a)=n(B,0)\operatorname{diag}(a',I,a'^{-*}),\qquad
 Be_i=(\bar u_i/q)z',\quad -B^*J_Vz'=u.
\]
The multiplicative defects of $r$ lie in $\mathfrak H$. Since $\chi$ is trivial on $N_h(F)$, we unfold the flag sum by
\begin{align*}
 &\int_{[N_h]}\chi(a)^{-1}\sum_{\gamma\in\mathfrak H(F)\backslash G(F)}K(g^{-1}\gamma^{-1}x_0a;g)\,da\\
 &\quad=\sum_{\gamma\in\mathfrak R(F)\backslash G(F)}\int_{N_h(\mathbb A)}\chi(a)^{-1}K(g^{-1}\gamma^{-1}x_0a;g)\,da.
\end{align*}
For $g=h_0r(a_0)g_*$ we substitute $a=a_0u$. The argument becomes $g_*^{-1}x_0u$ and the root character factors as $\chi(a_0)^{-1}\chi(u)^{-1}$.

The null span and graph, with their measures, are independent of $u$ by Equation~\eqref{EB:root-covariance}. The next source action at $h_0r(a_0)g_*$ thus puts $g_*$ into the incoming test and leaves $h_0r(a_0)$ in a compact rational fiber. Its target action commutes with this operation. This restores the compact source hypothesis at the next cut and allows Fourier transformation in $u$ before applying the outgoing action.

At infinity take $X=Q_0\Delta u$ in Euclidean QR coordinates, $\Delta=\operatorname{diag}(\delta_i)>0$. The variables $v_{ij}=\delta_i u_{ij}$ have $du=\prod_i\delta_i^{-2(h-i)}dv$ and frequencies $\eta_i/\delta_i$ on simple roots. At zero Gram the last affine frequency has norm comparable to $1/\delta_h$. At rank one the last Gram entry $-d_*<0$ gives $\delta_h\ge\sqrt{d_*}$ and boost norm at most $2\delta_h/\sqrt{d_*}$. Compact rotations and hyperbolic dilations thus cost a fixed power of $D_*=\prod_i(1+\delta_i+\delta_i^{-1})$ at output order $L$. The partial Fourier transform of the incoming Schwartz tensor decreases arbitrarily in both pivots and frequencies. Including the null-coordinate Jacobians in $B_L$ we get
\begin{equation}\label{EB:joint-root-bound}
 p_L(\mathcal K_{\Delta,Q_0}\mathscr F)\le C_{L,A}p_{L_A}(\mathscr F)D_*^{B_L-A}\qquad(A>0).
\end{equation}
The exponent $B_L$ is independent of $A$ because no outgoing action depends on $u$.

For signature $(p,q_-)$ the two polar Gram densities are proportional to $(\det H_+)^{p-h}(\det H_-)^{q_--h}$, with $H_\pm=X_\pm^*X_\pm$. Fixing $H_+-H_-$ and taking triangular coordinates for $H_++H_-$ gives Jacobian proportional to $\prod_i\delta_i^{4(h-i)+1}$ before the root substitution. Thus each null pivot contributes a fixed power of $\delta_i$. At rank one the last factor is $\delta_h(\delta_h^2-d_*)^{p-h}(\delta_h^2+d_*)^{q_--h}d\delta_h$, locally integrable since $p,q_-\ge h$. Taking $A$ large in Inequality~\eqref{EB:joint-root-bound}, each contraction $\mathcal C_j$ differs from its truncation to pivots in $[T^{-1},T]$ by
\begin{equation}\label{EB:stage-tail}
 p_L((\mathcal C_j-\mathcal C_{j,T})\mathscr F)\le C_{L,D}T^{-D}p_{L'}(\mathscr F).
\end{equation}
The finite supports of Lemma~\ref{EB:finite-support} have common compact support and open periods after reduction. Choosing the seminorm orders backward and telescoping the successive contractions, we obtain convergence of the ordered stages. The quotient-height bound in Inequality~\eqref{EB:quotient-decay} identifies their limit with the original iterated integrals. In every stage $\chi_R$ depends on the initial source coordinate only.

For a rational graph, character orthogonality followed by unfolding gives
\[
 \int_{[L]}\int_{[L^*]}\sum_{x,y\in L(F)}\psi(v(x-y))\mathscr F(x+u,y+u)\,dv\,du
 =\nu_{L^*}\int_{L(\mathbb A)}\mathscr F(z,z)\,dz,
\]
where $\nu_{L^*}$ is the dual quotient mass. We write $\nu_{\rm fix}$ for the product of these masses, the original theta-functional normalization ratios and the fixed central and root measures. On each finite fiber this graph integral acts by Equation~\eqref{EB:affine-Fourier}. Induction on the cuts therefore gives the same signed finite tensor as Proposition~\ref{EB:reference-coeff} before any differentiation. A rational change of positive frame acts on the adjacent value spaces by inverse matrices, which cancel in the common contraction. The real tensor is consequently independent of the finite class tuple and of $\xi$, whose archimedean weight is zero.

We write $S_j=\bigotimes_\tau S_{\lambda_{j,\tau}}$, let $v_+$ be the lower terminal unit highest vector, and let $F_R(v;Z)$ be the Bargmann image of the joint real contraction against $\chi_RW_B$ and source value $v$. By Equation~\eqref{EB:Fischer-entries} the rectangular Schur entries for each prescribed weight form orthogonal matrix units. Compact averaging at a common node replaces $E_{ab}$ by $\delta_{ab}I/\dim V_j$ on its value module $V_j$, contracting the two indices. Theorem~\ref{A3:thm:common-branch} leaves one terminal branch, and Equation~\eqref{eq:compact} cancels the last compact dimension. The multiplicity-free rectangular Cauchy decomposition and the full weights in Equation~\eqref{EB:ar:diagrams} therefore select only the line of
\[
 \mathcal Q(v;Z)=v_+^* B_{\rm br} S_{m-1}(Z_{m-1})\cdots S_0(Z_0)v .
\]
For an orthonormal source basis $(e_a)$, distinct paths of matrix indices are Fischer orthogonal and $B_{\rm br}B_{\rm br}^*$ is a positive scalar multiple of the identity. Hence $\mathcal Q$ has nonzero norm and the projection coefficient equals
\begin{equation}\label{EB:real-scalar}
 \gamma_R=\frac{\sum_a(\mathcal Q(e_a;Z),F_R(e_a;Z))_{\rm F}}
                  {\sum_a\|\mathcal Q(e_a;Z)\|_{\rm F}^2}.
\end{equation}
The Fischer pairing weights $[Z^\alpha]$ by $\alpha!$, exactly the ordinary derivatives defining $U_{\xi,\rm raw}$. Changing to the marked coordinates costs $\kappa_{\rm jet}=\prod_{j<m,\tau}\tau(\pi_M j_*)^{-|\lambda_{j,\tau}|}$. With Equation~\eqref{EB:branch-scalar} we conclude
\begin{equation}\label{EB:cutoff-comparison}
 \Theta_\xi P_{s_0,R}\varphi=c_R U_{\xi,\rm raw}\varphi,\qquad
 c_R=\eta_{h_*}c_N C_{\rm hom}\nu_{\rm fix}\kappa_{\rm jet}\gamma_R.
\end{equation}
The same $c_R$ works for every vector, label and coordinate, even when it vanishes.

For $8r^2<A\le r^8$ the bound $(2/\|g\|)^A$ in Lemma~\ref{b-new:coefficient} is integrable by Cartan volume growth. Absolute unfolding and dominated convergence give $P_{s_0,R}\varphi\to P_{s_0}\varphi$ in $L^1$. By Inequality~\eqref{EB:quotient-decay} the lower lift converges in each terminal coordinate. Corollary~\ref{b-new:rank} and Theorem~\ref{thm:direct} give $\varphi_0,\ell$ with
\[
 c_R\ell(U_{1,\rm raw}\varphi_0)=\ell(\Theta_1P_{s_0,R}\varphi_0)
 \longrightarrow \ell(\Theta_1 P_{s_0}\varphi_0)\ne0 .
\]
Thus $\ell(U_{1,\rm raw}\varphi_0)\ne0$ and $c_R$ tends to a nonzero $c_{\rm aff}$. Taking this limit in every coordinate of Equation~\eqref{EB:cutoff-comparison} proves Equation~\eqref{EB:comparison}.
\end{proof}

\section{Simultaneous divisibility and reference height}\label{sec:proofB}
For a full finite free sublattice $L\subset M$ of a finite free valuation-ring module, write $\operatorname{col}(M/L)$ for the valuation of its basis determinant in a basis of $M$.
\begin{lemma}[Pullback of a lattice]\label{lem:pullback-colength}
If $E:M_0\to M$ is a map of finite free modules, then $K=E^{-1}L$ is finite free and
\begin{equation}\label{eq:pullback-colength}
 \operatorname{col}(M_0/K)=\operatorname{col}((L+EM_0)/L)\le\operatorname{col}(M/L).
\end{equation}
For square integral matrices $U,V$ and a nonzero integral scalar $c$, put $\ell_{(c)}(U)=\operatorname{col}(M/(UM+cM))$. Then $\ell_{(c)}(UV)\le\ell_{(c)}(U)+\ell_{(c)}(V)$, including singular matrices.
\end{lemma}
\begin{proof}
The finitely generated module $M'=L+EM_0$ is free by Smith reduction. Thus $(x,y)\mapsto Ex+y$ splits from $M_0\oplus L$ onto $M'$, with kernel isomorphic to $K$. The first assertion follows by additivity of colength from $M_0/K\simeq M'/L\subset M/L$. For the second, multiplication by $U$ induces a surjection
\[
 M/(VM+cM)\longrightarrow (UM+cM)/(UVM+cM).
\]
We add the colength of $UM+cM$ in $M$.
\end{proof}

We put $N=N_{\rm lev}=q$. We use the coefficient expansion of Proposition~\ref{EB:reference-coeff}, the ordinary derivatives of Theorem~\ref{cm:hyp:cm-product}, and the terminal map of Equation~\eqref{EB:branch-scalar}. We write $M_p$ for the integral source value lattice in the transported frames of Section~\ref{sec:cm}, and $v_\iota$ for the minimum entry valuation in the corresponding source or terminal gauge, normalized by $v_\iota(p)=1$. The gain is the function in Equation~\eqref{eq:gain}, and we take the allowances
\begin{equation}\label{EB:ar:allowances}
 \begin{gathered}
 \mathscr P=\{p<x_1:\chi_{-d}(p)\ne1\}\cup\{N\},\qquad
 \operatorname{loss}(p)=\frac{faL^2}{p}
 \begin{cases}m,&p\equiv\pm1\pmod m,\\1,&p\not\equiv\pm1\pmod m,
 \end{cases}\\
 E_p=2\operatorname{loss}(p)\quad(p<x_1,\ \chi_{-d}(p)\ne1),\qquad
 E_N=2mfb,\qquad E_p=0\quad(p\notin\mathscr P).
 \end{gathered}
\end{equation}
We set $\operatorname{loss}(p)=0$ outside the displayed nonsplit range. With $L_1=\log x_1$, the factorial and residue-class counts give
\begin{align}
 \frac X2\sum_{p\le X}\frac{\log p}{p}
 &\le\sum_{p\le X}\lfloor X/p\rfloor\log p
 \le\log(\lfloor X\rfloor!)\le X\log X,
 \label{EB:ar:prime-sum}\\
 \sum_pE_p\log p
 &\le200faL+8faL^2L_1(1+L_1)+4faL^2L_1
 =o(faL^3)\le u,\notag\\
 \sum_{p\in\mathscr P}\log p&\le x_1L_1+25mL\le b.
 \label{EB:ar:budget}
\end{align}
For the second line we used $mc\le2p$ when $p=mc\pm1$, at most two such primes per $c$, $\log N\le25mL$, $m^2\le4x$, and $L_1^6\le L$.

We set $t_p=0$ outside the nonsplit range $p<x_1$. Inside it put $r_p=\lceil\log_p m\rceil$, $o_0=\operatorname{ord}_{q_0}(-p)$, and
\begin{equation}\label{EB:ar:collisions}
 j_p=\lceil2mfa/p\rceil,\qquad
 \operatorname{coll}(p)=
 \sum_{\substack{\tau\in A,\ e\ge1\\
 \chi_{-d}(p^e)\ne1,\ [-p^e]\tau\in A}}a/p^e.
\end{equation}
At $p=d$ we have $-d\equiv9241\bmod q_0$ of order two. More generally $-p^e\equiv1\bmod8$ requires $e$ odd, so a collision requires odd $o_0\mid e$. For the first collision exponent $e_0$ the geometric sum gives
\begin{equation}\label{EB:ar:collision-bound}
 \operatorname{coll}(p)\le\frac{|A|a}{p^{e_0}(1-p^{-1})}
 \le\frac{2fa}{\varphi(q_0)p^{e_0}},\qquad
 m\operatorname{coll}(p)\le j_p.
\end{equation}
Call $p$ \emph{effective} if $t_p=\max\{0,\lceil m\operatorname{coll}(p)+faL^2/p-E_p\rceil\}>0$. Then $t_p\le j_p$. If $p\equiv\pm1\bmod m$ or $e_0>r_p$, we have $m\operatorname{coll}(p)\le\operatorname{loss}(p)$, using $p^{e_0}\ge mp$ in the second case. Thus an effective prime is inert with $p\not\equiv\pm1\bmod m$ and $o_0\le r_p$ odd. Only these primes will require a Hecke operator.

\subsection{Nonsplit derivatives}
For the nonsplit primes we use the marked curve and CM quotients of Section~\ref{cm:sec:cm-curve}. We put
\[
 (\pi_p,q)=\begin{cases}(p,p^2),&p\text{ inert},\\(\sqrt{-d},d),&p=d,\end{cases}
 \qquad \rho_p=\frac{v_p(\pi_p)}{q-1},\qquad
 \gamma_p=\frac1{p-1}-\rho_p.
\]
Here $p\ge13$, $p\nmid q_1$, and $v_p(p)=1$. The coordinate change costs $\rho_p$ per derivative.

By Proposition~\ref{cm:prop:marked-series}, the local CM endomorphisms act integrally in the marked parameter $Y$. We extend the endomorphisms to the local CM integers by coefficientwise continuity. We take
\[
 T(z)=\frac1{q-1}\sum_{\zeta^{q-1}=1}\zeta^{-1}Y(\zeta z),\qquad
 T(\zeta z)=\zeta T(z).
\]
The linear term in $Y$ is one, so $Y$ is an integral series in $T$, and $T(z)=z+O(z^q)$. In the coordinate $T$ the endomorphism for $\pi_p$ has terms only in degrees congruent to $1\bmod(q-1)$. Its reduction has zero linear coefficient and inseparable degree at most $q$, so its first nonzero coefficient occurs in degree $q$. We therefore have
\[
 [\pi_p](T)=\pi_p T+B_1T^q+\sum_{i\ge2}B_iT^{1+i(q-1)},\qquad B_1\in\OO_p^\times.
\]
We choose $\varpi^{q-1}=-\pi_p/B_1$ and put $U(z)=T(\varpi z)/\varpi$. The identity for $[\pi_p]$ gives
\[
 \frac{U(\pi_p z)}{\pi_p}=U-U^q+\sum_{i\ge2}c_iU^{1+i(q-1)},
 \qquad c_i=\frac{B_i\varpi^{i(q-1)}}{\pi_p}\in\pi_p\OO_p.
\]
For each $h>1$, comparison of coefficients solves for $[z^h]U$ with multiplier $\pi_p^{h-1}-1\in\OO_p^\times$ in terms of smaller coefficients. Thus $U$ is integral. Reducing the identity gives $U-U^q=z$, whose unique solution with zero constant term is
\begin{equation}\label{EB:ar:formal-scaling}
 U\equiv\sum_{i\ge0}z^{q^i}\pmod{\pi_p}.
\end{equation}

Write $g=-\log\theta$ and let $g^\flat$ consist of its terms of degrees $p+1\bmod(q-1)$. We use the even CM quotient
\[
 R(X(z))=\exp(qg(z)-g(\pi_pz)),\qquad \deg R\le(q-1)/2,\quad R(0)=1.
\]
For $3\le h<q$, the identity $g''-g''(0)=X$ and $T=z+O(z^q)$ give $h(h-1)g_h\in\OO_p$. If $p$ is inert, $v_p(h(h-1))\le1$ and $v_p(q-\pi_p^h)\ge2$. If $p=d$, then $h<p$ and $v_p(q-\pi_p^h)\ge1$. At $h=2$ we have $q-\pi_p^2=0$ in the inert case. In the ramified case $q-\pi_p^2=2p$ and $v_p(g_2)\ge-1/2$ by Lemma~\ref{cm:lem:theta-hurwitz}. Consequently
\[
 (q-\pi_p^h)g_h\in\pi_p\OO_p\quad(2\le h<q).
\]
Since $v_p(\pi_p^j/j!)\ge v_p(\pi_p)$ for $j\ge1$, the quotient $R(X)$ equals one modulo $\pi_p$ through degree $q-1$ in $T$. As $X=T^2+O(T^3)$, successive comparison of the coefficients of $T^{2i}$ for $1\le i\le(q-1)/2$ gives $R-1\in\pi_p X\OO_p[X]$. Its logarithm is in $\pi_p\OO_p[[T]]$.

We separate the same congruence class in the logarithm and in the unit quotients. Since $\zeta\bar\zeta=\zeta^{p+1}$ for the roots of unity in the local CM ring,
\begin{align*}
 g^\flat-g&=-\frac1{q-1}\sum_\zeta\zeta^{-p-1}
       (\zeta^{p+1}g(z)-g(\zeta z)),\\
 \exp(g^\flat-g)&=\prod_\zeta
 \left(\frac{\theta(\zeta z)}{\theta(z)^{\zeta\bar\zeta}}\right)^{-\zeta^{-p-1}/(q-1)}
 \in1+T\OO_p[[T]].
\end{align*}
We used the integral CM quotients and the integral binomial series for the exponents $-\zeta^{-p-1}/(q-1)\in\mathbb Z_p$. Projecting the logarithm of $R$ to the congruence class $p+1$ gives
\[
 qg^\flat(z)-g^\flat(\pi_p z)=\pi_p(\lambda T^{i_0}+T^{i_0+q-1}H(T)),
 \quad i_0=\begin{cases}p+1,&q=p^2,\\2,&q=p,\end{cases}
 \quad \lambda,H\text{ integral}.
\]

We put $C_p=\varpi^{p+1}/p$, $G=-g^\flat(\varpi z)/C_p$ and $c_0=-\pi_p\varpi^{i_0}/(qC_p)$. We have $v_p(C_p\pi_p)=1/(p-1)$ and $c_0\in\OO_p^\times$. The last equation becomes
\[
 G(z)-q^{-1}G(\pi_p z)
 =c_0\{\lambda U(z)^{i_0}+\varpi^{q-1}U(z)^{i_0+q-1}H(\varpi U(z))\}.
\]
The coefficient multipliers $1-\pi_p^h/q$ on the retained degrees are units congruent to one modulo $\pi_p$, except for the degree two ramified multiplier, which equals two. Thus $G$ is integral and
\[
 G\equiv c_0\lambda\begin{cases} U^{p+1},&q=p^2,\\U^2-z^2/2,&q=p,\end{cases}\pmod{\pi_p}.
\]
By Equation~\eqref{EB:ar:formal-scaling}, the exponents occurring in $G\bmod\pi_p$ are $(p^e+1)p^i$ with $i\ge0$ and $e\in I_p$, where $I_p$ is the set of positive odd integers in the inert case and of nonnegative integers in the ramified case. Indeed the exponents in $U^{p+1}$ are $p^{2j+1}+p^{2h}$, and those in $U^2$ are $p^j+p^h$.

Since $v_p((C_p\pi_p)^j/j!)=j/(p-1)-v_p(j!)\ge0$, we can absorb any error in $G$ divisible by $\pi_p$ into an integral exponential. Combining with the preceding integral expression for $\exp(g^\flat-g)$, we find
\begin{equation}\label{EB:ar:theta-normal}
 \theta(\varpi z)=W_1(z)\exp\left(C_p\sum_{e\in I_p,i\ge0}\lambda_{ei}z^{(p^e+1)p^i}\right),
 \qquad W_1,\lambda_{ei}\text{ integral}.
\end{equation}

For the coherent product in Hom coordinates, we take the prime-to-$p$ frame of Theorem~\ref{cm:hyp:cm-product}. Write $a_{i,\tau}=\overline{\tau(u_i)}$ for its entries, where $u_i=w_i/(b_0k_0)$ and $b_0k_0$ is prime to $p$. Equation~\eqref{cm:eq:cm-frame} gives the first identity below. At inert primes Frobenius conjugates $K$ for odd $e$, and at $d$ conjugation on $K$ is trivial modulo $\pi_p$. In both cases it raises the cyclotomic root to the power $p^e$. Hence, for $e\in I_p$,
\[
 \sum_i m_i\overline{a_{i,\tau}}a_{i,\sigma}=\delta_{\tau\sigma},\qquad
 a_{i,\tau}^{p^e}\equiv\overline{a_{i,[-p^e]\tau}}\pmod{\pi_p}.
\]
With $\ell_{i,ba}=\sum_\tau a_{i,\tau}Z_{\tau,ba}$, we get
\begin{equation}\label{EB:ar:hom-contraction}
 \sum_{i,b,a}m_i\ell_{i,ba}^{p^e+1}\equiv
 \sum_{\tau,b,a}Z_{\tau,ba}^{p^e}Z_{[-p^e]\tau,ba}
 =\Gamma_e(Z)\pmod{\pi_p}.
\end{equation}
The same congruence holds for the $p^j$-th powers, since $m_i$ are integers. The common marked scalar is a unit at $p$, so it only changes the integral coefficients $\lambda_{ei}$. We substitute Equation~\eqref{EB:ar:theta-normal} in the product formula of Equation~\eqref{cm:eq:cm-general-product} and absorb all errors divisible by $C_p\pi_p$. Thus, for each fixed transported frame,
\begin{equation}\label{EB:ar:hom-normal}
 F(\varpi Z)=W(Z)\exp\left(C_p\sum_{e\in I_p,i\ge0}\lambda'_{ei}\Gamma_e(Z)^{p^i}\right),
 \qquad W,\lambda'_{ei}\text{ integral}.
\end{equation}
The exponential is independent of the coherent translate in this frame. The integral weights, including the inverse class volumes of Proposition~\ref{EB:reference-coeff}, therefore preserve Equation~\eqref{EB:ar:hom-normal} under the sum defining $U_\xi^\circ$ in every admissible orientation.

At a stage we write $\tau'=[-p^e]\tau$, $c_\tau=c_{j,\tau}$, $l_\tau=l_{j,\tau}$ and $B=\sum_\tau(a_\tau+l_\tau)$. For a set $S\subseteq\Phi$ we take $a_\tau^\circ=a_\tau1_{\tau\notin S}$ and define
\begin{align}
 d_{\tau e}(S)&=\min(a_\tau^\circ/p^e,a_{\tau'}^\circ+c_{\tau'})+c_\tau/p^e+\min(l_\tau/p^e,l_{\tau'}),\\
 D_{pj}(S)&=\gamma_pB-v_p(\pi_p)\sum_{e\in I_p,\tau}d_{\tau e}(S)
              -fn_{j+1}^3(1+\log_p\max(B,1)).\label{EB:ar:jet-cost}
\end{align}
For each height $h$ and target row $b$ we assign a nonnegative integer charge $w_{\tau hb}$. We require $w_{\tau,1,b}+w_{\tau',h',b}\ge1$ for $e\in I_p$ whenever a removed source singleton is paired with any target column, or a retained source singleton is paired with a removed target singleton. We write $c(I')$ for the sum of the box charges of a target filling $I'$.

\begin{proposition}\label{EB:ar:jet}
For the Schur derivatives of a product satisfying Equation~\eqref{EB:ar:hom-normal}, the entry with target filling $I'$ has valuation at least $D_{pj}(S)-c(I')$.
\end{proposition}
\begin{proof}
For each height $h$ start with the first $h$ integral source directions. A linear form on these directions admits a basis with at most one nonzero coefficient, by pivoting on a coefficient of least valuation. Making this coefficient divisible by $\eta$ therefore costs at most $v_p(\eta)$ in determinant valuation. For $P=p^e$ the congruence
\[
 \sum_a z_a^Pt_a\equiv\left(\sum_a z_a t_a^{1/P}\right)^P\pmod{\pi_p}
\]
over the extended valuation ring lets us kill a pairing by scaling a source pivot by $\pi_p^{1/P}$ or a target pivot by $\pi_p$. We impose these conditions successively for $P\le B$. Previous congruences persist on sublattices, including when the two spans coincide, since Frobenius is additive modulo $\pi_p$.

For a retained singleton source, we scale its direction or eliminate the pairing on every retained target column span. Taking the cheaper choice costs at most $v_p(\pi_p)\min(a_\tau^\circ/P,a_{\tau'}^\circ+c_{\tau'})$ with multiplicities. Against a singleton target, one source pivot per higher column costs at most $v_p(\pi_p)c_\tau/P$. For two higher columns we scale all source or all target directions at cost $v_p(\pi_p)\min(l_\tau/P,l_{\tau'})$. This accounts for the three terms of $d_{\tau e}(S)$.

We write the resulting source directions at height $h$ as $\beta_{\tau hk}$ and substitute
\[
 Z_{\tau,ba}=\sum_{h,k}p^{w_{\tau hb}}\beta_{\tau hk,a}U_{\tau hbk}.
\]
Every term of $\Gamma_e$ through degree $B$ is divisible by $\pi_p$, either by the imposed congruences or by a box charge. Equation~\eqref{EB:ar:hom-normal} is consequently integral through degree $B$ after the substitution. At most $fn_{j+1}^3$ variables occur. For each monomial $U^\alpha$ of degree $B$, Legendre's formula gives
\[
 v_p(\alpha!)\ge\frac{B}{p-1}-fn_{j+1}^3(1+\log_p\max(B,1)).
\]
For a determinant of $h$ derivatives, a change of its $h$ source directions by $C$ multiplies the determinant by $\det C$, by multilinearity and alternation. If a row of the column has charge $w$, its derivative contributes $p^w$, while the substitution $Z\mapsto\varpi Z$ contributes $\varpi$ per box. We write $d_C$ for the product of the direction-change determinants, including their column multiplicities. The derivative after substitution thus has the scalar $d_Cp^{c(I')}\varpi^B$ relative to the original derivative. Using the factorial estimate, we obtain the lower bound
\begin{align*}
 v_p(\text{original derivative})
 &\ge\gamma_p B-fn_{j+1}^3(1+\log_p\max(B,1))\\
 &\quad-v_p(d_C)-c(I')\\
 &\ge D_{pj}(S)-c(I').
\end{align*}
To recover the source entries, we use the integral standard bitableau basis of Section~\ref{sec:branching}. If some coefficient had valuation below the displayed bound, we could divide by a coefficient of least valuation and reduce modulo the maximal ideal. The resulting nonzero standard-bitableau polynomial would vanish at every point of the infinite residue field by the evaluation bound, a contradiction.
\end{proof}

For inert $p<x_1$ let $\operatorname{coll}(p,S)$ count the collisions of retained singletons. Then
\begin{equation}\label{EB:ar:ordinary-step}
 D_{pj}(S)\ge\operatorname{gain}(p)/m-\operatorname{coll}(p,S)+|A\cap S|a/x_1-faL^2/(pm).
\end{equation}
Indeed, $\gamma_p=\sum_{e\text{ odd}}p^{-e}$. Subtracting the first and third minima in Equation~\eqref{EB:ar:jet-cost} from $(a_\tau+l_\tau)/P$ leaves
\[
 (a_\tau-a_\tau^\circ)/P+(a_\tau^\circ/P-a_{\tau'}^\circ-c_{\tau'})_+
                  +(l_\tau/P-l_{\tau'})_+,\qquad P=p^e .
\]
For $P<x_1$, Inequality~\eqref{EB:ar:row-bounds} permits the replacements $c_{\tau'}\mapsto\kappa_{\tau'}$, $l_{\tau'}\mapsto k\kappa_{\tau'}$ at cost at most $2x^{60}$, with $l_\tau\ge k\kappa_\tau$. A retained collision costs at most $a/P$. Each removed singleton contributes $a/P=(a/P-\kappa_{\tau'})_++\min(a/P,\kappa_{\tau'})$, with minimum at least $a/x_1$ for $e=1$. These positive parts account for the gain in Equation~\eqref{eq:gain}, which vanishes termwise for $P\ge x_1$. The remaining costs sum to at most
\[
 f(b+x^{60})p/(p^2-1)+2fx^{60}(1+\log_p x_1)+fn_{j+1}^3(1+\log_p\max(B,1))
 =o(fa/(pm)),
\]
since $mb/a=o(1)$ and $x_1x^C=o(a)$ for every fixed $C$.

For $y,H>0$, splitting the sum at $\log_d(y/H)$ gives
\[
 \sum_{e\ge0}\min(y/d^e,H)\le H(2+\log_d^+(y/H))+H/(d-1).
\]
At $p=d$, we use $v_d(\pi_d)=1/2$ and $\gamma_d=1/(2(d-1))$. The first term of Equation~\eqref{EB:ar:jet-cost} dominates $\operatorname{gain}(d)/m$. There are no collisions. For $\tau\in A$ an odd partner has $\kappa=a/x_1$, and an even partner has $\kappa\le b$, so the first deduction is $O_d(b\log x+(a/x_1)\log x_1)$ per embedding. The second is $O_d(b+x^{60})$. No two partners are in the sparse high-weight class $B$ (here $B$ denotes the set of embeddings in Section~\ref{sec:data}), so the third deduction is $O_d((ka/x_1+x^{60})\log x_1)$ per embedding. Summation over the stages gives total loss $o(fa)$. Thus the ramified jet estimate also fits $E_d$.

\subsection{The active-pair Smith bound}\label{EB:sm:sec:restrictions}
For an effective prime put $R=r_p$, $H=k-R$, $P_0=p^{o_0}$, $o=\operatorname{ord}_{q_1}(-p)$, $N_c=o/o_0$ and $Q=P_0^{N_c}$. A conjugate pair over $p$ is active if its Frobenius orbit meets $A$. With counting measure on the double cosets and $d_R=\operatorname{diag}(pI_R,I_H)$, we set
\begin{equation}\label{EB:ar:active-operator}
 Y_p=\prod_{\mathfrak l\ \mathrm{active}}p^{aN_c/2}T_{R,\mathfrak l},\qquad
 \ell_j(B)=\ell_{(p^j)}(B)=\sum_i\min(j,v_p(d_i(B))).
\end{equation}
The $d_i(B)$ are the Smith factors, with $v_p(0)=+\infty$. In the monomial evaluation bases the restriction matrices below use only the unramified completions of $E$ above $p$ and $w$ with $w^2=p$. We work over their compositum, with uniformizer $w$ and $v_w=2v_p$. Extending scalars preserves normalized lengths, and we compute residue dimensions over an algebraic closure.

\begin{proposition}\label{EB:ar:smith}
In either coefficient orientation at an effective prime,
\begin{equation}\label{EB:ar:smith-bound}
 \ell_{t_p}(Y_p^m)\le d_X\operatorname{loss}(p).
\end{equation}
\end{proposition}

The parameters satisfy
\begin{equation}\label{EB:sm:eq:3}
k,N_c,f,m,p,P_0^{2R},\log Q,\log a=a^{o(1)},\qquad
 N_c\ge m^{21},\qquad k+\log a=o(N_c),\qquad m=o(k).
\end{equation}

Indeed, the exponent of $(\mathbb Z/q_0)^\times$ is $60$, so $o_0\le15$. With $m=2^t$ and $p\not\equiv\pm1\bmod m$ we have $v_2(p^2-1)\le t$. Successive squaring gives $v_2(p^{2^j}-1)\le t+j-1$ for $j\ge1$. Since $v_2(q_1)=22t+4$, the order of $-p$ modulo $q_1$ has $2$-adic valuation at least $21t+5$. This proves that $N_c$ is even and at least $m^{21}$. The remaining bounds follow from $p^R\le pm$, $\log a\sim x^\varepsilon$ and Lemma~\ref{lem:scalebounds}.

For $G_X=U(I_k)$ at level $K_X$, the rational Cayley chart and maximal level over $p$ allow class representatives with local components one. At one active pair take $K_\pm=K_X\cap d_R^{\mp1}K_Xd_R^{\pm1}$. These require respectively the lower-left and upper-right blocks to vanish modulo $p$. The class set at $K_-$ maps to that at $K_X$ by $h\mapsto h,hd_R$. By Lemma~\ref{lem:free-refinement} the fibers exhaust the parahoric cosets at both ends. Thus the valency, counting every edge, equals
\begin{equation}\label{EB:sm:eq:4}
n_G=\frac{|\mathrm{GL}_k(\mathbb F_Q)|}
 {|\mathrm{GL}_R(\mathbb F_Q)|\,|\mathrm{GL}_H(\mathbb F_Q)|\,Q^{RH}}.
\end{equation}
For an edge $g_x\beta d_R=\gamma g_yu$, we write $g_t=\beta^{-1}$ and $g_o=\gamma^{-1}\beta d_R=u$ at the marked factor. Thus $\gamma^{-1}=g_od_R^{-1}g_t$. The frames $g_t^T$ and $g_o$ exhaust the Grassmannian lists at their respective vertices.

The $N_c$ returns to $1\bmod q_0$ alternate physical halves and have Frobenius step $P_0$. We set
\[
 V(a)=\bigotimes_{i\in\mathbf Z/N_c}\operatorname{Sym}^a(\mathcal O^k).
\]

On ordinary polynomial columns, $\rho_a(g)F(X)=F(g^TX)$. The simultaneous action $\rho(g)$ uses the successive unramified Frobenius lifts of $g$ on even letters and of $g^{-T}$ on odd letters. The value action is the transpose of this polynomial action applied to $\gamma^{-1}$, and the value basis is the monomial evaluation basis. Changing coefficient orientation shifts the initial return and gives the same formulas. We take $D$ diagonal with entry $w^{\operatorname{dep}(\beta)}$, where depth is the degree in the last $H$ coordinates on even letters and the first $R$ on odd letters. Directly from these exponents,
\[
 p^{aN_c/2}\rho(d_R^{-1})=D^2.
\]

The edge matrix of the normalized operator is therefore
\begin{equation}\label{EB:sm:edge}
(\rho(g_o)D^2\rho(g_t))^T\otimes u_e,
\end{equation}
where $u_e$ is the spectator isomorphism on evaluation values. At the other components over $p$ the class equation gives $\gamma^{-1}=u$, so $u_e$ and its inverse are integral. We denote the integral edge module by $\mathcal E$ and assemble the two restriction maps from
\[
 \mathcal R_o(e)=D\rho(g_o^T),\qquad
 \mathcal R_t(e)=D\rho(g_t),
\]
with identities on spectators and the edge indexing. We write their Smith factorizations as $Q_oD_1,Q_tD_2$, with $Q_o,Q_t$ primitive column matrices. Each map is injective over the fraction field, as one incident edge suffices at each vertex.

We put
\[
 B_a=\operatorname{diag}\left(\prod_i\binom a{\beta_i}^{-1}\right),
 \qquad W=\bigoplus_e(B_a\otimes u_e),\qquad A_0=Q_t^TW.
\]

The symmetric tensor pairing gives $\rho(g)^TB_a=B_a\rho(g^T)$ on independent natural factors and hence on the simultaneous action. It commutes with $D$. With $B_a$ on the source meaning its direct sum and the identity on spectators, Equation~\eqref{EB:sm:edge} gives exactly
\begin{equation}\label{EB:sm:eq:6}
T_{\rm norm}=p^{aN_c/2}T_{R,\mathfrak l}
 =D_2^T(A_0Q_o)D_1B_a^{-1}.
\end{equation}

Legendre's formula gives
\begin{equation}\label{EB:sm:eq:7}
v_w(B_a)\ge -O(N_ck\log(a+2)),\qquad B_a^{-1}\text{ integral},
 \quad v_w(W)\ge -O(N_ck\log(a+2)),\quad W^{-1}\text{ integral}.
\end{equation}

At each vertex let $F^b$ consist of the residue polynomials of multidegree $(a,\ldots,a)$ vanishing to order $b$ on every simultaneous shallow plane. A change of chart representative preserves that plane modulo $p=w^2$, so conjugation by $D$ preserves the integral lattice in both directions. In shallow and deep coordinates $u,y$, a restriction $f(u,wy)$ divisible by $w^b$ has unscaled coefficients in $w^{b-j}\mathcal O$ in deep degree $j<b$. Thus the reduction of the inverse image of $w^b\mathcal E$ lies in $F^b$. In a Smith basis with exponents $s_i$ this yields
\begin{equation}\label{EB:sm:restriction-filtration}
 \sum_i s_i=\sum_{b\ge1}\#\{i:s_i\ge b\}\le\sum_{b\ge1}\dim F^b .
\end{equation}
We compute the last sum using the affine Grassmannian chart. Over the function field of all shallow coordinates, write its $Q^{RH}$ distinct points as
\begin{equation}\label{EB:sm:chart}
 y_i=\begin{cases}Z^{[P_0^i]}u_i,&i\text{ even},\\
 -(Z^{[P_0^i]})^Tu_i,&i\text{ odd},\end{cases}
 \qquad Z\in M_{H,R}(\mathbb F_Q).
\end{equation}
The independent $u_i$ distinguish the points. Over the perfect closure $K_{\rm sh}$ of the shallow function field, write $I$ for their ideal and $n=N_ck/2$ for the number of deep variables. The point ideals are comaximal, so $F^b$ maps into $I^b$.

For each letter $i$ and odd $h<2R$, substitution of Equation~\eqref{EB:sm:chart} gives
\begin{equation}\label{EB:sm:chart-rel}
 u_{i+h}^Ty_i^{[P_0^h]}+y_{i+h}^Tu_i^{[P_0^h]}=0.
\end{equation}
We read indices modulo $N_c$, using $Z^{[Q]}=Z$. The $R$ generic shallow vectors from the opposite letters give independent linear forms on $y_i$. The highest-degree forms in Equation~\eqref{EB:sm:chart-rel} are their powers of orders $P_0,P_0^3,\ldots,P_0^{2R-1}$ after taking roots in the perfect coefficient field.

For even $i$, the $R$ vectors $u_{i+2j}^{[P_0^{2R-2j}]}$, $1\le j\le R$, form a basis of the shallow space. Writing
\[
 u_i^{[P_0^{2R}]}=\sum_{j=1}^R c_j u_{i+2j}^{[P_0^{2R-2j}]}
\]
and multiplying by $Z^{[P_0^{i+2R}]}$, we obtain
\[
 y_i^{[P_0^{2R}]}-\sum_{j=1}^R c_j y_{i+2j}^{[P_0^{2R-2j}]}=0.
\]
Its leading terms furnish the remaining $H-R$ independent coordinate powers of order $P_0^{2R}$. Thus after a linear change within each deep block we have powers $Y_\alpha^{d_\alpha}$ in the highest-total-degree ideal of $I$, with
\begin{equation}\label{EB:sm:chart-exponents}
 \prod_{\alpha=1}^n d_\alpha=Q^{RH},\qquad
 \sum_{\alpha=1}^n d_\alpha^{-1}=\frac{N_c}{2}
 \left(2\sum_{j=0}^{R-1}P_0^{-(2j+1)}+(k-2R)P_0^{-2R}\right).
\end{equation}
Indeed each pair of letters contributes two copies of the odd powers and $H-R=k-2R$ copies of the last power.

For $J=(Y_\alpha^{d_\alpha})_\alpha$ we have $J^b\subseteq\operatorname{gr}I^b$. Dividing each exponent by $d_\alpha$ with remainder and counting quotients of sum below $b$, we find
\[
 \dim K_{\rm sh}[Y]/J^b=Q^{RH}\binom{b+n-1}{n}=\dim K_{\rm sh}[Y]/I^b ,
\]
by additivity at the distinct points. Thus $\operatorname{gr} I^b=J^b$. This ideal respects each separate deep degree. In each such multidegree choose an injective coordinate projection on its component over $K_{\rm sh}$ in the original variables. The projected coefficients are polynomials of the complementary shallow degrees. Counting their monomials and summing over $b$ gives, for the set $\mathcal M$ of all monomials of degree $a$ in each letter,
\[
 \sum_{b\ge1}\dim F^b\le\sum_{\beta\in\mathcal M}\sum_{\alpha=1}^n
 \lfloor\beta_\alpha/d_\alpha\rfloor
 \le \frac ak\dim V(a)\sum_{\alpha=1}^n d_\alpha^{-1}.
\]
The last inequality uses symmetry of the $k$ coordinates in each letter. Applying Equation~\eqref{EB:sm:restriction-filtration} at every vertex and spectator copy, and using $v_p=v_w/2$ for both restrictions, gives
\begin{equation}\label{EB:sm:eq:8}
 \frac{v_p(\det D_1)+v_p(\det D_2)}{d_X}
 \le \frac{N_ca}{2k}
 \left(2\sum_{j=0}^{R-1}P_0^{-(2j+1)}+(k-2R)P_0^{-2R}\right).
\end{equation}

For the adjacent shallow and deep root variables $X_s,Y_s$, interchanging the shallow/deep positions on odd letters, we put $A_s=P_0^{[s-i]_{N_c}}$ and
\begin{equation}\label{EB:sm:defect}
\delta_i(\beta)=\frac{Q\beta(Y_i)+\sum_{s\ne i}A_s\beta(Y_s)-\sum_s A_s\beta(X_s)}{Q-1}.
\end{equation}

We write $\Lambda=\mathrm{GL}_R(\mathbb F_Q)\times\mathrm{GL}_H(\mathbb F_Q)$. An integral vector is tight at precision $b$ if, after every integral lift of the simultaneous block Levi action, its coefficients with $\delta_i>3b$ lie in $w^b\mathcal O$, for all $i$. For residue vectors we define $S_h$ by the analogous exact support condition at cutoff $h$ under all finite $\Lambda$-actions. We impose these conditions on every edge and spectator copy.

\begin{lemma}\label{EB:sm:lem:tight}
Every column of $Q_o,Q_t$ is tight at every precision.
\end{lemma}

\begin{proof} Saturation means that a column is the restriction of a rational polynomial integral in all the scaled charts at its vertex. We apply any allowed Levi action and fix the exponents outside the adjacent root, absorbing their powers of $w$. On the odd binary factors the alternating form identifies the contragredient with the natural action up to a determinant unit. Swapping the two root positions and changing a sign realizes this identification. We obtain a binary polynomial of degrees $n_s$ integral on the rescaled neighborhoods of all $Q+1$ simultaneous Frobenius projective points.

We fix $i$. In affine ratios $T_s=Y_s/X_s$ we put
\[
 F_\alpha(t)=[Z^\alpha]f(t,\ (t^{A_s}+Z_s)_{s\ne i}),\quad
 D_\alpha=\sum_s A_sn_s-2\sum_{s\ne i}A_s\alpha_s .
\]

The opposite chart gives $F'_\alpha$. Direct expansion of $T_s^{-1}$ gives the transition
\begin{equation}\label{EB:sm:eq:10}
F_\alpha(t)=\sum_{\gamma\le\alpha}(-1)^{|\gamma|}
 \prod_{s\ne i}\binom{n_s-\gamma_s}{\alpha_s-\gamma_s}
 t^{\sum_s A_sn_s-\sum_{s\ne i}A_s(\alpha_s+\gamma_s)} F'_\gamma(1/t).
\end{equation}

Both Gauss valuations are at least $-|\alpha|-D_\alpha/(Q+1)$. We prove this by induction on $|\alpha|$. The previously bounded terms $\gamma<\alpha$ have strictly greater valuation than that bound, because $2A_s<Q+1$ for $s\ne i$. If the minimum $v$ of the two valuations violates the bound, the leading reductions in Equation~\eqref{EB:sm:eq:10} give a nonzero section of $\mathcal O_{\mathbf P^1}(D_\alpha)$. At a Teichmüller lift $[\lambda]$, the polynomial $w^{|\alpha|}F_\alpha([\lambda]+wT)$ is integral. Thus the section has multiplicity at least $\max(0,-v-|\alpha|)$ at each of the $Q+1$ points, including infinity in the opposite chart. This contradicts the degree. When the degree is negative there is no nonzero section to begin with.

For prescribed deep exponents $l_s$, we set $\bar l=(l_s)_{s\ne i}$. Inverting the affine substitution, each contribution with $\alpha\ge\bar l$ to the scaled coefficient uses the coefficient of $t^{l_i-\sum_{s\ne i}A_s(\alpha_s-l_s)}$ in $F_\alpha$, with an integer multiplier and $w^{\sum l_s}$. The zero chart and the Gauss bound give, respectively, valuations at least
\[
 \sum_{s\ne i}(A_s-1)(\alpha_s-l_s),\qquad
 l_i-D_{\bar l}/(Q+1)-|\alpha-\bar l|.
\]

Since $l_i-D_{\bar l}/(Q+1)=(Q-1)\delta_i/(Q+1)$ and $A_s\ge P_0$ for $s\ne i$, their maximum is at least $b$ when $\delta_i>3b$.
\end{proof}

\subsubsection{Finite trace and approximate duals}\label{EB:sm:sec:dual}

On $G=\prod_{j\in\mathbb Z/N_c}(\mathrm{GL}_R\times\mathrm{GL}_H)$ label the shallow and deep physical blocks $S_j,T_j$ with $S_{j+1}=T_j$. Over $\mathcal O_b=\mathcal O/(w^b)$ put $L(x)_j=x_j(x_{j-1}^{[P_0]})^T$, where brackets denote entrywise powers. The determinants of these powered matrices are units modulo $w$ and hence at every precision. We measure degree in matrix entries and inverse determinants of the completed coordinate rings, using polynomial representatives at each precision.

Modulo $w$, the recursion $x_j=Y_j(x_{j-1}^{[P_0]})^{-T}$ around the even cycle gives $x_0^{[Q]}=C^{-1}x_0$ with $C$ invertible. In a block of size $n$, the relatively prime leading monomials $x_{uv}^Q$ give a free algebra of rank $Q^{n^2}$ before determinant inversion. Its Jacobian is invertible and the idempotent $(\det C)(\det x_0)^{Q-1}$ selects the invertible summand. In each geometric fiber $v=Cv^{[Q]}$ has $Q^n$ solutions by the same calculation. An $\mathbb F_Q$-basis of them stays independent over the algebraic closure, since any shortest relation with first coefficient one must agree with its $Q$-th power after applying $C$. Thus the invertible matrices count ordered bases. Lifting through the nilpotent ideal $(w)$ makes $L$ finite \'etale of degree $g_*=|\mathrm{GL}_R(\mathbb F_Q)|\,|\mathrm{GL}_H(\mathbb F_Q)|$. We use the product of invariant forms $(\det x)^{-n}\prod dx_{uv}$ and write $J$ for the corresponding Jacobian. Modulo $p$ each differential is right translation by $(x_{j-1}^{[P_0]})^T$, so $J\equiv1$. Geometric expansion through total error order $b-1$ gives degrees $O(N_ck^2(P_0+1)(b+1))$ for $J^{\pm1}$ and $O(k(P_0+1)(d+b+1))$ for pullbacks of degree $d$.

We write the polynomial divided differences as $L(x)-L(x')=A(x,x')(x-x')$ and let $D_L$ denote the ordinary coordinate Jacobian. On the diagonal of the fiber product $\det A=D_L$. Off the diagonal a coordinate difference is locally invertible, so the adjugate of $A$ applied to $A(x-x')=0$ gives $\det A=0$. Expanding $\det A$ into separated monomials and dividing by $D_L(x)$ gives integral functions $h_\nu,h'_\nu$, with the preceding polynomial degree bound, such that
\begin{equation}\label{EB:sm:eq:13}
 \sum_\nu h_\nu(x)h'_\nu(x')=\mathbf1_{x=x'},\qquad
 f=\sum_\nu h_\nu L^*\operatorname{Tr}(h'_\nu f).
\end{equation}
We use these choices in the completion, since the numerator is fixed and the denominator is a unit at every precision.

To estimate the trace we substitute $Y_j=U_jD_j^0(t)V_j^T$, where $D_j^0(t)=\operatorname{diag}(t^{-d_j},1,\ldots,1)$ in each block and the frames $U_j,V_j$ are independent. We use single-block tests $d_j=\pm1$ and paired tests $d_{i,S_i}=1$, $d_{i+1,T_i}=P_0$, with all other orders zero. Write $\mathfrak p_i$ for the highest exponent of $t^{-1}$ with nonzero coefficient in the paired test.

These poles do not change upon specializing $V_j=U_{j-1}^{[P_0]}$. Indeed, at a positive mark the leading coefficient depends only on the pair
\[
 (UE_{11}V^T,U^{-T}(1-E_{11})V^{-1}).
\]
Its stabilizer at the identity consists of
\[
 A=\begin{pmatrix}\alpha&a\\0&A_0\end{pmatrix},\qquad
 B=\begin{pmatrix}\alpha^{-1}&b\\0&A_0^{-T}\end{pmatrix}.
\]
The lower block of $AD_j^0B^T$ is the identity. Block elimination gives $(I+O(t^{d_j}))D_j^0(I+O(t^{d_j}))$, which preserves the leading coefficient. Use inverse transpose at negative marks and $UV^T$ at unmarked sites.

Each pair orbit has dimension $n^2$ by this stabilizer. Under specialization, the unmarked equations read $A_j=(A_{j-1}^{[P_0]})^{-T}$. At the unique mark in each marked physical block the two frames then have the form $A,(A^{[Q]})^{-T}$. Upper block triangularity of both requires block diagonality and $A^{[Q]}=A$. The unmarked cycle also has finite stabilizer. Thus the specialized image has full dimension and is dense over the residue field. For a nonzero leading coefficient modulo $w^b$, divide by its common power of $w$ and reduce. The integral stabilizer formulas preserve this residue, so density prevents its disappearance.

If every single-block pole is at most $h_0\ge0$, the degree is at most $4N_ck\lceil h_0\rceil$. The negative test bounds each necessary inverse determinant exponent by $\lceil h_0\rceil$ along the generic rank-$(n-1)$ hypersurface. Irreducibility of the determinant and successive reduction and division by $w$ give the same cancellation modulo $w^b$. After cancellation the positive test bounds each numerator row degree by $2\lceil h_0\rceil$.

For a regular integral function $F$ of degree $d$ and $v$ tight at precision $B$, we put $f_v(x)=\rho(x)v$. We will use
\begin{equation}\label{EB:sm:eq:14}
 \begin{aligned}
 \deg\operatorname{Tr}(F)&\ll N_ck(kd+P_0b+1),\\
 \mathfrak p_i(\operatorname{Tr}(Ff_v)\bmod w^b)&\le3B+2kd+(4P_0+5)b\quad(b\le B).
 \end{aligned}
\end{equation}
In a block marked at site $q$ take $z_j=d_q(-P_0)^{[j-q]_{N_c}}/(Q-1)$, and take $z_j=0$ in an unmarked block. Then
\[
 |z_j|\le2,\qquad z_j+P_0z_{j-1}=-d_j,
 \qquad D_j(t)=\operatorname{diag}(t^{z_j},1,\ldots,1).
\]
Over fractional powers of $t$, write $x_j=U_jD_jH_j$. Modulo $w$, each cycle starts with a matrix in $\mathrm{GL}_n(\mathbb F_Q)$ and obeys $h_j(h_{j-1}^{[P_0]})^T=1$. The exact lifts satisfy
\begin{equation}\label{EB:sm:eq:15}
 H_{j+1}=\Psi_j(H_j)^{-T},\qquad
 \Psi_j(H)=D_j^{-P_0}(U_j^{[P_0]})^{-1}(U_jD_jH)^{[P_0]}.
\end{equation}
The binomial theorem gives $\Psi_j(H)-H^{[P_0]}\equiv0\bmod p$ over the Laurent coefficient ring with additional poles at most $4P_0$. Thus every $w^u t^e$ in the iterates has $e\ge-4P_0u$, including after inversion by geometric expansion at the constant invertible residue. The derivative vanishes modulo $w$, so iteration from constant lifts converges to all $g_*$ solutions. Summing their values computes the trace. Degree $d$ costs at most $2kd$ before the lifting corrections and $2kd+4P_0b$ modulo $w^b$, proving the first estimate by the single-block tests.
For the second, the paired weights on $S_i,T_i$ at site $j$ are
\[
 \frac{(-P_0)^{[j-i]_{N_c}}}{Q-1},\qquad
 \frac{P_0(-P_0)^{[j-i-1]_{N_c}}}{Q-1}.
\]
Since the blocks alternate, their total exponent on a monomial is $-\delta_i$ of Equation~\eqref{EB:sm:defect}. We take the simultaneous unramified Frobenius/inverse-transpose constant lifts $\widehat h_j$ of $h_j$. Tightness gives support with $\delta_i\le3B$ in $\rho(\widehat h)v$ modulo $w^B$. A term of order $w^u$ in the action of $H_j\widehat h_j^{-1}$ changes at most $u$ variables, increasing the diagonal pole by at most $4u$, and its coefficient has pole at most $4P_0u$. Together with the degree-$d$ factors the pole is at most $3B+2kd+(4P_0+5)b$ at precision $b$. The independent frames $U_j$ add no pole. This proves the second inequality, uniformly in the spectator coordinates and the dimension of the polynomial module.

We set
\begin{equation}\label{EB:sm:eq:16}
c_0=k^2\log_p Q,
 \quad c=5N_cc_0,\quad B=2c,\quad u=2N_cc_0,\quad b_0=c .
\end{equation}

We have $w^u=p^{N_cc_0}$. All parameters in Equation~\eqref{EB:sm:eq:16} have size $a^{o(1)}$.

On the rational coordinate algebra in characteristic zero take normalized compact unitary averaging $I_G$ and extend scalars. On regular functions of degree $d$ with integral coefficients the denominator costs at most
\begin{equation}\label{EB:sm:eq:17}
 L(d)=O\big(N_ck^2(k+\log(d+k+2))\big)
\end{equation}
powers of $w$. Indeed, replace inverse determinants by conjugate determinants and integrate columns in reverse order. Conditional on earlier columns the next column is uniform on the sphere of the orthogonal complement, of dimension $l$ and projector $E$. Only bidegrees $(n,n)$ survive. The trace-one symmetric projector gives the moment
\[
 \frac{\sum_{\pi\in\mathfrak S_n}\prod_{j=1}^n E_{i_j,i'_{\pi(j)}}}
 {n!\binom{n+l-1}{n}} .
\]
Permuting repeated first indices preserves each product, so their multiplicity factorials divide every numerator coefficient. By Legendre the residual multinomial and binomial cost $O(k\log(n+k+2))$ powers of $w$. Substituting $E=1-\sum u_j u_j^*$ doubles degrees at worst. Summing over at most $k$ columns per factor proves Inequality~\eqref{EB:sm:eq:17} and rationality of the moments.

Central projectors on any sum of types obey the same order bound. For a single type use convolution with the dual character times its dimension. Weights have absolute sum at most $kd$ per block, so the Schur formula with determinant twists gives integral characters of degree $O(k^2(d+1))$ per block. The ultrametric inequality handles sums, and left translation preserves the degree of the projected space.

For completed functions take representatives of polynomial degree in $a+b+1,N_c,k,P_0$ modulo $w^b$, linearly on the input basis. Clearing determinant denominators before division by $w^b$ preserves polynomial bounds, since their products are non-zero-divisors modulo $w^b$. Successive differences therefore cost at most $L(d_b)$ digits out of $b$ for a polynomial $d_b$. By Condition~\eqref{EB:sm:eq:3} and $B=10N_c^2k^2o_0$,
\begin{equation}\label{EB:sm:eq:18}
 \sup_{b\ge B}\frac{N_ck^2(k+\log(a+b+2)+\log(N_ckP_0+2))}{b}=o(1).
\end{equation}
Thus the averages converge and any fixed number of projections, averages and pairings with $B_a$ lose $o(B)$ digits at precision $B$. Inequality~\eqref{EB:sm:eq:14} preserves the requisite degree bounds under trace.

For the invariant volume forms the finite \'etale trace takes $F\Omega_x$ to $\operatorname{Tr}(F/J)\Omega_Y$ and commutes with $d$ by \'etale splitting. If $X$ is a left invariant vector field, $(XF)\Omega_x=d(F\iota_X\Omega_x)$ by bi-invariance. In the invariant contraction frame every exact top form has coefficient a sum of invariant derivatives, hence average zero. The completed identities follow by the same degree bounds. Thus $F\mapsto I_Y(\operatorname{Tr}(F/J))$ annihilates all invariant derivatives. On each finite-dimensional translation-stable subspace, connectedness in characteristic zero implies invariance, so uniqueness and approximation give
\begin{equation}\label{EB:sm:eq:19}
 I_Y(\operatorname{Tr}(F/J))=c_L I_x(F),\qquad
 c_L\ne0,\qquad v_w(c_L)\le c_0+o(B)=o(B).
\end{equation}
Indeed, $F=J$ gives $c_L I_x(J)=g_*$, with $v_w(g_*)\le k^2\log_p Q$ and $v_w(I_x(J))\ge-o(B)$.

We write $\langle v,z\rangle=v^TB_a z$.

\begin{lemma}\label{EB:sm:lem:dual} There is a linear map $z\mapsto z^\sharp$ of the integral polynomial module into itself and a cutoff $h=a^{o(1)}$, independent of $z$, with
\begin{equation}\label{EB:sm:eq:20}
\langle v,z^\sharp\rangle\equiv w^u\langle v,z\rangle
 \pmod{w^{b_0}}\qquad (v\text{ tight at precision }B).
\end{equation}

Every integral block Levi translate of $z^\sharp$ has all coefficients of $\delta_i>h$ in $w^{b_0}\mathcal O$, for all $i$.
\end{lemma}

\begin{proof}
We put $f_v(x)=\rho(x)v$ and $f_z^\vee(x)=\rho(x^{-T})z$, so that
$\langle f_v(x),f_z^\vee(x)\rangle=\langle v,z\rangle$.
For the functions in Equation~\eqref{EB:sm:eq:13} we set
\[
 F_\nu=\operatorname{Tr}(h_\nu f_v),\qquad
 K_\nu(Y^{-T})=\operatorname{Tr}(h'_\nu f_z^\vee/J)(Y).
\]
The fiber diagonal and Equation~\eqref{EB:sm:eq:19} give
\begin{align}
 \sum_\nu I_Y\langle F_\nu(Y),K_\nu(Y^{-T})\rangle
 &=I_Y\operatorname{Tr}\big(\langle f_v,f_z^\vee\rangle/J\big)\notag\\
 &=c_L\langle v,z\rangle.\label{EB:sm:eq:21}
\end{align}
For tight $v$, Inequality~\eqref{EB:sm:eq:14} gives $\mathfrak p_i(F_\nu\bmod w^B)\le H_1=a^{o(1)}$ uniformly in $i,\nu$. Project regular representatives of $K_\nu$ at precision $B$ onto the types $\lambda$ whose maximal paired poles satisfy
\begin{equation}\label{EB:sm:eq:22}
 d_i(\lambda)=\lambda_{i,S_i,1}+P_0\lambda_{i+1,T_i,1}\le H_1\quad\text{for all }i.
\end{equation}
Call the projections $K_\nu^0$. They lose $o(B)$ digits and preserve the degree bound.

For an excluded type of $F_\nu$ choose $i$ with $d_i(\lambda)>H_1$. Applying the central projector in the left frame to the coefficient of $t^{-d_i(\lambda)}$ gives
\[
 \operatorname{tr}(C_\lambda\pi_\lambda(U)E_{\rm top}\pi_\lambda(V^T))
 \equiv0\pmod{w^{B-o(B)}},
\]
where $F_{\nu,\lambda}(Y)=\operatorname{tr}(C_\lambda\pi_\lambda(Y))$ and $E_{\rm top}$ projects onto the maximal paired weight. We take $U=Yg$, $V^T=g^{-1}$ and average in $g$. Schur orthogonality gives $(\operatorname{rk}E_{\rm top}/\dim\pi_\lambda)F_{\nu,\lambda}(Y)$. The Weyl formula gives $\log\dim\pi_\lambda=O(N_ck^2\log(k(d+2)))$ for degree $d$, so dividing by this scalar still leaves precision $B-o(B)$. Inverse transpose exchanges types with their duals. Hence in Equation~\eqref{EB:sm:eq:21} only matching types pair, and replacing $K_\nu$ by $K_\nu^0$ costs at most $o(B)$ digits, including the cost of $B_a$.

We take
\begin{equation}\label{EB:sm:eq:23}
\begin{aligned}
 G_z(U)&=J(U^{-T})\sum_\nu h_\nu(U^{-T})K_\nu^0(L(U^{-T})^{-T}),\\
 \widetilde z&=I_x\big(\rho(x^T)G_z(x^{-T})\big).
\end{aligned}
\end{equation}
The functions have polynomial degree bounds at every precision by Inequality~\eqref{EB:sm:eq:14}. In the sum defining $G_z$, only the projection may lose precision before integration. Inequality~\eqref{EB:sm:eq:17} gives $v_w(\widetilde z)\ge-o(B)$.

By the adjoint identity for $B_a$, the projection formula for the trace and Equation~\eqref{EB:sm:eq:19}, we have
\begin{align*}
 c_L\langle v,\widetilde z\rangle
 &=I_Y\operatorname{Tr}\big(\langle f_v(x),G_z(x^{-T})\rangle/J(x)\big)\\
 &=\sum_\nu I_Y\langle \operatorname{Tr}(h_\nu f_v),K_\nu^0(Y^{-T})\rangle.
\end{align*}
Subtracting Equation~\eqref{EB:sm:eq:21} and using $v_w(c_L)\le o(B)$, we obtain
\begin{equation}\label{EB:sm:eq:24}
 v_w(\langle v,\widetilde z-z\rangle)\ge B-o(B).
\end{equation}
We define $z^\sharp=w^u\widetilde z$. Since $u=B/5$ and $b_0=B/2$, the vector $z^\sharp$ is integral and satisfies Congruence~\eqref{EB:sm:eq:20}.

We fix a paired test and a block Levi lift $g$. The matrices $D(t)$ in Equation~\eqref{EB:sm:eq:15} act by $t^{-\delta_i}$. We write $L((UD(t)g)^{-T})^{-T}=Y^0(1+E)$, where
\begin{equation}\label{EB:sm:eq:25}
 Y_j^0=U_j\operatorname{diag}(t^{-d_j},1,\ldots,1)(U_{j-1}^{[P_0]})^T .
\end{equation}
The Levi recurrence modulo $w$ and $z_j+P_0z_{j-1}=-d_j$ give $E\equiv0\bmod w$. At precision $B$, $|z_j|\le2$, the inverse of $Y^0$ has pole at most $P_0$, and inverse determinants expand through order $B-1$. Thus $E$ and the substituted $J,h_\nu$ have poles polynomial in $N_c,k,P_0,B$.

After clearing the projection loss, each Taylor coefficient of $K_\nu^0(Y^0V)$ about $V=1$ is integral and has pole at most $H_1$ by Condition~\eqref{EB:sm:eq:22}. Substituting $1+E$ uses only Taylor orders below $B$, so $G_z(UD(t)g)$ has pole at most $a^{o(1)}$ at this precision.

In the average defining $\widetilde z$ we change variables by right multiplication by $(D(t)g)^T$ to obtain
\begin{equation}\label{EB:sm:eq:26}
 \rho(D(t)g)\widetilde z
 =I_x\big(\rho(x^T)G_z(x^{-T}D(t)g)\big).
\end{equation}
By Inequality~\eqref{EB:sm:eq:18} the identity holds on the completed Laurent coefficients and the averaging loses $o(B)$ powers without increasing the pole bound.
Multiplication by $w^u$ therefore makes every coefficient at poles exceeding a common $h=a^{o(1)}$ vanish modulo $w^{b_0}$. Taking $h\ge3B$ proves the support bound for every $g$ and $i$.
\end{proof}

\subsubsection{The residue dimension}\label{EB:sm:sec:dimension}

We write $\mathbb F$ for the algebraic closure of the residue field. All group schemes and dimensions in this section are in characteristic $p$. For each letter we write $V_i=\mathbb F^k=C_i^0\oplus D_i^0$, with shallow dimension $s_i=R$ on even letters, $s_i=H$ on odd letters, and deep dimension $d_i=k-s_i$. We put $G'=\prod_i\mathrm{GL}(V_i)$ and $\Gamma=\mathrm{GL}_k(\mathbb F_Q)$, embedded by the simultaneous natural/contragredient Frobenius action.

\begin{proposition}\label{EB:sm:prop:dimension} For any common cutoff $h=a^{o(1)}$, the space $S_h$ of Lemma~\ref{EB:sm:lem:tight} satisfies
\begin{equation}\label{EB:sm:eq:27}
n_G\dim S_h\le (1+a^{-1/2+o(1)})\dim V(a).
\end{equation}

The same relative bound holds on the entire edge module with all class and spectator copies.
\end{proposition}
\begin{proof}

We consider the smooth irreducible variety $\mathcal X$ whose data at $i$ consist of a $d_i$-plane $D_i\subset V_i$, a $d_i$-plane $C'_{i-1}\subset V_{i-1}^{[P_0]}$, and full-rank tensors
\begin{equation}\label{EB:sm:eq:28}
A_i\in D_i\otimes C'_{i-1},\qquad
 B_i\in(V_i/D_i)^*\otimes(V_{i-1}^{[P_0]}/C'_{i-1})^*.
\end{equation}

The dimension at each arrow is $2d_i s_i+d_i^2+s_i^2=k^2$, so $\dim\mathcal X=\dim G'$. The tensors at the coordinate point are $\pi_i,1-\pi_i$, where $\pi_i$ projects onto the physical deep block in letter $i$, which is the shallow block at $i-1$. The actions are
\begin{equation}\label{EB:sm:eq:29}
A_i=g_i\pi_i(g_{i-1}^{[P_0]})^T,\qquad
 B_i=g_i^{-T}(1-\pi_i)(g_{i-1}^{[P_0]})^{-1}.
\end{equation}

The stabilizer scheme is $K=U\rtimes\Lambda$. Preserving $D_i^0$ and $(C_i^0)^{[P_0]}$ allows only shears $C_i^0\to D_i^0$ whose entries have $P_0$-th power zero. These form $U$ and preserve both tensors. The diagonal blocks satisfy the inverse-transpose Frobenius recursion around the even cycle, giving the reduced group $\Lambda$. Hence, in scheme lengths,
\begin{equation}\label{EB:sm:eq:30}
 |K|=P_0^{N_cRH}|\Lambda|=Q^{RH}|\Lambda|,\qquad |\Gamma|/|K|=n_G .
\end{equation}
For any transverse datum $D_i^{[P_0]}\oplus C'_i=V_i^{[P_0]}$, the geometric stabilizer preserves $D_i$ and $C_i=(C'_i)^{[1/P_0]}$ and obeys the same recursion up to fixed changes of basis. Its fixed-point equations have invertible Jacobian, so the stabilizer has dimension zero. Each such orbit is open by the dimension formula. Irreducibility makes the transverse locus one orbit. Generic flatness and translation give faithful flatness of the orbit map, whose fiber product is $G'\times K$. Thus equivariant sections on this orbit correspond by descent to $K$-invariants in the fiber.

The complement of the open orbit has one irreducible divisor for each failure of transversality at site $i$. This follows by choosing the common line of the two planes at generic failure and then the two planes containing it. The full-rank tensor fibers remain irreducible. We use the following arc at site $i$. On the distinguished adjacent coordinates $X_j,Y_j$ we set
\begin{equation}\label{EB:sm:eq:31}
x_j=\frac{P_0^{[j-i]_{N_c}}}{P_0(Q-1)},\qquad
 y_j=-x_j-\frac{\mathbf1_{j=i}}{P_0},
 \quad g_j=H_j\operatorname{diag}(t^{x_j},t^{y_j},1,\ldots,1),
\end{equation}
in the corresponding shallow/deep order, with $H_j=1$ except $H_i X_i=Y_i+t^{1/P_0}X_i$, $H_iY_i=Y_i$. We allow the finite ramification in $t$. Then
\[
 y_j+P_0x_{j-1}=0,\qquad
 x_j+P_0y_{j-1}=-\mathbf1_{j=i}/P_0-\mathbf1_{j=i+1}.
\]

Thus the $A$-tensors remain full rank, and the two negative factors in the $B$-tensors cancel the inverse frame factors in Equation~\eqref{EB:sm:eq:29}. Specifically $H_i^{-T}X_i=t^{-1/P_0}X_i$, $H_i^{-T}Y_i=Y_i-t^{-1/P_0}X_i$, with the corresponding Frobenius power in the next tensor. The limit is in the divisor with shared line $e=Y_i$ and missing complementary coordinate $z=X_i$.

To compute the limit orbit, write $C_i=\mathbb F e\oplus C_0$, $D_i=\mathbb F e\oplus D_0$. In the order $e,C_0,D_0,z$, every geometric stabilizer has the form
\[
 g_i=\begin{pmatrix}
 \alpha&u&v&\eta\\
 0&A&0&b\\
 0&0&B'&c'\\
 0&0&0&\beta
 \end{pmatrix}.
\]
At the other sites restrictions equal the complementary quotient actions. Iterating the inverse-transpose relations from the $A$- and $B$-tensors around the even cycle identifies the action on $D_i$ with the $Q$-power action on $V_i/C_i$, and the action on $V_i/D_i$ with the $Q$-power action on $C_i$. Up to the diagonal signs of the limiting tensors these equations read
\[
 \begin{pmatrix}\alpha&v\\0&B'\end{pmatrix}
 =\begin{pmatrix}\beta&0\\c'&B'\end{pmatrix}^{[Q]},
 \qquad
 \begin{pmatrix}\beta&0\\b&A\end{pmatrix}
 =\begin{pmatrix}\alpha&u\\0&A\end{pmatrix}^{[Q]} .
\]
Thus $u=v=b=c'=0$, the diagonal blocks satisfy finite Frobenius equations, and only $\eta$ varies freely. The orbit has codimension one and is dense in the divisor.

The diagonal in Equation~\eqref{EB:sm:eq:31} acts on a monomial in $V(a)$ with valuation $-\delta_i/P_0$ by Equation~\eqref{EB:sm:defect}. The $H_j$ are integral, and entries of $g_j$ and $g_j^{-1}$ have valuation at least $-2/P_0$. 

We denote by $S^+$ the scheme-theoretic span of $S_h$ under $K$, i.e. the span of coefficients of its coaction. Then
\begin{equation}\label{EB:sm:eq:32}
S_h\subset S^+\subset S_{h+2N_ck^2P_0}.
\end{equation}

Indeed in each shear coordinate only exponents below $P_0$ occur. The coaction can transfer at most $N_ck^2(P_0-1)$ units of degree from shallow to deep. Every transferred unit changes any $\delta_i$ by at most two. The finite Levi normalizes the shears, so the enlarged bound holds under all of its actions.

We put $B_*=\lfloor\sqrt a\rfloor$ and write $E_b$ for the polynomials of total degree at most $b$ on $\prod_i\operatorname{End}(V_i)$, with the function action induced by left multiplication. We set
\[
 \sigma=(P_0-1)(k-1,k-2,\ldots,0),\quad
 \mathrm{St}=\nabla(\sigma),\quad
 \mathcal H=E_{B_*}\otimes\bigotimes_i\mathrm{St}_i.
\]

Here $\nabla(\lambda)$ is the induced/costandard module of dominant integral weight $\lambda$, in decreasing order. We choose $b_*$ as a positive multiple of $P_0^2-1$ satisfying
\begin{equation}\label{EB:sm:eq:33}
h+2N_ck^2P_0+2(B_*+N_ck^2P_0)+1\le b_*=a^{1/2+o(1)}.
\end{equation}

We take the line bundle $\mathcal L=\bigotimes_j(\det D_j)^{-b_*}$, with fiber $L_*$ at the coordinate point.
By descent on the open orbit, a $K$-invariant vector in $S^+\otimes\mathcal H\otimes L_*$ determines a $G'$-equivariant rational section of the bundle with coefficients in $V(a)\otimes\mathcal H$.
We compute its order at each boundary along the arc in Equation~\eqref{EB:sm:eq:31}.

By Inclusion~\eqref{EB:sm:eq:32} the first factor has pole at most $(h+2N_ck^2P_0)/P_0$. Since $|\sigma|\le k^2P_0$, the auxiliary factor has pole at most $2(B_*+N_ck^2P_0)/P_0$. The deep wedge has valuation $y_j$ in its primitive frame, so $\mathcal L$ contributes $-b_*\sum_j y_j\ge b_*/P_0$. Condition~\eqref{EB:sm:eq:33} therefore cancels every pole. Equivariance and the dense boundary orbits give regularity at the generic point of each divisor. Smoothness now gives the injection
\begin{equation}\label{EB:sm:eq:34}
 (S^+\otimes\mathcal H\otimes L_*)^K
 \hookrightarrow (V(a)\otimes\mathcal H\otimes H^0(\mathcal X,\mathcal L))^{G'}.
\end{equation}

For a tensor with two natural actions the invertible-matrix filtration has factors $\nabla(\lambda)\boxtimes\nabla(\lambda)$ once per dominant integral weight \cite[Theorem 4.3]{Mathieu2000}. The two weights agree because the right action uses transpose. Tensor products preserve good filtrations \cite[Theorem 1(1)]{Mathieu1990}. Vanishing of higher Ext from Weyl modules $\Delta(\lambda)$ into good-filtration modules gives multiplicity $\dim\operatorname{Hom}(\Delta(\lambda),-)$ and exactness of invariants on these filtrations \cite[Theorem 16.4]{Mathieu2000}. Global sections in \cite[Lemma 3.1]{Mathieu2000}, iterated $o_0$ times, give the Andersen--Haboush identity
\begin{equation}\label{EB:sm:eq:35}
 \mathrm{St}\otimes\nabla(\lambda)^{[P_0]}=\nabla(\sigma+P_0\lambda).
\end{equation}
For $\mathrm{GL}_k$ apply these results on each central-character space over $\mathrm{SL}_k$ and restore the central weight, allowing determinant twists. Split $E_{B_*}$ by column degrees into summands $\bigotimes_i U_i$, with each $U_i$ a tensor product of symmetric powers of the dual natural module.

We apply the matrix filtration to both fibers in Equation~\eqref{EB:sm:eq:28}. Induction in stages concatenates the weights of the quotient and subspace in that order. We write $\lambda_i=(\mu_i,\nu_i)$ for the weights from $B_i,A_i$ of lengths $s_i,d_i$. The left side has weight $\lambda_i-b_*\chi_i$ with $\chi_{i,j}=\mathbf1_{j>s_i}$. The preceding side has weight $\lambda_i$ with Frobenius twist $[P_0]$ from the second Grassmannian, so nonzero sections require $\lambda_i$ dominant. By left exactness of sections and invariants, first on finite filtrations and then on their union, the dimension on the right of Injection~\eqref{EB:sm:eq:34} is at most the sum over these weights and summands of products over $i$ of
\begin{equation}\label{EB:sm:eq:36}
\left[\nabla(\lambda_i-b_*\chi_i)\otimes U_i\otimes\operatorname{Sym}^a V_i:
 \nabla((\sigma+P_0\lambda_{i+1})^*)\right],
 \qquad \lambda^*=(-\lambda_k,\ldots,-\lambda_1).
\end{equation}

Here Equation~\eqref{EB:sm:eq:35} absorbs the next Frobenius twist at each site, and invariants of the two remaining modules compute the displayed multiplicity by Weyl-module orthogonality. In the analogous expression with $b_*=0$ and degrees $a_i$, equality gives
\begin{equation}\label{EB:sm:eq:37}
\dim\left(\left(\bigotimes_i\operatorname{Sym}^{a_i}V_i\right)\otimes\mathcal H\right)^\Gamma.
\end{equation}

We apply the same Peter–Weyl filtration directly to the product of full invertible $k$-by-$k$ matrix tensors with action $Y_i\mapsto g_iY_i(g_{i-1}^{[P_0]})^T$. All stabilizers are finite by the Frobenius recursion, so there is one open orbit, necessarily the entire irreducible space, with reduced stabilizer $\Gamma$ at the identity. Descent gives Expression~\eqref{EB:sm:eq:37}. After Equation~\eqref{EB:sm:eq:35} every layer in the filtration used for Expression~\eqref{EB:sm:eq:37} has a good filtration on each group, so exactness of invariants gives equality. Injection~\eqref{EB:sm:eq:34} requires only the upper bound.

We bound Expression~\eqref{EB:sm:eq:36} termwise by Expression~\eqref{EB:sm:eq:37} using a weight shift. For $j^*=k+1-j$, we set
\[
 u_{i,j}=\begin{cases}
 P_0^{2(R-j)}P_0(P_0+1)b_* & i\text{ even},\ j\le R,\\
 0&\text{otherwise},
 \end{cases}
\]
\begin{equation}\label{EB:sm:eq:38}
v_{i,j}=\frac{b_*\chi_{i,j}+u_{i,j}-P_0(b_*\chi_{i+1,j^*}+u_{i+1,j^*})}{P_0^2-1},
 \quad A_{i,j}=v_{i,j}+b_*\chi_{i,j},\quad C_{i,j}=-P_0v_{i+1,j^*}=A_{i,j}+u_{i,j}.
\end{equation}

All entries are integral by the choice of $b_*$. We have $C_{i,j}\ge A_{i,j}\ge C_{i,j+1}$. The second inequality is equivalent, on multiplying by $P_0^2-1$, to
\begin{equation}\label{EB:sm:eq:39}
u_{i,j}+P_0 u_{i+1,k-j}\ge P_0^2u_{i,j+1}+P_0 u_{i+1,k+1-j}
 +P_0(P_0+1)b_*\mathbf1_{j=s_i}.
\end{equation}

For even $i$ the ratio $P_0^2$ and the last value $P_0(P_0+1)b_*$ at $j=R$ give this inequality. For odd $i$ the reversed progression increases, contributing $P_0^2(P_0+1)b_*$ at $j=H$. Interlacing implies dominance of $A_i,C_i$ and hence of $v_i$ by reversal.

We take $\lambda_i+v_i$ in Expression~\eqref{EB:sm:eq:37}, with $a_i=a+\sum_j u_{i,j}$. In the good-filtration characters, each factor of $U_i$ removes a horizontal strip by the dual Pieri rule. Adding $A_i$ to all intermediate weights preserves every such step, since
\begin{equation}\label{EB:sm:cartan-shift}
 \lambda_j\ge\mu_j\ge\lambda_{j+1}
 \quad\Longrightarrow\quad
 \lambda_j+A_{i,j}\ge\mu_j+A_{i,j}\ge\lambda_{j+1}+A_{i,j+1}.
\end{equation}
The initial weight becomes $\lambda_i+v_i$. In the last step $\operatorname{Sym}^a V_i$ adds a strip from $\mu$ to $\nu$, and
\[
 \nu_j+C_{i,j}\ge\mu_j+A_{i,j}\ge\nu_{j+1}+C_{i,j+1}.
\]
Its new size is $a_i$, and $C_i=-P_0v_{i+1}^{\rm rev}$ shifts the final weight exactly as required.
The map on the weight tuples is injective. Summing the multiplicities gives the bound
\begin{equation}\label{EB:sm:weight-comparison}
 \dim(S^+\otimes\mathcal H\otimes L_*)^K
 \le \dim\left(\left(\bigotimes_i\operatorname{Sym}^{a_i}V_i\right)\otimes\mathcal H\right)^\Gamma,
\end{equation}
with
\begin{equation}\label{EB:sm:eq:40}
 0\le a_i-a\le kP_0^{2R}(1+P_0)b_*=a^{1/2+o(1)}.
\end{equation}

We put $D_*=4N_ck^3P_0$. For $J=K,\Gamma$ choose polynomials $f_j$ of degree at most $D_*$ restricting to a basis of $\mathcal O(J)$. For $\Gamma$ the monomials of exponents below $Q$ in each initial matrix entry span all functions. We expand the exponents in base $P_0$ and use successive sites, recovering odd-site powers by cofactors and inverse determinants. One common determinant product clears the denominators without changing the span or exceeding degree $2N_ck^3P_0$. For $K$ do the same on the diagonal blocks and include all monomials of individual exponents below $P_0$ in the off-diagonal entries. These span the truncated shear algebra in each fiber by invertibility of the diagonal blocks.

For independent matrices $x$, the functions $g\mapsto f_j(gx)$ form a basis over the function field of $x$ since they do at $x=1$. We write $M_b=(W'\otimes E_b)^J$ for equivariant polynomial maps to any finite-dimensional $J$-module $W'$. We use two injections
\begin{align*}
 M_{B_*}^{\oplus|J|}&\longrightarrow W'\otimes E_{B_*+D_*},& (F_j)&\longmapsto\sum_jf_jF_j,\\
 W'\otimes E_{B_*-D_*}&\longrightarrow M_{B_*}^{\oplus|J|},& F&\longmapsto(T_j F)_j ,
\end{align*}
where $T_jF(x)=I_{J,g}(f_j(gx)g^{-1}F(gx))$. For $\Gamma$ take $I_J$ to sum over points. For $K$ sum over $\Lambda$ and extract the coefficient of $\prod z_\alpha^{P_0-1}$ in the shear coordinates. Right translation permutes the diagonal points and translates the shear coordinates in each fiber, preserving this coefficient. Thus each $T_jF$ is equivariant over every base algebra. Complementary shear monomials pair perfectly under $I_J$ in each fiber. For the first map evaluate a relation at $gx$, apply $g^{-1}$ and use independence of the $f_j(gx)$. For the second, vanishing of every $T_jF$ implies $g^{-1}F(gx)=0$ by the perfect pairing and the same basis. We evaluate at $g=1$. Taking dimensions gives
\begin{equation}\label{EB:sm:eq:41}
 \frac{\dim W'\dim E_{B_*-D_*}}{|J|}
 \le\dim(W'\otimes E_{B_*})^J
 \le\frac{\dim W'\dim E_{B_*+D_*}}{|J|}.
\end{equation}

We apply the lower bound with $J=K$ and $W'=S^+\otimes(\otimes_i\mathrm{St}_i)\otimes L_*$, and the upper bound with $J=\Gamma$ and $W'=(\otimes_i\operatorname{Sym}^{a_i}V_i)\otimes(\otimes_i\mathrm{St}_i)$.
In Inequality~\eqref{EB:sm:weight-comparison} the Steinberg dimensions cancel and $L_*$ has dimension one. Using Equation~\eqref{EB:sm:eq:30} and $\dim S_h\le\dim S^+$ gives
\begin{equation}\label{EB:sm:eq:42}
 \frac{n_G\dim S_h}{\dim V(a)}
 \le \frac{\dim E_{B_*+D_*}}{\dim E_{B_*-D_*}}
 \prod_i\frac{\binom{a_i+k-1}{k-1}}{\binom{a+k-1}{k-1}}.
\end{equation}
Since $\dim E_b=\binom{b+N_ck^2}{N_ck^2}$, the logarithm of the first ratio is $O(N_ck^2D_*/B_*)$. The logarithm of the product is at most $\sum_i k(a_i-a)/a$.
By Condition~\eqref{EB:sm:eq:3} and Inequality~\eqref{EB:sm:eq:40}, both bounds are $a^{-1/2+o(1)}$. This proves Inequality~\eqref{EB:sm:eq:27}.
\end{proof}

\subsubsection{The truncated determinant}\label{EB:sm:sec:smith}
\begin{proof}[Proof of Proposition~\ref{EB:ar:smith}]
Let $\mathcal C\subset\mathcal E$ impose the support of Lemma~\ref{EB:sm:lem:dual} modulo $w^{b_0}$ under all allowed Levi actions, and $S$ the same support modulo $w$. Thus $w^j z\in\mathcal C$, $0\le j<b_0$, implies $\bar z\in S$. Both primitive images lie in $\mathcal C$ by Lemma~\ref{EB:sm:lem:tight} since $h\ge3B$. For an integral right inverse $R_t$ of $Q_t^T$, the matrix $Z_0=W^{-1}R_t$ is integral and $A_0Z_0=I$. We apply the approximate dual to each active component of its columns, separately in each spectator coordinate. The integral spectator combinations $u_e$ preserve tightness of the tests against $Q_t$. Congruence~\eqref{EB:sm:eq:20} therefore gives
\begin{equation}\label{EB:sm:dual-matrix}
 \im Z\subset\mathcal C,\qquad A_0Z\equiv w^u I_{d_X}\pmod{w^{b_0}} .
\end{equation}
We take an integral retraction $L_o$ of $Q_o$. The Smith columns of $(I-Q_oL_o)Z$ with exponents below $b_0$, divided by their elementary divisors, reduce to independent vectors in $S\cap\ker\bar L_o$. As $\bar Q_o$ splits $\bar L_o$ in $S$, Proposition~\ref{EB:sm:prop:dimension} bounds their number by $e=\dim S-d_X\le d_X a^{-1/2+o(1)}$. We choose $v=O(N_ck\log(a+2))=o(B)$ with $w^vA_0$ integral by Inequality~\eqref{EB:sm:eq:7}. On at least $d_X-e$ domain basis vectors $v_i$,
\[
 w^v A_0Q_oL_oZv_i\equiv w^{u+v}v_i\pmod{w^{b_0}},\qquad u+v<b_0 .
\]
Dividing these image vectors by $w^{u+v}$ gives independent residues. In Smith coordinates only exponents at most $u+v$ can contribute to these residues. Hence $\ell_{t_p}(w^v A_0Q_o)\le d_X(u+v)/2+e t_p$. Since multiplication by $w^v$ only increases truncated length, Lemma~\ref{lem:pullback-colength} applied to $w^vT_{\rm norm}$ in Equation~\eqref{EB:sm:eq:6} and Inequalities~\eqref{EB:sm:eq:7}--\eqref{EB:sm:eq:8} give
\begin{equation}\label{EB:sm:pair-bound}
 \frac{\ell_{t_p}(T_{\rm norm})}{d_X}
 \le\frac{N_ca}{2k}\left(2\sum_{j=0}^{R-1}P_0^{-(2j+1)}+(k-2R)P_0^{-2R}\right)
     +a^{o(1)}+a^{-1/2+o(1)}t_p.
\end{equation}

Frobenius on the cyclotomic index of $F$ is multiplication by $-p$, since $p$ conjugates $K$. Its order $o=o_0N_c$ is even, so the places over $p$ split in $E/F$ and have residue cardinality $Q$. A Frobenius orbit that meets $A$ returns to it every $o_0$ steps, hence exactly $N_c$ times. Since $|A|=f/\varphi(q_0)$, we have $f/(\varphi(q_0)N_c)$ active pairs in either orientation.

Subadditivity over these pairs and the $m$ factors gives, by Inequality~\eqref{EB:sm:pair-bound},
\[
 \frac{p\ell_{t_p}(Y_p^m)}{d_Xfa}\ll
 \frac mk+\frac{mp}{P_0^{2R}}+a^{-1/2+o(1)}=O(1).
\]
Here $t_p\le j_p\le2mfa/p+1$, $P_0\ge p$ and $P_0^R\ge\max(m,p)$. Since $L^2\to\infty$, this proves Inequality~\eqref{EB:ar:smith-bound}.
\end{proof}

\subsection{The marked Hecke images and the auxiliary prime}\label{EB:ar:transfer}
For $t_p>0$ we commute $Y_p$ of Equation~\eqref{EB:ar:active-operator} through the prefixes of the upper lift. At a marked pair put $q=P_0^{N_c}$ and $z=q^{1/2}$. The subgroup generated by $-p$ modulo $q_0$ has odd order and excludes $-1$. Thus the weights on both marked fibers have $\kappa_\tau=a/x_1$, the offsets in $w_{j+1,\tau}$ are constant, and the sums of the determinant weights on the two fibers agree. Raising a uniformizer idele to an ideal-class exponent and applying the infinity type to the principal generator shows that the common split character satisfies $v_\iota(\chi(\varpi_{\mathfrak l}))=0$. The two upper ranks are even, so their rank twists cancel by $\mathrm{bc}(\upsilon_1)=\upsilon^2$.

For rank $v$ we set $P_v(U)=\sum_{i=0}^v(-U)^iq^{i(i-1)/2}T_i^{(v)}$, where the Hecke operators use counting measure. For an $a_0$-dimensional residue space let $G_q(a_0,i)$ be its number of $i$-planes. Counting planes in a fixed hyperplane and those meeting it in an $(i-1)$-plane gives $G_q(a_0,i)=G_q(a_0-1,i)+q^{a_0-i}G_q(a_0-1,i-1)$. With $G_q(0,0)=1$, induction yields
\[
 \sum_{i=0}^{a_0}(-U)^iq^{i(i-1)/2}G_q(a_0,i)
 =\prod_{h=0}^{a_0-1}(1-q^hU).
\]
For the spherical indicator $L_j$ on matrices from rank $n=n_j$ to rank $n'=n_{j+1}$, fix a residue matrix of rank $d_0$. The target sublattices containing its image and the source enlargements in the inverse correspondence have counts $G_q(n'-d_0,i)$ and $G_q(n-d_0,i)$, respectively. Their oscillator factors are $(z^n\chi(\varpi_{\mathfrak l}))^i$ and $(z^{n'}\chi(\varpi_{\mathfrak l}))^i$. Consequently the preceding polynomial identity gives
\begin{equation}\label{EB:ar:hecke-transfer}
 P_{n'}(U)L_j=\prod_{h=0}^{n'-n-1}(1-q^hz^n\chi(\varpi_{\mathfrak l})U)
                       L_jP_n(z^{n'-n}U).
\end{equation}
The equality holds on all matrices, since both sides vanish off the integral support. It holds after differentiation as well, by the monomial identity $Q(\partial)(F\circ C)(0)=(Q\circ C^T)(\partial)F(0)$ in the integral evaluation lattices.

For a prefix $L_{<j}=L_{j-1}\cdots L_0$, composition gives $P_{n_j}(U)L_{<j}=b_j(U)L_{<j}P_k(z^{n_j-k}U)$, where $b_j$ is the product of the scalar polynomials with the successive rescalings of $U$. Its constant term is one and its coefficients are integral, so $b_j^{-1}\in\OO_\iota[[U]]$. Multiplying by $b_j^{-1}$ and taking the coefficient of $U^i$, we obtain
\begin{align}
 p^{(o/2)((n_j-k-1)i+i^2)}L_{<j}T_i^{(k)}
 &\in\sum_{b\le i}\OO_\iota T_b^{(n_j)}L_{<j},\notag\\
 (o/2)((n_j-k-1)i+i^2)&\le fr_p(n_m+r_p)=T_p\qquad(0\le i\le r_p).
 \label{EB:ar:prefix-cost}
\end{align}
We write $\Lambda_{\rm act}$ for the active pairs, $S_{\rm phys}$ the chosen physical halves of all their embedding orbits, and $S_A=A\cap S_{\rm phys}$. Since consecutive returns to $A$ alternate the physical halves, each pair contributes singleton degree $A_{\mathfrak l}=aN_c/2$. Every collision of retained singletons disappears upon removing $S_{\rm phys}$. Thus
\begin{equation}\label{EB:ar:physical-halves}
 \sum_{\mathfrak l\in\Lambda_{\rm act}}A_{\mathfrak l}
 =a|S_A|=a|A|/2,\qquad \operatorname{coll}(p,S_{\rm phys})=0.
\end{equation}
For a translated target diagonal with $i\le r_p$ entries $p$ on one half and $p^{-1}$ on the other, the determinant exponent balances between the halves. In Proposition~\ref{EB:ar:jet} we charge the unmarked rows of removed singleton columns and the marked rows of their partner columns. In a removed singleton the unmarked rows cost one by the charge and the marked rows cost one by the inverse diagonal. In the opposite half the diagonal pays the charges on the marked rows. A higher column on the removed side meets at most $r_p$ marked rows by alternation. Thus each removed singleton costs one, each higher column on its side at most $r_p$, and each opposite column zero. The scalar $p^{A_{\mathfrak l}}$ cancels the removed singleton cost exactly.

We commute one factor of $Y_p$ through each prefix, as in Inequality~\eqref{EB:ar:prefix-cost}, and apply the jet bound to the resulting target translations. By Inequalities~\eqref{EB:ar:ordinary-step} and~\eqref{EB:ar:row-bounds}, the stage valuation is bounded below by
\begin{equation}\label{EB:ar:marked-step}
 \frac{\operatorname{gain}(p)}m-\frac{faL^2}{pm}
 +\frac{|S_A|a}{x_1}-r_p\sum_{\tau\in S_{\rm phys}}c_{j,\tau}
 -|\Lambda_{\rm act}|T_p.
\end{equation}
The prefix cost is $o(fa/(pm))$, since $p<x_1$ and $x_1x^C/a\to0$ for every fixed $C$. For the remaining two terms, when $p\le m$ we have $r_p\sum_{S_{\rm phys}}c_{j,\tau}\le r_pf(a/x_1+x^{60})=o(fa/(pm))$. When $p>m$, effectivity gives $r_p=o_0=1$ and $S_{\rm phys}=S_A$. The term $|S_A|a/x_1$ then cancels the bound for the higher columns up to $fx^{60}=o(fa/(pm))$.

Summing over $m$ stages and using the coefficient and class-volume integrality of Proposition~\ref{EB:reference-coeff}, we have, for every $v\in M_p$ and every admissible label,
\begin{align}
 v_\iota(U_\xi^\circ(PY_p^mv))&\ge\operatorname{gain}(p)-E_p,\label{EB:ar:marked-image}\\
 v_\iota(U_\xi^\circ(Pv))&\ge\operatorname{gain}(p)-m\operatorname{coll}(p)-faL^2/p.
 \label{EB:ar:ordinary-image}
\end{align}
The first line concerns the effective primes. The second holds at every nonsplit $p<x_1$ by summing Inequality~\eqref{EB:ar:ordinary-step} with $S=\varnothing$ when $p$ is inert and using the total loss $o(fa)\le faL^2/d$ at the fixed ramified prime.

\subsubsection{The auxiliary prime} 

We write $q=N$, fix an orientation above $q$, and put $V_\iota=\{\tau:v_\iota(\tau(\bar\pi_N))=1\}$. The marked curve of Section~\ref{sec:cm} has ordinary reduction at the induced prime $\mathfrak p\mid q$ of $K$. Over $\mathcal O=\mathcal O_{\mathbb C_q}$ its height-one formal group has a multiplicative coordinate
\begin{equation}\label{EB:ar:ordinary-coordinate}
 1+S=\beta(s)=\exp(\Omega_qz),\qquad
 s=Y(z),\quad \Omega_q\in\mathcal O^\times.
\end{equation}
We use this equality in formal series. If $\bar{\mathfrak p}^{\,h}=(\alpha)$, then $[\alpha]$ is invertible on the formal group and
$f(z)=\theta(\alpha z)/\theta(z)^{q^h}$ has value one and no zero or pole on the identity disc. Thus $\widehat f\in1+s\mathcal O[[s]]$. With $\phi=[\alpha]^{-1}$, the product
\[
 F(s)=\prod_{j\ge0}\widehat f(\phi^{j+1}s)^{q^{hj}}
\]
converges in the $(q,s)$-adic topology and satisfies $F([\alpha]s)=\widehat f(s)F(s)^{q^h}$. The logarithmic coefficients of $G=\widehat\theta/F$ satisfy $(\alpha^n-q^h)[z^n]\log G=0$. Every multiplier is a unit, so $\widehat\theta=F\in1+s\mathcal O[[s]]$.

For a torsion shift $\sigma$ of order prime to $q$, a prime-to-$q$ power of $T_\sigma\theta/\theta$ is rational. Its unit part has an integral root of that degree. At its vanishing translate $t_c$ we instead use
\[
 (T_{t_c}\theta)^2=\kappa_c^2X\theta^2,\qquad
 \kappa_c^4=1,\quad X/s^2\in1+s\mathcal O[[s]],
\]
whose square root is integral. For connected $q$-torsion we set
$L=\theta'/\theta$, $L^*(t)=L(t)-\pi\bar t/\operatorname{area}(\Lambda)$, and $\Xi(z,t)=L(z+t)-L(z)-L(t)$. The rational function $\Xi$ has no pole on the connected torsion. Summing its addition identity over an orbit of order $n$ gives
$nL^*(t)=-\sum_{j=1}^{n-1}\Xi(t,jt)$, so $L^*(t)$ is algebraic. The difference between $L^*(t)$ and the value of the formal logarithmic derivative at $s_t$ is additive on torsion with values in $\mathbb C_q$, hence zero. Therefore $T_t\theta=c_t\widehat\theta(s\oplus s_t)$. For the lifts $t,t'\in2\Omega_0\mathfrak p^{-1}\bar{\mathfrak p}$, the alternating pairing lies in $4\mathbb Z$. Evaluation of the rational quotient on $\mathbb C/(\bar{\mathfrak p}\Lambda)$ then gives $c_{t+t'}=c_tc_{t'}$. Evenness gives $c_{-t}=c_t$, and the character has order dividing $q$. Consequently
\begin{equation}\label{EB:ar:connected-translation}
 c_t^q=c_t^2=1,\quad c_t=1,\qquad
 T_tT_\sigma\theta=\widehat{T_\sigma\theta}(s\oplus s_t)
 \quad\text{if }qR_\Lambda(t,\sigma)\in\mathbb Z.
\end{equation}
For the last assertion, an integer $a\equiv1\pmod q$, divisible by the prime-to-$q$ order of $\sigma$, changes $t$ by a period with multiplier $\exp(2\pi i(1-a)R_\Lambda(t,\sigma))=1$.

An integral series $H(S)=\sum b_nS^n$ defines the integral measure
\[
 \int f\,d\mu=\sum_{n\ge0}\Delta^nf(0)b_n.
\]
Indeed for a residue indicator modulo $q^r$,
$\Delta^nf(0)=q^{-r}\sum_{\zeta^{q^r}=1}\zeta^{-a}(\zeta-1)^n\to0$.
Uniform approximation by locally constant functions gives convergence for every continuous $f$ and $|\int f\,d\mu|_q\le\|f\|_\infty$. The binomial moments are $b_n$, the exponential transform is $H(e^{\Omega_qz}-1)$, multiplication gives convolution, and connected translation multiplies the measure by its residue character.

We apply this construction to the finite integral-vacuum expansion in Proposition~\ref{cm:prop:cm-integral-vacuum}. The trace coordinates of its rank-one product are
\[
 \ell_i(Z)=\frac{\Omega_0}{q_1a_S}\sum_\tau\tau(\zeta^{-i})Z_\tau,\qquad
 \operatorname{tr}_i(v)=q_1^{-1}\operatorname{Tr}_{E/K}(\zeta^{-i}v),\qquad
 S(Z)=\prod_{i=0}^{q_1-1}\theta(\ell_i(Z))^{q_1}.
\]
The frame identity gives $R(r(v),r(v'))=q_1\sum_iR_\Lambda(\Omega_0\operatorname{tr}_i(v),\Omega_0\operatorname{tr}_i(v'))$. We put $R_{\rm Hom}=\sum_{j<m}n_jn_{j+1}$. If $B_0$ clears the prime-to-$q$ shifts, the Chinese remainder theorem gives, for each residue vector $u$,
\[
 b(u)\in2B_0q_1^5\mathfrak a_0^{R_{\rm Hom}},\qquad
 b_{\bar w_\tau,e}\equiv0\pmod{q^2},\qquad
 b_{w_\tau,e}\equiv-(\sqrt{-d})_{\bar w_\tau}u_{\tau e}\pmod q.
\]
Then $\operatorname{tr}_i(-b(u)/q)\in2\mathfrak p^{-1}\bar{\mathfrak p}$ and the mixed pairings satisfy the integrality condition in Equation~\eqref{EB:ar:connected-translation}. The equality of alternating forms cancels the half-phases. Tensor products, $q_1$-fold convolution and the integral trace map yield a single integral measure $\nu_{\gamma,\iota}$, independent of $u$, with
\begin{align}
 (D_uS_\gamma)(\pi_MP_*a_SZ/\Omega_0)
 &=\int\zeta_q^{\kappa\langle u,y_J\rangle}
       e^{\kappa'\langle y,Z\rangle}\,d\nu_{\gamma,\iota}(y),
       \quad\kappa,\kappa'\in\mathcal O^\times,
       \label{EB:ar:joint-transform}\\
 Q(\partial)J_{\gamma,J,c}(0)
 &=q^{|J|}\int_{\kappa y_J\equiv c\pmod q}
            Q(\kappa'y)\,d\nu_{\gamma,\iota}(y).
       \label{EB:ar:joint-moment}
\end{align}
Here $D_u=T_{-r(b(u)/q)}$, $S_\gamma$ is a prime-to-$q$ translate of $S$, $J$ is the set of restricted coordinates, and $J_{\gamma,J,c}=\sum_u\zeta_q^{-\langle u,c\rangle}D_uS_\gamma$. The scale is a unit by Equation~\eqref{cm:eq:cm-period-contract}. Finite Fourier summation and ordinary differentiation give the second equality. The raw factor $q^{|J|}$ cancels only the denominator of the corresponding characteristic-function projection.

We next identify its residue cells. At a split component, for $X\in M_{l,n}(\mathbb Q_q)$, we set
\[
 I(X)=\mathbf1_{X\text{ integral},\ Xe_n\equiv e_l\ (q)},\qquad
 J(X)=\mathbf1_{X\text{ integral}}\psi_q(e_l^TXe_n),\qquad
 E_r=\operatorname{diag}(I_{r-1},q),\quad D_r=E_r^{-1}.
\]
For $y=(u,c)$ with $c\ne0$, we take $k_y=\left(\begin{smallmatrix}I+uu^T/c&u\\u^T&c\end{smallmatrix}\right)$, so $\det k_y=c$, and put $W_r=\sum_y\psi_q(c)R_r(k_y)$. The full split characters and covariance are
\begin{align}
 \chi_h&=a'\vartheta^{-n}=\mu,\qquad
 \chi_g=\vartheta^l/b'=\mu^{-1},\qquad
 (a',b')=(\mu\upsilon_1^{n/2},\mu\upsilon_1^{l/2}),\quad\upsilon_1=\vartheta^2,
       \label{EB:ar:mirror-characters}\\
 \omega(g,h)F(X)&=\chi_h(\det h)\chi_g(\det g)
 |\det h|^{-n/2}|\det g|^{l/2}F(h^{-1}Xg),\notag\\
 R_l(h)\mathcal T_FR_n(g)&=\mathcal T_{\omega(g^{-1},h)F}.
       \label{EB:ar:kernel-covariance}
\end{align}
For $R^{q-1}=1$, the equality
\[
 (1-R)\sum_{i=0}^{q-2}(q-2-i)R^i
 =(q-1)I-\sum_{i=0}^{q-2}R^i
\]
annihilates the source-unit-invariant zero-corner slice on $X^{\rm ram}$. On its complement the finite sum defining $W_l\mathcal T_I$ equals $\mathcal T_J$. Writing $X=[A,b]$ gives
\[
 Xk_y^{-1}E_n=[A_0,q(b-A_0u)/c],\qquad A_0=A-bu^T/c.
\]
The direct support selects precisely the last row $y^T$ of $E_lX$, and the same augmentation removes its zero-corner slice. Since $\chi_h(q^{-1})/\chi_g(q)=1$, including the full uniformizer value, we obtain
\begin{equation}\label{EB:ar:mirror}
 W_l\mathcal T_I=\mathcal T_J,\qquad
 R_l(D_l)\mathcal T_J=q^{(l-n)/2}\mathcal T_I R_n(D_n)W_n.
\end{equation}
The row and column stabilizers satisfy
\begin{equation}\label{EB:ar:row-level}
 E_rK_r^cD_r=K_r^r,\qquad
 I(D_lTE_n)=\mathbf1_{T\text{ integral},\ e_l^TT\equiv e_n^T\ (q)}.
\end{equation}
At row components we therefore use $\omega(E_n,E_l)I,J$. We write $S_j=R_j(\delta_j)$, where $\delta_j=E_{n_j}$ at row components and $1$ at column components, and put $A_j=S_{j+1}\mathcal T_I S_j^{-1}$, $B_j^N=S_{j+1}\mathcal T_J S_j^{-1}$. Tensoring Equation~\eqref{EB:ar:mirror} and conjugating by these row changes gives the chain identity
\begin{equation}\label{EB:ar:mirror-chain}
 \rho_{j+1}(D_{n_{j+1}})B_j^N
 =\mathcal U_{j+1}A_j
 =q^{f(n_{j+1}-n_j)/2}A_j\mathcal U_j,\qquad
 \mathcal U_j=\rho_j(D_{n_j})\sum_y\psi_q(c)\rho_j(k_y).
\end{equation}
Here $\rho_j(a)=S_jR_j(a)S_j^{-1}$. These operators commute with the simultaneous central residue action. In a raw junction $\sum_yI_y(T)J_y(R)$, simultaneous middle translation identifies every nonzero $y$ with $e_l$ and cancels the two translations in their Haar composition. The multiplicity $q^l-1=[K_l:K_l^c]$ cancels precisely that middle class-volume change. The source inverse volumes remain those of Proposition~\ref{EB:reference-coeff}.

For the one-row evaluation lattice $L$, $R(E)e_\beta=q^{\beta_k}e_\beta$. At a row pole factor we use $(L^\vee,L_L)=(L,R(E)L)$, while at a column pole factor we use $(R(D)L,L)$. The opposite matrices $k_y^{-T}E$ and $Ek_y^{-T}$ are integral. If $ha=\gamma h'k$ is a class correction, the matrix on transported values is
\[
 R_\iota(h^{-1}\gamma h')\chi(k)=R_\iota(ak^{-1})\chi(k).
\]
The character is a unit. At row level $k_yDk^{-1}E\in\mathrm{GL}_k(\mathcal O)$ by Equation~\eqref{EB:ar:row-level}, while at column level $Dk_yk^{-1}L\subseteq DL$. Tensoring and summing gives
\begin{equation}\label{EB:ar:source-gauge}
 \mathcal U_0\Lambda_L\subseteq\Lambda^\vee,\qquad
 \Lambda_0\subseteq\Lambda^\vee,\qquad
 q^{|A|a}\Lambda^\vee\subseteq\Lambda_L,\qquad
 \operatorname{col}_q(\Lambda^\vee/\Lambda_L)
 =\frac{|A_{\iota,\rm pole}|a}{k}d_X.
\end{equation}
The last equality uses symmetry of the degree-$a$ monomials,
\[
 \sum_{|\beta|=a}\beta_k=\frac ak\binom{a+k-1}{k-1}.
\]
We put $d_*=|A|a$ and $s=m/2$. To keep the same lattice through the $s$ applications of the mirror operator, we impose all the conditions on the initial source,
\begin{equation}\label{EB:ar:aux-intersection}
 \Lambda^{(j)}=\Lambda_0^{\rm ram}\cap
     \bigcap_{0\le i<j}\mathcal U_0^{-i}\Lambda_L,
 \qquad 0\le j\le s+1.
\end{equation}
By Equation~\eqref{EB:ar:source-gauge}, $\mathcal U_0^j\Lambda^{(j)}\subseteq\Lambda^\vee$. The map $v\mapsto\mathcal U_0^jv\bmod\Lambda_L$ therefore identifies $\Lambda^{(j)}/\Lambda^{(j+1)}$ with a submodule of $\Lambda^\vee/\Lambda_L$. Also $q^{d_*}\mathcal U_0\Lambda^\vee\subseteq\Lambda^\vee$, so for $0\le i\le s$ we have
\[
 \mathcal U_0^i q^{(s+1)d_*}\Lambda_0^{\rm ram}
 \subseteq q^{(s+1-i)d_*}\Lambda^\vee\subseteq\Lambda_L.
\]
Adding the quotient lengths and using the original size bounds gives
\begin{equation}\label{EB:ar:aux-filter}
 \begin{gathered}
 \operatorname{col}_q(\Lambda_0^{\rm ram}/\Lambda^{(s+1)})
 \le(s+1)\frac{|A_{\iota,\rm pole}|a}{k}d_X\le mfb\,d_X,\\
 q^{(s+1)|A|a}\Lambda_0^{\rm ram}\subseteq\Lambda^{(s+1)}.
 \end{gathered}
\end{equation}
By Lemma~\ref{lem:pullback-colength} the preimage under $P$ has at most this colength.

For the matrices in the joint measure we put $X_{j,\tau}=T_{m-1,\tau}\cdots T_{j,\tau}$. Exterior naturality gives the complete chain symbol
\begin{equation}\label{EB:ar:chain-symbol}
 K_{m-1}(T_{m-1})\cdots K_0(T_0)v_w
 =\bigotimes_\tau\left((X_{0,\tau}w_\tau)^{\otimes a_\tau}
 \otimes\bigotimes_{j<m}
 ((\wedge^{n_j}X_{j,\tau})\epsilon_j)^{\otimes C_{j,\tau}(n_j)}\right).
\end{equation}
The terminal branch evaluates the singleton part at $r_{*,\tau}=e_{n_m}^TX_{0,\tau}$ and leaves integral determinant polynomials. Equation~\eqref{EB:ar:row-level} gives $r_{*,\tau}\equiv\rho_\tau^me_k^T\pmod q$ for a unit $\rho_\tau$. Thus, for $\mathcal P=A\cap V_\iota$, a source monomial $\beta$ and $d(\beta)=\sum_{\tau\in\mathcal P}\beta_{\tau,k}$, every coefficient of the terminal polynomial satisfies
\[
 q^{d(\beta)}Q_{\beta,I}(T)\in q^{\sum_{\tau\in\mathcal P}a_\tau}\mathcal O.
\]
Equation~\eqref{EB:ar:joint-moment} and $v_\iota(c_N)=\sum_{\tau\in V_\iota}(a_\tau-m\Delta/2)$ therefore imply
\begin{equation}\label{EB:ar:terminal-moment}
 v_\iota\bigl(c_N^{-1}q^{d(\beta)}Q_{\beta,I}(\partial)F_{\gamma,W}(0)\bigr)
 \ge |V_\iota|m\Delta/2.
\end{equation}
The transported factor $\eta_{h_*}$ is a unit by Equation~\eqref{EB:branch-scalar}. After the singleton and terminal contributions, the determinant weight of each paired raw kernel at an embedding is $\kappa_\tau+O(m\Delta+n_m)$, of absolute value at most $2b$. Its two physical halves contribute a gauge at most $q^{2fb}$, so the $m/2$ pairs cost at most $q^{mfb}$. The source/target character quotient in Equation~\eqref{EB:ar:mirror} is one and its half-density has nonnegative valuation. The direct residue Fourier expansion
\[
 \mathbf1_{\bar T=t}=q^{-D}\sum_{\lambda\in\mathbb F_q^D}
 \psi_q(\lambda\cdot(\bar T-t)),\qquad D\le2fn_jn_{j+1}\le fb,
\]
costs at most $q^{mfb}$ over all arrows. Using Equation~\eqref{EB:ar:mirror-chain} on the successive source filters, we conclude
\begin{equation}\label{EB:ar:aux-integrality}
 v_\iota(U_\xi^\circ v)\ge-2mfb=-E_N
 \qquad(v\in\Lambda^{(m/2+1)}).
\end{equation}
The comparison scalar already includes the fixed homogeneous vacuum amplitude.

\subsection{One lattice for all labels}
\begin{proposition}\label{B:common-lattice}
For each orientation $\iota$ above $p$ a single full sublattice $L_p\subseteq M_p$ works for every admissible $\xi$, in the sense that
\begin{equation}\label{eq:B:source-lattice}
 \operatorname{col}_p(M_p/L_p)\le d_XE_p,
 \qquad v_\iota(U_\xi^\circ(Pv))\ge\operatorname{gain}(p)-E_p\quad(v\in L_p).
\end{equation}
One integer $c_*>0$ satisfies $c_*M_p\subseteq L_p$ for every $p$ and $\iota$, with $\log c_*\ll m^2faL+b$.
\end{proposition}
\begin{proof}
If $t_p>0$, take $L_p=Y_p^m M_p+p^{t_p}M_p$. Inequalities~\eqref{EB:ar:marked-image} and~\eqref{EB:ar:ordinary-image} bound the two images. By Proposition~\ref{EB:ar:smith},
\[
 \operatorname{col}_p(M_p/L_p)=\ell_{t_p}(Y_p^m)\le d_X\loss(p)\le d_XE_p .
\]
At every remaining nonsplit prime below $x_1$ take $L_p=M_p$ by Inequality~\eqref{EB:ar:ordinary-image} with $t_p=0$. At $N$ take the preimage under the integral augmentation $P$ of the lattice in Equation~\eqref{EB:ar:aux-filter}. Lemma~\ref{lem:pullback-colength} bounds its colength by $d_X E_N$; Equation~\eqref{EB:ar:aux-integrality} gives the required valuation. At the uncharged primes take $L_p=M_p$ by Equation~\eqref{cm:eq:cm-general-derivative}, with $c=\pi_M$, $\delta=\bar\pi_M$, the integral finite tests and the unit terminal factor away from $N$. Each choice treats the full admissible family. By the inclusion in Equation~\eqref{EB:ar:aux-filter}, the integer $c_*=N^{(m/2+1)|A|a}\prod_{t_p>0}p^{t_p}$ satisfies $c_*M_p\subseteq L_p$. Since $t_p\le j_p$, Proposition~\ref{prop:N} and Inequalities~\eqref{EB:ar:prime-sum}--\eqref{EB:ar:budget} give
\[
 \log c_*\le25m(m/2+1)|A|aL+4mfa\log x_1+b\ll m^2faL+b.
\]
\end{proof}

\subsection{Reference height}
\begin{proposition}\label{B:reference-height}
For $e\in\mathscr E$ and $\sigma\in\Aut(\C)$,
\[
 \log\|\sigma(A_1T^\circ e)\|_{G_1}^2\le c_s-|A|a\log N+u,\qquad
 m(s_\infty(a)-s_{\rm main})-a\log N\le32aL .
\]
\end{proposition}
\begin{proof}
For the reference norm we use the single expansion of $A_1T^\circ e$ from Equation~\eqref{EB:comparison}. Its coefficient mass per tuple is at most $|H|^{3/2}\mathcal B^{3m}N^{f\sum_{i<m/2}n_{2i+1}}$ by Proposition~\ref{EB:reference-coeff} and Equation~\eqref{EB:raw-mask}. Its log squared mass is $o(u)$, and the class count has logarithm at most $O(mx^{38})=o(u)$ by Equation~\eqref{eq:manual-3-6}. The source has log squared norm at most $u/2$ by Equation~\eqref{EB:source-height}; the augmentation costs $2f\log(N-1)=o(u)$. The terminal map costs at most $-|A|a\log N+fm\Delta\log N/2+x^{70}$ by Equation~\eqref{EB:ar:terminal-norm}.

For an arrow with row lengths $l_{\tau i}$, take $T_0=M/\Omega$, $D_0=fn_jn_{j+1}$ and $\delta=(a+1)^{-1}$ in the common Gaussian estimate, Equation~\eqref{eq:edge-parametric}. Equations~\eqref{eq:jettransport} and~\eqref{eq:tmod} verify its squared-singular-value hypothesis. Its log squared norm is at most
\[
 \sum_{\tau,i}s_\infty(l_{\tau i})+\frac{\sum_{\tau,i}l_{\tau i}}{a+1}
 +2D_0\log(2a+4)+O_d((q_1n_jn_{j+1}+1)^2).
\]
All terms after the first sum, added over the arrows, are $o(u)$. The function $s_\infty(l)=\log(l!)+l\log T_0$ has increasing increments bounded by $25L$ for $l\le2a$. Equation~\eqref{EB:ar:row-bounds} gives, before the singleton columns, row bound $C_\tau=\kappa_\tau+x^{60}$ and total bound $kC_\tau$. Convexity with $s_\infty(0)=0$ therefore gives a contribution at most $k s_\infty(C_\tau)$; adding the singleton costs at most $s_\infty(a_\tau)+25LC_\tau$. Since $s_\infty(C_\tau)\le s_\infty(\kappa_\tau)+25Lx^{60}$, the sum over all arrows is bounded by
\[
 c_s+25mfL\{b+(k+2)x^{60}\}=c_s+o(u),
 \qquad c_s=m(|A|s_\infty(a)+kJ).
\]
The coefficient, class, source and terminal bounds above now give $\log\|\sigma(A_1T^\circ e)\|_{G_1}^2\le c_s-|A|a\log N+u$.

Finally Equation~\eqref{eq:omega}, Lemma~\ref{lem:constant} and Stirling's formula give $s_\infty(a)-s_{\rm main}=a(\bar w+G)+O(\log a)$. Substituting the lower endpoint of the interval for $\log N$ in Proposition~\ref{prop:N}, we find
\[
 m(s_\infty(a)-s_{\rm main})-a\log N
 \le a(G+15L/2)+O(m\log a)\le32aL,
\]
since $G=\log(M\rd(E)/(2\pi))\le23L$.
\end{proof}

\section{Global complementary exchange}\label{sec:exchange}
We now compare two complementary periods in the signed oscillator of Equations~\eqref{eq:fullpair}--\eqref{eq:alternating}. We keep the determinant characters and complex phase under every change of frame. The comparison will apply to the turns in Sections~\ref{sec:turns}--\ref{sec:completion}. Sections~\ref{sec:proofD-start}--\ref{sec:last} specify the additional comparisons for weighted outputs.
We use the split action of Equation~\eqref{eq:split} and the measures of Section~\ref{B:slices}. Put $\upsilon_1(z/\bar z)=\upsilon(z)^2$. We work with unimodular finite Hermitian lattices in the normalized frames. The finite quadratic algebras are split or unramified. We use the rational theta functional $\mathcal T$ with the compatible quotient measures of that section. Set
\[
 \widetilde\nu(z)=\nu(z/\bar z),\qquad
 \gamma_j=\nu^{-1}\upsilon_1^{j/2},\quad
 \delta_j=\nu\upsilon_1^{j/2}\quad(j\text{ even}).
\]
At a complex place we take the square of the ordinary absolute value on $E$. Let $R$ denote the selected factors of the exact nonempty split tame conductor, $C_R=R\cup\bar R$, and $Q_R=\prod_{w\in R}q_w$. We set
\begin{equation}\label{eq:Lstar}
 \calL(j)=Q_R^{j^2}\prod_{i=1}^j|L^{C_R}(i,\widetilde\nu)|^2\quad(j\ge0),\qquad
 \calL(-j)=\calL(j)^{-1}.
\end{equation}
The archimedean character of $\widetilde\nu$ is $(z/|z|)^{2\mu_\tau}$ with integral $\mu_\tau$. The norm-one character is unitary.

Let $W,V,U$ have ranks $n,a,b$, $n=a+b$ even. At every real place the negative index of $W$ is the sum of those of $V,U$, and $2q+2\le n\le2q+2\mu_\tau$ where $q$ is the negative index of $W$. For simplicity we write the proof with the common negative index used in the native rows. The finite standard data for a primitive row $P\in M_{b,n}(\OO_R)$ are
\begin{equation}\label{eq:data}
 \Phi_P(Z)=1_{M_{a,n}(\OO_R)}(Z)\chi^{-1}\left(\det\binom PZ\right),\qquad
 \Psi_P(C)=1_{M_{n,b}(\OO_R)}(C)\chi^{-1}(\det PC),
\end{equation}
where $\chi$ is the selected unit restriction of $\widetilde\nu$, extended by zero on nonunits. For $X(g)=(0\ I_a)g^{-1}$ and $Y(g)=g\binom{I_b}{0}$, we write $Pg=(PY(g)\ B)$. Then
\[
 \binom{P}{X(g)}g=\begin{pmatrix}PY(g)&B\\0&I_a\end{pmatrix},\qquad
 \det\binom{P}{X(g)}=\det(PY(g))\det(g)^{-1}.
\]
For integral $g$ the indicators are one, and the unit character gives the matching condition. Any reordering of the rows multiplies the character by its value on the permutation determinant.

\begin{theorem}[Complementary comparison for the standard normalized data]\label{thm:exchange}
For fixed archimedean weights, normalized spaces and small real Schwartz vector, we use the adjoint-transported frames and the padded standard row and column functions constructed in the proof. There is a large real Schwartz vector, chosen before the finite conductor and its characters, and a positive constant $C$, independent of those characters, such that for $e=(a-b)/2$
\begin{equation}\label{eq:target}
 I_{W,V}(g;\Phi)=c_\nu I_{U,W}(g;\Psi),\qquad
 |c_\nu|^2=C\calL(e),\qquad c_\nu\ne0,
\end{equation}
for matched standard data, and hence for all matched primitive data by Lemma~\ref{lem:matched-extension}. The pair characters satisfy $\alpha[a]\alpha'[b]=\widetilde\nu^{-1}$, with exterior character $\gamma_n$. In particular the scalar is common to the finite residue pairs; its phase is the scalar of the complex identity, not a choice of square root in Equation~\eqref{eq:target}.
\end{theorem}

\subsection{Matched primitive data}\label{sec:matched}
Here $m=n=a+b$, $E_R=\prod_{w\in R}E_w$, $O_R=\prod_{w\in R}\mathcal O_w$, $K_d=\GL_d(O_R)$ and $\chi_0(d)=\widetilde\nu(d)|d|^{m/2}$. Call an integral column frame primitive if it has an integral left inverse. For full-rank $Z\in M_{m,d}(E_R)$, the lattice $\{v:Zv\in O_R^m\}=uO_R^d$ determines the unique $uK_d$ with $Zu$ primitive, by saturation. This class is locally constant since primitivity is open.

For a locally constant function of compact support in the full-rank locus with $f(Zk)=\chi_0(\det k)^{-1}f(Z)$ for $k\in K_d$ put
\[
 \mathcal S f(Z)=\sum_{rK_d\in\GL_d(E_R)/K_d}\chi_0(\det r) f(Zr).
\]
Covariance removes dependence on representatives. The sum is finite since $Z$ has a left inverse and $Zr$ ranges within compact full-rank support. We call a row and a column with these fiber characters matched if
\begin{equation}\label{A3:eq:ex-matched}
 \mathcal S(\Phi^{\mathsf T})(X(k)^{\mathsf T})
 =\chi_0(\det k)\mathcal S\Psi(Y(k))
 \qquad(k\in\operatorname{GL}_m(E_R)),
\end{equation}
where $\Phi^{\mathsf T}(Z)=\Phi(Z^{\mathsf T})$.

For primitive data the matching rule on integral $k$ also works over finite quotients of $O_R$. In either ring a split injection has a free complement, factor by factor. The first columns $Y$ of $k$ span the kernel of the last rows $X$ of $k^{-1}$. Fixing $X$ allows exactly $k\mapsto k\left(\begin{smallmatrix}h&C\\0&I_a\end{smallmatrix}\right)$. The factor $\chi(\det h)$ from the determinant cancels the column character at $Yh$. Thus the column determines a unique matched primitive row at every residue depth.

\begin{lemma}\label{A3:lem:ex-match}
Suppose $\Phi,\Psi$ have primitive integral support and satisfy Equation~\eqref{A3:eq:ex-matched} for integral $k$. Then they satisfy Equation~\eqref{A3:eq:ex-matched} for every $k\in\operatorname{GL}_m(E_R)$.
\end{lemma}
\begin{proof}
We choose $r,u$ making $r^t X(k)$ and $Y(k)u$ primitive. They give the frames of $j=k\operatorname{diag}(u,r^{-t})$. The columns span the kernel of the rows by saturation and rank. Splitting the row surjection thus gives $i\in K_m$ with the same frames. Then $j^{-1}i$ is block upper unipotent, so $\det i=\det k\det u/\det r$. Matching at $i$ gives
\[
 \chi_0(\det r)\Phi(r^{\mathsf T}X(k))
 =\chi_0(\det k)\chi_0(\det u)\Psi(Y(k)u).
\]
These are the only possible nonzero summands.
\end{proof}

Let $\mathcal L,\mathcal L'$ denote the two theta integrals on rows and columns. Translating the large target by $g^{-1}$ in Equation~\eqref{eq:split} gives the canonical determinant and half-density factor
\begin{equation}\label{A3:eq:ex-target-covariance}
 \chi_0(\det g)\mathcal L(\Phi(g\cdot))=\mathcal L(\Phi)
 \qquad(g\in\operatorname{GL}_a(E_R)).
\end{equation}
Choose symmetric representatives for $\GL_a(E_R)/K_a$ by replacing $uDv$ in Smith form by $uDu^t$. Transposition makes these representatives for $K_a\backslash\GL_a(E_R)$ as well. Partition the support by the class $K_a r$ with $X^t r^{-1}$ primitive. Only finitely many occur by compactness. Applying Equation~\eqref{A3:eq:ex-target-covariance} to each part with $g=r^t$ gives
\[
 \mathcal L(\Phi)=\mathcal L(P\Phi),\qquad
 (P\Phi)(X)=\one_{X^t\ {\rm primitive}}\mathcal S(\Phi^t)(X^t).
\]
Each primitive $X=X(k)$ admits an integral completion $k$. Matching gives $(P\Phi)(X)=\chi_0(\det k)\mathcal S\Psi(Y(k))$, so $\mathcal D_C(\Psi)=\mathcal L(\Phi)-C\mathcal L'(\Psi)$ is well-defined and linear on the matched columns for every complex $C$.

For $G\in\operatorname{GL}_m(E_R)$, $d=\det G$, the pair
\[
 \bigl(\chi_0(d^{-1})\Phi(\cdot G^{-1}),\ \Psi(G\cdot)\bigr)
\]
is matched by Equation~\eqref{A3:eq:ex-matched} at $Gk$, where $X(Gk)=X(k)G^{-1}$ and $Y(Gk)=GY(k)$. With the indicated row and column actions the source multiplier of the large integral is
\[
 (\widetilde\nu^{-1}\upsilon^b)(d)^{-1}|d|^{a/2}\chi_0(d^{-1})
 =\upsilon(d)^{-b}|d|^{-b/2},
\]
the same as in the inverse conjugate-transpose small model by Equation~\eqref{eq:split} and $\alpha[a]\alpha'[b]=\widetilde\nu^{-1}$. Thus $\ker\mathcal D_C$ is invariant even under nonunit dilations.

Let $s\in M_{b,m}(O_R)$ be an integral primitive row frame, $\eta$ a determinant character of $\operatorname{GL}_b(O_R)$ extended by zero on nonunits, and
\[
 \Psi_s(y)=\one_{M_{m,b}(O_R)}(y)\eta(\det sy).
\]
We give $K_R=K_m$ probability measure.
\begin{lemma}[Generation from one positive multiple]\label{A3:lem:ex-cyclic}
Let $p=r\Psi_s$ be compactly supported and locally constant, with
$r\ge0$. Suppose $p(x)\ne0$ for an integral $x$ with $sx=I_b$.
Then the algebraic span of the $\operatorname{GL}_m(E_R)$-translates
of $p$ contains every locally constant function $\Psi$ supported on
the integral primitive columns and satisfying
\[
 \Psi(yu)=\eta(\det u)\Psi(y)
       \qquad(u\in\operatorname{GL}_b(O_R)).
\]
In particular it contains $\Psi_s$ and every column matched for the
character $\eta^{-1}$.
\end{lemma}
\begin{proof}
We choose a tuple of uniformizers $\pi$ and $c\ge1$ such that $\Psi$ is constant modulo $\pi^c$. We put $d=xs+\pi^{-c}(1-xs)$. For $k\in K_R$ and $z=dky$ with $p(z)\ne0$, $U=sz$ is a unit matrix and $y=k^{-1}xU+\pi^c k^{-1}(z-xU)$. Thus $\Psi(y)=\Psi(k^{-1}x)\eta(\det U)$, and for all $y$
\[
 \Psi(k^{-1}x)p(dky)=|p(dky)|\Psi(y).
\]
The integral of $|p(dky)|$ over $K_R$ is constant on primitive columns by transitivity and positive at $x$ since $dx=x$. The left integral is a finite sum of translates by compactness and local constancy. Finally matching at $k$ and $k\operatorname{diag}(u,I_a)$ gives precisely the required covariance for $\chi=\eta^{-1}$.
\end{proof}

For nontrivial characters $\eta$ of $k_w^\times$ and $\psi_0$ of the additive residue field put
\[
 G(T)=\sum_{r\in\operatorname{GL}_b(k_w)}\eta(\det r)\psi_0(\operatorname{tr}(Tr)).
\]
For singular $T$, scale a line in its kernel by a unit $c$ with $\eta(c)\ne1$ and fix a complement. Left multiplication of $r$ by this matrix shows $G(T)=\eta(c)G(T)=0$. Otherwise $r\mapsto Tr$ gives $G(T)=\eta(\det T)^{-1}G(I_b)$. Additive Plancherel gives $\sum_T|G(T)|^2=q_w^{b^2}|\GL_b(k_w)|$, hence $|G(I_b)|^2=q_w^{b^2}$.

\begin{lemma}[Extension to primitive data]\label{lem:matched-extension}
At fixed real vectors, a common scalar in Equation~\eqref{eq:target} for the standard pair extends to every matched primitive pair, at any finite auxiliary depth.
\end{lemma}
\begin{proof}
For the difference $\mathcal D_C$ above, the standard identity places $\Psi_s$ in the kernel. The full linear group preserves the kernel, so Lemma~\ref{A3:lem:ex-cyclic} with $p=\Psi_s$ puts the entire primitive column module in the kernel. The factorization through the column gives the conclusion for the row. For a zero complementary rank the assertion is simply linearity on the unique empty frame.
\end{proof}
\subsection{Convergence and the two line coordinates}
We apply Lemma~\ref{lem:rapid} with the slice normalization of Section~\ref{B:slices}.
For the standard large row at a top coefficient, $P$ reads the dual of $K$. Invertibility of $\binom PZ$ implies that $Z|_{K^\perp}$ is an isomorphism. This condition remains true after the residual parabolic changes. We will not use Equation~\eqref{eq:retained} for the nonzero isotropic-line terms at equal rank; that case uses the grouped calculation below.

\subsubsection*{Signed source and target slices}
We choose hyperbolic lines $k,k^\vee$ in the source and $x_0,x_0^\vee$ in the target, with complements $S_1,T_1$. The source mixed-model coordinate is $x=Zk$. For an element $n(c,z)$ of the source radical its central slice multiplier is
\[
 \psi_F\left(\tfrac12\operatorname{Tr}_{E/F}\mathfrak j\tr(x^*J_Tx\,z)\right),
\]
and its remaining operator is the residual translation with coordinate $xc$. These formulas follow by substituting the elementary radical matrices into the symmetric Heisenberg law for the form in Equation~\eqref{eq:alternating}. At $x=0$ the operator is the identity. The bare source line Levi $m(u)$ acts by
\begin{equation}\label{eq:source-line}
 f(x)\longmapsto\upsilon(u)^r|u|^{r/2}f(xu),\qquad r=\rk T.
\end{equation}
The residual target action includes $\upsilon_1^{-1}(\det h)$ for the removed source plane. For the target zero slice on $\Hom(S_1,T)$, the bare target Levi $m(a)$ contributes $\upsilon(a)^{-(n-2)}|a|^{(n-2)/2}$, $n=\rk S$, and the target radical acts trivially there. The residual source inverse character changes by $\upsilon_1$ for the removed target plane.

These are the hyperbolic Schr\"odinger Levi formulas with the signed splitting in Proposition~\ref{prop:splitting}. In particular at a split factor $m(u)$ multiplies the primal column by $u_w$ and the dual column by $\bar u_w^{-1}$. Partial Fourier transformation of the latter in Equation~\eqref{eq:split} contributes $|\bar u_w|^r$ and gives Expression~\eqref{eq:source-line}. Interchanging the source and target and using adjoint coordinates gives the inverse character for the target zero slice. The same two hyperbolic coordinates in the nonsplit and real mixed models have ordinary substitution half-density $|u|^{r/2}$ and the fixed splitting character $\upsilon^r$. The radical multiplier follows from Heisenberg covariance. The remaining possible scalar is trivial, since the canonical radical operator is the identity at $x=0$, and commutation with a nonunit line dilation generates the radical (first its vector part, then its center). This is the sign convention for every slice below. Opposite Fourier transforms use the dual line with its self-dual measure, not an independently normalized theta distribution.

\subsection{The determinant-torus mean}
Suppose $S$ and $T$ have equal rank $r\ge2$ and contain hyperbolic planes. At a selected split place the finite datum has compact support in $\GL_r(E_w)$. We separate the exterior determinant character from the integrated character so that their product is one. The target translation in Equation~\eqref{eq:split} then identifies the equal-rank distribution on $\GL_r(E_w)$ with a twisted Haar distribution. By uniqueness of that distribution the period is right invariant under the selected split source group. As in the matching argument, strong approximation for $\SU(S)$ reduces constancy to the norm-one determinant torus.

\begin{lemma}[Determinant-torus constancy]\label{lem:torus}
The equal-rank period with exterior character $\gamma$ and integrated character $\xi$, $\gamma\xi=1$, is constant on $U(S)(\A_F)$ for each real Schwartz vector. In particular this holds for the equal-rank pair with target and inverse source twists $\gamma_r,\gamma_r$.
\end{lemma}
\begin{proof}
We average over the radical of a source isotropic line. Since the radical lies in $\SU(S)$, the average leaves the period unchanged. Integration over its center restricts the source line coordinate $x$ to
\[
 x^*J_Tx=0.
\]
The term $x=0$ vanishes at the selected split factor, since an invertible matrix $Z$ has $Zk\ne0$ for the first source frame vector $k$. For $x\ne0$ we average over the remaining radical coordinates. The residual functional is invariant under the Heisenberg translations with target image in $Ex$ and thus is the target zero slice in the mixed coordinates. By Witt extension we write the rational nonzero isotropic vectors as
\[
 x=\eta^{-1}x_0t,
 \qquad \eta\in P_X(F)\backslash U(T)(F),\quad t\in E^\times.
\]

We unfold the sum over $\eta$ and use the parabolic coordinates
\[
 h=n_Xm(a)h_1\kappa,
 \qquad a\in\A_E^\times,\quad h_1\in[U(T_1)],
\]
where $\kappa$ lies in a compact group. We denote the residual theta evaluation at $\kappa^{-1}x_0t$ after the target zero slice by $L(t;h_1,\kappa)$. At the selected factor the retained variables satisfy $Zk\in Ex_0$ and $Z(S_1)\subset x_0^\perp$. Surjectivity of $Z$ gives
\[
 \dim Z(Ek\oplus S_1)=r-1,\qquad
 Z(Ek\oplus S_1)=x_0^\perp=Ex_0\oplus T_1.
\]
Consequently $\pr_{T_1}Z|_{S_1}$ is surjective. Lemma~\ref{lem:rapid} with $p=0$ bounds the residual theta evaluation on the smaller pair. Restriction and partial Fourier transformation preserve the Schwartz space in $t$, and the compact $\kappa$ range gives uniform seminorms.

The full-rank support gives $L(0)=0$. Integration over $t$ makes the functional invariant under translations of the source line into $Ex_0$. The residual zero slice gives invariance under translations of the retained source into $Ex_0$, and the opposite source-line translations have trivial phase by isotropy. The resulting functional is therefore invariant under all translations into $Ex_0$. By the rank-zero modulation argument of Lemma~\ref{lem:rapid} it vanishes on the surjective finite datum, so
\[
 L(0)=0,\qquad \widehat L(0)=\int_{\A_E}L(t)\,dt=0.
\]
Let $Z_L(b)=\sum_{t\in E^\times}L(tb)$. With the paired trace Fourier transform, Poisson summation gives
\[
 L(0)+Z_L(b)=|b|^{-1}\bigl(\widehat L(0)+Z_{\widehat L}(\bar b^{-1})\bigr).
\]
Since $L(0)=\widehat L(0)=0$, we obtain
\begin{equation}\label{eq:poisson}
 Z_L(b)=|b|^{-1}Z_{\widehat L}(\bar b^{-1})
\end{equation}
with the paired Fourier convention. For each $A>0$, Schwartz lattice summation on compact representatives of the norm-one idele class group gives
\[
 Z_L(b)=O_A(|b|^{-A})\quad (|b|\ge1),\qquad
 Z_L(b)=O_A(|b|^{A-1})\quad (|b|\le1),
\]
where the second bound follows from Equation~\eqref{eq:poisson} and the same estimate for $\widehat L$. The uniform residual bounds of Lemma~\ref{lem:rapid} justify the unfolded integrations and the compact source averages.

The parabolic quotient contributes $|a|^{-(r-1)}d^\times a$. Applying Expression~\eqref{eq:source-line} and the target zero-slice law, the line-dependent factor for a source point $m(u)g_0$ is
\begin{equation}\label{eq:torusint}
 \upsilon(u)^r|u|^{r/2}\upsilon(a)^{-r}|a|^{-r/2}\xi(a/\bar a)
 \sum_{t\ne0}L(tu/a;h_1,\kappa).
\end{equation}
The other factors depend only on $h_1,\kappa,g_0$. Substituting $a=ub$ in Expression~\eqref{eq:torusint} gives
\[
 \upsilon(u)^r\upsilon(ub)^{-r}|u|^{r/2}|ub|^{-r/2}\xi(ub/\overline{ub})Z_L(b^{-1})
 =\xi(u/\bar u)\upsilon(b)^{-r}|b|^{-r/2}\xi(b/\bar b)Z_L(b^{-1}).
\]
The multiplicative Haar measure is unchanged by $a=ub$. If $P(g_0)$ denotes the period at the residual point $g_0$, the integral consequently satisfies
\[
 P(m(u)g_0)=\gamma(u/\bar u)\xi(u/\bar u)P(g_0)=P(g_0).
\]
By Hilbert 90 every norm-one idele has the form $u/\bar u$ with $u$ integral and invertible at almost every finite place. Since the period factors through the determinant, the displayed equality proves constancy.
\end{proof}

\subsection{Residual coefficient separation}
We use an additional hyperbolic plane to reduce the vanishing of the difference of two complementary periods to the vanishing of their nonsingular Fourier coefficients on normalized integral frames.

\subsubsection*{Opposite line means and shears}
Let $X=H_0^p\perp Y$, with a hyperbolic plane $Eu\oplus Eu'$ in $Y$, and let $K$ denote the isotropic frame of the first $p$ planes. We write $f=D(\Psi)$ for the difference of the two periods on the matched column module, with a fixed comparison scalar. Equation~\eqref{eq:split}, the finite matching argument and Lemma~\ref{lem:rapid} give the linearity and continuity of $D$ in the test vector, rational invariance in the exterior variable, integral-level invariance at the unmarked places, and equivariance at the selected split places. At a selected split place the multiplier is one for a unipotent.

For a nonsingular skew-Hermitian $T\in M_p(E)$, we define
\[
 f_T(g)=\int_{[S]} f(z(S)g)\psi_F(\tr(TS))\,dS,
\]
where $z(S)$ adds $KS$ to the dual frame $K^\vee$. Translation of the integration variable gives
\[
 f_T(z(S_0)g)=\psi_F(-\tr(TS_0))f_T(g).
\]
For rows $a,b\in\A_E^p$, the two unipotents $n_+(a)$ and $n_-(b)$ fix $K$ and act on the frame by
\[
 \begin{array}{c|ccc}
     &u&u'&K^\vee\\ \hline
 n_+(a)&u-Ka^*&u'&K^\vee+u'a\\
 n_-(b)&u&u'-Kb^*&K^\vee+ub
 \end{array}
\]
Their two products agree on $u,u',K$ and act on $K^\vee$ by
\begin{align*}
 n_+(a)n_-(b)K^\vee&=K^\vee+u'a+ub-Ka^*b,\\
 n_-(b)n_+(a)K^\vee&=K^\vee+ub+u'a-Kb^*a.
\end{align*}
Thus
\[
 n_+(a)n_-(b)=z(-a^*b+b^*a)n_-(b)n_+(a).
\]

We define the means on the opposite row quotients by
\[
 U_g(a)=\int_{[b]}f_T(n_-(b)n_+(a)g)\,db,\qquad
 V_g(b)=\int_{[a]}f_T(n_+(a)n_-(b)g)\,da.
\]
For $a_0\in E^p$, rational invariance and the commutator give
\[
 U_g(a+a_0)=\int_{[b]}f_T(n_-(b)n_+(a)g)
                  \psi_E(-\tr(Ta_0^*b))\,db,
\]
where $\psi_E=\psi_F\circ\operatorname{Tr}_{E/F}$. Since $T$ is invertible, the characters indexed by $a_0\in E^p$ exhaust the dual of $[b]$. Fourier uniqueness determines $f_T(n_-(b)n_+(a)g)$ from $U_g$ and hence determines $V_g$. Interchanging the polarizations gives the converse. The same commutator yields the translation laws
\begin{equation}\label{eq:opp}
 U_{n_+(a)g}(a')=U_g(a'+a),\qquad
 V_{n_+(a)g}(b)=\psi_E(-\tr(Ta^*b))V_g(b).
\end{equation}
The analogous identities hold for the other polarization.

At a selected split place the standard column is supported on $\det(l_0C)\ne0$, where $l_0$ is dual to $K$ and $l_0u=0$. For an admissible $g$ we set $l=l_0g$ and $k_1=g^{-1}u$, so $lk_1=0$. The functional $U_g(0)$ on the column datum is invariant under the shears $S_w=1+k_1wl$, by translation of the $b$ mean. We extend this invariance to $S=1+k_1c'$ for any row $c'$ with $c'k_1=0$.

On the support of $\Psi$ we set $w_C=c'C(lC)^{-1}$. Compactness of the support in the open locus $\det(lC)\ne0$ gives a compact range for $w_C$, contained in an additive lattice $D_0$. The relations $lk_1=c'k_1=0$ give
\[
 S_wSC=C+k_1(wlC+c'C)=S_{w+w_C}C,
 \qquad lS_wSC=lC,\quad c'S_wSC=c'C.
\]
In particular, whenever either translated function is nonzero the required translation by $w_C$ belongs to $D_0$. Changing $w$ by $w_C$ in the integral over $D_0$, we obtain
\begin{equation}\label{eq:shear}
 \int_{D_0}\Psi(S_wSC)\,dw=\int_{D_0}\Psi(S_wC)\,dw.
\end{equation}
Both averages are finite linear combinations of translates of the smooth column datum. Applying the invariant functional $U_g(0)$ to Equation~\eqref{eq:shear} and dividing by $\vol(D_0)$ proves its invariance under $S$. The argument requires no restriction of the column module to a smaller support. The opposite mean has the corresponding invariance with $u'$ in place of $u$.

We enlarge the isotropic frame to $Q=Eu\oplus K$. Writing $z_u(\sigma)$ for translation on the spare central line, the coefficient with index $0\oplus T$ is
\[
 f_{0\oplus T}(g)=\int_{[\sigma]}U_{z_u(\sigma)g}(0)\,d\sigma.
\]
By rational invariance and Equation~\eqref{eq:shear}, the integrand is invariant under rational skew scalars and those in the selected split completion. The sum of the rational additive line and its selected completion is dense in the adelic line. Indeed, a character on the rational quotient is indexed by a rational scalar; by local trace duality the scalar vanishes if the character is trivial on one completion. Continuity therefore gives
\begin{equation}\label{eq:border}
 f_{0\oplus T}(g)=U_g(0).
\end{equation}
The opposite coefficient similarly equals $V_g(0)$.

The radical $N_u$ of the parabolic fixing $Eu$ acts on $Q$ by matrices $A=\left(\begin{smallmatrix}1&c\\0&I_p\end{smallmatrix}\right)$. Since
\[
 A^*(0\oplus T)A=0\oplus T,
\]
the rational radical preserves the bordered coefficient. At the selected split factor the radical with vector parameter in one conjugate component acts by the shears $1+uc$ of Equation~\eqref{eq:shear}. Additive approximation in the vector quotient over $E$, followed by approximation in the skew scalar center over $F$, extends the invariance to the adelic radical. The admissible support condition is open, so in these approximations the changes at the conjugate factor may be taken sufficiently small. The same argument applies to $N_{u'}$ and $V$. In the applications away from the selected factors the changes have identity selected component.

\subsubsection*{Initial straightening and minimal index}
We first test points with identity real and selected components, allowing the other finite components to vary freely. Weak approximation in the rational unitary group and rational invariance extend vanishing on this set to all points by continuity. After a rational change of frame the corresponding normalized points preserve $K$ at the real and selected places.

\begin{lemma}[Straightening a nonzero coefficient]\label{lem:straight}
If $f_T(g)\ne0$ at a normalized point, some bordered coefficient with index $0\oplus T$ is nonzero at a point whose components away from the selected places have the form
\begin{equation}\label{eq:straight}
 P=n_Km(t,\gamma)g_0.
\end{equation}
Here $m(t,\gamma)$ scales $u,u'$ by $t,\bar t^{-1}$ and $K,K^\vee$ by $\gamma,\gamma^{-*}$; $g_0$ acts on the remaining orthogonal complement. The unipotent $n_K$ fixes $K,u,u'$ and acts trivially on $K^\perp/K$ within the complement of $u,u'$.
\end{lemma}
\begin{proof}
We expand $f_T$ in the remaining coordinates of the enlarged center. By Fourier uniqueness there is a nonzero bordered index $\left(\begin{smallmatrix}\sigma&\ell\\-\ell^*&T\end{smallmatrix}\right)$. With $x=T^{-1}\ell^*$, the rational frame change $u\mapsto u+Kx$ gives
\[
 \begin{pmatrix}1&x^*\\0&I\end{pmatrix}
 \begin{pmatrix}\sigma&\ell\\-\ell^*&T\end{pmatrix}
 \begin{pmatrix}1&0\\x&I\end{pmatrix}
 =\begin{pmatrix}\sigma+\ell T^{-1}\ell^*&0\\0&T\end{pmatrix},
\]
using $T^*=-T$. We denote the first diagonal entry by $\sigma'$. The point still fixes $K$ at the selected factors. The coefficient is invariant under the off-diagonal central shifts $1+uwl_0$ there since its mixed index is zero. Equation~\eqref{eq:shear} applies to this coefficient itself and gives invariance under every $u$-shear, in particular the spare center. Its character must be trivial, so $\sigma'=0$.

At each unmarked place we use the transitivity of the integral unitary group on primitive isotropic flags to put the point in the stabilizer of $Eu\subset Q$. In the nonsplit lattice a primitive isotropic frame $L$ extends to a hyperbolic frame by first taking a dual $L'$ with $L^*JL'=I$. If $G=L'^*JL'$, a matrix $C$ satisfying $C+C^*=G$ exists by surjectivity of the integral trace on the diagonal and triangular choice of the off-diagonal entries. The corrected dual satisfies
\[
 (L'-LC)^*J(L'-LC)=G-C-C^*=0.
\]
The remaining unimodular Hermitian complements have equal rank and are isometric. The split case is primitive flag extension on one factor and its dual on the other; neither construction divides by two.

The flag stabilizer is the product of $N_u$, the line Levi, and the stabilizer of $K$ in the smaller unitary group. The bordered coefficient is invariant under $N_u$, which leaves a point of the form in Equation~\eqref{eq:straight}. The factor $n_K$ remains as a residual integration variable. It fixes $K,u,u'$, commutes with $n_+,n_-$ and normalizes $N_u,N_{u'}$.
\end{proof}

Away from the selected factors we use the normalized integral hyperbolic frames. Let $\mathfrak d^{-1}$ be the additive trace-dual ideal for $\psi_E$. In these frames we choose the generator $\Delta_v=\mathfrak j\alpha_v\bar\alpha_v$. Thus $\Delta_v$ is skew and dividing a skew index by it gives a Hermitian matrix. For a point of the form in Equation~\eqref{eq:straight} we set
\[
 B_v(P)=\Delta_v^{-1}\gamma_v^*T\gamma_v,
 \qquad I(P)=\prod_{v\notin C_R}|\det B_v(P)|_v^{-1}.
\]
The local norms in $I(P)$ include both factors of each split algebra. To determine the index at a nonzero mean, we use right-level invariance under integral central translations. For an integral matrix $M$ in normalized coordinates, their character on the Fourier index is
\[
 \psi_F(\tr(\gamma_v^*T\gamma_v(M-M^*)))
   =\psi_E(\tr(\Delta_v B_v(P)M))=1.
\]
The choice of $\Delta_v$ identifies the trace-dual lattice, so testing matrix entries gives $B_v(P)\in M_p(\OO_v)$, including at places above two. Since $T$ is nonsingular, $I(P)$ is a positive integer.

\begin{proposition}[Unimodular index]\label{prop:min}
If the set in Lemma~\ref{lem:straight} is nonempty, it contains a point $P$ with $U_P\ne0$ at which all $B_v(P)$, $v\notin C_R$, are unimodular.
\end{proposition}
\begin{proof}
We choose $P$ with $U_P$ not identically zero and $I(P)$ minimal. For $a$ such that $U_P(a)\ne0$, we decompose the frame matrix of $n_+(a)m(t,\gamma)$ on $(u,K)$ by the local integral flag decomposition as
\[
 \begin{pmatrix}t&0\\-a^*t&\gamma\end{pmatrix}
 =\begin{pmatrix}1&\beta\\0&1\end{pmatrix}
   \begin{pmatrix}t_1&0\\0&\gamma_1\end{pmatrix}
   \begin{pmatrix}A_{11}&A_{12}\\A_{21}&A_{22}\end{pmatrix},
 \quad A\in\GL_{p+1}(\OO_v).
\]
The left factor lies in $N_u$; the right factor extends by the dual action and belongs to the integral right level. Since $n_K$ normalizes $N_u$ and commutes with $n_+(a)$, while $g_0$ commutes with the right factor, Equations~\eqref{eq:border} and~\eqref{eq:opp} give $U_{P_1}(0)=U_P(a)\ne0$ for the resulting point. The bottom row of the frame identity gives
\[
 -a_v^*t_v=\gamma_{1,v}A_{21,v},\qquad
 \gamma_v=\gamma_{1,v}A_{22,v},\qquad
 B_v(P)=A_{22,v}^*B_v(P_1)A_{22,v}.
\]
Taking determinants over all unmarked places, we obtain
\[
 I(P)=I(P_1)\prod_{v\notin C_R}|\det A_{22,v}|_v^{-2},
\]
where the square uses the local norm invariant under conjugation (or the product over conjugate split factors). All factors are at least one. Minimality gives equality, so each $A_{22,v}$ is invertible over the integral ring. The bottom rows then give
\begin{equation}\label{eq:Usupp}
 \gamma_v^{-1}a_v^*t_v\in\OO_v^p\quad\text{on the support of }U_P.
\end{equation}
The identical argument for $V_P$ uses the frame $(u',K)$, $t'=\bar t^{-1}$, the opposite radical, and the equivalence $V\ne0\iff U\ne0$. It gives $\gamma_v^{-1}b_v^*t'_v\in\OO_v^p$ on the support of $V_P$.

At an unmarked factor $v$, for $x$ with $B_vx$ integral we choose $a$ supported at $v$ with $\gamma_v^{-1}a^*t=x$. On the support of $V_P$ we set $y=\gamma_v^{-1}b^*t'$. Then $y$ is integral, and
\[
 \tr(Ta^*b)=\Delta_v y^*B_vx
\]
(where the trace of the right scalar is understood in the local pairing). Thus the character in Equation~\eqref{eq:opp} is one on the entire support of $V_P$. Equation~\eqref{eq:opp} gives $V_{n_+(a)P}=V_P$, so Fourier uniqueness gives $U_P(a'+a)=U_P(a')$ for all $a'$. For a point with $U_P(a')\ne0$, Condition~\eqref{eq:Usupp} implies
\[
 x=\gamma_v^{-1}(a'_v+a_v)^*t_v-\gamma_v^{-1}(a'_v)^*t_v\in\OO_v^p.
\]
Hence $B_v^{-1}\OO_v^p\subseteq\OO_v^p$. Together with the integrality of $B_v$ this proves unimodularity at each unmarked factor.
\end{proof}

\subsubsection*{Projection at the selected factors}
For a selected split factor we write $K,L$ for the two integral column frames with $l_0L=I_p$, $l_0K=0$. We choose the dual row $k'$ with $k'K=I_p$, $k'L=0$. On the standard column we set
\[
 p(C)=\sum_{A\in\GL_p(k_v)}\eta(\det A)\Psi_0((1+K\varpi^{-1}\widetilde A l_0)C),
 \quad \eta=\chi^{-1},
\]
with arbitrary integral lifts $\widetilde A$. Integral shears fix the standard column, so the relevant normalized Fourier index $T_v$ is integral. At a normalized point the projected coefficient has multiplier
\[
 \sum_A\eta(\det A)\psi_v(\tr(T_v A)).
\]
By the matrix Gauss calculation of Section~\ref{sec:matched}, the multiplier vanishes on singular reductions of $T_v$ and is nonzero on nonsingular reductions. To verify cyclicity, we consider a contributing term of $p(-\varpi^{-1}C)$ with argument $Z$. Since $(K l_0)^2=0$ and $l_0K=0$, inversion of its shear gives
\[
 C=K\widetilde A l_0Z-\varpi Z,\qquad
 k'C\equiv A l_0Z\pmod{\varpi}.
\]
The matrix $C$ is integral and its character $\chi^{-1}(\det k'C)$ equals $\eta(\det A)\chi^{-1}(\det l_0Z)$. Thus $p(-\varpi^{-1}C)$ equals the standard column with row $k'$ times a nonnegative integer-valued function counting the contributing terms. At $C_0=K-\varpi L$ we have $k'C_0=I_p$ and $l_0C_0=-\varpi I_p$. For $A=I$ we may take $Z=L$, which has $l_0Z=I_p$. Hence the multiple is positive at $C_0$. Lemma~\ref{A3:lem:ex-cyclic} applies with row $k'$ and column $C_0$, proving cyclicity also for the product over all selected factors. For $p=0$ no Gauss projection is necessary.

If the projected difference is nonzero at a normalized point, Fourier uniqueness gives a nonzero coefficient with $T_v$ unimodular at every selected factor. Lemma~\ref{lem:straight} and Proposition~\ref{prop:min} give a coefficient of the original standard difference whose index is unimodular also at the unmarked factors. Writing $T=\mathfrak j H$, we have at those factors
\[
 B_v(P)=(\gamma_v/\alpha_v)^*H(\gamma_v/\alpha_v),\qquad
 B_v(P)\in\GL_p(\OO_v).
\]
Consequently the finite Hermitian lattices belong to the standard unimodular class. If the real signatures match the small space, Landherr's local-global theorem identifies $H$ with its rational Hermitian form, and a rational frame change gives the matching-sign coefficient on a normalized adelic frame. Otherwise the coefficient has a wrong real signature.

Vanishing of both families therefore implies vanishing of every coefficient of the projected difference. Fourier uniqueness, weak approximation and the cyclic extension then give $D(\Psi)=0$ on the standard column. We use this implication as the separation principle below.

\subsection{The matching-sign coefficient}\label{sec:matchsign}
Let $d=\rk Y$ be even, with $Y=H_0\perp W$. We compare the source $H_0^p\perp Y$ with targets $U^-\perp Y$ and $U^-$, where $U^-$ denotes the rank-$p$ space with the negative of the Hermitian form of $U$. The adjoint followed by sign reversal identifies the transposed small pair with this source and target order. At a finite place in self-dual coordinates we use the map
\[
 Z\longmapsto\epsilon Z^*,\qquad\epsilon\bar\epsilon=-1,
\]
where the split or unramified unit norm map gives a unit $\epsilon$. The rational adjoint before frame normalization is symplectic for the sign-reversed form. By uniqueness of the invariant functional and Equation~\eqref{eq:squaremean} its theta scalar has modulus one. We retain the phase and the determinant-character value of $\epsilon$ separately.

To compare the determinant twists, we write $D$ for the bare action on the original Hom space, and $J$ for its Hermitian matrix. Since $D^{-1}=JD^*J$, Jacobi's complementary-minor identity gives
\[
 \frac{\det D_{--}}{\det D}=\det((D^{-1})_{++})
   =\overline{\det D_{++}}.
\]
In the opposite space the negative block becomes the conjugate positive block, so the ratio of the bare vacuum coefficients is $\det D$. At the selected split place the transpose on the conjugate component interchanges the two elementary-divisor lengths; Equation~\eqref{eq:split} gives the corresponding multiplier $\upsilon_1(\det_E D)$. At an inert place the lattice overlap is unchanged and the determinant character is trivial on the unitary determinants, which are units.

For original ranks $p,M$, $\det_E D=(\det g)^p(\det h)^{-M}$. Including the inverse twists from transposition, the determinant characters for $(U,W)$ and $(W,U^-)$ are consequently related by
\[
 (A_0,B_0)\longmapsto
 (B_0^{-1}\upsilon_1^{\rk W},A_0^{-1}\upsilon_1^p).
\]
The transported oscillator operators have the same Heisenberg covariance, so the computed vacuum ratio determines their scalar ratio. Transporting the original normalized frame through $Z\mapsto\epsilon Z^*$ retains the right character at $\epsilon I_p$ at the selected split place and the self-dual lattice elsewhere. For a different specified frame the comparison includes its change of basis.

After removing the common exterior character the top pairs have characters $(\gamma_{d+2p},\gamma_{d+2p})$ and $(\delta_{d+2p},\upsilon_1^p)$. Slicing $p$ planes multiplies the target twists and the large inverse-source twist by $\upsilon_1^{-p}$, giving $\gamma_d,\delta_d$ on the targets and $\gamma_d$ on the large source.

\subsubsection*{A real slice identity}
Let $x_0$ be the standard inclusion of $U^-$ into $U^-\perp Y$. For a nondegenerate frame $A$ let
\[
 \pi(A)=A(A^*JA)^{-1}A^*Jx_0.
\]
The map $\pi$ depends only on the plane, since $\pi(AB)=\pi(A)$ for every invertible $B$. Near $x_0$ we choose a smooth unitary section $k(y)$ of the plane orbit with $y=k(y)x_0c(y)$ and $c(y)$ invertible. The submersion theorem applies because the derivative of the unitary orbit map spans the tangent of the nondegenerate Grassmannian.

We choose a compact nonnegative bump $\sigma$ in the chart with $\sigma(x_0)=1$ and set $j=d/2$. For a prescribed residual real vector $v$ on $(Y,U^-)$ and a vector $v_1$ on $(Y,Y)$, we take the small and large slices
\begin{align*}
 \Lambda[B]&=c_0\sigma(x_0B)\prod_\tau |\det B_\tau|_{\C}^{j+\mu_\tau}v,\\
 \Phi[A]&=c_0\sigma(\pi(A))\sigma(A')
  \prod_\tau\overline{\det(A'_{\tau,1})}^{\,2\mu_\tau}
  \omega(1,k(\pi(A)))(v\otimes v_1),\
 A'&=k(\pi(A))^{-1}A.
\end{align*}
Here $|z|_{\C}=z\bar z$, and $A'_{\tau,1}$ is the upper square block. The defining integral is positive, so we choose $c_0$ to normalize the opposite zero slice of $\Lambda$ to $v$. These are smooth compactly supported frame families with Schwartz residual values. They are zero off the chosen signature chart. All choices depend only on the spaces and infinite weights.

At a matching frame $h^{-1}x_0$ in the chart, a block unitary change of variables gives $phk(\pi(h^{-1}x_0))=1$, with $p$ preserving the decomposition $U^-\perp Y$. At the adjusted frame $A=(ph)^{-1}x_0 B$ one has $A'=x_0B$. Applying the signed target action cancels $k(\pi(A))$, so the exact residual vector is
\begin{equation}\label{eq:realtest}
 \frac{\rho(h)}{\widetilde\nu_\infty(\det B)|\det B|_\infty^j}\Lambda[B]\otimes v_1,
 \qquad \rho(h)=\sigma(\pi(h^{-1}x_0)).
\end{equation}
Indeed, by the definition of $\widetilde\nu_\infty$ we have
\[
 \prod_\tau\overline{\det B_\tau}^{\,2\mu_\tau}
 =\frac{\prod_\tau|\det B_\tau|_{\C}^{j+\mu_\tau}}
 {\widetilde\nu_\infty(\det B)|\det B|_\infty^j}.
\]
The slices are Schwartz functions of the physical mixed coordinate, so we may use the conjugated determinant polynomial. Equation~\eqref{eq:realtest} holds before applying the theta functional. In particular any residual Heisenberg translation in the $U^-$ component acts identically on the two first tensor factors. By Lemma~\ref{lem:torus}, the integral of the second factor is $I_Y(v_1)$ at every residual group point. The comparison therefore applies with arbitrary residual variables.

\subsubsection*{Integral slice and quotient scalar}

At a normalized matching finite frame the contributing matrix $Z_0$ has integral columns and $Z_0^*JZ_0=I$ in the normalized Hermitian convention. Its adjoint $Z_0^*J$ is an integral left inverse. On the standard lattice $L$ the decomposition
\[
 L=Z_0\OO_v^p\oplus\ker(Z_0^*J|_L),
 \qquad z=Z_0(Z_0^*Jz)+(1-Z_0Z_0^*J)z,
\]
shows that the orthogonal complement is unimodular. Integral extension puts every contributing target point in $(U(U^-)\times U(Y))K_f$, where $K_f$ is the integral target group. In Equation~\eqref{eq:split} the determinant multiplier on $K_f$ cancels the change of the determinant function, so the datum is constant on the integral target cosets. We integrate over the quotient without multiplying by a number of choices of extensions.

In the adapted row order the retained matrix is $\left(\begin{smallmatrix} B&C\\0&D\end{smallmatrix}\right)$. Its determinant is $\det B\det D$. Both slices vanish unless $B$ is integral with unit determinant at the selected factors. The large finite residual factor is therefore
\[
 \epsilon\chi^{-1}(\det B_R) V_0\otimes f_{\det,Y},
\]
where $f_{\det,Y}$ is the square determinant datum, and $\epsilon$ is the character of the fixed row permutation. The small column read in adjoint coordinates gives $\chi^{-1}(\det\bar B_R)V_0$. The ratio is $\epsilon\widetilde\nu_f(\det B)^{-1}$. At the remaining finite factors both vacua are identified by the same integral extension. These are identities of the supported functions, not a division by nonzero theta evaluations.

Let $q_0=d_0Y_0$ denote the normalized source frame, and let $B=y^{-1}Y_0$ be the small block after target adjustment. The source frame Levi ratio is $\widetilde\nu(\det q_0)|\det q_0|^{d/2}$ and the residual target-character ratio is $\nu(\det y)^{-2}$. Since $y$ is unitary, $|\det y|=1$ and $\widetilde\nu(\det y)=\nu(\det y)^2$. The product of the finite and real slice ratios with the two character factors is therefore
\begin{align*}
 &\epsilon\rho(h) I_Y(v_1)
 \frac{\widetilde\nu(\det q_0)|\det q_0|^{d/2}}
      {\widetilde\nu(\det B)|\det B|^{d/2}}\nu(\det y)^{-2}\\
 &\hspace{3em}=\epsilon\widetilde\nu(\det d_0)|\det d_0|^{d/2}\rho(h) I_Y(v_1),
\end{align*}
up to the fixed ratio of the vacuum slice constants.

By Lemma~\ref{lem:rapid} we may unfold the central coefficient along the Witt orbit. We integrate first over $U(Y)$, and then over the plane quotient by $U(U^-)\times U(Y)$. The remaining integral of $\rho$ on the compact real chart and the finite compact quotient has positive finite measure. The resulting common top scalar satisfies
\begin{equation}\label{eq:topnorm}
 |c_{\rm top}|^2=C_{\rm top}|I_Y(v_1)|^2,\qquad C_{\rm top}>0
\end{equation}
independently of the finite character. This calculation includes every residual translation in the first tensor and arbitrary residual source variables in the second. At wrong real signatures both constructed slices are zero. The separation principle of Section~\ref{sec:exchange} now gives the top comparison, allowing $c_{\rm top}=0$ at this stage. For $p=0$ this comparison is directly Lemma~\ref{lem:torus}.

\subsection{One-plane descent and the scalar}\label{sec:descent}
We remove a hyperbolic plane from the source and large target, leaving ranks $n',r'$ with $n'\ge r'$ and excess $e'=r'-n'/2$. The standard row is padded by projection onto the retained source. By the combined determinant condition at the selected split factor, $Zk\ne0$, where $k$ is the first source frame vector. As in the proof of Lemma~\ref{lem:torus}, restriction to $Ek\oplus S_1$ preserves full residual rank, and the modulation argument gives zero opposite target-line integral. In the notation of Equation~\eqref{eq:poisson} we again have $L(0)=\widehat L(0)=0$.

For source line parameter $u$ and line variable $b=u/a$, the signed character and parabolic Haar factor give
\begin{equation}\label{eq:full-line}
 \upsilon(u)^{r'-n'}|u|^{(n'-r')/2}\widetilde\nu(b)|b|^{e'+1}.
\end{equation}
At $u=1$ we use Expression~\eqref{eq:full-line} in the unequal-rank descent. At equal rank the first factor is one for arbitrary $u$. Before inserting the full pair character, the factor is
\[
 \upsilon(u)^{r'+2}|u|^{(r'+2)/2}
 \upsilon(a)^{-(n'+2)}|a|^{(n'+2)/2-(r'+2)}.
\]
The character definition gives
\[
 \frac{\gamma_{n'+2}(a/\bar a)}{\gamma_{n'+2}(u/\bar u)}
 =\widetilde\nu(u/a)\upsilon(a/u)^{n'+2}.
\]
Thus the remaining splitting factor is $\upsilon(u)^{r'-n'}$, and the norm factor is
\[
 |u|^{(r'+2)/2}|a|^{(n'+2)/2-(r'+2)}
 =|u|^{(n'-r')/2}|u/a|^{r'-n'/2+1}.
\]
This proves Expression~\eqref{eq:full-line}.

\subsubsection*{The direct finite line and its actual Fourier transform}
At a selected split factor we order the source columns as $(k,S,k^\vee)$ and the target rows as $(x_0,T,x_0^\vee)$. The added rows $P$ of the determinant are supported only on $S$. The mixed slice at $x=x_0a$ sets the first column on the selected component equal to $(a_w,0,0)^t$. In the conjugate component the trace pairing pairs the first source and target coordinates with their last coordinates, so the opposite column is Fourier transformed at frequency $a_{\bar w}$ against its bottom entry.

The target zero slice on the retained source sets its bottom row to zero and integrates its top row against the zero Fourier frequency. We set $M=\binom{P}{Z|_{S,T}}$ in the prescribed combined-row order. Thus the selected matrix in the direct integral, after the fixed row permutation, is
\begin{equation}\label{eq:lineblock}
 \begin{pmatrix}a_w&z_0&z_{\rm top}\\0&M&(0,z_1)^t\\0&0&z_*\end{pmatrix}.
\end{equation}
All integrated coordinates other than $z_*$ have zero frequency and are tested by their integral indicators. The determinant is $a_wz_*\det M$, a unit exactly when all three factors are units. The first row and last column integrations therefore leave the original lower standard row, and the sole remaining factor is
\[
 f_w(a_w)\mathcal F_wf_w(a_{\bar w}),\qquad
 f_w(t)=1_{\OO_w^\times}(t)\chi^{-1}(t).
\]
With $\vol(\OO_w)=1$ and additive conductor $\OO_w$, integration over $a+\varpi_w\OO_w$ gives $q_w^{-1}\chi^{-1}(a)\psi_w(ba)$ for unit $a$ and $b\in\varpi_w^{-1}\OO_w$, and zero outside this frequency range. The rank-one Gauss calculation of Section~\ref{sec:matched} gives $|G_w|^2=q_w$ and
\[
 \mathcal F_w f_w(b)=
 \begin{cases}q_w^{-1}G_w\chi(\varpi_w b),&\varpi_w b\in\OO_w^\times,\\0,&\text{otherwise},\end{cases}
 \qquad |G_w|^2=q_w.
\]
Off the selected pairs the same partial restrictions and Fourier transforms act on the self-dual indicators, leaving the integral line indicator and the lower vacuum. At nonsplit factors this uses the integral hyperbolic summands and their trace-dual lattices. These operations also apply at residue characteristic two, since they only use linear Fourier transformation on dual lattices. The change from a rational frame to these normalized line coordinates uses the fixed local scales of the two spaces. It replaces the global line parameter by a fixed idele multiple; its global norm is fixed before the conductor, and its unitary character value has modulus one. This is the same scale change in the source slice and target zero slice, since both use the paired alternating form. No conductor-dependent square root of a Gauss norm is inserted.

In particular the finite function in normalized coordinates is a fixed unit permutation factor times $\prod_{w\in R} f_w(a_w)\mathcal F_wf_w(a_{\bar w})$ and the integral indicators away from $C_R$. It has support $a_w\in\OO_w^\times$, $\varpi_w a_{\bar w}\in\OO_{\bar w}^\times$, and total Gauss factor $\gamma_R$ of squared modulus $Q_R^{-1}$. At $\Re s>1$ its Mellin integral against the indicated unitary line character is a fixed Haar factor, a unit character value, and
\begin{equation}\label{exchange:eq:mellin}
 \gamma_R Q_R^s L^{C_R}(s,\widetilde\nu).
\end{equation}

For the reflected integral we take the paired trace Fourier transform of the line function itself. Since the trace pairing exchanges the split factors, we have
\begin{align*}
 &\int f_w(a_w)\mathcal F_w f_w(a_{\bar w})
       \psi_w(a_wb_{\bar w}+a_{\bar w}b_w)\,da_w\,da_{\bar w}\\
 &\hspace{4em}=\mathcal F_wf_w(b_{\bar w})\mathcal F_w^2 f_w(b_w)
   =f_w(-b_w)\mathcal F_wf_w(b_{\bar w}).
\end{align*}
The support, lower row and squared Gauss factor are unchanged, and the unmarked line indicator is self-dual. In the original rational scale the Fourier transform replaces the scale by its dual, including the fixed Jacobian and unitary character. The reflected finite factor is thus determined by the original line function.

Before applying the smaller theta functional, we regard the real line slices as Schwartz families $V(t_\infty)$ with values in the residual Schwartz space. For each residual Schwartz seminorm $p_N$ and $A>\Re s>0$, we have
\[
 p_N\!\left(\int V(t)\widetilde\nu_\infty(t)|t|^s\,d^\times t\right)
 \le \int p_N(V(t))|t|^{\Re s}\,d^\times t<\infty,
\]
by the bounded seminorms at zero and rapid decay at infinity in each line coordinate. The same estimate holds for the partial Fourier transform of $V$. These real operations are independent of the finite datum.

Absolute unfolding for $\Re s>1$ and Equation~\eqref{eq:poisson} therefore give residual period identities with the direct and reflected finite factors. Holomorphy at one and the same seminorm estimates extend the identities to $s=1$. Their complex scalars include the phases of the line Fourier transform and the quotient measures.

For $e'\ge0$ we take $s=e'+1$ and for $e'=-h<0$ the reflected $s=h$. In both cases $\widetilde\nu(\bar b^{-1})=\widetilde\nu(b)$. Since $|\gamma_R|^2=Q_R^{-1}$, the squared finite Mellin factor is $Q_R^{2s-1}|L^{C_R}(s,\widetilde\nu)|^2$. By Equation~\eqref{eq:Lstar},
\begin{align*}
 \frac{\calL(e'+1)}{\calL(e')}&=Q_R^{2e'+1}|L^{C_R}(e'+1,\widetilde\nu)|^2 &&(e'\ge0),\\
 \frac{\calL(-h+1)}{\calL(-h)}&=\frac{\calL(h)}{\calL(h-1)}=Q_R^{2h-1}|L^{C_R}(h,\widetilde\nu)|^2 &&(h\ge1).
\end{align*}
Thus the squared line factor, apart from the fixed real and measure factors, is
\begin{equation}\label{exchange:eq:ratio}
 \frac{\calL(e'+1)}{\calL(e')}.
\end{equation}
The real line operators depend on the archimedean weights but not on the finite character. On the small side the opposite source zero slice uses the full-rank retained projection of the padded column. In adjoint row coordinates the determinant depends only on the retained columns, and the two added columns have integral indicators. Surjectivity on the retained source excludes every nonzero isotropic-frame mean by the retained-rank modulation argument. On the zero slice the two indicators contribute
\[
 \one_{\OO_v^p}(0)\int_{\OO_v^p}1\,dz=1
\]
in the normalized self-dual coordinates. The unmarked vacuum has the same normalized zero slice. We obtain the original lower column and its unit character, while the small real vector is the opposite zero slice of the original upper vector.

\subsubsection*{Lifting a prescribed vector for vanishing descent}
To lift a prescribed lower real vector $v$, we tensor it with a Schwartz function of the removed target mixed coordinates having value one at zero, and denote the result by $v_B$. We choose a nonnegative compact bump $\beta$ near $x_0$ on the nonzero real isotropic cone and a smooth unitary orbit section $g(x)$, extended to a tubular neighborhood. We take the upper slices $\beta(x)\omega(1,g(x))v_B$.

At $x=\kappa^{-1}x_0a$, applying the target action cancels the section except for the residual quotient and line Levi. The target zero-slice law contributes $|a|^{n'/2}\widetilde\nu_\infty(a)^{-1}$, so multiplication by the line character and $|a|^s$ leaves $\beta(x)|a|^{n'/2+s}$. The compact residual average therefore multiplies the lower period by
\[
 B(s)=\int\beta(\kappa^{-1}x_0a)|a|^{n'/2+s}\,d\kappa\,d^\times a.
\]
The nonzero bump confines every real norm coordinate to a compact annulus, so $B(s)$ is entire and $B(s)>0$ for real $s$. The vector is independent of the finite character. If every upper period vanishes, the line identity, continued from Expression~\eqref{exchange:eq:mellin}, gives for every lower vector $v$
\[
 0=C_\nu B(e'+1)L^{C_R}(e'+1,\widetilde\nu)I_{\rm lower}(v),
 \qquad C_\nu\ne0,
\]
where the nonzero scalar contains the Gauss, norm and Haar factors. Thus nonvanishing of the indicated Hecke value gives vanishing of every lower period.

We verify nonvanishing of the required Hecke values for $e'\ge-k$ and $\mu_\tau\ge k\ge1$. Absolute convergence of the logarithmic Euler product gives nonvanishing for real $s>1$. At $1$, for an unramified prime $\mathfrak p$ write $\widetilde\nu(\mathfrak p)=e^{i\theta_{\mathfrak p}}$. For real $s>1$, the logarithmic Euler products give
\[
 \log\!\left(\zeta_E(s)^3|L(s,\widetilde\nu)|^4|L(s,\widetilde\nu^2)|\right)
 \ge\sum_{\mathfrak p\ {\rm unram.}}\sum_{j\ge1}
 \frac{3+4\cos(j\theta_{\mathfrak p})+\cos(2j\theta_{\mathfrak p})}{j\Nm(\mathfrak p)^{js}}\ge0.
\]
The numerator equals $2(1+\cos(j\theta_{\mathfrak p}))^2$. At a ramified prime of $\widetilde\nu$ the local contribution of $\widetilde\nu$ is zero in the logarithm. If its square is unramified, the remaining numerator is $3+\cos(2j\theta_{\mathfrak p})\ge2$; if the square is ramified the numerator is $3$. Neither character is globally trivial, by its nonzero infinite weight. If $L(1,\widetilde\nu)=0$, the pole of $\zeta_E$ at one and holomorphy of $L(s,\widetilde\nu^2)$ give
\[
 1\le\zeta_E(s)^3|L(s,\widetilde\nu)|^4|L(s,\widetilde\nu^2)|
      =O(s-1)\quad(s\downarrow1),
\]
a contradiction.

For $1-k\le s\le0$ we have $s+\mu_\tau\ge1$. Thus the gamma factors $\Gamma_{\C}(s+\mu_\tau)$ are finite and nonzero. The Hecke functional equation compares the completed value with that of the inverse character at $1-s\ge1$, where we have proved nonvanishing. The Euler factors removed at the selected ramified primes are one. Hence $L^{C_R}(e'+1,\widetilde\nu)\ne0$ throughout the descent.

\subsection{Uniform nonvanishing}
Let $k=n/2-q$. In the top comparison of Section~\ref{sec:matchsign} we take $p=b$, so the large target has rank $n+b+2=a+2(b+1)$ and negative index
\[
 b-q(U)+q(W)+1=b+1+q(V).
\]
Integral local isometries and Landherr's theorem identify this target with $H_0^{b+1}\perp V$ in adapted frames. We retain the theta phase and determinant character of the fixed frame change.

We remove the $b+1$ hyperbolic planes successively. To prescribe the small vector we extend it in each removed variable by a Schwartz function of value one at zero. The top bump has the prescribed opposite zero slice, and Fourier transformations and restrictions in disjoint variables commute. The large vectors arise from the direct or reflected line operators of Section~\ref{sec:descent}, with all choices independent of the conductor and finite character.

The excess decreases from $n/2+1$ to $e=(a-b)/2$. By Expression~\eqref{exchange:eq:ratio}, the squared finite line factors multiply to
\[
 \prod_{j=e}^{n/2}\frac{\calL(j+1)}{\calL(j)}
    =\frac{\calL(n/2+1)}{\calL(e)}.
\]
Combining the comparisons with Equation~\eqref{eq:topnorm}, without dividing by the top period, we obtain
\begin{equation}\label{eq:provisional}
 |c_\nu|^2=C_0\calL(e)R_{Y,\nu}(v_1),\qquad
 R_{Y,\nu}(v_1)=\frac{|I_Y(v_1)|^2}{\calL(n/2+1)},\quad C_0>0.
\end{equation}
We next prove that $R_{Y,\nu}(v_1)$ is independent of the finite character and is positive for a suitable $v_1$.

\begin{lemma}[Uniform equal-rank ratio]\label{lem:uniform}
For the positive definite core $J$ of rank $2k$ and $Y_1=H_0\perp J$, $R_{Y_1,\nu}(v_1)$ is independent of the finite character for every fixed real $v_1$.
\end{lemma}
\begin{proof}
We apply Equation~\eqref{eq:provisional} on $J$ first with partners $(J,0)$ and the rank-zero datum, then with $(0,J)$ and the resulting real vector, keeping $v_1$ on $Y_1$. The vector is independent of the finite character. Restoring twists gives the same square determinant kernel $T_\nu$ with characters $(\gamma_{2k},\gamma_{2k})$ in
\[
 \int_{[U(J)]}T_\nu(g,h)dh=c_1(\nu),\qquad
 \xi_0=c_2(\nu)\int_{[U(J)]}T_\nu(h,g)dh,
\]
where $\xi_0$ is the fixed rank-zero output. Compactness and probability measure give $\xi_0=c_2c_1$ by Fubini. Since $\calL(k)\calL(-k)=1$, Equation~\eqref{eq:provisional} gives $|\xi_0|^2=C_1C_2R_{Y_1,\nu}(v_1)^2$ with fixed positive $C_1,C_2$. Nonnegativity proves independence.
\end{proof}

\begin{lemma}[Nonzero equal-rank period]\label{lem:nonzero}
For some real $v_1$, chosen before all finite characters, the common ratio in Lemma~\ref{lem:uniform} is strictly positive.
\end{lemma}
\begin{proof}
For a fixed character we assume $I_{Y_1}(v_1)=0$ for every real vector. We take source $H_0^{2k}\perp Y_1$, large target $J^-\perp Y_1$ and negative definite small space $J^-$. At the matching signature the integral support and determinant factorization of Section~\ref{sec:matchsign} leave a residual Schwartz vector on the tensor product. For an elementary tensor $v\otimes v_1$ its integrated coefficient is proportional to $I_{\rm small}(v)I_{Y_1}(v_1)=0$ by Lemma~\ref{lem:torus}. Finite sums of such tensors are dense, so continuity gives vanishing for every residual vector.

A nonsingular frame of rank $2k$ with a wrong signature contains a positive direction, which we move to a positive coordinate line by a unitary change of frame. Let $p_t,q_t$ denote the positive and negative counts of $Y_1$, with $q_t=1$. At a polynomial Fock evaluation point, the negative projections of the frame and the $q_t$ negative-source columns span a subspace of dimension at most $2k-1+q_t$. The large target has negative dimension $2k+q_t$, so we choose a negative unit vector $r_0$ orthogonal to these projections.

The circle multiplying $r_0$ by $\bar\eta$ fixes the frame. The signed vacuum has one negative Hom coordinate for each positive-source column, giving the factor $\eta^{p_t}$. After the source slice the target determinant weight is $\lambda=\rk(Y_1)/2-\mu_\tau$. Since
\[
 p_t-\lambda=(p_t-q_t)/2+\mu_\tau>0,
\]
the vacuum and target twist together have strictly positive circle weight. The negative-source projections onto $r_0$ vanish at the evaluation point. Thus in the signed holomorphic creation coordinates a polynomial $P$ on the orbit of that point has the form $\sum_{j\ge0}c_j\eta^{p_t-\lambda+j}$. Its circle mean is
\[
 \sum_{j\ge0}c_j\int_{U(1)}\eta^{p_t-\lambda+j}\,d\eta=0.
\]
Every evaluation point admits such a circle in the compact frame stabilizer. An invariant polynomial therefore vanishes everywhere. By density of the finite Hermite expansions, averaging over the compact stabilizer annihilates the whole Schwartz space. Quotient integration makes the unfolded period functional invariant under the stabilizer, so each wrong-sign coefficient vanishes.

By the separation principle every upper standard determinant period is zero. We descend $2k+1$ planes using the prescribed-vector construction of Section~\ref{sec:descent}. All successive excesses are at least $-k$, so all line factors are nonzero. Consequently every period at the lower pair $(J,0)$ vanishes. But the rank-zero row with complementary identity frame has value one at the identity, a contradiction. Thus there is a real $v_1$ with $R_{Y_1,\nu}(v_1)>0$ for the fixed character. Lemma~\ref{lem:uniform} makes the same vector positive for all finite characters of the given weight.
\end{proof}

For $W$ of negative index $q$, the space $Y=H_0\perp W$ has $q$ more hyperbolic planes than $Y_1$. At equal rank Lemma~\ref{lem:torus} identifies the upper constant term with the period. We add the planes by the prescribed-vector construction with the normalized finite square determinant datum. At every step the squared line factor is $\calL(j+1)/\calL(j)$ times a positive constant independent of the finite character. Consequently $R_{Y,\nu}(v_1)$ is positive and independent of the finite character. Substitution in Equation~\eqref{eq:provisional} gives Equation~\eqref{eq:target} with $C=C_0R_{Y,\nu}(v_1)>0$.

For the general partner characters, the condition $\alpha[a]\alpha'[b]=\widetilde\nu^{-1}$ and $a+b=n$ give
\[
 (\alpha\alpha')(z/\bar z)=\nu^{-1}(z/\bar z)\upsilon(z)^n
                         =\gamma_n(z/\bar z).
\]
By Hilbert 90, $\alpha\alpha'=\gamma_n$, so changing the characters multiplies both canonical exterior periods by the same determinant character. Lemma~\ref{lem:matched-extension} extends the common complex scalar to the entire matched primitive column module, including every finite auxiliary depth.

\endgroup

\begingroup
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\phantomsection\addcontentsline{toc}{part}{Part 4\texorpdfstring{\quad}{ }Sparse arithmetic completion}
\section{Weighted periods on the two grids}\label{sec:turns}\label{sec:c-weighted-transport}
We take $\mu_i^0=\nu_i$ as in Section~\ref{sec:direct} and construct a spanning family for $V$. We use the orbit span $U$ only when we select the quotient basis. In the grid formulas $(a,b)$ are indices, $d$ is a local rank and $p_1,p_2$ are the two intermediate ranks. Outside these formulas the parameters of Section~\ref{sec:data} retain their meanings.
For $z\in\{0,1\}$ we take the rank at grid point $(a,b)$ to be
\[
 n_z(a,b)=r+z+a(t_0+z)+b(t_0-z).
\]
In a square we write $d=n_z(a,b)$, $p_1=d+t_0+z$, $p_2=d+t_0-z$ for the retained ranks, and $d+2t_0$ for the new rank. With $n=p_1+p_2$ and $e=t_0$, the four ranks are $d,p_1,p_2,d+2e$. The negative index at a node is $q_z(b)=\lfloor(m-b+z)/2\rfloor$. Thus the sum on either pair of exchanged factors is
\[
 q_z(b)+q_z(b+1)=m-b+z-1.
\]
Since $d\ge r$ and $m<r$, we have $n-2(q_z(b)+q_z(b+1))\ge2$. Together with the weight gaps this gives the required exchange range.

We use the full norm-one characters
\[
 a_{c,l}(s)=\mu_{l+1}^0\xi^{c(l+1)}\upsilon_1^{\lfloor(s+1-c)/2\rfloor},\qquad c=0,1.
\]
We write $A(s)=a_{z,a}(s)$, $B(s)=a_{1-z,b}(s)$ and set
\[
 \nu=(\mu_{a+1}^0\mu_{b+1}^0\xi^{z(a+1)+(1-z)(b+1)})^{-1},\quad
 Q=\nu^{-1}\upsilon_1^{n/2}.
\]
The floor identities give
\begin{equation} \label{chars}
 A(p_1)B(p_2)=B(p_1)A(p_2)=A(d)B(d+2t_0)=B(d)A(d+2t_0)=Q.
\end{equation}
For the powers of $\upsilon_1$ in these products, we write $s=d+t_0$ and use $\lfloor(v+1)/2\rfloor+\lfloor v/2\rfloor=v$ for integral $v$. The sums of exponents are
\begin{align*}
 A(p_1)B(p_2)&\colon \left\lfloor\frac{s+1}{2}\right\rfloor+\left\lfloor\frac{s}{2}\right\rfloor=s,\\
 B(p_1)A(p_2)&\colon \left\lfloor\frac{s}{2}\right\rfloor+z+\left\lfloor\frac{s+1}{2}\right\rfloor-z=s,\\
 A(d)B(d+2t_0)&\colon \left\lfloor\frac{d+1-z}{2}\right\rfloor+\left\lfloor\frac{d+z}{2}\right\rfloor+t_0=s,\\
 B(d)A(d+2t_0)&\colon \left\lfloor\frac{d+z}{2}\right\rfloor+\left\lfloor\frac{d+1-z}{2}\right\rfloor+t_0=s.
\end{align*}
The other factors in each product equal $\nu^{-1}$, and $n=2s$. Equation~\eqref{chars} therefore holds for the full characters, not only for their restrictions to integral units.
The small column on the two kept spaces has common inverse source character $Q$ and target characters $P_i=A(d),B(d)$, respectively. The large row has common target character $Q$ and inverse source characters $R_i=B(d+2t_0),A(d+2t_0)$. By Equation~\eqref{chars}, $P_i/Q=R_i^{-1}$. Hence the standard small and large exchange integrals acquire the identical exterior multiplier on the two kept factors. The chosen tame exponent is $a+b+2\le2m$; the moving exponent is either $a+1$ or $b+1$. The character orders of Section~\ref{sec:data} make these restrictions nontrivial at the required places. At infinity the weight $w_{a+1,\tau}+w_{b+1,\tau}$ exceeds $t_0$ and half the rank minus the negative index. This verifies the character and signature attachment to the standard exchange. We include the inserted line kernels in the weighted comparison below.

\subsection{Finite paths and diagonal turns}
We write $\mathfrak a=(\pi_M)$, $\mathfrak b=\mathfrak a^{h_{\rm aux}}$, and set
\[
 R_0=\Oe/(\mathfrak a\mathfrak q_\xi),\qquad R_b=\Oe/\mathfrak b,\qquad R_\xi=\Oe/(\mathfrak b\mathfrak q_\xi).
\] The ranks of the columns are $d_i=r+it_0$, $\widetilde d_i=r+1+i(t_0-1)$. For an edge $p\to q$ a node tuple acts on its matrix by $S\mapsto g_q^{-1}Sg_p$. We denote the product character by $\chi_\Gamma$ and the unweighted period by $J(S)$. Under covariance of the signed kernels, $J(gS)=\chi_\Gamma(g)J(S)$. The internal changes of variables cancel in this identity, and the initial diagonal has the paired translations $g,\operatorname{diag}(g,1)$. These finite translations commute with the prescribed real translation.

From the unaveraged inclusion datum $\Psi_0$ we form the unnormalized sum $\Psi_\xi(S)=\sum_{g\in\mathscr X_\xi}\chi_\Gamma(g)\Psi_0(gS)$. Setting $T=gS$, we obtain
\begin{align*}
 \sum_S\Psi_\xi(S)J(S)
 &=\sum_{g\in\mathscr X_\xi}\chi_\Gamma(g)\sum_T\Psi_0(T)J(g^{-1}T)\\
 &=\sum_{g\in\mathscr X_\xi}\chi_\Gamma(g)\chi_\Gamma(g)^{-1}\sum_T\Psi_0(T)J(T)\\
 &=|\mathscr X_\xi|\sum_T\Psi_0(T)J(T),
\end{align*}
where $|\mathscr X_\xi|=\prod_{i<m}|\GL_{d_i}(R_\xi)|\,|\GL_{\widetilde d_i}(R_b)|$.
The count includes the redundant auxiliary corner coset. The initial arrow weights replace $R_\xi$ in this product by $R_0$. The kernel $I$ of $R_\xi\to R_0$ is nilpotent. For an invertible matrix $g_0$ of size $d$ over $R_0$, any lift $g$ is invertible because its determinant is a unit modulo $I$. The fiber consists of $g+M_d(I)$ and has cardinality $|I|^{d^2}$. Thus
\[
 \frac{|\GL_d(R_0)|}{|\GL_d(R_\xi)|}=\left(\frac{|R_0|}{|R_\xi|}\right)^{d^2}
 =\left(\frac{|\Oe/\mathfrak a|}{|\Oe/\mathfrak b|}\right)^{d^2},
\]
where we use the coprimality of $\mathfrak q_\xi$ and the tame modulus. The exact initial factor is
\begin{equation} \label{path}
 \alpha_{\rm path}=\left(\frac{|\Oe/\mathfrak a|}{|\Oe/\mathfrak b|}\right)^{\sum_{i<m}d_i^2}.
\end{equation}
The moving modulus cancels also at higher tame depth.

For $g\in\GL_n(R_\xi)$ take the first $d$ columns $Y$ of $g$ and the last $n-d$ rows $X$ of $g^{-1}$. Section~\ref{sec:matched} gives the well-defined turn $\Psi^{\rm new}(X)=\chi(\det g)\Psi(Y)$, with the raw Fourier sum on the extra line at a diagonal turn. If $Y=(Y_1,Y_2)^t$ and $lY_1=I$, the map $(w_1,w_2)\mapsto w_2-Y_2lw_1$ kills $\ker X=\operatorname{im}Y$. It factors through $X$ and retracts the second summand, so the opposite block remains split injective. Inverse changes preserve the Fourier pairing by cyclicity of trace.

At the diagonal let $S_j=Y[j+1,j]$, $d_j=r+(2j+1)t_0$, $\epsilon_j=(-1)^{j+1}$. The extra lines in the two successive nodes have signs $-\epsilon_j$ and $\epsilon_j$. Their direct sum descriptions use the same retained frames. For odd $d=2v+1$, the exponents in the two characters are
\[
 \left\lfloor\frac{d+2}{2}\right\rfloor=\left\lfloor\frac{d+1}{2}\right\rfloor=v+1,\qquad
 \left\lfloor\frac{d+1}{2}\right\rfloor-\left\lfloor\frac d2\right\rfloor=1.
\]
Hence $a_{0,j}(d+1)=a_{0,j}(d)$ and $a_{1,j}(d+1)=a_{1,j}(d)\upsilon_1$, so splitting the line factors preserves the full characters.

We write $\alpha$ for the self-dual finite CM scale, $t=t_\xi$ for the idele of the selected modulus generators, $u_0=\bar t/t$, $h_\alpha=\bar\alpha/\alpha$. We take the line point to be $u_\xi=u_0h_\alpha$. In integral split coordinates the old indicator $\delta_v$ is the function of $Z$ supported on $v+t\Oe^{d_j}$. The pure primal translate $T_v=\rho(-\alpha v/t)V_0$ satisfies
\begin{equation}\label{box}
 \omega_{1,a_{0,j}}(u_0,1)T_v=A_\xi\delta_v,\qquad |A_\xi|^2=|R_\xi|^{d_j}.
\end{equation}
The signed action substitutes $Z\mapsto t^{-1}Z$ at the selected place, with multiplier $a_{0,j}[d_j](t^{-1})^{-1}|t^{-1}|^{d_j/2}$. The primal translation gives $1_{\Oe^{d_j}}(t^{-1}(Z-v))$. The other factors are unchanged. There is no mixed Heisenberg phase in this pure translation.

The rational adjoint interchanges source and target, and negation of the line form makes the resulting map symplectic. At infinity the signed creation substitution is $X_{\tau,h,1}\mapsto-\epsilon_js_h X_{\tau,1,h}$, where $s_h$ is the sign of the kept coordinate. We denote the polynomial substitution by $\tau_j$. At finite places we set $c_j=c_{-1}^{\epsilon_j}$ for the prescribed unit $c_{-1}\bar c_{-1}=-1$. In the integral coordinates the rational adjoint is $Z\mapsto h_\alpha c_jZ^*$. Removing the target dilation $h_\alpha$ gives the vacuum-preserving unitary transport $J_0$ with coordinate map $Z\mapsto c_jZ^*$. In particular $J_0T_v$ is the dual translate with displacement $-\alpha c_jv^*/\bar t$.
The symmetric Heisenberg law, with the trace character, identifies its modulation on a residue vector $v'$ with $\psi_{\mathfrak m_\xi}(-\bar c_j\tr(v'v))$. Here the sign of $\psi_{\mathfrak m_\xi}$ is the one defined by primal--dual modulation in the signed model. Consequently
\begin{equation}\label{Fourier}
 J_0T_v=\sum_{v'\in R_\xi^{d_j}}\psi_{\mathfrak m_\xi}(-\bar c_j\tr(v'v))\delta_{v'}.
\end{equation}
Since $c_j$ is a unit and the finite scale is self-dual, the pairing is perfect at every chosen power. Orthogonality gives $\|\widehat D\|_2^2=|R_\xi|^{d_j}\|D\|_2^2$ for the unnormalized sum.

Apply the adjoint character calculation of Section~\ref{sec:matchsign} with ranks $1,d_j$ and twists $(1,a_{0,j})$. It gives $(A_*,\upsilon_1)$, where $A_*=a_{0,j}^{-1}\upsilon_1^{d_j}$. In the old-to-new order the bare real ratio is $\det(D)^{-1}=g_{\rm line}^{d_j}/\det g_{S_j}$.

We write $J_{\rm rat}$ for the rational adjoint intertwiner, including the real signed substitution. The rational theta distributions differ on this intertwiner by a unit scalar $\zeta_j$, by probability square-mean normalization and rational Heisenberg invariance. The proportionality concerns $J_{\rm rat}$ rather than $J_0$, because $h_\alpha$ need not be rational. In full new pair action we have $J_{\rm rat}=A_*(h_\alpha)^{-1}\omega_{A_*,\upsilon_1}(1,h_\alpha)J_0$ with the signed substitution $\tau_j$ at infinity. Applying Equations~\eqref{box} and~\eqref{Fourier} gives, with the old-to-new phase convention $\mathcal T_{\rm old}=\zeta_j\mathcal T_{\rm new}\circ J_{\rm rat}$,
\begin{align*}
 &\theta_{1,a_{0,j}}[\delta_v,P](u_\xi^j,g)\\
 &\quad=c_{{\rm line},j}(\xi)\sum_{v'}\psi_{\mathfrak m_\xi}(-\bar c_j\tr(v'v))
 \theta_{a_{1,j},\upsilon_1}[\delta_{v'},\tau_jP](g,u_\xi^{j+1}),\\
 &c_{{\rm line},j}(\xi)=\zeta_jA_\xi^{-1} A_*(h_\alpha)^{-1}
 (A_*a_{1,j}^{-1})(u_\xi^{j+1}).
\end{align*}
Indeed $u_\xi^ju_0h_\alpha=u_\xi^{j+1}$.

All character values here are on norm-one points, hence have modulus one. Therefore $|c_{{\rm line},j}(\xi)|^2=|R_\xi|^{-d_j}$. This proves the diagonal kernel reversal with its complex scalar, in the prescribed signed coordinates. The phase is the one in the rational adjoint identity.

For a backward diagonal square the line factor is inverted relative to the square exchange factor. Consequently the product of all complex turn factors $c(\xi)$ has
\begin{equation}\label{ratio}
 \abs{\frac{c(\xi)}{c(1)}}^2=\Nm(\mathfrak q_\xi)^{m^2t_0^2+mr+m^2t_0}\prod_{i,j<m}|\rho_{ij}^{\rm turn}(\xi)|^2,
\end{equation}
where each $\rho_{ij}^{\rm turn}$ is the quotient of the $t_0$ indicated Hecke factors at that turn. The $m^2$ squares contribute the exponent $m^2t_0^2$, and the diagonal sum is
\[
 \sum_{j=0}^{m-1}d_j=mr+t_0\sum_{j=0}^{m-1}(2j+1)=mr+m^2t_0.
\] We identify this product with the common scalar of the weighted paths below.

\endgroup
\subsection{Real types and convergence}

On the full original coefficient-type space $P=\mathcal P$ we set $\widetilde\Theta_\xi=BX_{0,m}$ and $\widetilde A_\xi=T_\xi\widetilde\Theta_\xi$, extending the maps $\Theta_\xi=BX_{0,m}j_0$ and $A_\xi=T_\xi\Theta_\xi$ from Section~\ref{sec:proofA}. The ordinary landing result below applies at every boundary edge. The terminal parabolic level of Lemma~\ref{lem:parabolic} and the compact conversion in Equation~\eqref{eq:compact} give the same class-coordinate target. Lemmas~\ref{lem:edgeH} and~\ref{lem:H} give $\widetilde A_\xi\rho(h)=U_\xi(h)\widetilde A_\xi$ on $P$, since the inclusion-cell covariance uses the principal invariants and does not require the good idempotent. We use injectivity only on $V$.

We compare the two paths by applying Theorem~\ref{thm:exchange} and Lemma~\ref{lem:matched-extension} with the characters in Equation~\eqref{chars}, the finite factor in Equation~\eqref{path} and the Fourier transform in Equation~\eqref{Fourier}. We extend the comparison to periods with inserted line kernels. We use the harmonics of Section~\ref{sec:tensors} and the coefficient bound of Proposition~\ref{cr:A3:det-prop:A1},
\[
 |c_\lambda(g)|\le (2/\|g\|)^A,
 \qquad 0\le A\le\gamma(\lambda),
\]
where $\gamma(\lambda)$ is the least gap between parameters of opposite Hermitian sign. The formal-degree multiple of the conjugate unit-vector coefficient is a self-adjoint convolution idempotent. We retain the complex scalar in each comparison. 

At one infinite place we write $w_l=\kappa_\tau+(l+\tfrac12)\Delta$ and define the two strings by
\begin{align*}
 U_z(a)&=\bigl(2w_l+t_0+z-1-2v\bigr)_{\substack{1\le l\le a\\0\le v<t_0+z}},\\
 D_z(b)&=\bigl(-2w_l+t_0-z-1-2v\bigr)_{\substack{1\le l\le b\\0\le v<t_0-z}}.
\end{align*}
The numbered doubled parameters are
\begin{align*}
 \ell_{0,a,b}
  &=(\{2\lambda_s\}_{s<r},U_0(a),D_0(b))
      -\mathbf1_{a+b\text{ odd}},\\
 \ell_{1,a,b}
  &=(\{2\lambda_s+1\}_{s\le r},U_1(a),D_1(b)).
\end{align*}
The second grid has physical parameter $-\ell_{1,a,b}/2$.
We use conjugate forms on the first grid and ordinary forms on
the second, so their path parameters are $-\ell_{z,a,b}/2$ in both
cases. For a stem coordinate we set $u=(s+1-k)_+$. Its Hermitian sign is $(-1)^{u+\min(u,b)}$, and every inserted coordinate has positive sign. For $u\le b$ the exponent is even, so only the tail $b<u\le m-1+z$ contributes to the negative index. Consequently
\[
 \sum_{u=b+1}^{m-1+z}\mathbf1_{u+b\text{ odd}}
 =\left\lfloor\frac{m-b+z}{2}\right\rfloor.
\]

For the up and down edges the centers of the added strings are $w_{a+1}$ and $-w_{b+1}$, respectively. After negating the two lists and subtracting the corresponding center, we compare each retained coordinate with its old value. The parity shifts in the parameters cancel against those in the full rank-dependent characters of Section~\ref{sec:turns}. The retained entries agree and their Hermitian signs differ precisely at the negative centered entries. The lengths of the new compact strings are $t_0+z$ and $t_0-z$.

Since $w_{l+1}-w_l=\Delta$ and $\lambda_{k-1+u}=\Delta/2-w_{u+1}$, each alternating stem entry lies at distance at least $\Delta/2$ from a down centre in the undoubled list. All inserted coordinates have positive sign. The first $k-1$ stem entries also have positive sign. Distinct centres have distance at least $\Delta$; subtracting the two block half-widths and the parity corrections in the doubled lists gives a separation of at least $\Delta-t_0-2$ between opposite signs. The separation from the new centre of an old entry has the same lower bound in doubled coordinates. The two ranks satisfy
\[
 n+n'\le 2(r+1+2m(t_0+1)),\qquad
 \frac{500(n+n')^3}{\Delta}=O(m^3/r^5)=o(1).
\]
Consequently, for sufficiently large $x$, the parameter $\lambda$ on either endpoint satisfies
\begin{equation}\label{eq:c-grid-gap}
 \gamma(\lambda)\ge(\Delta-t_0-2)/2>250(n+n')^3.
\end{equation}
In particular $\Delta-t_0-2>\max(n+n'-1,t_0+1)$. The matched entries therefore satisfy the signed magnitude condition of Lemma~\ref{lem:harmonic}. The rank-dependent shifts in the characters give integral vacuum weights, and the parameters have integral shifted weights and successive gaps at least one. We apply the lemma to the inclusion arrow and interchange the two compact projectors for its transpose.

The polynomial of Equation~\eqref{eq:minors} on each inclusion arrow thus has the compact highest weights and paired derivatives of Lemma~\ref{lem:harmonic} and Equation~\eqref{eq:paired-fock}. By Lemma~\ref{lem:realpositive}, the projection to the source line is nonzero. For the reversed arrow we use the contragredient lines with interchanged projectors.

For the analytic landing argument we denote the two coefficient idempotents by $e_S,e_T$ and their oscillator operators by $P_S,P_T$. The fitted polynomial $\Phi$ therefore satisfies
\begin{equation}\label{eq:c-fitted-projection}
 P_TP_S\Phi=P_S\Phi\ne0.
\end{equation}
For $A=nn'+8(n+n')^2+1$, Equation~\eqref{eq:c-grid-gap} gives $\gamma(\lambda)>A+8n^2$ on the source and $\gamma(\lambda)>A+8(n')^2$ on the target. By Theorem~\ref{cr:A3:f3:thm:real-coefficient}(ii) the two coefficient idempotents satisfy
\begin{equation}\label{eq:c-weighted-moments}
 \int |e_S(g)|\|g\|^{nn'}\,dg<\infty,\qquad
 \int |e_T(g)|\|g\|^{nn'}\,dg<\infty.
\end{equation}
These integrals justify both projections before evaluation of the theta functional.

For a Fock vector $v(z)=f(z)e^{-|z|^2/2}$ we set
\[
 p_N(v)=\int_{\mathbb C^d}(1+|z|)^N|v(z)|\,\frac{dz}{\pi^d}.
\]
The coherent reproducing formula in these coordinates is
\[
 v(z)=\int_{\mathbb C^d}v(w)k_w(z)\,\frac{dw}{\pi^d},\qquad
 k_w(z)=e^{z\bar w-|z|^2/2-|w|^2/2}.
\]
We estimate the images of the unit coherent vectors before integrating against $v(w)$. The covariance of the Weyl translations shows that the absolute profile of $\omega(g)k_w$ is a translate of that of $\omega(g)k_0$. In particular its $p_0$ norm is independent of $w$.

For one symplectic singular-value pair $s,s^{-1}$, with $s\ge1$, we put $u=(s^2-1)/(s^2+1)$. In real coordinates $z=x+iy$ the absolute normalized squeezed vacuum has profile
\[
 (1-u^2)^{1/4}\exp\bigl(-((1-u)x^2+(1+u)y^2)/2\bigr).
\]
Integrating gives $2(1-u^2)^{-1/4}=2((s+s^{-1})/2)^{1/2}$. For the symplectic action $g_{\rm sp}$, the compact factors preserve $p_0$, and $(s+s^{-1})/2\le\|g_{\rm sp}\|$. Multiplying over the pairs, we obtain
\[
 p_0(\omega(g)k_w)\le 2^d\|g_{\rm sp}\|^{d/2}.
\]
The squared absolute vacuum coefficient is $\det_{\mathbb R}((1+g_{\rm sp}^{\mathsf T}g_{\rm sp})/2)^{-1/2}$. On the Hom space the separate endpoint acts through copies of its standard or dual action, so $\|g_{\rm sp}\|\le C\|g\|^2$ in the fixed Hom metric. We use the resulting weaker estimate
\begin{equation}\label{eq:c-profile-bound}
 p_0(\omega(g)v)\le C\|g\|^d p_0(v).
\end{equation}
Here we integrated the preceding coherent-vector estimate against $|v(w)|$. For weighted moments the change of center and the Gaussian change of variables give polynomial bounds in $\|g\|$ by the same calculation.

At a fixed finite datum let $\mathcal T$ denote the rational theta functional and let $\mathcal L_i$ be the finitely many fractional lattice classes in its vacuum sum. The coherent vectors satisfy, for fixed positive Gaussian constants $c_i$,
\[
 |\mathcal T(k_w)|\le C\sum_i\sum_{\ell\in\mathcal L_i}
              e^{-c_i|\ell-\operatorname{Re}w|^2}\le C'.
\]
The last bound follows by reducing the real translation modulo each lattice to a compact fundamental region. The modulation has absolute value one. By coherent reproduction, $|\mathcal T(v)|\le C'p_0(v)$. The moments above permit evaluation of the coefficient projections in the Hilbert-plus-$p_0$ norm; we do not require preservation of the entire Schwartz topology.

\begin{lemma}[Bounded coefficient types]\label{lem:c-bounded-types}
At a fixed finite level the bounded automorphic functions fixed by
one of these coefficient idempotents form a finite-dimensional
space of rapidly decreasing cuspidal functions. The same holds for
the conjugate coefficient.
\end{lemma}
\begin{proof}
Schur orthogonality gives the convolution identities
\[
 e^*=e,\qquad e*e=e,\qquad e*\delta_g*e=c(g)e.
\]
We write $q_v$ for the compact coefficient measure projecting onto the selected highest line and choose $b\in C_c^\infty(G_\infty)$ with $c_b=\langle v,\pi(b)v\rangle/\|v\|^2\ne0$. Multiplicity one of the lowest compact type gives
\[
 \alpha=c_b^{-1}q_v*b*q_v,\qquad
 \pi(\alpha)v=v,\qquad \alpha*e=e.
\]
In the last equality we used the coefficient of the same vector in both convolution factors.

We first show that the range of $T=R(e)$ contains no nonzero bounded left-$N_A$-invariant function, where $N_A$ is the radical of the stabilizer of a nontrivial isotropic subspace $A$. We choose a matrix $X$ whose columns span $A$ and define $h(x)=\log\|x^{-1}X\|$ and choose a dilation $a$ acting by $c>1$ on $A$, by $c^{-1}$ on an isotropic dual, and trivially on the remaining orthogonal summand. Thus
\[
 h(ax)=h(x)-\log c,\qquad
 -\log\|u\|\le h(xu)-h(x)\le\log\|u\|,
\]
where the norm of $u$ can be taken to be the product of its real operator norms. The second inequality follows from $\|u^{-1}\|=\|u\|$ at each real place.

In a sign frame $J$, we let $P_x$ be the Euclidean projection onto $x^{-1}A$ and set $Q_x=JP_xJ$. Isotropy gives $P_xQ_x=Q_xP_x=0$. With $R_x=1-P_x-Q_x$, we define
\[
 b_x=cP_x+c^{-1}Q_x+R_x.
\]
The identities $JP_x=Q_xJ$ and $JR_x=R_xJ$ give
\[
 b_x^*Jb_x=J,\qquad \|b_x-1\|\le c-1.
\]
For $v\in A$ we have $b_x^{-1}x^{-1}v=c^{-1}x^{-1}v$. For $v\in A^\perp$, the vector $x^{-1}v$ has zero $Q_x$-component, so $(b_x^{-1}-1)x^{-1}v\in x^{-1}A$. Thus
\[
 n_x=axb_x^{-1}x^{-1},\qquad n_x|_A=1,\qquad n_xv-v\in A\quad(v\in A^\perp).
\]
These conditions give $n_x\in N_A$ and $ax=n_xxb_x$. For a fixed left-$N_A$-invariant function $\phi$ with $T\phi=\phi$ we consequently have
\begin{align*}
 \phi(ax)-\phi(x)
 &=\phi(xb_x)-\phi(x)\\
 &=\int_G \bigl(e(b_x^{-1}u)-e(u)\bigr)\phi(xu)\,du.
\end{align*}
By $L^1$ translation continuity of $e$ we may choose $c$ sufficiently close to one that the operator $U\phi(x)=\phi(ax)$ on this fixed space satisfies $\|1-U\|\le 1/2$.

We set $L_0=\int |e(u)|\prod_\tau\|u_\tau\|\,du$ and choose an integer $k>\pi L_0/\log c$. With $m_h(x)=e^{-i\pi h(x)/(k\log c)}$, we define
\[
 S\phi=T(m_h\phi).
\]
Both $U$ and $S$ preserve the bounded radical-invariant fixed space. Indeed $h(nx)=h(x)$ for $n\in N_A$, and left translations commute with $T$. Since $m_h(ax)=e^{i\pi/k}m_h(x)$, we obtain
\[
 US=e^{i\pi/k}SU,\qquad US^k=-S^kU.
\]
If $UX=-XU$, then
\[
 2\|X\|=\|(1-U)X+X(1-U)\|\le\|X\|,
\]
so $X=0$. Applying this to $X=S^k$ gives $S^k=0$.

On the other hand, $T\phi=\phi$ gives
\begin{align*}
 \|S\phi-m_h\phi\|_\infty
 &\le\|\phi\|_\infty\sup_x\int_G|e(u)|\,|m_h(xu)-m_h(x)|\,du\\
 &\le\frac{\pi L_0}{k\log c}\|\phi\|_\infty<\|\phi\|_\infty
 \qquad(\phi\ne0).
\end{align*}
Since $|m_h|=1$, the strict inequality implies $\ker S=0$. The nilpotence $S^k=0$ then implies that the fixed space is zero. If $y$ is a bounded automorphic function fixed by $T$, its rational radical mean $y_{N_A}(x)=\int_{[N_A]}y(nx)\,dn$ is bounded, and Fubini on the compact radical quotient gives
\[
 R(e)y_{N_A}(x)=\int_{[N_A]}R(e)y(nx)\,dn=y_{N_A}(x).
\]
Thus $y_{N_A}=0$ for each rational isotropic radical, proving cuspidality. Compare Wallach~\cite[Thm.~4.3]{Wallach}.

For rapid decay we denote by $\lambda$ the first minimum of the pointed unimodular Hermitian lattice, measured by the maximum over the CM type. Minkowski reduction gives $E$-independent vectors of lengths $a_0=\lambda\le\cdots\le a_{n-1}$ with $\prod_i a_i\le C$. Nondegeneracy and an integral nonzero pairing with a shortest vector give $\lambda a_{n-1}\ge1$. It follows that
\[
 \min_{0\le i\le n-2}a_i a_{n-2-i}
 \le\left(\prod_{i=0}^{n-2}a_i^2\right)^{1/(n-1)}
 \le(C\lambda)^{2/(n-1)}.
\]
We choose an index attaining the minimum with $i\le n-2-i$. If the right side is less than one, all pairings between the first $i+1$ and the first $n-i-1$ vectors vanish, since they are integral and have absolute value less than one at every embedding. The first set spans a rational isotropic $A$ and the second spans $A^\perp$ by dimension. In the two-step radical coordinates, additive reduction in the vector coordinates and then in the skew-Hermitian center gives representatives at the fixed finite level within $\delta=C'\lambda^{2/(n-1)}$ of one at infinity, with the factor two at dyadic places retained.

For $b\ge0$ we put $\ell(z)=\prod_\tau\|z_\tau\|$ and $C_* =\sup_z |y(gz)|/\ell(z)^{2b}$. Since $y$ is bounded, $C_*$ is finite. Since $R(\alpha)y=y$ and $\ell(zu)\le\ell(z)\ell(u)$, we have
\begin{align*}
 |y(gzv)-y(gz)|
 &\le C_*\ell(z)^{2b}\int |\alpha(v^{-1}u)-\alpha(u)|\ell(u)^{2b}\,du.
\end{align*}
The compact support and smoothness of $\alpha$ give a $\delta_0>0$ for which the integral is at most $1/2$ whenever $\|v-1\|\le\delta_0$. For a small radical representative $n$, we have
\[
 \|z^{-1}g^{-1}ngz-1\|\le\delta\ell(z)^2.
\]
If the right side is at most $\delta_0$, we average the variation over the normalized radical quotient and use its zero mean. If $\delta\ell(z)^2>\delta_0$, we instead use the supremum bound. Hence
\[
 \frac{|y(gz)|}{\ell(z)^{2b}}\le
 \begin{cases}
 C_*/2,&\delta\ell(z)^2\le\delta_0,\\
 (\delta/\delta_0)^b\|y\|_\infty,&\delta\ell(z)^2>\delta_0.
 \end{cases}
\]
Taking the supremum gives $C_*\le(\delta/\delta_0)^b\|y\|_\infty$ and therefore
\[
 |y(g)|\le C_b\lambda^{2b/(n-1)}\|y\|_\infty.
\]
Rank one and anisotropic cases have bounded height. Compact reproduction gives equicontinuity, and fixed-level bounded-height regions are compact by reduction theory. Together with the uniform decay estimate this makes the closed unit ball compact in the supremum norm by Arzel\`a--Ascoli. The bounded coefficient-type space is finite dimensional.
\end{proof}

\begin{lemma}[Ordinary landing and reversed landing]
\label{lem:c-ordinary-landing}
Each point-arrow integral and its bilinear transpose define maps between the respective full coefficient-type spaces, with the principal finite levels of the point indicators.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:c-bounded-types}, the bounded source form is rapidly decreasing. Inequality~\eqref{eq:c-profile-bound} and reduction theory give polynomial height growth of the theta kernel, so the ordinary source integral defining $L(\Phi)$ converges. We move the two coefficient projectors through the convergent integral by their weighted moments. With the source projection incorporated in $L$, Equation~\eqref{eq:c-fitted-projection} gives
\[
 F=L(P_S\Phi),\qquad R(e_T)F=L(P_TP_S\Phi)=F.
\]
For $M>0$ we define $F_M=F\mathbf1_{|F|\le M}$ and $G_M=R(e_T)F_M$. The truncated $F_M$ is bounded and measurable, while $G_M$ is continuous by translation continuity of the $L^1$ kernel. Moreover,
\[
 \|G_M\|_\infty\le M\|e_T\|_1,\qquad R(e_T)G_M=G_M.
\]
All three functions are invariant at the prescribed principal level. For a fixed target point $h$, the coherent bound after source integration gives
\[
 |F(hk)|\le C_h\prod_\tau\|k_\tau\|^{nn'}.
\]
The corresponding moment of $e_T$ is integrable. Therefore
$|e_T(k)F_M(hk)|\le |e_T(k)F(hk)|$ is an integrable dominator,
and $G_M(h)\to R(e_T)F(h)=F(h)$. By
Lemma~\ref{lem:c-bounded-types}, all $G_M$ belong to one finite-dimensional space. With a basis $f_1,\ldots,f_s$ we choose points $h_1,\ldots,h_s$ so that $B=(f_i(h_j))_{ji}$ is invertible. The coefficients $a(M)$ of $G_M$ in this basis satisfy
\[
 a(M)=B^{-1}(G_M(h_j))_j\longrightarrow B^{-1}(F(h_j))_j.
\]
Thus $F$ belongs to the same space by pointwise convergence, and in particular it is rapidly decreasing.

For the reversed arrow we use the signed conjugate kernel and dual coefficient. Their absolute moments coincide, and the fitted projection calculation interchanges the two idempotents. At the finite level the point indicator is fixed by the identity congruence kernel and the full character is trivial there, so the two outputs have the asserted common principal level.
\end{proof}

\subsection{Weighted exchange of periods}

On one real edge we let $P=\omega_G(e)$ be the nonzero source coefficient projection. From $e*\delta_g*e=c(g)e$ we obtain
\[
 P\omega_G(g)P=c(g)P,\qquad P\omega_G(G)''P=\mathbb CP,
\]
where $\omega_G(G)''$ is the source von Neumann algebra. By Howe's mutual-commutant theorem \cite[Theorem~6.1]{Howe}, the commutant of the target action restricted to $P\mathcal H_\omega$ is this corner, so the target action is irreducible. Its smooth compact-finite vectors form an irreducible Harish--Chandra module.

For any polynomial Fock vector $Q$, the vector $PQ$ is target
smooth and compact-finite because $P$ is bounded and commutes
with the target action. With $v=P\Phi\ne0$, irreducibility gives an enveloping-algebra element $D$ satisfying $PQ=Dv$. We choose the compact coefficient measure $q_v$ selecting the highest line of the multiplicity-one lowest compact type and a function $b\in C_c^\infty(G')$ with $c_b=\langle v,\pi'(b)v\rangle/\|v\|^2\ne0$. Then
\[
 a_0=c_b^{-1}q_v*b*q_v,\qquad \pi'(a_0)v=c_b^{-1}c_b v=v.
\]
We differentiate the left translates of $a_0$ according to $D$ to obtain $a_Q\in C_c^\infty(G')$ with
\begin{equation}\label{eq:c-smoothing}
 PQ=\omega_{G'}(a_Q)P\Phi,
 \qquad
 L_f(Q\otimes\varphi_f)=R(a_Q)L_f(\Phi\otimes\varphi_f).
\end{equation}
The second identity follows from source projection and right
translation in the convergent ordinary integral. All choices
occur at infinity; the finite datum is unchanged.

For an upper polynomial tensor $Q_1Q_2$, the direct-sum oscillator law and Equation~\eqref{eq:c-smoothing} express the upper period as a pairing of compact convolutions of the edge lifts $F_1,F_2$. Their real types are dual. On the respective isotypic components $\pi\widehat\otimes M$ and $\pi^\vee\widehat\otimes M'$, we write $F_1=v_1\otimes m_1$ and $F_2=v_2\otimes m_2$ using the selected dual lines. With the invariant real pairing normalized by $\langle v_2,v_1\rangle_{\rm bil}=1$, we have
\begin{align*}
 B(R(a_{Q_1})F_1,R(a_{Q_2})F_2)
 &=\langle\pi^\vee(a_{Q_2})v_2,\pi(a_{Q_1})v_1\rangle_{\rm bil}\,
                       B_M(m_1,m_2),\\
 B(F_1,F_2)&=B_M(m_1,m_2).
\end{align*}
This gives
\begin{equation}\label{eq:c-unweighted-real}
 B(R(a_{Q_1})F_1,R(a_{Q_2})F_2)
   =r(Q_1,Q_2)B(F_1,F_2),
\end{equation}
where $r$ depends only on the real vectors. In the bilinear
convention neither smoothing function is conjugated.

We extend the polynomial identity to the real Schwartz vector of the exchange. For an orthonormal Hermite basis $H_\alpha$ with harmonic-oscillator eigenvalues $\lambda_\alpha=2|\alpha|+d$, a Schwartz vector $v$ satisfies
\[
 |\langle v,H_\alpha\rangle|
 \le \lambda_\alpha^{-j}\|\mathcal H^jv\|_2\qquad(j\ge0).
\]
The polynomial bounds for Hermite functions in each Schwartz seminorm therefore give convergence of the partial Hermite sums in that seminorm. In particular for $j>d$,
\[
 p_N(v-v_L)\le
 \left(\int_{\mathbb C^d}(1+|z|)^{-2j}\frac{dz}{\pi^d}\right)^{1/2}
 \|(1+|z|)^{N+j}(v-v_L)\|_2\longrightarrow0.
\]
Here we use the Fock realization of the finite Hermite expansions, and real translates of fitted polynomials are Schwartz vectors.

Let $\mathfrak x$ index all finite data and endpoint forms,
$B_{\mathfrak x}$ the prescribed pairing, and
$H_{\mathfrak x}(v)$ the upper period with real vector $v$.
The polynomial calculation gives
\begin{equation}\label{eq:c-closed-scalar}
 B_{\mathfrak x_0}H_{\mathfrak x}(v)
  -B_{\mathfrak x}H_{\mathfrak x_0}(v)=0.
\end{equation}
Each equation is continuous in $v$. Passing to the real
Schwartz vector supplied by standard exchange gives one scalar
$\kappa_s$ for the entire family if some
$B_{\mathfrak x_0}\ne0$. If all $B_{\mathfrak x}=0$, all upper
functionals vanish on polynomials and hence on that vector.
The scalar $\kappa_s$ may be zero.

For the operator comparison we fix the kept input form and a matched finite array. By Lemma~\ref{lem:c-ordinary-landing}, the old and new composites lie in the same kept target type at a common deep principal level. Their difference after multiplication by the exchange scalar is a form $D$ in that type. We test against the full dual type at this level. The conjugate coefficient has the same moments, and Lemma~\ref{lem:c-bounded-types} gives rapid decay of the tests. The scalar identity gives $B(D,F)=0$ for every such $F$. In particular, $\overline D$ is in the dual type and
\[
 B(D,\overline D)=\int |D(h)|^2\,dh=0.
\]
Continuity implies $D=0$. Thus with $Y=(Y_1^{\mathsf T},Y_2^{\mathsf T})^{\mathsf T}$ and $X=(X_1,X_2)$ we obtain
\begin{equation}\label{eq:c-square-operator}
 \sum_Y\Psi(Y)L_{Y_2}\,{}^tL_{Y_1}
 =\frac{\kappa_s}{c_s^\square(\xi)}
       \sum_X\Psi_{\rm new}(X)\,{}^tL_{X_2}L_{X_1}.
\end{equation}
This is an identity from the full retained source type to the retained target type. Any continuous
line-weighted functional may be applied to its two equal
output vectors; that functional need not preserve the target
isotypic subspace. We make no rank-one assertion about a
weighted pairing.

We put $S_j=Y[j+1,j]$, $d_j=r+(2j+1)t_0$ and
$\epsilon_j=(-1)^{j+1}$. The prescribed signed reindexings are
\begin{equation}\label{eq:c-diagonal-spaces}
 \begin{split}
 Z[j,j]&=Y[j,j]\perp E_{-\epsilon_j},\\
 Z[j,j+1]&\simeq S_j,\\
 Z[j+1,j+1]&=Y[j+1,j+1]\perp E_{\epsilon_j}.
 \end{split}
\end{equation}
We use the same signed reindexings on finite rows and columns and
on the real polynomial alphabets. The line values are
$u_\xi^j$ and $u_\xi^{j+1}$. The odd diagonal ranks are
$h_j=r+2jt_0$ and $h_{j+1}=r+2(j+1)t_0$; thus
\[
 a_{0,j}(h_j+1)=a_{0,j}(h_j),\qquad
 a_{1,j}(h_{j+1}+1)=a_{1,j}(h_{j+1})\upsilon_1.
\]
These are the parity identities used in splitting the full
characters. The intervening line rank $d_j$ is even; no odd
rank identity is applied to $d_j$.

Let $A$ be a retained-block polynomial and $p$ a line
polynomial. The actual whole-edge kernels factor as
\begin{align}
 \theta_{\rm old}[\delta_{(Y,v)},Ap]((h,u_\xi^j),g)
  &=\theta_{\rm block,old}[\delta_Y,A](h,g)
       \theta_{\rm col}[\delta_v,p](u_\xi^j,g),
       \label{eq:c-old-factor}\\
 \theta_{\rm new}[\delta_{(X,v')},Ap](g,(h,u_\xi^{j+1}))
  &=\theta_{\rm block,new}[\delta_X,A](g,h)
       \theta_{\rm row}[\delta_{v'},p](g,u_\xi^{j+1}).
       \label{eq:c-new-factor}
\end{align}
The point indicators factor on the two residue alphabets, and the creation variables for the block and line are disjoint. On the orthogonal sum in Equation~\eqref{eq:c-diagonal-spaces}, the signed oscillator and rational theta summation on a tensor $\varphi_1\otimes\varphi_2$ use
\[
 \sum_{(u,v)}\varphi_1(u)\varphi_2(v)
 =\left(\sum_u\varphi_1(u)\right)\left(\sum_v\varphi_2(v)\right).
\]
The full pair characters agree by the displayed parity identities. Any tensor phase of the fixed rational theta normalization belongs to the fixed real coefficient below and does not depend on $\xi$.

Let $\mathfrak x=(\xi,y',\varphi)$ be the entire parameter
triple. For a fixed real point $z$, denote by
$C_{z,p}(\mathfrak x)$ and $B_{z,p}(\mathfrak x)$ the old
column-line and new row-line periods. After the two block
factorizations, their summands have the form
\begin{equation}\label{eq:c-weighted-period}
 \int_{[U(S_j)]}K_{p,\xi}(g)f_+(g)
             f_-(s_j(g)(z,1))\,dg,
\end{equation}
with the prescribed reindexing $s_j$. The two sides use the
same quotient Haar and real translate. The finite line value
is fixed throughout the integration. The line theta kernel
has moderate height growth; the fitted factors are rapidly
decreasing. Thus these integrals and the following compact
real convolutions converge absolutely.

Suppose that every real translate of the later path is of the form $b(k)\Xi(\mathfrak x)$ for a coefficient $b(k)$ independent of the parameter triple. For a line polynomial $p$ and block polynomial $A$, we apply Equation~\eqref{eq:c-smoothing} to the whole-edge polynomial $Ap$. The resulting later period is
\[
 \int a_{Ap}(k)b(k)\Xi(\mathfrak x)\,dk
 =\left(\int a_{Ap}(k)b(k)\,dk\right)\Xi(\mathfrak x).
\]
By Equation~\eqref{eq:c-new-factor} and Fubini, this is the new seesaw. Thus for polynomial block tests
\begin{equation}\label{eq:c-new-proportionality}
 B_{z,p}(\mathfrak x)=\beta(z,p)\Xi(\mathfrak x).
\end{equation}
To compare the translated block harmonic, we approximate that vector in the moment topology. If
$\Xi(\mathfrak x_0)\ne0$, we use the closed equations
\begin{equation}\label{eq:c-weighted-closed}
 \Xi(\mathfrak x_0)F_v(\mathfrak x)
  -\Xi(\mathfrak x)F_v(\mathfrak x_0)=0
 \qquad\text{for every }\mathfrak x.
\end{equation}
Each equation is continuous for its two fixed triples. Hence if $v_L\to v$ in the moment topology, we have
\[
 F_v(\mathfrak x)=\frac{F_v(\mathfrak x_0)}{\Xi(\mathfrak x_0)}\Xi(\mathfrak x).
\]
When $\Xi=0$, continuity instead gives $F_v(\mathfrak x)=\lim_LF_{v_L}(\mathfrak x)=0$. Equation~\eqref{eq:c-new-proportionality} therefore holds for every real translate and line polynomial, with a coefficient independent of the triple.

We now apply the signed diagonal reversal with its CM-scale character and Equation~\eqref{eq:c-square-operator} on the retained block. For each fixed new finite row and unchanged residue tuple, the block operator comparison multiplies the new output by $\kappa_{jj}/c_{jj}^\square(\xi)$, and the signed reversal multiplies the line Fourier sum by $c_{{\rm line},j}(\xi)$. Since both scalars are independent of the finite summation variables, evaluation against Expression~\eqref{eq:c-weighted-period} gives
\begin{equation}\label{eq:c-diagonal-weighted}
 C_{z,p}(\mathfrak x)=
 \frac{\kappa_{jj}c_{{\rm line},j}(\xi)}
      {c_{jj}^\square(\xi)}
       B_{z,\tau_jp}(\mathfrak x),
 \qquad
 c_{jj}(\xi)=\frac{c_{jj}^\square(\xi)}{c_{{\rm line},j}(\xi)}.
\end{equation}
Here
$\tau_j(X_{\tau,h,1})=-\epsilon_js_hX_{\tau,1,h}$.
The finite transform is the unnormalized Fourier sum, and
the displayed scalar is its complete complex coefficient.
No weighted scalar-pairing assertion enters this step.

Combining Equations~\eqref{eq:c-new-proportionality} and~\eqref{eq:c-diagonal-weighted}, we have
\[
 C_{z,p}(\mathfrak x)=\kappa_{jj}\beta(z,\tau_jp)\frac{\Xi(\mathfrak x)}{c_{jj}(\xi)}.
\]
Since products $Ap$ span the whole polynomial algebra in the two old alphabets, Equation~\eqref{eq:c-old-factor} and the compact smoothing of the retained edge give every old polynomial period as a scalar multiple of $\Xi/c_{jj}$. By Equation~\eqref{eq:c-weighted-closed} with this function in place of $\Xi$, the conclusion passes to the translated whole-edge harmonic. Thus
\begin{equation}\label{eq:c-backward-containment}
 \{\text{all later real periods}\}\subseteq\mathbb C\Xi
 \quad\Longrightarrow\quad
 \{\text{all earlier real periods}\}
       \subseteq\mathbb C(\Xi/c_{jj}).
\end{equation}
This includes every polynomial line insertion prescribed
by the two seesaws. Intermediate real coefficients may
vanish. Off the diagonal the same implication follows
directly from Equation~\eqref{eq:c-square-operator}.

\subsection{Terminal branching and the common period}

At the last diagonal the ranks are $n=r+2mt_0$ and $n+1$.
The additional line is positive because $m$ is even.
Let $\nu$ be the smaller primal highest weight and
$\Lambda$ the larger highest weight. We check the actual
interlacing rather than infer it from the ranks.

We put $s_i=2\lambda_{k-1+i}=\Delta-2w_{i+1}$. For an integer
threshold $b'$ write $\phi(y)=\mathbf1_{b'<y}$ and
\[
 g_h(y)=\max(0,\min(h,\lfloor(y-b')/2\rfloor)).
\]
A descending length-$h$ string with largest entry $d$
contributes $g_h(d+1)$ entries above the threshold.
With $i$ block pairs and the first $i$ tails, the false and
dual-true counts are
\begin{align*}
 C_i^-={}&\sum_{a<k-1+i}\phi(2\lambda_a)
   +\sum_{j=1}^i\{g_{t_0}(2w_j+t_0)
                          +g_{t_0}(-2w_j+t_0)\},\\
 C_i^+={}&\sum_{a<k+i}\phi(-2\lambda_a-1)
   +\sum_{j=1}^i\{g_{t_0+1}(-2w_j+t_0+1)
                          +g_{t_0-1}(2w_j+t_0-1)\}.
\end{align*}
They satisfy
\begin{equation}\label{eq:c-terminal-counts}
 \phi(s_i)\le C_i^+-C_i^-\le\phi(-s_i-1).
\end{equation}
For $i=0$, the false head has entries $H_a=k-2-2a$ for $0\le a\le k-2$. The true head consists of the same progression diminished by one and the additional entry $-s_0-1$. Hence
\[
 C_0^+-C_0^-=\phi(-s_0-1)-\sum_{a=0}^{k-2}\mathbf1_{b'=H_a-1}.
\]
At most one summand is nonzero, and the inequalities $s_0<1-k$ and $-s_0-1>k-2$ give the base case of Inequality~\eqref{eq:c-terminal-counts}.

For the induction we compare the length-$h+1$ centered string with the length-$h$ centered string. If the center is $c$, their difference in counts is
\[
 E_h(c)=g_{h+1}(c+h+1)-g_h(c+h)\in\{0,1\}.
\]
It equals one below the lower endpoint of the longer string and zero at or above the upper endpoint. We put $E_-=E_{t_0}(-2w_{i+1})$ and $E_+=E_{t_0-1}(2w_{i+1})$. The endpoint inclusions follow from $w_{i+2}-w_{i+1}=\Delta$ and $t_0+1\le\Delta/2$, giving
\[
 \phi(s_{i+1})\le E_-\le\phi(s_i),\qquad
 \phi(-s_i-1)\le E_+\le\phi(-s_{i+1}-1).
\]
The recurrence of the two counts is
\[
 C_{i+1}^+-C_{i+1}^-=C_i^+-C_i^-+E_--E_+
                    +\phi(-s_{i+1}-1)-\phi(s_i).
\]
Substitution of the lower bounds on $C_i^+-C_i^-$ and $E_-$ and the upper bound on $E_+$ gives $\phi(s_{i+1})$ as a lower bound. Substituting the opposite three bounds gives $\phi(-s_{i+1}-1)$ as an upper bound. This proves Inequality~\eqref{eq:c-terminal-counts} by induction.

At $i=m$, Inequality~\eqref{eq:c-terminal-counts} bounds the difference of the full terminal counts between zero and one at every threshold. Their doubled entries have opposite parity, so $\ell_i^+>\ell_i^->\ell_{i+1}^+$. With $\ell_i^+=2\Lambda_i+n+2-2i$ and $\ell_i^-=2\nu_i+n+1-2i$, these strict inequalities read
\[
 2(\Lambda_i-\nu_i)+1>0,\qquad 2(\nu_i-\Lambda_{i+1})+1>0.
\]
Since the compact weights are integral, we obtain
\begin{equation}\label{eq:c-terminal-interlacing}
 \Lambda_i\ge\nu_i\ge\Lambda_{i+1}\qquad(1\le i\le n).
\end{equation}

The branching rule for $U(n+1)\downarrow U(n)\times U(1)$ has a single summand for this interlacing weight. To see the multiplicity, we remove the common determinant twist $c=\Lambda_{n+1}$, setting $\Lambda^0=\Lambda-c\mathbf1_{n+1}$ and $\nu^0=\nu-c\mathbf1_n$. The horizontal strip of Inequality~\eqref{eq:c-terminal-interlacing} gives
\[
 z^c s_{\Lambda^0/\nu^0}(z)=z^{c+|\Lambda^0|-|\nu^0|}=z^{|\Lambda|-|\nu|}.
\]
At height $i$ the $\Lambda_i-\Lambda_{i+1}$ columns divide into $\nu_i-\Lambda_{i+1}$ retained columns and $\Lambda_i-\nu_i$ columns contracted against the last covector, both nonnegative by Inequality~\eqref{eq:c-terminal-interlacing}. We apply the lower Weyl lattice's integral Fock reproduction of Section~\ref{sec:branching} after these contractions. The highest coefficient is the product of the retained and contracted highest minors, which is nonzero. We denote the matrix of this map composed with the integral duality of the smaller module by $B_{\rm mid}$.
The added line has exponent
\begin{equation}\label{eq:c-middle-line-weight}
 L_\tau=\Lambda_{n+1}+\sum_{i=1}^n(\Lambda_i-\nu_i).
\end{equation}
Compact integration at any fixed real translate is a scalar
multiple of this same map by multiplicity one. Its scalar
depends only on that translate and the fixed real weights;
it can be zero.

The finite middle term equals
\begin{equation}\label{eq:c-middle-native-point}
 F_-(h)^{\mathsf T}B_{\rm mid}
       F_+(\operatorname{diag}(h,u_\xi^m)).
\end{equation}
It retains the character
$\prod_\tau\tau(u_\xi)^{mL_\tau}$.
The last-path period family at every real translate
therefore lies on the line generated by its actual finite
algebraic path functional $\Xi_\xi$. The point $u_\xi^m$
has not been replaced by one.

We keep the quotient measures in passing to that finite
functional. On one definite edge the scalar analytic
realization of the algebraic jet lift has factor
\begin{equation}\label{eq:c-definite-edge-factor}
 \frac{\beta_e}{s_e I_{\rm source}}.
\end{equation}
Compact Schur integration contributes
$1/\dim V_{\rm source}$; homogeneous differential-scale
conversion contributes its prescribed real scalar; and
$s_e$ is the original vacuum multiplier. All these factors
are independent of the residue point and moving twist.
The other factor is the reciprocal source-level index,
which converts ambient finite Haar to class measure of
level mass one.

An individual residue summand need not have the level of the aggregate sum. We choose $J'\subseteq J$ fixing all summands. Over a class of level $J$ with stabilizer $\Gamma_h$, the refined classes correspond to $\Gamma_h$-orbits on $J/J'$. If $\Gamma_{h,i}$ is the stabilizer of an orbit representative, then
\[
 \sum_i\frac1{|\Gamma_{h,i}|}
 =\frac1{|\Gamma_h|}\sum_i[\Gamma_h:\Gamma_{h,i}]
 =\frac{[J:J']}{|\Gamma_h|}.
\]
The aggregate sum is $J$-invariant by the residue-array covariance, which cancels its incident edge characters. Multiplication by the refined Haar mass $[J:J']^{-1}$ therefore recovers the original class mass. We count the common terminal variable once, with no reciprocal refinement index.

The available turns cross each cell of the $m\times m$
square once. A down-right corner adds its cell. At a
diagonal turn its two adjacent strips have already been
crossed, and the move adds only $(j,j)$. If neither half
has a down-right corner, its right steps precede its down
steps; unless $j=m$, the two final down steps permit the
next diagonal move. Thus the process reaches the two
definite last arms and exhausts the square.

We apply Implication~\eqref{eq:c-backward-containment} successively to the terminal line $\mathbb C\Xi_\xi$. After reversing a set $\mathcal S$ of cells the line is generated by $\Xi_\xi/\prod_{(i,j)\in\mathcal S}c_{ij}(\xi)$. Since each cell is crossed once, the denominator at the initial path is the product over all $0\le i,j<m$. We include the fixed $\alpha_{\rm path}$ and the real and vacuum factors of Expression~\eqref{eq:c-definite-edge-factor} in $A_*$. The class measure calculation leaves only the terminal index $I_\xi$, giving
\begin{equation}\label{eq:c-measured-terminal}
 I_\xi\int y'(h)(\widetilde\Theta_\xi r_{\rm aux}\varphi)(h)\,dh
   =A_*\frac{\Xi_\xi(y',\varphi)}{c(\xi)},
 \qquad c(\xi)=\prod_{0\le i,j<m}c_{ij}(\xi)\ne0.
\end{equation}
The factor $A_*$ includes the fixed real and tensor phases. At a diagonal turn we have $c_{jj}=c_{jj}^\square/c_{{\rm line},j}$, so the product in Equation~\eqref{eq:c-measured-terminal} has relative squared modulus given by Equation~\eqref{ratio}.

For point evaluation we take the dual section $y'=\delta_g(v)$. With $d_\lambda$ the fixed compact dimension factor, its definite integral is
\[
 \int\delta_g(v)(h)(\widetilde\Theta_\xi z)(h)\,dh
   =\frac{v^{\mathsf T}P_g\widetilde A_\xi z(g)}{I_\xi d_\lambda}.
\]
The terminal index $I_\xi$ cancels upon substitution in Equation~\eqref{eq:c-measured-terminal}. Thus
\begin{equation}\label{eq:c-complete-point-identity}
 v^{\mathsf T}P_g\gamma(\xi)\widetilde A_\xi r_{\rm aux}\varphi(g)
  =\beta'\Xi_{\xi,g}(v,\varphi),
 \quad
 \gamma(\xi)=\frac{c(\xi)}{c(1)},
 \quad \beta'=\frac{d_\lambda A_*}{c(1)}.
\end{equation}

\begin{lemma}
Let $\chi$ be a regular algebraic Hecke character of a CM field, and $\eta$ a finite-order character. At a common critical integer $h$ with nonzero $L$-values, $L(h,\chi\eta)/L(h,\chi)\in\overline{\Q}^{\times}$. The same holds with finitely many nonzero algebraic Euler factors removed.
\end{lemma}
\begin{proof}
We set $\chi'=\chi\eta$. Their infinity types and compatible CM types $\Phi_\chi$ coincide. The critical-value formula of Blasius and multiplicativity of CM periods (\cite[Proposition 2.2, Theorem 2.1]{Lin}) give
\[
 \frac{L(h,\chi')}{L(h,\chi)}\sim_{\overline{\Q}}\frac{p(\check\chi',\Phi_\chi)}{p(\check\chi,\Phi_\chi)},\qquad \check\chi=\chi^{-1,c}.
\]
For a positive multiple $N$ of the order of $\eta$, multiplicativity of periods gives
\[
 \left(\frac{p(\check\chi',\Phi_\chi)}{p(\check\chi,\Phi_\chi)}\right)^N
 \sim_{\overline{\Q}}\frac{p(\check\chi'^N,\Phi_\chi)}{p(\check\chi^N,\Phi_\chi)}=1.
\]
The powers of the characters are still regular. Thus the period ratio satisfies $X^N-\alpha=0$ for some $\alpha\in\overline{\Q}^{\times}$, and belongs to $\overline{\Q}^{\times}$. Multiplying by a quotient of finitely many nonzero algebraic Euler factors preserves the conclusion.
\end{proof}
Every native exchange character has infinity weights $\mu_\tau>t_0$ and weight zero in the unitary normalization. For $1\le h\le t_0$ both gamma arguments $h+\mu_\tau$ and $1-h+\mu_\tau$ are positive. Hence all these integers are critical. For $h>1$ absolute convergence of the logarithm of the Euler product gives nonvanishing. At $h=1$ the nonzero infinity weights exclude the trivial character and the classical nonvanishing theorem for nontrivial unitary Hecke characters applies. Thus we obtain from Equation~\eqref{ratio}
\begin{equation}\label{Gamma}
 \left(\frac{c(\xi)}{c(1)}\overline{\frac{c(\xi)}{c(1)}}\right)^s\in\overline{\Q}^{\times}\qquad(s\in\mathbb Z_{\ge0}).
\end{equation}

\section{Auxiliary descent and quantitative restriction}
\label{c-aux:section}

We use the full auxiliary source at the prescribed deep principal level, without the finite good idempotent. We set
\begin{equation}\label{c-aux:ranks}
 R=r+1,\quad t=t_0-1=5r-1,\quad N_j=R+jt,
 \quad h=h_{\rm aux}=\lceil x^{50}\rceil,
 \quad\mathfrak b=(\pi_M)^h.
\end{equation}
Both $R$ and $t$ are even. We write $Z_j=\widetilde Y_0^j$ for
the actual first column of the second grid, and let
$\mathcal F_j^\flat$ be its full bounded form space, with its
prescribed real coefficient idempotent and principal level
$\mathfrak b$.  The forward column acts on
$\overline{\mathcal F_j^\flat}$, and its bilinear transpose
acts on $\mathcal F_j^\flat$.

\subsection{Injectivity of the auxiliary column}

On the edge $j\longrightarrow j+1$ we take $a=N_j$, $b=N_{j+1}$ and the untwisted stage character $\mu_j=\nu_{j+1}$. We set $C_j=\mu_j^{\rm bc}$, with
$\mu^{\rm bc}(z)=\mu(z/\bar z)$.  The actual Hom action is
\begin{equation}\label{c-aux:full-action}
 \Omega_j(g,h')=
 \frac{(\mu_j\upsilon_1^{\lfloor a/2\rfloor})(\det h')}
 {(\mu_j\upsilon_1^{\lfloor b/2\rfloor})(\det g)}
 \omega_0(h'\,\cdot\,g^{-1}).
\end{equation}
The standard dual-pair interpretation takes the contragredient
input and then the dual-source automorphism $g\mapsto g^{-\mathsf T}$.
These two inversions restore the original source real and
spherical parameters.  Since $\upsilon_1^{\rm bc}=\upsilon^2$,
the splitting characters are
\begin{equation}\label{c-aux:splitting}
 A_j=C_j\upsilon^{2\lfloor a/2\rfloor-a}=C_j,
 \qquad B_j=C_j\upsilon^{2\lfloor b/2\rfloor-b}=C_j.
\end{equation}
These identities hold on all ideles, including uniformizers.

By Proposition~\ref{prop:splitting}, the trace-dual scalar ideal is
\[
 (\mathfrak j\alpha\bar\alpha)^{-1}\mathfrak d_{E/\Q}^{-1}\widehat{\OO}_E=\widehat{\OO}_E.
\]
Thus the finite Hom lattice is self-dual and the unmarked vacuum has the normalized spherical section, including at split places above two. At infinity the same proposition gives the signed creation operators for Equation~\eqref{c-aux:full-action}, with the prescribed polynomial scalar and theta phase.
At a marked split place the inclusion cell has depth $h$ and the characters are trivial on $K_a(h)$ because their tame part is trivial on principal units and their rank corrections are unramified. Lemma~\ref{lem:sharp} therefore gives
\begin{equation}\label{c-aux:cell-operator}
 \int\langle f_h,\omega(g,1)f_h\rangle\pi(g)\,dg
 =\frac{q^{-hab}}{|\GL_a(\OO/\varpi^h)|}I
 \quad\text{on }\pi^{K_a(h)}.
\end{equation}

We fix an infinite place $\tau$.  The parameter on the conjugate
source of the forward column is
\begin{equation}\label{c-aux:parameter}
 \lambda_j=(\varsigma_c+\tfrac12)_{0\le c\le r}
 \sqcup\bigsqcup_{l=1}^j
 \left(-w_l+\frac{t-1}{2}-v\right)_{0\le v<t},
\end{equation}
where
\[
 \varsigma_c=
 \begin{cases}
 k/2-1-c,&0\le c<k-1,\\
 -\kappa_\tau-(c+2-k)\Delta,&k-1\le c\le r,
 \end{cases}
 \qquad w_l=\kappa_\tau+(l+\tfrac12)\Delta.
\]
For $u=(c+1-k)_+$ the stem sign is
$(-1)^{u+\min(u,j)}$; every inserted sign is positive.
The negative index is $\lfloor(m-j+1)/2\rfloor$, and the
terminal group is definite.

The infinity exponent of $C_j$ is $-2w_{j+1}$, so we center the source by $\zeta=\lambda_j+w_{j+1}$. Substituting $c+2-k=u+1$ in the tail of Equation~\eqref{c-aux:parameter} and subtracting the center of an old block gives, respectively,
\begin{equation}\label{c-aux:centered}
 (j-u+\tfrac12)\Delta+\tfrac12,
 \qquad (j+1-l)\Delta+\frac{t-1}{2}-v
 \quad(l\le j,\ 0\le v<t).
\end{equation}
The initial compact stem is farther from zero.  Hence
\begin{equation}\label{c-aux:center-gap}
 |\zeta|\ge(\Delta-1)/2>(t+1)/2.
\end{equation}
A tail entry is negative exactly when $u\ge j+1$, exactly
when its Hermitian sign changes on this edge.  Old blocks
retain their signs.  The new positive block has centered
entries $(t-1)/2,(t-3)/2,\ldots,(1-t)/2$.

In the corrected real unitary first-occurrence criterion the
parity parameter is $k_0=0$.  Inequality~\eqref{c-aux:center-gap}
excludes the central alternating string, hence $k_\pi=0$.
The residual sets $\mathcal C_\pi^\pm(t/2)$ are empty since membership would require $1/2\le\pm\zeta<t/2+1/2$.
We let $r_\pi,s_\pi$ count the signs after reversing the negative centered entries. The target signature is $(r_\pi+t,s_\pi)$. For signature $(r_\pi+\ell+2u,s_\pi+\ell)$ with $u\ge1$, the first-occurrence criterion \cite[Theorem~6.1(ii)]{IchinoReal} gives nonvanishing under the conditions
\[
 \ell\ge k_\pi,
 \qquad |\mathcal C_\pi^\pm(\ell+u)|\le\ell.
\]
At $u=t/2$ and $\ell=0$ these inequalities hold with both sides zero. Each smaller member of the same Witt tower retains $u=t/2>0$ and has $\ell<0=k_\pi$, so its lift vanishes by the same criterion.

The regular lifting calculation keeps the centered entries
with these new signs and inserts the displayed compact string.
Its Levi is compact and its opposite-sign gaps satisfy
\begin{equation}\label{c-aux:good-range}
 \Delta-t_0-2>500(N_j+N_{j+1})^3
\end{equation}
eventually.  The good-range formula therefore gives precisely
Equation~\eqref{c-aux:parameter} at $j+1$ and its selected lowest
compact type.  This is the regular local lifting calculation
used in Lemma~\ref{lem:firstocc}, with the even shifts checked in
Equation~\eqref{c-aux:splitting} and Expression~\eqref{c-aux:centered}.

For the fitted vector we take $\gamma=a/2-w_{j+1}$ and $\gamma'=b/2+w_{j+1}$, so the doubled centred row and dual-column lists are $\alpha=2\lambda_{j+1}+2w_{j+1}$ and $\beta=-2\lambda_j-2w_{j+1}$. Each old coordinate matches by $\alpha_c=-\beta_d$ and $\epsilon_c\epsilon'_d\alpha_c=|\alpha_c|\ge\Delta-1>\max\{a+b-1,t\}$. The remaining rows have positive sign and entries $t-1,t-3,\ldots,1-t$. Since the ranks are even and the parameters are half-integral, the shifted weights $\lambda+\rho$ and the two vacuum weights are integral (the weights $w_{j+1}$ are integral). The parameter gaps are at least one. Lemma~\ref{lem:harmonic} therefore identifies the prescribed product of minors in Equation~\eqref{eq:minors} with its selected compact lines. Equation~\eqref{eq:paired-fock} verifies the paired derivative hypotheses of Lemma~\ref{lem:realpositive}. By that lemma the real zeta factors converge near $s_0=t/2$ and have strictly positive value there.

By Lemma~\ref{lem:c-bounded-types}, each full space $\mathcal F_j^\flat$ and its conjugate consist of cuspidal forms and are finite dimensional. We take every constituent of the initial full space, not just those in the good projection.

We fix an initial cuspidal constituent.  At an unmarked finite place
let $\mathcal B_{j,v}$ be the actual unitary-normalized
base-change Satake multiset of a nonzero successive lift.  Lemma~\ref{lem:localzeta} gives the initial unitary spherical bound
\begin{equation}\label{c-aux:initial-satake}
 |\alpha|\le q_E^{(R-1)/2}.
\end{equation}
At an inert place the relative half-sum has coordinates $R-2i+1$ in $q_F$ coordinates, with $q_E=q_F^2$.
With Equation~\eqref{c-aux:splitting}, the normalized spherical theta
rule is
\begin{equation}\label{c-aux:satake-recurrence}
 \mathcal B_{j+1,v}
 =\mathcal B_{j,v}\boxplus(C_{j,v}\boxtimes S_t),
 \qquad S_t=\bigoplus_{i=0}^{t-1}|\cdot|^{(t-1)/2-i}.
\end{equation}
We apply it only after nonvanishing of the global lift is
established.  It then preserves $|\alpha|\le q_E^{(t-1)/2}$.
This improved bound concerns the successive images, not
unrelated constituents in a full intermediate space.

We set $s_0=t/2$ and $s_*=(t+1)/2=5r/2$.  The normalized
unmarked local zeta factor is
\begin{equation}\label{c-aux:spherical-zeta}
 Z_v(s_0)=
 \frac{L_v(s_*,\mathcal B_{j,v}\otimes C_{j,v}^{-1})}
 {\displaystyle\prod_{i=1}^{N_j}
 L_v(t+i,C_j^{-1}|_{F_v^\times}\eta_{E_v/F_v}^{N_j+i})}.
\end{equation}
The initial bound in Inequality~\eqref{c-aux:initial-satake} and the recurrence in Equation~\eqref{c-aux:satake-recurrence} give $|\alpha|\le q_E^{(t-1)/2}$ at every successive nonzero image. Lemma~\ref{lem:localzeta}, with the characters in Equation~\eqref{c-aux:splitting}, gives Equation~\eqref{c-aux:spherical-zeta}, including convergence in a neighborhood of $s_0$ and nonvanishing at $s_0$.

Iterating Equation~\eqref{c-aux:satake-recurrence} gives
\begin{equation}\label{c-aux:global-euler}
 L^S(s_*+z,\mathcal B_j\otimes C_j^{-1})
 =\mathscr E_j(s_*+z)\prod_{l<j}\prod_{v=1}^{t}L^S(v+z,C_lC_j^{-1}),
\end{equation}
where $\mathscr E_j(s)=\prod_{v\notin S}L_v(s,\mathcal B_{0,v}\otimes C_{j,v}^{-1})$ and $S$ contains the marked and infinite places. Lemma~\ref{lem:common-euler} applies since $s_*-(R-1)/2=2r$, and the infinite weights of the ratios and their squares are nonzero as in Lemma~\ref{lem:twistcancel}. No global transfer of the full initial space is needed.

For a smaller global target in the same Witt tower, the local signature at infinity has $u=t/2$ and $\ell<0$. The preceding real first-occurrence calculation therefore makes its local lift zero.  The tower property therefore makes
the lift at the prescribed target zero or cuspidal.  The ordinary
theta integral converges by cusp decay and the polynomial growth
of the kernel.  The target's global Witt index $d_j$ is at most
$r$, so
\[
 N_j+t-d_j\ge N_j+4r-1>N_j.
\]
This is the convergent Siegel--Weil inequality for the doubled
source.  The first target has rank $6r>2(r+1)$; for $j\ge1$,
$N_j<N_j+t<2N_j$.  The first edge is consequently in the
ordinary convergent Rallis range.  The later edges satisfy the
first-occurrence norm identity in the intermediate range, with
all smaller lifts zero.  We therefore use the two norm formulas from the proof of Theorem~\ref{thm:direct}.

We use the convergent and intermediate-range norm identities just verified, in the same doubling convention as Equation~\eqref{eq:global-unfolded-pairing}. For an unweighted edge $a_j$ and a unit pure tensor the factorization at $s=s_0+z$ is
\begin{equation}\label{c-aux:rallis-product}
 c\,\frac{L^S(s_*+z,\mathcal B_j\otimes C_j^{-1})}{d^S(s_0+z)}\prod_{v\in S}Z_v(s_0+z),\qquad c>0.
\end{equation}
The denominator is the product of the denominator factors in Equation~\eqref{c-aux:spherical-zeta}, at $s_0+z$ in place of $s_0$. Its arguments have real parts greater than one near $z=0$. Equation~\eqref{c-aux:global-euler} gives the corresponding numerator, Equation~\eqref{c-aux:cell-operator} gives a positive scalar on every marked principal invariant, and Lemmas~\ref{lem:realpositive} and~\ref{lem:localzeta} give finite nonzero scalars on the real and unmarked lines. By Lemma~\ref{lem:scalar-doubling}, on each selected isotypic component we have
\begin{equation}\label{c-aux:mixed-norm}
 \langle a_jy_1,a_jy_2\rangle=c_{j,\pi}\langle y_1,y_2\rangle,\qquad c_{j,\pi}>0.
\end{equation}
The cross pairings are zero. Hence $\ker a_j=0$ on the input of the induction. We now apply Equation~\eqref{c-aux:satake-recurrence} to its nonzero images to propagate the Satake bound. Induction begins with all constituents of $\mathcal F_0^\flat$ and proves injectivity through the successive images.

\subsection{The weighted transpose}

We set
\begin{equation}\label{c-aux:weights}
 w_j^{\rm fin}=|\operatorname{GL}_{N_j}
                         (\mathcal O_E/\mathfrak b)|.
\end{equation}
These are the prescribed conversions from maximal integral
source volume one to principal source volume one.  Let
$K_j(g,h')$ be the actual theta kernel, with its full characters,
vector scalars and rational theta phase.  For the two directions we set
\begin{align}
 A_j^{\rm aux}y(h')
  &=w_j^{\rm fin}\int_{[U(Z_j)]}K_j(g,h')y(g)\,dg,
  \label{c-aux:forward}\\
 T_jF(g)
  &=w_j^{\rm fin}\int_{[U(Z_{j+1})]}K_j(g,h')F(h')\,dh'.
  \label{c-aux:transpose}
\end{align}
Both arrows use the smaller-endpoint factor.
Principal units at both endpoints preserve the cell and act by trivial determinant multipliers, so both outputs have the required principal level.  All column data are independent of $\xi$.

We use Lemma~\ref{lem:c-ordinary-landing} for both directions. The fitted polynomial has the two coefficient projectors by the calculation above. Inequality~\eqref{c-aux:good-range} gives their weighted moments
\[
 \int |e(u)|\prod_\tau\|u_\tau\|^{N_jN_{j+1}}\,du<\infty,
\]
which are precisely the moments required by Inequality~\eqref{eq:c-profile-bound} in the Hom dimension $N_jN_{j+1}$. At the finite place the two principal subgroups preserve the point cell. In fact, if $g\equiv I_a$ and $h'\equiv I_b$ modulo $\varpi^h$, then $h'^{-1}Xg\equiv X\equiv I_{b,a}$ modulo $\varpi^h$. Their determinants are principal units, so both full character multipliers are one. Thus the hypotheses of the landing lemma hold, also for the conjugate kernel. Both outputs belong to the full bounded cuspidal coefficient-type spaces.

For $y\in\overline{\mathcal F_j^\flat}$ and
$F\in\mathcal F_{j+1}^\flat$, cusp decay in the two variables
and the polynomial theta bound make
$F(h')K_j(g,h')y(g)$ absolutely integrable.  Fubini gives
\begin{equation}\label{c-aux:edge-pairing}
 \begin{aligned}
 \int_{[U(Z_{j+1})]}F\,A_j^{\rm aux}y
 &=w_j^{\rm fin}\int_{[U(Z_j)]}\int_{[U(Z_{j+1})]}
                      F(h')K_j(g,h')y(g)\,dh'\,dg\\
 &=\int_{[U(Z_j)]}(T_jF)y.
 \end{aligned}
\end{equation}
This is the bilinear transpose before conjugation. With $\mathcal C$ denoting complex conjugation, the Hilbert-space expression is $T_j=\mathcal C(A_j^{\rm aux})^*\mathcal C$ on the stated spaces.

We define
\[
 \mathcal A^{\rm aux}=A_{m-1}^{\rm aux}\cdots A_0^{\rm aux},
 \qquad \Theta^\flat=T_0\cdots T_{m-1}.
\]
Applying Equation~\eqref{c-aux:edge-pairing} first at $j=m-1$ and then successively at $j=m-2,\ldots,0$ moves each arrow with its weight to the other side of the integral. We obtain
\begin{equation}\label{c-aux:path-pairing}
 \int_{[U(Z_m)]}F\,\mathcal A^{\rm aux}y
 =\int_{[U(Z_0)]}(\Theta^\flat F)y.
\end{equation}
All positive finite group-order weights and fixed complex theta
phases are retained in this identity.

The column in Equation~\eqref{c-aux:path-pairing} contains only ordinary inclusion edges. For the two-grid period, the diagonal kernels and their scalars enter instead through the weighted exchange in Section~\ref{sec:c-weighted-transport}.

\begin{proposition}[Full auxiliary injectivity and onto transpose]
\label{c-aux:main}
The actual weighted auxiliary column
$\mathcal A^{\rm aux}:\overline{\mathcal F_0^\flat}
\longrightarrow\overline{\mathcal F_m^\flat}$ is injective
on the full initial deep-level source.  Its exact weighted
bilinear transpose
$\Theta^\flat:\mathcal F_m^\flat\longrightarrow
\mathcal F_0^\flat$ is onto.
\end{proposition}
\begin{proof}
We use Equation~\eqref{c-aux:mixed-norm} to prove injectivity through
the successive images.  The positive integer weights in Equation~\eqref{c-aux:weights} preserve it.  For $z\in(\operatorname{im}\Theta^\flat)^\perp$ we set $y=\bar z$ and $U=\mathcal A^{\rm aux}y$.  Landing gives
$\bar U\in\mathcal F_m^\flat$.  Then
we obtain from Equation~\eqref{c-aux:path-pairing}
\[
 \|U\|^2
 =\int_{[U(Z_0)]}\bar z\,\Theta^\flat(\bar U)
 =\langle z,\Theta^\flat(\bar U)\rangle=0.
\]
Injectivity gives $z=0$.  The range has zero orthogonal
complement, and finite dimensionality makes it the full space.
\end{proof}

\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\subsection{Restriction spaces and real translation}\label{cr:setup}
We restrict forms on $G=U(Z_0)$ to $H=U(V_0)$ after a real translation. We set $F=E^+$, $[E:\mathbb Q]=2f$ and $Z_0=V_0\perp E\widetilde e$, where $h(\widetilde e,\widetilde e)=1$ and $\dim_E V_0=r=k+m-1$. We use the finite self-dual lattices $\widehat L$ and $\widehat L\oplus\widehat{\mathcal O}_E\widetilde e$ with their integral frames. In the real frames the Hermitian matrices are diagonal sign matrices, and we denote the rational Gram matrix by $J_E$.

The initial real kernels are $e_\lambda=d_\lambda\overline{\psi_\lambda}$ and $e_\kappa=d_\kappa\overline{\psi_\kappa}$. We take products over the real places, normalize $\psi(1)=1$ and set $d_\lambda^{-1}=\int|\psi_\lambda|^2$. Our convention for right convolution is
\[
 R(a)F(g)=\int a(u)F(gu)\,du.
\]
For a kernel $e$ and a finite level $K_f$, we denote by $\mathcal P(e,K_f)$ the full space of bounded continuous automorphic functions fixed by $R(e)$ and by $K_f$. In particular, we set
\[
 P=\mathcal P(e_\lambda,K_H(M)),\qquad
 P_0^\flat=\mathcal P\bigl(e_\kappa,
 K_G(\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E)\bigr),
 \qquad h_{\rm aux}=\lceil x^{50}\rceil.
\]

Here $\pi_M\overline{\pi_M}=M$, the primes dividing $M$ split in $E/F$,
and $\log M\ge20\log b$.  We use only the fixed scale inequalities
\[
 \begin{gathered}
 \sqrt x\le m<2\sqrt x,\quad x^5\le r<3x^5,\quad
 f,q_1\le x^{12},\\
 b\ge x^{10^{12}},\quad L=\log b\le2x^{1/100},\quad
 \log M=O(L),\quad \operatorname{rd}(E)\le q_1d.
 \end{gathered}
\]
with $d$ fixed. 

At a real place $w$ we set $B=w_0(w)$ for the smallest weight of the place. We partition the index set of $V_0=Y_0$ as $X\sqcup M_H$ with $\lvert X\rvert=k-1$ and $\lvert M_H\rvert=m$, and that of $Z_0=Z_{0,0}$ is $X\sqcup M_G$, $M_G=M_H\sqcup\{*\}$. We number $M_G$ by $a=0,\dots,m$, with $*$ the last index $a=m$. The signs are $+$ on $X$ and $(-1)^a$ on $M_G$. The grid parameters are, for $i=0,\dots,k-2$ indexing $X$ and $a$ indexing $M_G$,
\[
\begin{aligned}\lambda_{X,i}&=\tfrac k2-1-i,&\lambda_{M,a}&=h_2-w_{a+1}\quad(0\le a<m),\\\lambda^Z_{X,i}&=\lambda_{X,i}+\tfrac12,&\lambda^Z_{M,a}&=h_2-w_{a+1}+\tfrac12\quad(0\le a\le m),\end{aligned}
\]
where $w_j=b_\bullet+jh+h_2$, $h=2h_2$, $h_2=r^8$, and $b_\bullet$ is the prescribed scalar weight at $w$.  The fixed weight window gives $B=w_0(w)=b_\bullet+h_2$, $B_{\max}\le2b$, and $(m+1)h\le B$ for sufficiently large $x$. The forms on $V_0$ have type $e_\lambda$, and the forms on $Z_0$ have type $e_\kappa$ with $\kappa=-\lambda^Z$.

\begin{lemma}[Steep parameters]\label{cr:A4:det-lem:steep}
The lowest $K$-types satisfy the following conditions. $\Lambda_\lambda=0$ on $X$; on $M_H$, $\Lambda_\lambda\in[-3B,-B]$ and is strictly decreasing in $a$; $\Lambda_\kappa=0$ on $X$; on $M_G$, $\Lambda_\kappa\in[B,3B]$ and is strictly increasing in $a$. Moreover $\gamma(\lambda),\gamma(\kappa)\ge h-{r}\ge r^8$, and $\lvert\lambda_i\rvert,\lvert\kappa_i\rvert\le3B$.
\end{lemma}

\begin{proof}
Every $X$-parameter exceeds every $M$-parameter. For $i\in X$ (on $V_0$), $\#\{j:\lambda_j<\lambda_i\}=(k-2-i)+m$ and $\#\{\lambda_j>\lambda_i\}=i$; among indices of sign $+$ the counts are $(k-2-i)+m/2$ and $i$. So $\rho_i=\tfrac12(k-2-2i+m)$, $\rho_{c,i}=\tfrac12(k-2-2i+m/2)$, and
\[
\Lambda_i=\bigl(\tfrac k2-1-i\bigr)+\tfrac12(k-2-2i+m)-(k-2-2i+\tfrac m2)=0 .
\]

On $Z$ the extra index $*$ adds one to both lower counts and $\lambda^Z_i=\tfrac k2-\tfrac12-i$; the same computation gives $\Lambda^Z_i=0$, hence $\Lambda_\kappa=-\Lambda^Z=0$ on $X$. 

For both initial ranks, which are at most ${r}+1$, we have $\lvert\rho_a\rvert\le\frac{{r}}2$ and $\lvert2\rho_{c,a}\rvert\le {r}$ on $M$, so $\lvert\Lambda_a-\lambda_a\rvert\le\frac32{r}$. With $\lambda_a=h_2-w_{a+1}$ (plus $\frac12$ on $Z_0$), the bounds $w_1-w_0=h\ge h_2+2{r}$ and $w_{m+1}=w_0+(m+1)h\le2w_0$ give $\Lambda_a\in[-3B,-B]$. 

Consecutive $\lambda_a$ differ by $-h$, $\rho$ changes by $-1$, and $2\rho_c$ by at most ${r}$ in absolute value, so $\Lambda_a$ is strictly decreasing. Negation gives the claims for $\kappa$. Opposite signs occur only between $X$ and $M$, or between distinct $a$, so the gaps are at least $h-{r}$; and $\lvert\lambda_a\rvert\le w_{m+1}\le2w_0$.
\end{proof}

\begin{proposition}[Identification of the initial coefficients]
\label{cr:A4:det-hyp:real-det}
The prescribed initial kernels are the formal-degree idempotents of the
discrete series with the signed parameters just displayed.  Their normalized
coefficients agree exactly with those in Equation~\eqref{cr:A3:det-eq:FJ}.
\end{proposition}
\begin{proof}
The first grid uses twice the displayed target parameter, with positive signs
on the stem of length $k-1$ and alternating signs on its remaining $m$ indices.
The second grid adds $1$ in doubled coordinates and uses the negative form
parameter.  Its new sign is positive because $m$ is even.  Substitution gives
the displayed $\lambda$ and $\kappa=-\lambda^Z$, including the shift by $1/2$.
The prescribed kernel is defined by the normalized Flensted--Jensen integral;
in a polar decomposition its two minor weights are $\lambda+\rho$ and
$\lambda+\rho-2\rho_c$, and compact Haar has mass one.  Thus we have equality of the coefficients in Equation~\eqref{cr:A3:det-eq:FJ} as well as equality of their infinitesimal characters.  The exact highest-line calculation above identifies
it as the discrete-series coefficient, with the indicated formal-degree
normalization.  The lowest compact type has multiplicity one.
\end{proof}

\begin{lemma}\label{cr:A4:det-lem:omega}
There is $\omega=1_X\oplus\omega_M\in G_w$ with $\lVert\omega\rVert\le(m+1)(6B)^{m+1}$ such that the $V_0\times V_0$ block of $\omega\,\mathrm{diag}(\Lambda_\kappa)\,\omega^{-1}$ is $\mathrm{diag}(\Lambda_\lambda)$. Consequently, for every $s\in H_w$ and $s'=\omega^{-1}(s\oplus1)\omega$,
\[
\mathrm{tr}\bigl(\Lambda_\lambda\,\ell(s-1)\bigr)=\mathrm{tr}\bigl(\Lambda_\kappa\,\ell(s'-1)\bigr)
\]
for $\ell=\mathrm{id}$, and for $\ell(X)=\log(1+X)$ whenever both $\|s-1\|$ and $\|s'-1\|$ are less than one.
\end{lemma}

\begin{proof}
Let $b_a=\Lambda_{\lambda,a}$ ($a<m$), strictly decreasing in $[-3B,-B]$, and $a_0>a_1>\dots>a_m$ the values of $\Lambda_\kappa$ on $M_G$ in decreasing order, in $[B,3B]$; the value $\Lambda_{\kappa,a}$ is $a_{m-a}$. With $J_M=\mathrm{diag}((-1)^a)_{a\le m}$ we construct a $J_M$-Hermitian matrix
\[
A=\begin{pmatrix}\mathrm{diag}(b)&z\\ \tilde z^{\mathsf T}&\alpha\end{pmatrix},\qquad\tilde z_a=(-1)^a\bar z_a,\ \alpha\in\mathbb R,
\]
with eigenvalues $a_0,\dots,a_m$. Its characteristic polynomial is
\[
 (t-\alpha)\prod_{0\le a<m}(t-b_a)
 -\sum_{0\le a<m}(-1)^a|z_a|^2\prod_{a'\ne a}(t-b_{a'}).
\] We match the coefficient of $t^m$ and the values at $t=b_a$ by taking
\[
 \alpha=\sum_{j=0}^m a_j-\sum_{a=0}^{m-1}b_a,
 \qquad (-1)^a|z_a|^2=-\frac{\prod_j(b_a-a_j)}{\prod_{a'\ne a}(b_a-b_{a'})}.
\]
The difference between the two monic polynomials has degree less than $m$ and vanishes at the $m$ distinct $b_a$, so it is zero. Since $b_a<0<a_j$ and both sequences decrease, the quotient on the right has sign $-(-1)^{m+1}(-1)^a=(-1)^a$ (as $m$ is even). The distinct lowest compact weights are integral, so $|b_a-b_{a'}|\ge1$ and we can take $|z_a|^2\le(6B)^{m+1}$.

For $v_j=(z_a/(a_j-b_a))_a\oplus1$ we calculate
\begin{align*}
 (Av_j)_a&=b_a\frac{z_a}{a_j-b_a}+z_a=a_j(v_j)_a,\\
 (Av_j)_*&=\alpha+\sum_a\frac{(-1)^a|z_a|^2}{a_j-b_a}=a_j.
\end{align*}
The last equality follows by evaluating the characteristic polynomial at $a_j$ and dividing by $\prod_a(a_j-b_a)$. The $J_M$-norm of this eigenvector is
\[
\langle v_j,v_j\rangle=1+\sum_a\frac{(-1)^a\lvert z_a\rvert^2}{(a_j-b_a)^2}=\frac{\prod_{i\ne j}(a_j-a_i)}{\prod_a(a_j-b_a)},
\]
the derivative at $a_j$ of $t-\alpha-\sum_a(-1)^a\lvert z_a\rvert^2/(t-b_a)=\prod_i(t-a_i)/\prod_a(t-b_a)$. Its sign is $(-1)^j$, which is the sign $(-1)^{m-j}$ of the index carrying $a_j$. For $i\ne j$, the $J_M$-Hermitian relation gives
\[
 (a_i-a_j)v_i^*J_Mv_j=(Av_i)^*J_Mv_j-v_i^*J_MAv_j=0.
\]
With column $a$ of $\omega_M$ equal to $v_{m-a}/|\langle v_{m-a},v_{m-a}\rangle|^{1/2}$ we therefore obtain
\[
 \omega_M^*J_M\omega_M=J_M,
 \qquad A\omega_M=\omega_M\mathrm{diag}(\Lambda_\kappa).
\] Entries of $v_j$ are at most $(6B)^{(m+1)/2}$ (since $a_j-b_a\ge2B\ge1$), and $\lvert\langle v_j,v_j\rangle\rvert\ge(6B)^{-m}$, which gives the norm bound. 

The $M_H$ block of $A$ is $\mathrm{diag}(b)$; on $X$ both weights vanish and $\omega$ is the identity. For either function $\ell$ in the statement, similarity and $\ell(0)=0$ give
\[
 \ell(s'-1)=\omega^{-1}(\ell(s-1)\oplus0)\omega.
\]
With $Y=\ell(s-1)$ we obtain
\begin{align*}
 \mathrm{tr}(\Lambda_\kappa\omega^{-1}(Y\oplus0)\omega)
 &=\mathrm{tr}([\omega\Lambda_\kappa\omega^{-1}]_{V_0\times V_0}Y)\\
 &=\mathrm{tr}(\Lambda_\lambda Y).
\end{align*}
\end{proof}

For $s\in H_w$ write $s'=\omega^{-1}(s\oplus1)\omega$ and $\theta(s)=\psi_\lambda(s)\overline{\psi_\kappa(s')}$.

\begin{lemma}[Transport]\label{cr:A4:det-lem:transport}
Let $s\in H_w$ with $\lVert s-a_s\rVert_F^2+\lVert s'-a_{s'}\rVert_F^2\le r_s^2$, $r_s\le1/100$. There is $u\in U(X)\subset K_H$ with $\theta(us)=\theta(s)$, $\lVert us-1\rVert_F\le5r_s$ and $\lVert(us)'-1\rVert_F\le5r_s$.
\end{lemma}

\begin{proof}
We set $X_0=s-1$ and $X_0'=s'-1$. For $g=1+Y\in U(J)$ the relation $g^*Jg=J$ gives
\[
 Y+JY^*J=-JY^*JY,
 \qquad \mathrm{Re}\,\mathrm{tr}(WY)
 =-\tfrac12\sum_{i,k}W_i\varepsilon_i\varepsilon_k|Y_{ki}|^2
\]
for a real diagonal matrix $W$. We apply the second identity to the two weights of Lemma~\ref{cr:A4:det-lem:omega}. Since the traces agree and the weights vanish on $X$, the bounds of Lemma~\ref{cr:A4:det-lem:steep} imply
\[
 \frac B2\left(\sum_{i\in M_H}\sum_{k:\varepsilon_k=\varepsilon_i}|(X_0)_{ki}|^2+
 \sum_{i\in M_G}\sum_{k:\varepsilon_k=\varepsilon_i}|(X_0')_{ki}|^2\right)
 \le\frac{3B}{2}r_s^2.
\]
The off-sign entries of $X_0$ and $X_0'$ are those of $s-a_s$ and $s'-a_{s'}$. It follows that
\[
 \|(X_0)_{\cdot,M_H}\|_F^2+\|(X_0')_{\cdot,M_G}\|_F^2\le4r_s^2.
\]
The unitary relation gives $\|a_s\|\le\sqrt{1+r_s^2}$, so $\|s\|\le1+2r_s$. Also $|s_{ii}|\ge1-2r_s$ for $i\in M_H$. For $j\in X$ the $(i,j)$ entry of $s^*Js=J$ gives
\begin{align*}
 \varepsilon_i\bar s_{ii}s_{ij}
 &=-\sum_{k\ne i}\varepsilon_k\overline{(X_0)_{ki}}s_{kj},\\
 \|s_{M_H,X}\|_F^2
 &\le\left(\frac{1+2r_s}{1-2r_s}\right)^2\|(X_0)_{\cdot,M_H}\|_F^2\le5r_s^2.
\end{align*}
Taking the $X\times X$ block in the same unitary relation, we find
\[
 s_{XX}^*s_{XX}=I-s_{M_H,X}^*J_{M_H}s_{M_H,X}.
\]
For the polar decomposition $s_{XX}=u_0P_0$ we have
\[
 \|P_0-I\|_F\le\|P_0^2-I\|_F\le5r_s^2.
\]
With $u=u_0^{-1}\oplus I$ the two sets of columns of $us-1$ give
\begin{align*}
 \|us-1\|_F^2
 &=\|P_0-I\|_F^2+\|s_{M_H,X}\|_F^2+\|(X_0)_{\cdot,M_H}\|_F^2\\
 &\le25r_s^4+9r_s^2\le25r_s^2.
\end{align*}
Since $\omega=1_X\oplus\omega_M$, we have $(us)'=(u\oplus1)s'$ and $s'_{XX}=s_{XX}$. Applying the same block identity to $s'$ with $M_G$ in place of $M_H$ gives $\|(us)'-1\|_F\le5r_s$ with the same $u$. Finally the compact subgroup $U(X)$ lies in the Levi subgroup fixing the highest line, and the weight on $X$ is zero for both lowest compact types. Hence
\[
 \pi_\lambda(u)v_\lambda=v_\lambda,\quad
 \pi_\kappa(u\oplus1)v_\kappa=v_\kappa,\quad
 \theta(us)=\theta(s).
\]
\end{proof}

\subsection{Finite levels and cusp estimates}\label{cr:A6:det-sec:A2}
We identify the finite levels of $P$ and $P_0^\flat$ and derive the quantitative cusp estimate for restriction detection.

The primes $p_0,p_1$ split completely in $E$ by Proposition~\ref{prop:M}, and $\pi_M\overline{\pi_M}=M=p_0p_1$. At $v\mid p_i$ we have $E_v=F_v\times F_v$ with conjugation interchanging the factors. In the two dual integral bases, the unitary condition on a pair $(A,B)$ of integral invertible matrices is $A^{\mathsf T}B=I$, so
\[
 (A,B)=(A,A^{-\mathsf T}),\qquad
 A^{-\mathsf T}-I=-A^{-\mathsf T}(A^{\mathsf T}-I).
\]
The corresponding formula with $A$ replaced by $A^{-\mathsf T}$ gives the reverse implication. Since $\overline{\pi_M}$ has valuation one at one factor and zero at the other,
\begin{align*}
 (A,A^{-\mathsf T})\equiv( I,I)\pmod{\overline{\pi_M}^{\,h_{\rm aux}}}
 &\iff A\equiv I\pmod{p_i^{h_{\rm aux}}}\\
 &\iff (A,A^{-\mathsf T})\equiv(I,I)\pmod{M^{h_{\rm aux}}}.
\end{align*}
At every other finite place $\overline{\pi_M}$ and $M$ are units. For both lattices we therefore have
\[
 K(\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E)
 =K(M^{h_{\rm aux}})\subseteq K(M),
 \qquad |\Phi_w(\overline{\pi_M}^{\,h_{\rm aux}})|=M^{h_{\rm aux}/2}.
\]
The calculation also gives $K(\pi_M)=K(M)$ by taking depth one and interchanging the factors.

\begin{proposition}[Initial types and levels]\label{cr:A6:det-hyp:det-levels}
The good space lies in $P$, whose elements are cuspidal. The translated test series of Section~\ref{cr:A6:det-sec:Poinc} belong to $P^\flat_0$. The real kernels in these assertions are the ones of Proposition~\ref{cr:A4:det-hyp:real-det}.
\end{proposition}
\begin{proof}
The good space is the image of the finite central idempotent on the full principal-level form space at the initial parameter. For each integral finite translate $R(k)$, the normality of $K(M)$ in the integral group and the real support of $e_\lambda$ give
\[
 R(e_\lambda)R(k)F=R(k)R(e_\lambda)F=R(k)F,
 \qquad R(j)R(k)F=R(k)R(k^{-1}jk)F=R(k)F
 \quad(j\in K(M)).
\]
The translates preserve boundedness. By the level calculation, every element in the image of the finite idempotent belongs to $P$.

For the initial parameters of Lemma~\ref{cr:A4:det-lem:steep}, Theorem~\ref{cr:A3:f3:thm:real-coefficient} identifies both coefficient idempotents. With the Hermitian product linear in its second argument, Schur orthogonality gives $e*\delta_g*e=\psi(g)e$, as in Lemma~\ref{lem:c-bounded-types}. By that lemma both full spaces $P$ and $P_0^\flat$ are cuspidal and finite dimensional. The absolute convergence, boundedness, continuity and real and finite invariances of the test series follow in Section~\ref{cr:A6:det-sec:Poinc}; hence each test belongs to $P_0^\flat$.
\end{proof}

For $x\in H(\mathbb A)$ we set
\[
 L_x:=V_0\cap x_f\widehat L,\qquad
 \|v\|_x^2:=\sum_{w\in\Phi}\|x_w^{-1}v_w\|_2^2,\qquad
 \lambda(x):=\min(1,\min_{0\ne v\in L_x}\|v\|_x).
\]
The finite self-duality of $L_x$ follows from the prescribed unimodular finite frames. We set $N_0=q_1d$ and
\[
\kappa_E=8f{r}\operatorname{rd}(E)+48{r}^6f^2N_0+1.
\]
The integer $N_0$ lies in the different of $E/\mathbb Q$ since the relative different divides $g'(\zeta_{q_1})$, where $g$ is the minimal polynomial over $K$, and $g'(\zeta_{q_1})$ divides $q_1\zeta_{q_1}^{q_1-1}$ in the ring of integers. Also $d$ belongs to the quadratic different.

\begin{lemma}\label{cr:A6:det-lem:Nparam}
Let $a\in M_{{r}\times i}(E)$ have independent columns spanning a totally isotropic subspace $W$. For an $E$-algebra $R$ with involution extending conjugation and with $2$ invertible and $Z\in M_{{r}\times i}(R)$ with $a^*J_EZ=0$ (columns in $W^\perp$) put
\[
\mathsf n(Z)=1+2\bigl(Za^*-aZ^*-aZ^*J_EZa^*\bigr)J_E .
\]
Then $\mathsf n(Z)\in N_W(R)$, the unipotent radical of the stabilizer of $W$; $\mathsf n(Z_1)\mathsf n(Z_2)=\mathsf n(Z_1+Z_2+aZ_2^*J_EZ_1)$; and every element of $N_W(R)$ is some $\mathsf n(Z)$.
\end{lemma}

\begin{proof}
For $k=1,2$ we set $T_k=Z_ka^*$ and $R_k=T_k-T_k^*-T_k^*J_ET_k$. The relations $a^*J_Ea=0$ and $a^*J_EZ_k=0$ give
\begin{align*}
 T_kJ_ET_l&=Z_k(a^*J_EZ_l)a^*=0,\\
 T_kJ_ET_l^*&=Z_k(a^*J_Ea)Z_l^*=0,\\
 T_k^*J_ET_l^*&=a(Z_k^*J_Ea)Z_l^*=0,\\
 T_k^*J_ET_l&=aZ_k^*J_EZ_la^*.
\end{align*}
In particular, the terms involving $T_k^*J_ET_k$ vanish when multiplied on either side through $J_E$ by $T_l$ or $T_l^*$. We obtain
\[
 R_k^*J_ER_k=T_k^*J_ET_k,\qquad R_k+R_k^*=-2T_k^*J_ET_k.
\]
Consequently
\begin{align*}
 (1+2R_kJ_E)^*J_E(1+2R_kJ_E)
 &=J_E+2J_E(R_k+R_k^*+2R_k^*J_ER_k)J_E=J_E.
\end{align*}
Also $R_kJ_Ea=0$, $R_kJ_E W^\perp\subset W$ and $R_kJ_EV_0\subset W^\perp$. Thus $\mathsf n(Z_k)=1+2R_kJ_E$ acts as the identity on the successive quotients of $0\subset W\subset W^\perp\subset V_0$, and lies in $N_W(R)$.

For the product we have $R_1J_ER_2=-aZ_1^*J_EZ_2a^*$, so
\[
 \mathsf n(Z_1)\mathsf n(Z_2)=1+2(R_1+R_2-2aZ_1^*J_EZ_2a^*)J_E.
\]
Writing $Z_3=Z_1+Z_2+aD$, the relations above give
\[
 R_3-R_1-R_2=a(D-D^*-Z_1^*J_EZ_2-Z_2^*J_EZ_1)a^*.
\]
We take $D=Z_2^*J_EZ_1$ to obtain the stated product formula.

For surjectivity we choose $b\in M_{r\times i}(E)$ with $a^*J_Eb=I$. For $u\in N_W(R)$, $w=\tfrac12(u-1)b$ has columns in $W^\perp$. Expanding the equality $(ub)^*J_E(ub)=b^*J_Eb$ gives
\[
 S=w^*J_Eb+w^*J_Ew,\qquad S+S^*=0.
\]
With $Z=w+\tfrac12aS$, the orthogonality relations imply $Z^*J_Eb+Z^*J_EZ=S+\tfrac12S^*=S/2$. Substitution into the definition yields
\[
 \mathsf n(Z)b=b+2Z-2a(Z^*J_Eb+Z^*J_EZ)=b+2w=ub.
\]
The element $v=\mathsf n(Z)^{-1}u\in N_W(R)$ fixes $b$ and $W$. For $y\in W^\perp$ we have $(v-1)y=ac$ for some $c$, and
\[
 c=b^*J_Eac=b^*J_E(v-1)y=(vb)^*J_Evy-b^*J_Ey=0.
\]
Since $V_0=W^\perp\oplus bE^i$, extended to $R$, we conclude $v=1$ and $u=\mathsf n(Z)$.
\end{proof}

\begin{lemma}[Approximation]\label{cr:A6:det-lem:approx}
For every $z\in\mathbb A_E$ there is $e\in E$ with $(z-e)_v\in\mathcal O_{E,v}$ at every finite $v$ and $\lvert(z-e)_w\rvert\le fN_0/2$ at every complex place $w$.
\end{lemma}

\begin{proof}
$\mathbb A_{E,f}=E+\widehat{\mathcal O}_E$, so after subtracting an element of $E$ the finite part is integral; it remains to reduce the archimedean part modulo $\mathcal O_E\subset E_\infty\cong\mathbb C^f$. For the inner product $\mathrm{Re}\sum_w\Phi_w(a)\overline{\Phi_w(b)}=\tfrac12\mathrm{Tr}_{E/\mathbb Q}(a\bar b)$, the dual lattice of $\mathcal O_E$ is $2\bar{\mathfrak d}^{-1}\subset2N_0^{-1}\mathcal O_E$, whose nonzero vectors have length at least $2\sqrt f/N_0$. Banaszczyk's theorem \cite{Ban} bounds the covering radius by $(2f/2)/(2\sqrt f/N_0)=\sqrt fN_0/2\le fN_0/2$.
\end{proof}

\begin{proposition}[Cusp estimate]\label{cr:A6:det-prop:A2}
Let $F$ be a cusp form on $H(\mathbb A)$, right invariant under the principal congruence subgroup $K(M)$, $M\in\mathbb Z_{\ge1}$. Let $0<\delta\le1$, $x\in H(\mathbb A)$ with $\lambda(x)<(\delta/(M\kappa_E^2))^{r}$, and suppose $\lvert F(xy)-F(x)\rvert\le C$ for every $y\in H_\infty$ with $\lVert y_w-1\rVert\le\delta$ at every $w$. Then $\lvert F(x)\rvert\le C$.
\end{proposition}

\begin{proof}
We first estimate the lengths of a basis of the lattice. Let $s_1\le\cdots\le s_{2f{r}}$ be the successive minima of $L_x$ in its positive real metric. The trace lattice has absolute discriminant $|\operatorname{disc}(E)|^{r}$ by finite self-duality. Changing from the signed trace metric to the positive Euclidean metric in the real orthonormal frames leaves the absolute determinant unchanged apart from the factor $2^{2f{r}}$. Hence the covolume is $2^{-f{r}}|\operatorname{disc}(E)|^{{r}/2}$. Minkowski's second theorem, with the inscribed cube of side $2/\sqrt{2f{r}}$ in the unit ball, gives
\[
 \prod_{j=1}^{2f{r}}s_j\le (2f{r})^{f{r}}2^{-f{r}}|\operatorname{disc}(E)|^{{r}/2}.
\]
We choose $Y_j\in L_x$ successively, independent over $E$, with $\|Y_j\|_x\le s_{2f(j-1)+1}$. Such a vector exists because the $E$-span of the previous $j-1$ vectors has rational dimension at most $2f(j-1)$. Monotonicity of the minima gives
\begin{align*}
 \left(\prod_{j=1}^{r}\|Y_j\|_x\right)^{2f}&\le\prod_{i=1}^{2f{r}}s_i,\\
 \prod_{j=1}^{r}\|Y_j\|_x&\le(f r\operatorname{rd}(E))^{{r}/2}
 \le(8f r\operatorname{rd}(E))^{{r}/2}.
\end{align*}
By the hypothesis on $\lambda(x)$ we also have a nonzero vector $\xi\in L_x$ with $\|\xi\|_x<(\delta/(M\kappa_E^2))^r$. We arrange its length and those of the $r$ vectors above as $m_0\le\cdots\le m_r$. Using $8fr\operatorname{rd}(E)\le\kappa_E$ and $0<\delta\le1$, we obtain
\begin{align*}
 \prod_{i=0}^r(m_im_{r-i})&=\left(\prod_{i=0}^r m_i\right)^2\\
 &<\left(\frac\delta{M\kappa_E^2}\right)^{2r}(8fr\operatorname{rd}(E))^r
 \le\left(\frac\delta{M\kappa_E}\right)^{r+1}.
\end{align*}
Thus $m_im_{r-i}<\varrho=\delta/(M\kappa_E)$ for some $i$ with $m_i\le m_{r-i}$.

We use the short vectors to construct an isotropic subspace. If $a,b\in L_x$ and $\lVert a\rVert_x\lVert b\rVert_x<1$, then $\langle a,b\rangle=0$ because it lies in $\mathcal O_E$ because $L_x$ is self-dual, and $\lvert\Phi_w\langle a,b\rangle\rvert\le\lVert x_w^{-1}a\rVert\lVert x_w^{-1}b\rVert<1$ at every $w$, so its norm vanishes. Among the $r+1$ listed vectors we denote the subsets of lengths at most $m_i$ and $m_{r-i}$ by $S$ and $T$, respectively. Then $S\subset T$ and every vector of $S$ is orthogonal to every vector of $T$. Among any $k+1$ of the listed vectors at least $k$ belong to the basis $(Y_j)$. With $W=\mathrm{span}_E S$ and $W'=\mathrm{span}_E T$ we have
\[
 W\subset W'\subset W^\perp,\qquad i\le\dim_E W\le r-\dim_E W'\le i.
\]
Hence $W$ is totally isotropic, $\dim_E W=i$ and $W'=W^\perp$. Since $S$ contains a nonzero vector, $i\ge1$. We take bases $a$ of $W$ from $S$ and $Y_\perp$ of $W^\perp$ from $T$.

We next find small representatives of the unipotent quotient $N_W(F)\backslash N_W(\mathbb A)$. Let $u\in N_W(\mathbb A)$. By Lemma~\ref{cr:A6:det-lem:Nparam}, $u=\mathsf n(Y_\perp C)$ with $C\in M_{({r}-i)\times i}(\mathbb A_E)$. By Lemma~\ref{cr:A6:det-lem:approx} we choose $C_0\in M(E)$ with $C+C_0=M\Gamma_1$, and then $D_0\in M_i(E)$ with $D_0+C^*Y_\perp^*J_EY_\perp C_0=M\Gamma_2$, where $\Gamma_1,\Gamma_2$ have integral finite parts and archimedean entries at most $fN_0/2$. With $\gamma=\mathsf n(Y_\perp C_0+aD_0)\in N_W(F)$, the product law and $Y_\perp^*J_Ea=0$ give $\gamma u=\mathsf n(MZ_1)$ with $Z_1=Y_\perp\Gamma_1+a\Gamma_2$. 

Conjugating by $x$, and using $a^*J_Ex=(x^{-1}a)^*J_E$ for $x\in U(J_E)$,
\[
x^{-1}(\gamma u-1)x=2M\bigl(\tilde Z\tilde a^*-\tilde a\tilde Z^*-M\tilde a\tilde Z^*J_E\tilde Z\tilde a^*\bigr)J_E,\qquad\tilde Z=x^{-1}Z_1,\ \tilde a=x^{-1}a .
\]
In the finite integral frames, the columns of $\tilde a$ and $\tilde Z$ are integral and the Gram matrix is unimodular, so $x_f^{-1}\gamma ux_f\in K(M)$. 

At a complex place $w$, we change to the signed orthonormal frame so that $J_E$ becomes $J$; then $\lVert\tilde a_w\rVert\le\sqrt {r}\,m_i$ and $\lVert\tilde Z_w\rVert\le {r}^{3/2}fN_0m_{{r}-i}$, so
\[
\lVert x_w^{-1}\gamma ux_w-1\rVert\le4M{r}^2fN_0\varrho+2M^2{r}^4f^2N_0^2\varrho^2\le\delta ,
\]
since $\kappa_E\ge48{r}^6f^2N_0$. Hence $\gamma ux=xyk$ with $\lVert y_w-1\rVert\le\delta$ and $k\in K(M)$, and $F(ux)=F(xy)$.

$W$ is a nonzero isotropic $E$-subspace, so $N_W$ is the unipotent radical of a proper rational parabolic and $\int_{N_W(F)\backslash N_W(\mathbb A)}F(ux)\,du=0$. Therefore $\lvert F(x)\rvert=\lvert\int(F(x)-F(ux))\,du\rvert\le C$ for the probability measure $du$.
\end{proof}

\section{Restriction and integral completion}\label{sec:completion}
\subsection{The Poincar\'e period estimate}\label{cr:A6:det-sec:Poinc}

We use $V_0$, $Z_0=V_0\oplus E\tilde e$, $H\subset G$ as in Section~\ref{cr:setup}, ${r}=\mathrm{rk}\,V_0$ and ${D_{\mathrm{orb}}}=2f({r}+1)$. Let $\mathfrak a=a\mathcal O_E$ with $\lvert\Phi_w(a)\rvert\ge R\ge1$ at every complex place, $K_G(\mathfrak a)$, $K_H(\mathfrak a)$ the principal congruence subgroups and $v=\mathrm{vol}(K_H(\mathfrak a))$. Let $A\ge\max(8({r}+1)^2+1,{D_{\mathrm{orb}}}+1)$ be an integer, and let $\varphi=\prod_w\varphi_w$ on $G_\infty$ satisfy
\[
\lvert\varphi_w(g)\rvert\le\bigl(2/\lVert P_wgQ_w\rVert\bigr)^{2A}\qquad(g\in G_w)
\]
for fixed $P_w,Q_w\in G_w$ and set $\nu=\max_w\lVert P_w\rVert\lVert Q_w\rVert$. For $x\in H(\mathbb A)$ let
\[
\mathcal P_x(g)=\sum_{\gamma\in G(F)}(\varphi\otimes\mathbf 1_{K_G(\mathfrak a)})\bigl((x\oplus1)^{-1}\gamma g\bigr).
\]

\begin{proposition}[Poincar\'e period estimate]\label{cr:A6:det-prop:Poinc}
Let $F$ be a function on $H(F)\backslash H(\mathbb A)$, right invariant under $K_H(\mathfrak a)$, with $\lvert F\rvert\le S$. Put $\sigma=R\min(1,\lambda(x))$ and assume $\sigma\ge2\sqrt f$. Then
\begin{multline*}
\Bigl\lvert\int_{[H]}F(h)\mathcal P_x(h\oplus1)\,dh-v\int_{H_\infty}F(xr)\varphi(r\oplus1)\,dr\Bigr\rvert\\
\le v\,S\cdot2\cdot4^{D_{\mathrm{orb}}}\Bigl(\frac{2^{f+1}\sqrt f\,\nu}{\sigma}\Bigr)^A\prod_w(16\lVert Q_w\rVert)^A\,\mathrm{vol}(B_1(H_\infty)).
\end{multline*}
\end{proposition}

\begin{proof}
$H(F)$ is the stabilizer of $\tilde e$ in $G(F)$, so $G(F)/H(F)$ is in bijection with the orbit $\{\gamma\tilde e\}$. Unfolding (justified by the absolute bounds below),
\[
\int_{[H]}F(h)\mathcal P_x(h\oplus1)\,dh=\sum_{\gamma\in G(F)/H(F)}\int_{H(\mathbb A)}F(h)(\varphi\otimes\mathbf 1)\bigl((x\oplus1)^{-1}\gamma(h\oplus1)\bigr)dh .
\]
The term of $\gamma$ is nonzero only if $(x_f^{-1}\oplus1)\gamma(h_f\oplus1)\in K_G(\mathfrak a)$ for some $h_f$. Applying this to $\tilde e$ gives $(x_f^{-1}\oplus1)\gamma\tilde e\equiv\tilde e\bmod\mathfrak a$. We denote the cosets admitting such a finite point by $\mathcal W$. For $\gamma\in\mathcal W$ we fix one such $h_\gamma$ and write $g_0=(x_f^{-1}\oplus1)\gamma(h_\gamma\oplus1)\in K_G(\mathfrak a)$. Since
\[
 (x_f^{-1}\oplus1)\gamma(h_f\oplus1)=g_0(h_\gamma^{-1}h_f\oplus1),
\]
the other admissible $h_f$ are exactly $h_\gamma K_H(\mathfrak a)$, by $K_G(\mathfrak a)\cap H(\mathbb A_{F,f})=K_H(\mathfrak a)$. The form $F$ is constant on that finite coset.

For $\gamma\in\mathcal W$ put $p_\gamma=(x_\infty^{-1}\oplus1)\gamma\tilde e\in E_\infty^{{r}+1}\cong\mathbb R^{D_{\mathrm{orb}}}$. For $\gamma\ne\gamma'$ in $\mathcal W$, the congruence at every finite place gives $\gamma\tilde e-\gamma'\tilde e=ad'$ with $0\ne d'\in L_x\oplus\mathcal O_E\tilde e$. The first minimum of this direct sum is at least $\min(1,\lambda(x))$, since $\mathcal O_E\tilde e$ has first minimum $\sqrt f\ge1$. By $|\Phi_w(a)|\ge R$ for all $w$,
\[
 \|p_\gamma-p_{\gamma'}\|^2
 =\sum_w|\Phi_w(a)|^2\|(x_w^{-1}\oplus1)d'_w\|^2
 \ge R^2\min(1,\lambda(x))^2=\sigma^2.
\] The identity coset $o$ has $p_o=\tilde e$, of length $\sqrt f$, so $\lVert p_\gamma\rVert\ge\sigma/2$ for $\gamma\ne o$.

Writing $h=x(r,k)$ with $r\in H_\infty$, $k\in K_H(\mathfrak a)$ gives $v\int_{H_\infty}F(xr)\varphi(r\oplus1)\,dr$.

For $\gamma\in\mathcal W\setminus\{o\}$ we set $Y=(x_\infty^{-1}\oplus1)\gamma$. The term is at most $Sv\int_{H_\infty}\lvert\varphi(Y(r\oplus1))\rvert dr$. We split $(2/\lVert\cdot\rVert)^{2A}$ into two factors of exponent $A$. For the first factor we use
\[
 \lVert P_wgQ_w\rVert\ge\frac{\lVert g\tilde e\rVert}{\lVert P_w\rVert\lVert Q_w\rVert}.
\]
We have $(Y(r\oplus1))_w\tilde e=p_{\gamma,w}$. Since each norm is at least $1$, the product over $w$ is at least $\max_w\lVert p_{\gamma,w}\rVert/\nu\ge\lVert p_\gamma\rVert/(\sqrt f\nu)$, so the first factor is at most $(2^f\sqrt f\nu/\lVert p_\gamma\rVert)^A$. 

For the second factor, $\lVert P_wY_w(r\oplus1)Q_w\rVert=\lVert Q_w^{-1}(r^{-1}\oplus1)Y_w^{-1}P_w^{-1}\rVert\ge\lVert(r^{-1}\oplus1)Y_w^{-1}P_w^{-1}\rVert/\lVert Q_w\rVert$, so Lemma~\ref{cr:A3:det-lem:decayint} (with $r\mapsto r^{-1}$) bounds its integral by $\prod_w(16\lVert Q_w\rVert)^A\mathrm{vol}(B_1(H_w))$.

The $p_\gamma$, $\gamma\ne o$, are $\sigma$-separated with $\lVert p_\gamma\rVert\ge\sigma/2$. Balls of radius $\sigma/2$ around those with $2^k\sigma/2\le\lVert p_\gamma\rVert<2^{k+1}\sigma/2$ are disjoint and lie in the ball of radius $2^{k+2}\sigma/2$, so there are at most $2^{(k+2){D_{\mathrm{orb}}}}$ of them, and
\[
\sum_{\gamma\ne o}\lVert p_\gamma\rVert^{-A}\le(\sigma/2)^{-A}4^{D_{\mathrm{orb}}}\sum_{k=0}^\infty2^{k({D_{\mathrm{orb}}}-A)}\le2\cdot4^{D_{\mathrm{orb}}}(2/\sigma)^A .
\]
Combining the three bounds gives the claim.
\end{proof}

For the Poincar\'e series we also require square integrability, not just the absolute bound on its period. We write $K_f=K_G(\mathfrak a)$ and
\[
 F_0(g):=\mathbf1_{K_f}(g_f)\prod_{w\in\Phi}(2/\|P_wg_wQ_w\|)^{2A}.
\]
The integral estimate above, applied on the ambient group, gives $F_0\in L^1(G(\mathbb A))$. We fix $x$ and set $\Gamma=(x\oplus1)^{-1}G(F)(x\oplus1)$. We choose a symmetric compact identity neighborhood $U=U_\infty K_f'$ with $K_f'\subseteq K_f$ and $U^{-1}U\cap\Gamma=\{1\}$. Since $P_wu_wP_w^{-1}$ is uniformly bounded for $u\in U$, some $C_U>0$ satisfies $F_0(uz)\ge C_U^{-1}F_0(z)$. The sets $U(x\oplus1)^{-1}\gamma g$, $\gamma\in G(F)$, are disjoint. Thus
\begin{align*}
 \sum_{\gamma\in G(F)}F_0((x\oplus1)^{-1}\gamma g)
 &\le \frac{C_U}{\operatorname{vol}(U)}
 \sum_{\gamma\in G(F)}\int_{U(x\oplus1)^{-1}\gamma g}F_0(z)\,dz\\
 &\le \frac{C_U}{\operatorname{vol}(U)}\int_{G(\mathbb A)}F_0(z)\,dz .
\end{align*}
The bound holds for every $g$. Comparison under right translation on a compact neighborhood of $g$ gives locally uniform absolute convergence. Unfolding the absolute sum gives an $L^1$ bound by $\int F_0$, so the uniform bound implies square integrability.

For the seed $\varphi(g)=\prod_{w\in\Phi}\psi_{\kappa_w}(P_wg_w\omega_w)$, the right translate $\mathcal P_x(g\omega^{-1})$ has type $e_\kappa$. In fact the translated real seed has coefficient $\langle v_{\kappa_w},\pi_{\kappa_w}(P_wg_w)v_{\kappa_w}\rangle$. Right convolution by $e_{\kappa_w}$ inserts the operator $\pi_{\kappa_w}(e_{\kappa_w})$ on $v_{\kappa_w}$, and this operator fixes the vector. The absolute bound and $e_{\kappa_w}\in L^1$ justify termwise convolution. The translated series therefore belong to $P^\flat_0$.

\subsection{The restriction period}\label{cr:A6:sec:restriction-period}

We set $N=(2{r}+1)^2$ and $\beta=10^{12}({r}+2)^4(6B)^{2m+6}$. Then $\beta\ge2{r}+1+3B$, and $\log\beta$ is at most a fixed power of $x$ times $\log b$. By Lemma~\ref{cr:A4:det-lem:steep}, $\gamma(\lambda),\gamma(\kappa)\ge r^8\ge10^{33}N^3\log^3\beta$ for $x$ large.

\begin{proposition}[Cone inequality]\label{cr:A6:det-prop:cone}
Let $\epsilon=\beta^{-50N}$. For every $s\in H_w$,
\[
\lvert\theta(s)\rvert\le2\,\mathrm{Re}\,\theta(s)+4\epsilon\,(2/\lVert s\rVert)^{8N}.
\]
\end{proposition}

\begin{proof}
We set $\mathsf g=2/\|s\|$. If $|\theta(s)|\le\epsilon\mathsf g^{8N}$, then $|\theta|-2\mathrm{Re}\,\theta\le3|\theta|\le4\epsilon\mathsf g^{8N}$. Otherwise Proposition~\ref{cr:A3:det-prop:A1} with $c=18N\le\gamma(\lambda)$ gives
\[
 \mathsf g^{18N}\ge|\psi_\lambda(s)|\ge|\theta(s)|>\epsilon\mathsf g^{8N},
 \qquad \mathsf g^{10N}>\epsilon.
\]
Both coefficients have absolute value at most one, and hence
\[
 \min\{|\psi_\lambda(s)|,|\psi_\kappa(s')|\}\ge|\theta(s)|
 >\epsilon^{9/5}=\beta^{-90N}.
\]
Writing $\gamma=\min(\gamma(\lambda),\gamma(\kappa))$, the off-diagonal estimate in Proposition~\ref{cr:A3:det-prop:A1} gives
\begin{align*}
 \log(1+\|s-a_s\|_F^2)&<360N\log\beta/\gamma,\\
 \|s-a_s\|_F^2&\le720N\log\beta/\gamma,
\end{align*}
and the same bound for $s'$. We use $e^z-1\le2z$ for $0\le z\le1$ in the second inequality. Thus Lemma~\ref{cr:A4:det-lem:transport} applies with
\[
 r_s^2=1440N\log\beta/\gamma,\qquad t=us,\qquad
 \max(\|t-1\|_F,\|t'-1\|_F)\le\delta=5r_s.
\]
For $T=N\log\beta$ the gap inequality preceding the proposition implies
\[
 10^{12}\delta T=5\cdot10^{12}\sqrt{1440T^3/\gamma}\le1.
\]
We also have $T\ge\max(1,n^2,n^2\log(n+L+1))$ for the two ranks and local weight bounds by the definition of $\beta$. Lemma~\ref{cr:A3:det-lem:G} gives
\[
 \psi_\lambda(t)=e^{\mathrm{tr}(\Lambda_\lambda\log t)}(\kappa_1+E_1),\qquad
 \psi_\kappa(t')=e^{\mathrm{tr}(\Lambda_\kappa\log t')}(\kappa_2+E_2),
\]
where $0\le\kappa_i\le1$, $|E_i|\le\kappa_i/10+\eta$ and $\eta=e^{-100T}=\beta^{-100N}$. The two exponents agree by Lemma~\ref{cr:A4:det-lem:omega} and are imaginary since the logarithms lie in the respective unitary Lie algebras. Therefore
\begin{align*}
 \theta(s)=\theta(t)&=(\kappa_1+E_1)\overline{(\kappa_2+E_2)},\\
 |\theta-\kappa_1\kappa_2|
 &\le\kappa_1|E_2|+\kappa_2|E_1|+|E_1E_2|\\
 &\le0.21\kappa_1\kappa_2+2.2\eta+\eta^2
 \le0.21\kappa_1\kappa_2+3.2\eta.
\end{align*}
It follows that
\begin{align*}
 |\theta|-2\mathrm{Re}\,\theta
 &\le(1.21-2\cdot0.79)\kappa_1\kappa_2+9.6\eta\\
 &\le25\eta\le4\beta^{-90N}<4\epsilon\mathsf g^{8N}.
\end{align*}
\end{proof}

\begin{theorem}[Restriction period]\label{cr:A6:det-thm:A3}
With $\omega$ from Lemma~\ref{cr:A4:det-lem:omega},
\[
\Bigl\lvert\int_{H_w}\psi_\lambda(s)\,\overline{\psi_\kappa(\omega^{-1}(s\oplus1)\omega)}\,ds\Bigr\rvert\ge\beta^{-3N}\,\mathrm{vol}(B_1(H_w)).
\]
\end{theorem}

\begin{proof}
We take $\varrho=\rho_0(r+1,3B)/(\sqrt r\|\omega\|^2)$ with $\rho_0$ from Lemma~\ref{cr:A3:det-lem:near1}. For $s\in B_\varrho$ we have
\[
 \|s-1\|_F\le\sqrt r\varrho,\qquad
 \|s'-1\|_F\le\|\omega\|^2\sqrt r\varrho=\rho_0(r+1,3B).
\]
Both coefficients then have absolute value at least $1/2$. Writing $I=\int_{H_w}\theta(s)ds$, we integrate the cone inequality of Proposition~\ref{cr:A6:det-prop:cone} and apply Lemma~\ref{cr:A3:det-lem:decayint} with $c=8N$ to obtain
\[
 \tfrac14\operatorname{vol}(B_\varrho)\le\int_{H_w}|\theta(s)|ds
 \le2|I|+4\epsilon\,16^{8N}\operatorname{vol}(B_1).
\]
By Lemma~\ref{cr:A3:det-lem:cover} and the bound on $\|\omega\|$ in Lemma~\ref{cr:A4:det-lem:omega},
\begin{align*}
 1+16/\varrho&=1+192\sqrt r(r+1)(r+1+3B)\|\omega\|^2\le\beta,\\
 \operatorname{vol}(B_\varrho)&\ge\beta^{-2r^2}\operatorname{vol}(B_1).
\end{align*}
Substitution gives
\[
 (1-16\beta^{2r^2}\epsilon16^{8N})\operatorname{vol}(B_1)
 \le8\beta^{2r^2}|I|.
\]
Since $\epsilon=\beta^{-50N}$, the subtracted term is at most $1/2$ and $16\beta^{2r^2}\le\beta^{3N}$. Thus $|I|\ge\beta^{-3N}\operatorname{vol}(B_1)$.
\end{proof}

\subsection{Detection by restriction}\label{cr:A6:det-sec:prop919}

We set $B_{\max}:=\max_{w\in\Phi}w_0(w)$. Here $r$ is the rank of $V_0$; $A=r^4$, so $A\ge8({r}+1)^2+1$ and $A\ge {D_{\mathrm{orb}}}+1$ with ${D_{\mathrm{orb}}}=2f({r}+1)$; at every place the gaps of $\lambda$ and $\kappa$ are at least $r^8\ge4A$ (Lemma~\ref{cr:A4:det-lem:steep}). Let $\omega=(\omega_w)$ from Lemma~\ref{cr:A4:det-lem:omega}, $W=\max_w\lVert\omega_w\rVert$, $\beta=\max_w\beta_w$ with $\beta_w$ as in Section~\ref{cr:A6:sec:restriction-period}, and $\Delta=4(1+16\sqrt {r}/\rho_0)^{2{r}^2}$ with $\rho_0=\rho_0({r},3B_{\max})$. Each of $\log W$, $\log\beta$, $\log\Delta$, $\log\kappa_E$ and $\log M$ is at most a fixed power of $x$ times $\log b$.

\begin{lemma}\label{cr:A6:det-lem:dvol}
At each place, $d_{\lambda_w}\mathrm{vol}(B_1(H_w))\le\Delta$, and $\int_{H_w}\lvert\psi_{\lambda_w}\rvert\le16^{4A}\mathrm{vol}(B_1(H_w))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{cr:A3:det-lem:near1},
\[
 d^{-1}=\int_{H_w}|\psi|^2\ge\tfrac14\mathrm{vol}(B_{\rho_0/\sqrt{r}}).
\]
Then Lemma~\ref{cr:A3:det-lem:cover} compares $\mathrm{vol}(B_{\rho_0/\sqrt {r}})$ with $\mathrm{vol}(B_1)$. The second bound is Proposition~\ref{cr:A3:det-prop:A1} with $c=4A$ together with Lemma~\ref{cr:A3:det-lem:decayint}.
\end{proof}

\begin{lemma}[Continuity of forms of type $e_\lambda$]\label{cr:A6:det-lem:lip}
There is $\delta_0>0$ with $\log(1/\delta_0)$ at most a fixed power of $x$ times $\log b$ such that every form $F$ of type $e_\lambda$ with $\lvert F\rvert\le S$ satisfies $\lvert F(xy)-F(x)\rvert\le S/2$ whenever $\lVert y_w-1\rVert\le\delta_0$ at every $w$.
\end{lemma}

\begin{proof}
$F(xy)-F(x)=\int(e_\lambda(y^{-1}u)-e_\lambda(u))F(xu)\,du$, so it suffices to make the $L^1$ norm of $e_\lambda(y^{-1}\cdot)-e_\lambda$ at most $\frac12$. 

We write $e_\lambda=\bigotimes_w e_w$ and use left invariance of Haar measure. By telescoping the product and applying Lemma~\ref{cr:A6:det-lem:dvol}, we have
\begin{align*}
 \|e_\lambda(y^{-1}\cdot)-e_\lambda\|_1
 &\le\sum_w\|e_w(y_w^{-1}\cdot)-e_w\|_1\prod_{w'\ne w}\|e_{w'}\|_1\\
 &\le T_*\max_w\|e_w(y_w^{-1}\cdot)-e_w\|_1,
 \qquad T_*=f(16^{4A}\Delta)^f.
\end{align*}
At one place we omit the subscript $w$. On the ball $\{\|u\|\le R_0\}$, Lemmas~\ref{cr:A3:det-lem:near1} and~\ref{cr:A3:det-lem:cover} give
\begin{align*}
 |e(y^{-1}u)-e(u)|
 &=d|\langle v,\pi(u^{-1})(\pi(y)-1)v\rangle|\\
 &\le 3dr(r+L)\|\log y\|_F,\\
 \int_{\|u\|\le R_0}|e(y^{-1}u)-e(u)|\,du
 &\le3dr(r+L)\|\log y\|_F(1+4R_0^2)^{2r^2}\operatorname{vol}(B_1).
\end{align*}
For $\|y-1\|\le1/4$ we have $\|y^{-1}u\|\ge\|u\|/2$. On the complement of the ball, Proposition~\ref{cr:A3:det-prop:A1} and Lemma~\ref{cr:A3:det-lem:decayint} imply
\begin{align*}
 \int_{\|u\|>R_0}|e(y^{-1}u)-e(u)|\,du
 &\le2d(4/R_0)^{2A}2^{2A}\int (2/\|u\|)^{2A}\,du\\
 &\le2d(128/R_0)^{2A}\operatorname{vol}(B_1).
\end{align*}
We choose
\[
 R_0=128(32T_*\Delta)^{1/(2A)},\qquad
 \delta_0=\min\left(\tfrac14,\frac{1}{128T_*\Delta r^{3/2}(r+6b)(1+4R_0^2)^{2r^2}}\right).
\]
Since $L\le6b$ for sufficiently large $x$, $d\operatorname{vol}(B_1)\le\Delta$ and $\|\log y\|_F\le2\sqrt r\delta_0$, we obtain
\begin{align*}
 \|e_\lambda(y^{-1}\cdot)-e_\lambda\|_1
 &\le 6T_*\Delta r^{3/2}(r+6b)\delta_0(1+4R_0^2)^{2r^2}
     +2T_*\Delta(128/R_0)^{2A}\\
 &\le \tfrac6{128}+\tfrac1{16}<\tfrac12.
\end{align*}
The displayed choice of $\delta_0$ also gives the asserted logarithmic bound.
\end{proof}

\begin{theorem}[Detection at deep level]\label{cr:A6:det-thm:919}
Let $y\in P$ be Petersson orthogonal to $h\mapsto F((h\oplus1)\omega)$ for every test series $F$ constructed in Section~\ref{cr:A6:det-sec:Poinc} at type $e_\kappa$ and level $K_G(\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E)$. If
\[
\tfrac{h_{\rm aux}}2\log M\ \ge\ {r}\log(M\kappa_E^2/\delta_0)+\max\{\log(2\sqrt f),A^{-1}\log(2\Xi)\},
\]
where $\Xi=2\cdot4^{D_{\mathrm{orb}}}(2^{f+1}\sqrt fW^2)^A(16W)^{Af}8192^{Af}\beta^{3Nf}\Delta^f$,
then $y=0$. The numerical check below verifies this condition at the chosen auxiliary depth.
\end{theorem}

\begin{proof}
Let $S=\sup\lvert y\rvert<\infty$ (by the definition of $P$). We show $\lvert y(x)\rvert\le S/2$ for every $x\in H(\mathbb A)$.

If $\lambda(x)<(\delta_0/(M\kappa_E^2))^{r}$, Lemma~\ref{cr:A6:det-lem:lip} and Proposition~\ref{cr:A6:det-prop:A2} with $C=S/2$ give $\lvert y(x)\rvert\le S/2$.

Otherwise $\sigma=M^{h_{\rm aux}/2}\min(1,\lambda(x))\ge M^{h_{\rm aux}/2}(\delta_0/(M\kappa_E^2))^{r}\ge2\sqrt f$. For $u\in H_\infty$ let $F_u(g)=\mathcal P_{x}(g\omega^{-1})$, the Poincar\'e series of $\varphi_u(g)=\psi_\kappa(\omega^{-1}(u^{-1}\oplus1)g\omega)$ at level $K_G(\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E)$. It is a form of type $e_\kappa$ (Section~\ref{cr:A6:det-sec:Poinc}), so $\langle y,F_u((\cdot\oplus1)\omega)\rangle=0$. We apply Proposition~\ref{cr:A6:det-prop:Poinc} to $\overline{\varphi_u}$, with $P_w=\omega_w^{-1}(u_w^{-1}\oplus1)$, $Q_w=\omega_w$, $\nu\le W^2\max_w\lVert u_w\rVert$ and $R=M^{h_{\rm aux}/2}$. 

With $\phi_1(r)=\overline{\psi_\kappa(\omega^{-1}(r\oplus1)\omega)}$ this gives
\[
\Bigl\lvert\int_{H_\infty}y(xr)\,\phi_1(u^{-1}r)\,dr\Bigr\rvert\le S\cdot2\cdot4^{D_{\mathrm{orb}}}\Bigl(\frac{2^{f+1}\sqrt fW^2\max_w\lVert u_w\rVert}{\sigma}\Bigr)^A\prod_w(16\lVert\omega_w\rVert)^A\,\mathrm{vol}(B_1(H_\infty)).
\]
We multiply the inner integral by $e_\lambda(u)$ and integrate over $u$. The decay bounds ensure absolute convergence, and the substitution $r=uv$ gives
\begin{align*}
 \int e_\lambda(u)\int y(xr)\phi_1(u^{-1}r)\,dr\,du
 &=\iint e_\lambda(u)\phi_1(v)y(xuv)\,dv\,du\\
 &=(R(e_\lambda*\phi_1)y)(x)\\
 &=(R(e_\lambda*\phi_1*e_\lambda)y)(x).
\end{align*}
Here $y=R(e_\lambda)y$. Integrating the point-mass convolution identity of Proposition~\ref{cr:A6:det-hyp:det-levels} against $\phi_1$, we have $e_\lambda*\phi_1*e_\lambda=c\,e_\lambda$ with
\[
c=\int_{H_\infty}\psi_\lambda(r)\phi_1(r)\,dr=\prod_w\int_{H_w}\psi_{\lambda_w}(r)\overline{\psi_{\kappa_w}(\omega_w^{-1}(r\oplus1)\omega_w)}\,dr ,
\]
Thus the integral equals $c\,y(x)$. To bound the error we use $\max_w\|u_w\|^A\le\prod_w\|u_w\|^A$ and the coefficient estimate with exponent $4A$. By Lemmas~\ref{cr:A3:det-lem:decayint} and~\ref{cr:A6:det-lem:dvol},
\begin{align*}
 \int |e_\lambda(u)|\max_w\|u_w\|^Adu
 &\le\prod_w d_{\lambda_w}2^A\int_{H_w}(2/\|u_w\|)^{3A}du_w\\
 &\le\prod_w 8192^A d_{\lambda_w}\operatorname{vol}(B_1(H_w))\\
 &\le8192^{Af}\Delta^f.
\end{align*}
Theorem~\ref{cr:A6:det-thm:A3} gives
\[
 \lvert c\rvert\ge\beta^{-3Nf}\mathrm{vol}(B_1(H_\infty)).
\]
Hence
\[
\lvert y(x)\rvert\le S\,\Xi\,\sigma^{-A}\le S\,\Xi\,M^{-Ah_{\rm aux}/2}\bigl(M\kappa_E^2/\delta_0\bigr)^{A{r}}\le S/2
\]
under the stated condition.

So $S\le S/2$, and $S=0$.
\end{proof}

To check the large-gap requirement in Proposition~\ref{cr:A6:det-prop:cone}, we write $B_{\max}=\max_{w\in\Phi}w_0(w)$. For sufficiently large $x$, $B_{\max}\le 2b$ and $\log\beta=O(m\log b+\log r)$. With $N=(2r+1)^2$,
\[
 \frac{N^3(\log\beta)^3}{r^8}=O\left(\frac{m^3(\log b)^3}{r^2}\right)=o(1)
\]
by the scale inequalities in Section~\ref{cr:setup}. We check the depth separately from the weight. For large $x$ we have $r\le x^6$, $f\le x^{12}$, $m\le x$, $L=\log b\le2x^{1/100}$ and $A=r^4$. The definitions of $W,\beta,\Delta$ and $\kappa_E$ give
\[
 \log W,\log\beta=O(mL+\log r),\quad
 \log\Delta=O(r^2(L+\log r)),\quad \log\kappa_E=O(\log x).
\]
The explicit continuity radius gives $\log T_*=O(fA)$, $\log R_0=O(f)$ and $\log(1/\delta_0)=O(fA+L+\log r)$, since $L+\log r=o(r^2)$. Moreover
\[
 A^{-1}\log(2\Xi)=O\left(f(1+\log W+\log f)+\frac{f r^2\log\beta+f\log\Delta}{A}\right).
\]
Thus the right side of the detection threshold is $O(fr^5+ rL+ f(1+mL+\log f))$, in particular at most $x^{44}$ eventually. The left side is at least $10h_{\rm aux}L\ge10x^{50}L$. This proves detection at polynomial depth. Neither the real weight nor the main-chain level is changed.

For the auxiliary first-column chain, denote its source and terminal full
form spaces by $\mathcal F_0^\flat=P_0^\flat$ and $\mathcal F_m^\flat$.
Proposition~\ref{c-aux:main} proves injectivity of the actual auxiliary
column on the full initial deep-level source and identifies its exact
weighted transpose $\Theta^\flat$. The auxiliary column consists of ordinary
inclusion edges with the prescribed positive finite group-order weights.
Section~\ref{sec:c-weighted-transport} retains the separate diagonal line
insertions in the two-grid path periods.

\begin{proposition}[Onto descent and a single restriction map]
\label{cr:A6:int:prop:first-path-restriction}
The map $\Theta^\flat:\mathcal F_m^\flat\to
\mathcal F_0^\flat$ is onto.  For the fixed real point $\omega$ of
Theorem~\ref{cr:A6:det-thm:919}, the map
\[
 r_{\rm aux}=R(e_\lambda)A_JR_\omega\Theta^\flat,
 \qquad J=K_H(M),
\]
has range $P$, and for every allowed twist $\xi$, every
$\phi\in\mathcal F_m^\flat$ and every source-type form $y$ at
the original principal level at $M$, with any allowed additional twist level away from $M$,
\[
 \langle y,r_{\rm aux}\phi\rangle
  =\int_{[U(V_0)]}\overline{y(h)}
       (\Theta^\flat\phi)((h\oplus1)\omega)\,dh.
\]
The point $\omega$ and map $r_{\rm aux}$ do not depend on $\xi$.
\end{proposition}
\begin{proof}
Proposition~\ref{c-aux:main} gives the first assertion.

For $u=R_\omega\Theta^\flat\phi$, boundedness, continuity and
automorphy follow from those of the form being restricted and the
rational block embedding.  At the finite places above $M$, $u$
is fixed by the principal level $K_H(\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E)$; outside them it is
fixed by the full integral level.  To verify the former assertion
in the chosen frames, if $k\equiv1\pmod{\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E}$ on $V_0$,
then $\operatorname{diag}(k,1)\equiv1\pmod{\overline{\pi_M}^{\,h_{\rm aux}}\mathcal O_E}$ on
$Z_0$; all entries outside the first block equal those of the
identity.  The finite block translation commutes with the real
translate $\omega$.

Both $A_J$ and $R(e_\lambda)$ are self-adjoint projections in
$L^2([U(V_0)])$; the two commute because they act at disjoint
sets of places.  Since $e_\lambda\in L^1$, their composite on
$u$ is bounded, continuous, automorphic, fixed by $J$ and of
type $e_\lambda$.  It therefore belongs to $P$.
We factor $J=J_MJ^M$, where $J_M$ is supported above $M$ and $J^M$
away from $M$.  The test $y$ is fixed by $J_M$, whereas $u$ is
fixed by $J^M$.  Consequently
\[
 \langle y,A_Ju\rangle
 =\langle y,A_{J_M}A_{J^M}u\rangle
 =\langle A_{J_M}y,u\rangle
 =\langle y,u\rangle.
\]
The real projection is self-adjoint and fixes $y$, so $\langle y,R(e_\lambda)A_Ju\rangle=\langle R(e_\lambda)y,A_Ju\rangle=\langle y,u\rangle$.
This verifies the statement even when $y$ has additional level
at $Q$; no average at $Q$ has been moved onto $y$.

Finally suppose $y\in P$ is orthogonal to the range of $r_{\rm aux}$.
The pairing formula and the surjectivity of $\Theta^\flat$
make it orthogonal to the restrictions of every form in
$\mathcal F_0^\flat$.  Proposition~\ref{cr:A6:det-hyp:det-levels}
puts every test series of Theorem~\ref{cr:A6:det-thm:919} in this
full space.  Its deep-level threshold holds for the prescribed
$h_{\rm aux}$, as checked immediately after that theorem.  Thus $y=0$.
Finite dimensionality now gives $r_{\rm aux}(\mathcal F_m^\flat)=P$.
\end{proof}

\endgroup
\subsection{Reference estimates and integral frames}

We set $R_*=2n_m$, $B=br^4$, $N_b=M^{h_{\rm aux}}$, and
$Q_0=|\OO_E/(\pi_M^{h_{\rm aux}})|$. The actual definite path has
$2m$ edges of ranks at most $R_*$, $2m+1$ class indices, and total
Schur degree at most $B$ on either arm. The central added-line
branching map followed by complementary duality has operator norm
at most $(B^B)^3$ in the prescribed metrics. Its integral matrix and
rational metrics give the same bound after conjugation. The finite
line multipliers have norm one; the inserted real line is part of
this branching map.

The parameter bounds are
\[
 R_*\le x^6,\quad f,q_1\le x^{12},\quad m\le x,\quad
 \log N_b\le x^{52},\quad x^{-13}\le\Omega_E\le1.
\]
Apply Inequality~\eqref{eq:edge-parametric} with $T=\Omega_E^{-1}$ and $\delta=1$, using $2/(1-e^{-1})<4$. The sum of row lengths is at most $B$ and each
row length is at most $B$. Hence the logarithm of the norm is at most
\[
 O_d(x^{48})+\tfrac12B(1+\log B+13\log x)
 \le x^{80}b.
\]
We set $G=e^{x^{80}b}$.

At principal level $N_b$, Lemma~\ref{in:classes} bounds the class count by $G$.
The principal level adds at most $2fu^2\log N_b$. Thus its additional
logarithm is at most $x^{77}$, and the maximal-level count costs at
most $x^{38}$.

There are at most $Q_0^{R_*^2}$ residue matrices per edge and
$Q_0^{R_*}$ residue vectors per turn. The original two-arm datum,
the $m^2$ unnormalized Fourier turns, and the final edge sums thus
have combined multiplicity at most
\[
 J_{\rm root}=Q_0^{R_*m^2+4mR_*^2},\qquad
 \log Q_0\le2fh_{\rm aux}\log M\le x^{65}.
\]
Every coefficient is a root of unity times an averaging coefficient
of modulus at most one. If the initial pointwise squared bounds are
$B_-$ and $B_+$, the triangle inequality gives
\begin{equation}\label{eq:Xi}
 |\sigma\Xi_1|
 \le J_{\rm root}(B^B)^3G^{4m+1}B_-^{1/2}B_+^{1/2}
 \le e^{x^{84}b}B_-^{1/2}B_+^{1/2}.
\end{equation}
Indeed $R_*m^2+4mR_*^2\le x^{15}$,
$3B\log B\le x^{27}b$, and $(4m+1)x^{80}b\le x^{82}b$.

\begin{theorem}\label{thm:reference}
Let $k_{1,g}(\varphi)_a=\Xi_{1,g}(e_a,\varphi)$ in the original
dual Weyl coordinates. For every $\sigma\in\Aut(\C)$ and every
complex covector $v$,
\[
 |v^{\mathsf T}\sigma k_{1,g}(\varphi)|
 \le e^{x^{84}b}B_\varphi^{1/2}\norm v_{\mathrm{dual},g}.
\]
\end{theorem}
\begin{proof}
We apply Inequality~\eqref{eq:Xi} to the dual point form at $g$ and the auxiliary form $\varphi$. The stabilizers at this level are trivial.
The point form has norm $\norm v_{\mathrm{dual},g}$; all rational
unitary transport matrices remain unitary under permutation of the
CM embeddings. Taking the covector supremum gives the asserted estimate.

\end{proof}

We take $P=\mathcal P$, $e_{\rm good}=e_0e_1$ and $V=e_{\rm good}P$ as in Equation~\eqref{eq:source}. Theorem~\ref{thm:A} gives the lattices $M_{\xi,\iota}$ for the admissible orientations, which exclude primes dividing the moving conductor. For $U\subset V$ we set $s_U=\dim(V/U)$.

Write the auxiliary weight as $(\lambda_\tau,e_\tau)_{\tau\in\Phi}$ and put $q=\sum_\tau|\lambda_\tau|$, $N_0=q_1d$. For the integral vectors $\eta_{T_\tau}$ in Theorem~\ref{A3:thm:common-reproduction}, we have $\|\eta_{T_\tau}\|^2\le(|\lambda_\tau|!)^2$. By Lemma~\ref{lem:short-class-family}, these give an integral spanning family $\mathcal Q^\flat$ of the definite auxiliary source. Its squared class values at every conjugate are bounded by $B_\varphi$, where
\[
 \log B_\varphi\le 2(q+fu)\log(fu^2N_0)+2\log(q!)\le1000x^{32}bL.
\]
For the last inequality we used $q\le81x^{32}b$ and the same rank and field bounds as in the preceding estimate.

We retain $R_*,N_b$ from the preceding estimate and set $\mathcal B=br^4$.
The integral dual Weyl pairing has a fixed clearer $h_\vee$ with
$\log h_\vee\le x^{27}b$. The edge and middle clearers are
\[
 d_{\rm edge}=N_b^{2fR_*^2}(N_bd)^{\mathcal B},\quad
 N_{\rm mid}=\prod_{\tau\in\Phi}(N_bq_1)^{m|L_\tau|},\quad
 N_{\rm clear}=N_{\rm mid}d_{\rm edge}^{2m},
 \qquad |L_\tau|\le\mathcal B+20b.
\]
The first edge factor clears the finite Fourier denominators; the
second clears the divided derivatives of degree at most $\mathcal B$.
The integral branching map retains the actual line exponent $L_\tau$.
These explicit clearers give
\begin{equation}\label{eq:final-clearers}
 h_\vee P_g^{-1}\text{ integral},\qquad
 N_{\rm clear}k_{\xi,\ell,g}(\varphi)\text{ integral},\qquad
 \log N_{\rm clear}\le x^{92}b.
\end{equation}
All moving denominators occur at the excluded moving conductor.
Thus the fixed clearers work in every admissible orientation.

\subsection{Integral completion}

By Proposition~\ref{cr:A6:int:prop:first-path-restriction} we choose $0\ne y\in V$ and $\varphi$ with $r_{\rm aux}\varphi=y$. Theorem~\ref{thm:direct} gives $A_1y\ne0$, so for some $g,v$ we have $v^{\mathsf T}P_g A_1y(g)\ne0$. Equation~\eqref{eq:c-complete-point-identity} at $\xi=1$ then gives $\beta'\ne0$.

For all labels we use the vectors
\begin{equation}\label{eq:completion-vectors}
 z_\varphi^\circ=\frac{h_\vee N_{\rm clear}}{\beta'}
                         r_{\rm aux}\varphi,
 \qquad z_\varphi=|H|e_{\rm good}z_\varphi^\circ,
 \qquad \gamma(\xi)=c(\xi)/c(1).
\end{equation}
The weighted transport and its point reading give, in a finite
algebraic gauge $T_{\xi,\ell,g}$,
\begin{equation}\label{eq:completion-cancel}
 T_{\xi,\ell,g}\gamma(\xi)\widetilde A_\xi z_\varphi^\circ(g)
 =(h_\vee P_g^{-1})
               (N_{\rm clear}k_{\xi,\ell,g}(\varphi)).
\end{equation}
Condition~\eqref{eq:final-clearers} makes the right side of Equation~\eqref{eq:completion-cancel} integral.
The integral level normalizer acts on the whole terminal value module,
preserves both orientations, and preserves every conjugate class norm.
Since the level normalizer preserves the gauges and conjugate norms on the full source, Equation~\eqref{EB:projector} preserves carrying under $|H|e_{\rm good}$ and bounds its squared-norm cost by $|H|^3$.

At $\xi=1$, carrying bounds each reference coordinate under every
extension of a fixed algebraic embedding to
$\C\simeq\C_\ell$. If such a coordinate were transcendental, a choice of transcendence bases would send it to
transcendental elements of arbitrarily large $\ell$-adic absolute
value while fixing the algebraic embedding. This contradicts integrality under all coefficient orientations, so the reference coordinates are algebraic. An automorphism of $\C$ acts
on this canceled identity; it need not act on an analytic integral
or on $\beta'$ separately.

For the rational positive value metric $G_g$, the exact dual metric is
$P_gG_g^{-1}P_g^{\mathsf T}$. Theorem~\ref{thm:reference} therefore gives
\[
 \|\sigma(A_1z_\varphi)\|_{G_1}^2
 \le |H|^3(h_\vee N_{\rm clear})^2
            \sum_g\mu_g e^{2x^{84}b}B_\varphi.
\]
Using $\log|H|,\log\sum_g\mu_g\le x^{80}$ yields
\begin{equation}\label{eq:final-height}
 \log\|\sigma(A_1z_\varphi)\|_{G_1}^2
 \le4x^{80}+2x^{27}b+2x^{92}b+2x^{84}b+1000x^{32}bL
 \le x^{100}b.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
By Proposition~\ref{cr:A6:int:prop:first-path-restriction}, $r_{\rm aux}(\mathcal F_m^\flat)=P$. Since $\mathcal Q^\flat$ spans $\mathcal F_m^\flat$ and $\beta'\ne0$, Equation~\eqref{eq:completion-vectors} gives
\[
 \operatorname{span}_{\C}\{z_\varphi^\circ:\varphi\in\mathcal Q^\flat\}=P,
 \qquad \operatorname{span}_{\C}\{z_\varphi:\varphi\in\mathcal Q^\flat\}=V.
\]
For $U$ in Equation~\eqref{eq:orbit}, we choose $s_U$ members $z_1,\ldots,z_{s_U}$ whose classes form a basis of $V/U$. Equations~\eqref{eq:completion-cancel} and~\eqref{eq:final-clearers}, with the integral good projection, give
\begin{equation}\label{eq:C-carry}
 \gamma(1)=1,\qquad \gamma(\xi)z_i\in M_{\xi,\iota}.
\end{equation}
Summing Inequality~\eqref{eq:final-height} gives
\begin{equation}\label{eq:C-norm}
 \sum_{i=1}^{s_U}\log\|\sigma(A_1z_i)\|_{G_1}^2\le s_Ux^{100}b\le s_Ux^{100}b^2.
\end{equation}
Taking $\gamma_i(\xi)=\gamma(\xi)$ for all $i$, Equation~\eqref{Gamma} gives
\begin{equation}\label{eq:C-paired}
 \Gamma(\xi)=\bigl(\gamma(\xi)\overline{\gamma(\xi)}\bigr)^{s_U}\in\overline\Q^{\times}.
\end{equation}
The projection of Equation~\eqref{eq:C-carry} to $V/U$ is Condition~\eqref{eq:extcarry}, and Equations~\eqref{eq:C-norm} and~\eqref{eq:C-paired} prove Inequality~\eqref{eq:extarch} and Condition~\eqref{eq:gamma}. For $s_U=0$ we take the empty frame and $\Gamma(\xi)=1$.
\end{proof}

\begingroup
\linespread{1.05}\selectfont
\setlength{\parskip}{2pt plus 0.5pt minus 0.5pt}
\setlength{\jot}{4pt}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\clubpenalty=5500 \widowpenalty=5500 \displaywidowpenalty=3500
\clearpage
\phantomsection\addcontentsline{toc}{part}{Part 5\texorpdfstring{\quad}{ }Signed arithmetic certificate}
\section{Single lifts and their common period}\label{sec:proofD-start}\label{d02:sec:exchange}
\label{dc:status}
We take the integral realization of Section~\ref{sec:proofA}, the columns of Section~\ref{B:main} and the quotient frame of Section~\ref{sec:completion}. We compare the lifts at $\xi$ and $1$ by pairing each against a common period, keeping its phase until polarization. Since the projections involve constituents outside the theta image, we use the full definite space at each auxiliary level. The joint length estimate of Section~\ref{dc:lengths} then allows one choice of character for both orientations in Proposition~\ref{d02:dar:common}.

\paragraph{The single lifts.}
For $1\le j\le m$, $W_j$ has rank $r$ and signature $(k+j-1,m-j)$. By Proposition~\ref{prop:source} we identify the finite module of $G_j=V_{W_j}$ in Section~\ref{sec:good} with $V$, including multiplicities. On the fitted highest line we write
\[
 u_{j,\vartheta}:G_j\longrightarrow F_\vartheta,\qquad
 n=r+t_0=6r .
\]
We use the target metric $\operatorname{diag}_h(d_h^{-1}G_{\rm mix})$ with stabilizer orders $d_h$ and conjugate linearity in the first variable. For $(g,h)\in U(S)\times U(T)$ the pair $(A,B)$ multiplies the signed action by $A(\det h)/B(\det g)$. At stage $j$ we take
\[
 \mu_j^0=\nu_j\ \text{of Section~\ref{sec:direct}},\quad
 w_{j,\tau}=\kappa_\tau+(j+\tfrac12)\Delta,\quad
 \vartheta=\xi^j,\quad
 (\mathfrak a_j,\mathfrak b_{j,\vartheta})=
  (\uv^{m-j},\mu_j^0\vartheta\uv^{3r}).
\]
Here $\uv(z/\bar z)=\upsilon(z)^2$. We fix the full characters, including their unramified parts. We write $C$ for the chosen half of the primes over $M$ and $Q$ for the half at the exact moving conductor. At $C$ we put $\varpi=\pi_M$.

For a split coordinate $X=\binom AB$ we restrict to integral matrices. At a marked place $w$ the single lift uses the test
\[
 \begin{cases}
 \one_{X\equiv\binom{I_r}0\bmod\varpi},&w\in C,\\
 \vartheta(\det A),&w\in Q,
 \end{cases}
\]
where we extend $\vartheta$ by zero on nonunits. In the ascending chain we impose the inclusion condition also at $Q$. We distinguish these two choices when computing the conductor exponent in Section~\ref{d02:dar:chain}.

We allow refinements of the finite level away from the marked places. On the definite target we take the full coefficient space of the fitted real type and level character. We normalize the class sum by reciprocal stabilizer orders and the rational pairing by the ordered product of the primitive oscillator functionals.

\Needspace{6\baselineskip}
\begin{proposition}[Realization of the single lifts]\label{dg:input}
The signed source identifies with the good definite source and the target with the full coefficient space, equivariantly for the marked actions and unmarked Hecke operators.
\end{proposition}
\begin{proof}
In Proposition~\ref{prop:source} we change only the infinite member of the packet. For $K_f'\subset K_f$ away from the marked places, Equation~\eqref{A:eq:simpleparameter} still excludes nonsimple parameters on the primitive components. If $e_\vartheta$ denotes the moving character projector, the finite spaces on the two sides agree even after projection,
\[
 e_\vartheta(\pi_{f,\rm source}^{K_f'})
 =e_\vartheta(\pi_f^{K_f'})
 =e_\vartheta(\pi_{f,\rm definite}^{K_f'}).
\]
For a source line we take the character of the compact torus.

Let $D$ be the definite target group, $R$ its fitted real representation and $v$ a unit extremal vector. With $d_R=\dim R$ and compact mass one, Schur orthogonality gives
\[
 d_R\int R(k)vv^*R(k)^*\,dk=I_R .
\]
For $y(\gamma g_f)=R(\gamma_\infty)y(g_f)$ we therefore have mutually inverse formulas
\[
 f_y(k,g_f)=\sqrt{d_R}\langle R(k)v,y(g_f)\rangle,\qquad
 y(g_f)=\sqrt{d_R}\int f_y(k,g_f)R(k)v\,dk .
\]
Since $f_y(\gamma_\infty k,\gamma g_f)=f_y(k,g_f)$, integration over the classes with stabilizers $\Gamma_g=D(F)\cap g_fK_fg_f^{-1}$ gives
\begin{align*}
 \langle f_y,f_{y'}\rangle
 &=\vol(K_f)\sum_{[g_f]}\frac{1}{|\Gamma_g|}
     \int\overline{f_y(k,g_f)}f_{y'}(k,g_f)\,dk\\
 &=\vol(K_f)\sum_{[g_f]}\frac{\langle y(g_f),y'(g_f)\rangle}{|\Gamma_g|}.
\end{align*}
For the conjugate chart we use the dual extremal line. Both maps commute with finite right translations, hence with the column, top-row and good projectors on every multiplicity space. We impose integrality on $y$.

On $K_f/K_f'$ the stabilizer acts through $\Gamma=g_f^{-1}\Gamma_g g_f$. Summing over its orbits, we find
\[
 \vol(K_f')\sum_{[k]\in\Gamma\backslash K_f/K_f'}
 \frac1{|\Gamma\cap kK_f'k^{-1}|}
 =\frac{\vol(K_f')}{|\Gamma|}\sum_{[k]}|\Gamma\cdot(kK_f')|
 =\frac{\vol(K_f)}{|\Gamma_g|}.
\]
This also accounts for the class masses in the bottom descent. Indeed the inverse formula for $y$ turns the pairing with a fitted coefficient into the adjoint pairing with its conjugate, since rapid convergence permits integration in $k$ first.

For ranks $a,B$ we use the trace isometry $\Hom(S,T)\simeq S^*\otimes T$ of Proposition~\ref{prop:splitting}. For $E=\left(\begin{smallmatrix}I_a\\0\end{smallmatrix}\right)$, the relation $hE\equiv Eg$ preserves the cell at $C$ in Equation~\eqref{eq:split}. At $Q$, writing $A$ for the top block of $X$ and $(s,0)$ for the top row of $h$ modulo the level, we obtain
\[
 (h^{-1}Xg)_{\rm top}\equiv s^{-1}Ag,\qquad
 \vartheta(\det g)^{-1}\vartheta(\det(s^{-1}Ag))
 =\vartheta(\det s)^{-1}\vartheta(\det A).
\]
The unmarked nonsplit factors are the vacua of the integral frame and its dual. For two inputs the midpoint sum of Equation~\eqref{d02:d2:polar} applies also in rank one. The two supports intersect precisely on the indicated subgroups,
\[
 \begin{array}{lll}
 C:& A\equiv Ag\equiv I_a &\Longrightarrow g\equiv I_a,\\
 Q:& A,Ag\in\GL_a(\OO_w)&\Longrightarrow g=A^{-1}(Ag)\in\GL_a(\OO_w).
 \end{array}
\]
Conversely each subgroup $K$ preserves its cell. After the unit cancellation the overlap is the cell mass $m_w$ on $K$, so $m_w\int_K\pi(g)y\,dg=m_w\vol(K)y$ for $y\in\pi^K$.

In the dual frames of Section~\ref{sec:matchsign} the finite adjoint has $\epsilon\bar\epsilon=-1$. For ordered $d$-tuples $I,J$ we keep the factor $\epsilon^d$ inside the unit character, since
\[
 \det((\epsilon Z^*)_{I,J})=\epsilon^d\overline{\det(Z_{J,I})}.
\]
At infinity we interchange dual frames and conjugate the negative coordinates. For $e=e_{ij}$ the Fock norm gives
\begin{align*}
 \langle Z_{ij}Z^\alpha,Z^\beta\rangle
 &=\one_{\beta=\alpha+e}\beta!
 =\beta_{ij}\one_{\beta=\alpha+e}\alpha!
 =\langle Z^\alpha,\partial_{ij}Z^\beta\rangle,\\
 (\det Z_{I,J})^*
 &=\sum_{\sigma\in S_d}\operatorname{sgn}(\sigma)
       \prod_{\nu=1}^d\partial_{i_\nu j_{\sigma(\nu)}}=\det(\partial_{I,J}).
\end{align*}
Thus the signs agree with the dual Gram pairing of Section~\ref{sec:exchange}.

For an ordered orthogonal sum with position spaces $L_i$ we use the product self-dual measure. On pure tensors the rational sum and partial Fourier transform satisfy
\[
 \sum_{x\in\prod_i L_i(F)}\prod_i f_i(x_i)=\prod_i\sum_{x_i\in L_i(F)}f_i(x_i),
 \qquad \mathcal F(\otimes_i f_i)=\otimes_i\mathcal F_i f_i .
\]
By uniqueness of the invariant functional and Equation~\eqref{eq:squaremean}, a unitary change of realization multiplies the sum by one scalar $\epsilon_0$ on the whole Schwartz space, with $|\epsilon_0|=1$. We keep $\epsilon_0$ until multiplication by the inverse normalizing phase or by $\bar\epsilon_0$ in the polarized product. For an isotropic line the map $f\mapsto(\mathcal F_{\rm line} f)|_0$ preserves the Schwartz space at infinity and local constancy with compact support at marked places. Elsewhere the integral over the dual lattice gives the lower vacuum, as required in Section~\ref{d02:sec:d3}.

To reverse the central character we compare the conjugate bare action with that for $-S$. At a split place $D_0X=hXg^{-1}$, so their quotient is
\[
 \upsilon_w(\det D_0)^2
 =\upsilon_w\big((\det h)^a(\det g)^{-B}\big)^2 .
\]
At an unramified inert place the quotient factors through the compact determinant torus and equals one there by the vacuum identity. At infinity Equation~\eqref{eq:real-vacuum-comparison} gives row weight $s-(-(a-s))=a$ for $s$ negative variables and contragredient column weight $-B$. Hence
\[
 \frac{A_0(\det h)^{-1}}{B_0(\det g)^{-1}}\,
 \frac{\uv(\det h)^a}{\uv(\det g)^B}
 =\frac{(A_0^{-1}\uv^a)(\det h)}{(B_0^{-1}\uv^B)(\det g)} .
\]
The reversed square and padding thus have pairs $(c\uv^m,c\uv^m)$ and $(\uv^j,\nu'')$, respectively.
\end{proof}

\subsection{Determinants of the normalized periods}
We write $[U(T)]$ for the rational adelic quotient. For a norm-one character $\lambda$, a set $R_0$ of marked split factors and $z\ge0$ put
\[
 \LL_{R_0}(\lambda,z)=
 \left(\prod_{w\in R_0}q_w\right)^{z^2}
 \prod_{h=1}^z |L^{R_0\cup\bar R_0}(h,\lambda^{\bc})|^2,
 \qquad \lambda^{\bc}(v)=\lambda(v/\bar v).
\]
The tame character contributes each selected residue norm once, even at depth two.

Let $W$ and $V'$ have signatures $(u,\ell_0)$ and $(p,\ell_0)$, respectively, and let $I_A$ be positive definite. In this subsection the ranks satisfy
\[
 u=p+A,\qquad B=p+\ell_0,\qquad n'=A+B\ge2\ell_0+2,\qquad A-B=2z\ge0 .
\]
At each $\tau$ we choose $q_\tau\ge0$ constant matrices $\eta_{\tau,i}$ of size $p$ by $u$, $1\le i\le q_\tau$. In the signed Fock coordinates we form
\begin{align*}
 P_\eta(X)&=\prod_{\tau,i}\det\binom{\eta_{\tau,i}}{X_{\tau,+}},\\
 Q_\eta(Y)&=\prod_\tau\det(Y_{\tau,-})^{q_\tau+n'-2\ell_0}
                 \prod_{\tau,i}\det(\eta_{\tau,i}Y_{\tau,+}).
\end{align*}
The signs on $Y$ denote the positive-positive and negative-negative blocks. For the character $\alpha$ of weight $\ell_0-q_\tau$ put $\lambda=\alpha^{-1}\uv^{n'/2}$. At the marked places let $\chi$ be the unit restriction of $\alpha$. The matching rule for primitive finite tests is
\begin{equation}\label{d02:eq:match}
 \Phi((0\ I_A)g^{-1})=\chi(\det g)^{-1}\Psi\left(g\binom{I_B}0\right)
 \qquad(g\text{ integral invertible}).
\end{equation}
Both left multiplication on rows and right multiplication on columns have fiber character $\chi$. We use the normalized adjoint frames of Section~\ref{sec:exchange}. When we permute the rows we apply the permutation to the character as well as to the polynomial.

\Needspace{9\baselineskip}
\begin{lemma}[A scalar common to all constant rows]\label{d02:lem:explicit}
The same scalar $\gamma_\alpha$ gives, for all constant rows, matched tests, partner characters $\beta$ and arguments $g$,
\begin{equation}\label{d02:eq:explicit}
 \gamma_\alpha
 \sum_{[h]\in U(I_A)}\frac{\theta^{W,I_A}_{\alpha,\beta}
                  [\Phi,P_\eta](g,h)}{d_h}
 =\int_{[U(V')]}\theta^{V',W}_{\alpha/\beta,\alpha}
                  [\Psi,Q_\eta](v,g)\,dv .
\end{equation}
Moreover $|\gamma_\alpha|^2=C/\LL_{R_0}(\lambda,z)$ with $C\ge0$ independent of the finite character and conductor.
\end{lemma}
\begin{proof}
The negative indices add. Since $\mu_\tau=q_\tau+n'/2-\ell_0$, the inequality $n'\le2\ell_0+2\mu_\tau$ of Theorem~\ref{thm:exchange} holds also for $q_\tau=0$. The partner characters have product $\alpha=\lambda^{-1}\uv^{n'/2}$.

We first take $\beta=1$ and form $Q_0$ with $\eta_0=(I_p\ 0)$. By Theorem~\ref{thm:exchange} and Lemma~\ref{lem:matched-extension} in the frames of Proposition~\ref{dg:input} we can choose a Schwartz vector $v$ on the large space before choosing the finite tests. At every exterior translate the large integral at $v$ equals $c_\alpha$ times the small integral at $Q_0$, where $c_\alpha\ne0$ and $|c_\alpha|^2=C_0\LL_{R_0}(\lambda,z)$ with $C_0>0$.

To vary the rows we let $k\in\prod_\tau U(u)$ act on the positive block and take $v_A\in\prod_\tau U(A)$. We write $\omega_L,\omega_S$ for the full real actions and $D(k)=\prod_\tau\det(k_\tau)^{q_\tau}$. In the creation coordinates we substitute
\[
 X_+\longmapsto v_A^{\mathsf T}X_+(k^{\mathsf T})^{-1},
 \qquad Y_+\longmapsto k^{\mathsf T}Y_+ .
\]
On the large space the left determinant cancels the vacuum and character factor $\det(v_A)^{-q_\tau}$. On the small space the corresponding factor is $D(k)^{-1}$. Thus
\[
 \omega_L(k,v_A)P_{\eta(k^{\mathsf T})^{-1}}=D(k)^{-1}P_\eta,
 \qquad \omega_S(1,k)Q_\eta=D(k)^{-1}Q_{\eta k^{\mathsf T}} .
\]
We identify a Fock polynomial with its vector. For $|s|=1$ put
\[
 q_\Sigma=\sum_\tau q_\tau,\qquad
 t(s)=\operatorname{diag}(s^{-2}I_p,s^{-1}I_A),\qquad v_A(s)=s^{-1}I_A
\]
at every embedding. After cancellation of the vacuum scalar let $d$ count the variables in the first $p$ positive columns and the negative columns, with multiplicity. In the circle average of $s^{-Aq_\Sigma}\omega_L(t(s),v_A(s))v$, the factor
\[
 \int_{|s|=1}s^d\,\frac{ds}{2\pi i s}=\one_{d=0}
\]
leaves only the square blocks. Averaging over the compact target, we obtain a polynomial $H$ on each Hermite truncation with
\[
 H((g_\tau X_\tau)_\tau)=\prod_\tau\det(g_\tau)^{q_\tau}H(X),
 \qquad H(X)=H(I)\prod_\tau\det(X_\tau)^{q_\tau}.
\]
The second equality follows by complexification on invertible blocks and density. Since the truncations converge in the Schwartz topology, the two averages of $v$ equal $\kappa P_0$ independently of the finite data.

We translate by $k$ on the exterior group and average inside the large period by compact invariance and the continuity in Section~\ref{sec:exchange}. On the small space the powers of $s$ from the prefactor, $D(t(s))^{-1}$ and the row scaling cancel since
\[
 -Aq_\Sigma+(2p+A)q_\Sigma-2pq_\Sigma=0 .
\]
Thus for $\eta=\eta_0 k^{\mathsf T}$ the large period at $\kappa P_\eta$ equals the small period at $c_\alpha Q_\eta$.

For arbitrary independent rows the products $\prod_i\det(\eta_iY_+)$ belong to the rectangular Schur module of shape $(q_\tau^p)$ by straightening maximal minors. The orbit of the nonzero highest vector spans this module. To use the same linear combination for the stacked determinants, take $X_+$ of full row rank and a basis $Y_+$ of its kernel. Then
\[
 \det\binom{\eta_i}{X_+}=d(X_+,Y_+)\det(\eta_iY_+)
\]
with $d$ independent of $\eta_i$. The identity extends by polynomiality, and the empty product covers an empty list of rows.

The finite unit characters cancel, so by compact invariance the definite Haar integral equals a fixed volume times the class sum with reciprocal stabilizer weights. We include that volume in $\kappa$ and put $\gamma_\alpha=\kappa/c_\alpha$. Varying $\beta$ multiplies both periods by $\beta(\det g)^{-1}$. We prove $\kappa\ne0$ by injectivity in Section~\ref{d02:sec:D2}.
\end{proof}

\subsection{The carrier and the third test}
With $I_s^-$ denoting the negative of $I_s$, we put
\[
 \begin{gathered}
 S=I_{2m}\oplus I_m^-,\quad W^\flat=I_{6m+1},\quad
 \widetilde W=W_j\oplus I_j^-\oplus I_{3m-j},\quad W'=\widetilde W\oplus W^\flat,\\
 N=\dim W'=k+10m=r+9m+1,\quad l=6r-N=t_0-9m-1,\quad
 V''=I_N,\quad V^\circ=I_l .
 \end{gathered}
\]
Here $N$ denotes a rank. We denote the auxiliary rational level prime by $N_{\rm lev}$. We write $r_+=k+j-1$, $R=\prod_{w\in C}\OO_w/\varpi^2$, and $R_0=C\cup Q$. We fix the weight-zero character $\chi_M$ with the prescribed chosen residue characters and no other ramification. Set
\begin{align*}
 c&=\chi_M^j\vartheta,& e_j&=j+(t_0+k-1)/2,&q_\tau&=w_{j,\tau}-e_j,\\
 \nu''&=\mu_j^0\vartheta\uv^{e_j},&
 b_j&=\nu''\uv^m/c,& z_*&=(k+7m)/2.
\end{align*}
The character $b_j$ has weight $m-q_\tau$, is trivial on finite units and is independent of $\vartheta$. Let $\chi$ be the residue character of $c$. Since the chosen orders exceed $8m$ and $Q$ is exact, $\chi$ is nontrivial on every marked residue field. We apply Lemma~\ref{d02:lem:explicit} with the following data.
\[
\begin{array}{@{}lrrrrrrll@{}}
\toprule
 W&n'&A&B&\ell_0&z&\text{rows per place}&\alpha&\beta\\
\midrule
 I_m&m&m&0&0&m/2&0&c^{-1}&c^{-1}\\
 I_m\oplus S&4m&3m&m&m&m&0&c\uv^m&1\\
 I_{3m}\oplus W'&k+13m&N&3m&m&z_*&q_\tau&c b_j&\nu''\\
\bottomrule
\end{array}
\]
In each row $2\ell_0+2\le n'$, and the infinity parameters of $\lambda$ are at least $z>0$. The factors with $h>1$ converge absolutely and the nontrivial unitary Hecke factors at $1$ are nonzero. Thus all three denominators are positive. We denote the corresponding scalars by $\gamma_1,\gamma_2,\gamma_3$.

For a definite group we write $\sum^*$ for its reciprocal-stabilizer sum and put
\[
 A_c(h)=\sum_{[v]}^*\theta^{I_m,I_{3m}}_{c,1}[1,1](v,h),\qquad
 \phi^\circ(x)=\int_{[U(I_m^-)]}\theta^{I_m^-,S}_{\uv^m,1}
       [1,\textstyle\prod_\tau\det(Y_{\tau,-})^{2m}](y,x)\,dy .
\]
We absorb any fixed Haar mass into the corresponding $\gamma_i$. We use the frame unit $\eta$ of norm $-1$ and the signed reversal phase $\epsilon_m$ of the chosen oscillator.

\Needspace{9\baselineskip}
\begin{lemma}[Carrier identity]\label{d02:lem:carrier}
The carrier satisfies
\begin{equation}\label{d02:eq:car}
 \gamma_{\rm car}\sum_{[h]}^* A_c(h)\,
 \theta^{S,I_{3m}}_{\uv^m,c}[\chi\circ\det,1](x,h)=\phi^\circ(x),
 \qquad
 \gamma_{\rm car}=\gamma_2\overline{\gamma_1}\epsilon_m\chi(\eta)^{-m}.
\end{equation}
The carrier has full finite level, is rapidly decreasing and has holomorphic weight $(0;3m)$.
\end{lemma}
\begin{proof}
The first small integral is $1$. Let $K_-(y)$ be the reciprocal-mass sum of the reversed square kernel at $y\in U(I_m^-)$. Proposition~\ref{dg:input} changes both characters to $c\uv^m$ and the determinant to $\eta^m\det X$, whence
\[
 \overline{\gamma_1}\epsilon_m\chi(\eta)^{-m}K_-(y)=1,\qquad |\epsilon_m|=1 .
\]
In the second row we match $\chi(\det X'')$ on the last $3m$ blocks with $\chi(\det Y')$ on the first $m$, both on integral support. The negative exponent is $4m-2m=2m$. Cancelling $c(\det x)$ on the two sides of Equation~\eqref{d02:eq:explicit} and factoring the ordered sums gives
\[
 \gamma_2\sum_{[h]}^* A_c(h)\theta^{S,I_{3m}}_{\uv^m,c}[\chi\circ\det,1](x,h)
 =\int_{[U(I_m^-)]} K_-(y)\,
 \theta^{I_m^-,S}_{\uv^m,1}[1,\textstyle\prod_\tau\det(Y_{\tau,-})^{2m}](y,x)\,dy .
\]
Multiplication by $\overline{\gamma_1}\epsilon_m\chi(\eta)^{-m}$ proves Equation~\eqref{d02:eq:car}.

For integral source translations $k$ at marked places, $\chi(\det k)c(\det k)^{-1}=1$ on the determinant cell. Elsewhere we have the unit vacuum. The lowering operators annihilate the real vacuum on $(S,I_{3m})$ of weight $(0;3m)$. Full retained rank at a chosen place gives rapid decay in $S$ by Section~\ref{sec:exchange}, uniformly over the finite sum.
\end{proof}

\subsection{The third exchange at depth two}
A choice $i$ consists of a matrix $\Lambda\in M_{3m,N}(R)$, a principal-level $\varpi^2$ class $h_i^\flat$ of $W^\flat$ and constant rows for the highest determinants. On the last $N$ columns in $I_{3m}\oplus W'$ we use the order of $W'$. We write $X=(X'\ X'')$, $Y=\binom{Y'}{Y''}$ in this splitting. Let $\psi$ be the primitive additive character of $R$ in the fixed self-dual coordinates, and set
\[
 \psi_\Lambda(Z)=\psi(\tr(Z\Lambda)),\qquad
 J_\Lambda(Z)=\sum_{U\in\GL_{3m}(R)}\psi_\Lambda(ZU),\qquad
 N_{\rm tr}=|\GL_{3m}(R)|.
\]
We take the trace after reduction at $C$ and restrict to integral matrices at $R_0$. On this support we set
\[
 \Phi_\Lambda(X)=\chi(\det X'')J_\Lambda((X'')^{-1}X'),\qquad
 \Psi_\Lambda(Y)=\chi(\det Y')J_\Lambda(Y'').
\]
We set the first expression to zero unless $X''$ is invertible over each marked valuation ring.
At $C$ we set $w=\binom{\Lambda}{\varpi I_N}$. Let $J$ consist of the elements $D$ of the full integral group $K_N$ satisfying $wD=w$ at $C$ and fixing the columns outside $W_j$ at $Q$. For the padding columns we require depth two and take
\[
 J_{\rm lit}=\{D\in J:D e_s=e_s\bmod\varpi^2
             \text{ at } C\text{ for each padding column }s\}.
\]

\Needspace{6\baselineskip}
\begin{lemma}[Graph matching and refinement]\label{d02:lem:graph}
The two tests satisfy Equation~\eqref{d02:eq:match} at depths two at $C$ and one at $Q$. Restriction to the $J_{\rm lit}$-cell at the refined level preserves the weighted sum.
\end{lemma}
\begin{proof}
For complementary frames $XY=0$ and $\det X''=\det Y'/\det g$, so the unit supports coincide. On this support $U\mapsto-(Y')^{-1}U$ permutes $\GL_{3m}(R)$, whence
\[
 J_\Lambda((X'')^{-1}X')
 =\sum_U\psi_\Lambda(-Y''(Y')^{-1}U)
 =J_\Lambda(Y'').
\]
Together with $\chi(\det X'')=\chi(\det g)^{-1}\chi(\det Y')$ this verifies the matching and fiber characters in Lemmas~\ref{A3:lem:ex-match} and~\ref{lem:matched-extension} without changing the conductor.

On $X''\in J$ the relation $\Lambda(X'')^{-1}=\Lambda$ at $C$ removes $(X'')^{-1}$ from the trace by cyclicity. Since $X''\equiv I\bmod\varpi$ there, the character at $C$ equals one. At $Q$ the first $r$ columns give
\[
 X''=\begin{pmatrix}A&0\\B&I\end{pmatrix}\pmod Q,\qquad
 \chi(\det X'')=\vartheta(\det A).
\]
The extra column congruences are necessary. When $\Lambda=0$, for example, every $I+\varpi D_1$ fixes $w$ but may move a padding column. On the refined cell the first block need only satisfy $wX_+=wE$ on the original columns at $C$ and the determinant character of $A$ at $Q$, where $E$ denotes the inclusion of those columns.

Let $f_0(h)$ denote the summand on $X''\in J_{\rm lit}$ after real contraction. Left translation preserves $(X'')^{-1}X'$ and the target multiplier cancels the translating determinant. The cosets partition the invertible support, so for the stabilizer $D_h$ we have
\[
 \frac1{|D_h|}\sum_{k\in K_N/J_{\rm lit}} f_0(hk)
 =\sum_{[k]\in D_h\backslash K_N/J_{\rm lit}}
 \frac{f_0(hk)}{|D_h\cap kJ_{\rm lit}k^{-1}|}.
\]
Summing over $h$ recovers the coarse formula for each CM test with the same metric.
\end{proof}

For the $N-r$ padding columns the map $D\mapsto(De_s-e_s)_s$ separates cosets of $J_{\rm lit}$ in $J$. Since $wD=w$ and the last $N$ rows of $w$ equal $\varpi I_N$,
\[
 (De_s-e_s)_s\in(\ker w)^{N-r}\subset(\varpi R^N)^{N-r},
 \qquad [J:J_{\rm lit}]\le |R|^{N(N-r)} .
\]
The principal subgroup of depth two at $C$ lies in $J_{\rm lit}$, so the principal class count still bounds the reference classes. Both levels are free by Lemma~\ref{lem:free-refinement}.

At $\tau$ the diagram $\mu^+$ has $\sum_h\kappa_+(\tau,h)=q_\tau$ columns, of which $\kappa_+(\tau,r_+)=\Delta'=\Delta/2-(t_0+1)/2$ have full height. For each column we extend the following rows by zero on $I_{3m}$,
\[
 \eta_{\tau,h}=
 \begin{cases}
 (e_h,\ldots,e_{h+2m-1})^{\mathsf T} & h<r_+,\\
 \text{an ordered choice of $2m$ rows of a short basis for $h_i^\flat$} & h=r_+ .
 \end{cases}
\]
We number positive coordinates of $\widetilde W$ from zero and continue into the padding. Expanding along the unit rows deletes columns $h,\ldots,h+2m-1$, leaving the lower positive minor $D_{\tau,h}^+$ in the $W_j$ variables. With $Q_i^\flat$ the product of the flat minors and $D_\tau^-$ the negative determinant, $n'-2m=N+m$ gives $Q_\eta=PQ_i^\flat$ with
\[
 P=\prod_\tau (D_\tau^-)^{q_\tau+N+m}
       \prod_{h<r_+}(D_{\tau,h}^+)^{\kappa_+(\tau,h)}.
\]
For each tuple coordinate we put
\begin{equation}\label{d02:eq:choices}
 F_i(g)=\int_{[U(S)]}\phi^\circ(x)
  \theta^{S,W'}_{\uv^m,b_j}
    [\psi_\Lambda,PQ_i^\flat](x,(g,1,h_i^\flat))\,dx .
\end{equation}
On the large side let $B_{\vartheta,i}(g)$ be the weighted double sum over $h'\in U(I_{3m})$ and $h\in U(V'')$ of
\[
 A_c(h')\,
 \theta^{I_{3m}\oplus W',V''}_{c b_j,\nu''}
        [\Phi_\Lambda,P_\eta]((h',g,1,h_i^\flat),h).
\]
The third exchange, followed by Equation~\eqref{d02:eq:car}, gives
\begin{equation}\label{d02:eq:B}
 c'_\vartheta B_{\vartheta,i}=F_i,\qquad
 c'_\vartheta=\gamma_3\gamma_{\rm car}/N_{\rm tr}.
\end{equation}
Indeed $(c b_j)/\nu''=\uv^m$, and the inverse-source characters of the small factors are $c$ and $b_j$. The determinant on the first $3m$ rows equals the carrier test. Since the carrier has full integral level and $b_j$ is unramified on units, we can change variables in $x$ to obtain the same integral for each of the $N_{\rm tr}$ translates. Absolute convergence follows from the full rank of the determinant cell before the class sum and from rapid decay of $\phi^\circ$ afterwards.

We set $\lambda_-=c\uv^{m/2}$, $\lambda_+=c^{-1}\uv^m$, $\lambda_*=(c b_j)^{-1}\uv^{3m+z_*}$. Then
\begin{equation}\label{d02:eq:Q}
 |c'_\vartheta|^2=C_j/Q_j(\vartheta),\quad
 Q_j(\vartheta)=
 \LL_{R_0}(\lambda_-,m/2)\LL_{R_0}(\lambda_+,m)
 \LL_{R_0}(\lambda_*,z_*).
\end{equation}
In particular $\lambda_*=(\mu_j^0\vartheta\uv^{j+(t_0-11m-1)/2})^{-1}$, since $2m+z_*-e_j=(11m+1-t_0)/2-j$. The constant $C_j$ contains $N_{\rm tr}^{-2}$ and is independent of $i,\vartheta$.

\subsection{The divided point and the adjoint}
\Needspace{6\baselineskip}
\begin{lemma}[Mixed value lattice]\label{dg:cartan}
There is an integral isometric inclusion $C_1$ of the two block value lattices tensored together into the mixed lattice. It preserves the paired Gram forms at opposite orientations.
\end{lemma}
\begin{proof}
We extend the diagrams to rank $n=N+l$. At $\tau$ we replace each negative column of height $h$ by its complement of height $n-h$ and twist by $\det^{-d_\tau}$, where $d_\tau$ counts the negative columns. Each labelled product in the mixed diagram factors into a product on the positive columns and one on the complemented columns. Hence multiplication of the two flag polynomial lattices surjects onto the mixed polynomial lattice over the integers.

Dualizing, we obtain a split injection of value lattices. In filling coordinates the target indices form the Cartesian product of the two lists, so the injection preserves the Gram form. We apply the signed complementary-column isometry of Section~\ref{sec:branching} on the second factor and use Jacobi's identity for the determinant twist. The resulting injection $I$ satisfies
\[
 I^{\mathsf T}(G_{+,n}\otimes G_{-,n})I=G_{\rm mix},\qquad
 IR_{\rm mix}(A)=\big(S_+(A)\otimes S_-(A^{-t})\big)I .
\]
Here $S_\pm$ are the polynomial actions. We reverse the order of the negative alphabet. With $j_+,j_-$ the coordinate inclusions, the tensor of the two block highest vectors belongs to the image by complementation of the canonical filling. Independent block translates span the tensor product over the fraction field. Saturation of $I$ now gives, for every integral pair $u,v$,
\[
 IC_1(u,v)=S_+(j_+)u\otimes S_-(j_-)v.
\]
The coordinate inclusions preserve the filling pairings. Thus an integral retraction of $I$ on $S_+(Aj_+)u\otimes S_-(A^{-t}j_-)v$ computes $R_{\rm mix}(A)C_1(u,v)$.
\end{proof}
We construct the first value vector by partially contracting the large kernel in $B_{\vartheta,i}$ at the refined level of Lemma~\ref{d02:lem:graph}. In the first positive Weyl coordinates we expand the stacked polynomial as $\sum_T(G_+\zeta_i)_T p_T(X)$. We contract $\zeta_i$ against the padding kernels and $A_c(h')$ and sum over $h'$ with reciprocal stabilizer weights. Denote this contraction by $\Upsilon_{\vartheta,i}(h)$. For a common nonzero CM normalizer $c''_j$ we take the first vector to be $\overline{c''_j\Upsilon_{\vartheta,i}(h)}$.

On the original block, the negative padding and the extra positive block the inverse-source character is $\nu''$. The target characters on these blocks are $\uv^{m-j},\uv^j,\nu''$, respectively, with product
\[
 \uv^{m-j}\uv^j\nu''=c b_j .
\]
On negating the $j$-block we use the conjugate of the positive kernel with characters $(1,(\nu'')^{-1}\uv^N)$, retaining its unit phase. The extra positive kernel includes the trace test on $I_{3m}$.

For the second factor the source character is $\uv^{m/2-j}$ since $3r-e_j=m/2-j$. The restriction $\mathfrak a_j=\uv^{m-j}$ to the second target block cancels its vacuum shift. We thus recover the pair $(\mathfrak a_j,\mathfrak b_{j,\vartheta})$. On this factor we take the vacuum at $Q$ and the identity columns at depth two at $C$.

Let $E,Z_0$ denote the two ordered rank-$r$ inclusions into $V'',V^\circ$. To compute the gluing multiplicity at a chosen split place, let $D_0$ have basis rows for the lattice spanned by the rows of $\Lambda$ and $\varpi I_N$ over the valuation ring, using any lifts. We write $B_0=\varpi D_0^{-1}$, integral by containment of $\varpi\OO^N$. Let $D_z$ have entry $\varpi$ on the image of $Z_0$ and $1$ elsewhere, and put $D'_z=\varpi D_z^{-1}$. In the block order,
\[
 \gamma_i=\begin{pmatrix}B_0&E Z_0^{\mathsf T}\\0&D'_z\end{pmatrix},
 \qquad
 \varpi\gamma_i^{-1}=
 \begin{pmatrix}D_0&-D_0 E Z_0^{\mathsf T}\\0&D_z\end{pmatrix}.
\]
We use the permutation taking the lower inclusion to the original one, the dual frame on conjugate places and identity off the chosen pairs. For $X=(X_+;X_-)$ and $\mathcal J=1+\varpi M_r(R)$ one obtains
\begin{equation}\label{d02:eq:partition}
 \one_{\varpi\gamma_i^{-1}X\equiv\varpi I_0\bmod\varpi^2}
 =\sum_{Y\in\mathcal J}\one_{X_-Y=Z_0,\ wX_+Y=wE}.
\end{equation}
In the chosen polarization $\gamma_i$ is integral. The bottom equations give $X_-=Z_0U$ with $U\equiv I\bmod\varpi$, so $Y=U^{-1}$ is unique and $\varpi Y=\varpi I$ in $R$. Since $D_0$ and $w$ span the same row lattice,
\[
 D_0(X_+-EU)=0\ \Longleftrightarrow\
 w(X_+-EU)=0\ \Longleftrightarrow\ wX_+Y=wE\quad\text{in }R .
\]
For $k\in J$ the same row identity gives $D_0(k-I)\equiv0\bmod\varpi^2$, whence
\[
 \gamma_i^{-1}\operatorname{diag}(k-I,0)\gamma_i
 =\varpi^{-1}\begin{pmatrix}
 D_0(k-I)B_0&D_0(k-I)EZ_0^{\mathsf T}\\0&0
 \end{pmatrix}\equiv0\bmod\varpi.
\]
Thus the refined representatives give one target point with trivial unit character at $C$. At $Q$ the distinguished rows lie in the first block, where the conjugated first value and the target value both transform by $\vartheta^{-1}$ of the top determinant. With $\delta_x$ the point form summed over the target stabilizer, Lemma~\ref{dg:cartan} gives the map
\[
 g_\vartheta\zeta
 =\sum_{i,h,c}\frac{M^{l_1}}{d_hd_c}
 \,\delta_{(h,h_c^\circ)\gamma_i}
 \left(C_1\bigl(\overline{c''_j\Upsilon_{\vartheta,i}(h)},\zeta_{i,c}\bigr)\right),
 \qquad l_1=\sum_{\tau,h}(3m\kappa_+(\tau,h)+l\kappa_-(\tau,h)).
\]
Here $h$ runs over the classes at $J_{\rm lit}$ and $h_c^\circ$ over the second principal level. Pairing against an invariant value cancels the stabilizer order in the metric. The product pairing then gives, in Riesz coordinates for the second kernel $B$,
\[
 P_i(\zeta)(g)=\sum_c d_c^{-1}\langle\zeta_{i,c},B(g,h_c^\circ)\rangle,
 \qquad \Xi_{\vartheta,i}=c''_j B_{\vartheta,i}.
\]
For the second equality we used the refined class sum above and conjugated the first value vector, restoring $c''_j$.

Inserting Equation~\eqref{d02:eq:partition}, we obtain translates by lifts of $Y$ in both factors. Such lifts belong to the chosen principal level of $y\in G_j$ and can be the identity at $Q$. Right translating the integration variable gives
\begin{equation}\label{d02:eq:raw}
 \langle\zeta,g_\vartheta^*u_{j,\vartheta}y\rangle
 =\sum_i M^{l_1}c_i|\mathcal J|
 \int_{[U(W_j)]}y(g)\Xi_{\vartheta,i}(g)P_i(\zeta)(g)\,dg .
\end{equation}
Here $c_i$ is the nonzero scalar of the divided-point substitution in the pairing, with its full signed determinant and half-density. It is independent of the twist because $\gamma_i$ is supported on the chosen pairs, its target character is $\mathfrak a_j$, and the inverse-source characters of the integral translates are trivial on the chosen principal level. The cuspidality of $y$ and moderate growth of the kernels justify the integrations.

For $a_i=M^{l_1}c_i|\mathcal J|c''_j\ne0$ we define $T_j^\circ$ by
\[
 \langle\zeta,T_j^\circ y\rangle
   =\sum_i a_i\int_{[U(W_j)]}y(g)F_i(g)P_i(\zeta)(g)\,dg .
\]

\Needspace{9\baselineskip}
\begin{proposition}[Complex common period]\label{d02:prop:common}
For every indicated twist,
\begin{equation}\label{d02:eq:common}
 c'_\vartheta\,g_\vartheta^*u_{j,\vartheta}=T_j^\circ.
\end{equation}
Each $F_i$ is holomorphic of weight $u-u^\circ$ in positive-first order, and $yF_i$ decreases rapidly at principal level $\varpi^2$.
\end{proposition}
\begin{proof}
By Equations~\eqref{d02:eq:raw} and~\eqref{d02:eq:B}, for every $\zeta$,
\[
 c'_\vartheta\langle\zeta,g_\vartheta^*u_{j,\vartheta}y\rangle
 =\sum_i a_i\int_{[U(W_j)]}y(g)\,
       \underbrace{c'_\vartheta B_{\vartheta,i}(g)}_{F_i(g)}P_i(\zeta)(g)\,dg
 =\langle\zeta,T_j^\circ y\rangle .
\]

At $\vartheta=1$ we express $F_i$ by Equation~\eqref{d02:eq:B} as a finite sum of theta kernels on $W_j$ in the highest positive letters. From the signed vacuum and the minors we read off the weight
\[
 \begin{cases}
 q_\tau-\sum_{h>d}\kappa_+(\tau,h),&\text{at positive coordinate }d,\\
 q_\tau+N,&\text{at a negative coordinate}.
 \end{cases}
\]
These are the differences of the two weights in Section~\ref{d02:sec:D2}. The triangular lowering operators annihilate the positive initial minors and commute with real target translations. Hence $F_i$ is holomorphic. The tests have depth two, and $yF_i$ decreases rapidly since $y$ is cuspidal and the kernels have moderate growth.
\end{proof}
\section{Detection on the genuine source}\label{d02:sec:D2}
In Equation~\eqref{d02:eq:common} the right side no longer depends on the twist. To prove injectivity we may therefore test a vector of the source against one tuple component at a time. We fix $1\le j\le m$ and write $G_j=V_{W_j}$ as in Sections~\ref{sec:good}--\ref{sec:proofA}. The rank-$r$ source $W_j$ has $p=k+j-1$ positive coordinates and $q=m-j$ negative coordinates. We use
\[
 N=r+9m+1,\qquad l=t_0-9m-1,\qquad
 S=I_{2m}\perp I_m^-,\qquad W^\flat=I_{6m+1},
 \qquad n_*=2ft_0^3 .
\]
We write $[H]=H(F)\backslash H(\mathbb A_F)$ and $|h|=\max_\tau\|h_\tau\|_{\mathrm{op}}$ at infinity. For a bounded nonzero function $f$ we call $g$ a peak if $|f(g)|>\|f\|_\infty/2$. We use the kernels at the reference before dividing by $c'_\vartheta$.

By Lemma~\ref{d02:lem:carrier} the function $\phi^\circ$ on $S$ decreases rapidly, has full integral level and is holomorphic of weight $(0;3m)$. By Proposition~\ref{d02:prop:common} each $F_i$ has level $\varpi^2$, polynomial growth and the weight of the positive letters. For $y\in G_j$ and a tuple $z$ in copy $i$ we pair the two kernels of Equation~\eqref{d02:eq:raw} after the common normalization,
\[
 \mathcal P_{i,z}(y)=\int_{[U(W_j)]} y(g)F_i(g)P_i(z)(g)\,dg .
\]

\Needspace{7\baselineskip}
\begin{theorem}[Injectivity of the common period]\label{d02:d2:detect}
The common period is injective,
\[
 \ker T_j^\circ=\bigcap_{i,z}\ker\mathcal P_{i,z}=\{0\}.
\]
For $D>0$, Equation~\eqref{d02:eq:common} gives $c'_\vartheta\ne0$ at every indicated twist.
\end{theorem}

\subsection{Real weights and the averaging identity}
To pass to the dual highest line we place the positive coordinates first and reverse the order within each sign. At one real place let $D_h(Z)$ denote the leading principal minor of size $h$. For an integral weight $v$ decreasing within each block we put
\[
 m_v(Z)=(\det Z)^{v_n}
       \prod_{a=1}^{n-1}D_a(Z)^{v_a-v_{a+1}} .
\]
On $U(p,q)$ the positive block has all singular values at least one. A negative exponent at the block boundary therefore introduces no pole. We take the product of these functions over the real places.

For $B$ upper triangular over $\C$, signed Gram--Schmidt extends $f$ of weight $v$ to $U(p,q)B$ by
\[
 f(hb')=f(h)\prod_a(b'_{aa})^{v_a},
 \quad R(E_{ab})f=0\ (a<b),\qquad R(E_{aa})f=v_a f ,
\]
where $R$ denotes complexified right differentiation. The weight removes the diagonal unitary ambiguity. The derivative conditions characterize holomorphy since they make the differential complex linear on $U(p,q)$ and hence, by right translation, on $U(p,q)B$.

We write $s=j-m/2$, $w=w_{j,\tau}$ and $T=(t_0-1)/2$.
For an original index $a$, starting at zero, the numbers of
positive or negative minors using that source column are
\[
 d_a^+=\varsigma_{a,\tau}+w-T-p+a\quad(a<p),\qquad
 d_a^-=-w-T-\varsigma_{a,\tau}-(a-p+1)\quad(a\ge p).
\]
Indeed these telescope the successive gaps minus one above and below
the inserted string $-w+T,\ldots,-w-T$. The final nonempty column
multiplicity on each side is
$\Delta'=\Delta/2-(t_0+1)/2$. In particular $d_0^+=q_\tau$.
The second kernel and $\bar y$ have respective weights
\begin{equation}\label{d02:d2:weight}
\begin{array}{c|cc}
  & u^\circ_{\tau,a} & u_{\tau,a}\\ \hline
 a<p &s &s+q_\tau-d_a^+\\
 a\ge p &s+l+d_a^- &s+l+d_a^-+q_\tau+N .
\end{array}
\end{equation}
For the second kernel the source character contributes $s$, and the negative columns add $l+d_a^-$. The target character $\mathfrak a_j=\uv^{m-j}$ cancels the vacuum shift in each block, so
\[
 \operatorname{wt} F_i=u-u^\circ,\qquad \nu''\uv^{m/2-j}=\mathfrak b_{j,\vartheta}.
\]
The upper noncompact derivatives require opposite letters in pairs, and compact raising repeats a row or column of a highest minor. Both vanishings persist under definite target translation.

For $\bar y$ we order the roots by decreasing $\lambda=-\varsigma$ in the dual real representation. Writing $\rho_c,\rho_n$ for the compact and noncompact half-sums, we obtain the last column of Expression~\eqref{d02:d2:weight} from
\[
 u=\lambda+\rho_n-\rho_c,\qquad s+q_\tau=w-(r+t_0)/2 .
\]

The entries of $\rho_n$ are $-q/2$ on positives and $p/2$ on negatives. For the trace form the difference of the full and compact Casimirs acts on this line by
\[
 \|\lambda\|^2-\|\rho_c+\rho_n\|^2
  -\|u+\rho_c\|^2+\|\rho_c\|^2
 =-2(u,\rho_n)=\sum_{a+,b-}(u_a-u_b).
\]
On the other hand the difference is
$\sum_{a+,b-}(2E_{ba}E_{ab}+E_{aa}-E_{bb})$.
Since $E_{ab}^*=-E_{ba}$ here, all $E_{ab}$ with $a+,b-$
kill the line. The compact highest-weight equations give the other
upper derivatives, also for $q=0$. By Theorem~\ref{thm:A} we have cuspidality and hence rapid decay for these smooth, compact-finite forms.

For a holomorphic function $f$ of weight $v$ we put
\[
 r_\theta=\operatorname{diag}_a(e^{2\pi i a\theta}),\qquad
 I_v=\int|m_v(h)|^2\,dh ,
\]
with diagonal character $\chi_v$ in the chosen order. For the integral over the group we assume $f\overline{m_v}, |m_v|^2\in L^1$. For the quantitative estimate we take $n\le t_0$, $|v_{\tau,a}|\le5b$ and weights $v,v'$ whose negative-block entries exceed every positive-block entry by at least $300n_*$.

\Needspace{10\baselineskip}
\begin{lemma}[Circle and integral]\label{d02:d2:circle}
We have
\[
 \int_0^1 f(r_\theta h)\chi_v(r_\theta)^{-1}\,d\theta=f(1)m_v(h),\qquad
 \int f(h)\overline{m_v(h)}\,dh=I_v f(1).
\]
Under the stated weight bounds, for large $x$,
\begin{equation}\label{d02:d2:cost}
 0<I_v<\infty,\qquad
 \int |m_{v'}(h)|\, |h|^{6n_*}\,dh\le b^{n_*} I_v .
\end{equation}
\end{lemma}
\begin{proof}
On the dense cell $h=LU$ with $L$ lower unitriangular and $U$ upper triangular put $r(z)=\operatorname{diag}(z^a)$. Then $L(z)=r(z)Lr(z)^{-1}$ has entries $z^{a-b}L_{ab}$ for $a\ge b$, so $L(0)=1$. If the first positive columns span the graph of $Z$, then for $0<|z|\le1$,
\[
 \|r_-(z)Zr_+(z)^{-1}\|
 \le |z|^{p}|z|^{-(p-1)}\|Z\|=|z|\|Z\|<1.
\]
Thus $f(L(z))$ is holomorphic through zero. With the same $z=e^{2\pi i\theta}$ at each embedding, the triangular factor $r(z)U$ gives
\[
 \int_0^1 f(r_\theta h)\chi_v(r_\theta)^{-1}\,d\theta
 =m_v(h)\int_0^1f(L(e^{2\pi i\theta}))\,d\theta=m_v(h)f(1).
\]
Continuity removes the cell restriction. We integrate against $\overline{m_v(h)}$ and use $m_v(r_\theta h)=\chi_v(r_\theta)m_v(h)$ and left invariance to obtain the second equality.

In one factor every proper leading minor has modulus at most $|\det h_{++}|$. For minors in the positive block we use its singular values. For the others we apply Jacobi's identity in the negative block and use $|\det h_{--}|=|\det h_{++}|$. Thus $|m_{v'}(h)|\le|\det h_{++}|^{v'_1-v'_n}$ in mixed signature, and by Cartan decomposition $\|h\|\le2\|h_{++}\|$. In definite signature we have $|m_{v'}|\le1$ and $\|h\|=1$.

We put $\eta=b^{-3}$. On $\|h-1\|\le\eta$ the logarithm of the modulus of each leading minor has absolute value at most $2n\eta$, so $|m_v|\ge1/2$ for large $x$. With $c_0=8n^2+1$ we bound the coefficient on each factor by $(2/\|h\|)^{c_0}$. After multiplication by $\|h\|^{6n_*}$ the bound becomes $2^{6n_*}(2/\|h\|)^{c_0}$ since $c_0+6n_*\le300n_*$.

Applying Lemma~\ref{cr:A3:det-lem:cover} with $S=G$ and $x=z=1$ proves finiteness of $I_v$. To estimate the maximum over the weighted factor we sum over its $f$ possible positions. This bounds the ratio in Inequality~\eqref{d02:d2:cost} by
\[
 f\,2^{6n_*}\bigl(4\cdot16^{c_0}(1+16/\eta)^{2n^2}\bigr)^f
 \le\exp(O(fn^2\log b+n_*+\log f))=b^{o(n_*)}.
\]
\end{proof}

\Needspace{10\baselineskip}
We measure lattice lengths in the Euclidean norm over the chosen CM type and truncate the first minimum $\lambda_1(g)$ at one. Let $F$ be a bounded automorphic form of holomorphic weight $v$ with sign gap at least one and $|v_a|\le A$, $A\ge2$. We assume its level contains the principal subgroup of an imaginary integer $\pi$ with $0<\operatorname{Im}\tau(\pi)\le A'$ for all $\tau$, $A'\ge1$.

\Needspace{6\baselineskip}
\begin{lemma}[Lattice minimum at a peak]\label{d02:d2:minimum}
At every peak $g$ of $F$ we have $\lambda_1(g)\ge(AA')^{-1/2}$.
\end{lemma}
\begin{proof}
A shorter nonzero vector has integral Hermitian norm with every
conjugate smaller than one, hence is isotropic. We write $Y$ for its
adelic frame coordinates and $J$ for the sign matrix.
The transvection $1-\pi YY^*J$ becomes rational on conjugation by $g$
and belongs to the indicated finite level. Consequently the extension
of $F$ at $gX(z)$ with
\[
 X_\tau(z)=1-\tau(\pi)(z-i)Y_\tau Y_\tau^*J,\qquad
 \operatorname{Im}z=t>0
\]
is one-periodic. To check its domain and size put
$\eta_\tau=\operatorname{Im}\tau(\pi)\|Y_\tau\|^2$,
so $A\sum_\tau\eta_\tau<1$. The signed leading Gram determinants are
\[
 1+2\operatorname{Im}\tau(\pi)(t-1)
             \sum_{a\le h}J_{aa}|Y_{\tau,a}|^2 .
\]
They vary monotonically from $1$ to $1+(t-1)\eta_\tau$ on the positive block and back to $1$ on the negative block. They stay positive. The logarithms of the positive triangular diagonals equal half the successive log differences.

For $t\le1$ the weight factor is at most $\exp(2A\eta_\tau)$, since $\eta_\tau<1/2$. For $t\ge1$ the gap bounds it by $(1+(t-1)\eta_\tau)^{-1/2}$. Thus on the punctured disk $e^{2\pi i z}$ the function is bounded by $e^2\sup|F|$ and extends by zero at the origin. Schwarz's lemma at $z=i$ gives $|F(g)|\le e^{2-2\pi}\sup |F|$, a contradiction.
\end{proof}

\subsection{Reproduction at the given finite level}
For a source $A$ of rank $a$ and a definite target $I_B$ of rank $B>2a$, we take the split inclusion indicator at $\varpi^2$, vacua elsewhere and unramified unitary determinant characters. Let $v$ be a nonzero real polynomial vector of holomorphic source weight $w$ with $m_w$ integrable. At each definite class we choose a list spanning the real target translates of $v$. We write $\theta_\alpha$ for the corresponding kernels and let $\psi$ range over rapidly decreasing automorphic forms of source level $\varpi^2$.

\Needspace{7\baselineskip}
\begin{lemma}[Reproduction]\label{d02:d2:reproduce}
For every $x$,
\[
 \left(\psi\longmapsto\int_{U(A)_\infty}\psi(xh)m_w(h)\,dh\right)
 \in\operatorname{span}_\C
 \left\{\psi\longmapsto\int_{[U(A)]}\psi\,\theta_\alpha\right\}_\alpha .
\]
\end{lemma}
\begin{proof}
We write $G=U(A)$, $H=U(I_B)$, $v_f$ for the finite vector and
$V=v_f\otimes v$. Let $L\psi(h)=\int_{[G]}\psi(g)\theta_V(g,h)\,dg$.
If all the listed pairings vanish, then $L\psi=0$ everywhere by
the definite class decomposition and the real span. For
$k(t)=\langle V,\omega(t,1)V\rangle$ the doubled identity gives
\begin{equation}\label{d02:d2:convolution}
 \langle L\psi',L\psi\rangle
     =C\int_{G(\A_F)} k(t)\langle\psi',R(t)\psi\rangle\,dt,
       \qquad C>0,\qquad R(t)\psi(x)=\psi(xt).
\end{equation}

Here are details of the range and the terms in this identity. We use the
doubled polarization with mixed vector
$D_{V',V}(a')=\langle V',\rho(a')V\rangle$ on the rational Hom
space, with $\rho$ the Heisenberg action. Fourier summation in the
dual variable of this midpoint transform gives
\begin{equation}\label{d02:d2:polar}
 \overline{\mathcal T(V')}\mathcal T(V)
      =\sum_{a'\in\operatorname{Hom}_E(A,I_B)} D_{V',V}(a').
\end{equation}
In rational position coordinates we Fourier transform $\overline{V'(u-x/2)}V(u+x/2)$ in $u$. Summation over $\xi$ restricts $u$ to rational points, and
\[
 (u,x)\longleftrightarrow (u-x/2,u+x/2),\qquad
 (a,b)\longmapsto ((a+b)/2,b-a)
\]
counts each pair once. The translated vacuum's square mean fixes the scalar to one.

We apply the unitary Siegel--Weil formula \cite[Theorem~2]{YamanaSW} to the doubled source with $n=a$, $m=B$, quadratic extension $E/F$ and target Witt index $w_H$. Since $B-w_H>a$ and $B>2a$ both sides converge absolutely. On the mixed vector the diagonal target acts by pullback, and its two determinant characters cancel.

A nongraph maximal isotropic subspace of $A\perp A^-$ contains $(z,0)$ or $(0,z)$ with $z\ne0$. At a chosen split place evaluation at zero is invariant under every modulation $\psi_v(\ell(Xz))$. Full column rank persists under either source translation, so $Xz\ne0$. On a finite clopen partition of the compact support we can therefore choose $\ell$ on each piece $U$ with
\[
 \psi_v(\ell(Xz))=c_U\ne1\quad(X\in U),\qquad
 I_U=c_UI_U\quad\Longrightarrow\quad I_U=0,
\]
where $I_U$ denotes its contribution.

For a graph $\gamma\in G(F)$, rational covariance gives $k(g'^{-1}\gamma g)$ at zero. Unfolding on compact truncations gives Equation~\eqref{d02:d2:convolution}. Rapid decay against polynomial growth on the compact target ensures convergence before unfolding. After unfolding the absolute bound $C\|k\|_1\|\psi'\|_2\|\psi\|_2$ permits the $L^2$ limit once we show $k\in L^1$.

At infinity the coefficient is $\|v\|^2m_w(h)$ by Lemma~\ref{d02:d2:circle}, since it has holomorphic right weight $w$ and the same left torus character.
At a chosen place the top block $A$ of $X$ satisfies
\[
 A\equiv Ag\equiv I\bmod\varpi^2\quad\Longrightarrow\quad g\equiv I\bmod\varpi^2 .
\]
Conversely the principal subgroup fixes the vector, so the coefficient is a positive multiple of its indicator.

At each remaining place normalize the integral subgroup to volume one and put $Q_v=|k_v|$. For split elementary divisors $a_i$, the intersection of the matrix boxes with the half-density contributes
\[
 \prod_i Q_v^{-B(\max(a_i,0)-a_i/2)}=Q_v^{-Bd/2},\quad d=\sum_i|a_i|.
\]
Changing one divisor by one gives at most $2(Q_v^a-1)/(Q_v-1)$ choices at each of $d$ steps. At an inert place put $d=\operatorname{length}_{\OO_{E_v}} L/(L\cap L')$. Averaging over $L$ projects onto the vacuum line. By self-duality the lattice characters agree on the intersection and average to zero off it, so the squared modulus is the reciprocal Heisenberg index $Q_v^{-2Bd}$.

At an inert place let $L$ and $L'$ be distinct self-dual lattices. We choose $z\in L'\setminus L$ with $\pi_v z\in L$ for a local uniformizer and put $N_0=\{x\in L:h(x,z)\in\OO_{E_v}\}$. This sublattice has index $Q_v^2$ in $L$ and contains $L\cap L'$. By equality of the indices, $N_0+\OO_{E_v}z$ is integral and self-dual, and the length of its intersection with $L'$ increases by one.

We have at most $(Q_v^{2a}-1)/(Q_v^2-1)$ choices for $N_0$. For each such choice the new lattice corresponds to one of the $Q_v$ isotropic lines other than $L/N_0$ in the hyperbolic residue plane $N_0^*/N_0$, since $N_0^*=L+\OO_{E_v}z$ and $\pi_v z\in N_0$. The respective bounds for the weighted step counts are therefore
\[
 \frac{2}{\sqrt{Q_v}(Q_v-1)},\qquad
 \frac{1}{Q_v^2-1}.
\]
We write $a_v$ for the corresponding bound. Since split residue fields contain the reductions of $\zeta_3,\zeta_4$ and have size at least four, $a_v\le1/3$ in both cases. On integral invariants write each unmarked convolution as $I+R_v$. Then
\[
 \|R_v\|_{1}\le\sum_{d\ge1}a_v^d=\frac{a_v}{1-a_v}\le\tfrac12,\qquad
 \sum_v\frac{a_v}{1-a_v}<\infty .
\]
The Neumann series therefore give a bounded inverse for the product.

We test Equation~\eqref{d02:d2:convolution} against all smooth compactly supported $\psi'$ on the source quotient. Since the finite factors are invertible,
\[
 L\psi=0 \quad\Longrightarrow\quad R(k)\psi=0
 \quad\Longrightarrow\quad R(m_w)\psi=0
\]
pointwise by continuity, where $R$ denotes right convolution. Thus the functional vanishes on the common kernel of the finite list and factors through its joint image.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}\label{d02:d2:carrier}
The carrier $\phi^\circ$ is nonzero.
\end{corollary}
\begin{proof}
For the lift of $1$ from $I_m^-$ to $S$ take $(a,B)=(m,3m)$ in Equation~\eqref{d02:d2:convolution}. Definiteness makes every maximal isotropic subspace of the double a graph. Over the compact source one Schwartz majorant suffices, with integrable theta sum since $w_H\le m$ and $3m-w_H>m$. All finite factors are unmarked and invertible on integral invariants. On the compact real source the vacuum and $\det(Y^-)^{2m}$ have opposite weights, so
\[
 2m-2m=0,\qquad R(\|v\|^2)1=\|v\|^2\vol(U(I_m^-)_{\infty})>0
\]
for Haar convolution on the real group. Hence the lift cannot vanish.
\end{proof}

\subsection{Approximation with the prescribed residues}
We put $\widetilde W=W_j\perp I_j^-\perp I_{3m-j}$. The polynomial $P$ on $(S,\widetilde W)$ in Equation~\eqref{d02:eq:choices} uses at each $\tau$ a product of $2m$-minors in the positive columns, of total multiplicity $q_\tau-\Delta'$, and the $m$-minor in the negative columns to power $q_\tau+N+m$.
Both row sets have the same sign as their columns. These are nonzero generic minors and their product is homogeneous of degree $d_P\le10fmb\le b^{3/2}$. We write $v_P$ for its Fock vector and $c_P(h',h)=\langle v_P,\omega(h',h)v_P\rangle$ for the full real coefficient.
Let $\mathcal V$ denote the span of the trace characters on the integral matrix box modulo $\varpi^2$, and $\lambda_1(g_1),\lambda_1(g_2)$ the truncated minima of the source and target lattices.

\Needspace{7\baselineskip}
\begin{lemma}\label{d02:d2:sparse}
If $\lambda_1(g_1)\lambda_1(g_2)\ge b^{-13}$, some $\Psi\in\mathcal V$ satisfies
\[
 \big|\theta_{\Psi,P}(g_1h',g_2h)-c_P(h',h)\big|
   \le b^{-20n_*}(|h'||h|)^{6n_*}\|v_P\|^2 .
\]
\end{lemma}
\begin{proof}
For the full group $\mathcal D$ of additive characters of the box
quotient set
\[
 \Psi=|\mathcal D|^{-1}
        \sum_{\chi\in\mathcal D}
            \overline{\theta_{\chi,P}(g_1,g_2)}\,\chi .
\]
In Equation~\eqref{d02:d2:polar} the chosen split box meets its translate only for integral $x$. With $L$ the box lattice, modulation and character averages then give
\[
 \frac1{\vol L}\int_L\psi(\langle X,\xi\rangle)\,dX=\one_{L^\vee}(\xi),
 \qquad
 \frac1{|\widehat{L/\varpi^2L}|}\sum_{\chi\in\widehat{L/\varpi^2L}}\chi(\pm x)
 =\one_{\varpi^2L}(x).
\]

The remaining midpoint phase has modulus one. At unmarked places the vacuum lattice is self-dual, so the displacement must belong to it. The term of displacement zero equals $c_P(h',h)$.

Let $L$ have rank $a$ and truncated first minimum $\lambda$ in a frame with finite Hermitian self-duality. By the quadratic and cyclotomic different formulas, the trace pairing for the Euclidean dual of $L'=2L/(dq_1)$ takes values, up to the isometric signature matrix, in
\[
 dq_1\mathfrak d_{E/\Q}^{-1}\subseteq\OO_E,\qquad
 \lambda_1((L')^\vee)\ge\lambda .
\]
In dimension $s$ Minkowski's cube bound on the dual and then on the lattice gives a shortest primitive vector of length at most $2s/\lambda$. Projecting perpendicular to it can only increase the dual minimum. Induction and rounding along the vector thus bound the covering radius by
\[
 R_s\le R_{s-1}+s/\lambda\le s^2/\lambda .
\]
The vectors of length at most $3R_s$ span, since a perpendicular vector of length $2R_s$ would lie within $R_s$ of one of them. Rescaling with $s=2fa$ gives an $E$-basis in $L$ of lengths at most $6dq_1(fa)^2/\lambda$.

Since $q_1\alpha_{\rm CM}$ is integral, each surviving displacement in the Hom frame is $\varpi^2/q_1$ times an integral map. A nonzero map has nonzero image on some basis vector. Applying the product bound for the minima to differences, with real scale depending only on $d$, gives separation from one another and from zero of at least
\[
 M b^{-13}/x^{O(1)}\ge b^{20-13}/x^{O(1)}\ge b^6,
 \qquad M=|\tau(\varpi^2)|.
\]

We estimate decay in the given polarization by commuting the infinitesimal operators. In dimension $D_0=f\dim S\dim\widetilde W$ we write $D(w)=a^*(w)-a(w)$ in normalized coherent coordinates. For $z\ne0$ we choose a unit $w$ satisfying $[D(w),\rho(z)]=\pm2i\|z\|\rho(z)$ by taking the imaginary direction of $z$.

If $A$ denotes the real symplectic action of $(h',h)$, then in the corresponding real coordinates
\[
 D(w)\omega(A)=\omega(A)D(A^{-1}w).
\]
On degrees at most $s$ we have $\|D(w)\|\le2\sqrt{s+1}\|w\|$ as an operator into the next degree cutoff. Commuting $2t$ times, expanding by the binomial formula and using skew-adjointness on the first vector, we obtain
\[
 |\langle v_P,\rho(z)\omega(A)v_P\rangle|
 \le\left(\frac{4(d_P+2t)(|h'||h|)^2}{\|z\|^2}\right)^t
       \|v_P\|^2
\]
since $\|A^{-1}\|\le |h'||h|$. The unitary determinant scalars
do not affect this inequality. For $t=2n_*>D_0$ the annuli with
radii $2^k b^6,2^{k+1}b^6$ contain at most
$(5\cdot2^k)^{2D_0}$ points by disjoint-ball packing. Thus the
sum away from zero costs at most
\[
 2\left(\frac{100(d_P+4n_*)}{b^{12}}\right)^{2n_*}
        (|h'||h|)^{4n_*}\|v_P\|^2 ,
\]
which implies the assertion for large $x$.
\end{proof}

\subsection{A single nonzero real model}
We choose a peak $g_1$ of $\phi^\circ$ by Corollary~\ref{d02:d2:carrier}
and Lemma~\ref{d02:lem:carrier}. We define block-constant weights on $S$
by
\[
 u_1=(-\Delta';6m+1),\quad
 u_2=(\Delta';q_\tau+r+2m),\quad
 u_3=(0;q_\tau+N+2m).
\]
For the full real pair on $(S,\widetilde W)$ the target character
has exponent $m$ and the inverse-source character has exponent
$m-q_\tau$. Thus
\begin{equation}\label{d02:d2:real}
 c_P(h',1)=\|v_P\|^2 m_{u_2}(h')\overline{m_{u_3}(h')},
 \qquad (0;3m)+u_1+u_2=u_3 .
\end{equation}
Each positive minor uses all positive source columns, and the negative determinant uses all negative columns. Thus every upper noncompact derivative differentiates an absent letter. After conjugating the negative rows we distribute $\det(h')^{q_\tau-m}$ between the two coefficients, obtaining
\[
 \begin{aligned}
 (-(q_\tau-\Delta');r+2m)+q_\tau(1;1)&=u_2,\\
 (-m;q_\tau+N+m)+m(1;1)&=u_3 .
 \end{aligned}
\]
Lemma~\ref{d02:d2:circle} identifies the normalized coefficients by their left torus characters, proving Equation~\eqref{d02:d2:real}.

We define for $h\in U(W_j)_\infty$
\[
 F_0(h)=\int_{U(S)_\infty}
       \phi^\circ(g_1 h')c_P(h',h\oplus1)m_{u_1}(h')\,dh' .
\]
Here $u_1,u_3$ have gap at least $300n_*$, and $|u_3|\le5b$
entrywise, since $\Delta'\gg r^8$ and $ft_0^3=o(r^8)$.
Unitarity and Inequality~\eqref{d02:d2:cost} bound $F_0$ uniformly.
The product of the carrier and $m_{u_1}m_{u_2}$ has weight $u_3$.
Its pairing with $\overline{m_{u_3}}$ converges absolutely by
Equation~\eqref{d02:d2:real}. Thus Lemma~\ref{d02:d2:circle} gives
\begin{equation}\label{d02:d2:F0}
         F_0(1)=I_{u_3}\phi^\circ(g_1)\|v_P\|^2\ne0 .
\end{equation}

\Needspace{9\baselineskip}
\begin{proposition}\label{d02:d2:model}
At every peak $g$ of $\bar y$ for $0\ne y\in G_j$, some linear
combination $K_g(h)=\sum_i b_i(g)F_i(gh)$ of the choices in
Equation~\eqref{d02:eq:choices} satisfies
\begin{equation}\label{d02:d2:peakapprox}
 |K_g(h)-F_0(h)|\le2b^{-19n_*}|F_0(1)|\,|h|^{6n_*}.
\end{equation}
\end{proposition}
\begin{proof}
The weights in Expression~\eqref{d02:d2:weight} have the gaps of Lemma~\ref{d02:d2:circle}, by $d^-_a\ge\Delta'$ when $q>0$. Also $|u_{\tau,a}|\le5b$ by the parameter formula of A. We apply Lemma~\ref{d02:d2:minimum} with $A=5b$, and respectively $\pi=M\sqrt{-d}$, $A'=b^{23}$ for $\bar y$, and $\pi=\sqrt{-d}$, $A'=\sqrt b$ for the carrier. These are valid since $M\le b^{22}$ and $d$ is fixed.

The padding lattices at the identity have minimum at least one. Thus at $g_1$ and $g_2=g\oplus1$ the truncated minima satisfy
\[
 \lambda(g_1)\lambda(g_2)\ge b^{-51/4}/5\ge b^{-13}.
\]
By Lemma~\ref{d02:d2:sparse} we may replace $c_P(h',h\oplus1)$ in $F_0$ by $\theta_{\Psi,P}(g_1h',g_2(h\oplus1))$. For fixed $h$ the product of the carrier with this theta kernel decreases rapidly in $S$ and has level $\varpi^2$. We apply Lemma~\ref{d02:d2:reproduce} to $(S,W^\flat)$, since $6m+1>2(3m)$, using the inclusion datum and the positive $2m$-minor to power $\Delta'$. Its weight is $u_1$.
At a fixed flat class write each translated row in the short basis. Multilinearity then expresses every translated determinant in the chosen list with coefficients depending only on $g_1$ and the list, hence independent of $h$.

On $\widetilde W$ and $W^\flat$ the character pairs in target and inverse-source order are $(\uv^m,b_j)$ and $(\uv^m,1)$. Their tensor product has target character $\uv^m$ and inverse-source character $b_j$ as in Equation~\eqref{d02:eq:choices}. By finite Fourier inversion the product test belongs to the span of the trace characters of the box modulo $\varpi^2$. We thus obtain $K_g(h)$ with the same tests and new coefficients.

Since $\sup|\phi^\circ|\le2|\phi^\circ(g_1)|$, the error is at most
\[
 2|\phi^\circ(g_1)|\, b^{-20n_*}\|v_P\|^2 |h|^{6n_*}
          \int |h'|^{6n_*}|m_{u_1}(h')|\,dh' .
\]
We use Inequality~\eqref{d02:d2:cost} with $v=u_3$, $v'=u_1$ and
Equation~\eqref{d02:d2:F0} to conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d02:d2:detect}]
For the second factor we apply Lemma~\ref{d02:d2:reproduce} to $(W_j,I_l)$ with $l>2r$, the inclusion columns modulo $\varpi^2$ and the negative-letter highest polynomial of weight $u^\circ$. Pairing with the Riesz vector at a single free class tests every definite translate. Since $yF_i$ decreases rapidly, the assumed vanishing gives
\[
       \int_{U(W_j)_\infty} y(gh)K_g(h)m_{u^\circ}(h)\,dh=0
\]
for every choice of the combination at $g$.

Suppose $y\ne0$ and put $F=\bar y$. If $z$ is a peak, then $zr_\theta$ is a peak for every $\theta$. We fix $K=K_z$ and put $\delta=2b^{-19n_*}|F_0(1)|$. In the vanishing integral we replace $K_{zr_\theta}$ by $K$ and multiply by $\chi_u(r_\theta)$. By Inequalities~\eqref{d02:d2:cost} and~\eqref{d02:d2:peakapprox} the absolute value is at most $4\delta|F(z)| b^{n_*}I_u$.

Only pointwise existence of the approximants enters the bound. With $K$ fixed, the same domination implies continuity in $\theta$. We average in $\theta$ and apply Lemma~\ref{d02:d2:circle} first to $F(z\,\cdot)$ and then to $Km_{u^\circ}$ of weight $u$. The average equals $\overline{F(z)}I_u K(1)$, so
\[
    |F_0(1)|\le (4b^{n_*}+1)\,2b^{-19n_*}|F_0(1)| .
\]
The factor is strictly below one, contradicting Equation~\eqref{d02:d2:F0}.
Testing Equation~\eqref{d02:eq:common} on one tuple copy at a time and cancelling its nonzero coefficient proves injectivity. Since the source is nonzero, the scalar in that equation cannot vanish.
\end{proof}
\section{Vanishing against the false lifts}\label{d02:sec:d3}
We factor the integrand of Equation~\eqref{d02:eq:raw} in the mixed model of Section~\ref{sec:exchange}. At each step of the tower we keep the polarization and the source characters of Sections~\ref{sec:good}--\ref{sec:proofA}. Orthogonality will follow from the zero slice and the split Hecke recurrence alone.

\subsection{The descent and its level}
We write $W=W_j$, $t=t_0=5r$, $n=r+t$ and, locally, $V=I_n$. Put
\[
 N=r+9m+1,\qquad l=n-N,\qquad V=I_N\perp I_l.
\]
Here $I_d$ denotes the standard positive definite space of rank $d$.
The pair of determinant characters, in target and inverse-source order, is
\[
 (\mathfrak a,\mathfrak b)=(\mathfrak a_j,\mathfrak b_{j,\vartheta})=(\upsilon_1^{m-j},\mu_j^0\vartheta\upsilon_1^{n/2}).
\]
For a norm-one character $d$ put
$\widetilde d_u(z)=d(z/\bar z)\upsilon(z)^{-u}$.
We write $\Sigma$ for the chosen and exact moving split pairs.
At these places the finite test on $X=\binom{A}{B}$, with $A\in M_r$, is the integral indicator times
\[
 {\bf1}_{X\equiv(I_r;0)}\quad\text{at chosen places},\qquad
 \chi(\det\bar A)\quad\text{at moving places},
\]
where a bar on a local matrix here denotes reduction, and $\chi$ is
the unit restriction of $\mathfrak b$, extended by zero. We use the original
vacuum elsewhere. The level fixes the first $r$ columns modulo the
chosen primes and has top rows $(s,0)$ modulo the moving primes,
with character $\chi(\det s)^{-1}$ there.

At an unmarked split factor $w$ with residue cardinality $q$, set
\[
 H_{u,w}(Z)=\sum_{i=0}^u(-Z)^iq^{i(i-1)/2}T_{u,w,i},
 \qquad
 X_w=\big(q^{t-1+r/2}\widetilde{\mathfrak a}_r(\varpi_w)\big)^{-1}.
\]
The operators sum the right translations attached to the cosets
modulo the maximal compact subgroup in the double coset of
$\operatorname{diag}(\varpi_w I_i,I_{u-i})$.
Let $e$ denote the full good projector transported by the residue
action. For $u_\vartheta=u_{j,\vartheta}$ put
\[
 \mathrm{FL}_w=\operatorname{ran}e\cap
 \ker H_{n,w}(X_w)\cap u_\vartheta(G_j)^\perp .
\]
We take $v\in\mathrm{FL}_w$ and let $Y$ be the conjugate of a scalar
coefficient of $v$. With $[U]=U(F)\backslash U(\mathbb A_F)$ define
\[
 D_\Phi(g)=\int_{[U(V)]}\theta_\Phi(g,h)Y(h)\,dh.
\]
The target quotient is compact. The assertion needed at the bottom
of the tower is $D_\Phi=0$ for all real and $\Sigma$-data.

\paragraph{Bound for a zero slice.}
For an isotropic line $Ek\subset W_p=W\perp\mathbb H^p$ the translations by $L_z=z\langle k,\cdot\rangle$ commute. Fourier transformation in the paired variable turns each translation into modulation. With probability measure on $[V]=V(E)\backslash V(\mathbb A_E)$ and the same rational frame phase on both sides,
\[
 \int_{[V]}\psi(\langle z,Xk\rangle)\,dz=\one_{Xk=0},
 \qquad \int_{[V]}\mathcal T(\rho(L_z)\Psi)\,dz=\theta_k^0(\Psi).
\]
Uniform Schwartz bounds on compact representatives justify termwise integration.

Suppose the pairing of $\theta_k^0$ with $Y$ vanishes at every source point. For an anisotropic source compactness bounds $D_\Phi$. Otherwise adelic reduction gives a representative $a_0z_0$ with $z_0$ in a fixed compact set and $a_0$ in the real split torus of a Witt basis. For large $H=\max(1,\|a_0\|,\|a_0^{-1}\|)$ one isotropic basis vector contracts by $H^{-1}$ under $a_0^{-1}$. Taking it to $k$ by one of finitely many rational isometries gives $g$ with $g_f$ in a compact set and $\|g_\infty^{-1}k\|\ll H^{-1}$.

For compact target representatives the theta functional on $\omega(g,h)(P\otimes\phi_f)$ is bounded by $C H^A p_A(P)$ for a fixed finite test and a Schwartz seminorm. Indeed there are only finitely many finite translates, and commuting a real Heisenberg derivative through the oscillator costs $O(H)$ by covariance. Finitely many such derivatives in $L^2$ suffice for the weighted Sobolev bound on the lattice sum.

Since the $L_z$ commute, for any integer $d\ge1$ we have
\[
 (\mathcal T-\theta^0_k)(\Psi)
 =\int \mathcal T\left(\prod_{\nu=1}^d
              (1-\rho(L_{z_\nu}))\Psi\right)\,d\mathbf z .
\]
Each nonempty term of the expansion has the same zero slice after averaging. By additive approximation we choose representatives with bounded real part and finite part in a fixed sufficiently small lattice. After commuting the translations through $\omega(g,h)$ we obtain the arguments $(h^{-1}z_\nu)\langle g^{-1}k,\cdot\rangle$. Their finite components fix $\phi_f$.
Integrating the infinitesimal action along each real segment costs one seminorm and a factor $O(H^{-1})$. Consequently
\[
 |(\mathcal T-\theta_k^0)(\omega(g,h)(P\otimes\phi_f))|
 \le C_d H^A(H^{-1})^d p_{A+d}(P),
\]
which gives rapid decrease since $d$ is arbitrary.

At $p=0$ the zero slice of the block test vanishes identically. At a chosen split place the matrices in its support remain injective under all invertible changes of frame. The averaging subgroup at the conjugate place acts by modulation paired with $Xk$, so the average vanishes off $Xk=0$. The same reasoning applies to the real derivatives.

\paragraph{Bottom vanishing for the fitted test.}
We use first the highest scalar coefficient of $v$ and the prescribed joint
harmonic $\Phi_0$. Then $\overline{D_{\Phi_0}}$ belongs to the full
principal-level source space. For clarity, the finite level follows by
right substitution in the block test, since $\chi(\det s)$ cancels
the inverse-source character at a moving place. For the real type write
$P=k+j-1$, $Q=m-j$, $T=(t-1)/2$, $w'=w_{j,\tau}$. In zero-based
order the degrees of the positive and negative letters are
\[
 d_i^+=\varsigma_i+w'-T-P+i\quad(i<P),\qquad
 d_i^-=-w'-T-\varsigma_i-(i-P+1)\quad(i\ge P).
\]
As in Section~\ref{sec:good}, $d_i^\pm$ count leading positive and trailing negative minors by height. Their row sets are disjoint, so mixed annihilation vanishes. Conjugating the compact highest vector gives the raising equations for the negative-first Borel with unchanged order within each block. With full and compact half-sums $\rho,\rho_K$, respectively, we find
\[
 \Lambda_i=
 \begin{cases}
 -(w'-n/2-d_i^+)&\text{positive},\\
 -(w'+n/2+d_i^-)&\text{negative},
 \end{cases}
 \qquad \Lambda+(2\rho_K-\rho)=\varsigma .
\]

The gap $\Delta$ across nonempty blocks puts this parameter in the holomorphic discrete-series range. By rapid decay the vector and its derivatives belong to $L^2$. To identify the unitary module whenever the line is nonzero, we commute raising operators to the right. Adjointness and the raising equations then determine every Gram entry of lowering words from the highest norm. The same proof covers the compact case.

Simultaneous substitution in the inclusion cell gives the
intertwining action at a chosen residue component,
\[
 \mathcal R_{\rm good}(s)=
 \chi(\det s)\mathcal R(\operatorname{diag}(s,I)).
\]
Thus
$e$ is self-adjoint and equivariance gives
$\langle u_\vartheta f,v\rangle
=\langle u_\vartheta(ef),v\rangle=0$
for every principal-level source form $f$ of this type.
The transpose formula identifies this pairing, up to a nonzero fixed
normalization, with $\langle f,\overline{D_{\Phi_0}}\rangle$.
The bound just proved justifies interchanging the integrals.
Taking $f=\overline{D_{\Phi_0}}$ proves the vanishing.

\paragraph{Generation at infinity.}
At one real place let $X_i,Z_j$ be the positive and negative columns. The compact target has zero vacuum shift. Up to signs the noncompact source operators are multiplication by $M_{ij}$ and its Fischer adjoint $\partial_{ij}$, so in each bidegree
\[
 M_{ij}=\sum_b X_{bi}Z_{bj},\quad
 \partial_{ij}=\sum_b\partial_{X_{bi}}\partial_{Z_{bj}},\qquad
 \mathcal P=\bigcap_{i,j}\ker\partial_{ij}\ \mathbin{\oplus^\perp}\
                 \sum_{i,j}M_{ij}\mathcal P_{\rm prev},
\]
where $\mathcal P_{\rm prev}$ has both degrees one lower and is zero if either becomes negative. Cauchy decomposition gives target factors $S_\lambda\C^n\otimes S_\mu(\C^n)^*$ with irreducible $U(P)\times U(Q)$ multiplicity spaces. On each factor the diagonal Casimir equals
\[
 c(\lambda)+c(\mu^\vee)-2\sum M_{ij}\partial_{ij},
 \quad c(\nu)=\sum_b\nu_b(\nu_b+n+1-2b),
 \quad \mu^\vee=(-\mu_n,\ldots,-\mu_1).
\]
Indeed we expand $\sum_{b,c}E_{bc}E_{cb}$ with $E_{bc}=\sum_i X_{bi}\partial_{X_{ci}}-\sum_j Z_{cj}\partial_{Z_{bj}}$. Since $P+Q<n$, $\lambda$ and $\mu^\vee$ have disjoint supports. For $\Lambda=\lambda+\mu^\vee$ and any strictly lower dominant weight $\nu$,
\[
 c(\lambda)+c(\mu^\vee)-c(\nu)
 =c(\Lambda)-c(\nu)=\langle\Lambda-\nu,\Lambda+\nu+2\rho\rangle>0.
\]
The harmonic part is therefore the unique top component, and $\Lambda$ determines both partitions.

By Schur orthogonality, compact target integration against $Y$ selects the matching highest line in each copy. On the harmonic part the compact column translates of the fitted minor span all copies. We obtain the rest by induction on degree, using the $M_{ij}$ as source derivatives.

Since the pairing vanishes at every source point, all these derivatives vanish as well. Taking tensor products over the infinite places and compact translates, we reach every target coefficient vector. Hermite density and continuity on the compact target quotient extend the vanishing to all real Schwartz vectors with the same finite block test.

\paragraph{Extension at the selected places.}
At a chosen prime the weighted sum
\[
 \sum_{u:\ 1+\lambda u\ne0}
 \chi(1+\lambda u)^{-1}\mathcal R_{\rm good}(I+u\lambda)
\]
annihilates $v$ for every nonzero residue row $\lambda$. On the pointwise stabilizer of $\ker\lambda$ we first average over the unipotent radical and then project to $\chi$ on the last $\GL_1$. Finite parabolic reciprocity would put $\chi$ in the cuspidal support. Since $\vartheta$ is unramified here, $\chi^{q_2}=1$, contrary to the allowed Green labels.

For a local center $\binom AB$ with $A$ singular we take a primitive left null row $u$ and $u'=0$. Otherwise, if row $i$ of $BA^{-1}$ has minimum valuation $-h<0$, we put
\[
 u'=\varpi^he_i^{\mathsf T},\qquad u=-u'BA^{-1},\qquad
 uA+u'B=-u'BA^{-1}A+u'B=0 .
\]
At a chosen place we include $h=0$ for integral $BA^{-1}$ of nonzero reduction. Thus $u$ is primitive and $\bar u'=0$ at moving places.

Each shear $I+\binom z0(u,u')$ with $1+\bar u\bar z\ne0$ fixes every scalar lattice ball about the center. Changing target variables on the ball gives the preceding zero average at a chosen place and, since the target character is unramified, the factor
\[
 |k_w|^{r-1}\sum_{\delta\in k_w^\times}\chi(\delta)^{-1}=0
\]
at a moving place.

At every remaining center we may translate the source by $A^{-1}$ at the cost of a nonzero scalar. Completion of the columns gives
\[
 \binom AB A^{-1}=\binom I{BA^{-1}}\in J\binom I0 .
\]
The stabilizer has trivial level character. Thus the projection $f\mapsto\int_J\overline{\eta(k)}f(k^{-1}X)\,dk$ preserves the pairing and restricts on this orbit to a multiple of the block test. The pairing vanishes on small balls, hence on the compact support by finite clopen refinement at each place.

\subsection{The signed Hecke recurrence on the hyperbolic tower}
We cancel the inverse-source character by multiplying the bottom descent by $\mathfrak b(\det g)$. On $W_p$ we take $(\mathfrak a_p,1)=(\mathfrak a\upsilon_1^p,1)$. In the mixed model the constant term requires $x^*x=0$, so definiteness leaves only $x=0$, where the radical acts trivially. For $g=n_Dm_D(u,g_0)k_0$ the Levi substitution and character are
\[
 x\longmapsto h^{-1}xu,\qquad
 \widetilde 1_n(\det u)^{-1}|\det u|_{\mathbb A_E}^{n/2},\qquad
 \widetilde{(\mathfrak a_p)}_{r+2p}=\widetilde{\mathfrak a}_r .
\]
We thus obtain the lower theta series at $(g_0,h)$ on the zero slice of $\omega(k_0,1)\Phi$ with this Levi factor.

Off $\Sigma$ the integral Iwasawa compact groups fix the vacuum. After partial Fourier transform and evaluation at zero, the self-dually scaled lattice gives the lower vacuum up to a fixed scalar. At a split place we apply this to the two dual lattices separately, also above two. The integral of the zero slice therefore vanishes by the preceding argument, and the difference estimate bounds the new descent $F$.

We set $s=r+2p$, $h=n-s$, $X=\overline{X_w}$ and
\[
 \alpha=q^{s/2}\widetilde{(\mathfrak a_p)}_s(\varpi_{\bar w}),
 \qquad \beta=q^{n/2}\widetilde 1_n(\varpi_{\bar w}).
\]
We claim
\begin{equation}\label{d02:eq:d3-transfer}
 \prod_{i=0}^{h-1}(1-q^i\alpha X)\,
 H_{s,w}(q^h\alpha\beta^{-1}X)F=0 .
\end{equation}
To fix coset directions, for an $i$-plane $U$ choose $P_U$ integral
invertible whose first $i$ columns reduce to a basis of $U$, and use
\[
 D_U=P_U^{-\mathsf T}
       \operatorname{diag}(\varpi I_i,I)P_U^{-1}.
\]
Its reduction has kernel $U$ and image $U^\perp$ for the standard
coordinate dot product. The images parametrize the required lattices
without repetitions. In the $\bar w$ polarization, moving the
target translation at $w$ through the integral replaces it with
$D_U^{\mathsf T}$ at $\bar w$, by inversion and the unitary relation.
The source right translation at $w$ acts through $D_U^{-1}$ there.
The two vacuum functions on $Z\in M_{n,s}$ are respectively
\[
 \alpha^i{\bf1}_{Z^{\mathsf T}D_U^{-1}\ {\rm integral}},
 \qquad
 \beta^i{\bf1}_{ZD_U^{-1}\ {\rm integral}} .
\]
Here the target and source use their own matrix sizes. Both indicators
force integrality of $Z$. If $\bar Z$ has rank $d$, the multiplicities
count $i$-planes in spaces of dimensions $n-d$ and $s-d$.
The finite $q$-binomial theorem now gives the pointwise identity
\[
 \prod_{i=0}^{n-d-1}(1-q^i z)=
 \prod_{i=0}^{h-1}(1-q^i z)
 \prod_{i=0}^{s-d-1}(1-q^{h+i}z),\qquad z=\alpha X.
\]
Integrate using $H_{n,w}(X)Y=0$ to obtain Equation~\eqref{d02:eq:d3-transfer}.
At a split prime $\widetilde{\mathfrak a}_r(\varpi_{\bar w})$
is the complex conjugate of $\widetilde{\mathfrak a}_r(\varpi_w)$,
since the product of the two character values is one.
Thus $\alpha X=q^{1-t+p}$. At $p=0$ the last scalar factor
vanishes. This checks the lift root on the kernel itself.

For $1\le p\le N$,
\[
 q^h|\alpha X|=q^{1-p},\qquad
 q^{s+1}|q^h\alpha\beta^{-1}X|=q^{(2r+2p+4-n)/2}\le1,
\]
since $2r+2N+3<n$ follows from $2r>18m+5$. All scalar factors
are nonzero. For a bounded spherical function $F$ killed by
$H_{s,w}(z)$ with $q^{s+1}|z|\le1$, isolate the identity term. The
sum of the norms of the other terms as operators on bounded functions is
at most
\[
 \prod_{i=0}^{s-1}(1+q^i|z|)-1
 \le \exp\Big(\sum_{i\ge2}q^{-i}\Big)-1\le e^{1/2}-1<1.
\]
It follows that $F=0$. Induction gives vanishing through $p=N$,
with all the permitted test vectors at each step.

\subsection{The full-rank slice and the adjoint}
We allow any target translation $\gamma$ supported at $\Sigma$. On $(W,I_l)$ we take a kernel $\theta_2$ with characters $(\mathfrak a,b)$ and the prescribed off-level vacua. Here $b$ ranges over source characters unramified off $\Sigma$.

\Needspace{7\baselineskip}
\begin{lemma}[Block period]\label{d02:lem:d3-block}
For every $h_1\in U(I_N)(\mathbb A_F)$,
\[
 \int_{[U(I_l)]}Y(\operatorname{diag}(h_1,h_2)\gamma)
              \theta_2(g,h_2)\,dh_2=0.
\]
\end{lemma}
\begin{proof}
We fix $g,h_1$ and choose a kernel $\theta_1$ on $(W,I_N)$ with characters $(\mathfrak a,b^{-1})$ and $\theta_1(g,h_1)\ne0$. To see existence, start with a nonzero moved vacuum.
If all real Heisenberg translates had zero theta evaluation, rational invariance and additive approximation would give zero for all adelic translates, since the central factors are nonzero. Fourier inversion in the momentum variable of the Schr\"odinger lattice sum then kills the vector at every translated position. Pulling a successful real translation back through the pair action leaves all finite vacuum conditions intact.

On $V$ put
\[
 Y_1(h)=Y(h\gamma)\theta_{\Phi_1\otimes\Phi_2}(g,h).
\]
The source characters cancel on the diagonal copy of $U(W)$.
Tensoring with any kernel for $(\mathbb H^N,V)$ of characters
$(\upsilon_1^N,1)$ therefore gives the top tower kernel on the
direct sum. Changing target variables absorbs $\gamma$ into allowed
finite tests. The tower result kills every such period of $Y_1$.

We use the Siegel mixed model for $\mathbb H^N$. Its residual rank is
zero. At the Levi point with matrix $\alpha_0 h_1$, where $\alpha_0$
is the fixed finite self-dual scale, absorb this scale in the test
and divide by the nonzero Levi factor. We take the central coefficient
indexed by $I_N$ using the same sign and skew scalar as the oscillator.
The characters of the summands select exactly $\xi^*\xi=I_N$, hence
\[
 0=\int_{[U(V)]}Y_1(h)
     \sum_{\xi^*\xi=I_N}\phi(h^{-1}\xi h_1)\,dh .
\]
Here $\phi$ ranges over Schwartz tests at infinity and $\Sigma$ with the integral indicator elsewhere. Self-dual partial Fourier transformation applies as for the zero slice, since the theta sum converges absolutely and uniformly on compact representatives. By Witt extension the frames form the rational orbit of $\xi_0$ with pointwise stabilizer $L=U(I_l)$. Unfolding with $h=\operatorname{diag}(h_1,I_l)z$ and commuting the two blocks gives
\[
 0=\int_{L(\mathbb A_F)\backslash U(V)(\mathbb A_F)}
 \phi(z^{-1}\xi_0)
 \left(\int_{[L]}Y_1(\operatorname{diag}(h_1,h_2)z)\,dh_2\right)d\dot z .
\]
Off $\Sigma$ the integral frames form one orbit. At split places, including those above two, the dual frame is a left inverse and we complete the basis in its kernel. At unramified inert places we split off the unimodular frame and diagonalize its complement by surjectivity of the unit norm.

The inner integral is right invariant under these compact groups. We extend tests from the orbit by clopen refinement at the selected places and by a tubular neighborhood at infinity. Their products detect any continuous nonzero value at $z=1$. There the kernel factors up to a nonzero phase, so we divide by the nonzero $\theta_1(g,h_1)$ to obtain the assertion.
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}[False-lift orthogonality]\label{d02:thm:d3}
For every selected twist, including the reference, every $w$ above
and every $v\in\mathrm{FL}_w$,
\[
 P_i((g_\vartheta^*v)_i)=0\quad\text{for all }i,\qquad
 g_\vartheta g_\vartheta^*u_\vartheta(G_j)\perp
                 \sum_w\mathrm{FL}_w .
\]
\end{theorem}
\begin{proof}
We write $B(g,h_2)$ for the negative-letter kernel $\overline{K^\circ(g,h_2)}$ in contragredient coordinates. At the free second level this is the Riesz vector in
\[
 P_i(z)(g)=\sum_c\langle z_{i,c},B(g,h_c)\rangle.
\]
Its components use the signed oscillator on $(W,I_l)$ with $b=\upsilon_1^{m/2-j}$ and the second inclusion test at depth two.

The character $\mathfrak a$ cancels the target vacuum shift. The negative letters transform by the inverse transpose, as in the second factor of the mixed Cartan map $C_1$. For a fixed first value $y$ we apply the block period lemma to these components and the conjugate coefficients of $v$. After conjugation, compact covariance under the second real block removes that integration and leaves the integrand $\langle C_1(y,B),v\rangle$.

At the chosen places the selected component of $\gamma_i$ and
$\varpi\gamma_i^{-1}$ are integral. Thus for $k\equiv I\bmod\varpi^2$,
\[
 \gamma_i^{-1}\operatorname{diag}(I,k)\gamma_i
 =I+\gamma_i^{-1}\operatorname{diag}(0,k-I)\gamma_i
 \equiv I\bmod\varpi .
\]
The dual component follows by unitarity. At moving places $\gamma_i=1$
and the second block has trivial level character. Hence the integral
becomes, after division by the common positive level volume,
\[
 \sum_c\langle C_1(y,B(g,h_c)),
 v(\operatorname{diag}(h_1,h_c)\gamma_i)\rangle=0 .
\]
The principal level is free since a finite stabilizer lies in
a principal kernel at an odd completely split prime, which has no
nontrivial torsion. The point-form pairing retains the target
stabilizer sum and cancels its reciprocal class weight.
Let $B_i(g)$ be the tuple of second kernel values supported in copy $i$.
Summing the preceding equality over first classes with the prescribed
weights, first values and gluing multiplier gives
\[
 \overline{P_i((g_\vartheta^*v)_i)(g)}
   =\langle B_i(g),g_\vartheta^*v\rangle
   =\langle g_\vartheta B_i(g),v\rangle=0 .
\]
We use $\zeta=g_\vartheta^*v$ in Equation~\eqref{d02:eq:raw}. Every term vanishes
even before the first-factor exchange. The left side equals
$\langle v,g_\vartheta g_\vartheta^*u_\vartheta y\rangle$.
\end{proof}

\subsection{The class projection for a line}\label{rd:class}
For $p=(\nu,z)$ with $n=2z>45$ put $T=\U(1)$ and $b_0=\nu\vartheta\upsilon_1^z$. We take the reciprocal-mass lattice on the column invariants with inverse moving row character, also in finer principal coordinates. For $K_T$ principal at the chosen places and maximal elsewhere, put
\[
 \mathcal C=T(F)\backslash T(\mathbb A_{F,f})/K_T,\qquad
 h_1=|\mathcal C|,\qquad (Z(u)v)(h)=b_{0,f}(u)v(huI_n).
\]
For $a\in T(F)$ the finite and real factors cancel,
\[
 b_{0,f}(a)\prod_\tau\overline{\tau(a)}^{l_\tau}
 =\prod_\tau|\tau(a)|^{2l_\tau}=1.
\]
On $K_T$ the moving row character cancels $b_{0,f}$ and both factors are trivial elsewhere. Hence $Z$ descends to $\mathcal C$ and is unitary by invariance of the class masses. Its orthogonal projector and norm sum are
\begin{equation}\label{rd:norm}
 P=\frac1{h_1}\sum_{u\in\mathcal C}Z(u),\qquad
 \mathcal N_{\mathcal C}=h_1P=\sum_{u\in\mathcal C} Z(u).
\end{equation}

Let $k_g$ be the derivative kernel at the source class $g$ before multiplication by the common scalar, so $\phi$ spans the line of $\sum_g k_g$. The simultaneous scalar pair fixes the Hom variable. Thus $k_{gu}(hu)=b_{0,f}(u)^{-1} k_g(h)$ and
\[
 Z(u)k_g=k_{gu^{-1}},\qquad Pk_g=h_1^{-1}\sum_{a\in\mathcal C}k_a,\qquad P\phi=\phi.
\]
Residue units alone average over a subgroup and leave the unramified class quotient. The full sum puts every $Pk_g$ on the line of $\phi$, whence
\begin{equation}\label{rd:descent}
 v\perp\phi\quad\Longrightarrow\quad
 \langle Pv,k_g\rangle=\langle v,Pk_g\rangle=0\qquad(g\in\mathcal C).
\end{equation}
For a line, $\mathrm{FL}_w$ is the intersection of the chosen type with $\ker H_{n,w}(X_w)$ and $\phi^\perp$. Since $P$ commutes with both actions and fixes $\phi$, it preserves this intersection. Schur orthogonality on the fitted highest line identifies the bottom descent of $Pv$ with a nonzero multiple of the zero pairing in Equation~\eqref{rd:descent}.

The real circle fixes the degree. At a chosen place a central scalar and its first-coordinate action differ by a column stabilizer. The hyperplane average on $Pv$ therefore contains the factor $\sum_{a\in k_w^\times}\chi(a)^{-1}=0$ for the nontrivial residue character $\chi$. At a moving place the same vanishing follows from exact conductor.

We may now apply the tower calculation to $Pv$ with $r=1$, $t=n-1$, $N=20$ and $\mathfrak a=1$, since $2r+2N+3=45<n$. In the ordered blocks $12,4,4,n-20$ we permute the chosen column to $e_{21}$ and multiply by
\[
 I+\sum_{a\le12}(x_0)_a E_{a,21}+E_{13,21}+E_{17,21}.
\]
The resulting column is $(x_0;e_2;e_3;e_1)$ even for $x_0=0$. We use the inverse transpose at conjugate places and permute the moving row into the first rank-four block.

The last block has the column stabilizer at the chosen places and no moving character. Its level fixes the inclusion, the moving row and the monomial on the first twelve coordinates. By Lemma~\ref{d02:lem:d3-block} the last-block contraction against $Pv$ vanishes with its reciprocal stabilizer weights. Linearity preserves this equality through both remaining contractions.

For $\ell\nmid N_Q$ weak approximation in a Cayley coordinate on $T$ gives representatives $u$ integral and invertible over $\ell$. Writing $u^{h_1}=ak$ with $a\in T(F)$ and $k\in K_T$, we see that $a$ too is an $\ell$-unit. The rational scalar law therefore gives $|b_{0,f}(u)|_\iota=1$ in both orientations. In the transported gauge at $hu$, the scalar and its inverse preserve the value lattice. For the opposite lattice we use
\[
 \langle\mathcal N_{\mathcal C}y,x\rangle
 =\sum_{u\in\mathcal C}\langle y,Z(u^{-1})x\rangle .
\]
Thus $\mathcal N_{\mathcal C}$ preserves both the value and dual lattices even for $\ell\mid h_1$.

\section{The common Gram form and integral gluing}\label{d02:sec:bridge}
For the signed models of Sections~\ref{sec:good}--\ref{sec:proofA} we use the comparison of Section~\ref{sec:exchange} with the primitive matching of Lemma~\ref{d02:lem:explicit}. In the identifications of Sections~\ref{d02:sec:exchange}--\ref{d02:sec:d3} we put $T_{j,\vartheta}=g_\vartheta^*u_{j,\vartheta}$. We compare these operators in the same source metric.

\Needspace{11\baselineskip}
\begin{corollary}[The common period]\label{d02:cor:joint}
At the reference and each exact twist,
\begin{align*}
 c'_\vartheta T_{j,\vartheta}&=T_j^\circ,\qquad c'_\vartheta\ne0,\\
 T_{j,\vartheta}^*T_{j,\vartheta}
   &=\frac{Q_j(\vartheta)}{Q_j(1)}T_{j,1}^*T_{j,1}>0,\\
 g_\vartheta g_\vartheta^*u_{j,\vartheta}(G_j)&\perp
                         \sum_w\mathrm{FL}_{w}.
\end{align*}
The Gram determinant ratio is $(Q_j(\vartheta)/Q_j(1))^D$.
\end{corollary}
\begin{proof}
By Proposition~\ref{d02:prop:common} the scalar is common to all coordinates. A single copy with nonzero coefficient gives $\ker T_j^\circ=0$ by Theorem~\ref{d02:d2:detect}. Since $D>0$, no $c'_\vartheta$ vanishes, and Equation~\eqref{d02:eq:Q} gives
\[
 \frac{T_{j,\vartheta}^*T_{j,\vartheta}}{Q_j(\vartheta)}
 =\frac{(T_j^\circ)^*T_j^\circ}{|c'_\vartheta|^2Q_j(\vartheta)}
 =\frac{(T_j^\circ)^*T_j^\circ}{C_j}.
\]
For orthogonality we apply Theorem~\ref{d02:thm:d3} to Equation~\eqref{d02:eq:raw}.
\end{proof}

\subsection{CM estimates for the first factor}
We use the integral vacuum $s_{\rm int}=s$ of Proposition~\ref{cm:prop:cm-integral-vacuum} in the definite coherent kernels and the fixed jet scale $j_*$ of Equation~\eqref{eq:period}. For ranks $u,v\le\Delta$ and degree $h\le M$ take
\[
 c(u,v,h)=M^{4fuv}s_{\rm int}^{uv}(M^2d\,j_*)^h .
\]
We fix this scalar before choosing any label. In Equation~\eqref{d02:eq:common} the substitution
\[
 c''_j\mapsto ac''_j,\qquad g_\vartheta\mapsto\bar a g_\vartheta,\qquad
 T_j^\circ\mapsto aT_j^\circ \qquad(a\ne0)
\]
preserves the relative determinant. For the absolute height we keep the displayed normalization, with amplitude $s_{\rm int}$ and $s_{\rm vac}$ only in $j_*$.

In the ordered matrix units of $\Hom(I_u,I_v)$ the trace form splits into $uv$ orthogonal lines, with conjugate frame on the dual block. Translations and modulations act entrywise. By Proposition~\ref{dg:input} we apply Equation~\eqref{eq:jettransport} to each factor, permuting the polynomial with its signs and multiplying its $\alpha$-derivative by $\prod_a t_\sigma^{\alpha_a}=t_\sigma^{|\alpha|}$.

On negative padding we reverse the kernel before conjugating the frame. The phases of $c''_j$ and $\Upsilon_{\vartheta,i}$ cancel as $\epsilon_j\epsilon_j^{-1}=1$ before conjugation of the first value. At a divided point Section~\ref{d02:sec:exchange} gives integral matrices $\gamma_i,\varpi\gamma_i^{-\mathsf T}$ on positions and scaled dual coordinates. We separate the cells by Equation~\eqref{d02:eq:partition} before Fourier inversion, leaving the divided columns for Proposition~\ref{d02:prop:glue}.

At integral coefficient frames, Fourier inversion off the moving support has modulus dividing $M^2$. With modulation point $y$ and denominator $D$ this gives
\[
 D\mid M^{4fuv},\qquad M^2y\in\mathfrak a_0^{uv}\quad\text{locally}.
\]
Heisenberg covariance preserves these integral points and the vacuum up to units. The determinant characters are units since a class power factors as a rational unit at the coefficient prime times an integral idele. In Equation~\eqref{cm:eq:cm-general-derivative} we take $\delta=M^2$ and scale $M^2d\,j_*$. For integral polynomial coefficients $c\mathcal K$ is therefore integral in both orientations, also at primes dividing $q_1$ by Proposition~\ref{cm:prop:coprime-cm-frames}.

At the reference label let $A_0$ bound the conjugate finite values and $B_0$ the conjugate polynomial on the polydisc of radius $M^4$. We put $D_0=fuv$, $T=(M^2d)^2/\Omega_E$ and $R=\|Z\|^2/(2h+2)$. By the scale bounds and $\rd(E)\le q_1d$ we have $T(2h+2)\le M^8$.

Homogeneity gives $|(\sigma P)(\sqrt T Z)|\le B_0\max(1,\sqrt R)^h\le B_0e^{hR}$. In Gaussian reproduction after Equations~\eqref{eq:tmod} and~\eqref{eq:jettransport}, the remaining Gaussian $e^{-R}$ has normalized integral $(2h+2)^{D_0}$. Lemma~\ref{lem:theta-bound}, Fourier inversion and the denominator factor give
\[
 |\sigma(c\mathcal K)|\le A_0 B_0 M^{8D_0}(2h+2)^{D_0}
 \exp\!\big(C_d(q_1uv+1)^2\big)\le e^{x_1}A_0 B_0 .
\]
Indeed the extra logarithm is polynomial in $x$ and $L$ by Equations~\eqref{eq:scales}--\eqref{eq:moduli}, hence $o(x_1)$. Testing against a unit dual vector gives the same bound for a vector polynomial.

\subsection{The common first-factor scalar}
Reduction of a finite stabilizer $\Gamma$ in the two chosen residue characteristics has trivial joint kernel, since the kernels are pro-groups for distinct primes. The ranks are at most $rt_0$, so
\[
 \Gamma\hookrightarrow\prod_{w\in C}\GL_{rt_0}(k_w),\qquad
 |\Gamma|\mid G_{\rm ch}:=\prod_{w\in C}|\GL_{rt_0}(k_w)|.
\]
For $q_\Sigma=\sum_\tau q_\tau$ the complementary diagram has
\[
 d_j=\sum_{\tau,h}(N-h)\kappa_+(\tau,h)
 \le(10m+1)q_\Sigma\le22fmb .
\]
boxes by the column heights of Part II. By Theorem~\ref{A3:thm:common-reproduction} and its complementary-column identity, the product $H_j\le d_j!$ of the complementary hook products clears $G_+^{-1}$. Hence $H_j\zeta_i$ has integral coefficients for integral constant rows.

Deleting the $h$ exterior unit columns leaves determinants of size $s=2m+N-h\le12m+1$. On the stated polydisc each has modulus at most $s!M^{4s}$. Summing over frames and using $N(s!)^{2/s}\le M$ gives
\[
 \sum_{\rm frames}|\det|^2\le N^{N-h}(s!)^2M^{8s}
 \le (N(s!)^{2/s})^sM^{8s}\le M^{9s}.
\]
By the isometric inclusion for flag products we may multiply the norm bounds, obtaining
\[
 \| \sigma(H_j\zeta_i)(Z)\|
       \le H_j M^{(9/2)(12m+1)q_\Sigma}\qquad (|Z_{ab}|\le M^4).
\]

We use $W^{\rm add}=I_{3m-j}\oplus W^\flat\oplus I_{3m}$ and put
\[
 c_a=c(m,3m,0),\quad c_b=c(j,N,0),\quad
 c_c=c(12m+1-j,N,d_j),\quad
 c''_j=G_{\rm ch}^2 c_cH_jc_a\overline{c_b}\epsilon_j .
\]
Here $\epsilon_j^{-1}$ is the signed phase multiplying the product
$\mathcal K_a\overline{\mathcal K_b}\mathcal K_c$ before conjugation in $\Upsilon_{\vartheta,i}$. Let $\mathcal K_a$ be the carrier
summand on $I_m,I_{3m}$, $\mathcal K_b$ the reversed identity
kernel on $I_j,I_N$, and $\mathcal K_c$ the kernel on
$W^{\rm add},I_N$ with its identity columns and trace sum. The
expansion in Section~\ref{d02:sec:exchange} gives the first value vector
\[
 \varphi''_{\vartheta,i}(h)=G_{\rm ch}^2
  \sum_{[w],[v]}\frac{1}{d_wd_v}
  \overline{c_a\mathcal K_a(v,w)\,
    \overline{c_b\mathcal K_b(h)}\,
    c_c\mathcal K_c(H_j\zeta_i;h_i^\flat,w,h)} .
\]
This fixes the normalization before choosing $\vartheta$.

By rational approximation we move the points into the integral groups at the coefficient prime. The first scalar has weight zero. For the second, the source character is trivial under the target move.

For the last kernel let $B,A,\gamma$ denote the moves of $h_i^\flat,w,h$, respectively, and write $Y$ for the short rows. Both factors on the right of
\[
 BY^{\mathsf T}=(Bh_i^\flat)((h_i^\flat)^{-1}Y^{\mathsf T})
\]
are integral. At $\tau$ the determinant substitution contributes
\[
 (\det(\gamma^{-1})\det(\operatorname{diag}(1,B,A)))^{q_\tau} .
\]
Since the weight is $-q_\tau$, the factor from $\nu''$ cancels this determinant. The remaining Schur action agrees with the transported gauge.
We evaluate each conjugated kernel in the opposite orientation. The two stabilizer orders divide the available factor $G_{\rm ch}^2$, so we have integrality off the moving support.

At the reference the short rows have conjugate size at most $M^4$.
We apply the Gaussian bound to each norm-one linear functional on the
last factor. The trace test costs at most $N_{\rm tr}$.
With full-level class numbers $h_{3m},h_m$ this gives
\[
 \|\sigma\varphi''_{1,i}(h)\|\le
 G_{\rm ch}^2h_{3m}h_m e^{3x_1}N_{\rm tr}
 H_jM^{(9/2)(12m+1)q_\Sigma}.
\]
The log class counts are polynomial in $x$ by the definite class
bound of Lemma~\ref{in:classes}, $\log N_{\rm tr}\le36fm^2\log M$
and $\log M\le22L$. Since $\log d_j\le 2L$ and $x_1=o(b)$, the
logarithm of the squared norm is $O(fmbL)\le fmbL^2$ for large $x$.

\subsection{The divided columns and the cost of refinement}
\Needspace{7\baselineskip}
\begin{proposition}\label{d02:prop:glue}
The refined $g_\vartheta$ is integral at both
orientations off the moving modulus. For
$\beta_*=faL^3/(mk)$ one may take $c_{\rm gl}=1$ and
\[
 \log\|\sigma g_1\|^2=o(r\beta_*),\qquad
 \log(n_{\rm Aut}t_j)=o(r\beta_*).
\]
\end{proposition}
\begin{proof}
For $g=\operatorname{diag}(h_+,h_-)\gamma_i$ we take $A=g^{-1}$ in Lemma~\ref{dg:cartan}. In the chosen split frame we lift a basis adapted to $\ker(\Lambda\bmod\varpi)$. By the description of the row generators, every column of $D_0$ in this basis except at most $3m$ is divisible by $\varpi$. Hence $\gamma_i^{-1}j_+$ has at most $3m$ divided columns.

In the opposite component we use the inverse transpose. We count all $l$ columns of the negative block, where $h_-^t=\bar h_-^{-1}$ determines the opposite gauge. Each column occurs at most once in an exterior minor, and integral rectangular substitutions preserve the value lattices. Writing $\kappa_\pm(\tau,h)$ for the two column counts, we obtain
\[
 l_1=\sum_{\tau,h}(3m\kappa_+(\tau,h)+l\kappa_-(\tau,h))
 \le f(9mb+25r^2q_1x_1)\le10fmb.
\]
Thus $M^{l_1}$ clears both orientations. Reduction to the identity in both chosen characteristics makes the first and second stabilizers trivial. For an invariant target value $v$ and integral seed $z$, invariance under the target stabilizer $\Gamma$ gives the integral dual pairing
\[
 |\Gamma|^{-1}b\Big(\sum_{k\in\Gamma}\rho(k)z,v\Big)
 =|\Gamma|^{-1}\sum_{k\in\Gamma} b(z,\rho(k^{-1})v)=b(z,v).
\]

Let $H''$ be the maximal first class count at the reference,
$H^\circ$ the second count and $\mathcal I_j$ the choices. Then
\[
 \log|\mathcal I_j|\le3mN\log|R|+\log h_\flat+
                     2fm\Delta'\log(6m+1).
\]
All three log counts are polynomially bounded in $x$, since
$J_{\rm lit}$ contains the principal depth-two group at the
reference. We take $n_{\rm Aut}=G_{\rm ch}$. The stabilizer sum
at a point of order $d_h$ has squared norm at most $d_h$ times
the original squared norm in the class metric. The mixed isometry
and Cauchy--Schwarz give
\[
 \log\|\sigma g_1\|^2
 \le 440fmbL+\log\bigl(|\mathcal I_j|(H'')^2H^\circ n_{\rm Aut}\bigr)
                  +fmbL^2 .
\]
The ratio of $fmbL^2$ to $r\beta_*$ is $m^2k/(rxL)=o(1)$.
Finally the negative diagrams have total degree
$q^-\le25fr^2q_1x_1$. Their inverse Gram multiplier satisfies
$t_j\le(q^-!)^3$. Its logarithm is $o(r\beta_*)$ since $b/x_1$
dominates every fixed power of $x$.
\end{proof}

\section{The determinant and its signed factors}\label{d02:dar:chain}
We use $\Omega,J,F_0$ and $\mathcal M$ of Equations~\eqref{eq:omega} and~\eqref{eq:mainamount}. Put
\begin{equation}\label{d02:eq:heightconstants}
 S_\ell=\sum_{\tau\in\Phi}s_\ell(\kappa_\tau,\tau),\quad F_0=2\sum_\ell S_\ell\log\ell,\quad J_0=J-F_0,\quad t=t_0,\quad \beta_*=faL^3/(mk).
\end{equation}
Let $C$ be the chosen half above $M$ and $q(\xi)=\prod_{w\in Q_\xi}q_w$.
Each marked pair contributes one $q_w$. Omission of Euler factors
removes both places in a pair. We put $\nu^{\rm bc}(x)=\nu(x/\bar x)$ and
\[
 R_{(\nu,z)}(\vartheta,s)=
 \left|\frac{L^{C\cup Q_\vartheta}(z,((\nu\vartheta^s)^{\rm bc})^{-1})}
 {L^C(z,(\nu^{\rm bc})^{-1})}\right|,\qquad s=\pm1 .
\]
The reference retains every unramified factor at the new places.
We write $\mu_j^0$ for the stage character $\nu_j$ with $1\le j\le m$.
We retain the fixed class group extensions even for equal differences $v-u$.

\Needspace{12\baselineskip}
In a fixed basis we write $Z(\xi)=\det S_\xi$. On the signed rank-$r$ source at stage $j$ we put $Z_j(\vartheta)=\det(u_{j,\vartheta}^*u_{j,\vartheta})$. We take the full finite actions of Propositions~\ref{prop:source} and~\ref{dg:input}.

\Needspace{9\baselineskip}
\begin{proposition}[Factorization in the class metrics]\label{d02:dar:factor}
If the first $m$ powers of $\xi$ have the same exact support, then
\begin{equation}\label{d02:dar:chainratio}
 \frac{Z(\xi)}{Z(1)}=
 \left[q(\xi)^{-mrt}
 \prod_{1\le u<v\le m}\prod_{z=1}^t
 R_{(\mu_v^0/\mu_u^0,z)}(\xi^{v-u},1)\right]^D
 \prod_{j=1}^m\frac{Z_j(\xi^j)}{Z_j(1)}.
\end{equation}
\end{proposition}
\begin{proof}
For the ascending chain we polarize as in Theorem~\ref{thm:direct}. Both single lifts have $B>2a$ since $(a,B)=(r,6r)$ or $(1,2z)$ with $z>1$. We sum the dual variable as in Lemma~\ref{d02:d2:reproduce} and fix the scalar by the square mean with the pairing of Proposition~\ref{dg:input}.

We apply Theorem~2 of \cite{YamanaSW} with Witt index zero. A nongraph term would require invariance under modulations of $Xk$ for some $k\ne0$. This is impossible since the chosen cell retains full column rank under invertible source translations. Unfolding the graph terms, we obtain
\[
 C\int_{\U(W)(\mathbb A_F)}\langle V,\omega(g,1)V\rangle
        \langle y_1,R(g)y_2\rangle\,dg,\qquad C>0 .
\]
Here $V$ denotes the fitted oscillator vector. The unmarked integrals converge by Lemma~\ref{d02:d2:reproduce}. At infinity we use the integrability of the highest coefficient on the good source and the compactness of the circle. On the matching line, discrete-series orthogonality gives a positive real factor independent of the finite label.

To see how the scalar acts on the multiplicity space, write $y_1=\sum_i m_i\otimes v_i$ and $y_2=\sum_j m'_j\otimes v'_j$. The second coefficient equals
\[
 \sum_{i,j}\langle m_i,m'_j\rangle\langle v_i,\pi(g)v'_j\rangle .
\]
Thus the product of the local scalars multiplies the entire multiplicity form.

At a new split place we put
\[
 a_i=r+it,\qquad p_n(q)=\prod_{h=1}^n(1-q^{-h}),\qquad G_n(q)=q^{n^2}p_n(q) .
\]
The inclusion cell of Part~II contributes $q^{-a_i a_{i+1}}/G_{a_i}(q)$ before we insert the arrow weight and $q^{-a_i t}p_{a_i}(q)$ after multiplication by its square. With $h=\sum_{i<m}a_it=mrt+\binom m2 t^2$, multiplication by the terminal parabolic index gives
\[
 \frac{G_{a_m}(q)}{G_r(q)G_t(q)^m q^h}
 \prod_{i<m}q^{-a_i t}p_{a_i}(q)
 =\prod_{i<m}\frac{p_{a_{i+1}}(q)}{p_t(q)}
 =\prod_{i<m}\prod_{d=1}^{a_i}(1-q^{-t-d}).
\]
This is the reciprocal spherical denominator at the reference. On the moving cell $X=(A;B)$ with $A\in\GL_r(\OO_w)$ and $B$ integral, an overlap requires $Ag\in\GL_r(\OO_w)$. Hence $g=A^{-1}(Ag)$ is integral invertible and the source multiplier cancels the character ratio. Multiplying the cell mass by the two-block index gives
\[
 G_r(q)q^{-r^2}\frac{G_{r+t}(q)}{q^{rt}G_r(q)G_t(q)}
 =q^{rt}\frac{p_{r+t}(q)}{p_t(q)} .
\]

Away from these places the source multiplier on the single lift is $\mu_j^0\xi^j\upsilon_1^{(r+t)/2}$ before inversion. Since the target character acts trivially on the source coefficient, the unmarked numerator involves $((\mu_j^0\xi^j)^{\rm bc})^{-1}$, as on the initial summand of rank $r$ in the cancellation of rank twists. For each $u<v$ the spherical recurrence adds one string with integers $1,\ldots,t$ for $(\mu_u^0\xi^u/(\mu_v^0\xi^v))^{\rm bc}$.

At exceptional places of weak transfer we use the unmarked parameters. Chosen overlaps restrict the integral to principal units, and the real factors stay fixed. By polarization the comparison is scalar on each full multiplicity space. On the common finite modules the rank-$r$ terms cancel in the determinant, each string occurs $D$ times and each single lift contributes $q^{rt}$. Positivity permits absolute values after multiplication.
\end{proof}

\subsection{The list fixed before specialization}
Let $\chi_M$ denote the chosen tame character of Section~\ref{d02:sec:exchange}. To distinguish the
character shift from the upper ranks $n_j$, put
\[
 d_j'=j+(t-11m-1)/2,\qquad
 (z_0,z_+,z_-)=((7m+k)/2,m,m/2),\qquad
 (s_0,s_+,s_-)=(1,1,-1).
\]
At stage $j$ take
\[
 (\nu_{j,0},\nu_{j,+},\nu_{j,-})=
 (\mu_j^0\upsilon_1^{d_j'},\ \upsilon_1^{-m}\chi_M^j,\
 \upsilon_1^{-m/2}\chi_M^{-j}).
\]
With $Q_j$ the product of the three squared exchange factors in Section~\ref{d02:sec:exchange},
the required normalization is
\begin{equation}\label{d02:dar:rho}
 \rho_j(\vartheta)=\frac{Q_j(\vartheta)}{Q_j(1)}
 =q(\vartheta)^{z_0^2+m^2+(m/2)^2}
 \prod_{i\in\{0,+,-\}}\prod_{z=1}^{z_i}
 R_{(\nu_{j,i},z)}(\vartheta,s_i)^2 .
\end{equation}
Let $\mathcal A_j$ consist of the $k/2$ occurrences $(0,z)$ with $7m/2<z\le z_0$. For the remaining $7m/2+m+m/2=5m$ occurrences we use only the regularity estimate. Since $z_0\le r$ and $0<d_j'\le t-r$ for large $x$, each main row has lengths
\[
 \kappa_\tau\le l_\tau=w_{j,\tau}-d_j'-z\le \kappa_\tau+x^{42}
\]
and rank $2z$ greater than $45$.

We also include the ramified empty-row pair $p_{\rm f}$ of rank four with full source character $\chi_M$, the quotient pairs of Equation~\eqref{d02:dar:chainratio} and the $m^2t$ turn occurrences
\[
 (\mu_{i+1}^0\mu_{j+1}^0,z),\qquad 0\le i,j<m,\qquad 1\le z\le t .
\]
Throughout we include both signs and all powers $1,\ldots,m$.

At $C$ the tame exponents are $\pm j,1,v-u,i+j+2$ up to inversion. Their absolute values lie between $1$ and $2m$, hence below $q_2$. Each character is nontrivial on a common chosen tame generator away from $\ell$. The turn and quotient weights have absolute value at least $t$, and $2t\le rt$.

\section{The measures, including the rank-two boundary}\label{d02:sec:measures}
For $p=(\nu,z)$ we write $-c_\tau$ for the weight of $\nu$ and $l_\tau=c_\tau-z\ge0$. We keep the declared split modulus $Q$ fixed even for an imprimitive argument and include the prescribed sign in $\vartheta$. With $N_Q=\prod_{v\in Q}q_v$ we use the CM data of Section~\ref{d02:sec:bridge}, the unitary measures in the polarized norm of Sections~\ref{sec:good}--\ref{sec:proofA} and Lemma~\ref{d02:lem:explicit}.

For $v\notin Q$ unramified for the character we put $a_v=(\nu\vartheta)^{\rm bc}(\varpi_v)$ and define
\[
 E_{p,v}=\prod_{h\in I_p,\ \epsilon=\pm1}(1-a_v^\epsilon q_v^{-h}),\qquad
 I_p=\begin{cases}\{z\}&z\ge2,\\\{0,1\}&z=1.\end{cases}
\]

\Needspace{9\baselineskip}
\begin{proposition}\label{d02:prop:measures}
There are finite character sums $F_{p,Q}$ integral coefficientwise off $N_Q$, with $F_{p,\varnothing}(1)>0$ and $F_{p,Q\cup\{v\}}=E_{p,v}F_{p,Q}$ on inflated arguments. At exact modulus,
\[
 \frac{F_{p,Q}(\vartheta)}{F_{p,\varnothing}(1)}
  =\begin{cases}
    R_p(\vartheta,1),&z\ge2,\\
    N_Q R_p(\vartheta,1)^2,&z=1 .
   \end{cases}
\]
\end{proposition}
\begin{proof}
In the integral frames of Section~\ref{d02:sec:bridge} we first treat the line into rank $n=2z>2$. On integral columns we take the inclusion at $C$ and the first-coordinate unit character at $Q$. The inverse-source factor is $(\nu\vartheta\uv^z)^{-1}$, and on source scalars the rational character cancels the derivative degree $l_\tau$.
We write $\psi_\vartheta$ for the scale-one derivative class sum and put
\[
 J_p=\sum_\tau l_\tau,\qquad
 \varphi_p(\vartheta)=s_{\rm int}^n(\bar\pi_M j_*)^{J_p}\psi_\vartheta,
 \qquad D_p=M^{2fn}(Md)^{J_p}.
\]
The derivative $\partial^\alpha$ contributes $\sqrt{\alpha!}$ in a unit Fock basis. Summing its squared norm with the one-row Weyl metric gives
\[
 \sum_{\alpha}\alpha!\,\frac{\prod_\tau l_\tau!}{\alpha!}
 =d_p\prod_\tau l_\tau!,\qquad d_p=\prod_\tau\binom{n+l_\tau-1}{l_\tau}.
\]
The source character reduces the real coefficient to one. Passing from Haar measure to classes contributes the square of $\prod_{w\in C}(q_w-1)$ and one target index.

At an unmarked split place put $a=(\nu\vartheta)^{\rm bc}(\varpi)$.
The overlap of the two column lattices for valuation $j$ has measure
$q^{-n\max(0,-j)}$. The half-density gives
\[
 \sum_{j\in\Z} a^j q^{-z|j|}
     =\frac{1-q^{-n}}{(1-aq^{-z})(1-a^{-1}q^{-z})}.
\]
Inversion interchanges the factors. At inert places the norm-one line is compact and the numerator cancels the zeta factor. At a marked place primitivity of both columns makes the scalar a unit. Multiplying the intersection mass, the allowed source mass and the target index gives
\[
 \begin{array}{ll}
 C:& q^{-n}(q-1)^{-1}(q^n-1)=(1-q^{-n})/(q-1),\\
 Q:&(1-q^{-1})\,(q^n-1)/(q-1)=q^{n-1}(1-q^{-n}),
 \end{array}
\]
since the moving character cancels on the overlap.
The product of absolute local integrals converges since $z>1$.
Consequently, with $V_n=\vol[U(1)]\vol[U(n)]$ in this paragraph,
\[
 \|\psi_\vartheta\|^2=
 \frac{V_n}{\zeta_{E^+}(n)}
 \prod_{w\in C}(q_w-1)\ d_p\prod_\tau l_\tau!\,
 N_Q^{n-1} L^{C\cup Q}(z,((\nu\vartheta)^{\rm bc})^{-1}).
\]
Here and below the partial product omits the conjugate places too.
This formula holds on inflated arguments. It proves the ratio and
insertion rule for
$F_{p,Q}=G_{\rm ch}D_p^2N_Q^{1-n}\|\varphi_p(\vartheta)\|^2$.

For each tuple $A$ of nonzero residues at $Q$, choose a norm-one unit idele $t_A$ reducing to $A^{-1}$. Translation by $t_A$ moves the test $Y_1\equiv1$ to $Y_1\equiv A$ with its character. Summing the disjoint cells with $u_a=(gt_A)^{-1}$ for source classes $g$ at the chosen level gives
\[
 D_p\varphi_p(\vartheta)(h)=\sum_{a=(g,A)}\vartheta(u_a)K_a(h).
\]
In $K_a$ we include $D_p$, the fixed scale and the untwisted character at $g t_A$. Off $Q$ the finite Fourier denominator divides $M^{2fn}$. For $\delta=M$ and $c=\bar\pi_M$ the derivative costs at most $|Md|_\iota^{-J_p}$.

By rational approximation we move both points into the integral subgroups above $\ell$. Homogeneity cancels the source determinant, and the remaining target action agrees with the transported Weyl gauge. Hence $K_a(h)$ is integral there in both orientations. Writing $G_X$ for the one-row Gram matrix, we find that the coefficient of $\vartheta(u_a^{-1}u_b)$ is
\[
 N_Q^{1-n}\sum_h\frac{G_{\rm ch}}{d_h}K_a(h)^*G_XK_b(h).
\]
Both vectors occur at the same point, so the paired gauges cancel.
The valuation bounds hold at all embeddings above each $\ell\nmid N_Q$.
They also give algebraicity, since a transcendental coordinate can
be sent to a transcendental element of arbitrarily negative valuation
by varying the field isomorphism.

\paragraph{The plane at $z=1$.}
We use $I_2,I_2$ with both characters
$\alpha=\nu\vartheta\uv$ and the polynomial
$\prod_\tau\det Z_\tau^{c_\tau-1}$. We write $K_{Q,\alpha}[B](g)$
for the kernel at $(1,g)$ and take
\[
 \Lambda_Q(\vartheta)=\sum_i d_i^{-1}
 K_{Q,\alpha}[\chi_\vartheta\circ\det](g_i),
 \qquad
 N_2=M^{16f}s_{\rm int}^4(M^2d j_*)^{2\sum_\tau(c_\tau-1)} .
\]
Here $\chi_\vartheta$ is the unit restriction of $\nu\vartheta$,
extended by zero. We use the depth-two chosen modulus, full class
level and the declared moving modulus. In Lemma~\ref{d02:lem:explicit} we take
\[
 n'=A=2,\qquad p=B=\ell_0=0,\qquad q_\tau=c_\tau-1,\qquad \beta=\alpha .
\]
Then $\lambda=(\nu\vartheta)^{-1}$ and the real determinant is the polynomial above. The small test is $1$ on the zero space. For integral invertible $g$ the large test at $g^{-1}$ equals $\chi_\vartheta(\det g)^{-1}$ by Equation~\eqref{d02:eq:match}.

This character cancels the target unit multiplier on the full compact, whose class mass we therefore use even for the depth-two presentation. The empty determinants and the rank-zero integral equal one. Hence $\gamma_\alpha\Lambda_Q(\vartheta)=1$ in the common volume convention and the squared comparison has positive constant. Thus
at exact modulus a single $C_2>0$ satisfies
\[
 C_2|\Lambda_Q(\vartheta)|^2
 =\prod_{w\in C\cup Q}q_w\,
 |L^{C\cup Q}(1,((\nu\vartheta)^{\rm bc})^{-1})|^2.
\]
There is no use of the convergent norm formula at this endpoint.

Let $B_0$ denote the indicator of the identity matrix. For each invertible residue matrix $A$ we take an integral lift $u_A$. Each determinant coefficient occurs in exactly one translate of $B_0$, so
\[
 G_{\rm ch}N_2\Lambda_Q(\vartheta)=
 \sum_{i,A}\frac{G_{\rm ch}}{d_i}N_2
  K_{Q,\nu\uv}[B_0](g_i u_A)\,\vartheta(\det(g_i u_A)).
\]
The four coordinates at depth two have Fourier denominator dividing
$M^{16f}$ off $Q$. We use $\delta=M^2$ and $c=M^2d$.
The determinant polynomial cancels the rational target character
for a move to an integral representative. Thus the coefficients are
integral off $Q$ as above. We take
$F_{p,Q}=|G_{\rm ch}N_2\Lambda_Q(\vartheta)|^2$.
The exact ratio follows, with the factor $N_Q$ occurring once.

We put $q=q_v$ and $X=(qa_v)^{-1}$. For a $j$-plane $U$ in the dual residue plane the inverse image of $U^\perp$ has determinant valuation $j$. The two columns contribute $q^j$ and the signed character $a_v^j$, so the translated vacuum on $Z$ is
\[
 (qa_v)^j\one_{\im(\bar Z)\subseteq U^\perp}.
\]

We weight each translate by $(-X)^jq^{j(j-1)/2}$. On matrices of coranks $0,1,2$ the sums are respectively
\[
 1,\qquad 1-1,\qquad 1-(q+1)+q .
\]
Thus the new test restricts the sum to invertible matrices.

By right invariance of the quotient integral every translate has the same period as the old vacuum. Both sums of tests have full level after cancellation of the characters. Before squaring, the ratio of the multipliers is
\[
 1-(q+1)X+qX^2=(1-X)(1-qX) .
\]
On taking squared absolute values we obtain the four factors for $h=0,1$. Since we only multiply by the inserted factors, the identity holds even if one of them vanishes.
\end{proof}

\subsection{Transport of the reference class norm}
\Needspace{16\baselineskip}
For a main pair $p$ of rank $n=2z$ we choose an empty-row pair $q$ of the same rank with the same chosen cells. We compare their reference norms by
\[
 N_p=\|\varphi_p(1)\|^2,\quad I_p^{\rm flat}=G_{\rm ch}M^{4fn}\|\varphi_q(1)\|^2,
 \qquad H_p=I_p^{\rm flat}/N_p .
\]
We write $\lambda_{q,\sigma},\lambda_{p,\sigma}$ for the corresponding unitary characters at the embedding $\sigma$.

\Needspace{9\baselineskip}
\begin{lemma}\label{dg:ratio}
The number $I_p^{\rm flat}$ is a nonzero algebraic integer and
\[
 |\sigma H_p|=\frac{G_{\rm ch}M^{4fn}}{d_p\prod_\tau l_\tau!}
 \left(\frac{M}{\Omega}\right)^{-J_p}
 \left|\frac{L^C(z,\lambda_{q,\sigma})}{L^C(z,\lambda_{p,\sigma})}\right|,
 \qquad \log|\sigma H_p|\le\beta_*-J .
\]
For any empty row $q$ of rank $4\le n\le t_0$ we have $\log|\sigma(G_{\rm ch}M^{4fn}\|\varphi_q(1)\|^2)|\le x^{40}$.
\end{lemma}
\begin{proof}
By Proposition~\ref{d02:prop:measures}, $I_p^{\rm flat}$ is integral and nonzero. Since the initial norm is real we may take $\sigma$ fixing $K$. We write $\mathfrak c$ for complex conjugation and $\sigma'=\mathfrak c\sigma\mathfrak c$. For the rational class Gram matrix $G_{\rm cl}$,
\begin{equation}\label{rd:pairedCM}
 \sigma(v^*G_{\rm cl}v)=(\sigma'v)^*G_{\rm cl}(\sigma v).
\end{equation}
We compute the two columns in this pairing before taking the absolute value.

We use $b^\flat=vb$ of Section~\ref{sec:semilinear}. In the position chart at a chosen place Fourier inversion of the column cell gives
\[
 I_{e_1}=q_w^{-n}\sum_{\xi\in k_w^n}\psi_w(-\xi\cdot e_1)\rho(0,\xi)V_0,
\]
where the modulation includes the inverse uniformizer. We write $b^\flat=(b_+,b_-)$. The coefficients transform by $b_+b_-$ and the modulations by $b_-$. Reindexing by $\eta=b_-\xi$ gives, up to the vacuum scalar,
\[
 q_w^{-n}\sum_\xi\psi_w(-b_+b_-\xi\cdot e_1)\rho(0,b_-\xi)V_0
 =q_w^{-n}\sum_\eta\psi_w(-\eta\cdot b_+e_1)\rho(0,\eta)V_0=I_{b_+e_1}.
\]
Elsewhere the corrected vector is the vacuum. Undoing the central correction in Equation~\eqref{eq:jettransport} thus translates the source by an idele $d_\sigma$ of possibly nontrivial class.

For the finite action put $\lambda_\sigma(a)=\sigma(\Delta_f(a))/\Delta_f(a)$. Since $|\Delta_f(a)|^2=|\sigma\Delta_f(a)|^2=I_a\in\Q$, we have
\[
 \sigma'\Delta_f(a)=\overline{\sigma(I_a/\Delta_f(a))}=\sigma\Delta_f(a) .
\]
Thus the two target factors $\lambda_\sigma(1,h)$ agree.

At a split source place the substitution contributes $\upsilon_w(g)^n|g|^{n/2}$. Since $n=2z$, the absolute-value power is rational and the unitary part equals $\upsilon_{1,w}^z$. At an inert place $T$ fixes the unmarked vacuum and $\upsilon_1$ is trivial on $T$. Thus
\[
 \lambda_\sigma(g,1)\sigma((\nu_f\upsilon_{1,f}^z)(g)^{-1})
 =((\sigma\nu_f)\upsilon_{1,f}^z)(g)^{-1}.
\]
A class power of each $\nu_f(g)$ is a root of unity times a product of conjugates of norm-one elements. All its conjugates have modulus one, whence $\sigma'\nu_f=\sigma\nu_f$. The rational scalar law permutes the infinite weights.

For either row $X=p,q$ reindex the source sum by $gd_\sigma^{-1}$ before applying $\sigma$. The source shift cancels, leaving a scalar $\epsilon_{\sigma,X}$ of modulus one. In the permuted filling coordinates Equation~\eqref{eq:jettransport} reads
\begin{equation}\label{rd:cmcolumn}
 \sigma\varphi_X(1)(h)
 =A_{\sigma,n}\epsilon_{\sigma,X}
   (\sigma(\bar\pi_M)t_\sigma)^{J_X}\lambda_\sigma(1,h)\psi_{X,\sigma}(h),
\end{equation}
where $A_{\sigma,n}$ comes from the common integral vacuum. In $\psi_{X,\sigma}$ we use the permuted degrees and the transported finite character at scale one. The column and the target phases agree for $\sigma,\sigma'$.

In Equation~\eqref{rd:pairedCM} both permutations preserve the Gram entries. The target phases cancel and $|A_{\sigma,n}A_{\sigma',n}|$ cancels in equal rank. By Equation~\eqref{eq:tmod} the main squared norm contributes
\[
 (\pi_M\bar\pi_M |t_\sigma|^2)^{J_p}=(M/\Omega)^{J_p}.
\]
We apply Proposition~\ref{d02:prop:measures} to the transported characters. The two unitary Euler products add at most $4f\log\zeta(2)$ to the logarithm, so Equation~\eqref{eq:mainamount} gives the bound since $l_\tau\ge\kappa_\tau$ and $M/\Omega>1$.

For an empty row the finite Fourier expansion and Lemma~\ref{lem:theta-bound} give a point bound
$M^{2fn}\exp(C_d(q_1n+1)^2+fn\log4)$.
Each class count has logarithm at most $x^{38}$ by Lemma~\ref{in:classes}, since $f,q_1\le x^{12}$ and $t_0\le15x^5$. We apply Cauchy--Schwarz to the $\sigma,\sigma'$ class vectors. Including $\log(G_{\rm ch}M^{4fn})\le(2f(rt_0)^2+4fn)\log M$ gives the bound $x^{40}$.
\end{proof}

\section{The Galois comparison and the Selmer bound}\label{d02:dar:rows}
The denominators of the projections involve every definite constituent at the auxiliary levels. We first identify their local parameters and compare them with the fixed source rows. For the latter we choose a single set of split primes and bound the corresponding Selmer groups in both coefficient orientations.

\subsection{The fixed source rows}
For complex conjugation $c$ we write $g^c=cgc^{-1}$ and $g^{-c}=(g^c)^{-1}$. We normalize the cyclotomic character $\chi$ to have jump $-1$. The source rank, the number of completing characters and the fixed twist at stage $j$ are
\[
 (n,t',\nu)=
 \begin{cases}
 (r,t_0,\mu_j^0) &\text{on a good row of the definite }W_m,\\
 (1,2z-1,\nu_{j,0}) &\text{on a main line }(0,z)\in\mathcal A_j .
 \end{cases}
\]
We transport the good systems by the finite identification. Since the good projector is a sum of commuting type projections, some allowed tuple retains each nonzero spherical eigenvector. Of its two primitive components over the rational primes of $M$, at least one lies away from $\ell$.

\paragraph{Source representations.}
For a good row we take the raw representation of Proposition~\ref{rd:attach}. It is de Rham above $\ell$ and unramified off $\ell M$, with the Green inertia roots at chosen $w\nmid\ell$ in the reciprocity convention of the lift. For a line we take $R^{\rm raw}=1$. In both cases, before choosing the moving label, we set
\[
 a'=(n-t')/2,\qquad \theta=(\nu^{\rm bc})^{-1}|\cdot|^{a'},\qquad
 R=R^{\rm raw}\otimes\operatorname{av}(\theta).
\]
The character $\theta$ is algebraic. Since $(R^{\rm raw})^c\simeq(R^{\rm raw})^\vee(1-n)$ and $\theta^c\theta=|\cdot|^{2a'}$, we have
\[
 R^c\simeq R^\vee(1-n+2a')=R^\vee(1-t').
\]

\paragraph{Matching and additional systems.}
We set $\psi=\operatorname{av}((\vartheta^{\rm bc})^{-1})$. At an unramified split prime of norm $q$ we write
\[
 A=(\mathfrak a^{\rm bc}\upsilon^{-n})(\varpi_w),\quad
 B=(\nu\vartheta)^{\rm bc}(\varpi_w),\quad
 F_W=Aq^{n/2},\quad F_V=Bq^{(n+t')/2}.
\]
In Equation~\eqref{eq:split} the factor $\uv^{(n+t')/2}$ of the inverse-source character cancels the bare splitting power. For a nonzero theta output we apply Equation~\eqref{eq:BCrecursion} with the double inversion on the source of Proposition~\ref{prop:splitting}. We multiply the unitary target roots by $q^{(n+t'-1)/2}/F_W$. The added string becomes $1,q,\ldots,q^{t'-1}$. On the inherited roots the ratio to the raw source normalization $q^{(n-1)/2}$ is
\[
 \frac{q^{t'/2}A}{BF_W}=\frac{q^{t'}}{F_V}.
\]
The reciprocal Hecke polynomials $P_W,P_V$ therefore satisfy
\[
 P_V(F_W^{-1}X)=P_W(q^{t'}F_V^{-1}X)
   \prod_{b=0}^{t'-1}(1-q^bX),\qquad
 q^{t'}/F_V=(\vartheta^{\rm bc})^{-1}(\varpi_w)\theta(\varpi_w).
\]
At a matching point $\chi(\operatorname{Frob}_w)=q^{-1}$ for geometric Frobenius. Applying Chebotarev and Brauer--Nesbitt to the full characteristic polynomials, we obtain
\[
 U\simeq\psi R\oplus\bigoplus_{b=0}^{t'-1}\chi^{-b}.
\]
On every constituent, including those without a matching point, the moving type has inverse determinant character $\psi$ on the source block and trivial character on its complement. Thus for an inertia element $g$ at a moving place, Lemma~\ref{d02:dar:kone} and Proposition~\ref{rd:attach} give
\[
 (U(g)-\psi(g)I)(U(g)-I)=0 .
\]

\subsection{Reduction to definite automorphic constituents}\label{d02:dar:type}
Let $K$ be a nonarchimedean local field with residue field $k$ and put
\[
 K_b=\GL_b(\OO_K),\qquad K_b^1=\ker(K_b\to\GL_b(k)).
\]
For an irreducible smooth admissible complex representation $\Pi$ of $\GL_b(K)$ we require that $\Pi^{K_b^1}$ contain a constituent of one of two finite parabolic inductions. In the first we take distinct cuspidals of separable Green label, excluding the trivial degree-one label, and a possibly empty trivial block of size $b_0$. In the second we take distinct characters $\omega_1,\omega_2$ of $k^\times$ on the determinants of blocks of sizes $b_1,b_2$. In the reciprocity convention above, let $\Omega$ denote the multiset of characters, with exponents indicating multiplicities
\[
 \Omega=
 \begin{cases}
 \displaystyle\bigsqcup_i\operatorname{Orb}_{\rm Frob}(\alpha_i)
          \sqcup\{1\}^{b_0} &\text{for Green roots }\alpha_i,\\
 \{\omega_1\}^{b_1}\sqcup\{\omega_2\}^{b_2}&\text{for the two determinant characters}.
 \end{cases}
\]
\Needspace{7\baselineskip}
\begin{lemma}[The split finite type]\label{d02:dar:kone}
The Weil--Deligne parameter $(r_\Pi,N_\Pi)$ satisfies
\[
 N_\Pi=0,\qquad r_\Pi|_{I_K}\simeq\bigoplus_{\alpha\in\Omega}\alpha .
\]
\end{lemma}
\begin{proof}
Averaging over $K_b^1$ makes passage to invariants exact. In the Iwasawa decomposition the modulus restricts to one on $P(K)\cap K_b$. Thus for a parabolic $P$ of block sizes $b_i$,
\[
 \left(\operatorname{Ind}_{P(K)}^{\GL_b(K)}\bigotimes_i\pi_i\right)^{K_b^1}
 \simeq\operatorname{Ind}_{P(k)}^{\GL_b(k)}
               \bigotimes_i\pi_i^{K_{b_i}^1}.
\]
For a supercuspidal induction with subquotient $\Pi$ we therefore have $\pi_i^{K_{b_i}^1}\ne0$ for all $i$. By the depth-zero classification of Moy--Prasad, each $\pi_i$ is the compact induction of an extension of a finite cuspidal representation to the product of the center and $K_{b_i}$.

For a nonscalar Cartan representative $t=\operatorname{diag}(\varpi^{a_i})$, we order the $a_i$ increasingly and cut at a strict gap. Across the gap
\[
 t(I+\varpi^{a_j-a_i}xE_{ij})t^{-1}=I+xE_{ij}
 \qquad (a_i<a_j,\ x\in\OO_K).
\]
The reduction therefore contains the unipotent radical of a proper parabolic. By cuspidality only the scalar coset contributes, so the invariants equal the finite cuspidal representation. In the Green and Bushnell--Henniart correspondences its Frobenius orbit gives the inertia characters with multiplicity, since the rectifier is unramified \cite[Proposition~9.4 and Theorem~9.5]{AR}.

Segments in distinct inertial classes are unlinked. By Bernstein--Zelevinsky we can therefore express $\Pi$ as a parabolic product over those classes. A class of multiplicity one contributes a supercuspidal factor.

In the finite Mackey formula a coset splitting a block across distinct classes would require a common constituent of disjoint cuspidal supports. Thus only the coset matching whole blocks by class contributes. For a repeated block of size $b$ and degree-one character $\omega$ the surviving Hom space gives
\[
 \Hom_{K_b}(\omega\circ\det,\Pi_{\rm block})\ne0
 \quad\Longrightarrow\quad
 (\Pi_{\rm block}\otimes(\omega^{-1}\circ\det))^{K_b}\ne0 ,
\]
where we extend $\omega$ to $K^\times$. This twist is spherical, so its monodromy vanishes. The same holds for supercuspidal factors, and local correspondence respects products on disjoint classes.
\end{proof}

\paragraph{The chosen and moving types.}
On the source we use the first type with $b_0=0$. At a chosen place the ambient action is right translation multiplied by $\omega(\det g)$. Thus the right types on the selected block and its complement are
\[
 \begin{array}{c|cc}
 &\text{selected block}&\text{complement}\\ \hline
 \text{chosen}&\sigma\otimes(\omega^{-1}\circ\det)&1\\
 \text{moving}&\vartheta^{-1}\circ\det&1 .
 \end{array}
\]
The chosen roots are separable and exclude $1$ by the label condition, or by nontriviality of the character in rank one. At a moving place we apply finite Frobenius reciprocity to the second type. At unmarked places without level we take hyperspecial invariants.

Let $\pi$ range over the definite constituents of Proposition~\ref{dg:input} with these types. We allow any further level at finitely many split places away from the chosen, moving and coefficient places, since the extra level commutes with both marked actions. At a coefficient place above $p$ we put $K_w=E_w$ unless the place is chosen. In the latter case $E_w=\Q_p$ by Proposition~\ref{prop:M}, and for the tame roots $\alpha$ of Lemma~\ref{d02:dar:kone} we set
\[
 a_*=\operatorname{lcm}_\alpha|\operatorname{Orb}_{\rm Frob}(\alpha)|,\qquad
 e=p^{a_*}-1,\qquad K_w=\Q_{p^{a_*}}\bigl((-p)^{1/e}\bigr),
\]
where $\Q_{p^{a_*}}/\Q_p$ is unramified. Taking the union of the roots of the fixed types makes $K_w$ independent of the auxiliary level.

\Needspace{6\baselineskip}
\begin{proposition}[Attachments at auxiliary levels]\label{rd:attach}
Each $\pi$ admits a normalized semisimple attachment $U$ with $U^c\simeq U^\vee(1-t')$. Over $K_w$ it is crystalline with labelled jumps independent of the auxiliary level.
\end{proposition}
\begin{proof}
At $p\mid q_1$ the quadratic field splits by Lemma~\ref{lem:field}. At $p=d$ we have $-1\notin\langle7\rangle=\{1,7\}$ modulo $16$, so the decomposition group excludes complex conjugation. Thus the exceptional places of $E^+$ split in $E$ even when $E/\Q$ ramifies at $p$. At unmarked nonsplit places we take the hyperspecial subgroup of the self-dual model.

The compact real group has discrete series and its discrete constituents satisfy condition $(*)$ of Labesse. Since $[E^+:\Q]>1$, Corollary~5.3 of \cite{Lab} preserves the split and unramified parameters and the infinitesimal character at each level. For rank $b'$ we write the discrete factors of the transfer as $\operatorname{Speh}(\mu_i,b_i)$ in the classification of M\oe glin and Waldspurger, with $\mu_i$ cuspidal of rank $d_i$. Conjugate duality and uniqueness of cuspidal support imply $\mu_i^{c\vee}=\mu_i$. For $0\le a<b_i$ we put
\[
 s_{ia}=(b_i-1)/2-a,\quad
 \epsilon_i\in\{0,1\},\quad \epsilon_i\equiv b'-b_i-d_i+1\pmod2,\quad
 k_{ia}=s_{ia}+(d_i-b')/2 .
\]
The fixed $\upsilon$ is unramified at finite places and conjugate self-dual since its restriction to $\A_{E^+}^\times$ is trivial on norms. For an infinitesimal exponent $z$ of $\mu_i$ and the half-integral exponent $h$ of $\upsilon$, the parity choice gives
\[
 z+s_{i0}\in\tfrac{b'-1}{2}+\Z
 \ \Longrightarrow\
 z+\epsilon_i h\in\tfrac{b'-b_i+\epsilon_i}{2}+\Z
 =\tfrac{d_i-1}{2}+\Z,\qquad k_{ia}-\epsilon_i h\in\Z .
\]
Distinctness persists, so $\Pi_i=\mu_i\upsilon^{\epsilon_i}$ is regular algebraic, conjugate self-dual and cuspidal, and $\theta_{ia}=\upsilon^{-\epsilon_i}|\cdot|^{k_{ia}}$ is algebraic.

Using geometric Frobenius and the inverse coefficient chart for the isomorphism to $\C$, we form
\begin{equation}\label{rd:raw}
 R^{\rm raw}_x=\bigoplus_{i,a}r_\iota(\Pi_i)\otimes\operatorname{av}(\theta_{ia}).
\end{equation}
For $d_i>1$ we use Theorem~2.1.1 of \cite{BLGGT} for the polarized de Rham representation and Theorems~1.1 and~1.2 of \cite{Caraiani} for compatibility away from $p$ and temperedness. For $d_i=1$ we use reciprocity. Thus the local Langlands quotient has the sum of the shifted parameters. The two powers of $\upsilon$ cancel and
\[
 (1-d_i)/2+k_{ia}=(1-b')/2+s_{ia},\qquad
 \theta_{ia}^c\theta_{i,b_i-1-a}=|\cdot|^{d_i-b'}.
\]
Pairing $a$ with $b_i-1-a$ now gives
\[
 (R_x^{\rm raw})^c\simeq (R_x^{\rm raw})^\vee(1-b').
\]
On the source the primitive type at a chosen place has supercuspidal support of rank $r$. A proper induction or a longer string would split this support, so the source has one cuspidal factor of length one.

At an unchosen coefficient place the cuspidal factors are spherical and the auxiliary twists unramified. Theorem~2.1.1(4) of \cite{BLGGT} gives crystallinity even over a ramified base. At chosen and moving places the automorphic monodromy vanishes by Lemma~\ref{d02:dar:kone}. At a chosen coefficient place Theorem~3.1 of \cite{LG} bounds the Weil monodromy blocks by the automorphic blocks, hence by one. Each orbit has length at most $r$ and
\[
 |\operatorname{Orb}_{\rm Frob}(\alpha)|\mid a_*
 \quad\Longrightarrow\quad \alpha^e=1
 \quad\Longrightarrow\quad r_\pi|_{I_{K_w}}=1 .
\]
Potential semistability and zero monodromy then give crystallinity over $K_w$.

For the target of rank $b'=n+t'$ we twist Equation~\eqref{rd:raw} by the character
\[
 \lambda=\operatorname{av}\big((\mathfrak a^{\rm bc})^{-1}\upsilon^n|\cdot|^{n/2}\big),
 \qquad \lambda(\operatorname{Frob}_w)=F_W^{-1},\qquad \lambda^c\lambda=\chi^n ,
\]
where $\mathfrak a$ denotes the target determinant character and the Frobenius formula refers to unramified split places. Thus $1-b'+n=1-t'$. For an exponent $z_i$ of $\mu_i$ the jump before normalization is
\[
 (d_i-1)/2-(z_i+\epsilon_i h)-(-\epsilon_i h+k_{ia})
       =(b'-1)/2-(z_i+s_{ia}).
\]
The fixed infinitesimal character and the common twist therefore determine the jumps. We can compute them on the matching vector, which persists at every finer level, since changing the coefficient embedding only permutes the labels. The rational augmentation spaces and graphs inherit crystallinity from the columns under left multiplication.
\end{proof}

\paragraph{Integral source rows.}
For each fixed row $R$ we take a sufficiently large coefficient ring $\OO$ containing its inertia roots, with uniformizer $\pi$ and $v(\ell)=1$. We write $\lambda_\OO(A)=v(\pi)\operatorname{length}_\OO A$ for normalized length and put
\[
 G_{\rm ch}=\prod_{w\in C}|\GL_{rt_0}(k_w)|,\qquad
 \mathfrak g=v(G_{\rm ch}).
\]
Given a lattice $T_0$, compactness bounds all its translates in a single fractional lattice. We may therefore take
\[
 T=\sum_{g\in G_E}R(g)T_0,\qquad W=T/\pi^hT,\qquad
 \mathcal H_h=\operatorname{Hom}_{G_E}(W,W^{Dc})\quad(h\ge1),
\]
where $W^D$ denotes the Tate dual and $W^{Dc}$ its conjugate.

\Needspace{12\baselineskip}
At each chosen $w\nmid\ell$ of norm $q$ we fix a tame generator $g_w$. Among these places we choose a primitive one for the row $R$. There we set $\gamma_*=g_w^{(q^n-1)/(q-1)}$.

\begin{lemma}[Integral row estimates]\label{d02:dar:rigid}
For every chosen $w\nmid\ell$ and $g\in\{g_w,g_w^{-c}\}$,
\[
 \OO[R(G_E)]=\operatorname{End}_\OO(T),\qquad \lambda_\OO(\mathcal H_h)\le\mathfrak g,\qquad
 v\big(\det(R(g)-I)\big)\le n\mathfrak g .
\]
\end{lemma}
\begin{proof}
At a place of norm $q$ the normalizing twist has order dividing $q_2\mid q-1$. In rank $r$ an allowed root has order not dividing $q_2$, so its twist is nontrivial. On a line the exponent of the character of order $q_2$ is $\pm j$, $1\le j\le m$. Thus every eigenvalue $\alpha$ of $R(g_w)$ has order $d_\alpha>1$ with
\[
 d_\alpha\mid q^i-1\mid G_{\rm ch}\quad(\text{some }1\le i\le r),\qquad
 \prod_{\substack{\beta^{d_\alpha}=1\\\beta\ne1}}(1-\beta)=d_\alpha .
\]
Since each factor is integral, polarization and $\chi(g_w)=1$ give, for either choice of $g$,
\[
 v(\det(R(g)-I))=\sum_{\alpha} v(1-\alpha)
 \le\sum_\alpha v(d_\alpha)\le n\mathfrak g .
\]

At the primitive place in rank $r$ we write the inertia root before and after twisting as $\beta^a$ and $\beta^{a+b}$ for a primitive root $\beta$ of order $Q=q^r-1$. Since $q_2^2\mid q-1$,
\[
 (a,Q)=1,\qquad Q/q_2\mid b,\qquad
 \prod_{\rho\mid Q,\ \rho\ \mathrm{prime}}\rho\mid b
 \ \Longrightarrow\ (a+b,Q)=1 .
\]
All $q$-conjugates therefore take the same value $\zeta$ of order $q-1$ on $\gamma_*$. On a line $\gamma_*=g_w$ and the exponent $\pm j$ gives $\operatorname{ord}(\zeta)=q_2/(q_2,j)\ge q_2/m$. Since $2^{s+6}3^{s+6}\mid q_2$ and $m(4r+2)<2^s=m^{22}$, the prime-to-$\ell$ part of that order exceeds $4r+2$ in both cases. Thus
\[
 R(\gamma_*)=R(\gamma_*^{-c})=\zeta I,\qquad
 \zeta^{b'\ell^a}-1\in\OO^\times
 \quad(1\le b'\le4r+2,\ a\ge0).
\]

To obtain the matrix units at the primitive place we first check that reduction preserves the $q$-orbit. For $n=r=3^u$ and $\ell\ne3$, successive differences of cubes give
\[
 v_3(q^{3^j}-1)=v_3(q-1)+j,\qquad
 \operatorname{ord}_{3^{v_3(q-1)+u}}(q)=r .
\]
For $\ell=3$ the integer $q^{2r/3}+q^{r/3}+1$ exceeds $3$ and has $3$-valuation one. Any other prime divisor divides $q^r-1$ but not $q^{r/3}-1$, so the order of $q$ modulo that divisor is $r$. In either case the prime-to-$\ell$ part of the root order retains the entire orbit.

We number the inertia lines in the order of arithmetic Frobenius $F$. For their eigenvalues $\alpha_i$ the differences $\alpha_i-\alpha_j$ are units when $i\ne j$. Thus in a basis of the lines we have
\[
 e_i=\prod_{j\ne i}\frac{R(g_w)-\alpha_j I}{\alpha_i-\alpha_j},\qquad
 Fe_iF^{-1}=e_{i+1},\qquad e_jF^{j-i}e_i\in\OO^\times E_{ji}.
\]
This proves the span assertion, immediate for $n=1$. Since $F$ permutes the lines cyclically, $F^n$ acts on $T$ by a unit $\alpha_0$. On $T^{Dc}$ it acts by $q^{nt'}\alpha_0$ by polarization, whence
\[
 (q^{nt'}-1)\mathcal H_h=0,\qquad
 \mathcal H_h[\pi]\hookrightarrow
 \Hom_{G_E}(W/\pi W,W^{Dc}/\pi W^{Dc}),\quad
 A\longmapsto\pi^{1-h}A\bmod\pi .
\]
By the matrix span and Schur's lemma the residual Hom space has dimension at most one. Thus $\mathcal H_h$ is cyclic or zero, and $q^{nt'}-1\mid G_{\rm ch}$ gives $\lambda_\OO(\mathcal H_h)\le\mathfrak g$.
\end{proof}

\subsection{A common finite descent}\label{rev:descent}
For $w\mid\ell$ and $V=T[1/\ell]$ we put
\[
 Z_w=\{z\in Z^1(E_w,T):[z]\in H_f^1(E_w,V)\},\qquad Z_{w,V}=Z_w[1/\ell].
\]
Finitely many evaluations separate rational cocycles and continuity bounds their images. Thus $Z_w$ is a lattice, saturated among integral functions. For a basis $z_1,\ldots,z_d$ we choose coordinate evaluations $e_i$ independent on the reduction, since any combination vanishing modulo $\pi$ at all arguments belongs to $\pi Z_w$. Hence
\[
 A=(e_i(z_j))_{i,j}\in\GL_d(\OO),\qquad
 z=\sum_j z_j\big(A^{-1}(e_i(z))_i\big)_j \quad(z\in Z_w).
\]

We impose these equations at each torsion depth and on $V/T$. A rational cocycle reduces to a function killed by $\pi^h$ exactly when its $\pi^h$ multiple takes values in $T$. It follows that
\[
 \operatorname{im}(Z_{w,V})[\pi^h]=\pi^{-h}Z_w/Z_w\simeq Z_w/\pi^h Z_w .
\]
Every coboundary lifts by lifting its defining vector to $V$, or to $T$ at finite depth. After subtracting this lift, the equations describe precisely the images of integral finite classes. Thus division of values by $\pi$ on cocycles divisible by $\pi$ respects the condition at the preceding depth even when there are local invariants.

Let $j_-(\sigma)$ count the negative jumps. Since paired jumps at $\sigma,\bar\sigma$ sum to $t'-1\ge0$, at most one is negative. Adding the coboundary dimension to the Bloch--Kato dimension formula, we find
\[
 \begin{aligned}
 \operatorname{rank}Z_w
 &=\dim H^0(E_w,V)+\sum_{\sigma\mid w}j_-(\sigma)+n-\dim H^0(E_w,V)\\
 &=n+\sum_{\sigma\mid w}j_-(\sigma),\qquad
 \sum_{w\mid\ell}\operatorname{rank} Z_w\le n\bigl(\#\{w\mid\ell\}+f\bigr).
 \end{aligned}
\]

\paragraph{The auxiliary conditions.}
We take all the rows of Proposition~\ref{rd:attach} in both orientations. We choose $H,N$ and enlarge the residue field $k$ by an unramified extension so that
\[
 N>H>1+(4f+3)r\mathfrak g,\qquad e_H=\operatorname{ord}_\pi(\ell^H),\qquad |k|>2re_H+1 .
\]
We seek a common set $\mathcal J$ of split primes away from $\ell MN_{\rm lev}$ with first member $P_0$. For each $v\in\mathcal J$ we require an anticyclotomic character $h_v$ modulo $\ell^N$ ramified only at $v,\bar v$. On tame generators $\gamma_u$ and arithmetic Frobenii $\varphi_u$ we prescribe
\[
 q_u\equiv1\bmod\ell^N,\quad h_v|_{G_{E_w}}=0\ (w\mid\ell),\quad
 h_v(\gamma_u)=\delta_{uv},\quad h_v(\varphi_u)=\delta_{vP_0}\ (u\ne P_0).
\]
At $P_0$ we approximate the fixed tame generator at a chosen place to any prescribed finite precision. For the row $T$ we impose the two relations
\[
 z(\gamma_v)=s_{v,T}z(\varphi_v),\qquad
 z(\gamma_v^{-c})=s_{v,T}z(\varphi_v^{-c})
\]
with integral slopes and $s_{P_0,T}=0$. We allow a nonzero slope only when both Frobenius actions are trivial modulo $\ell^H$.

\Needspace{18\baselineskip}
For $1\le h\le e_H$ we use cocycles in $T/\pi^hT$, finite above $\ell$, unrestricted at $M$ away from $\ell$ and unramified elsewhere outside the auxiliary pairs. Each class has a unique representative with $z(\gamma_*)=0$ since $\zeta-1$ is a unit. At depth $\ell^H$ we use the least nonnegative representatives of the $h_v(g)$ and replace $R(g)$ in the cocycle equations by
\[
 \psi_X(g)R(g)=\prod_v(1+X_v)^{h_v(g)}R(g).
\]
After releasing the two inertia conditions at $P_0$ we adjoin $\ell^H I$ to the relation matrix. We write $D_T$ for a maximal minor of this augmented matrix.

\Needspace{7\baselineskip}
\begin{proposition}[Common primes and row minors]\label{d02:dar:bounded}
There is a common $\mathcal J$ of size bounded independently of $N$ with slopes and minors satisfying
\[
 v(D_T(0))\le b_T=(4f+3)n\mathfrak g \qquad\text{for every row }T.
\]
\end{proposition}
\begin{proof}
For a finite conjugation-stable set $B$ away from $\ell$ we choose a conjugation-stable set $T'$ disjoint from $B$, containing the coefficient places and generating the class group. We may include further specified places off $B$. The extension
\[
 E'=E\bigl(\mu_{\ell^N},(\OO_{E,T'}^\times)^{1/\ell^N}\bigr)
\]
is finite and unramified outside $T'$. Hence the closed normal subgroup generated by inertia at $B$ fixes $E'$.

By Chebotarev we approximate any element of this subgroup in a given finite quotient by arithmetic Frobenius at a new split prime $P$ fixing $E'$. We choose the prolongation to fix the representative and avoid the ramified primes and any other finite set. Degree-one primes suffice since the others have density zero. In particular
\[
 q_P\equiv1\bmod\ell^N,\qquad
 \im(\OO_{E,T'}^\times\to k_P^\times)\subset (k_P^\times)^{\ell^N}.
\]
Since $T'$ generates the class group, we can write each idele as $a x$ with $a\in E^\times$ and $x$ a unit outside $T'$. Two such $x$ differ by a $T'$-unit. Thus any surjection $\lambda_P:k_P^\times\to\Z/\ell^N$ defines an idele class character by $a x\mapsto\lambda_P(x_P\bmod P)$.

Composing with $x\mapsto x/\bar x$ and applying reciprocity, we obtain $h_P$. We normalize $\gamma_P$ and adjust $\varphi_P$ by inertia, which acts trivially on the prescribed finite quotient. Then
\[
 h_P|_{G_{E_w}}=0\ (w\in T'),\qquad h_P(\gamma_P)=1,\qquad h_P(\varphi_P)=0 .
\]
For $P_0$ we approximate a common chosen tame generator $g_0$ away from $\ell$, including all rows and conjugates modulo $\ell^H$ and all finite character tests. Thereafter $B$ contains the chosen pairs away from $\ell$ and the first pair. We include all other earlier pairs in $T'$ and prescribe $h_{P_0}(\varphi_P)=1$ and $h_v(\varphi_P)=0$ for the other old characters.

\paragraph{Local relations and descent.}
At an eligible new pair let $C_h$ allow ramification there while retaining all earlier relations. The slope rule makes these relations independent of the cocycle representative. We write
\[
 A z=(z(\gamma_P),z(\gamma_P^{-c})),\qquad
 B'z=(z(\varphi_P),z(\varphi_P^{-c})).
\]
Thus $\ker A$ is the old module, finite by the presentation below. For all but at most $2n$ residues of $u$, the new module satisfies
\[
 \operatorname{length}\ker(uA-B')\le
 \operatorname{length}\{z\in\ker A:B'z\in A(C_h)\}.
\]
We put $C'=\sum_u\ker(uA-B')$, so $B'C'\subset AC'$. Let $p:\Lambda\to AC'$ be reduction on the inverse image in $\OO^{2n}$. Since $\Lambda$ is free, we lift first $p$ through $A$ and then $B'\sigma$ through $p$,
\[
 A\sigma=p,\qquad pV=B'\sigma,\qquad (uA-B')\sigma=p(uI-V).
\]
For $u$ outside the roots of the residual characteristic polynomial of $V$, $uI-V$ is invertible. Since $\Lambda$ has rank $2n$, at most $2n$ residues fail this test. On $C'$ the map $uA-B'$ therefore has image $AC'$, and
\[
 \operatorname{length}\ker(uA-B')
 =\operatorname{length} C'-\operatorname{length}AC'
 =\operatorname{length}\ker(A|_{C'}).
\]
For $z$ in the last kernel, $B'z\in AC'\subset A(C_h)$, proving the inequality.

Since $|k|>2re_H+1$, we can choose a unit $u$ simultaneously at all depths of this row. If $B'(\ker A)\not\subset A(C_h)$ at some depth, we add $P$ with slope $u^{-1}$ on this row and zero on the others. The sum of the ordinary lengths over all rows and depths decreases strictly, and its initial value is independent of $N$ since the first pair is unramified. After a bounded number of primes we thus have, at every eligible pair and depth,
\[
 z\in\ker A\quad\Longrightarrow\quad
 \exists\,z'\in C_h,\qquad Az'=B'z .
\]

\paragraph{The dual bound at termination.}
Fix a row and a depth for which some $z$ takes a primitive value in $W$. We represent a dual Selmer class by $y$ satisfying the exact local annihilator conditions and $y(\gamma_*)=0$. For $[g,t]=gtg^{-1}t^{-1}$ let $U_1$ be the closed normal subgroup generated by
\[
 [g,\gamma_*],\quad[g,\gamma_*^c]\qquad(g\in G_E).
\]
The two row actions, their conjugates and $\chi$ are trivial on $U_1$, so both restrictions are additive. By the cocycle rule
\[
 z([g,\gamma_*])=(1-\zeta)z(g),\qquad
 R(g)z(t)=z(gt)-z(g).
\]
The $\OO$-span of $z(G_E)$ is stable and contains a primitive vector. Since $1-\zeta$ is a unit, the matrix span in Lemma~\ref{d02:dar:rigid} gives $\langle z(U_1)\rangle_\OO=W$. We form the biadditive pairing
\[
 \Psi(u,v)=\langle z(u),y(v)\rangle
             -\langle z(v^c),y(u^c)\rangle,\qquad u,v\in U_1 ,
\]
with the Tate pairing into $(\mathcal O/\pi^h)(1)$.

For $u\in U_1$ the target $\gamma_{P_0}u$ belongs to the prescribed normal subgroup, acts trivially on the two rows modulo $\ell^H$ and has the required old character values. We approximate it at a new prime $P$ in the finite quotient recording $z,y$ and their conjugates. Both classes vanish on the first inertia pair since the unramified conditions are exact annihilators. Thus their Frobenius values at the new pair equal their values on $u,u^{-c}$.

For $Az'=B'z$ the only terms of global reciprocity for $z'\cup y$ occur at $P,\bar P$. The local invariant pairs the inertial value of $z'$ with the unramified Frobenius value of $y$ up to the unit fixed by the tame generator. Conjugation inverts the roots of unity, while inverting both transported generators leaves the bilinear expression unchanged. Applying finite duality to all multiples of $y$ with the additive character from a generator of the inverse different gives
\[
 \begin{aligned}
 0&=\langle z'(\gamma_P),y(\varphi_P)\rangle
      -\langle z'(\gamma_P^{-c}),y(\varphi_P^{-c})\rangle\\
  &=\langle z(u),y(u)\rangle-\langle z(u^c),y(u^c)\rangle=\Psi(u,u).
 \end{aligned}
\]
Thus $\Psi$ is alternating. Conjugating one argument by $\gamma_*$ and interchanging the two arguments gives
\[
 \zeta\Psi(u,v)=-\zeta^{-1}\Psi(v,u)=\zeta^{-1}\Psi(u,v),
 \qquad \zeta-\zeta^{-1}\in\OO^\times .
\]
Hence $\Psi=0$. For any relation $\sum_i a_i z(u_i)=0$ and every $v\in U_1$,
\[
 \left\langle z(v^c),\sum_i a_i y(u_i^c)\right\rangle
 =\left\langle\sum_i a_i z(u_i),y(v)\right\rangle=0 .
\]
Since $z(U_1)$ spans $W$, the assignment $z(u)\mapsto y(u^c)$ defines a linear map $W\to W^{Dc}$, equivariant by conjugation. If it vanishes, $y([g,\gamma_*])=(1-\zeta^{-1})y(g)=0$ for every $g$. The dual Selmer group therefore embeds in $\mathcal H_h$.

Let $\mathcal S_h$ and $\mathcal S_h^D$ denote the Selmer groups for the local conditions $L_w$ and their exact annihilators. Both global invariant groups vanish by the scalar action. The Greenberg--Wiles formula gives
\[
 \frac{\#\mathcal S_h}{\#\mathcal S_h^D}=\prod_w c_w,\qquad
 c_w=\frac{\#L_w}{\#H^0(E_w,W)},\qquad
 \prod_{w\mid\infty}c_w=(\#W)^{-f},\quad
 \prod_{w\mid\ell}c_w\le(\#W)^f ,
\]
where the last inequality follows from the rank bound on $Z_w$ after division by coboundaries. At unramified places $c_w=1$. The same holds at nonzero slopes, since $q_v\equiv1\bmod\ell^N$ leaves the Frobenius value free and the slope determines inertia. At $w\mid M$, $w\nmid\ell$, local duality and the Euler characteristic give $c_w=\#H^0(E_w,W^D)$. Applying Smith reduction to the inertia operators in Lemma~\ref{d02:dar:rigid}, we obtain
\[
 \lambda_\OO(\mathcal S_h)
 \le\lambda_\OO(\mathcal H_h)+\sum_{w\mid M,\ w\nmid\ell}
    \lambda_\OO\big(H^0(E_w,W^D)\big)
 \le(4fn+1)\mathfrak g .
\]
If no primitive value occurs, saturation identifies $\mathcal S_h$ with $\mathcal S_{h-1}$ by division by $\pi$. Induction from depth zero gives the bound at every depth.

\paragraph{Finite presentation and release of conditions.}
On the common kernel of the $h_v$ and the torsion action the cocycle condition for $\psi_X R$ reduces to additivity. By class field theory the maximal abelian quotient there of exponent dividing $\ell^H$ unramified outside the allowed places is finite. Its kernel is normal in $G_E$, and all solutions factor through the resulting finite quotient.

Thus finitely many columns suffice. Noetherianity over $\OO[X]$ reduces the relations to finitely many rows, also at earlier untwisted depths. If $A(X)$ is the resulting matrix with $s$ columns, Smith reduction at a specialization gives
\[
 \operatorname{length}_{\rm norm}\ker(A(X)\bmod\ell^H)
=\min_{|I|=s}v\left(\det\left[\begin{array}{c}A(X)\\ \ell^H I_s\end{array}\right]_{\!I}\right)
\]
with the subscript selecting rows before taking determinants.

At the origin we release the first two inertia conditions. Since $\varphi\gamma=\gamma^{q_{P_0}}\varphi$ and $q_{P_0}\equiv1\bmod\ell^N$, the two extra values lie in the kernels of $R(g)-I$ for $g=g_0,g_0^{-c}$ modulo $\ell^H$. Thus for a minimizing minor, Lemma~\ref{d02:dar:rigid} gives
\[
 v(D_T(0))\le(4fn+1)\mathfrak g+2n\mathfrak g
 \le(4f+3)n\mathfrak g=b_T .
\]

For Section~\ref{d02:dar:spec} we also need the cost of releasing the other relations. We take $X_{P_0}=y$, $X_v=s_{v,T}y$ for $v\ne P_0$, where $v(y)\ge\lambda$, $0<\lambda\le1$ and $N\lambda\ge H$. In the geometric sum of length $\ell^N$ in $1+X_v$ we have
\[
 v\left(\binom{\ell^N}{j}X_v^{j-1}\right)
 \ge N-v(j)+(j-1)\lambda\ge N\lambda .
\]
Thus $\psi_X$ is multiplicative modulo $\ell^H$. At a remaining pair write $g,\gamma$ for either Frobenius and inertia pair and $s=s_{v,T}$. For the inverse conjugate we use $q_v^{-1}\equiv1\bmod\ell^N$. In both cases the tame relation gives
\[
 \begin{aligned}
 ((1+y)R(g)-I)z(\gamma)&=sy z(g),\\
 ((1+y)R(g)-I)(z(\gamma)-sz(g))&=s(1+y)(I-R(g))z(g)=0 .
 \end{aligned}
\]
The last equality follows from the slope rule. Hence the differences $z(\gamma)-sz(g)$ embed the quotient by the remaining relations into the direct sum of the indicated kernels. At genuine roots division by $\ell^H$ identifies the finite module with the $\ell^H$-torsion of the divisible module by the local coordinate equations.
\end{proof}

\Needspace{20\baselineskip}
\subsection{Local support on the whole type space}\label{d02:sec:window}
We fix the chosen labels before raising the level away from $M\ell Q$, separately for each distinguished eigensystem if necessary. We extend the weights by conjugation and put $\epsilon_\sigma=1$ on $\Phi$, $-1$ on $\bar\Phi$. With $h_2=r^8$ we count jumps $u$ with multiplicity in the ranges
\[
 N_{\rm far}=\#\{|u|>2h_2^2\},\qquad
 N_{\rm mid}=\#\{\Delta/4\le |u|\le2m\Delta\}.
\]
At a chosen coefficient place we fix a tame generator and let $P$ be the product of the minimal polynomials over $\Q_\ell$ of its distinct inertia roots on these types.

\Needspace{9\baselineskip}
\begin{lemma}\label{d02:lem:weights}
At every auxiliary level,
\[
 (N_{\rm far},N_{\rm mid})=
 \begin{cases}(k-1,m)&\text{on a good row},\\ (1,0)&\text{on a main line}.\end{cases}
\]
The remaining jumps are $0,\ldots,t'-1$. On the full type space $P$ annihilates the tame generator and $\deg P\le(r+t_0)r$.
\end{lemma}
\begin{proof}
For the good row the exponents $\lambda_q=\varsigma_{q,\tau}$
of Sections~\ref{sec:good}--\ref{sec:proofA} give raw jumps $(r-1)/2-\epsilon_\sigma\lambda_q$.
The exponent of the normalizing character is
$(r-t_0)/2+\epsilon_\sigma w_{j,\tau}$. Thus the required multiset is
\[
 u_q=(t_0-1)/2-\epsilon_\sigma(\lambda_q+w_{j,\tau}),\quad
 \lambda_q=
 \begin{cases}
 k/2-1-q&0\le q<k-1,\\
 -\kappa_\tau-(a+1)\Delta&q=k-1+a,\ 0\le a<m .
 \end{cases}
\]
Since $\kappa_\tau\ge xb/x_1$ eventually exceeds every fixed power of $x$, the two ranges give
\[
 \begin{array}{ll}
 q<k-1:& |\epsilon_\sigma u_q+w_{j,\tau}|\le(t_0-1)/2+k/2<t_0,\quad |u_q|>2h_2^2,\\
 q=k-1+a:&\lambda_q+w_{j,\tau}=(2j-2a-1)h_2,\quad
 h_2\le|\lambda_q+w_{j,\tau}|\le(2m-1)h_2 .
 \end{array}
\]
Thus $\Delta/4\le|u_q|\le2m\Delta$ for the last $m\le\lfloor rm/k\rfloor$ jumps. For a main line we have $c_\tau=w_{j,\tau}-d'_j$ and
\[
 u=z-1-\epsilon_\sigma c_\tau,\qquad
 |\epsilon_\sigma u+w_{j,\tau}|\le z-1+t_0-r<t_0,\qquad |u|>2h_2^2.
\]
The characters $\chi^{-b}$ contribute the jumps $0\le b<t'$. Proposition~\ref{rd:attach} extends the multiset from the matching vector to every constituent.

At $\ell\mid M$ the twist is locally trivial. By Lemma~\ref{d02:dar:kone} the monodromy vanishes and every inertia root satisfies $\alpha^{\ell^j-1}=1$ for some $j\le r$. Thus
\[
 P(X)=\prod_\alpha\operatorname{minpol}_{\Q_\ell}(\alpha;X)\in\Z_\ell[X],\qquad
 \deg P=\sum_\alpha[\Q_\ell(\alpha):\Q_\ell]\le(r+t_0)r .
\]
At the conjugate place we replace each $\alpha$ by $\alpha^{-1}$. The rational conditions persist under sums and changes of stable lattice since left multiplication acts columnwise.
\end{proof}

\section{Joint local lengths}\label{dc:lengths}
\begingroup
\providecommand{\XX}{\mathcal X}
\providecommand{\LL}{\mathcal L}
\providecommand{\MM}{\mathcal M}
\providecommand{\FF}{\mathcal F}
\providecommand{\nlen}{\operatorname{nlen}}
\providecommand{\ord}{\operatorname{ord}}
\providecommand{\coker}{\operatorname{coker}}
\providecommand{\rk}{\operatorname{rank}}
\providecommand{\sat}{\operatorname{sat}}
\providecommand{\ct}{\operatorname{cont}}
\providecommand{\Q}{\mathbf Q}
\providecommand{\Z}{\mathbf Z}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\E}{\mathcal E}
\providecommand{\up}{\mathord{\uparrow}}
\providecommand{\dn}{\mathord{\downarrow}}
\providecommand{\frob}{\varphi}
At each prime we bound the length of the joint image of the local pairings on the relation module. We sum these bounds over the rows with the multiplicities in the determinant. Throughout we use the sparse set $B$ of embeddings from the proof of Proposition~\ref{prop:B}.

We write $p=\ell$ and normalize the valuation by $v(p)=1$. For a uniformizer $\pi$ of $\OO$ and a finite module $M'$ we put
\[
 \nlen=v(\pi)\operatorname{length}_{\OO},\qquad \mu(M')=\dim_{\OO/\pi}M'/\pi M' .
\]
We use the parameters
\[
 a=xb,\quad L=\log b\asymp x^\varepsilon,\quad G=xb/x_1,\quad
 R_*=b/G,\quad \log x_1\asymp L^{1/6},\quad
 m\asymp x^{1/2},\quad r,k\asymp x^5.
\]
Let $N\le6r$ denote the rank of a full row and put $h_2=r^8$, $t_0=5r$. We choose $W=O(mh_2+t_0+1)$ large enough for the middle jumps, the offsets from $b,G$ and the unit and dual shifts.

\paragraph{Localization at a residual system.}\label{rd:packet}
We fix a coefficient orientation and a distinguished eigenvalue $\lambda$. At each auxiliary level we form the closed integral scalar Hecke order $\mathbb T$ using the split places unmarked at both levels. The residual packet consists of the systems congruent to $\lambda$ on this order.

Polynomial interpolation separates these residual maps. For a lift $x$ of the packet indicator put $f(x)=3x^2-2x^3$. Since
\[
 f(x)-x=x(1-x)(2x-1),\qquad
 f(x)(1-f(x))=x^2(1-x)^2(3-2x)(1+2x),
\]
iteration squares the error ideal. Completeness of the finite order gives the idempotent $A_\lambda=\lim_j f^{\circ j}(x)\in\mathbb T$.

By Chebotarev the degree-one primes outside the omitted set realize every conjugacy class in each finite quotient of $G_E$ and split over $E^+$. Equality of all residual characteristic coefficients therefore gives equal global semisimplifications by Brauer--Nesbitt. Restricting a composition series and refining it preserves the local factors with multiplicity.

We use all coordinates $x$ of $A_\lambda$, including the nonmatching systems, to define
\[
 a_{\rm aug}(g)=(U_x(g)-1)_x,\qquad I=\sum_{g\in G_E}\OO\,a_{\rm aug}(g).
\]
By semisimplicity on the columns, take a rational equivariant retraction $r$ onto $I[1/p]$. For the tuple $\mathbf1$ of identities and $v_0=r(\mathbf1)$,
\[
 a_{\rm aug}(g)=r((g-1)\mathbf1)=(g-1)v_0,\qquad
 ga_{\rm aug}(h)=a_{\rm aug}(gh)-a_{\rm aug}(g).
\]
We form the matching set, evaluation kernel and intermediate relations on this packet, so all functionals act on $I$ itself.

For a main lattice or a completing slot $S$ put $Y=S^\vee(1)$. At $w\mid p$ let $\mathcal T$ be the joint image in the dual of the integral finite tests $\eta\in H_f^1(E_w,Y)$ of the maps
\[
 \eta\longmapsto\operatorname{inv}_w(F(a_{\rm aug})\cup\bar\eta),
 \qquad F:I\longrightarrow S/\pi^h S
\]
as $F$ ranges over the equivariant relation maps at this depth. We include the main kernel at zero and each intermediate character restriction before imposing the subsequent auxiliary relations of Section~\ref{dc:relations}. For an upper bound we may allow all equivariant maps.

Let $\mathscr L_{T,p},\mathscr L_{e,p}$ bound the sums of the respective normalized lengths over $w\mid p$, uniformly in the depth, distinguished system, raised level and coefficient orientation. For a complete row put
\[
 \mathscr L_{\rm row,p}=\mathscr L_{T,p}+\sum_{0\le e<t'}\mathscr L_{e,p} .
\]
At each stage we use indices $(j,r)$ for the good rows and $(\alpha,1)$ for the main occurrences. We shall prove
\begin{equation}\label{d02:eq:cup}
 \mathfrak L_p=\sum_{j=1}^m\mathscr L_{j,r,p}
 +2\sum_{j=1}^m\sum_{\alpha\in\mathcal A_j}\mathscr L_{\alpha,1,p},
 \qquad \sum_p\mathfrak L_p\log p=o(faL^3).
\end{equation}
Here $\sum_j|\mathcal A_j|=mk/2$. The factor two comes from the determinant exponent in Equation~\eqref{d02:dar:chainratio}.

\paragraph{The finite condition.}
Let $A_h,B_h$ denote the images of the two integral finite conditions in $H^1(E_w,S/\pi^h)$ and its finite Tate dual, respectively. They are orthogonal by rational duality since integral $H^2$ with twist one is torsion free. To prove that each is the full annihilator of the other we compute
\[
 \operatorname{length}A_h=h\dim H^1_f(E_w,S[1/p])+\operatorname{length}H^1(E_w,S)[\pi^h] .
\]
Replacing the cohomology group in the dimension by $H^0$ gives the length of the finite invariants.

The two de Rham tangent dimensions sum to $[E_w:\Q_p]\rank S$. By the local Euler characteristic formula,
\[
 \operatorname{length}A_h+\operatorname{length}B_h =\operatorname{length}H^1(E_w,S/\pi^h) .
\]
Thus $A_h=B_h^\perp$. The kernel of the map to test functionals therefore consists precisely of the classes satisfying the finite condition.

Integral coboundaries lift at every depth. For $S=\OO(-e)$, integral finite cocycles restrict to zero on $\ker\chi_{\rm cyc}$ if $e>0$ (the rational finite space vanishes), and on inertia if $e=0$. The joint image bounds the cost of either restriction by $\mathscr L_{e,p}$ even for distinct individual annihilators.

\subsection{Ordinary lifts on the common graph}\label{du:source}

We fix $w\mid p$. For a finite family of relation maps we form the graphs and their dual fiber product
\[
 P_F=\{(i,s)\in I\oplus S:s\equiv F(i)\pmod{\pi^h S}\},\qquad
 \mathscr P:\XX=\prod\nolimits_Y P_F^\vee(1)\longrightarrow Y .
\]
The projections dual to $s\mapsto(0,\pi^h s)$ agree on the fiber product. For any lift $\tilde F(i)$ of $F(i)$ we have in $P_F$
\[
 (\pi^hi,0)=\pi^h(i,\tilde F(i))-(0,\pi^h\tilde F(i)).
\]
Evaluation modulo $\pi^h$ thus gives $-F^\vee\mathscr P$. Its cup with $a_{\rm aug}$ vanishes by the rational coboundary formula on $I$ and torsion-freeness of $H^2(E_w,\OO(1))$. An ordinary integral lift to $\XX$ of $p^A\eta$ therefore kills all its test values. Only $\eta$ needs to be finite.

For torsion tests we pull back the functionals along a free presentation of rank $s$. This pullback is injective. We represent the generators by crystalline extensions and extend the cochains and cut data linearly. If the functionals have exponent at most $p^B$ and vanish on $p^A$ times a saturated submodule of corank $d$, an adapted basis bounds the normalized length of their span by
\[
 (s-d)A+dB\le sA+dB .
\]

\paragraph{Transport between cuts.}
For $T=\XX,Y$ let $\mathcal I_c(T)$ be the error submodule at the cut $c$. We require the allowed cyclotomic coordinates to contain these errors and cyclic Frobenius to contract the errors in the kernel of $\mathscr P$. We work in a chart where closed integral pairs represent ordinary classes. For an arc $c\to d$ with Frobenius transport $\Phi$ and cyclotomic generator $\gamma$ we take coordinates $(A_{cd},B_c)$ of $p^{r_0}\eta$ satisfying
\[
 \mathscr P\mathcal I_d(\XX)\supset p^{r_0}\mathcal I_d(Y),\qquad
 (\gamma-1)A_{cd}=\Phi B_c-B_d .
\]
Suppose the solutions of $(\gamma-1)t=B_c$ for allowed coordinates, after scaling by $p^\sigma$ and transport, are linear and functorial modulo end errors. For the transported solution $z_c^T$ and its target correction $v_d$ we thus have
\[
 (\gamma-1)z_c^T\equiv p^\sigma\Phi B_c\pmod{\mathcal I_d(T)},\qquad
 v_d=z_c^Y-p^\sigma A_{cd},\qquad
 (\gamma-1)v_d\equiv p^\sigma B_d\pmod{\mathcal I_d(Y)}.
\]
We take common exponents over all arcs. At each end suppose $p^{A_o}v_d$ admits an integral lift $w_d$ with $(\gamma-1)w_d$ allowed.

\Needspace{6\baselineskip}
\begin{lemma}[Gluing on a Frobenius cycle]\label{du:glue}
The class $p^{A_o+2\sigma+3r_0}\eta$ lifts to $H^1(E_w,\XX)$.
\end{lemma}
\begin{proof}
We choose the $w_d$ first. By the congruence for $v_d$ we can take $\epsilon_d\in\mathcal I_d(\XX)$ with
\[
 \mathscr P\epsilon_d=p^{r_0}\big(\mathscr P(\gamma-1)w_d-p^{A_o+\sigma}B_d\big).
\]
For $W_d=p^{r_0}w_d$ and $B'_d=(\gamma-1)W_d-\epsilon_d$ we then have $\mathscr P B'_d=p^{A_o+\sigma+r_0}B_d$. Transporting the solution for $B'_c$ to $z_c^\XX$, we set
\[
 \widetilde A_{cd}=z_c^\XX-p^\sigma W_d,\qquad
 \widetilde B_c=p^\sigma B'_c
\]
By functoriality the pair projects to $p^{A_o+2\sigma+r_0}(A_{cd},B_c)$ modulo errors in the first coordinate and exactly in the second. Its defect satisfies
\[
 (\gamma-1)\widetilde A_{cd}-\Phi\widetilde B_c+\widetilde B_d
 =(\gamma-1)z_c^\XX-p^\sigma\Phi B'_c-p^\sigma\epsilon_d\in\mathcal I_d(\XX).
\]
We multiply by $p^{r_0}$ and correct the first projection in the error submodule. For the remaining kernel defect $e$, contraction of cyclic Frobenius $\mathcal P$ gives
\[
 (1-\mathcal P)\sum_{n\ge0}\mathcal P^ne=e .
\]
Subtracting the sum from the second coordinate closes the pair without changing its projection. Including the initial $p^{r_0}$ gives the exponent $A_o+2\sigma+3r_0$.
\end{proof}

\Needspace{20\baselineskip}
\subsection{Unramified cuts and horizontal coordinates}

Let $p$ be an unchosen odd prime unramified in $E$ and $k_w$ the residue field at $w\mid p$. Let $\Gamma$ be the cyclotomic group and $\gamma$ a generator of its pro-$p$ part. For the full parameter $\mu$ we put
\[
 A^+=W(k_w)[[\mu]],\qquad A=(A^+[1/\mu])^\wedge_p,\qquad
 q=\varphi(\mu)/\mu,\qquad u=\chi_{\rm cyc}(\gamma)\in1+p\Z_p .
\]
We let $T$ range over the lattices of Proposition~\ref{rd:attach}, the graphs and kernels of Section~\ref{du:source}, their duals and the integral finite test extensions. We write $D(T)$ for the \'etale module and $N_\tau$ for the $\tau$-component of the Wach module $N(T)$. For the decreasing filtration let $m_{\tau,j}$ denote the multiplicity of the jump $j$ at the label of $\theta\circ\varphi^{-1}$.

\Needspace{7\baselineskip}
\begin{proposition}[Integral Wach comparison]\label{du:input}
Each $N_\tau$ is free over $\OO[[\mu]]$, with
\[
 A\otimes_{A^+}N(T)=D(T),\qquad
 \Gamma|_{N_\tau/\mu N_\tau}=1,\qquad
 \det(X-\gamma\mid N_\tau/qN_\tau)=\prod_j(X-u^{-j})^{m_{\tau,j}} .
\]
\end{proposition}
\begin{proof}
After inverting $p$ the congruence in $P_F$ disappears, so the graph projection splits. The augmentation space lies in a sum of crystalline columns and $v_0$ splits its rational extension. Crystallinity passes to subquotients, duals and tensors. For the test extensions it follows from $H_f^1$, with rational splitting for torsion tests.

We apply Berger \cite[Definition~III.4.1 and Proposition~III.4.2]{WachBerger} to $T$ before reduction. This gives the localization and trivial cyclotomic action modulo $\mu$. For the idempotents of $W(k_w)\otimes_{\Z_p}\OO$,
\[
 N(T)=\bigoplus_\tau e_\tau N(T),\qquad N_\tau=e_\tau N(T).
\]
The quotient $N_\tau/\mu N_\tau$ is $\OO$-free by absence of $p$-torsion. Lifts of a basis generate by completeness and are independent by injectivity of $\mu$. Applying the height inclusions after a common effective twist and undoing the twist, we invert only $q$ in the Frobenius comparison.

For $V=T[1/p]$ the Laurent coefficients in a Wach basis give $A^+[1/p]\cap A=A^+$. Thus
\[
 N(T)=N(V)\cap D(T),\qquad
 N(T')=N(T)\cap D(T')\quad(T'\subset T).
\]
For the second equality we first apply rational exactness to $V\to V/V'$, where $V'=T'[1/p]$, and then take the integral intersection. The same calculation in tensor bases proves tensor compatibility. If $\pi^hT\subset T'\subset T$, taking preimages gives
\[
 \frac{N(T')}{\pi^h N(T)}
 =
 \frac{N(T)}{\pi^h N(T)}
 \cap\frac{D(T')}{\pi^h D(T)}
 \quad\text{in }\frac{D(T)}{\pi^hD(T)}.
\]
We use exactness on integral modules only after \'etale localization.

By Berger \cite[Propositions~III.2.1--III.2.2]{WachBerger}, at a primitive first root $\gamma$ acts diagonally over the fraction field with exponents the Hodge--Tate weights. Fontaine's specialization $\theta\circ\varphi^{-1}$ respects the coefficient endomorphisms, so the eigenvalue at jump $j$ is $u^{-j}$ with multiplicity $m_{\tau,j}$ even after undoing the twist. Since $q$ is monic the quotient has no coefficient torsion, and the distinct-root identity descends integrally,
\[
 \prod_{j:\,m_{\tau,j}>0}(\gamma-u^{-j})=0\quad\text{on }N_\tau/qN_\tau .
\]

Since the tame subgroup $\Delta_p$ has order $p-1$, averaging over it commutes with reduction, as does Fontaine's equivalence. By Emerton and Gee \cite[Theorem~5.1.29]{HerrEG} we can compute the cup pairing over $\OO$ and $\OO/\pi^h$ on the tame invariants of the Herr complex. In coordinates $(\varphi-1,\gamma-1)$ its representative is
\[
 x_1\otimes\varphi y_2-y_1\otimes\gamma x_2 .
\]
Indeed these are the cross terms of $(\varphi-1)y-(\gamma-1)x$ when we lift the second pair through the first extension. Evaluation now gives the integral pairing.
\end{proof}

To control the dependence on the graph rank, we normalize a parameter $X$ on the $\Delta_p$-invariants by
\begin{equation}\label{du:P}
 R=\OO[[X]],\quad P_i\doteq\varphi^i(X+p),\quad
 P_i\equiv X^{p^i}\pmod p,\quad v(P_i(0))=1,\quad
 \varphi^j X\doteq X\prod_{i<j}P_i^{p-1}.
\end{equation}
We take the monic associates $P_i$ over $\Z_p$, allowing units in $\doteq$. For instance the product of the tame translates of $\mu$, scaled to take value $-p$ at a primitive $p$th root minus one, has $X+p$ associate to $q$. We write $u=\chi_{\rm cyc}(\gamma)$ with $v_p(u-1)=1$.

For jumps in $[l_i,b_i]$ on step $i$ the full Wach lattices satisfy
\[
 q^{b_i}N_i(T)\subset\varphi^*N_{i-1}(T)\subset q^{l_i}N_i(T).
\]
After inverting $p$ we complete at a primitive root and put $S=\varphi^*N_{i-1}$, $M=N_i$. Since $\varphi\mu=\mu q$ and $\gamma$ acts trivially modulo $\mu$ before transport, it fixes $S/qS$. We filter this space by $F^d=\im(S\cap q^dM\to S/qS)$. By Proposition~\ref{du:input}, $\gamma q/q$ specializes to $u$ and the eigenvalues on $q^dM/q^{d+1}M$ are $u^{d-j}$. In a Smith basis, therefore,
\[
 \#\{\text{divisors of order }d\}
 =\dim F^d/F^{d+1}
 \le\sum_{j:\,u^{d-j}=1}\operatorname{mult}(j)=\operatorname{mult}(d).
\]
Both totals equal the rank, so equality holds at every $d$. Since the transitions invert only $q$, monic division restores the integral inclusions. Averaging basis lifts modulo $\mu$ over tame inertia gives a fixed basis.

\paragraph{The projection at a cut.}
For a surjection of these lattices let $M_i'$ be its Wach image at depth $\pi^n$ in the target $N_i/\pi^n$. Let $d_i$ be least with $\mu^{d_i}(N_i/\pi^n)\subset M_i'$, finite by \'etale localization. Write
\[
 a(j)=\sum_{v\ge0}\lfloor j/((p-1)p^v)\rfloor .
\]
For $0\le j\le d_i$ the image contains $p^{a(d_i)-a(j)}\mu^j(N_i/\pi^n)$. To descend one step apply $(g-1)/\mu$ to a preimage of each scaled basis vector, for a generator $g$ of the full cyclotomic group. The new leading coefficient gains $\chi_{\rm cyc}(g)^j-1$ of valuation $a(j)-a(j-1)$, and the induction removes the error in the previous submodule.

We put $D_i=b_i-l_i$, $a_i=\lceil d_i/(p-1)\rceil$, $c_i=2+\lceil\log_p(d_i+1)\rceil$. Expanding $q=\mu^{p-1}+pV$ gives $\mu^{a_i}q^{a_i+c_i}(N_i/\pi^n)\subset M_i'$ since for $j=a_i+(p-1)v<d_i$,
\[
 a(d_i)-a(j)\le p(d_i-j)/(p-1)^2+1+\log_p(d_i+1)\le a_i-v+c_i.
\]
The step inclusions give $\mu^{a_i}q^{a_i+c_i+D_i}\varphi^*N_{i-1}\subset q^{b_i}M_i'\subset\varphi^*M_{i-1}'$ at this depth. We multiply by $\mu^{c_i+D_i}$ and use $\varphi\mu=\mu q$. Cancelling Frobenius in the localization and using faithful flatness gives
\[
 d_{i-1}\le D_i+\lceil d_i/(p-1)\rceil+c_i .
\]
Hence $\max d_i=O(b)$ by taking the maximum around the cycle. At a cut before $j$ consecutive thin steps of width $O(G)$ iteration gives $d_{\rm cut}\ll G+b/(p-1)^j+1+\log_p b$. A wholly thin cycle has maximum $O(G+1+\log_p b)$. By closedness we may pass to the limit in depth. We average over $\Delta_p$ and descend to degree zero. The projection onto the end lattice and onto transported start constants hits their $p^{r_0}$ multiples, with
\begin{equation}\label{du:cut}
 r_0\ll b/(p-1)^{j+1}+G/p+1+\log_p b .
\end{equation}
This applies also to test extensions. Kernel intersections are exact in the middle. Indeed rational comparison puts the preimage in the Wach module with $p$ inverted and integral \'etale comparison puts it in the integral localization. Their intersection is the original module, coefficientwise in a free basis.

\paragraph{One frame for all divisors.}
On an arc of length $l$ beginning with $j$ thin steps we use $\Phi=\varphi^l$, transported linearized start lattice $L_T$, end lattice $M_T=N_d(T)^{\Delta_p}$, $V_T=L_T/XL_T$ and constant projection $P_c$. The divisors run in reverse step order $0\le i<l$. We take sufficiently large $g_0\asymp G$ and $M_0\asymp b/(p-1)+1$ and use
\[
 J=\varphi^{l-j}\left(X^{M_0}\prod_{i<j}P_i^{12g_0}\right),\qquad
 \mathcal I_d(T)=X^{M_0}M_T .
\]
The exponents of $P_i$ in $J$ are $(p-1)M_0$ before the final $j$ indices and $12g_0$ on those indices. The step inclusions and Equation~\eqref{du:P} make Frobenius contract these errors in the $(p,X)$-adic topology. For a wholly thin cycle one may use single steps and replace $b$ by $O(G)$ in $M_0$ and the cut bound.

At the start we normalize the horizontal frame at $1$ and the primitive of an allowed coordinate in $XN_c(T)^{\Delta_p}$ at zero. In degree $k>0$ the cumulative loss is
\[
 \sum_{i=1}^k v_p(u^{(p-1)i}-1)=\sum_{i=1}^k(1+v_p(i))=k+v_p(k!)=:d(k).
\]
Since $d(a)+d(k-a)\le d(k)$, inversion respects this bound. Uniqueness intertwines $\mathscr P$ and $P_c$. After transport the three denominators divide $p^\sigma$ modulo $J$, where
\[
 \sigma=\left\lceil (12g_0+\lceil M_0/p^{j-1}\rceil)p/(p-1)^2\right\rceil+1 .
\]
For $d(k)>\sigma$ we have
\[
 (p-1)k-12g_0\ge d(k)-\sigma+\lceil M_0/p^{j-1}\rceil.
\]
Keeping $12g_0$ copies of each divisor in $(\varphi^j X)^k$, we expand the remaining $P_{j-1}$ factors in $(p,X^{p^{j-1}})$. Each term contributes the required power of $p$ or $X$. After applying $\varphi^{l-j}$ only finitely many terms survive modulo $J$, and $\sigma$ satisfies Inequality~\eqref{du:cut}.

At each $P_i$ we take rational Laurent jets between the extreme lattice powers. On the logarithmic degrees $k$ in this interval the eigenvalues $\lambda_k=u^{kp^l}$ of $\gamma^{p^l}$ are distinct. We recover degree $k$ in the stable end lattice by applying
\[
 \prod_{a\ne k}\frac{\gamma^{p^l}-\lambda_a}{\lambda_k-\lambda_a}.
\]
Multiplication by the uniformizer nests the coefficient spaces. The coordinate idempotents separate the roots of the tame divisor, and $u^{-k}\gamma$ identifies their summands transitively. Thus the spaces descend to the constant field.

Only step $i$ contributes at $P_i$, with simple zeros, so the orders relative to the start are the negatives of its jumps. Intersecting its rational flag with $V_T$ gives saturated steps and an adapted integral basis. We may choose this basis separately at each divisor, since $\Phi X$ vanishes at all of them and the transported horizontal frame $H_T$ is common to all.

\paragraph{Lifting a numerator.}
Suppose $\Lambda'$ clears the end poles for both modules and $J$ covers its powers plus the required zero orders. If $y\in R\otimes V_Y$ and $y/\Lambda'$ lies in the rational end lattices at each divisor, there is $h\in R\otimes V_\XX$ with
\begin{equation}\label{du:num}
 P_c h=p^\rho y,\qquad h/\Lambda'\ \text{in the corresponding end lattices},\qquad
 \rho=2r_0+2\sigma .
\end{equation}
We represent $p^\sigma H_Y y$ integrally modulo $J$ and divide by $\Lambda'$. The quotient lies in $M_Y$ by monic division at each possible pole. We lift its $p^{r_0}$ multiple, multiply by $\Lambda'$ and apply $p^\sigma H_\XX^{-1}$ modulo $J$. For the resulting numerator $h_0$ we have
\[
 P_c h_0=p^{r_0+2\sigma}y+Jz,\qquad P_c\widetilde z=p^{r_0}z,\qquad
 h=p^{r_0}h_0-J\widetilde z ,
\]
where we lift $p^{r_0}z$ coefficientwise. The factor $J$ preserves all the prescribed orders.

\subsection{The unramified contribution}

\Needspace{6\baselineskip}
\begin{proposition}\label{du:result}
The unchosen odd primes unramified in $E$ contribute $o(faL^3)$ to Expression~\eqref{d02:eq:cup} through $Y_r=100b/r^8$ for good rows and $Y_1=x^6\sqrt b$ for main pairs, including torsion and all completing slots.
\end{proposition}

\paragraph{An exponent at all depths.}
For every unchosen odd $p$ unramified in $E$ we shall find an exponent $D_p$ such that $p^{D_p}$ annihilates the tested images at every depth and
\[
 D_p\ll b/(p-1),\qquad D_p=0\quad(p>Cb+2).
\]
We take $C$ large enough for the global cut recurrence and choose $R_0\le Cb$ bounding the absolute jumps. We apply the recurrence to $P_F\to I$, dualize and project to $S$. Then $p^{a(\lceil Cb\rceil)}F$ preserves the reduced Wach lattices and their Frobenius images at every depth.
By the graph congruence the map on the \'etale module is independent of the lift. With the same exponent we lift the unit in both crystalline extensions for the cup product and average over the tame group.

We put
\[
 \mathcal W=N^{\Delta_p},\qquad \mathcal W'=\varphi^*\mathcal W,\qquad Q=X+p,\qquad \nabla=(\gamma-1)/X .
\]
For a unit lift $v$ we have $x=(\varphi-1)v\in Q^{-R_0}\mathcal W'$ and $y=(\gamma-1)v\in X\mathcal W$. Hence
\[
 \nabla x=(\varphi y-y)/X\in\mathcal W+\mathcal W' .
\]
The operator preserves both lattices and maps $\mathcal W'$ into $Q\mathcal W'$, since $\gamma X-X\in(XQ)$ and the Frobenius basis vectors change by multiples of $\varphi X$.

On the $j$th pole quotient of $\mathcal W'$ the operator acts by $a_j=(u^{-j}-1)/(-p)$, since $\gamma Q/Q$ specializes to $u$. We therefore remove the poles by applying $\prod_{1\le j\le R_0}(\nabla-a_j)$. Modulo the sum of the lattices this product acts on $x$ by a scalar of valuation $v_p(R_0!)$.

After this scaling on each factor and application of the scaled map on the first, we write $x_i=w_i+z_i'$ in the two lattices. Then
\[
 b_i=y_i+(\gamma-1)w_i=\varphi y_i-(\gamma-1)z_i'\in X\mathcal W_i\cap XQ\mathcal W_i',
\]
\[
 x_1\varphi y_2-y_1\gamma x_2=
 x_1 b_2-b_1\gamma x_2+(\gamma-1)(w_1z_2')
 +z_1'(\gamma-1)z_2'+(\gamma-1)w_1\,\gamma w_2 .
\]
In the Herr cup the difference term vanishes. After contraction all others belong to $X\mathcal W(\OO(1))$ by tensor compatibility, intersection with the integral \'etale lattice and $Q\mathcal W'(\OO(1))=\mathcal W(\OO(1))$. This lies in $\mu^{p-2}\OO[[\mu]]e_1$ for the Tate generator, where $1-\varphi$ is invertible by contraction. Thus $D_p=3a(\lceil Cb\rceil)+2v_p(R_0!)$ suffices.

\paragraph{Arcs.}
We use the sparse set of Proposition~\ref{prop:B}. A thick step has $\kappa_\tau=b$, a thin step $\kappa_\tau=G$. Even in the periodic continuation of a short Frobenius orbit, three thick occurrences within $l_0$ positions give the signed congruences of Equation~\eqref{eq:sparse}. The proof of Lemma~\ref{lem:sparse} gives $p^{2i}\equiv1\bmod 2^{s+4}$ for $0<i<l_0$, hence
\[
 p\equiv\pm1\bmod Q_{\rm sp},\qquad Q_{\rm sp}=2^{s+3-\lfloor\log_2(l_0-1)\rfloor}\gg x^{11}/\log x .
\]
We set these progressions aside and take
\[
 j=\begin{cases}
 \lceil40\log x/\log(p-1)\rceil,&p\le P_*=x^{25},\\
 1,&p>P_* .
 \end{cases}
\]
We group thick occurrences at successive distances at most $j$. Since $2j+2<l_0$, each group contains at most two occurrences. We divide each intervening thin run into lengths $j$, leaving between $j$ and $2j-1$ steps just before the next group to form one arc with it.

Thus $l\le3j+1$. When $j=1$, each such arc consists of one thin step followed by at most two thick steps. On wholly thin cycles we use single steps.

At each cut we lift $p^{r_0}$ to $e_c$ in the test extension. In Lemma~\ref{du:glue} we take
\[
 A_{cd}=\Phi e_c-e_d,\qquad B_c=(\gamma-1)e_c .
\]
Since $JL_T\subset\mathcal I_d(T)$, the error of the incoming approximation from the horizontal frame belongs to $\mathcal I_d(T)$. Thus $(\gamma-1)v_d\in M_Y$ and the pole orders of $v_d$ in $L_Y$ do not exceed the end pole orders of the extension.

Closed integral pairs give ordinary lifts by the Herr comparison. Indeed one can change the section inside each arc by transport from its first vertex, put the total Frobenius coordinate on the last step and propagate the cyclotomic coordinates by closure. All displayed divisors are units in the integral \'etale ring.

\paragraph{Boundary terms and completing slots.}
For exponent intervals at each $P_i$ use the polynomial
\[
 B_\gamma(Z)=\left(\sum_{h=0}^{p^l-1} Z^h\right)
 \prod_{k\in\mathcal D}(Z^{p^l}-u^{kp^l}),\qquad
 v_p(B_\gamma(1))=l+\sum_{k\in\mathcal D}(1+l+v_p(k)).
\]
Here $\mathcal D$ is the union of occupied nonzero logarithmic degrees in the indicated quotients. The polynomial annihilates the class of a cyclotomic difference lying in the upper lattice modulo the lower one. Indeed the factors kill the nonzero degrees and the cyclic sum kills the degree-zero difference in the surrounding Laurent jet.

The polynomial uses distinct degrees regardless of graph multiplicities. By Lemma~\ref{d02:lem:weights} the dual graph has $O(N)$ distinct jumps per label, since rationally it consists of $Y$ and dual twists of subrepresentations of sums of columns. Dual twisting takes $j'$ to $-1-j'$.

For a slot $S=\OO(-e)$ put $s'=e+1\le t_0$ and $D_s=\prod_iP_i^{s'}$. The test extension has end orders $0,s'$, so $v_d\in L_Y$ and $D_sL_Y\subset M_Y$. We lift $p^{r_0}D_s v_d$ to $M_\XX$ and divide by $D_s$.

In defining $B_\gamma$ we use $D_s^{-1}M_\XX/M_\XX$, where each order $j'$ contributes only $j'-s',\ldots,j'-1$. After application of $B_\gamma(\gamma)$ the difference lies in $M_\XX$, hence in $XM_\XX$ by triviality at zero. To obtain the exact projection up to $p^{r_0}B_\gamma(1)$, we subtract a lift of $p^{r_0}(B_\gamma(\gamma)-B_\gamma(1))v_d$. By Lemma~\ref{du:glue} the exponent satisfies
\begin{equation}\label{du:slots}
 A_p\ll r_0+\sigma+lN(t_0+1)(1+l+\log_p b)
\end{equation}
without excluding the zero slot or any test directions.

\paragraph{Reducing main tests to constants.}
We denote far poles by $\up$ and far zeros by $\dn$. By Lemma~\ref{d02:lem:weights} the absolute far orders at each label differ from $b$ or $G$ by at most $W$. At each stage they span an interval of width $O(t_0+1)$, including the orders of the graph. The middle orders lie in $[-W,W]$, with at most $m$ on a good target and none on a main line.

In the rational models $\MM_i(T)$ we choose the orders and the width $w_0$ according to the size of $p$.
\begin{itemize}[itemsep=2pt,topsep=2pt]
\item For $p\le P_*$ we replace thin and middle orders by zero and thick far orders by $\pm b$. We take $w_0\asymp G$ sufficiently large.
\item For $P_*<p\le Z_1=b/x^{45}$ we use $\pm b,\pm G$ and zero middle orders, with $w_0=W$.
\item For $Z_1<p\le Y_r$ we retain the middle orders. At each label we use the largest far pole or smallest far zero for both source and target and take $w_0=C_0(t_0+1)$ larger than every far width.
\end{itemize}
With $D_0=\prod P_i^{w_0}$ the end lattice lies between $D_0\MM_i$ and $D_0^{-1}\MM_i$. In the denominator $\Lambda$ we allow for the largest model pole, with at least $W$ powers at each label, and include $4w_0$ additional powers. By the step inclusions we may choose the constants in $J$ large enough that
\[
 JL_T/(\Lambda D_0)\subset\mathcal I_d(T).
\]

For both modules each order contributes at most $3w_0$ degrees to $D_0^{-2}\MM_i/D_0\MM_i$. In the first two ranges the number of centers is bounded. Counting multiples of $p^k$ in each interval, we obtain in the three ranges, respectively,
\begin{equation}\label{du:bdy}
 v_p(B_\gamma(1))\ll (G+1)(l+1)+\log_p b,\quad W+1+\log_p b,\quad N(t_0+1)(1+\log_p b).
\end{equation}

We take an integral representative of $p^\sigma H_Y^{-1}\Lambda v_d$ modulo $J$, divide by $\Lambda$ and apply $B_\gamma(\gamma)$ to obtain $z$. Its difference belongs to the lower lattice. The degree decomposition implies that $z$ is locally constant modulo each model, with constants in the coefficient field. It suffices to give $q_\XX$ with integral numerator over $\Lambda$ and
\begin{equation}\label{du:goal}
 p^c z-\!P_cq_\XX\in\MM_i(Y),\qquad
 q_\XX\in (V_\XX\otimes\operatorname{Frac}\OO)+P_i^{-w_0}\MM_i(\XX)
\end{equation}
at every divisor. Indeed multiply the first difference by $D_0$, transport by $p^\sigma H_Y$ and lift its $p^{r_0}$ multiple in $M_\XX$. Divide by $D_0$ and add the transport of $p^{r_0+\sigma}q_\XX$. The cyclotomic difference is in $D_0^{-2}\MM_i(\XX)$, so a second application of $B_\gamma(\gamma)$ puts it in $M_\XX$ by monic division and in $XM_\XX$ by specialization at zero.

Since we transport each numerator to precision $J$, the projection agrees with $p^{c+r_0+2\sigma}B_\gamma(\gamma)^2v_d$ modulo $\mathcal I_d(Y)$. We replace $B_\gamma(\gamma)^2$ by $B_\gamma(1)^2$ and correct the error by a further cut lift since $(\gamma-1)v_d\in M_Y$. Thus the total cost exponent in Lemma~\ref{du:glue} is $O(c+r_0+\sigma+v_p(B_\gamma(1)))$.

In $V=V_Y$ let $U_{i,Y}$ denote the far subspace at an up label and the middle subspace at a down label. For the $h$ retained labels ($h=l$ unless we discarded thin labels in the first case) put
\[
 U=\bigcap_{\up}U_{i,Y},\qquad V=U\oplus U',\qquad
 K=\sat\left(U'+\sum_{\dn}U_{i,Y}\right),\qquad \rk K\le hm .
\]
Since $U+K=V$, we lift a basis of $V/K$ in $U$ to form a projection $e$ with kernel $K$. Its image lies in each up far subspace and it kills each down middle direction. Thus $e$ preserves the models, including the discarded thin models which admit all constants.

On the free presentation of Section~\ref{du:source} we require the constant class of $(1-e)z$ to vanish at each retained label. The common kernel is saturated. Since $h\le\min(l,3)$ and the arc lengths sum to $2f$, the discarded ranks satisfy
\[
 \operatorname{codim}_{\rm arc}\le h\,\rk K\le h^2m\le3lm,\qquad
 \sum_{\rm arcs}\operatorname{codim}_{\rm arc}\le6fm .
\]
On a main line the loss is zero. On this kernel we replace $z$ by $ez$ and work in each basis direction $v_*$ of $eV$. Monic division leaves only the allowed up poles and constant remainders through the far orders at down divisors.

\subsection{Scalar interpolation on at most three divisors}

For down signs only we multiply the integral $z$ by a constant lift of $p^{r_0}v_*$. For up signs only we use zero. In the mixed case of Condition~\eqref{du:goal} we work with scalar divisor products in $\Z_p[X]$ and measure the remainder after monic division by $B$ by
\[
 \ct_B(T)=\min_{0\le i<\deg B}v_p\big([X^i](T\bmod B)\big).
\]

\paragraph{Two labels.}
We write $A$ for the required down power and $C$ for the allowed up power. For the down constant $\lambda$, $Cz\equiv C\lambda\bmod A$ rationally. If $\deg C<\deg A$, the leading coefficient makes $\lambda$ integral, so we use a constant lift. Otherwise we write $C\bmod A=p^n\alpha$ with $\alpha$ primitive. Then $p^n\lambda$ is integral and
\[
 q_\XX=(p^n\lambda)\alpha e_u/C
\]
suffices for a lift $e_u\in U_{u,\XX}$ of a scaled $v_*$ at the up label $u$.

For $p\le P_*$ both retained labels are thick, with down index $d<u$. In Equation~\eqref{du:num} we take $\Lambda'=CD_0$, $y=A D_0^2v_*$. The quotient has the required far pole diminished by $w_0$ and all required zeros. Modulo $C$ every coefficient of $h$ lies in $U_{u,\XX}$ by division on the complementary free quotient.

We give $X$ weight $1/(2p^u)$ and coefficients their valuations. In $P_i$ the unique least term is the leading one for $i\le u$ and the constant for $i>u$. Thus the least term of $AD_0^2$ has valuation $\le2lw_0$ and degree at most $bp^d+2w_0\sum_{i\le u}p^i<bp^u$. Monic division by $C$ increases the weight of each replaced term, preserving this coefficient. Extracting it costs at most $\rho+2lw_0$.

For $p>P_*$ the first index is thick and the second thin. We exclude $|p-R_*|\le4$ and denote by $a_-,a_+$ the lower and upper absolute orders at the down index and by $c_-,c_+$ those at the up index, using the true endpoints including the graph. In the shell we put
\[
 A=P_d^{a_-},\quad C=P_u^{c_+},\quad \Lambda'=P_d^W C,\quad
 y=P_d^{a_++W}P_u^{c_+-c_-}v_* .
\]
In the intermediate range we take $\Lambda'=D_0 C$ and $y=D_0^2 A v_*$.

Whenever $\deg C\ge\deg A$ the numerator has smaller degree than $P_u^{\ord_{P_u}(\Lambda')-W}$ in either construction. Indeed $|b-pG|>4G\gg W(1+p)$ near transition and $|b-pG|\gg b+pG$ away from it. More precisely $|b-pG|/(1+p)$ on either side is minimal at the excluded interval's endpoints and $G/R_*\gg W$. Extraction as above gives the lift at cost $\rho$.

\paragraph{Content at the middle divisor.}
For the three-index arcs the order is thick, thick, thin. We put $A=P_0^{a_0},B=P_1^{b_1},C=P_2^{c_2}$ with $a_0,b_1=b+O(W)$ and $c_2=G+O(W)$. Set
\[
 \nu=\max\{0,c_2-\lceil\max(a_0,b_1)/(p-1)\rceil\},\qquad
 C=p^\nu\alpha+ABH,\quad \alpha,H\in R.
\]
The decomposition follows by expanding $P_2\in(p,(P_0P_1)^{p-1})$. For $0\le j'=O(W)$, $a'=O(b)$ nonnegative and $c'=G+O(W)$, let $n=\ct_B(P_0^{a'}P_1^{j'}P_2^{c'})$. Then
\begin{equation}\label{du:content}
 n\le\max(0,c'-b_1/p)+O(1+b/p^2+G/p+j'/p+\log_p b).
\end{equation}
Indeed cancel $P_1^{j'}$ modulo $p^n$ by monic division. At a root of the degree-$p$ Eisenstein polynomial $P_1$ the valuations of $P_0,P_2$ are $1/p,1$. Thus $n\le c'+a'/p<b_1-j'$. For $n>0$ we have modulo $p^n$ that $P_1^{b_1-j'}$ lies in $(X^{p(b_1-j'-n+1)})$ and $X^{a'+n-1}$ lies in $(P_0^{a'})$. Multiplying by the latter quotient gives
\[
 P_2^{c'}\in(p^n,X^{M'}),\qquad M'=p(b_1-j'-n+1)-a'-n+1.
\]
We write $P_2=X^{p^2}+pU$ for a unit $U$. We expand $(p+X^{p^2}/U)^{c'}$. The successive powers of $X^{p^2}/U$ have distinct initial degrees and unit leading coefficients, so for $i=\min(c',\lfloor(M'-1)/p^2\rfloor)$ we obtain
$n\le c'-i+v_p\binom{c'}i$. The binomial valuation is at most $1+\log_p c'$. Substitution of the preliminary bound on $n$ proves Inequality~\eqref{du:content}.

\paragraph{Three labels through $Z_1$.}
We use $a_0=b_1=b$, $c_2=G$. Before transition $p<R_*-4$ we have
$pb>b+p^2G+2W(1+p+p^2)$
by concavity of $p(R_*-p)$ and $WR_*^2=o(b)$. After transition $p>R_*+4$ we have
$p^2G>b+bp+2W(1+p+p^2)$
by evaluation at $R_*+4$ and monotonicity of the difference. Mixed signs alternate by the quadratic Frobenius.

For $\up\dn\up$ before transition, $ACz\bmod B$ gives the integral down constant by its leading coefficient. After transition apply Equation~\eqref{du:num} with
\[
 \Lambda'=P_0^{b+W}P_1^W P_2^{G+W},\qquad
 y=P_0^{b+2W}P_1^{b+2W}P_2^{2W}v_* .
\]
The full $P_0^b$ in both expressions clears the source pole at zero. The quotient has all required orders and extraction modulo $C$ gives $e_2\in U_{2,\XX}$ with $P_c e_2=p^\rho v_*$. For $n=\ct_B(AC)$ the down constant $\lambda$ satisfies $p^n\lambda\in\OO$. Take
\[
 q_\XX=(p^n\lambda)\alpha e_2/C .
\]
The ratio $\alpha/C$ is $p^{-\nu}$ modulo $A$ and $B$ rationally. At $C$ the pole is allowed. Since $n\ge\nu$, the cost is $\rho+n-\nu$.

For $\dn\up\dn$ take
\[
 \Lambda'=P_0^W P_1^{b+W}P_2^W,\qquad
 y=P_0^{b+2W}P_1^{2W}P_2^{G+2W}v_* .
\]
Again the quotient has both zeros and the allowed pole. The coefficients of $h\bmod B$ lie in $U_{1,\XX}$. Before transition extract the leading coefficient and multiply it by $z$. After transition $\deg B<\deg C$, so the constant at $C$ is integral by $Bz\bmod C$. Lift it separately and subtract it. Monic division gives
\begin{equation}\label{du:scalar}
 z=Cd/B,\qquad d\in R,\qquad Cd\equiv B\lambda\pmod A
\end{equation}
rationally at $A$. In the quotient by $U_{2,\XX}$ the lift $h$ is divisible by $C$, so all coefficients of $h\bmod B$ lie in $U_{2,\XX}+p^\nu V_\XX$. We take the coefficient attaining the content $n$ of the scalar factor of $y$ modulo $B$ and remove its unit. This gives
\[
 e_1=e'+p^\nu e''\in U_{1,\XX},\quad e'\in U_{2,\XX},\quad e''\in V_\XX,
 \quad P_c e_1=p^{\rho+n}v_* .
\]
We take
\[
 q_\XX=\frac dB(\alpha e'+C e'')=\frac{Cd}{p^\nu B}e_1-\frac{AdH}{p^\nu}e'.
\]
The first expression has integral numerator and satisfies the model at $C$. The second gives the required constant at $A$ and allowed pole at $B$. Here again $n\ge\nu$ and Inequality~\eqref{du:content} bounds the extra cost $n-\nu$ by $O(W+1+b/p^2+G/p+\log_p b)$.

\paragraph{Three labels above $Z_1$.}
We write $[a_-,a_+]$, $[b_-,b_+]$, $[c_-,c_+]$ for the true absolute far intervals at indices $0,1,2$. Each width is at most $w_0$. Here $pG\gg b$ with ratio tending to infinity and $p$ exceeds every fixed power of $x$.

For $\up\dn\up$ use $(a_0,b_1,c_2)=(a_+,b_-,c_+)$ and
\[
 \Lambda'=P_0^{a_+}P_1^W C,\qquad
 y=P_0^{a_++W}P_1^{b_++W}P_2^{c_+-c_-}v_* .
\]
The numerator has degree less than $p^2(c_+-W)$, so extraction gives the same $e_2$ and we use the preceding $\alpha e_2/C$ construction. Its difference from a constant at $A$ vanishes through $a_+$, exceeding all middle zero orders. By Inequality~\eqref{du:content} the cost beyond $\rho$ is $O(1+b/p^2+G/p+W/p+\log_p b)$ since $|a_+-b_-|\le2W$.

For $\dn\up\dn$ put $A=P_0^{a_-}$, $B=P_1^{b_+}$, $T=\varphi^2 X$, $C_* =p+T\doteq P_2$, $C=C_*^{c_-}$. Again subtract the integral constant at $C$ to obtain Equation~\eqref{du:scalar}. Exclude $\operatorname{dist}(b,p\Z)\le x^{110}$ for now. We apply Equation~\eqref{du:num} with
\[
 \Lambda'=P_0^W B C_*^W,\quad
 Q_0=P_0^{a_++W}P_1^{b_+-b_-},\quad
 y=Q_0 C_*^{c_++W}v_* .
\]
The quotient has zeros $a_+,c_+$ and far pole $b_-$. Modulo $U_{1,\XX}$ the lift $h$ is divisible by $B_0=P_1^{b_+-W}$. In an adapted basis at index two its coordinate of order $j'$ is divisible by $C_*^{j'+W}$. Both statements follow integrally by monic division.

We set $n=\lceil(b_+-W)/(p-1)\rceil$, $E_0=T^n/B_0\in R$. By Weierstrass division $R$ is free over $\OO[[Z]]$ via $Z\mapsto T$ on $1,X,\ldots,X^{p^2-1}$. We write $b=pu_0+s_0$ with $0<s_0<p$. Both $s_0,p-s_0$ exceed $x^{110}$, while $u_0\le x^{45}$ and $W=O(x^{40.5})$. Thus $n=u_0+1$ and the initial degree of $E_0 Q_0$ modulo $\pi$ is
\[
 d_0=p^2n-p(b_+-W)+a_++W+p(b_+-b_-)<p^2
\]
since $p^2-d_0=ps_0+O(b+pW)$. Its coefficient at $X^{d_0}$ is a unit modulo $(\pi,T)$. Normalize the corresponding $\OO[[Z]]$-linear functional $\ell$ by $\ell(E_0 Q_0)=1$. Then $F(Z)=\ell(E_0 h)$ satisfies
\[
 P_c F=p^\rho(p+Z)^{c_++W}v_*,\qquad
 F\in U_{1,\XX}[[Z]]+Z^n V_\XX[[Z]].
\]
Indeed $E_0 B_0=T^n$ and $C_*$ acts as $p+Z$. Thus the order-$j'$ coordinate still contains $(p+Z)^{j'+W}$.

To impose the first constant put $\delta=\lceil a_-/p\rceil+1$, $k_0=p-1-\delta$. We have $nk_0\ge b_++W$ because $p-s_0>x^{110}$ and $n(1+\delta)+2W=O(x^{90})$. The integral series $T/P_1^{k_0}$ has order $p(1+\delta)>a_-$ modulo $p$, so equals $pH$ modulo $A$. Lift $-H/(1+P_1^{k_0}H)$ there to $g_1\in R$. Then
\[
 T'=T+(p+T)P_1^{k_0}g_1\in(A),\quad
 (T')^n\in(P_1^{b_++W}),\qquad p+T'\doteq p+T .
\]
Since $(p+T)/p$ is integral modulo $A$, lift $d((p+T)/p)^{c_-}$ there to $d'\in R$. With $\delta'=c_+-c_-$ take
\[
 q_\XX=\frac{d' F(T')}{B(p+T')^{W+\delta'}} .
\]
At $A$ this equals $\lambda F(0)/p^{c_++W}$ rationally modulo $A$, projecting to $p^\rho\lambda v_*$. At $B$ the nonfar coordinates vanish through order $W$ and the far pole is allowed. At index two each coordinate retains order at least $j'-\delta'$, within the enlarged source model, while the projection $p^\rho d'(p+T')^{c_-}v_*/B$ vanishes to the full required order. This proves Condition~\eqref{du:goal} at cost $\rho$.

\begin{proof}[Proof of Proposition~\ref{du:result}]
Over all completions the integral finite tests of a target of rank $n_s$ require $O(fn_s)$ generators. Indeed, at $w$ the finite tangent dimension formula bounds the free rank by $([E_w:\Q_p]+1)n_s$. The invariants sequence for $Y[1/p]/Y$ bounds the number of torsion generators by $n_s$. Hence $O(fN)$ generators suffice for the entire row, including the slots.

Pullback to the free presentation is injective on functionals. We embed the values of any finite family in the largest coefficient depth. After multiplication by $p^{A_p}$ the main image annihilates the saturated kernel constructed above. By Smith reduction we have $\mu(p^{A_p}\mathcal T)\le6fm$ on a good row and zero on a line.

Consequently the bounds for good main tests and for lines are, respectively,
\[
 \nlen\mathcal T\ll fN A_p+6fmD_p,\qquad \nlen\mathcal T\ll fA_p .
\]
For all slots of a row together we use $O(fN A_p)$ by Inequality~\eqref{du:slots}. The bounds are uniform in the family and depth and so persist under directed unions. Since $\sum D_p\log p\ll bL$ by partial summation, the exceptional directions contribute $O(fm^2 bL)=o(faL^3)$.

On the two progressions sum $D_p\log p$ over integers $u'Q_{\rm sp}\pm1$ up to $Cb+2$ to get $O(bL^2/Q_{\rm sp})$. Even multiplication by $mfN(1+k)$ gives $o(faL^3)$. The at most nine integers with $|p-R_*|\le4$ cost $O(mfN(1+k)bL/R_*)=o(faL^3)$. Above $Z_1$ the distance exceptions divide $\prod_{|i|\le x^{110}}(b+i)$ and have $D_p\ll x^{45}$. Their weighted cost is polynomial in $x,L$ times $f$.

For $p\le P_*$ the cut, transport and boundary estimates give $A_p\ll b/x^{40}+G(1+\log x)^2+x^{O(1)}$. Multiplication by $mfN(1+k)P_*$ suffices by Chebyshev's bound and gives $o(faL^3)$. For larger primes Inequalities~\eqref{du:cut} and~\eqref{du:bdy} and the interpolation costs give, for main tests,
\[
 A_p\ll b/(p-1)^2+G/p+
 \begin{cases}
 W+1+\log_p b & p\le Z_1,\\
 N(t_0+1)(1+\log_p b)&p>Z_1 .
 \end{cases}
\]
The slots use the second bound throughout. Partial summation thus bounds the remaining total by a constant times
\[
 mf\left\{
 N(1+k)\big(b/P_*+G(1+L)+N(t_0+1)(1+L)Y_r\big)
 +(W+1+L)(NZ_1+kY_1)
 \right\}.
\]
In particular the line term $mfk(W+1+L)Y_1$ is $f\sqrt b$ times a polynomially bounded function of $x,L$. The whole expression is $o(faL^3)$ since $mN(1+k)=O(x^{21/2})$, $mNW=O(x^{46})$, $Y_1<Z_1$, $Y_r\asymp b/x^{40}$ and $x_1$ dominates every fixed power of $x$.
\end{proof}

\Needspace{16\baselineskip}
\subsection{The direct estimate at the ramified primes}\label{dr:ram}

At each unchosen $p\mid dq_1$ we take the crystalline representations of Proposition~\ref{rd:attach}.
We include every completing slot in the joint length of a row. We denote this length by $\mathcal R_{r,p}$ for a good target and $\mathcal R_{1,p}$ for a main line.

\Needspace{9\baselineskip}
\begin{proposition}\label{dr:cost}
Uniformly in the level, depth and coefficient orientation, we have
\begin{equation}\label{dr:length}
 \begin{aligned}
 \mathcal R_{r,p}&\ll_d fNA+fmb\log x,&
 \mathcal R_{1,p}&\ll_d fNA,\\
 A&\ll_d b/x^{20}+(G+1)(1+\log x)^3 .
 \end{aligned}
\end{equation}

\end{proposition}

\begin{proof}
For $p\mid q_1$ the quadratic field splits at $p$, and the completion has the form $K=F(\mu_{p^n})$ with $F$ unramified and $n=v_p(q_1)$. At $p=d$ enlarge the completion to $F(\mu_p)$, using the quadratic Gauss sum, and put $n=1$. Restriction multiplies the invariant pairing by the extension degree, a $p$-unit bounded in terms of $d$. In both cases put $e=(p-1)p^{n-1}$. At two we have $n\ge2$.

\paragraph{Residue positions.}
A position is thick if one embedding above it is thick. At $p\mid q_1$ the quadratic embedding stays fixed. At $p=d$ quadratic inertia fixes the cyclotomic residue, and the two thick residues have disjoint orbits modulo $16$,
\[
 15\longleftrightarrow9,\qquad 1\longleftrightarrow7 .
\]
Thus the thick far jumps in a completion have one sign, reversed by duality. Left action on the graph acts columnwise, so the far centers remain $\pm b$. At a thick embedding there are $m$ middle directions for the good target and none for a main line. We take $g=\lceil C(G+W+1)\rceil$ to bound the thin, middle and slot jumps and the offsets from the far centers, including the unit extension.

We set $j=6s$ with $s$ as in Equation~\eqref{eq:scales}. Then $n\le s+4$ for large $x$. By Equation~\eqref{eq:sparse}, each block of $l_0>27s$ consecutive positions contains at most two thick ones, counting repetitions. Indeed three positions would give the two signed congruences after projection away from $p$.

We group thick positions whose consecutive gaps are at most $j$. Three such positions would lie in $2j+1\le 27s$ steps, so a group contains at most two. We leave $j$ to $2j-1$ thin steps before each group and divide the remaining gaps into blocks of length $j$. Each arc thus starts with $j$ thin steps and has length $l\le3j+1$. We bound the jumps by $h_*=O(b)$. On a wholly thin cycle we take single steps with $h_*=O(g)$ and continue periodically for the $j$-step cut.

\paragraph{Lattice comparison.}
Over the residue field $k_F$ of $F$ we put
\[
 R_0=W(k_F)[[z]],\quad q=1+z,\quad Q=q^{p^{n-1}}-1,\quad
 P=\Phi_{p^n}(q),\quad P_i=\varphi^i P,\quad\varphi(q)=q^p .
\]
Here $\Phi_{p^n}$ denotes the cyclotomic polynomial, so $\varphi Q=QP$. We extend coefficients to split the unramified labels and the roots used below, preserving normalized length. On each component we write $R=\OO[[z]]$ and take $\gamma\in\Gamma=1+p^n\Z_p$ with $\gamma(q)=q^u$, $u=1+p^n$.

Rationally the graph is a fiber product of split crystalline projections. Its kernel and all finite test extensions are crystalline, including torsion tests and $Y=\OO(1)$. Before reducing we apply Bhatt and Scholze \cite[Theorems~5.2 and~5.6, Remark~5.4 and Construction~5.5]{BhatSch} to the full lattices and both maps.

We evaluate the crystal of $T$ on $(R_0,(P))$ at $q\bmod P=\zeta_{p^n}$. Since $\varphi(P)\equiv p\bmod P$ and the $(p,P)$-adic and $(p,z)$-adic topologies agree, we can lift a basis modulo $z$ as in Proposition~\ref{du:input} on each component. Thus $N_i(T)$ is free over $R$. The two maps to $(R_0/(Q),(p))$ agree before and after $\gamma$, since
\[
 P=\sum_{a=0}^{p-1}(1+Q)^a\equiv p,\qquad
 \gamma(q)=q(1+Q)^p\equiv q\pmod Q .
\]
By functoriality $\Gamma$ acts trivially modulo $Q$.

For a compatible system of roots $\epsilon$ we use the comparison map
\[
 q\longmapsto [\epsilon]^{1/p^{n-1}},\qquad
 Q\longmapsto\mu=[\epsilon]-1,\qquad
 P\longmapsto\widetilde\xi=\varphi(\mu)/\mu .
\]
At $\ker(\theta\varphi^{-1})$ we take a uniformizer $\tau$ and a filtration basis $d_a$ with jumps $j_a$. Inside $T\otimes B_{\rm dR}$ the lattice and the linearized Frobenius span have the respective bases
\[
 T\otimes B_{\rm dR}^+=\bigoplus_a B_{\rm dR}^+\tau^{-j_a}d_a,\qquad
 D_{\rm dR}(T[1/p])\otimes_K B_{\rm dR}^+=\bigoplus_a B_{\rm dR}^+d_a .
\]
Since $P$ has simple roots and $\widetilde\xi$ has order one, we read off the orders $j_a$ at each primitive root of the corresponding label. For $l_i\le j_a\le b_i$, monic division gives
\[
 P^{b_i}N_i(T)\subset\varphi^*N_{i-1}(T)\subset P^{l_i}N_i(T)
\]
integrally, as the transition and its inverse have only $P$ in their denominators. After inverting $\mu$ the comparison gives $T\otimes A_{\rm inf}[1/\mu]$. Consequently every lattice surjection here stays surjective modulo $\pi^v$ after inverting $Q$ on the chart. Indeed modulo $\pi$ this follows by scalar extension from the Laurent series field to the tilt, since the image of $z$ has positive finite valuation. We lift through the nilpotent coefficient ideal.

\paragraph{Cuts.}
For either projection, onto $Y$ or onto the unit, let $I_i$ denote the image in the target $V_i$ on the chart. Modulo $\pi^v$ take $D$ least with $Q^DV_i\subset I_i$ for all $i$. Then
\[
 p^{n(D-k)+v_p(D!)-v_p(k!)}Q^k V_i\subset I_i\qquad(0\le k\le D).
\]
For the descent from $k>0$ apply $(\gamma-1)/Q$ to a preimage. The leading multiplier $u^k-1$ has valuation $n+v_p(k)$, and the preceding inclusion removes the error divisible by $Q^k$. Monicity permits division at every depth.

We put $c_0=n+1$, $a_0=\lceil c_0D/(c_0+1)\rceil$ and $t=2+\lceil\log_p(D+1)\rceil$. Then $Q^{a_0}P^{a_0+t}V_i\subset I_i$. Indeed in the expansion $P=Q^{p-1}+pV$ with $V$ integral, a term of degree $k=a_0+(p-1)v'<D$ has at least $a_0+t-v'\ge c_0(D-k)+1+\log_p(D+1)$ scalar powers of $p$, enough by the factorial bound. The height inclusions give $P^{b_i}I_i\subset\varphi^*I_{i-1}$ and $\varphi^*V_{i-1}\subset P^{l_i}V_i$.

Thus $\varphi(Q^{a_0+t+b_i-l_i})$ kills the scalar pullback of $V_{i-1}/I_{i-1}$, by cancelling the transition matrix in the localization at $P$. Frobenius is finite free by monic division. Faithful flatness gives
\[
 D\le a_0+t+2h_*,\qquad D\ll c_0(h_*+1+\log_p(c_0+1)).
\]
Closedness gives a common integral exponent. Descent to $k=0$ gives a scalar annihilator as well. Applying both bounds to the dual surjection shows exactness at the middle term of each sequence. The injection of the kernel splits after inverting either $p$ or $Q$. Ranks agree and the unique preimages lie in $R[1/p]\cap R[1/Q]=R$.

Across $j$ thin steps the two transitions cost at most $(\varphi^j Q/Q)^g$ each. With $D\ge2g$, the scalar pullback of the cut cokernel therefore dies under $Q^{D-2g}(\varphi^jQ)^{2g}$. Translation $q\mapsto\zeta_{p^j}q$ fixes the base and replaces $Q$ by a unit times $Q-\alpha$, where $v_p(\alpha)=1/((p-1)p^{j-n})$. For $d'=D-2g>0$, the ideal $(Q^{d'},(Q-\alpha)^{d'})$ contains $\alpha^{2d'-1}$ by binomial expansion. Descend by faithful flatness and repeat the preceding descent from $2g$ to zero. This gives, also for $d'=0$,
\begin{equation}\label{dr:cut}
 p^{r_0}V_{\rm cut}\subset I_{\rm cut},\qquad
 r_0\ll 1+c_0g+D/p^{j-n}.
\end{equation}

\paragraph{Transport and boundary.}
On an arc $c\to d$ of length $l$ use the linearized transport $L_T$ of $N_c(T)$ by $\Phi=\varphi^l$ and the end lattice $M_T=N_d(T)$. In this paragraph take $M=20(h_*+g+1)$, $\mathcal I_i(T)=Q^M N_i(T)$ and
\[
 J=Q^M\prod_{0\le i<l-j}P_i^M\prod_{\max(0,l-j)\le i<l}P_i^{12g},
 \qquad D_0=\prod_{i<l}P_i^g,\qquad
 \Lambda=D_0^4\prod_{\omega\ {\rm up}}D_\omega^b .
\]
Here $D_\omega$ is the monic factor of $P_i$ for a $\Gamma$-orbit of roots, and up denotes a thick far pole of the end lattice relative to the start. On a wholly thin cycle set $J=\Phi(Q^M)$. At each root only one step contributes an order, with sign opposite to the jump. The height bounds and monic division yield
$\Lambda D_0^{-1}M_T\subset L_T$ and $J L_T/(\Lambda D_0)\subset\mathcal I_d(T)$.

At the starting cut normalize the horizontal frame to $1\bmod Q$ and the solution of $(\gamma-1)t=B$, $B\in QN_c(T)$, to zero modulo $Q$. We expand in $Q$ with coefficients of degree below $\deg Q$. On the degree-$k$ quotient the difference acts by $u^k-1$, so for $k>0$ the cumulative denominator exponent satisfies
\[
 \sum_{i=1}^k v_p(u^i-1)=nk+v_p(k!)\le c_0 k .
\]
Multinomial integrality gives the same bound for the inverse frame. Transporting all three solutions modulo $J$ gives a common denominator $p^\sigma$ with
\begin{equation}\label{dr:jet}
 \sigma\ll c_0(g+1)+M/p^{j-c_0}
\end{equation}
on a cycle with thick positions. Indeed before the last $l-j$ transports the modulus is $Q^M\prod_{i<j}P_i^{12g}$. For $k\ge12g$ retain $12g$ copies of each $P_i$ in $(\varphi^jQ)^k$. In the last $c_0$ groups expand the remaining copies using $P_i\in(p,Q^{(p-1)p^i})$. At least $\lceil M/((p-1)p^{j-c_0})\rceil$ choices of high powers force vanishing, and all other choices give the claimed denominator. Degrees $\ge M$ vanish and degrees $<12g$ cost at most $12c_0g$. For wholly thin cycles use $\sigma=c_0M$.

Let $H_T$ be the transported horizontal frame. At a thick orbit $i<l-j$ we have $l\ge n+i$, so $\varphi^l z$ vanishes there. In horizontal coordinates the projection equals $\mathscr P(0)$ on every jet there. Indeed its matrix is $\gamma$-invariant, the frames start at the identity, and $\gamma^{p^l}$ scales $\log(q/\zeta)$ at each root $\zeta$ by $u^{p^l}$.

At thin orbits the projection is regular. The same scaling separates all rational logarithmic degrees on a finite Laurent jet. Stability of $M_T$ gives a filtration by constant subspaces, common on each orbit since $\gamma$ permutes the roots transitively. Round the middle and thin end orders to zero and the far ones to $\pm b$. The resulting rational local model $\MM(T)$ satisfies
\[
 D_0\MM(T)\subset M_T\subset D_0^{-1}\MM(T).
\]
We take the union $\mathcal D$ of nonzero degrees in $D_0^{-2}\MM(T)/D_0\MM(T)$ on the graph and target. Put
\[
 B_\gamma(Z)=\left(\sum_{h=0}^{p^l-1}Z^h\right)
                \prod_{k\in\mathcal D}(Z^{p^l}-u^{kp^l}),\qquad
 b_\gamma=v_p(B_\gamma(1))\ll(n+l+1)(g+1)+\log_p(2b).
\]
Indeed $\mathcal D$ lies in intervals of length $O(g)$ about $0,\pm b$, and each nonzero degree costs $n+l+v_p(k)$. After multiplication by the polynomial every upper boundary difference lies in the lower boundary. The sum kills the degree-zero component of a difference even when its primitive lies in a larger Laurent jet.

\paragraph{Integral interpolation.}
For a test extension choose $e_i$ over $p^{r_0}$ at each cut. We put $B_i=(\gamma-1)e_i$ and $A_{cd}=\Phi e_c-e_d$. Kernel intersection and flatness give $B_i\in QN_i(Y)$ and $\Lambda A_{cd}\in L_Y$. The transported solution $z_c^Y$ of Lemma~\ref{du:glue} represents $p^\sigma\Phi t_c$ modulo $J L_Y$ for $(\gamma-1)t_c=B_c$ with zero initial value. Uniqueness gives compatibility with projection modulo end errors. Thus
\[
 v=z_c^Y-p^\sigma A_{cd}\in\Lambda^{-1}L_Y,\qquad
 (\gamma-1)v\in p^\sigma B_d+\mathcal I_d(Y).
\]
 Take an integral representative of $p^\sigma H_Y^{-1}\Lambda v$ modulo $J$, divide it by $\Lambda$ and apply $B_\gamma(\gamma)$. The resulting $z_1$ has invariant class modulo $\MM(Y)$ by the boundary calculation. At a thin orbit or a pole this class vanishes, since the model contains all constants. Otherwise all thick orbits have far zeros. Then $z_1$ is regular everywhere and integral by monic division.

For each thick zero orbit use the constant lattice $V$ in the target frame and the saturated middle subspace $U_\omega\subset V$. The model there is generated by $U_\omega$ and $D_\omega^b V$. Put
\[
 B_\omega=R/(D_\omega^b),\quad
 \mathcal B=\bigoplus_\omega B_\omega\otimes V,\quad
 \mathcal S=\im(R\otimes V\to\mathcal B),\quad
 \mathcal U=\bigoplus_\omega B_\omega\otimes U_\omega.
\]
Separate constant integral sections of $V\to V/U_\omega$ lift the image of $z_1$ to a tuple $c'$ fixed by $\gamma$, since the sections commute with scalar action and the monic quotients are torsion-free. Thus $c'-z_1\in\mathcal U$, and the sole interpolation obstruction is
\begin{equation}\label{dr:interpolation}
 [c']\in\mathcal C^\gamma,\qquad
 \mathcal C=(\mathcal U+\mathcal S)/\mathcal S,\qquad
 \nlen(\mathcal C^\gamma)\ll b(n+l+1)\sum_\omega\rk U_\omega .
\end{equation}
We set $A_0=2b(n+l+1)$ and $H_\zeta(q)=\prod_{\zeta'\ne\zeta}(q-\zeta')$ over the union of roots. Differentiating $q^{p^{n+l}}-1$ gives $v_p(H_\zeta(\zeta))\le n+l$. For prescribed jets $f_\zeta$, let $[\,\cdot\,]_{\zeta,<b}$ denote Taylor truncation. The polynomial
\[
 \sum_\zeta H_\zeta^b [H_\zeta^{-b}]_{\zeta,<b}\,f_\zeta
 \equiv f_\xi\pmod{(q-\xi)^b}
\]
works at every root $\xi$. Each distinct root difference has valuation at most one, so the inverse costs at most $b(n+l)+b-1$ powers of $p$. Freeness of the monic remainders gives $p^{A_0}\mathcal B\subset\mathcal S$.

Kernel and cokernel of $\gamma-1$ on the finite module $\mathcal C$ have equal length. The latter is a quotient of $\mathcal U/((\gamma-1)\mathcal U+p^{A_0}\mathcal U)$. At index $i$ the rational degree-$k$ action on $B_\omega$ has characteristic polynomial $Z^{p^i}-u^{kp^i}$ since the roots form one cycle of length $p^i$. Only degree zero has an invariant, of dimension one.

The determinant of $\gamma-1$ on the saturated rational image bounds the torsion length of its cokernel, since the image of that sublattice lies in the full image. The free direction costs at most $A_0$. The total per copy is at most
\[
 A_0+i+\sum_{k=1}^{b-1}\bigl(n+i+v_p(k)\bigr)\ll b(n+l+1),
\]
where the term $i$ comes from differentiating $Z^{p^i}-1$ at one. This proves Inequality~\eqref{dr:interpolation}.

\paragraph{The ordinary lift.}
When $[c']=0$, lift a simultaneous integral representative of $c'$ by a constant section of $p^{r_0}$ through $\mathscr P(0)$, using Equation~\eqref{dr:cut}. The resulting $q_\XX$ projects to $p^{r_0}z_1$ modulo the target models and its difference lies in the source models, since at thick zeros that difference vanishes modulo $D_\omega^b$. We take $q_\XX=0$ if there are no thick zeros or the target is a slot. For a main line $\mathcal U=0$.

For $S=\OO$ the test extension has jumps $0,-1$, both in the middle interval. The target model contains every constant, as for $S=\OO(-e)$ with $e>0$. Applying the same crystal construction to the extension by $\OO(1)$, we may again take $q_\XX=0$, including on torsion generators. We use the finite class of the test extension here, without imposing vanishing of the rational finite class on $\OO$.

We take an integral representative $w_q$ of $p^\sigma H_\XX q_\XX$ modulo $J$. Then
\[
 d_1=p^{2\sigma+r_0}B_\gamma(\gamma)v-\mathscr P w_q
\]
belongs rationally to the target models, so $D_0d_1\in M_Y$ by monic division. We lift $p^{r_0}D_0d_1$ in $M_\XX$, divide by $D_0$ and add $p^{r_0}w_q$. The result projects exactly to $p^{2\sigma+2r_0}B_\gamma(\gamma)v$ and its difference lies in $D_0^{-2}\MM(\XX)$. We apply $B_\gamma(\gamma)$ again. The new difference lies in $M_\XX$, hence in $QM_\XX$ by triviality modulo $Q$ and rational coprimality of $Q$ with the denominators. Since $(\gamma-1)v\in M_Y$, one further cut lift replaces $B_\gamma(\gamma)^2$ by $B_\gamma(1)^2$ on the projection. Removing the unit gives
\[
 \mathscr P w=p^{A_o}v,\qquad(\gamma-1)w\in QM_\XX,\qquad
 A_o=2\sigma+3r_0+2b_\gamma .
\]
We work on the free presentation of Section~\ref{du:source}. The obstructions in Equation~\eqref{dr:interpolation} are linear on this presentation. On their joint kernel Lemma~\ref{du:glue} gives exact closure with $A=A_o+2\sigma+3r_0$, taking common maxima. Here $QN_i(T)$ gives the allowed coordinates and Frobenius contracts $\mathcal I_i$ since $\varphi Q=QP$ and $M>h_*$.

To realize the pair integrally we put the total Frobenius coordinate on the last step of each arc. At intermediate steps we take zero Frobenius coordinate and transport the $\gamma$ coordinates. Let $C$ denote the completed algebraic closure of $K$. All chart denominators are units over $W(C^\flat)$.

For the closed pair $(a',b')$ we adjoin $v_0'$ with
\[
 \varphi v_0'=v_0'+a',\qquad \gamma v_0'=v_0'+b' ,
\]
and let $\ker\chi_{\rm cyc}$ fix $v_0'$. By crystal functoriality the action on the chart basis factors through $\Gamma$.

On each finite $(\pi,z)$-adic quotient the action is trivial on the graded pieces and hence has order $p^a$. If $p^b$ kills the quotient, then for $h\ge a+b$,
\[
 \sum_{i=0}^{p^h-1}\gamma^i=p^{h-a}\sum_{i=0}^{p^a-1}\gamma^i=0 .
\]
Thus the sums at the cut tend weakly to zero. Transport gives continuity between cuts, and commutation with Frobenius extends by closure.

On the original test extension we lift the multiple of the unit in Lemma~\ref{du:glue} to $v_0$ in the chart. With $d=(\varphi-1,\gamma-1)$ the two projection equations give a common correction $t$ in the target kernel,
\[
 \mathscr P(a',b')=dv_0+dt=d(v_0+t).
\]
We take $t=0$ when the coordinates agree. Thus $v_0'\mapsto v_0+t$ extends $\mathscr P$ and commutes with $\varphi$ and $\gamma$, as well as $\ker\chi_{\rm cyc}$ since we work in the chart basis.

For a Frobenius-fixed quotient vector with lift $u$, Artin--Schreier and successive lifting on $W(C^\flat)\otimes_{\Z_p}\XX$ give a kernel vector $a$ with
\[
 (\varphi-1)a=(\varphi-1)u,\qquad \varphi(u-a)=u-a .
\]
After inverting $\mu$ we identify the target with the original extension by the integral comparison. The map respects both projections and reduces at every depth.

\paragraph{Length.}
There are at most $e$ orbits at an index and $O_d(f)$ in total across completions since each residue position occurs once. Thus the obstructions cost $O_d(fmb\log x)$ on a good target and zero on main lines and slots. The local dimension formula and the invariant description of torsion give $O_d(fN)$ generators per complete row.

The joint functionals inject into the dual of the presentation and vanish on $p^A$ times the joint kernel. Smith reduction adds at most $O_d(fNA)$ to its colength. This bound is uniform over finite families and depths.

Equations~\eqref{dr:cut} and~\eqref{dr:jet} give Inequality~\eqref{dr:length} since $j=6s$, $n\le s+4$ and $2^s\ge x^{11}$. As the primes dividing $dq_1$ form a fixed finite set,
\[
 \frac{m\sum_{p\mid dq_1}(\mathcal R_{r,p}+k\mathcal R_{1,p})\log p}{faL^3}
 \ll_d \frac{mN(1+k)A}{xbL^3}+\frac{m^2\log x}{xL^3}=o(1).
\]
\end{proof}

\subsection{Large unramified primes}\label{rd:tails}
Let $p\nmid dq_1M$. We use $Y_r=100b/r^8$ for good rows and $Y_1=x^6\sqrt b$ for the line rows, including their slots. For $p>Y_n$, $n=r,1$, put $H=100h_2^3+1$ and $J_p=2+\lceil2(b+H+t_0)/(p-1)\rceil$. We first suppose
\begin{equation}\label{dc:separation}
 \min_{\kappa\in\{b,G\}}\operatorname{dist}(\kappa,p\Z)>2H+10J_p+10t_0 .
\end{equation}

\Needspace{6\baselineskip}
\begin{lemma}[The separated primes]\label{rd:large}
Under Condition~\eqref{dc:separation}, every slot and every main line has zero tested image. For a good main target the joint image has at most $fm$ generators over $\OO$.
\end{lemma}
\begin{proof}
We realize the extensions at each depth before reducing them to the residue field. In the chosen packet let $A=\OO 1+I$. Evaluation on the matching trivial slot splits $A=\OO 1\oplus I$, with augmentation $\epsilon$. For a relation map $F$ the formula
\[
 a\longmapsto (\epsilon(a),F(a-\epsilon(a)1))\pmod{\pi^h}
\]
defines an equivariant map to the extension of the trivial module by $S/\pi^hS$ with cocycle $F(a_{\rm aug})$. Adding a copy of $S$ makes the map surjective. Embed $A[1/p]$ by columns in a sum of ambient representations and take a stable lattice in a rational complement. We complete $S$ with the other matching constituents. We have thus realized the extension as a subquotient of full copies.

The same construction permits subtraction of an integral finite class. Indeed we complete its crystalline extension by the other summands of the matching system, using the trivial slot for the quotient when $S$ is a main target or a positive slot. Pullback and pushout realize subtraction. In all these copies the labelled jumps and residual composition factors agree with those of the matching system.

\paragraph{The slot lattices.}
After a finite scalar extension we work over the residue field $k$. In the notation of Equation~\eqref{du:P} take the invariant parameter with
$X^{-1}=(p-1)^{-1}\sum_{\delta\in\Delta_p}\delta(\mu^{1-p})$
and first divisor $Q=X-y_0$, $y_0\equiv-p\bmod p^2$. Rescaling by a unit congruent to one modulo $p$ reconciles this choice with $X+p$. For $\chi(\gamma)=1+p$ we have in the residue ring
\begin{equation}\label{rd:series}
 \gamma X/X=1-X+2X^2+O(X^3),\qquad \varphi X=X^p.
\end{equation}
Indeed $\gamma\mu=\mu(1+\mu^{p-1}+\mu^p)$, so the difference of $\mu^{1-p}$ starts with $1+\mu$. In the tame average of $\delta\mu$ the coefficients below degree $p-1$ vanish and the coefficient there is $-1$ by the binomial formula. Hence $\gamma(X^{-1})-X^{-1}=1-X+O(X^2)$.

We intersect a composition flag in the Laurent localization with the residual Wach lattice. Each quotient embeds in its localization, so multiplication by $X$ is strict. Flatness of Frobenius then preserves both height bounds on the induced quotients. For the arrow into label $i$ write $[l_i,b_i]$ for these bounds. On a line normalize the Frobenius factor to $\alpha_i X^{v_i}$ with $\alpha_i\in k^\times$ by successive approximation on positive powers. Its cyclotomic multiplier satisfies
\[
 g_i=(X/\gamma X)^{v_i}\varphi(g_{i-1})=1+v_iX+O(X^2).
\]
Thus $(\gamma-1)/X$ has residue $v_i\bmod p$ on this line. On tame invariants $\gamma-1$ is divisible by $X$. At $X=y_0$, Proposition~\ref{du:input} gives the eigenvalues
\[
 \frac{(1+p)^{-j}-1}{y_0}\equiv j\pmod p ,
\]
since $y_0\equiv-p\bmod p^2$. The reductions at $y_0$ and zero agree, so the residues on the flag count precisely the labelled jumps modulo $p$.

For the slot of jump $e$, comparison with its usual line lattice gives $v_i=e+pd_{i-1}-d_i$. Taking the largest $|d_i|$ around a cycle gives $|d_i|\le J_p$. At label $i+1$ either $l_{i+1}\ge-H$ or $b_{i+1}\le H$. Since $p>H+t_0+J_p$, all slot shifts $d_i$ at this label have the same weak sign. Their residues $e-d_i$ lie in $[-J_p,t'-1+J_p]$.

By Condition~\eqref{dc:separation} this interval misses the far jumps. For $p>Y_r$ it also misses the middle jumps by $J_p<h_2/20$. Consequently the slot residues exhaust this interval's spectral multiplicities. Comparing sums of the integer representatives gives $\sum d_i=0$ over the slots at each label, so all $d_i=0$. The argument persists over unramified extensions.

\paragraph{The trivial slot.}
For an extension with both terms trivial we pull a composition series back to intermediate lattices of the full source. Let $T_0\subset T_1$ be consecutive inverse images, so $\pi T_1\subset T_0$. Inside $D(T_1)/\pi D(T_1)$, Proposition~\ref{du:input} gives
\[
 N(T_0)/\pi N(T_1)
 =\bigl(N(T_1)/\pi N(T_1)\bigr)\cap\bigl(D(T_0)/\pi D(T_1)\bigr).
\]
Thus the induced line has no parameter torsion and comes from the flag on the full lattice $T_1$. This lattice has the same rational labels, so the slot calculation applies at each step. We pass to the subquotient between the two endpoint lattices. Multiplication by $X$, $Q$ and $XQ$ is strict along its filtration, since each element acts injectively on every graded line.

Modulo $Q$, $\partial=(\gamma-1)/X$ vanishes on every graded line and hence is nilpotent. Specialization annihilates it by the polynomial of distinct jump eigenvalues. Separation writes this polynomial as $ZR(Z)$ with $R(0)$ a unit, so
\[
 \partial R(\partial)=0,\qquad R(\partial)\ \text{invertible}
 \quad\Longrightarrow\quad \partial=0\bmod Q .
\]
Thus $\gamma-1$ takes values in $XQ$ times the module.

We lift a fixed generator inductively through a bottom residual line. By the height bound its Frobenius difference $a$ has pole order at most $2b<p^2$, and its cyclotomic difference lies in $X^2 k[[X]]$. By commutation, $(\gamma-1)a\in X^2 k[[X]]$.

In the variable $Z=X^{-1}$ a highest pole of degree prime to $p$ leaves a nonzero term one degree lower. For degree $pj$ with $1\le j<p$ we subtract its leading multiple of $(Z^p-Z)^j$. By Equation~\eqref{rd:series} the difference of that multiple starts in degree $p(j-1)-1$ with nonzero coefficient. No lower monomial can cancel it, since a degree prime to $p$ would have to equal $p(j-1)$ and a smaller multiple of $p$ contributes only lower degrees.

Thus $a$ is regular. We solve $(\varphi-1)c=-a$ by contraction on positive powers and an unramified extension on constants. The remaining cyclotomic difference is positive and Frobenius fixed, hence zero. We obtain an unramified class at every depth, as required by the finite condition for the trivial slot.

\paragraph{Reduction of the other targets.}
Suppose the test values lie in $\pi^q$ at depth $h>q$. By exact orthogonality at depth $q$ we subtract a finite class and a lifted coboundary, writing
\[
 z=z_f+\partial t+\pi^q z',\qquad
 \pi^{-q}\langle z,\eta\rangle\bmod\pi=\langle\bar z',\bar\eta\rangle
\]
for finite tests $\eta$, by compatibility of the local invariant with coefficient inclusion. Pulling back to the smaller target before reduction keeps the residual extension a subquotient.

In a two-step flag with quotient the trivial line write the Frobenius and cyclotomic matrices as
\[
 \begin{pmatrix}\alpha_i X^{v_i}&f_i\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}g_i&\beta_i\\0&1\end{pmatrix}.
\]
The height bounds give $\operatorname{ord}_X f_i\ge\max(l_i,v_i-b_i)$ and $\beta_i\in Xk[[X]]$. In a positive slot $v_i=e$ and the order is at least $-H$. Since $0<e<p$, a constant change of lift removes the linear term of $\beta_i$. Commutation now gives
\[
 g_i\gamma f_i-f_i=\alpha_i X^e\varphi\beta_{i-1}-\beta_i\in X^2 k[[X]] .
\]
A leading degree in $[-H,0]$ would be congruent to $e\bmod p$, which separation excludes. Frobenius contraction splits the extension with zero cyclotomic error, excluding a first nonzero test value at every depth.

\paragraph{The main targets.}
The wild inertia invariants on a simple residual factor are nonzero and normality makes them the whole factor. Frobenius acts transitively on the tame characters. In dimension $d'$ we apply Shapiro over the unramified extension of degree $d'$ and project to an inducing line. Two models satisfy
\[
 v_i'-v_i=pd_{i-1}-d_i,\qquad |d_i|\le J_p
\]
by the cyclic height bound. Hence Condition~\eqref{dc:separation} makes the far and middle labels independent of the model.

For a far jump, Condition~\eqref{dc:separation} gives $\operatorname{dist}(v_i,p\Z)>6J_p$ after the shift by at most $J_p$ modulo $p$. For a middle jump we use $p>Y_r$ and the middle interval of Lemma~\ref{d02:lem:weights} to obtain the same inequality. In rank one only the far jump remains.

Changing the lift successively in degrees $j=0,\ldots,J_p+1$ uses the units $v_i-j$ and puts $\beta_i$ in $X^{J_p+3}k[[X]]$. For $a=f_i/X^{v_i}$ commutation gives
\[
 \varphi(g_{i-1})\gamma a-a=\alpha_i\varphi\beta_{i-1}-X^{-v_i}\beta_i,
 \qquad f_i\in X^{v_i}k((X^p))+X^{J_p+1}k[[X]] .
\]
For the inclusion remove the terms of $a$ of degrees divisible by $p$. By Equation~\eqref{rd:series} a first remaining degree $u$ contributes $-u$ times its coefficient at $u+1$, unless $u\equiv-1\bmod p$. In that case the coefficient at $u+2$ has factor $2u+\binom u2\equiv-1$. Neither term can occur below $J_p+3-v_i$.

We put $c_{i-1}=\lfloor v_i/p\rfloor$ and change basis by $X^{-c_i}$. By separation and the height bounds,
\[
 4J_p<r_i=v_i-pc_{i-1}+c_i<p-4J_p,\qquad
 \operatorname{supp}_{<0}(X^{c_i}f_i)
 \subset\{r_i-pj:1\le j\le J_p\}.
\]
Contraction removes regular terms modulo Frobenius differences. Subtracting these differences moves each remaining term to degree $-j$ at the preceding label. At a positive far label $\operatorname{ord}_X f_i\ge-H$ and separation excludes these powers before the shift.

We take $0<\theta_i<1$ with $p\theta_{i-1}=r_i+\theta_i$ cyclically. Under Frobenius the order of $X^a$ changes by
\[
 a+\theta_{i-1}\longmapsto pa+r_i+\theta_i=p(a+\theta_{i-1}).
\]
A negative minimum thus contributes to the difference in degree $r_i\bmod p$, impossible among the degrees $-j$. No nonzero Laurent vector is Frobenius fixed, so the Frobenius coordinate detects the class. For a largest $j\ge2$, cyclotomic invariance would require $r_i+j=0\bmod p$ at degree $1-j$. Thus at most one dimension remains per negative far or middle label, counting the $d'$ lifts once for each simple factor.

The digits exclude both the trivial and cyclotomic characters. The cohomology of each submodule therefore injects into that of the main target. A class trivial in a quotient lifts to the submodule by taking the inverse image of a splitting. The subquotient description survives this operation and Baer addition, so we can sum the preceding bounds along the flag.

By the tangent dimension formula and absence of invariants, reductions of integral finite classes account for every negative jump. The dual tests are torsion-free, so the nonzero Smith generators have independent leading residues on the free presentation. Each residue arises by division as above. Only the positive middle jumps remain, whence
\[
 \#\{\text{nonzero Smith generators}\}\le
 \#\{\text{positive middle jumps}\}=
 \begin{cases}
 fm &\text{on a good row},\\
 0 &\text{on a line}.
 \end{cases}
\]
\end{proof}
\subsection{The chosen coefficient places}\label{rd:chosen}
For $p\mid M$ the completion is $\Q_p$ and $p\ge b^{10}$. We use the tame extension of Proposition~\ref{rd:attach}, with inertia index $e=p^{a_*}-1$ and descent group $\Delta$ of order $a_*e$ prime to $p$. We include the trivial character, the chosen characters and their duals in a Frobenius-stable set. In this subsection $n=O((r+t_0)^2)$ bounds the number of distinct characters and the number of distinct jumps on a graph and its test extension. Let $q\le n^2$ be the largest Frobenius orbit length of their character ratios.

At a single label the large jumps have one sign. When they are positive we use $P_F\to I$ from Section~\ref{du:source}, and otherwise we use its twisted dual onto $S^\vee(1)$. In this orientation the jumps lie in $[-\eta,H_+]$ with $\eta=O(W+t_0+1)$ and $H_+=O(b)$. We may take $1\le\eta\le H_+$, so
\[
 p>40(H_+ n^2+n^3+1),\qquad H_++2\eta\le p-2 .
\]

\Needspace{17\baselineskip}
Let $K$ be the tame field above. We choose $\varpi$ with $\varpi^e=-p$ and a compatible tower of $p$-power roots. Over the unramified coefficient components we put
\[
 A=\prod_i\OO[[u]],\qquad v=u^e,\qquad E=v+p .
\]
We write $S_B$ for the $p$-completed divided-power envelope of $(E)$ over $A$. For each lattice $T$ in the chosen triples and their integral finite test extensions we use the covariant Kisin module $M$, its linearized Frobenius span $L=A\Phi M$ and $\mathcal L=S_BL$. The subscript $\mathrm{an}$ denotes passage to the analytic lattice. We normalize the Euler connection $\delta$ to extend $u\,d/du$ with zero residue at $u=0$.

\Needspace{7\baselineskip}
\begin{proposition}[Integral Kisin--Breuil comparison]\label{dc:tail}
The modules admit tame descent and satisfy
\[
 E^{H_+}M\subset L\subset E^{-\eta}M,\quad
 \delta\Phi=p\Phi\delta,\quad \delta\mathcal L\subset\mathcal L,\quad
 E\delta M_{\rm an}\subset M_{\rm an}.
\]
\end{proposition}
\begin{proof}
We first twist $T$ by $-\eta$. The decreasing filtration of $T(-\eta)$ has jumps in $[0,h]$ with $h=H_++\eta\le p-2$. All terms are crystalline over $K$ by Proposition~\ref{rd:attach}, rational splitting of the graph and the finite condition on the test extension.

Bhatt and Scholze \cite[Theorem~7.9 and Remark~7.11]{BhatSch} give the covariant evaluation on $(W(k_K)[[u]],(E))$, so in Liu's contravariant functor \cite{TLiu} we use $T(-\eta)^\vee$. On each coefficient summand we lift a basis modulo $u$ as in Proposition~\ref{du:input}. For $\sigma\in\Delta$ we take the residue action on unramified constants and put
\[
 c_\sigma=[\overline{\sigma\varpi/\varpi}],\qquad
 \sigma u=c_\sigma u,\quad c_\sigma^e=1,\quad
 \sigma E=E,\quad \varphi\sigma u=c_\sigma^p u^p=\sigma\varphi u .
\]
These actions lift those on $K$, so functoriality gives descent and equivariance of the arrows.

At zero rational comparison identifies the isocrystal with the crystalline module, with Frobenius transport from $M$ to $L$. Inertia $I$ fixes the residue field and $|I|=e$ is prime to $p$. After coefficient extension the projectors
\[
 e_\chi=\frac1e\sum_{\sigma\in I}\chi(\sigma)^{-1}\sigma
\]
are integral, so their ranks persist in the special fiber. Inverting $u$ and completing at $p$ recovers the restricted lattices on the tower with their maps and reductions.

Let $M_h,L_h$ denote the effective lattices. By Lemma~3.3.4 and Proposition~3.4.6 of \cite{TLiu}, linearized Frobenius identifies
\[
 S_B\otimes_{\varphi,A}M_h\simeq S_BL_h
\]
with the quasi-strongly divisible lattice of the restricted dual on the tower. Since the dual is $G_K$-stable, Lemma~3.5.3 of \cite{TLiu} gives $N(S_BL_h)\subset S_BL_h$. In the crystalline comparison $\delta=-N$ extends $u\,d/du$ with zero residue and $\delta\Phi=p\Phi\delta$.

After inverting $p$ we complete at a root of $E$. The divided-power filtration there equals the $E$-adic filtration, whose inverse image under linearized Frobenius is the Breuil filtration. Thus, writing $M_h,L_h$ also for the completions,
\[
 \operatorname{Fil}^j(L_h/E L_h)
 =\operatorname{im}\bigl(L_h\cap E^jM_h\longrightarrow L_h/E L_h\bigr).
\]
In a Smith basis an elementary divisor $E^{-i}$ of $M_h$ relative to $L_h$ contributes precisely for $j\le i$. Since $E^hM_h\subset L_h\subset M_h$, the $h$th filtered piece before specialization is $E^hM_h$. By transversality $E\delta$ preserves this piece. For $m\in M_h$ we have
\[
 E\delta(E^hm)-h(\delta E)E^hm=E^h(E\delta m),
\]
so $E\delta$ preserves $M_h$.

For a twist of jump $j$ we take $\Phi e_j=E^j e_j$. Writing $\delta e_j=g e_j$ we find $g=p\varphi g-j\delta E/E$. In the $\Phi e_j$ frame the zero-residue solution has coefficient
\[
 -j\sum_{a\ge1}\delta\log\varphi^a(E/p).
\]
Each $\varphi^a(E)/p$ is a divided-power unit with derivative $ep^{a-1}v^{p^a}$. Hence the series converges integrally and returning to the $e_j$ frame adds at most a simple pole. Tensoring by the inverse twist preserves both connection bounds. At every root the Smith calculation now gives elementary divisors $E^{-i}$ of $M_{\rm an}$ relative to $L_{\rm an}$ for the original jumps $i$. Since the transition inverts only $E$, monic division gives the integral inclusions, compatibly with both projections.
\end{proof}

We use Proposition~\ref{dc:tail} for the kernel, graph and quotient in the chosen orientation. We measure the three losses from projection, the connection and the filtration by
\[
 \rho=2(n-1)q,\quad c=(q+1)\eta,\quad B=(n+2)\eta .
\]
\Needspace{6\baselineskip}
\begin{lemma}[Integral lifting at a chosen place]\label{rd:tame}
The power $p^{3\rho+2c+B+\eta}$ annihilates the tested image at every depth.
\end{lemma}
\begin{proof}
Let $M_0,M_1,M_2$ correspond to the kernel, graph and quotient, with projection $f:M_1\to M_2$. The homology vanishes after \'etale localization and agrees with its flat Frobenius pullback off $E$. After inverting $p$, Weierstrass preparation gives finite support in the open disk. At zero the lengths satisfy
\[
 l_i=pl_{i-1}=\cdots=p^s l_i,\qquad l_i=0
\]
for a cycle of length $s$. Any largest remaining root valuation $V$ must be $1/e$, since pullback valuations are at most $V/p$. Pullback of a least valuation would then give a smaller one off $E$, a contradiction.

Thus a power of $p$ kills the homology, and \'etale vanishing now gives exactness after inverting $u$. Inside $M_0[1/pu]$ we have $M_0[1/p]\cap M_0[1/u]=M_0$. This proves middle exactness.

For the cokernel annihilator $I_i$ of $f$ at label $i$, the annihilator on Frobenius spans is $\varphi(I_{i-1})A$ by flat base change, and contains $E^{H_++\eta} I_i$. We put $\beta=\rho+1$ and $d=H_++\eta+\beta$. Since $v^{d-1}=(E-p)^{d-1}\in(E^{H_++\eta},p^\beta)$, the least $s_i$ with $u^{s_i}\in I_i+(p^\beta)$ satisfies
$ps_{i-1}\le s_i+e(d-1)$ by the free Frobenius basis $1,u,\ldots,u^{p-1}$. Hence $\max_i s_i<e$. Multiplication by $v^{d-1}$ now gives
\[
 v^d L_2\subset fL_1+p^\beta L_2 .
\]

Below degree $ep$ the divided-power coefficients in $v^j/j!$ are integral. The connection is triangular in $u$ with diagonal equal to the degree. In a fixed inertia space the degrees have the form $a+ej$, one $0\le a<e$ per character.

For the union of the three character sets let $P_1,P_2$ have as simple roots the distinct degrees $a+ej$ in $0\le j<d$ and $d\le j<2d$, respectively. Within a character every difference is a unit. For each degree there is at most one difference $D$ divisible by $p$ per other character. If $q'\le q$ is the ratio period, then
\[
 0<|(p^{q'}-1)D/e|<p^{q'+1},\qquad
 (p^{q'}-1)D/e\in\Z,\qquad v_p(D)\le q'.
\]
Thus $p^\rho$ clears the Lagrange denominators for the function equal to zero on the first interval and one on the second. Monic division gives integral $U,V$ with
\[
 UP_1+VP_2=p^\rho .
\]

On $v^d x$ for $x\in L_2$, $P_1(\delta)$ removes the low degrees of a lift modulo $p^\beta$, while $P_2(\delta)$ leaves only degrees at least $2ed$. Thus both results belong to $v^dfL_1+p^\beta L_2$ modulo $v^p L_2$. This submodule is stable under $\delta$ in the truncation. Cancelling $v^d$ by coefficient comparison leaves the error $v^{p-d}L_2$, already in $fL_1+p^\beta L_2$ since $p\ge2d$. Nakayama's lemma on the image of $p^\rho$ in the cokernel and faithful flatness of Frobenius give
\begin{equation}\label{rd:proj}
 p^\rho M_2\subset fM_1 .
\end{equation}
We can average the lift over $\Delta$ at no cost.

\paragraph{The correction at the roots.}
For each of the three modules put
\[
 Y=(E^{-\eta}M)^\Delta,\quad Z=(E^{-\eta}M/M)^\Delta,\quad
 J=Z[1/p],\quad D[y]=[E\delta y],\quad W_D=Z\cap D(J).
\]
The brackets denote principal parts modulo $M$. To see integrality of $D$, differentiate $E^{H_++\eta}y\in L$ and use $H_+\ge\eta$ to obtain $E^{2H_+}E\delta y\in\mathcal L$. Through degree $2H_++\eta-1$ in $E$, the coefficient of $E^k$ in $v^j/j!$ is integral, since it is $(-p)^{j-k}/(k!(j-k)!)$ for $k\le j$ and $k<p$. After division by $E^{2H_+}$ the discarded terms lie in $E^\eta L_{\rm an}\subset M_{\rm an}$. As $E\delta y\in E^{-\eta}M_{\rm an}$, monic division in the $M$ frame gives an integral remainder in $Z$.

In the filtration by $E^sL_{\rm an}$ the degrees of $J$ have the form $s=-i-h$ with $1\le h\le\eta$. On each graded piece $D$ acts by $-e\,p\,s$ since $\delta E=e(E-p)$. The product of the distinct linear factors $D+e\,p\,s$ annihilates $J$, so $D$ is semisimple there. The product over the nonzero eigenvalues has valuation at most $n\eta$, whence $p^{n\eta}W_D\subset DZ$. Since $v\sum_{j<\eta}p^{\eta-1-j}E^j=E^\eta-p^\eta$, we have $p^B W_D\subset D[vY]$.

For $y\in vY+\Phi M^\Delta$ define
\[
 z(y)=-\sum_{j\ge1}(p\Phi)^j\delta y,\qquad
 C(y)=[E(\delta y-z(y))].
\]
For $y'=vE^{-\eta}x$ with $x\in M^\Delta$ we have
$\delta\Phi^j y'\in p^{j-1-j\eta}v^{p^j}\mathcal L$.
Indeed $\varphi^j(E)/p$ is a divided-power unit, $\Phi\mathcal L\subset p^{-\eta}\mathcal L$ and $\delta\Phi^jx=p^{j-1}\Phi^{j-1}\delta\Phi x$. Differentiating the scalar factors preserves this bound. The valuation of $(p^j)!$ absorbs the denominators for $j\ge2$, so $p^\eta z(y')\in\mathcal L$. Expanding $(E-p)^{p^j}$ through degree $\eta-1$ and using $E^\eta L\subset M$ gives
\[
 [E\delta\Phi^j y']\in p^{p^j+j-(j+1)\eta}Z .
\]
For $m\in M^\Delta$, $w=\delta\Phi m$ has zero constant term. Its first degree $s$, truncated at $e$, satisfies $sp^q\ge e$ by the ratio period of its inertia character. In $\varphi^j$ of a coefficient of degree $a\ge s$ we can extract $u^{sp^j}$ integrally for $j\ge1$. For $a<ep$ the factorial is a unit, and for $a\ge ep$ we have $(a-s)p^j\ge a$. Hence
\[
 (p\Phi)^jw\in p^{-j(\eta-1)}u^{sp^j}\mathcal L .
\]
Multiplication by $p^c$ clears the first $q+1$ terms. For $j=q+1+t$ with $t\ge1$ the factorial contributes valuation at least $p^t$, so $p^c z(\Phi m)\in\mathcal L$.

To place the error in the rational image, we solve $\delta l=z(y)$ in the $L$ frame to order $\eta$ at each root with zero constant term. The coefficient at step $a$ is $-ep(a+1)\ne0$. Interpolation and averaging over $\Delta$ give $C(y)=D[y-l]\in D(J)$ since $L_{\rm an}\subset E^{-\eta}M_{\rm an}$. As $p^a Z\cap D(J)=p^a W_D$, the integral estimates imply
\[
 C(y')-D[y']\in p^{p+1-2\eta}W_D,\qquad p^c C(y'+\Phi m)\in W_D .
\]
Starting from a lift of $p^B w$ under $D$ for $w\in W_D$, we increase the precision by $p+1-2\eta-B>0$ at each correction. Completeness gives $p^B W_D\subset C(vY)$.

\paragraph{Lifting a finite class.}
Rational principal parts are exact and semisimplicity gives $D(J_1)\cap J_0=D(J_0)$. A representative of $\ker(Z_1\to Z_2)$ projects to an integral element. After multiplication by $p^\rho$ we subtract its lift by Equation~\eqref{rd:proj} and use middle exactness.

If $C(y'+\Phi m)=0$ on the quotient, we lift both entries after multiplication by $p^\rho$. For the error $w$ the integral estimate, middle exactness and the inclusion $p^B W_D\subset C(vY)$ give successively
\[
 \begin{aligned}
 p^c w&\in W_{D,1},\\
 p^{\rho+c}w&\in\im(W_{D,0}\to W_{D,1}),\\
 p^{B+\rho+c}w&\in\im(C(vY_0)\to W_{D,1}).
 \end{aligned}
\]
Subtracting the last correction lifts the pair with zero error after $p^{2\rho+c+B}$.

In the finite extension of the quotient we lift $p^\rho$ times the unit to an invariant vector $z_0$ by Equation~\eqref{rd:proj}. We write $y=(\Phi-1)z_0\in Y$ and $m=E^\eta y\in M^\Delta$. To evaluate $C$ we first change the lift to $z_*=p^\eta z_0+m$. Then
\[
 y_*=(\Phi-1)z_*
     =(p^\eta-E^\eta)y+\Phi m\in vY+\Phi M^\Delta ,
\]
since $v=E-p$. The Euler relation gives
\[
 -\sum_{j=1}^{a}(p\Phi)^j\delta y_*
   =\delta\Phi z_*-(p\Phi)^a\delta\Phi z_* .
\]
The last term tends to zero by the estimate for $(p\Phi)^j\delta\Phi m$ with $m=z_*$ in the test extension. Hence $z(y_*)=\delta\Phi z_*$ and $C(y_*)=[-E\delta z_*]=0$ by Proposition~\ref{dc:tail} and exactness of the rational kernel at the roots.

We lift the pair after multiplication by $p^{2\rho+c+B}$ and multiply once more by $p^c$ for integrality of the connection. We write $a_{\rm lift}=2\rho+2c+B$ and let $\tilde y$ denote the corrected difference. For the projection $f$ of the triple we have
\[
 f(\tilde y)=p^{a_{\rm lift}}y_*,\qquad C(\tilde y)=0 .
\]
We extend $M_1$ by a free summand with generator $e_*$ and put
\[
 \Phi e_*=e_*+\tilde y,\qquad
 \delta e_*=z(\tilde y)-\delta\tilde y .
\]
Then $\delta\Phi e_*=z(\tilde y)$ belongs to the divided-power Frobenius span and $C(\tilde y)=0$ implies that $E\delta e_*$ belongs to the analytic lattice. Shifting the series for $z(\tilde y)$ by one term gives $\delta\Phi e_*=p\Phi\delta e_*$.

Let $A_1$ denote the Frobenius matrix on $M_1$ and put $h=H_++2\eta\le p-2$. After twisting by $-\eta$ we have
\[
 A_0=E^\eta\begin{pmatrix} A_1&\tilde y\\0&1\end{pmatrix},\qquad
 B'=E^h A_0^{-1}
   =E^{H_++\eta}\begin{pmatrix} A_1^{-1}&-A_1^{-1}\tilde y\\0&1\end{pmatrix}.
\]
By Proposition~\ref{dc:tail} both $E^\eta A_1$ and $E^{H_+}A_1^{-1}$ are integral. Since $E^\eta\tilde y\in M_1$, both matrices in the display are integral, so the height is at most $h$. The twist preserves the connection bounds by the series in the same proposition.

For Proposition~2.3.4 of \cite{TLiu} take the saturated filtration
\[
 \operatorname{Fil}^h=\{x:A_0x\in(\operatorname{Fil}^h S_B)^{\oplus\operatorname{rk}A_0}\}.
\]
Since $A_0B'=E^h I$, divided Frobenius takes the columns of $B'$ to a basis times $(\varphi(E)/p)^h$, a unit. Rationally at each root the filtration is the intersection of the Frobenius span with $E^h$ times the analytic lattice. Both connection bounds preserve this intersection under $E\delta$, hence also its integral lattice by saturation.

The relation $\delta\Phi=p\Phi\delta$ gives the divided Frobenius identity for $-\delta$. With the same dual convention Theorem~2.3.5 and Lemma~3.3.4 of \cite{TLiu} give a semistable lattice with the required tower restriction. Zero residue at the origin implies crystallinity over $K$.
Undoing the twist, we extend $f$ by $F(e_*)=p^{a_{\rm lift}}z_*$. The identity
\[
 F(\Phi e_*)=p^{a_{\rm lift}}z_*+f(\tilde y)
 =p^{a_{\rm lift}}(z_*+y_*)=\Phi F(e_*)
\]
proves equivariance. Localization preserves the free extension, inducing $f$ on the kernel and multiplication by $p^{a_{\rm lift}+\eta+\rho}$ on the quotient. By full faithfulness \cite[Corollary~7.10]{BhatSch} all three maps are $G_K$-equivariant.

Thus the pushout represents $p^{3\rho+2c+B+\eta}$ times the given class over $K$. Since $\operatorname{cor}\circ\operatorname{res}=[K:\Q_p]$ is a $p$-unit, normalized corestriction descends this lift to $\Q_p$.
For $P_F\to I$ we lift the rationally trivial class of $a_{\rm aug}$, project to $S$ and reduce. Its cup with every finite test vanishes. For the dual projection we lift the finite test and evaluate on $(\pi^h i,0)$ as in Section~\ref{du:source}. Thus the same exponent suffices in either orientation.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Aggregate local length]\label{dc:aggregate}
The localized relation modules for the representations of Proposition~\ref{rd:attach} satisfy the aggregate estimate in Equation~\eqref{d02:eq:cup}.
\end{proposition}
\begin{proof}
We have $m$ good rows and $2\sum_j|\mathcal A_j|=mk$ weighted line rows. A free presentation of the tests on a complete row needs $O(fN)$ generators including torsion. For a joint image $J$ with $p^AJ=0$ and projections $J_i$ to any partition of the targets,
\[
 \nlen J\le O(fNA),\qquad J\hookrightarrow\bigoplus_i J_i,\qquad
 \nlen J\le\sum_i\nlen J_i .
\]
Thus we may sum over targets and prime ranges without a factor for the number of auxiliary systems.

Proposition~\ref{du:result} covers the unchosen unramified primes through $Y_r,Y_1$, and Proposition~\ref{dr:cost} covers $p\mid dq_1$, including the trivial slot. By Lemma~\ref{rd:tame} the chosen places contribute at most
\[
 O_d\bigl(mfN(1+k)(3\rho+2c+B+\eta)L\bigr)=o(faL^3),
\]
since the exponent grows polynomially in $x$. At separated primes above the cutoffs we apply Lemma~\ref{rd:large} and the bound $\sum_p D_p\log p\ll bL$ of Proposition~\ref{du:result}. Only $m$ good main targets remain, with at most $fm$ generators each, so their contribution is $O_d(fm^2bL)=o(faL^3)$.

At the remaining primes we use the unramified estimate $D_p\ll b/(p-1)$. For either cutoff $Y$ each remaining prime that fails Inequality~\eqref{dc:separation} divides a nonzero integer $\kappa+i$ with $\kappa=b$ or $G$ and $|i|\ll H+t_0+1+b/Y$. Indeed both centres exceed this bound and the logarithms of the integers are $O(L)$. Summing over their prime divisors we obtain
\[
 \sum_{\substack{p>Y\\\text{separation fails}}}D_p\log p
 \ll \frac bY\left(H+t_0+1+\frac bY\right)L .
\]
At $Y_r$ this is $x^{O(1)}L$, and at $Y_1$ it is $O(bL/x^{12})$. Charging every generator, including those for the zero slot, thus costs
\[
 O\big(mfN(x^{O(1)}L+kbL/x^{12})\big)=o(faL^3)
\]
since $mkN\ll x^{21/2}$ and $a=xb$. This exhausts the rows with their stated multiplicities.
\end{proof}
\endgroup

\section{One specialization for both finite bounds}\label{d02:dar:spec}\label{sec:regular}
For all good and main rows in both orientations we choose the common set $\mathcal J$ of Proposition~\ref{d02:dar:bounded} at depth $N$. We retain the first prime $P_0$, the characters $h_v$, the slopes $s_{v,T}$ and the normalized valuation $v(\ell)=1$ of Section~\ref{rev:descent}. With $t=t_0$ and $n_T=\operatorname{rank}T$ we have
\[
 e'_\ell=(4f+3)r v_\ell(G_{\rm ch})+2^{-\ell},\qquad
 v(D_T(0))\le b_T=(4f+3)n_T v_\ell(G_{\rm ch})<e'_\ell .
\]
We write $\phi_v,\phi'_v$ for the two Frobenius arguments of the relations at $v,\bar v$. On $X_{P_0}=y$, $X_v=s_{v,T}y$ for $v\ne P_0$ we use the last calculation in the proof of Proposition~\ref{d02:dar:bounded}. For $v(y)\ge\lambda$, $0<\lambda\le1$ and $N\lambda\ge H$, the quotient of the untied kernel by the tied kernel embeds in
\[
 \bigoplus_{v\ne P_0}\ \bigoplus_{g\in\{\phi_v,\phi'_v\}}
 \ker\big((1+y)T(g)-I\bmod\ell^H\big).
\]
At $w\mid\ell$ both characters restrict trivially, so the coordinate equations of Section~\ref{rev:descent} concern the same lattice in both charts. At each depth they impose the finite condition used in the orthogonality calculation preceding Section~\ref{du:source}.

\paragraph{Measure normalization.}
By Proposition~\ref{d02:prop:measures}, for $u_p=\one_{z=1}$ the exact
formula reads
\[
  F_{p,Q}(\vartheta^s)/F_{p,\varnothing}(1)
   =q(\vartheta)^{u_p}R_p(\vartheta,s)^{1+u_p}.
\]
We use the insertion law there at every retained unramified place.

We take a finite family of integral polynomials $P_i$ in at most $b_0$ variables. For $\lambda>0$ suppose we have points $x_i$ with
\[
 \min_u v(x_{i,u})\ge\lambda,\qquad v(P_i(x_i))\le b_i .
\]
We seek common arguments for the family and its first $m$ positive and negative powers.

\Needspace{7\baselineskip}
\begin{lemma}[Simultaneous roots]\label{d02:dar:roots}
For $\eta>0$ there are primitive $\ell$-power roots $\zeta_u$ of orders bounded in terms of $\ell,b_0,m,\lambda,\eta$ and the list $(b_i)$ alone, with
\[
 v(\zeta_u-1)\le\lambda/m,\qquad
 v\bigl(P_i((\zeta_u^j-1)_u)\bigr)\le b_i+\eta\qquad(1\le |j|\le m).
\]
\end{lemma}
\begin{proof}
In one variable put $v_\lambda(P)=\min_a(v(c_a)+a\lambda)$ and $\lambda_h=1/\varphi(\ell^h)$. Let $R_h$ count the roots of valuation $\lambda_h$ with multiplicity. Each such root contributes $\lambda_h$ relative to $v_0(P)\ge0$. If $v_\lambda(P)\le B$, Gauss multiplicativity therefore implies
\[
 \sum_{\lambda_h\le\lambda}|R_h|\lambda_h\le B .
\]
For $0<\delta<1$ we choose $h_*$ with $\delta\sum_{h\le h_*,\,\lambda_h\le\lambda}(h+1)^{-1}>B$. Some eligible $h$ must then satisfy $|R_h|\lambda_h(h+1)\le\delta$.

For $\alpha\in R_h$ the linear coefficient of $(1+\alpha+Y)^{\ell^h}-1$ has valuation $h$. From the Gauss valuation at $1$ we deduce
\[
 \sum_{\zeta^{\ell^h}=1}\min(1,v(\zeta-1-\alpha))\le h+1 .
\]
Averaging over primitive roots, we find one for which the total truncated sum over $R_h$ is at most $\delta$. Since this is less than one, truncation is inactive. All other roots contribute their Gauss values exactly, so $v(P(\zeta-1))\le v_{\lambda_h}(P)+\delta$.

We include the substitutions $X\mapsto(1+X)^j-1$ for $1\le |j|\le m$, clearing Laurent powers by units on the disk. For $j>0$ and $v(x)\ge\lambda$ the constant term gives
\[
 \sum_{(1+z)^j=1+x} v(z)=v(x)\quad(x\ne0),\qquad
 \max_{(1+z)^j=1+x}v(z)\ge\lambda/j.
\]
For $x=0$ take zero. Since $v((1+x)^{-1}-1)=v(x)$, inversion covers $j<0$. Thus all witnesses have coordinate valuations at least $\lambda/m$ after lifting.

At each step we fix one coordinate, retaining the preceding choices and leaving the others at their individual witnesses. For the product put
\[
 \delta=\frac{\min(1,\eta)}{b_0+2},\qquad B=1+2m\sum_i b_i .
\]
Each excess over the Gauss valuation is nonnegative and their sum is at most $\delta$. Since $v_{\lambda_h}\le v_{\lambda/m}$, after $h\le b_0$ steps the sum of witness bounds is at most $2m\sum_i b_i+h\delta<B$, and each loss is at most $b_0\delta<\eta$.
\end{proof}

\Needspace{13\baselineskip}
We combine the rows for $\iota$ and $\bar\iota$, all quotient arguments and both signs of each measure before applying Proposition~\ref{d02:dar:bounded}. In the opposite chart the same character has inverse root values. Thus we use Lemma~\ref{d02:dar:roots} with both signs of the power on the common set of primes. For each power and orientation we denote the rigidified Selmer length of a row by $\mathrm{sel}$ and the total ramification cost by $\mathrm{ram}$.

\Needspace{7\baselineskip}
\begin{proposition}[One character in both orientations]\label{d02:dar:common}
One regular character $\xi_\iota$ satisfies, for every prescribed pair and sign,
\[
 \max\{v_\kappa(R_p(\xi_\iota^j,s)),\,\mathrm{sel},\,\mathrm{ram}\}\le e'_\ell
 \qquad(1\le j\le m,\ \kappa=\iota,\bar\iota).
\]
\end{proposition}
\begin{proof}
On the tied line we multiply the chosen minor by the kernel determinants. Each determinant has unit leading coefficient and degree at most $n_T$. For small rational $\lambda>0$ we attain the Gauss valuation of the product at $v(y)=\lambda$ by avoiding finitely many residues over the algebraic closure. Smith reduction then gives
\[
 \min_{\text{untied minors }D} v(D(y))
 =\operatorname{length}(\text{untied kernel})
 \le b_T+2n_T(|\mathcal J|-1)\lambda .
\]
We take a minimizing minor for each row.

For each signed measure we evaluate the group ring at $\prod_v(1+X_v)^{h_v}$ with exponents in $[0,\ell^N)$, using the avatar of the inverse character. For a term $\vartheta(u)$ the sign $s$ specifies the argument $x/\bar x=u^{-s}$. The inverse avatar thus takes the value $\vartheta^s(u)$.

On the line $X_{P_0}=Y$ with $X_v=0$ otherwise, we multiply the polynomial at the first prime by the remaining Euler factors according to the insertion rule. Here $A=A_v(1+Y)$ with $A_v$ the fixed unit. We clear negative powers with $1+Y$. The identity holds at every root, hence modulo the monic polynomial $(1+Y)^{\ell^N}-1$. Each cleared factor is linear with unit leading coefficient.

Let $a_p=v_\iota(F_{p,\varnothing}(1))$. At a chosen $w_0\nmid\ell$ the nonidentity generator values have order dividing $n=q_{w_0}-1$. Since
\[
 n\mid G_{\rm ch},\qquad \prod_{\zeta^n=1,\ \zeta\ne1}(1-\zeta)=n,
\]
the approximation at the first prime bounds the valuation of the constant term by $a_p+4v_\ell(G_{\rm ch})$. At a point attaining the Gauss valuation of the product the remaining factors add at most $2|I_p|(|\mathcal J|-1)\lambda$.

In the binomial expansion at $v(Y)=\lambda\le1$ the congruence error satisfies
\[
 v((1+Y)^{\ell^N}-1)\ge\min_{1\le a\le\ell^N}
 \{N-v_\ell(a)+a\lambda\}\ge N\lambda .
\]
We choose $N\lambda$ larger than the preceding bounds and $H$.

Since the bound on $|\mathcal J|$ is independent of $N$, we can choose $0<\lambda<1/(8m)$ so that every error proportional to $\lambda$, including $2m|\mathcal J|\lambda$, is below $2^{-\ell-1}$. With slack $2^{-\ell-1}$ in Lemma~\ref{d02:dar:roots} we bound the orders of all roots. We then choose $N$ large enough for this bound and the disk estimates.

The product $\prod_v\zeta_v^{h_v}$ defines the avatar of $\xi_\iota^{-1}$. Each order exceeds $8m$ since $v(\zeta_v-1)\le\lambda/m$. Moreover
\[
 v(\zeta_v^j-1)\le jv(\zeta_v-1)\le\lambda,\qquad 1\le j\le m ,
\]
so all these powers retain exact support.

In each chart we subtract its own $a_p$ and divide by $1+u_p$ in the measure ratio, since $N_Q$ is an $\ell$-unit. The minor bounds are strictly below $H$. If a divisible Selmer group contained an element of annihilator depth greater than $H$, the $\ell^H$-torsion of its cyclic submodule would have normalized length $H$, contrary to the finite bound.
\end{proof}

By Section~\ref{d02:dar:rows} the auxiliary pairs avoid $\ell MN_{\rm lev}$. The tame norm-one class character has weight zero and trivial avatar above $\ell$ by splitting. Thus $\ell\nmid q(\xi)$ for every required power, and both orientations use the same Bessel plane, quotient frame and integral operators of Sections~\ref{sec:cm}--\ref{sec:completion}.

\section{Restricted projection and the signed determinant}\label{d02:dar:assembly}\label{sec:last}
\subsection{Clearing the projected tests}\label{dc:projection}
We fix the character of Proposition~\ref{d02:dar:common} and a chart above $\ell$. To bound the denominators of the projections we work on the tests orthogonal to the false lifts. For the auxiliary primes we use the index set $J$ until we return to the tests below.

Let $h_1$ be the norm-one class number at the chosen level and put $v(\ell)=1$, $\mathfrak g=v(G_{\rm ch})$, $t=t_0$ and $h_2=r^8$. With the integer $X_{\rm odd}$ for odd characters specified below we set
\begin{equation}\label{dc:fixed}
 \begin{aligned}
 c_{\rm aux}&=8ft+2+(4t+1)h_2^{22}+h_2,\\
 K_\ell&=(1+2t)e'_\ell+t v(X_{\rm odd})+(c_{\rm aux}+2)\mathfrak g+v(h_1).
 \end{aligned}
\end{equation}
For the rows of Section~\ref{d02:dar:rows} we take $q=n_s+t'$ with $(n_s,t')=(r,t)$ at a good stage and $(1,2z-1)$ on a main line. A matching system consists of the main constituent and $t'$ slots. We write $\pi_\vartheta$ for projection onto $R_\vartheta=u_{j,\vartheta}(G_j)$ and $\Pi_\alpha$ for projection onto the main line $\alpha$.

We take integral tests $X$ orthogonal to the false lifts. On a main line we pair $\Pi_\alpha X$ with an opposite test $Y$ such that $h_1Y$ belongs to the dual lattice. We use one operator $C_{j,\iota}$ on $R_\vartheta$ for all $X$.

\Needspace{7\baselineskip}
\begin{proposition}[Restricted projection]\label{dc:clear}
There exists $C_{j,\iota}$ making every $C_{j,\iota}\pi_\vartheta X$ integral, with
\[
 v(\det C_{j,\iota})\le D(\mathscr L_{j,r,\ell}+rK_\ell),\qquad
 |\langle Y,\Pi_\alpha X\rangle|_\iota\le\ell^{\mathscr L_{\alpha,1,\ell}+K_\ell}.
\]
\end{proposition}

\paragraph{The auxiliary primes.}
For each distinguished row $R_\lambda$ we take a sufficiently large coefficient ring $O$ and put $m_*=\ell^\nu$. We write $F=E^+$, $N_0=dq_1$, $y=N_0+t'+3\le h_2$ and let $c$ denote complex conjugation. We have $E\subset\Q(\mu_{N_0})$, $t\le N_0$, $E=F(i)$ and $f>4$. Since the places over two split, $E/F$ is unramified at all finite places.

We choose $\gamma\in G_E$ whose image generates the cyclotomic image topologically. This is possible even at two since $\mu_4\subset E$. For $0\le e<t'$ we put
\[
 a_0=\gamma^{-1},\qquad \zeta_e=\chi^{-e},\qquad d_e=\zeta_e(a_0)-1 .
\]

We choose $s\subset\ker\chi$ finite so that $s\cup\{a_0\}$ detects every $\zeta_e$-cocycle unramified off $\ell$ at every depth. We put $K=E(\mu_\ell)$. Averaging over the prime-to-$\ell$ quotient bounds the residual restriction kernel by one dimension. Kummer theory and the Minkowski bound for conductor dividing $N_0\ell$ give
\[
 \dim_{\mathbb F_\ell}Z_{\rm res}
 \le 1+\dim_{\mathbb F_\ell}(\OO_K[1/\ell]^\times/(\OO_K[1/\ell]^\times)^\ell)
     +\dim_{\mathbb F_\ell}\operatorname{Cl}(K)/\ell
 \ll N_0\ell\log(2N_0\ell)
\]
for this residual space, since $[K:\Q]\le N_0\ell$.

By density we can detect residual cocycles by evaluation at $a_0$ and at most as many kernel points per exponent as the residual dimension. For detection at any depth after scalar extension, we divide a nonzero cocycle by the largest common power of the uniformizer and reduce. Thus for $\ell\le y^2$ and large $x$ we can fix, before choosing $\nu$,
\[
 |s|\le y^9,\qquad J=\{1,\ldots,t'-1\}\times s,\qquad J_e=\{e\}\times s\ (0<e<t'),\qquad J_0=\varnothing ,
\]
with lexicographic order on $J$.

\Needspace{10\baselineskip}
For $0<e<t'$ let $Z_e^-$ consist of the $O/m_*O$-valued $\zeta_e$-cocycles unramified off $\ell$ with
\[
 z|_{\ker(\chi_{\rm cyc}|_{G_{E_w}})}=0\quad(w\mid\ell),\qquad
 z^c(g)=z(cgc)=-z(g).
\]
We write $h_E$ for the ordinary class number.

\Needspace{7\baselineskip}
\begin{lemma}[Auxiliary arithmetic]\label{dc:global}
There is a multiple $X_{\rm odd}$ of $h_E$ such that
\[
 \operatorname{length}_{\rm norm}Z_e^-\le v(X_{\rm odd}),\qquad
 \log X_{\rm odd}\ll N_0^9\log(2N_0).
\]
\end{lemma}
\begin{proof}
A $\Z_\ell$-basis reduces the assertion to $\Z_\ell$ with the same normalized length. We write $G_0=\operatorname{Gal}(E/\Q)$, $g_0=|G_0|$, $n=e+1$, $\epsilon=(-1)^n$ and
\[
 D_n=nN_0(n+1)!,\qquad
 A_n=\left|\prod_{\psi\in\widehat G_0,\ \psi(c)=\epsilon}D_nL_{N_0}(1-n,\psi)\right|,
\]
omitting factors at $N_0$. The formula $L_{N_0}(1-n,\psi)=-N_0^{n-1}\sum_a\psi(a)B_n(a/N_0)/n$ over unit residues and $(j+1)!B_j\in\Z$ give integrality by Galois invariance. Parity and the functional equation give nonvanishing. The same expansion with $|B_j|\le 2j!$ gives $\log A_n\ll N_0n\log(2N_0n)$.

For $\ell>2N_0$ map to cohomology with coefficients $(\Q_\ell/\Z_\ell)(-e)$. Coboundaries are even under raw conjugation, so this map is injective. The local classes vanish over $\ell$ by divisibility on the procyclic image and at other finite places by the same argument on the unramified quotient. The natural conjugation sign is $\epsilon$.

For $S$ consisting of infinity and the primes of $N_0\ell$, Poitou--Tate bounds the length by that of $H^2(G_{E,S},\Z_\ell(n))^\epsilon$. The abelian extension $E/\Q$ ramifies only in $S$, and $\chi(G_E)=\Z_\ell^\times$ with $2\le n<\ell-1$ excludes torsion in $H^1(G_{E,S},\Z_\ell(n))$. Splitting the equivariant Fitting identity of Gambheera and Popescu \cite[Theorem~7.16]{GP} over an unramified extension gives
\[
 \operatorname{length} H^2(G_{E,S},\Z_\ell(n))^\epsilon
 =\sum_{\psi(c)=\epsilon}v(L_S(1-n,\psi^{-1}))=v(A_n),
\]
since the extra Euler factors and $D_n$ are units.

For $\ell\le2N_0$ put $b'=1+N_0\ell$, $M_j=N_0\ell^j$, $F_j=\Q(\mu_{M_j})$. For large $j$, restriction to $F_j$ is additive and unramified everywhere. Indeed the local decomposition groups above $\ell$ decrease to subgroups of the cyclotomic kernel, and the zero set is open. On $F_\infty=\bigcup_j F_j$ denote this restriction by $u$. Under the twisted action $(\sigma u)(x)=\chi(\sigma)^{-e}u(\sigma^{-1}x\sigma)$ its translates form a $G_0$-module with $cu=\epsilon u$. We apply the integral Stickelberger annihilator to the class group of $F_j$, then restrict. It gives
\[
 T_j u=0,\qquad T_j=\sum_{a\in(\Z/M_j)^\times}
 \left\lfloor b'a/M_j\right\rfloor a^{n-1}[a],
\]
where $1\le a<M_j$ and $[a]$ acts on $E$. The twisting factor converts inverse conjugation to the stated action. Expanding $(b'a-M_j\lfloor b'a/M_j\rfloor)^n$ and permuting the residues gives
\[
 n(b')^{n-1}\psi(T_j)\equiv
 ((b')^n-1)M_j^{-1}\sum_a\psi(a)a^n\pmod{M_j}.
\]
Bernoulli summation on each progression modulo $N_0$ gives limit $-n L_{N_0}(1-n,\psi)$ for the normalized sum, times $1-\psi(\ell)\ell^{n-1}$ when $\ell\nmid N_0$ by subtraction of the multiples of $\ell$. Thus $T_j$ converges in $\Z_\ell[G_0]$ by Fourier inversion. The quotient by $c-\epsilon$ is free of rank $g_0/2$ even at two. The determinant of multiplication by the limit kills $u$ by the adjugate and divides $A_n((b')^n-1)^{g_0}$ in $\Z_\ell$. After this multiplication the cocycle descends to an abelian quotient on which conjugation is trivial, so a further factor two kills it.

The residual dimension estimate above gives at most $R=O(N_0^5)$ generators by applying it to the socle. Hence take
\[
 X_{\rm odd}=h_E\prod_{n=2}^{t} A_n
 \prod_{\ell\le2N_0}\prod_{n=2}^{t}
 \big[2 A_n((1+N_0\ell)^n-1)^{g_0}\big]^R .
\]
The displayed bounds, $t\le N_0$ and $\log h_E\ll N_0\log(2N_0)$ give the assertion.
\end{proof}

\paragraph{Ordered choice of primes.}
For $\rho_F=\chi\epsilon_{E/F}$ we take the Selmer group dual to $\rho_F^{-e}$ modulo $\ell^\nu$ over $F$. On the primal group we impose zero at infinity and at the $k'$ earlier split primes of this type. Above $\ell$ we take the classes inflated from $\rho_F$, and elsewhere the unramified classes.

The Greenberg--Wiles product of local ratios equals $\ell^{-\nu(f+k')}$. Indeed the image at the coefficient places is procyclic with $|H^1|=|H^0|$, the action at infinity is trivial and the earlier norms are one modulo $\ell^\nu$. For $\ell=2$ the places above two split, so the local image lies in $1+4\Z_2$.

Let $D_\nu$ denote the dual group at depth $\nu$. For a depth increase of one the coefficient sequence costs at most a factor $\ell$ each in the primal kernel and invariants. The primal conditions reduce surjectively by procyclic $H^2=0$ and the zero restrictions. Thus duality gives
\[
 \frac{|D_\nu|}{|D_{\nu-1}|}\ge\ell^{f+k'-2},\quad
 |\ker(D_\nu\to D_1)|\le |D_{\nu-1}|,\quad
 \dim_{\mathbb F_\ell}\im(D_\nu\to D_1)\ge f+k'-2 .
\]
Inflation costs at most two dimensions on restriction to $G_{E(\mu_{m_*})}$ since the Sylow $\ell$-subgroup of the quotient needs at most two generators. As $f+k'-4>k'$, we can choose $\psi$ independent modulo $\ell$ of all earlier choices of this type. On this subgroup the restrictions are additive, so Nakayama gives an element with new value one and all earlier values of this type zero.

We apply the separating polynomial in conjugation by $\gamma$ with roots $\chi(\gamma)^{a+1}$ for $0\le a<t'$, $a\ne e$, using products and powers in the subgroup. The resulting element $u$ annihilates all earlier dual values and satisfies
\[
 \psi(u)=P_e^{\rm sep}=\prod_{0\le a<t',\,a\ne e}(\chi(\gamma)^{e+1}-\chi(\gamma)^{a+1}).
\]
For $i=(e,g)$ put $w^c=cwc$ and prescribe geometric Frobenius by
\[
 \phi_i=\gamma_*^{b'm_*}gg^cu(u^c)^{-1},\qquad
 0\le b'\le n_s,\qquad \det(1-R_\lambda(\phi_i))\in O^\times .
\]
By the scalar calculation in the proof of Lemma~\ref{d02:dar:rigid}, each residual eigenvalue excludes at most one $b'$. The inertial correction preserves depth-$m_*$ evaluations. Oddness of $\chi\rho_F^e$ at $c$ makes all earlier dual values zero and the new one $2P_e^{\rm sep}$.

We include all cocycles unramified off $\ell$ at this depth in the finite quotient. Chebotarev gives a new split degree-one prime with $Q_i\equiv1\bmod m_*$. We take a tame generator $\tau_i$ of logarithm one and the inverse conjugates $\phi'_i,\tau'_i$.

For a slot cocycle $z$ unramified outside $\ell$ and these pairs, impose vanishing on the local cyclotomic kernels over $\ell$ for $e>0$. Its symmetrization $z_+=z+z^c$ extends by zero at $c$ with action $\rho_F^{-e}$. At a real involution $gc$ we have $g^c=g^{-1}$ and $\chi(g)=1$, so $z_+(g)=0$ even at two. Over $\ell$ it inflates from $\rho_F$, by squaring outside $G_E$ and dividing by two at nonsplit odd places.

For $\delta=\tau_i,\phi_i$ we have $z(\delta)-z(\delta')=z_+(\delta)$. If earlier tame differences and earlier same-type Frobenius differences vanish, reciprocity against $\psi$ leaves only the new prime. Earlier other types pair unramified classes, and later primes have zero old dual value. Thus $2P_e^{\rm sep}z_+(\tau_i)=0$. For $z$ unramified off $\ell$ the prescription also gives $z_+(\phi_i)=2z_+(g)$.

We put $h_0=\max_{0<a<t'}v(\chi(\gamma)^a-1)$, zero for the empty set, $C=\ell^{yh_0}$ and
\[
 s_*=\{a_0\}\sqcup s\sqcup\{\tau_i,\tau'_i:i\in J\}.
\]
Every difference between distinct $\zeta_e(a_0)$ has valuation at most $h_0$. Thus $C$ clears every Lagrange denominator and is divisible by $4P_e^{\rm sep}$ and $4d_e^2$ for $e>0$, including at two where $h_0\ge2$ if $t'>1$. Hence $Cz_+(\tau_i)=0$ under the earlier ties.

For $\ell>y^2$ the residual cyclotomic image is full and $C=1$. Otherwise $h_0\le\mathfrak g$ by evaluating the powers on a chosen residue norm away from $\ell$ and using the factors of $G_{\rm ch}$. Consequently
\[
 (2t'|s_*|+|J|+1)v(C)\le(4t+1)y^{22}\mathfrak g .
\]
Let $Z_1$ impose zero tame values and zero same-type Frobenius differences. For $e>0$ we evaluate $(a_0-1)\rho_0$ in Equation~\eqref{dc:rels} and use vanishing on chosen inertia,
\[
 0=d_e\big((b_\lambda-1)^{-1}z(\gamma_\lambda)+z(a_0)\big)=d_ez(a_0).
\]
The map $z\mapsto z^c-z$ lands in the odd module whether or not $c$ stabilizes $Z_1$. On its kernel $4z(g)=0$ for $g\in s$, so detection gives $4d_ez=0$, hence $Cz=0$. Thus $Z_1/Z_1[C]$ has normalized length at most $v(X_{\rm odd})$.

For $e=0$ we impose unramifiedness over $\ell$, so class field theory bounds the remaining length by $v(h_E)$. By Hilbert 90 the map $z\mapsto z/\bar z$ takes the ray class group onto the norm-one quotient. At inert places we can remove the valuation by a base uniformizer, whence $\log h_1\le\log h_E+O(f\log M)$.

\subsection{The simultaneous relations}\label{dc:relations}
For a matching system $\lambda$ we take $\mathbb T_\lambda=A_\lambda\mathbb T$ and $\rho=(U_x)_x$ on the packet of Section~\ref{rd:packet}. At matching points $x\in\mathcal X$ we use the lattice
$R_x\oplus\bigoplus_{e<t'}O\zeta_e$ and elsewhere a stable lattice. Split Frobenius density and the simultaneous comparison put all characteristic coefficients in the scalar Hecke order $\mathbb T_\lambda$. Residual characteristic polynomials give the same residual semisimplification throughout the packet.

We take the augmentation ideal $I_0$ in $\mathfrak R_0=O[X_i:i\in J][G_E]$ and extend scalars to $\mathfrak R=\mathbb T_\lambda[X_i:i\in J][G_E]$ only for the trace calculation. We choose $y_a=g_a-1$ spanning the simultaneous augmentation lattice $I$ over $O$ and write $\mathbf y=(y_a)_a$. We permit repetitions subject to the common evaluation relations. For $x\in\mathcal X$ choose inertia $\gamma_x$ acting by $b_x$ on $R_x$ with $b_x-1$ a unit and trivially on the slots. Put
\[
 k_0=\prod_{x\in\mathcal X}\frac{b_x-\gamma_x}{b_x-1},\quad
 n_\lambda=\frac{\gamma_\lambda-1}{b_\lambda-1},\quad
 \rho_0=n_\lambda+(1-n_\lambda)(a_0-1),\quad
 q_e=C\prod_{a\ne e}\frac{a_0-\zeta_a(a_0)}{\zeta_e(a_0)-\zeta_a(a_0)} .
\]
On matching rows $k_0$ kills the main summand and fixes the slots. Hence $\rho_1=q_0k_0$ has trace $C$ there and $\rho_1\rho_0$ acts by zero. Here $q_e$ denotes only the interpolation polynomial.

For the integral polynomials $H_i$ constructed before Proposition~\ref{dc:split}, with $H_i(Q_i^e)\equiv1\bmod m_*$, put
$\theta_i=\tau_i-1-X_i H_i(\phi_i)(\phi_i-1)$ and define $\theta'_i$ using the primed generators. We take relation rows $B$ over $\mathfrak R_0$ satisfying
\begin{equation}\label{dc:rels}
 B\mathbf y\in\ker\rho+m_*I_0+\sum_i(\mathfrak R_0\theta_i+\mathfrak R_0\theta'_i)+I_0\rho_0
\end{equation}
in $\mathfrak R_0$, with $\ker\rho$ computed on the packet. Let $\mathfrak j\subset\mathbb T_\lambda[X]$ be the ideal generated by the traces of the evaluations of $m_*g,\theta_i g,\theta'_i g$ for $g\in G_E$.

\Needspace{7\baselineskip}
\begin{lemma}[Trace multiplier]\label{dc:trace}
For a square matrix $B$ of relation rows there exists $F_B\in\mathbb T_\lambda[X]$ such that
\[
 F_B\det\rho(w)\in\mathfrak j\quad(w\in I_0),\qquad
 F_B(x)=C\det U_x(B)\quad(x\in\mathcal X).
\]
\end{lemma}
\begin{proof}
For $A_i=E_{a_i b_i}\otimes\rho(g_i)$ we group the terms of the formal logarithm by primitive cyclic words $[w]$. With $t_w$ and $A_w$ the products in word order, we obtain degree by degree
\[
 \det\Big(1-\sum_i t_i A_i\Big)=\prod_{[w]}\det(1-t_w A_w).
\]
A word contributes only for a diagonal matrix unit, in which case its factor is a group characteristic polynomial. Substituting the scalar coefficients with a degree variable puts the block coefficients in $\mathbb T_\lambda[X]$ even at two.

By cyclicity $\mathfrak a=\{u:\tr\rho(ug)\in\mathfrak j\ \forall g\}$ is a two-sided ideal. Since the $y_a$ span modulo the evaluation kernel, we can choose $B_1$ with $B\mathbf y\equiv B_1\mathbf y\rho_0\bmod\mathfrak a$. Right multiplication by $\rho_0$ commutes with the left action, so the adjugate identity modulo $\ker\rho$ gives
\[
 P(T)=\det\rho(B-TB_1),\qquad I_0P(\rho_0)\subset\mathfrak a .
\]
Thus $F_B=\tr\rho(\rho_1P(\rho_0))$ has the stated evaluations. For $w\in I_0$ the Cayley--Hamilton formula for the adjugate gives a group-ring polynomial $w'$ with $\rho(w'w)=\det\rho(w)\,1$. Hence
\[
 F_B\det\rho(w)=\tr\rho\big(w'wP(\rho_0)\rho_1\big)\in\mathfrak j .
\]
\end{proof}

\paragraph{The main minor.}
We retain $\mathrm{sel}$ and $\mathrm{ram}$ from Proposition~\ref{d02:dar:common}. At $X=0$ a vector in the divisible kernel of the $R_\lambda$-rows amounts to a map $F:I\to T/m_*T$ into the distinguished lattice, with
\[
 z(g)=F(U(g)-1),\quad z(gg')=z(g)+R_\lambda(g)z(g'),\quad
 z(\tau_i)=z(\tau'_i)=z(\gamma_\lambda)=0 .
\]
Indeed the common linear relations and $gg'-1=(g-1)+g(g'-1)$ give exactly the equivariant maps. The last vanishing follows by evaluating $w\rho_0$ for $w=\gamma_\lambda-1$, since $R_\lambda(n_\lambda)=1$. Tame vanishing removes triangle ramification. Section~\ref{dc:lengths} bounds the loss on imposing the local finite conditions by $\mathscr L_{T,\ell}$.

Proposition~\ref{d02:dar:common} bounds the remaining rigidified Selmer kernel. The $m_*$ rows give full rank, so Smith reduction of a finite generating stack provides a full minor of valuation at most $b_0=\mathrm{sel}+\mathscr L_{T,\ell}$. Combining its rows with the matrix units of Lemma~\ref{d02:dar:rigid} and replacing the two tame relations by polynomial ties gives a square $B_0$ with
\[
 v(\det R_\lambda(B_0)(0))\le\mathrm{sel}+\mathscr L_{T,\ell}=b_0 .
\]

\paragraph{The character minors.}
We include among the $g_a$ the tame generators at chosen and moving places off $\ell$ and their inverse conjugates, collectively $\mathcal W$, together with augmentation generators $s_0$ and $s_*=\{a_0\}\sqcup s\sqcup\{\tau_i,\tau'_i:i\in J\}$. On full inertia we have
\[
 o_\delta(U(\delta))(U(\delta)-1)=0,\qquad
 o_\delta(X)=\begin{cases}
 \psi(\delta)-X &\text{at moving places},\\
 \sum_{a=0}^{G_{\rm ch}-1}X^a &\text{at chosen places}.
 \end{cases}
\]
Consequently $\sum_{\delta\in\mathcal W}v(o_\delta(1))\le2\,\mathrm{ram}+8f\mathfrak g$.

At a slot $\zeta_e$ we delete the $\mathcal W$-columns of Equation~\eqref{dc:rels} and project onto $s_0$. The quotient of the constant coordinates by the projected rows is a finite $O$-module killed by $m_*$. Each functional on it defines a cocycle zero on $\mathcal W$ and $s_*$, hence unramified off $\ell$ and zero by detection. Finite duality therefore gives all unit rows.

For simultaneous lifts let $\nu_i$ be correct on the earlier slots and $m_j$ on the next slot. Writing $\nu_{i,j}$ for the coordinates there, we replace
\[
 \nu_i\longmapsto \nu_i+\sum_j(\delta_{ij}-\nu_{i,j})m_j .
\]
The corrections vanish on the earlier slots. After eliminating $s_0$ we denote the remaining rows by $K_e\subset O[X]^{s_*}$ and the image of a coordinate vector for $U(g)-1$ by $v_g$. Modulo $K_e$ we have
\begin{equation}\label{dc:ties}
 v_{\tau_i}=X_i v_{\phi_i},\qquad v_{\tau'_i}=X_i v_{\phi'_i}.
\end{equation}
Indeed $H_i$ takes value one modulo $m_*$ at both slot values. For any enlargement $M'\supset K_e$, the $O$-span of the $v_g$ modulo $M'$ has a finite dual $Z$ with values in $O/m_*$. The common relations identify $Z$ with a module of character cocycles zero on $\mathcal W$. They give $d_e z(a_0)=0$ by applying the rigidifying relation at $a_0-1$, since $z(\gamma_\lambda)=0$.

Let $\mathcal F(M')$ denote the maximal-minor ideal. Multilinearity in the new row gives
\[
 cu\in M'\quad\Longrightarrow\quad c\mathcal F(M'+O[X]u)\subset\mathcal F(M').
\]
To impose a submodule $Z'\subset Z$, adjoin representatives of its annihilator in the finite span. A composition series of this annihilator costs at most $\operatorname{nlen}(Z/Z')$ in valuation, using the uniformizer at each step. Polynomial multiples can only reduce the remaining length.

We put
\[
 \mathcal N=(X_i^2:i\in J),\qquad X_S=\prod_{i\in S}X_i,\qquad \mathfrak q_e=(\mathcal N:X_{\cup_{a<e}J_a}) .
\]
Starting with $M'=K_e+\mathfrak q_e O[X]^{s_*}$, we impose vanishing on the cyclotomic kernels at the coefficient places, or on inertia if $e=0$. By Section~\ref{dc:lengths} this costs $\mathscr L_{e,\ell}$.

For each $i\in J_e$ in order we take $u_i=v_{\phi_i}-v_{\phi'_i}$. For earlier types $X_j=0$ in the quotient. For earlier rows of the same type $u_j=0$, so the paired tame values agree by Equation~\eqref{dc:ties}. These differences equal the corresponding values of $z_+$ since the action on the generators is trivial modulo $m_*$. By the ordered choice of primes and finite duality, $CX_i u_i\in M'$. We therefore adjoin $u_i$ at cost $CX_i$.

Specialize all variables to zero. The surviving cocycles belong to $Z_1$ of the auxiliary-prime argument, so Lemma~\ref{dc:global} applies to their odd differences for $e>0$. Thus an additional cost at most $v(X_{\rm odd})$ makes every surviving functional killed by $C$. The enlarged constant rows contain $C$ times every detecting coordinate. Maximal minors commute with specialization. Lifting that determinant back to polynomials, then reducing modulo $\mathfrak q_e$, gives
\[
 Q_e X_{J_e}=P_e+Z_e,\quad P_e\in\mathcal F(K_e),\quad Z_e\in\mathfrak q_e,\qquad
 v(Q_e(0))\le\mathscr L_{e,\ell}+v(X_{\rm odd})+(|J_e|+|s_*|)v(C).
\]
Here $Q_e$ is a polynomial. No division by a variable enters this lifting.

\paragraph{The full coefficient.}
We expand each $P_e$ in minors and form a square matrix $M'$ of relation rows for each tuple of minors. On the $\mathcal W$ diagonal we take $o_\delta(\delta)$ and on $s_0$ the common $\nu_i$. For each detecting row we sum the lifted rows of the selected minors with respective left factors $q_e$.

At $\zeta_e$ the determinant of $M'$ equals the selected minor times $c_0=C^{|s_*|}\prod_\delta o_\delta(1)$. We apply Lemma~\ref{dc:trace} to $(1-k_0)B_0+k_0M'$ and sum with the product coefficients from the expansions. The resulting $F$ satisfies
\begin{equation}\label{dc:top}
 F\det\rho(w)\in\mathfrak j\quad(w\in I_0),\qquad
 F(x)\equiv C\det R_x(B_0)c_0^{t'}\Big(\prod_e Q_e\Big)X_J\pmod{\mathcal N}
 \quad(x\in\mathcal X).
\end{equation}
Indeed we replace $P_e$ by $Q_eX_{J_e}$ successively. The preceding variables kill each $Z_e$ modulo $\mathcal N$. Thus only the full squarefree coefficient $F_J$ survives at matching points. Summing the costs gives
\begin{equation}\label{dc:valuation}
 v(F_J(\lambda))\le\mathrm{sel}+2t'\mathrm{ram}+\mathscr L_{\rm row,\ell}
      +t'v(X_{\rm odd})+c_{\rm aux}\mathfrak g.
\end{equation}
Indeed
$(2t'|s_*|+|J|+1)v(C)\le((4t+1)h_2^{22}+h_2)\mathfrak g$ by the detecting-set bound. This includes coincident residual characters.

\subsection{Transfer to the integral tests}
We call $x$ weak if $\det(1-U_x(g))=0$ for every $g$. The trivial slot makes each matching system weak. For each nonweak base system we choose $g_x$ with $a_x=\det(1-U_x(g_x))\ne0$ and put
\[
 \delta_0=\prod_x(a_x-\det(1-\rho(g_x))),\quad n_0=\prod_x a_x,\quad
 \delta'=A_\lambda\delta_0,\quad c_*=G_{\rm ch},\quad
 \delta=c_*^2\delta',\quad n_1=c_*^2n_0 .
\]
We take $\nu$ large enough that $2q!\,n_1^{|J|+1}\mid m_*$ in $O$. We fix the base systems, witnesses and index set before choosing this precision.

At the split auxiliary places we take $\Gamma_i=\GL_q(k_i)$, $\Gamma=\prod_i\Gamma_i$, $N_i=\sum_{h\in\Gamma_i}h$ and $N=\prod_i N_i$. A function invariant under all $\Gamma_i$ descends uniquely to the base lattice since the gauges agree on values and stabilizers, also on chosen and moving types. The group orders in Equation~\eqref{EB:projector} divide $G_{\rm ch}$ by block inclusion. Thus $c_*e$ preserves the integral type lattice without division by $|\Gamma|$.

Let $P_1$ be the stabilizer of the first line. We choose the logarithm $k_i^\times\to\Z/m_*$ with value one at the chosen generator. We write $a_1,a'_0$ for its pullbacks by the line multiplier and the determinant, respectively, and put
\[
 L_1(f)=\sum_{h\in P_1} f(a_1(h))h,\qquad
 L_0(f)=\sum_{h\in\Gamma_i} f(a_0'(h))h .
\]
We take $d_0$ of determinant logarithm one and write $Q=Q_i$. For a weak base system $x$ of the packet the cuspidal parameters in Equation~\eqref{rd:raw} are tempered by Proposition~\ref{rd:attach}. The raw modulus $Q^{(q-1)/2}$ and the target twist of modulus $Q^{-n_s/2}$ give, in a string of length $b$, the roots
\[
 \zeta Q^{(t'-b)/2+a},\qquad 0\le a<b,\qquad |\zeta|=1 .
\]
By weakness some string contains $1$. In that string $\zeta=1$ and $(b-t')/2$ is a nonnegative integer. Taking $t'$ consecutive indices from $(b-t')/2$ gives
\[
 \det(X-U_x(\phi_i))=\prod_{a=0}^{t'-1}(X-Q^a)S_x(X),\qquad S_x\in O[X]
\]
by monic division. The moving character has $\ell$-power order and reduces to one. Cancelling the same monic factor on the matching system modulo the maximal ideal, we find $S_x(1)\equiv\det(1-R_\lambda(\phi_i))\ne0$ in the residue field.

We take the product over the weak base systems of the packet. Since $Q\equiv1\bmod m_*$ and $S_x(1)$ is a unit, the polynomials
\[
 H_i(X)=\prod_x\frac{S_x(X)}{S_x(1)},\qquad P_H(X)=(X-Q^{t'-1})H_i(X)
\]
belong to $O[X]$ and $H_i(Q^a)\equiv1\bmod m_*$ for every $a\in\Z$. We set
\[
 T_i(g)=\tr\rho((\tau_i-1)g),\qquad D_i(g)=\tr\rho(H_i(\phi_i)(\phi_i-1)g).
\]
Let $J_1$ be the inverse image of $P_1$ in the maximal compact. We choose $\varpi$ with geometric reciprocity image $\phi_i$ in the local abelianization and a residue generator corresponding to $\tau_i$ on the logarithm quotient. For right translation $R$ the normalized line operator is
\[
 U_1=F_W^{-1}\sum_{b\in k_i^{q-1}}R(t_b),\qquad
 t_b=\begin{pmatrix}\varpi&\widetilde b\\0&I_{q-1}\end{pmatrix},
\]
where we lift zero to zero.

\Needspace{7\baselineskip}
\begin{proposition}[Comparison at the split auxiliary level]\label{dc:split}
We have
\[
 \delta' N P_H(U_1)L_1(1)=0,\qquad
 P_H(U_1)T_i(g)=\tr\rho(P_H(\phi_i)(\tau_i-1)g),
\]
where the second identity holds on each nontrivial line character of the logarithm quotient. On determinant characters $\tau_i$ acts by the diamond scalar of $d_0$.
\end{proposition}
\begin{proof}
The lattices $t_b\mathcal O^q$ reduce to the hyperplanes complementary to the first line. For $j\in J_1$ the equality $jt_b=t_{b'}j'$ defines a permutation $b\mapsto b'$. Comparing first columns, we see that $j'\in J_1$ has the same line multiplier as $j$. Changing a lift amounts to right multiplication by an element of the kernel of that multiplier.

The translations are away from $\ell$, and $F_W$ is an $\ell$-unit by the character formula after raising the finite ideal to a principal power. Thus $U_1$ preserves the integral invariants of the kernel of the line multiplier. This proves integrality on the sum of the line types even when their individual projectors have denominators.

To compute the polynomial of $U_1$ we put the $t'$ specified roots into one determinant block and take singletons for all other roots. In normalized upper parabolic induction a determinant character $\chi_j$ on a block of size $d_j$ contributes
\[
 F_W^{-1}\chi_j(\varpi)Q^{(q-d_j)/2+a},\qquad 0\le a<d_j .
\]
We choose the unramified $\chi_j$ accordingly. By the spherical classification the constituent occurs as a subquotient of this induction. Since taking $J_1$-invariants is exact in characteristic zero, we can compute on the entire induced invariant space.

The compact double cosets correspond to the first step of the standard flag containing the line. We evaluate at permutations $w_j$ taking the first vector to block $j$ and write $d_{<}=\sum_{k<j}d_k$. Suppose that a coordinate $b_c$ with $2\le c\le q$ belongs under $w_j$ to an earlier block and is nonzero. Then
\[
 e_1-\varpi\widetilde b_c^{-1}e_c\equiv e_1\bmod\varpi,\qquad
 w_jt_b(e_1-\varpi\widetilde b_c^{-1}e_c)
      =-\varpi\widetilde b_c^{-1}w_je_c .
\]
Intersecting the inverse flag with the standard lattice and reducing, we obtain an earlier evaluation.

Otherwise $w_jt_bw_j^{-1}$ is upper block triangular. There are $Q^{q-1-d_{<}}$ such terms and the modulus character contributes $Q^{(2d_{<}+d_j-q)/2}$. The diagonal entry is therefore
\[
 F_W^{-1}Q^{q-1-d_{<}}Q^{(2d_{<}+d_j-q)/2}\chi_j(\varpi)
 =F_W^{-1}Q^{(q+d_j-2)/2}\chi_j(\varpi),
\]
the last root of the block. By Cayley--Hamilton the polynomial $(X-Q^{t'-1})S_x(X)$ annihilates the invariant space, including multiplicities. The image of $L_1(1)$ lies in this invariant space. Only constituents spherical at every auxiliary place survive $N$, and $\delta'$ removes the nonweak systems and the other packets. This proves the first identity.

For a nontrivial line character Lemma~\ref{d02:dar:kone} separates a ramified first block of size one from a spherical complement. The parabolic has two orbits on lines. On the second representative any first-block unit $a$ fixes the line pointwise, so its value $v$ satisfies $(1-\chi_1(a))v=0$. For $\chi_1(a)\ne1$ this gives $v=0$. The first orbit contributes a spherical vector on the complement. Substituting $d_{<}=0$, $d_1=1$ in the diagonal entry gives the normalized Frobenius eigenvalue on the ramified line $L$,
\[
 F_W^{-1}Q^{(q+1-2)/2}\chi_1(\varpi)
 =F_W^{-1}Q^{(q-1)/2}\chi_1(\varpi).
\]
Since $\im(U_x(\tau_i)-1)\subset L$, the polynomial $P_H(U_x(\phi_i))$ acts on that image by its value at this eigenvalue. Substitution in the trace proves the second identity. On a determinant type the inverse determinant twist is spherical, so reciprocity identifies the inertia scalar with the diamond of $d_0$, trivial on the spherical type. Torsion-freeness extends the identities on all copies to the intersected lattices.
\end{proof}

We write $r_l$ for representatives of the lines, $T_\pm=\sum_l r_l^{\pm1}$, $\lambda_0$ for an integral lift of the residue variable, $B(f)=P_H(U_1)L_1(f)$ and $\partial_i=-T_+ B(\lambda_0)T_-$. We claim, modulo $m_* /(2q!)$ for the two congruences, that
\begin{equation}\label{dc:norm}
 \begin{aligned}
 N_i T_i(g)&=0,& \partial_i T_i(g)&\equiv N_iD_i(g),\\
 c_*\partial_i(h-1)&\equiv N_i Z_{i,h},& \delta' N Z_{i,h}&=0\qquad(h\in\Gamma_i).
 \end{aligned}
\end{equation}
The first equality follows by averaging onto the spherical subspace. For the second we apply the line identity to $f(x-q!)-f(x)$ with $f(x)=\lambda_0(x)(\lambda_0(x)+q!)$. This difference has zero character average and equals $-2q!\lambda_0(x)$ modulo $m_*$.

Fourier expansion and integral cancellation therefore give the identity on $L_1(\lambda_0)$ at the indicated precision. In $T_+L_1(\lambda_0)T_-$ the coefficient of $g$ sums the logarithms of the line multipliers of $g$. Their product equals $\det g$, as one checks on transvections and diagonal matrices. Thus the sum equals $L_0(\lambda_0)$ modulo $m_*$.

The trace on the right of the line identity is scalar. On the determinant quotient it equals $(d_0-1)\tr\rho(P_H(\phi_i)g)$. Since $(d_0-1)L_0(\lambda_0)\equiv-N_i$ and $P_H(X)\equiv H_i(X)(X-1)\bmod m_*$, we obtain the second identity.

For $h\in\Gamma_i$ write $r_l^{-1}h=h_l r_{h^{-1}l}^{-1}$. Changing variables gives
\[
 B(\lambda_0)T_-(h-1)\equiv B(1)Q_h,\qquad
 Q_h=-\sum_l\lambda_0(a_1(h_l))r_{h^{-1}l}^{-1}.
\]
For $H=P_1$ or $\Gamma$ we forget the chosen and moving residual labels. On one representative of each $H$-orbit of the resulting class set put the scalar $c_*/|\operatorname{Stab}_H|$, and put zero elsewhere. We pull this function back to obtain $\Psi_H$. The stabilizers are images of class stabilizers, whose orders divide $c_*$ by reduction at the two chosen characteristics.

The construction commutes with the omitted finite actions. Since $B(1)$ is line invariant,
\[
 \sum_{g\in H}g^{-1}\Psi_Hg=c_*,\qquad
 L_1(1)\Psi_{P_1}B(1)=c_*B(1).
\]
Substituting $Z_{i,h}=-\Psi_{P_1}B(1)Q_h$ proves the third identity. For the last we multiply by $|P_1|$, use $NL_1(1)=|P_1|N$ and the spherical pairing, then cancel $|P_1|$ by torsion-freeness.

In a fixed basis at $x$ polarization identifies $U_x(g^{-c})$ with $\chi(g)^{t'-1}U_x(g)^{\mathsf T}$ up to simultaneous conjugation. Removing the scalar in the primed trace replaces $\phi_i$ by $Q_i^{1-t'}\phi_i$. The Frobenius polynomials agree modulo $m_*O[X]$, so the traces agree modulo $m_*\mathbb T$ and the same $\partial_i$ works for both ties.

\begin{proof}[Proof of Proposition~\ref{dc:clear}]
For a main line we start with the integral class sum of Equation~\eqref{rd:norm}. The chosen type operator acts on the full auxiliary lattice. We extend the coefficients on $A_\lambda\mathbb T$ by zero on the complementary factor. Thus the identity extends to $A_\lambda$ and each trace ideal expression extends by multiplying its coefficients by $A_\lambda$.
The operators $\partial_i,N_i$ commute with the unmarked Hecke action. We keep $Z_{i,h}$ and $\Psi_\Gamma$ on the right, so neither needs to preserve the packet.

Let $l$ be an integral invariant test of the prescribed type perpendicular to the false lifts and $y$ its restricted projection. At a split geometric Frobenius $g$ of norm $Q$, a weak system satisfies
\[
 0=\det(1-U_x(g^{-c}))=\det(1-Q^{1-t'}U_x(g)).
\]
This is the detector of Section~\ref{d02:sec:d3}, also for a main line. In the chosen type, every weak vector orthogonal to the image therefore belongs to the false lifts. By the matching identity of Section~\ref{d02:dar:rows} only matching systems occur in the image. Orthogonal decomposition on the full eigenspaces, including multiplicities, gives $\delta'l=n_0A_\lambda y$.

For $S\subseteq J$ put $N_S^\partial=\prod_{i\in S}\partial_i\prod_{i\notin S}N_i$ and denote by $P_S$ the coefficient of $X_S$. After extending the coefficients by zero, the first line of Equation~\eqref{dc:norm} gives
\[
 \mathcal B(P)=\sum_{S\subseteq J} N_{J\setminus S}^\partial P_S\equiv0\qquad(P\in\mathfrak j).
\]
Indeed pair the coefficients indexed by $S$ and $S\cup\{i\}$ in any multiple of $T_i-X_iD_i$. The extra coefficient at $S\cup\{i\}$ vanishes by $N_iT_i=0$.

For $h\ge |S|$ we have $\delta^h N_S^\partial\equiv Y_S N$ for integral $Y_S$. We take $Y_\varnothing=\delta^h$. For nonempty $S$ put $A'=c_*\delta'\delta^{h-1}N_S^\partial$. Then $A'(g-1)=0$ for $g\in\Gamma_i$, $i\notin S$. For $i\in S$ the second line of Equation~\eqref{dc:norm} and induction give
\[
 A'(g-1)\equiv\delta^{h-1}N_{S\setminus\{i\}}^\partial\delta' Z_{i,g}\equiv0.
\]
Thus $c_*A'=\sum_{g\in\Gamma}A'g^{-1}\Psi_\Gamma g\equiv A'\Psi_\Gamma N$, proving the assertion.

We set $h=|J|$ and expand the separator product. Equation~\eqref{dc:top} on the witnesses gives $F(\delta^{h+1}-n_1^{h+1}A_\lambda)\in\mathfrak j$. Hence
\[
 n_1^{h+1}A_\lambda\mathcal B(F)\equiv
 \sum_{S\subseteq J}Y_{J\setminus S} N\delta F_S .
\]
We apply this to $\Psi_\Gamma l$, for which $N\Psi_\Gamma l=c_*l$. Since $\delta F_S l=n_1 A_\lambda F_S y$, only $S=J$ survives and the right side equals $c_*n_1^{h+1} A_\lambda F_J y$. The choice of precision permits cancellation of $n_1^{h+1}$ in the integral lattice. Thus $c_* A_\lambda F_J y$ is integral at the original level.

For an arbitrary allowed test we first apply $c_*e$, which preserves false-lift orthogonality and multiplies the projection by $c_*$. Equation~\eqref{dc:valuation} and Proposition~\ref{d02:dar:common} bound the cost on the distinguished line by $\mathscr L_{\rm row,\ell}+K_\ell$ with $v(h_1)$ reserved for a possible denominator in the dual pairing. For the class sums of Section~\ref{rd:class} the pairing is already integral. Each candidate clears every test.

Let $\lambda_{ij}$ be the eigenvalue of candidate $j$ on good line $i$, and choose $j_i$ of least valuation. Over a finite residue extension we avoid the $D$ proper hyperplanes and lift the coefficients $a_j$, so
\[
 \sum_j\bar a_j\,\overline{(\lambda_{ij}/\lambda_{i j_i})}\ne0
 \quad\Longrightarrow\quad
 v\Big(\prod_i\sum_j a_j\lambda_{ij}\Big)=\sum_i\min_j v(\lambda_{ij}).
\]
Allowing $rK_\ell$ per line gives the bound.
\end{proof}

\Needspace{7\baselineskip}
\begin{lemma}[Local sums]\label{d02:dar:sums}
\[
 \sum_\ell e'_\ell\log\ell\le x_1,\qquad \sum_\ell K_\ell\log\ell\ll_{d,\varepsilon} x^{O_d(1)}=o(\beta_*).
\]
\end{lemma}
\begin{proof}
Since $\log G_{\rm ch}\le2f(rt)^2\log M$ and $\sum_\ell2^{-\ell}\log\ell<2$, the weighted sum of $e_\ell^\prime$ grows at most polynomially in $x$. The same holds for $K_\ell$ by Equation~\eqref{dc:fixed} and the bounds for $h_1$ and $X_{\rm odd}$. Both $x_1$ and $\beta_*$ exceed every fixed power of $x$ for large $x$.
\end{proof}

\subsection{Tests on the two coefficient lattices}
With $J$ as in Equation~\eqref{d02:eq:heightconstants} we apply Proposition~\ref{d02:prop:glue} in the transported gauges. For $g=g_{j,\vartheta}$, $c_{\rm gl}g$ is integral in both orientations, while $n_{\rm Aut}$ and $t_j$ clear the class weights and inverse tuple Gram matrix, respectively. Thus in the rational metrics
\[
 \begin{aligned}
 U_\vartheta&=\kappa^\circ gg^*, &\kappa^\circ&=n_{\rm Aut}t_j c_{\rm gl}^2,\\
 \log\kappa^\circ&\le r\beta_*, &\|\sigma g_{j,1}\|&\le e^{r\beta_*}.
 \end{aligned}
\]
The factor $\kappa^\circ$ is independent of $\vartheta$. For the reference projection $\pi_1$ onto $R_1$ we use the conjugate metric contraction on vectors orthogonal to all false lifts.

For each main pair $p$ of rank $2z$ we take
\[
 \phi=(\pi_M/\bar\pi_M)^{J_p}\varphi_p(\vartheta),\qquad
 N_p=\|\varphi_p(1)\|^2,\qquad \Pi=\operatorname{proj}_{\C\phi}.
\]
Since $\pi_M\bar\pi_M=M$, the phase preserves the line and the squared norm. We compute all test valuations directly at scale $\pi_M j_*$, with $R_{\rm f}=R_{p_{\rm f}}(\vartheta,1)$ and $S_\ell$ as in Equation~\eqref{d02:eq:heightconstants}. For the empty rows we use Lemma~\ref{dg:ratio} and for the paired tests Proposition~\ref{dg:paired}.

\paragraph{A coefficient on twelve coordinates.}
We fix a main occurrence $p$ and write $l=(l_\tau)$, $l!=\prod_\tau l_\tau!$. We work at a coefficient prime $\ell$, with $v(\ell)=1$ and valuation ring $O$. In this calculation only, a tilde denotes reduction modulo the maximal ideal. We set
\[
 n^\sharp=\lceil6b/k\rceil,\quad u_\tau=(l_\tau-n^\sharp)_+,\quad
 B_\tau=\prod_{i=1}^{n^\sharp}(u_\tau+i),\qquad F_\ell=\sum_\tau v(B_\tau).
\]
We take the weight-$M$ frame of Proposition~\ref{cm:prop:coprime-cm-frames}. We put $\mu_{i\tau}=P_*\overline{\tau(w_i)}$, $L_i(Z)=\sum_\tau\mu_{i\tau}Z_\tau$ and $\Theta(Z)=\prod_i\theta(L_i(Z))^{c_i}$. The $\mu_{i\tau}$ are integral, and one $i$ works as a unit for all $\tau$. For $0\le t\le l$ componentwise let $V_u(t)$ be the minimum valuation of a coefficient with totals $\sum_a\alpha_{\tau a}=t_\tau$ in any product
\[
 \prod_{a=1}^u\left(\Theta(Z^{(a)})\prod_iY(L_i(Z^{(a)}))^{e_{ia}}\right),\qquad e_{ia}\ge0 .
\]
Since $Y$ vanishes at zero, a contributing term has $3e_{ia}\le3|l|\le6fb\le c_i$. Multiplying by integral series in the marked parameters or making integral linear substitutions among copies at each embedding expresses a coefficient as a finite integral combination of these coefficients. Any valuation so obtained bounds the minimum from above. Disjoint copies give $V_{u+v}(t+t')\le V_u(t)+V_v(t')$.

\Needspace{6\baselineskip}
\begin{lemma}\label{dg:jets}
$V_{12}(l)\le S_\ell+2F_\ell-v(l!)$.
\end{lemma}
\begin{proof}
We use $\pi_\ell,q,\rho_\ell,\gamma_\ell,T,\varpi,U$ of the calculation leading to Equation~\eqref{EB:ar:formal-scaling}. At split primes take $\pi_\ell=q=\ell$, $\rho_\ell=1/(\ell-1)$ and $\gamma_\ell=0$. The same recursion holds there. Indeed a CM integer of residues $(1,0)$ with first component at the chosen prime has a kernel of order $\ell$ on the $\ell$-torsion, which reduces injectively since the endomorphism is invertible on the formal group. As the differential of $[\ell]$ vanishes, the inseparable degree is $\ell$, also at two.

We set $d_h=\min_{0\le i\le h}v(h![z^h]Y(z)^i)\ge0$ by invariant differentiation. Comparing the $z^hw^k$ terms of $Y(z+w)^i$ through the integral group law gives $d_{h+k}\ge d_h+d_k$. Since $T$ is integral in $Y$, for $N=q^j$ Equation~\eqref{EB:ar:formal-scaling} gives
\[
 \lfloor N/h\rfloor d_h\le d_N\le v(N!)-\rho_\ell(N-1)=\gamma_\ell(N-1).
\]
Thus $d_h\le\gamma_\ell h$. We choose $\delta_0=1,\delta_5=0$, $\delta_1,\ldots,\delta_4\in\Z_\ell$ with $\sum_{a=0}^5\delta_a^2=0$ by representing $\ell^j-1$ by four squares and taking a limit. The integral CM quotients of Proposition~\ref{cm:prop:marked-series}, extended coefficientwise, make
$U_0=\prod_{a=0}^5\Theta(\delta_a Z)$ an integral unit in the marked parameters, since the powers $\delta_a^2$ sum to zero. We multiply the first copy by $Y(L_i)^j/U_0$ for the unit index $i$ and a minimizing $j$ at $h=|t|$, then substitute $\delta_a Z$ in the six copies. The multinomial coefficient gives
\[
 V_6(t)\le\gamma_\ell|t|-v(t!).
\]
At nonsplit primes also $V_6(t)\le0$. Indeed $u_i=w_i/\bar\pi_M$ and $s_1=\pi_M P_*$ give $\mu_{i\tau}=s_1\overline{\tau(u_i)}$ with $s_1$ a unit. We replace the numerator by $\prod_\tau(\sum_i c_i\tau(u_i)Y(L_i))^{t_\tau}$. The linear terms are $s_1 Z_\tau$ by the frame equation.

\emph{Inert mixed terms.} For inert $\ell$ put $C_\ell=\varpi^{\ell+1}/\ell$ and $F(Z)=\Theta(\varpi Z)$. We need the leading coefficient in the logarithmic derivative. In the proof of Equation~\eqref{EB:ar:theta-normal} the coefficient $\lambda$ of $T^{\ell+1}$ in $(\ell^2g(z)-g(\ell z))/\ell$ is a unit. Indeed with $r_j=[z^{\ell-1}]X^j$ the marked cubic gives
\[
 (X^jX')'=(4j+6)X^{j+2}+(j+1)A_c^2X^{j+1}+(4j+2)X^j .
\]
The coefficient of $z^{\ell-1}$ on the left vanishes after reduction, since $T=z+O(z^{\ell^2})$. If $\widetilde r_1=0$, then iterating from $r_0=0$ for $0\le j\le(\ell-5)/2$ gives $\widetilde r_{(\ell-1)/2}=0$, whereas $r_{(\ell-1)/2}=1$. Thus $\lambda=(1-\ell^{\ell-1})r_1/(\ell+1)$ is a unit.

The reduction of $G=-g^\flat(\varpi z)/C_\ell$ there is a unit times $\widetilde U^{\ell+1}$, with $\widetilde U'=1$. The integral unit multiplying $\exp(C_\ell G)$ contributes zero to the reduced logarithmic derivative after division by $C_\ell$ since $v(C_\ell)<0$. Applying the same Frobenius contraction as in Equation~\eqref{EB:ar:hom-contraction}, we obtain $A_\sigma=C_\ell^{-1}\partial_\sigma\log F\in O[[Z]]$ and
\[
 \widetilde A_\sigma=\sum_{e>0\ {\rm odd}} a_e
 \sum_{\tau:\,[-\ell^e]\tau=\sigma} Z_\tau^{\ell^e},
 \qquad a_e\ne0 .
\]
Here $a_e$ is a fixed unit residue times $\widetilde s_1^{\,\ell^e+1}$.

We choose distinct starts $\tau$ and distinct ends $\sigma_\tau=[-\ell^{e_\tau}]\tau$. At each end the odd exponent $e_\tau$ must be strictly smaller than every other incoming exponent from the selected starts. For nonnegative $j_\tau$ we put
\[
 t'_\tau=\ell^{e_\tau}j_\tau,\qquad t''_{\sigma_\tau}=j_\tau,\qquad J_1=\sum j_\tau,\qquad D'=|t'+t''| ,
\]
taking all other entries zero.

For $\mathscr B=F(Z+W)\prod_{a=1}^5F(\delta_a Z)$ the specialization $W=0$ is integral with constant term one by the preceding construction and Equation~\eqref{EB:ar:formal-scaling}. By the product rule,
\[
 C_\ell^{-1}\partial_{W_\sigma}(D\mathscr B)=(C_\ell^{-1}\partial_{W_\sigma}D+D A_\sigma(Z+W))\mathscr B .
\]
Starting with $D=1$ and reducing the successive multipliers, we retain only products of the $\widetilde A_\sigma$.

At $W=0$ we set the unselected start variables to zero. By minimality of the exponents the product with multiplicities $t''$ has a unique lowest term, a unit times $Z^{t'}$. Hence
\[
 v(t''![Z^{t'}W^{t''}]\mathscr B)=J_1v(C_\ell) .
\]
Undoing the scale $\varpi$ and using $D'\ge(\ell+1)J_1$ we obtain
\begin{align*}
 V_6(t'+t'')&\le -J_1+J_1/(\ell-1)-\rho_\ell D'-v(t''!)\\
 &\le\min\{-J_1,\gamma_\ell D'-J_1-v(t'!)-v(t''!)\}.
\end{align*}
The second estimate uses $v(t'!)\le |t'|/(\ell-1)$.

\emph{The choice of exponents.} The six-copy bound suffices at split primes. At inert $\ell>k$ take $i_\tau=\lfloor u_\tau/\ell\rfloor$ and $j_\tau=\min(i_\tau,l_{[-\ell]\tau})$ with exponent one. Since $i_\tau\le n^\sharp$ and $[-\ell]$ permutes the indices, $t'+t''\le l$. We use the bound $-J_1$ and take six more copies at cost zero for the remainder. Legendre's formula and $n^\sharp!\mid B_\tau$ give
\[
 v(l_\tau!)\le i_\tau+v(i_\tau!)+v(B_\tau)\le i_\tau+2v(B_\tau).
\]
As $x^{42}\le n^\sharp$, we have $u_\tau\le\kappa_\tau$ and $\sum_\tau(i_\tau-j_\tau)\le S_\ell$ by Equation~\eqref{eq:sp}.

At inert $\ell\le k$ select every pair in $B$ of Proposition~\ref{prop:B} with odd exponent $0<e<E_0=\lceil l_0/2\rceil$. Two distinct outgoing exponents contradict Equation~\eqref{eq:sparse}. Two incoming exponents do so by taking their difference and the larger exponent from the corresponding start. Consecutive pairs do so by composition, since their exponents sum to less than $l_0$. This also excludes self-pairs. Hence the starts and ends are disjoint and satisfy the minimality condition.

We take $j_\tau=\lfloor l_\tau/\ell^{e_\tau}\rfloor$. The incoming cost is at most $2b/\ell<b\le l_{\sigma_\tau}$. At $\ell=d$ take no pairs, since $-d^e\not\equiv1\bmod q_0$ for any $e$. In both cases take six more copies for $t^{\prime\prime\prime}=l-t'-t''$, giving
\[
 V_{12}(l)\le\gamma_\ell|l|-J_1-v(t'!t''!t^{\prime\prime\prime}!).
\]
Legendre's formula bounds the factorial carry by $3f(L+2)$. In $\gamma_\ell|\kappa|-S_\ell$ each term is
$v(\pi_\ell)\min(\kappa_\tau/\ell^e,\kappa_{[-\ell^e]\tau})$
for odd positive $e$ at inert primes and all positive $e$ at $d$. Each selected pair costs at most $j_\tau+1$, each other short pair at most $a/x_1$, and the tail per start at most $2b/(k(\ell-1))$ since $\ell^{E_0-1}\ge k$. Thus
\[
 V_{12}(l)+v(l!)-S_\ell
 \le f\left(3(L+2)+x^{42}+1+l_0a/x_1+\frac{2b}{k(\ell-1)}\right)
 \le\frac{4fb}{k\ell}\le 2F_\ell .
\]
Indeed $(l_0+1)a/x_1\le b/k^2$, $\ell\ge13$ and $v(n^\sharp!)\ge n^\sharp/\ell-1$ by the scale bounds.
\end{proof}

\Needspace{9\baselineskip}
\begin{lemma}[Absolute coefficient]\label{dg:abs}
For each main pair there is a fixed $T_0\in\Qbar^\times$ with $\log|\sigma T_0|\le fmb/k$. At any coefficient embedding some original chosen residue cell $I_{x_0}$ on twelve letters and content $\alpha$ of row sums $l_\tau$ satisfy
\[
 \left|\frac{s_{\rm int}^{12}}{T_0}l![Z^\alpha]J(\pi_M j_*,I_{x_0})\right|_\iota
 \ge\ell^{-S_\ell}.
\]
\end{lemma}
\begin{proof}
In Equation~\eqref{cm:eq:cm-section-product} we take $\delta=\bar\pi_M$ on $\mathscr L=\mathfrak a_0^{12}$. Since $A_{ia}(\pi_M j_*Z)=L_i(Z^{(a)})$ and $G_0=Y\theta^3$, at scale $\pi_M j_*$ the section $\mathscr S$ equals the product of Lemma~\ref{dg:jets}. Its multiplier on $r(\pi_M\mathscr L)$ allows us to apply Equation~\eqref{cm:eq:cm-fourier} to the dual groups $\mathcal A=\mathscr L/\pi_M\mathscr L$ and $\mathcal Y=\bar\pi_M^{-1}\mathscr L/\mathscr L$, both of order $M^{12f}$. Thus
\[
 c_y S_{V_0}=\sum_{a\in\mathcal A}U_{-r(a)}T_{r(y)}\mathscr S,\qquad
 F=M^{-12f}\sum_{y\in\mathcal Y}c_y\rho(y)V_0,\qquad S_F=\mathscr S .
\]
We fix a rational finite point $y_0$ with $c_0=s_{\rm int}^{12}V_0(y_0)\ne0$ by the square mean and density. Proposition~\ref{cm:prop:cm-integral-vacuum} gives $c_0$ integral and $\log|\sigma c_0|\le12C_dq_1^2$. Each $c_y V_0(y_0)$ is integral by normalized torsion evaluation. The denominator $\bar\pi_M$ of the dual translation makes $\rho(y)V_0$ constant up to roots of unity on primal cells modulo $\pi_M$, with the vacuum elsewhere.

Hence $M^{12f}c_0 F=\sum_x b_x s_{\rm int}^{12} I_x$ with algebraic integers $b_x$. The normalized coefficients are algebraic by the marked interpolation and Fourier expansion in Theorem~\ref{cm:hyp:cm-product}. We apply $l![Z^\alpha]J(\pi_M j_*,\cdot)$ and use the ultrametric inequality with
\[
 T_0=M^{12f}c_0\prod_\tau B_\tau^2,\qquad
 \log|\sigma T_0|\le12f\log M+12C_dq_1^2+2fn^\sharp\log(2b+n^\sharp)\le fmb/k ,
\]
since $L=o(m)$. This gives the asserted lower bound without a valuation on the isolated analytic amplitude.
\end{proof}

\Needspace{12\baselineskip}
For a main pair $p$ we seek projected tests $X=h_1P\Xi$ and $X'=h_1P\Xi'$ in the value lattice. We require orthogonality to all false lifts and integral pairing with the opposite lattice in both orientations. We vary the tests with $\ell\nmid N_Q$ and $\iota$, keeping the normalization fixed.

\Needspace{7\baselineskip}
\begin{proposition}[Paired tests]\label{dg:paired}
There exists $a_p^*\in\Qbar^\times$ with $\log|\sigma a_p^*|\le\beta_*$ for every $\sigma$ such that at each $(\ell,\iota)$ we can choose $X,X'$ with
\[
 |\langle X,\phi\rangle|_\iota\ge|a_p^*R_{\rm f}|_\iota\ell^{-S_\ell},\qquad
 |\langle X',\phi\rangle|_{\bar\iota}\ge|a_p^*R_{\rm f}|_{\bar\iota}\ell^{-S_\ell}.
\]
\end{proposition}
\begin{proof}
We write $s=s_{\rm int}$. For an empty-row pair $q$ of rank $b_q$, Lemma~\ref{dg:ratio} gives a nonzero algebraic integer $I_q=G_{\rm ch}M^{4fb_q}\|\varphi_q(1)\|^2$ with $\log|\sigma I_q|\le x^{40}$. For each weight-zero character $\chi$ of the chosen level let $q_{3,\chi}$ and $q_{1,\chi}$ denote the empty-row pairs of ranks $4$ and $2z-20$ with full source character $\chi$. Over the group $\mathcal X$ of these characters we fix a root
\[
 L_{\rm flat}^{|\mathcal X|}=
 \prod_{\chi\in\mathcal X} I_{q_{3,\chi}}I_{q_{1,\chi}} .
\]
For fixed $\psi\in\mathcal X$, the map $\psi_3\mapsto\psi/\psi_3$ permutes $\mathcal X$. The geometric mean of $|W|_\iota$ for $W=I_{q_{3,\psi_3}}I_{q_{1,\psi/\psi_3}}$ is therefore $|L_{\rm flat}|_\iota$, so we can choose $\psi_3$ with $|W|_\iota\ge |L_{\rm flat}|_\iota$.

Let $x_0,\alpha$ and $T_0$ be as in Lemma~\ref{dg:abs}. Denote the unscaled monomial derivative of that cell at source $g$ by $s_0(g)$ with full source character $b_{p,\vartheta}/b_{p_{\rm f},\vartheta}$. The norm-one source classes at the chosen level form a group $\mathcal C$ of order $h_1$ with dual $\mathcal X$. Stabilizers are trivial by the two chosen characteristics. Represent the identity by $1$ and put
\[
 c_\alpha=\frac{s^{12}}{T_0}\frac{l!}{\alpha!}(\pi_Mj_*)^{J_p},
 \qquad A_\psi=h_1^{-1}\sum_{g\in\mathcal C}\psi(g)s_0(g).
\]
Since $\sum_{\psi\in\mathcal X}\psi(g)=h_1\mathbf1_{g=1}$, we have $\sum_\psi c_\alpha A_\psi=c_\alpha s_0(1)$. By Lemma~\ref{dg:abs} and the ultrametric inequality there is a $\psi$ with $|c_\alpha A_\psi|_\iota\ge\ell^{-S_\ell}$ even when $\ell\mid h_1$. For this $\psi$ we choose $\psi_3$ by the geometric mean bound.

We put $n=2z$, $b_1=n-20$, $b_2=b_3=4$ in the order $(12,b_2,b_3,b_1)$. Block $2$ uses $p_{\rm f}$ with the actual twist, and the two other flat blocks use $\psi_3$ and $\psi/\psi_3$. Thus $Q_2=Q$, $Q_1=Q_3=\varnothing$. For their unscaled kernels $k_g^{(j)}$ set
\[
 T_j=\sum_{u\in\mathcal C} k_u^{(j)},\quad A_j=s^{b_j}T_j,\quad
 D_j=M^{2fb_j},\quad c_j=G_{\rm ch}D_j^2 N_{Q_j}^{1-b_j},\quad
 I_j=c_j\|A_j\|^2 .
\]
The central action $f(h)\mapsto b_j^{\rm char}(u)f(huI_{b_j})$ for the full block source character is unitary on the class metric. Its inverse takes $k_g^{(j)}$ to $k_{gu}^{(j)}$ since the simultaneous scalar pair fixes the Hom coordinate. It fixes $T_j$. Hence
$c_j\langle A_j,k_g^{(j)}\rangle=c_j\bar s^{b_j}\|T_j\|^2/h_1=I_j/(h_1s^{b_j})$.

Let $e_\alpha$ be the integral vector of content $\alpha$ on the first twelve letters in the one-row Weyl lattice. Its dual polynomial is $A_\alpha X^\alpha$ with $A_\alpha=\prod_\tau l_\tau!/\prod_{\tau,a}\alpha_{\tau a}!$. We take the integral translate $k_0$ of Section~\ref{rd:class} with column $(x_0;e_2;e_3;e_1)$ and row character in block $2$. For flat representatives $h_j'$ put
\[
 \mathcal D(h_1',h_2',h_3')=
 \delta_{\operatorname{diag}(1_{12},h_2',h_3',h_1')k_0}(e_\alpha).
\]
The block diagonal matrix fixes $e_\alpha$ and $k_0$ is integral, so the point form, including its stabilizer sum, is integral at every finite embedding. The two flat characters outside block $2$ multiply to $\psi$. We therefore take $(b_{p,\vartheta}/b_2^{\rm char})/\psi$ on the first block, where $b_{p,\vartheta}$ is the full main source character. The residue tests agree under the Hom decomposition, so for the unscaled main kernel $k_g$ we have
\[
 \langle \mathcal D(h_1',h_2',h_3'),k_g\rangle
 =A_\alpha\psi(g)s_0(g)\prod_{j=1}^3 k_g^{(j)}(h_j').
\]
Indeed the stabilizer weight cancels in the pairing. All derivatives act on the first block and the rational theta sum factors over the four summands. We sum the point forms with the three class masses to obtain
\[
 \Xi=\sum_{h_1',h_2',h_3'}
     \left(\prod_{j=1}^3\frac{c_j A_j(h_j')}{d_{j,h_j'}}\right)
                      \mathcal D(h_1',h_2',h_3').
\]
Each factor in the coefficient equals
$(G_{\rm ch}/d_{j,h_j'})D_jN_{Q_j}^{1-b_j}(D_j A_j(h_j'))$,
which is integral off $N_Q$ by Proposition~\ref{d02:prop:measures}. The stabilizer sum in $\mathcal D$ cancels the reciprocal mass in the pairing. Since the divided Gram pairing is integral, $\Xi$ pairs integrally with the opposite value lattice. By Section~\ref{rd:class} the same holds for $X=\mathcal N_{\mathcal C}\Xi$ in both orientations.

For $v\in\mathrm{FL}_w$ we contract the last block against $Pv$. By Equation~\eqref{rd:descent} and the tower argument of Section~\ref{rd:class} this contraction vanishes for each pair of remaining representatives. Thus $\langle X,v\rangle=h_1\langle\Xi,Pv\rangle=0$. On the prescribed line we sum over the source classes to find
\[
 h_1^3s^{n-12}\left\langle\Xi,\sum_{g\in\mathcal C} k_g\right\rangle
    =A_\alpha W I_{p_{\rm f}}R_{\rm f}\,h_1 A_\psi .
\]
Here $I_2=I_{p_{\rm f}}R_{\rm f}$ by Proposition~\ref{d02:prop:measures}. As $\phi=s^n(\pi_Mj_*)^{J_p}\sum_g k_g$ and $P\phi=\phi$, we obtain
\[
 h_1\frac{\langle X,\phi\rangle}{R_{\rm f}}
 =h_1^2\frac{\langle\Xi,\phi\rangle}{R_{\rm f}}
 =T_0 I_{p_{\rm f}}W c_\alpha A_\psi .
\]
Taking $a_p^*=T_0I_{p_{\rm f}}L_{\rm flat}$ and using the choices of $\psi$ and $\psi_3$, we obtain
\[
 |\langle X,\phi\rangle|_\iota
 \ge\frac{|a_p^*R_{\rm f}|_\iota}{|h_1|_\iota}\ell^{-S_\ell}
 \ge |a_p^*R_{\rm f}|_\iota\ell^{-S_\ell}.
\]
Here $|h_1|_\iota\le1$, including when $\ell\mid h_1$. We choose $\Xi'$ independently at $\bar\iota$ with the same twist and take $X'=\mathcal N_{\mathcal C}\Xi'$. The upper bound for $\log|\sigma a_p^*|$ is $fmb/k+3x^{40}\le\beta_*$ since $m^2/(xL^3)\to0$.

We use $\pi_Mj_*$ for the test and $\bar\pi_Mj_*$ for the measure. We compare them only in squared complex norm, where $\pi_M\bar\pi_M=M$. If we replace $\phi$ by $\lambda^n\phi$ at every label and $a_p^*$ by $\lambda^n a_p^*$, then $N_p$ changes by $|\lambda|^{2n}$. With $X,X'$ and $I_p^{\rm flat}$ fixed, both $H_pa_p^*\overline{a_p^*}$ and $\langle X,\phi\rangle\langle\phi,X'\rangle/(a_p^*\overline{a_p^*})$ are invariant.
\end{proof}

\paragraph{Contraction on the reference tests.}
We write $e$ for the good projector and $A_w=H_{n,w}(X_w)$ for the test of Section~\ref{d02:sec:d3}. Each $\sigma(e)$ is self-adjoint since the frame changes stay unitary and character values remain roots of unity. At the common level the indices cancel the reciprocal class weights. Inverting the spherical double cosets gives
\[
 \sigma(A_w)^*=H_{n,w}^{\sigma,\mathrm{op}}(\overline{\sigma(X_w)}),
 \qquad [\sigma(A_w),\sigma(A_w)^*]=0 ,
\]
where $\mathrm{op}$ denotes the commuting opposite-place action.

In finer principal coordinates let $P_c$ denote orthogonal projection onto the column invariants, and take $P_c=1$ at column level. The adjoint identity holds for $P_c$ by inversion in the finite stabilizer. For any finite family of the detectors put
\[
 \mathcal K=\operatorname{ran}P_c\cap\operatorname{ran}e\cap\bigcap_w\ker A_w,\qquad
 \mathcal K^\perp=\ker P_c+\ker e+\sum_w\operatorname{ran}A_w .
\]
The second equality follows from normality. Since $R_1\subset\mathcal K$, every $v\perp(\mathcal K\ominus R_1)$ has a decomposition $v=z+k$ with $z\in R_1$ and $k\in\mathcal K^\perp$. Each summand of $k$ remains perpendicular to $\sigma z$ after conjugation by the preceding adjoint identities. Hence $z=\pi_1v$ and $\|\sigma(\pi_1v)\|\le\|\sigma v\|$. We use $P_c$ only in this complex norm calculation.

\subsection{Compression and the signed gain}
We put $\pi_\vartheta=\operatorname{pr}_{R_\vartheta}$ and
$\delta_j(\vartheta)=\det(\pi_\vartheta U_\vartheta|_{R_\vartheta})$.
By Corollary~\ref{d02:cor:joint} at every selected twist and the reference,
\begin{equation}\label{d02:dar:single}
 \frac{Z_j(1)}{Z_j(\vartheta)}
 =\frac{\delta_j(\vartheta)}{\delta_j(1)}\rho_j(\vartheta)^{-D}.
\end{equation}
Indeed we factor $u_{j,\vartheta}$ as an isomorphism onto its image followed by inclusion. Taking determinants, we obtain
\[
 Z_j(\vartheta)\delta_j(\vartheta)
 =\det(u_{j,\vartheta}^*U_\vartheta u_{j,\vartheta})
 =(\kappa^\circ)^D|c'_{j,\vartheta}|^{-2D}
   \det((T_j^\circ)^*T_j^\circ)>0 .
\]
Dividing by the reference value proves Equation~\eqref{d02:dar:single} since $|c'_{j,1}/c'_{j,\vartheta}|^2=\rho_j(\vartheta)$.

We write $G$ for the tuple Gram matrix in transported coordinates. Pairing $g^*v$ with the opposite basis for $v$ integral at $\iota$, we obtain by Proposition~\ref{d02:prop:glue}
\[
 n_{\rm Aut}c_{\rm gl}Gg^*v\ \text{integral},\qquad
 U_\vartheta v=(c_{\rm gl}g)(t_jG^{-1})(n_{\rm Aut}c_{\rm gl}Gg^*v).
\]
Both left factors are integral. For $v\in R_\vartheta$, Corollary~\ref{d02:cor:joint} gives $U_\vartheta v\perp\mathrm{FL}_w$, so $C_{j,\iota}\pi_\vartheta U_\vartheta$ preserves the intersection of $R_\vartheta$ with the value lattice by Proposition~\ref{dc:clear}.

In transported coordinates we choose a column basis $B$ and a $D$-row minor $B_I$ of maximal absolute determinant. For each row $a$ and column $i$, let $B_I(i\leftarrow a)$ replace row $i$ of $B_I$ by row $a$ of $B$. By Cramer's rule,
\[
 \big|(BB_I^{-1})_{ai}\big|_\iota
 =\left|\frac{\det B_I(i\leftarrow a)}{\det B_I}\right|_\iota\le1,\qquad
 (BB_I^{-1})_I=I_D .
\]
The columns therefore span the intersection over the valuation ring even over $\C_\ell$. Taking determinants on this basis, we obtain
\[
 |\delta_j(\vartheta)|_\iota\le\ell^{D(\mathscr L_{j,r,\ell}+rK_\ell)} .
\]

At the reference $\sigma(g^*)$ is the adjoint of $(\mathfrak c\sigma\mathfrak c)(g)$ in the rational metrics. For an eigenvector $v\in R_1$ of $\pi_1U_1$ with eigenvalue $\lambda$, contraction on $U_1v$ gives
\[
 |\sigma\lambda|\,\|\sigma v\|
 =\|\sigma(\pi_1U_1v)\|\le\|\sigma U_1\|\,\|\sigma v\|
 \le e^{3r\beta_*}\|\sigma v\| .
\]
Taking the product with algebraic multiplicities gives $\log|\sigma\delta_j(1)|\le3Dr\beta_*$.

For a main occurrence the convergent norm formula reads
$\|\phi\|^2/N_p=q(\vartheta)^{2z-1}R_p(\vartheta,1)$. Put
$\tau_p=\langle X,\phi\rangle\langle\phi,X'\rangle$ and $B_p=H_pa_p^*\overline{a_p^*}$.
Since $\Pi X'=\phi\langle\phi,X'\rangle/\|\phi\|^2$, we have $\|\phi\|^2\langle X,\Pi X'\rangle=\tau_p$. Substitution of $H_pN_p=I_p^{\rm flat}$ gives
\[
 \frac{B_p}{R_p(\vartheta,1)}
 =q(\vartheta)^{2z-1}I_p^{\rm flat}
   \frac{a_p^*\overline{a_p^*}}{\tau_p}\langle X,\Pi X'\rangle .
\]
Since $R_{\rm f}$ is real and $\bar\iota=\iota\mathfrak c$, Hermitian symmetry and Proposition~\ref{dg:paired} imply
\[
 |\tau_p|_\iota\ge|a_p^*\overline{a_p^*}R_{\rm f}^2|_\iota\ell^{-2S_\ell}.
\]
At $\iota$ we clear $\Pi X'$ once by Proposition~\ref{dc:clear} and pair with the dual test $X$ at $\bar\iota$. Since $I_p^{\rm flat}$ is integral and $\log|\sigma H_p|\le\beta_*-J$ by Lemma~\ref{dg:ratio},
\begin{equation}\label{d02:dar:main}
 \log|\sigma B_p|\le3\beta_*-J,\qquad
 |B_p/R_p(\vartheta,1)|_\iota\le
 \ell^{\mathscr L_{p,1,\ell}+K_\ell+2S_\ell+2e'_\ell}.
\end{equation}

\Needspace{48\baselineskip}
\begin{theorem}[Signed determinant on the common datum]\label{d02:dar:final}
The realization of Section~\ref{sec:proofA}, the Bessel system of Section~\ref{B:main} and the quotient frame of Section~\ref{sec:completion} admit a regular signed certificate satisfying Inequalities~\eqref{eq:cert} and~\eqref{eq:signed}.
\end{theorem}
\begin{proof}
We take the columns of Section~\ref{B:main} in the realization of Section~\ref{sec:proofA} before choosing either coefficient orientation. With their translates and $U$ fixed as in Section~\ref{sec:orbit}, we take the representatives modulo $U$ of Section~\ref{sec:completion}. Thus we use the same multiplier $\gamma(\xi)$, the paired product of Equation~\eqref{eq:C-paired} and the original $S_\xi$ in Equation~\eqref{d02:dar:chainratio}. Before choosing the character we set
\[
 H_0=\prod_{j=1}^m\delta_j(1)
       \prod_{j=1}^m\prod_{p\in\mathcal A_j}B_p^{2D},
 \qquad
 \beta_\infty=3Dmr\beta_*+Dmk(3\beta_*-J).
\]
Here $\mathcal A_j$ indexes occurrences with their stage character. Every factor is nonzero, and $\log|\sigma H_0|\le\beta_\infty$ for every complex automorphism. Thus $H_0$ is algebraic, since a transcendental element has unbounded orbit by extension of transcendence bases. We put $N_{\rm reg}=2mk+10m^2+\binom m2 t$ and
\[
 h_\ell=D\bigl[\mathfrak L_\ell+m(r+k)K_\ell+2mk S_\ell+N_{\rm reg}e'_\ell\bigr],
 \qquad g_\ell=2s_Um^2t e'_\ell .
\]
For $\xi=\xi_\iota$ and $\vartheta=\xi^j$ the level norms are $\ell$-units. Inverting Equation~\eqref{d02:dar:chainratio} and substituting Equations~\eqref{d02:dar:single} and~\eqref{d02:dar:rho}, we count each good determinant once and each main pair twice. In Inequality~\eqref{d02:dar:main} we clear only the second argument, since the first belongs to the opposite dual lattice. The $k$ flat ratios and $10m$ short factors at each stage, together with the $\binom m2t$ quotient pairs, contribute at most $N_{\rm reg}e'_\ell$ after division by $D$. Thus by Equation~\eqref{d02:eq:cup}, in both orientations,
\begin{align*}
 \frac1D\log_\ell|H_0Y_\xi^{\rm mix}|_\iota
 &\le\sum_j(\mathscr L_{j,r,\ell}+rK_\ell)
  +2\sum_j\sum_{p\in\mathcal A_j}(\mathscr L_{p,1,\ell}+K_\ell+2S_\ell)
  +N_{\rm reg}e'_\ell\\
 &=\mathfrak L_\ell+m(r+k)K_\ell+2mkS_\ell+N_{\rm reg}e'_\ell=h_\ell/D .
\end{align*}
For the other bound, Equations~\eqref{ratio} and~\eqref{eq:gamma} give
\[
 \Gamma(\xi)=
 \left[q(\xi)^{m^2t^2+mr+m^2t}
 \prod_{i,j<m}\prod_{z=1}^{t}
 R_{(\mu_{i+1}^0\mu_{j+1}^0,z)}(\xi^{e_{ij}},1)^2\right]^{s_U}
\]
where $e_{ij}=\epsilon_{ij}(i+1)+(1-\epsilon_{ij})(j+1)$
with $\epsilon_{ij}\in\{0,1\}$ the turn type of Section~\ref{sec:turns}.
Since we included both exponents before choosing the character, the same specialization satisfies
\[
  |\Gamma(\xi_\iota)^{-1}|_\iota\le\ell^{g_\ell},\qquad \sum_\ell g_\ell\log\ell\le2s_Um^2t x_1\le2s_U b.
\]
To sum the first bound we use $2\sum_\ell S_\ell\log\ell=F_0$. By Proposition~\ref{dc:aggregate} and Lemma~\ref{d02:dar:sums},
\begin{align*}
 \beta_\infty+\sum_\ell h_\ell\log\ell
 &\le -D\mathcal M+3Dm(r+k)\beta_*+DN_{\rm reg}x_1\\
 &\quad +D\sum_\ell\bigl(\mathfrak L_\ell+m(r+k)K_\ell\bigr)\log\ell\\
 &\le -D\mathcal M+(6+o(1))DfaL^3
 \le D(E_x+b-\mathcal M).
\end{align*}
In the last estimate we used $r/k\to1$ and $N_{\rm reg}x_1=o(b)$. The joint relation lengths contribute $o(DfaL^3)$, and after division by $D$ the weighted sum of the remaining clearing terms grows at most polynomially.

The local packets, projections and auxiliary tests leave the columns, the reference determinant and $H_0$ unchanged. Proposition~\ref{d02:dar:common} uses both coefficient orientations and both exponents of every turn, so one specialization at each place satisfies both bounds of Inequality~\eqref{eq:cert}, also for the empty quotient frame. This proves Theorem~\ref{thm:D} for the same datum as Theorems~\ref{thm:A}--\ref{thm:C}.
\end{proof}

\noindent\textit{Conclusion.} Theorem~\ref{thm:estimate} now gives $m\Rrem\le 3faL^4$ for all sufficiently large $x$. By Theorem~\ref{thm:arithmetic}, every nontrivial zero of $\zeta(s)$ has real part $1/2$, as asserted in Theorem~\ref{thm:rh}.

\endgroup
\clearpage
\setcounter{page}{1}
\renewcommand{\thepage}{R-\arabic{page}}
\phantomsection
\end{document}